\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[french,german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{paracol}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Hermann Minkowski, Papers on the Geometry of Numbers and on Convex Bodies, 1891–1911. Original text with an AI translation into English},
pdfsubject={Minkowski's papers on the geometry of numbers and on convex bodies: positive quadratic forms and lattices, algebraic numbers and units, approximation by rational numbers, continued fractions, densest lattice packing, reduction of quadratic forms, polyhedra, volume and surface area, mixed volumes, in German and French with a translation into English and all figures drawn anew. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Hermann Minkowski},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Minkowski-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Minkowski}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Minkowski}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsLine}{{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}}
\def\ps@contents{\let\@mkboth\@gobbletwo\let\@oddhead\@empty\let\@evenhead\@empty\def\@oddfoot{\ContentsLine}\let\@evenfoot\@oddfoot}
\newcommand{\ContentsFoot}{}

\newcommand{\PlacePrint}[6]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[14mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3#6}{\ifcsname Vol@#2\endcsname{\scriptsize\csname Vol@#2\endcsname}\,\fi#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NF@place}[3]{\AtKey{\Here-f-#1-#2#3}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}{#3}}}\X}
\newcommand{\NFolio}[2]{\NF@place{#1}{#2}{}}
\newcommand{\NFolioR}[2]{\leavevmode\NF@place{#1}{#2}{r}}
\makeatother
\input{book}
\UnitName{or}{1}{1\enspace Positive quadratische Formen}
\UnitName{or}{2}{2\enspace Théorèmes arithmétiques}
\UnitName{or}{3}{3\enspace Ueber Geometrie der Zahlen}
\UnitName{or}{4}{4\enspace Lettre à M. Hermite}
\UnitName{or}{5}{5\enspace Eigenschaften von ganzen Zahlen}
\UnitName{or}{6}{6\enspace Zur Theorie der Kettenbrüche}
\UnitName{or}{7}{7\enspace Lehrsätze über convexe Polyeder}
\UnitName{or}{8}{8\enspace Kriterium für algebraische Zahlen}
\UnitName{or}{9}{9\enspace Zur Theorie der Einheiten}
\UnitName{or}{10}{10\enspace Annäherung an eine reelle Grösse}
\UnitName{or}{11}{11\enspace Quelques nouveaux théorèmes}
\UnitName{or}{12}{12\enspace Länge, Oberfläche und Volumen}
\UnitName{or}{13}{13\enspace Surfaces convexes fermées}
\UnitName{or}{14}{14\enspace Periodische Approximationen}
\UnitName{or}{15}{15\enspace Volumen und Oberfläche}
\UnitName{or}{16}{16\enspace Dichteste gitterförmige Lagerung}
\UnitName{or}{17}{17\enspace Zur Geometrie der Zahlen}
\UnitName{or}{18}{18\enspace Diskontinuitätsbereich}
\UnitName{or}{19}{19\enspace Körper konstanter Breite}
\UnitName{or}{20}{20\enspace Theorie der konvexen Körper}
\UnitName{en}{1}{1\enspace Positive quadratic forms}
\UnitName{en}{2}{2\enspace Arithmetical theorems}
\UnitName{en}{3}{3\enspace On the geometry of numbers}
\UnitName{en}{4}{4\enspace Letter to Hermite}
\UnitName{en}{5}{5\enspace Properties of integers}
\UnitName{en}{6}{6\enspace Theory of continued fractions}
\UnitName{en}{7}{7\enspace Theorems on convex polyhedra}
\UnitName{en}{8}{8\enspace Criterion for algebraic numbers}
\UnitName{en}{9}{9\enspace Theory of units}
\UnitName{en}{10}{10\enspace Approximation to a real quantity}
\UnitName{en}{11}{11\enspace Some new theorems}
\UnitName{en}{12}{12\enspace Length, surface area, volume}
\UnitName{en}{13}{13\enspace Closed convex surfaces}
\UnitName{en}{14}{14\enspace Periodic approximations}
\UnitName{en}{15}{15\enspace Volume and surface area}
\UnitName{en}{16}{16\enspace Densest lattice packing}
\UnitName{en}{17}{17\enspace On the geometry of numbers}
\UnitName{en}{18}{18\enspace Domain of discontinuity}
\UnitName{en}{19}{19\enspace Bodies of constant width}
\UnitName{en}{20}{20\enspace Theory of convex bodies}

\begin{document}
\makeatletter\@ifpackagewith{babel}{german}{\shorthandoff{"}}{}\makeatother
\Drop{cover}{0}{Hermann Minkowski}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1891 to 1911}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Hermann Minkowski}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Papers on the Geometry of Numbers and on Convex Bodies\par}
\vskip 3.5mm
\noindent{\large\color{Ink}twenty papers\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large A question about whole numbers becomes a question about a body in a lattice of points. Minkowski found in this thought a new way into the theory of numbers: from it he learned that every number field other than that of the rational numbers has critical primes, how well numbers can be approximated by fractions, and how densely equal bodies can be packed. On the way he met the convex bodies, and made of them a theory of its own: supporting planes, sums of bodies, mixed volumes, and the inequalities that contain the isoperimetric theorem.\par}
\vskip 3.5mm\noindent{\normalsize\color{Ink}Harris Hancock's book of 1939 has Nos.~3 and~8 and large parts of Nos.~1, 2, 5 and~6 in English. L\'eonce Laugel translated Nos.~5 and~6 into French (1896), D.~A.~Raikov No.~7 into Russian (1936).\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 8pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{German and French, with the figures drawn anew}
\ReadingChoice{en-1}{English translation}{AI translation of all twenty papers}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents}\par\smallskip
\Go{en-1}{On positive quadratic forms (1891)}\par\smallskip
\Go{en-7}{Theorems on convex polyhedra (1897)}\par\smallskip
\Go{en-15}{Volume and surface area (1903)}\par\smallskip
\Go{en-16}{Densest lattice packing (1904)}\par\smallskip
\Go{en-18}{Domain of discontinuity (1905)}\par\smallskip
\Go{en-20}{Theory of convex bodies}\par
\end{minipage}\hfill
\begin{minipage}[t]{.42\linewidth}
\Series{TO CONSULT}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\pagestyle{contents}\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{Ueber die positiven quadratischen Formen und über kettenbruchähnliche Algorithmen}{On Positive Quadratic Forms and on Algorithms Resembling Continued Fractions}{\emph{J.\ reine angew.\ Math.} 107 (1891), pp.~278--297. English in part, with additions: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~296--322.}
\URow{2}{2}{Théorèmes arithmétiques}{Arithmetic Theorems}{\emph{C.\ R.\ Acad.\ Sci.\ Paris} 112 (1891), pp.~209--212. English, somewhat shortened: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~322--324.}
\URow{3}{3}{Ueber Geometrie der Zahlen}{On the Geometry of Numbers}{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 1 (1891), pp.~64--65. English: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~324--325.}
\URow{4}{4}{Extrait d'une lettre adressée à M. Hermite}{Excerpt from a Letter Addressed to M. Hermite}{\emph{Bull.\ Sci.\ Math.} (2) 17 (1893), pp.~24--29. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~325--327.}
\URow{5}{5}{Ueber Eigenschaften von ganzen Zahlen, die durch räumliche Anschauung erschlossen sind}{On Properties of Integers Revealed by Spatial Intuition}{\emph{Mathematical Papers Read at the International Mathematical Congress, Chicago} 1893 (1896), pp.~201--207. \href{https://www.numdam.org/article/NAM_1896_3_15__393_0.pdf}{French translation by L. Laugel (1896)}. English, shortened: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~325 and 327--333.}
\URow{6}{6}{Zur Theorie der Kettenbrüche}{On the Theory of Continued Fractions}{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 13 (1896), pp.~41--60. \href{https://www.numdam.org/article/ASENS_1896_3_13__41_0.pdf}{French translation by L. Laugel}. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, chapter~X. German text from \emph{Gesammelte Abhandlungen} I (1911), pp.~278--292.}
\URow{7}{7}{Allgemeine Lehrsätze über die convexen Polyeder}{General Theorems on Convex Polyhedra}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1897), pp.~198--219. \href{https://www.mathnet.ru/eng/rm8872}{Russian translation by D. A. Raikov (1936)}.}
\URow{8}{8}{Ein Kriterium für die algebraischen Zahlen}{A Criterion for Algebraic Numbers}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1899), pp.~64--88. English, with additions: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, chapter~IX, pp.~334--370.}
\URow{9}{9}{Zur Theorie der Einheiten in den algebraischen Zahlkörpern}{On the Theory of Units in Algebraic Number Fields}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1900), pp.~90--93}
\URow{10}{10}{Ueber die Annäherung an eine reelle Grösse durch rationale Zahlen}{On the Approximation of a Real Quantity by Rational Numbers}{\emph{Math.\ Ann.} 54 (1901), pp.~91--124}
\URow{11}{11}{Quelques nouveaux théorèmes sur l'approximation des quantités à l'aide de nombres rationnels}{Some New Theorems on the Approximation of Quantities by Rational Numbers}{\emph{Bull.\ Sci.\ Math.} (2) 25 (1901), pp.~72--76}
\URow{12}{12}{Ueber die Begriffe Länge, Oberfläche und Volumen}{On the Concepts of Length, Surface Area, and Volume}{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 9 (1901), pp.~115--121}
\URow{13}{13}{GÉOMÉTRIE. --- Sur les surfaces convexes fermées}{Geometry. --- On Closed Convex Surfaces}{\emph{C.\ R.\ Acad.\ Sci.\ Paris} 132 (1901), pp.~21--24}
\URow{14}{14}{Über periodische Approximationen algebraischer Zahlen}{On Periodic Approximations of Algebraic Numbers}{\emph{Acta Math.} 26 (1902), pp.~333--351}
\URow{15}{15}{Volumen und Oberfläche}{Volume and Surface Area}{\emph{Math.\ Ann.} 57 (1903), pp.~447--495}
\URow{16}{16}{Dichteste gitterförmige Lagerung kongruenter Körper}{Densest Lattice Packing of Congruent Bodies}{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1904), pp.~311--355}
\URow{17}{17}{Zur Geometrie der Zahlen}{On the Geometry of Numbers}{\emph{Verh.\ dritten Internat.\ Math.-Kongr.\ Heidelberg} 1904 (1905), pp.~164--173. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~32--34 and 451--452.}
\URow{18}{18}{Diskontinuitätsbereich für arithmetische Äquivalenz}{Domain of Discontinuity for Arithmetical Equivalence}{\emph{J.\ reine angew.\ Math.} 129 (1905), pp.~220--274}
\URow{19}{19}{Über die Körper konstanter Breite}{On Bodies of Constant Width}{\emph{Mat.\ Sbornik} 25 (3) (1905), pp.~505--508. \href{https://www.mathnet.ru/rus/sm6643}{Russian printing}. German text from \emph{Gesammelte Abhandlungen} II (1911), pp.~277--279.}
\URow{20}{20}{Theorie der konvexen Körper, insbesondere Begründung ihres Oberflächenbegriffs}{Theory of Convex Bodies, in Particular the Foundation of the Concept of Their Surface Area}{\emph{Gesammelte Abhandlungen II} (1911), pp.~131--229}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Minkowski-or-1,level=0]{AI-transcribed original text}
\selectlanguage{german}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Positive quadratische Formen (1891)}
\Source{\emph{J.\ reine angew.\ Math.} 107 (1891), pp.~278--297. English in part, with additions: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~296--322.}
\PaperTitle{\NFolio{MK08}{278}Ueber die positiven quadratischen Formen und über kettenbruchähnliche Algorithmen.}
\Center{(Von Herrn \emph{Hermann Minkowski} in Bonn.)}
Die wesentlich positiven quadratischen Formen verdienen und gestatten eine besondere Behandlung durch den Umstand, dass sie die einfachsten Formen sind, bei welchen durch den Werth der Form zugleich die Werthe sämmtlicher Veränderlichen begrenzt sind. Aus diesem Grunde erscheinen sie als ein naturgemässes Hülfsmittel für die Untersuchung von Reihen discreter Grössen, und in diesem Sinne sind sie namentlich von Herrn \emph{Hermite} zu wiederholten Malen mit bedeutendem Erfolge verwendet worden.

Wenn ihren Coefficienten auch ganz beliebige reelle Werthe, nicht durchaus rationale beigelegt werden, so stellen sie doch immer geeignete Formen für Zahlen vor, d. h. es hat einen Sinn, die Unbestimmten in ihnen auf die Reihe der ganzen Zahlen zu beschränken. Bei einer solchen Auffassung können diese Formen im Speciellen als der analytische Ausdruck gewisser einfacher geometrischer Gebilde gelten, der parallelepipedisch angeordneten regelmässigen Punktsysteme, und es müssen irgend zwei Formen als äquivalent betrachtet werden, welche aus einander durch lineare Substitutionen mit ganzzahligen Coefficienten und von einer Determinante \(\pm 1\) hervorgehen.

Nun entsteht die Aufgabe, eine Vereinigung äquivalenter Formen, eine Klasse, vollständig durch Invarianten zu charakterisiren. Erst für binäre Formen hat durch die Untersuchungen von Herrn \emph{Kronecker} diese Aufgabe insofern eine vollkommene Lösung gefunden, als hier in hinreichender Anzahl invariante Bildungen als explicite Functionen eines beliebigen Elements der Klasse und in einer Gestalt, welche die Invarianteneigenschaft unmittelbar in Evidenz treten lässt, gewonnen sind. Aehnliche Aufschlüsse \NFolio{MK08}{279}hinsichtlich der Formen mit höherer Variabelnzahl mögen aus den jüngsten Arbeiten dieses Forschers zu erwarten sein.

Indess ist die genannte Aufgabe einer Lösung noch in einem anderen Sinne fähig. Gelingt es, aus den unendlich vielen Formen einer Klasse durch bestimmte Bedingungen eine einzige auszusondern, so stellt eine solche sogenannte reducirte Form gewissermassen ebenfalls ein vollständiges Invariantensystem der Klasse vor, nur dass der Ausdruck dieses Systems von irgend einer gegebenen Form der Klasse aus jedesmal erst durch ein gewisses besonderes Verfahren (das dafür aber nur arithmetische Operationen in beschränkter Zahl erfordern darf) hergeleitet werden kann.

In solcher Art hat \emph{Lagrange}\Fn{\emph{Recherches d'Arithmétique.} Mém. de l'Acad. de Berlin. 1773. p. 265. (Oeuvres de L. T. III. p. 695.)} die Theorie der binären quadratischen Formen in Angriff genommen und zu einem glänzenden Abschlusse gebracht. Seine Resultate über die definiten Formen erhielten durch \emph{Legendre}\Fn{\emph{Théorie des Nombres,} \(3^{\text{me}}\) éd. T. I. § VIII.} eine Fassung, welche wohl auf ihre Verallgemeinerungsfähigkeit hinweisen konnte.

Aus der fünften Section der „Disquisitiones arithmeticae“ entnahm \emph{Seeber}\Fn{\emph{Untersuchungen über die Eigenschaften der positiven ternären quadratischen Formen.} Freiburg im Breisgau. 1831.} die Anregung zu einem Studium der analogen Fragen betreffs der ternären definiten Formen. Seine äusserst mühsame und nicht erfolglose Arbeit fand eine angemessene Würdigung in einer von \emph{Gauss}\Fn{Göttingische gelehrte Anzeigen, Jahrg. 1831. 2. S. 1065 (auch: dieses Journal Bd. 20. S. 312 und: Werke, Bd. II. S. 188).} herrührenden, höchst bemerkenswerthen Anzeige. Namentlich durch zweierlei ist diese Anzeige ausgezeichnet: einmal durch den Hinweis auf das von uns schon erwähnte geometrische Aequivalent einer Klasse von positiven quadratischen Formen, dann durch eine eigenthümliche Identität, mittels deren eine wichtige, von \emph{Seeber} nur durch Induction gefundene Grenze für die Coefficienten seiner reducirten Formen direct in Erscheinung tritt.

Die beschwerliche Methode und die verwickelten Beweise von \emph{Seeber} veranlassten \emph{Dirichlet}\Fn{\emph{Ueber die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen,} dieses Journal Bd. 40. 1850. S. 209.}, für den das nicht Einfache überall nur ein Zeichen des Unvollkommenen war, zu einer von Grund aus neuen Behandlung, bei welcher er besonders auch durch die von \emph{Gauss} nur mehr in ihren Umrissen \NFolio{MK08}{280}angedeutete geometrische Einkleidung eine ausserordentliche Durchsichtigkeit erzielte. Der grosse Fortschritt von \emph{Dirichlet} bestand darin, dass er nicht mit dem schwerfälligen rechnerischen Ausdrucke der Ungleichungen operirte, durch welche \emph{Seeber} reducirte Formen definirt hatte, sondern mit deren wohlerkannter innerer Bedeutung, welche darauf hinausging, die reducirte Form von gewissen in dem zugehörigen Punktsysteme vorkommenden kleinsten Entfernungen abhängig zu machen.

Dasselbe ebenso einfache, wie sachgemässe Princip, doch in rein arithmetischer Fassung, befolgte Herr \emph{Hermite}\Fn{Dieses Journal, Bd. 40. 1850. S. 261-315.} in seinen zahlentheoretischen Briefen an \emph{Jacobi,} welche in demselben Bande dieses Journals gedruckt sind, in dem die ausführlichere Darstellung \emph{Dirichlet}s nach einem bereits vorher im Monatsbericht der Akademie (Jahrg. 1848) gegebenen Auszuge erschien. Die Untersuchungen von Herrn \emph{Hermite} beziehen sich auf Formen mit beliebiger Variabelnzahl; sie beginnen mit der Aufstellung des Fundamentalsatzes der Reduction, wonach die kleinste, durch eine positive quadratische Form von \(n\) Variabeln mittelst ganzer Zahlen darstellbare, von Null verschiedene Grösse in ihrem dimensionslosen Verhältniss zur \(n\)ten Wurzel aus der Determinante der Form niemals einen gewissen, nur von der Zahl \(n\) abhängigen Betrag übersteigt; und sie stellen sich in ihrem Verlaufe als ein ununterbrochenes Zeugniss für die Fruchtbarkeit dieses Satzes in fast jedem Abschnitte der Zahlenlehre dar; es seien nur die Anwendungen auf Kettenbrüche, complexe Einheiten und approximative Auflösung von Gleichungen hervorgehoben.

Insbesondere ergiebt sich aus jenem Satze mit Leichtigkeit und noch auf mannigfache Weise die Endlichkeit der Klassenanzahl bei Beschränkung auf ganzzahlige Werthe der Coefficienten und einen festen ganzzahligen Werth der Determinante. Für diese specielle Folgerung musste offenbar bereits ein Verfahren genügen, um aus jeder Klasse überhaupt nur eine endliche Anzahl von Formen, nicht gerade eine einzige auszusondern. Eine werthvolle Ergänzung lieferte deshalb Herr \emph{Camille Jordan}\Fn{\emph{Mémoire sur l'équivalence des formes.} Journ. de l'École Polyt. T. XXIX. Cah. 48. 1880. p. 111.} durch den Nachweis, dass bei gewissen Festsetzungen wenigstens eine bloss von der Variabelnzahl abhängige Grenze für die Anzahl der im Maximum aus einer Klasse ausgesonderten Formen besteht, indem überhaupt die Substitutionen, \NFolio{MK08}{281}durch welche die ausgesonderten Formen in einander bei Aequivalenz oder in sich selbst übergehen könnten, von vornherein mit der Variabelnzahl und zwar in beschränkter Anzahl angewiesen erscheinen.

Neue Gesichtspunkte eröffneten \emph{Korkine} und \emph{Zolotareff}\Fn{Math. Annalen Bd. 6. 1873. S. 366 und Bd. 11. 1877. S. 242.}, indem sie jene besonderen Formen heranzogen und bis zur Variabelnzahl fünf vollständig bestimmten, für welche das in dem Fundamentalsatze von \emph{Hermite} genannte Verhältniss (des durch ganze Zahlen erreichbaren Minimum zur \(n\)ten Wurzel aus der Determinante) ein Maximum ist.

In dem vorliegenden Aufsatze versuche ich hauptsächlich, gewisse Lücken auszufüllen, welche sich in der Theorie der positiven quadratischen Formen gegenwärtig noch fühlbar machen. So geht bei den bisher eingeführten reducirten Formen mit höheren Variabelnanzahlen der den ursprünglichen binären reducirten Formen von \emph{Lagrange} innewohnende Charakter verloren, durch eine Reihe von linearen Ungleichungen in den Coefficienten definirt zu sein. Es erscheint mir aber theoretisch als eine Thatsache von ganz hervorragender Bedeutung, dass man im Stande ist, aus der \(\frac{1}{2}n(n+1)\)-fachen Mannigfaltigkeit, in welcher eine jede quadratische Form von \(n\) Variabeln durch einen Punkt, unter Zugrundelegung der Werthe der Coefficienten als Coordinaten, repräsentirt wird, aus dieser Mannigfaltigkeit mit Hülfe einer beschränkten Anzahl von lauter ebenen \((\frac{1}{2}n(n+1)-1)\)-fachen Mannigfaltigkeiten ein zusammenhängendes Gebiet abzugrenzen, in welchem --- die Grenzen sind nur theilweise miteinzurechnen --- jeder Punkt je eine Klasse von positiven Formen vertritt, und jede solche Klasse auch einmal und nur einmal vertreten ist.

Ein solches Gebiet wird durch die \((\frac{1}{2}n(n+1)-1)\)-fache Mannigfaltigkeit aller Formen von einer festen positiven, im Uebrigen beliebigen Determinante in zwei Theile geschieden, von denen der am Nullpunkt befindliche einen endlichen Inhalt hat. Der Ausdruck dieses Inhalts wird hier allgemein mitgetheilt. Es steht dieser Inhalt mit interessanten mittleren Werthen der Zahlentheorie im Zusammenhang.

Die Ueberführung irgend einer gegebenen Form in eine reducirte muss durch ausschliessliche Verwendung einer beschränkten Zahl a priori anzuweisender Operationen geleistet werden können, und die Ausgangsform darf jedesmal nur in Bezug auf Reihenfolge und Wiederholung der Operationen \NFolio{MK08}{282}massgebend sein; dieser berechtigten Forderung wird hier genügt werden.

Mit Hülfe einer auch auf Formen mit mehr als drei Veränderlichen übertragenen geometrischen Ausdrucksweise gelingt es, den Fundamentalsatz von \emph{Hermite} über das Minimum einer positiven quadratischen Form nicht allein als in gewissem Sinne evident hinzustellen, sondern auch die in diesem Satze und in Erweiterungen desselben benöthigten Grenzen den bisher angezeigten gegenüber beträchtlich zu verengern. Dadurch werden dann neue, folgenreiche Anwendungen dieses Satzes möglich.~---

\Head{\SecKey{1-s1}\HeadMark{1-h15}{1. Die Grundeigenschaft der wesentlich positiven quadratischen Formen}1.\NL Die Grundeigenschaft der wesentlich positiven quadratischen Formen.}
\emph{Eine wesentlich positive quadratische Form kann nur für eine endliche Anzahl von ganzzahligen Werthsystemen ihrer Veränderlichen Werthe annehmen, die eine gegebene Grösse nicht überschreiten.}

Denn eine solche Form \(f\) mit \(n\) Variabeln \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ist bekanntlich immer als Summe der Quadrate von \(n\) unabhängigen reellen Linearformen ihrer Variabeln darstellbar:
\[\begin{gathered} f=\xi_1^2+\xi_2^2+\cdots+\xi_n^2, \\ \xi_a=\pi_{a1}x_1+\pi_{a2}x_2+\cdots+\pi_{an}x_n,\quad |\pi_{ab}|\gtrless 0\quad (a,b=1,2,\ldots n). \end{gathered}\tag{\(1^{a}\).}\]
Eine Ungleichung \(f\leqq G\) mit positivem \(G\) hat nun für jede der Linearformen \(\text{abs. }\xi_a\leqq\sqrt{G}\) zur Folge. Lautet die Auflösung dieser Formen nach ihren Variabeln:
\[x_b=\varphi_{1b}\xi_1+\varphi_{2b}\xi_2+\cdots+\varphi_{nb}\xi_n\quad (b=1,2,\ldots n),\tag{\(1^{b}\).}\]
so muss daher
\[\text{abs. }x_b\leqq\sqrt{G}(\text{abs. }\varphi_{1b}+\text{abs. }\varphi_{2b}+\cdots+\text{abs. }\varphi_{nb})\quad (b=1,2,\ldots n)\]
sein. Diesem Systeme von Ungleichungen können aber nur eine endliche Anzahl von ganzzahligen Systemen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) entsprechen. Natürlich brauchen diese dann nicht sämmtlich ein \(f(x_1,x_2,\ldots x_n)\leqq G\) zu ergeben.

\Head{\SecKey{1-s2}\HeadMark{1-h18}{2. Die geometrische Interpretation der wesentlich positiven quadratischen Formen}2.\NL Die geometrische Interpretation der wesentlich positiven quadratischen Formen.}
In einer ebenen \(n\)-fachen Mannigfaltigkeit mögen die Werthe der Linearformen \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) solche Coordinaten für einen veränderlichen \NFolio{MK08}{283}Punkt \(P\) abgeben, dass das Quadrat des von \(P\) ausgehenden Linearelements durch die Summe der Quadrate der Differentiale \(d\xi_1\), \(d\xi_2\), \(\ldots\) \(d\xi_n\) ausgedrückt erscheint. Der Nullpunkt der so vorausgesetzten rechtwinkligen Coordinaten heisse \(O\). Jedem Werthsysteme der Variabeln \(x_1\), \(x_2\), \(\ldots\) \(x_n\) entspricht gemäss (\(1^{a}\).) ein Werthsystem \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\), und kommt jetzt ein Punkt \(P\) zu; die Form \(f(x_1,x_2,\ldots x_n)\) stellt offenbar das Quadrat der Entfernung dieses Punktes \(P\) von dem festen Nullpunkte \(O\) dar.

Welche Punkte gehören nun den ganzzahligen Systemen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) an? Um diese Punkte zu finden, hat man zuvörderst diejenigen \(n\) Punkte \(P_1\), \(P_2\), \(\ldots\) \(P_n\) kenntlich zu machen, für welche jedesmal eine der \(n\) Grössen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) den Werth 1 und die anderen \(n-1\) den Werth Null haben. Liegen diese \(n\) Punkte vom Nullpunkte \(O\) beziehlich um die Strecken \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\) ab, so wird der Punkt, welcher einem willkürlich gewählten Systeme \(x_1\), \(x_2\), \(\ldots\) \(x_n\) angehört, gefunden, indem man vom Nullpunkte aus die Strecke
\[\mathfrak{p}_1x_1+\mathfrak{p}_2x_2+\cdots+\mathfrak{p}_nx_n\]
construirt, wobei die Additionen in geometrischem Sinne zu verstehen sind.

Hiernach würde man folgendermassen zu den sämmtlichen Punkten mit ganzzahligen Bestimmungsstücken \(x_1\), \(x_2\), \(\ldots\) \(x_n\) gelangen können: Man stelle in die am Punkte \(O\) von den dort ausgehenden \(n\) Strecken \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\) gebildete \(n\)-kantige Ecke --- das Vorhandensein einer solchen wirklichen Ecke ist die Folge der Unabhängigkeit der Gleichungen (\(1^{a}\).) --- ein mit diesen \(n\) Strecken als Kanten construirtes \(n\)-dimensionales Parallelepipedum. Von den \(2n\) \((n-1)\)-dimensionalen Begrenzungsebenen dieses Parallelepipedum wollen wir die \(n\) durch den Punkt \(O\) nicht hindurchgehenden in ihrer ganzen Ausdehnung, d. h. mit allen ihren Grenzlinien verschiedener Dimensionen, also im Besonderen mit allen übrigen Eckpunkten, als nicht mehr zu dem \emph{Bereiche} des Parallelepipedum gehörig betrachten; in ähnlichem Sinne wollen wir uns auch künftighin den Bereich jedes irgend einmal vorkommenden Parallelepipedum festgesetzt denken. An jede der \(2n\) Begrenzungsflächen dieses Grundparallelepipedum lege man gleichgerichtet ein vollkommen gleiches Parallelepipedum, an die noch freien Begrenzungsflächen dieser Parallelepipeda wieder ein gleiches, und dieses Verfahren denke man sich unbegrenzt fortgesetzt. Dann finden sich die gesuchten Punkte in den einzelnen Hauptecken dieser nach einander construirten Parallelepipeda.

Das vollständige System dieser Punkte mit ganzzahligen Bestimmungsstücken \NFolio{MK08}{284}\(x_1\), \(x_2\), \(\ldots\) \(x_n\) ist um jeden einzelnen seiner Punkte in gleicher Weise gelagert. Wir nennen es deshalb ein \emph{regelmässiges Punktsystem.} Wir werden ein solches System mitunter einfach mit dem Buchstaben \(\mathfrak{P}\) ohne weiteren Zusatz, oder wenn die Dimension des Systems kenntlich gemacht werden soll, mit \(\mathfrak{P}^{(n)}\) bezeichnen. Ein System \(\mathfrak{P}\) besetzt nach irgend einer Parallelverschiebung entweder vollständig neue Punkte oder tritt wieder ganz in die anfänglichen Lagen seiner Punkte ein.

Da die zu construirenden Parallelepipeda den ganzen vorausgesetzten \(n\)-dimensionalen Raum lückenlos erfüllen werden, und da sie überdies nach den Punkten des Systems zählbar, d. h. ihnen eindeutig zugeordnet sind --- nach unseren Festsetzungen über den Bereich dieser Parallelepipeda ist ein jeder Punkt des Raumes einem und nur einem der Parallepipeda\Sic{1} zuzutheilen ---, so wird innerhalb eines, überallhin gleichmässig ins Unendliche ausgedehnten Gebiets (man denke beispielsweise an einen \(n\)-dimensionalen Würfel mit unendlich grosser Kante) im Durchschnitt ein Punkt des Systems auf einen Raumtheil gleich dem Volumen des Grundparallelepipedum kommen. In der Maasszahl dieses Volumens erkennen wir hiernach eine für das Punktsystem an sich charakteristische und von der Wahl des Gerüsts, durch welches wir die Punkte verbunden haben, völlig unabhängige Constante; und den reciproken Werth dieser Maasszahl werden wir passend als die \emph{mittlere Dichtigkeit des Punktsystems} bezeichnen können.

Zu jedem Punktsysteme giebt es offenbar ein geometrisch ähnliches Punktsystem von der mittleren Dichtigkeit 1.

\Head{\SecKey{1-s3}\HeadMark{1-h25}{3. Erneuter Beweis der Grundeigenschaft}3.\NL Erneuter Beweis der Grundeigenschaft.}
Die in 1. bewiesene Grundeigenschaft der wesentlich positiven quadratischen Formen lässt sich nun auch leicht geometrisch einsehen.

Die gesammten Begrenzungsflächen der vorhin construirt gedachten Parallelepipeda sind enthalten in \(n\) verschiedenen Schaaren von lauter parallelen und äquidistanten \((n-1)\)-dimensionalen Ebenen, als deren Durchschnitte eben die Punkte unseres Systems sich ergeben. Die Distanzen in den einzelnen Schaaren werden durch die \(n\) Höhen des Grundparallelepipedum geliefert; die Längen dieser Höhen mögen \(h_1\), \(h_2\), \(\ldots\) \(h_n\) heissen.

In jeder einzelnen Schaar sind die Elemente nach einer bestimmten der \(n\) Zahlen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) zu numeriren. Im Nullpunkte \(O\) kreuzen sich \NFolio{MK08}{285}die Nullelemente aller Schaaren; in einem Punkte \(P\) mit ganzzahligen Bestimmungsstücken \(x_1\), \(x_2\), \(\ldots\) \(x_n\) das \(x_1\)te Element der ersten, das \(x_2\)te der zweiten, \(\ldots\) das \(x_n\)te der \(n\)ten Schaar. Nun kann der Abstand \(OP\) nicht kleiner sein als der senkrechte Abstand zweier durch \(O\) und \(P\) gehenden \((n-1)\)-dimensionalen Parallelebenen. Soll also der Abstand \(OP\) eine gegebene Länge \(\sqrt{G}\) nicht überschreiten, d. h. soll:
\[f(x_1,x_2,\ldots x_n)\leqq G\]
sein, so müssen um so mehr die Ungleichungen statthaben:
\[\EqKey{or-eq-28-3}h_a\text{abs. }x_a\leqq\sqrt{G}\quad (a=1,2,\ldots n),\tag{3.}\]
und diesen kann wieder nur eine beschränkte Anzahl von ganzen Zahlen genügen.

\Head{\SecKey{1-s4}\HeadMark{1-h29}{4. Positive quadratische Form und Parallelepipedum}4.\NL Positive quadratische Form und Parallelepipedum.}
Die mit Ausnahme des Falles \(n=1\) immer vorhandene Willkür in der Darstellung einer positiven quadratischen Form \(f\) als Summe von \(n\) Quadraten linearer Formen betrifft geometrisch nur die Neigung der Elementarparallelepipeda gegen die rechtwinkligen Coordinatenaxen, auf welchen die linearen Formen ihre Auslegung finden: es sind nämlich die Projectionen der Strecken \(\mathfrak{p}_b\) auf die Axen der \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) genau die Coefficienten \(\pi_{1b}\), \(\pi_{2b}\), \(\ldots\) \(\pi_{nb}\) der zugehörigen Variablen \(x_b\) in den linearen Formen \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\).

Die Figur des Elementarparallelepipedum, ohne Rücksicht auf ihre Stellung im vorausgesetzten \(n\)-dimensionalen Raume, aber mit Kennzeichnung ihrer Ursprungsecke und der Reihenfolge der Kanten an dieser Ecke, bestimmt eindeutig den Ausdruck der Form \(f\) in ihren Coefficienten. Soll dieser:
\[\EqKey{or-eq-31-4}f=\sum q_{ab}x_ax_b\quad \left(\begin{gathered} a,b=1,2,\ldots n \\ q_{ab}=q_{ba},\ a\gtrless b \end{gathered}\right)\tag{4.}\]
lauten, so bedeutet jedesmal ein Coefficient \(q_{aa}\) mit gleichen Indices das Quadrat der Länge der Strecke \(\mathfrak{p}_a\), und ein Coefficient \(q_{ab}\) mit verschiedenen Indices das Product aus den Längen der Strecken \(\mathfrak{p}_a\) und \(\mathfrak{p}_b\) und dem Cosinus des Neigungswinkels dieser Strecken. Ferner bedeuten: 1) die Determinante der Form, \(|q_{ab}|=\Delta\), das Quadrat des Inhalts des Parallelepipedum, 2) die symmetrischen Unterdeterminanten \(\frac{\partial\Delta}{\partial q_{aa}}\) die Quadrate der Inhalte seiner \NFolio{MK08}{286}paarweise einander gleichen Begrenzungsebenen, so dass für die \(n\) Höhen des Parallelepipedum die Ausdrücke resultiren:
\[h_a=\sqrt{\frac{\Delta}{\frac{\partial\Delta}{\partial q_{aa}}}}\quad (a=1,2,\ldots n).\]
Alle diese Beziehungen sind am einfachsten durch ein Zurückgehen auf das rechtwinklige Coordinatensystem der \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) einzusehen, werden übrigens sofort noch klarer hervortreten.

Umgekehrt gehören dagegen zur gegebenen wesentlich positiven Form \(f\) \Go{or-eq-31-4}{(4.)} in dem gleichen Raume von \(n\) Dimensionen immer zwei verschiedene Arten von \(n\)-kantigen begrenzten Ecken, und dementsprechende Parallelepipeda. Denn zunächst haben wir jedenfalls in 2. eine solche Art gefunden, und zwar auf Grund irgend einer Darstellung von \(f\) als Summe der Quadrate von \(n\) linearen Formen. Um das dabei angewandte Verfahren beschreiben zu können, ohne auf die Bedeutung der \(\xi\)-Coordinaten wieder eingehen zu müssen, wollen wir uns auf den positiven Seiten der rechtwinkligen Coordinatenaxen der \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) die \(n\) Punkte \(E_1\), \(E_2\), \(\ldots\) \(E_n\) markirt denken, welche in der Einheit der Entfernung von \(O\) abliegen, und die geometrischen Strecken nach diesen Punkten mit \(\mathfrak{e}_1\), \(\mathfrak{e}_2\), \(\ldots\) \(\mathfrak{e}_n\) bezeichnen. Dann entsteht die erste, zur Form \(f\) gehörige Ecke \(O(P_1P_2\ldots P_n)\) aus 2. einfach, indem in \(O\) die Strecken:
\[\mathfrak{p}_b=\pi_{1b}\mathfrak{e}_1+\pi_{2b}\mathfrak{e}_2+\cdots+\pi_{nb}\mathfrak{e}_n\quad (b=1,2,\ldots n)\tag{\(4^{a}\).}\]
angefügt werden. Der günstige Erfolg dieser Operation lässt sich am besten mit Hülfe einer von \emph{Grassmann} eingeführten Symbolik übersehen: Das Product aus den Längen zweier Strecken \(\mathfrak{l}\) und \(\mathfrak{m}\) und dem Cosinus ihres Neigungswinkels mag das \emph{innere Product} dieser Strecken heissen und \(\mathfrak{l}|\mathfrak{m}\) geschrieben werden. Offenbar gilt für diese Art von Multiplication neben den Regeln \(\mathfrak{e}_a|\mathfrak{e}_a=1\), \(\mathfrak{e}_a|\mathfrak{e}_b=0\) \((a\gtrless b)\) das distributive Gesetz, und daraus geht sofort \(\mathfrak{p}_a|\mathfrak{p}_b=q_{ab}\) hervor. Andererseits aber folgt allein aus den Beziehungen \(\mathfrak{p}_a|\mathfrak{p}_b=q_{ab}\), sowie man mit Hülfe der aus (\(1^{b}\).) entnommenen Coefficienten \(n\) Strecken:
\[\mathfrak{e}_a=\varphi_{a1}\mathfrak{p}_1+\varphi_{a2}\mathfrak{p}_2+\cdots+\varphi_{an}\mathfrak{p}_n\quad (a=1,2,\ldots n)\tag{\(4^{b}\).}\]
bildet, mit Nothwendigkeit: \(\mathfrak{e}_a|\mathfrak{e}_a=1\), \(\mathfrak{e}_a|\mathfrak{e}_b=0(a\gtrless b)\), und also jedesmal eine rechtwinklige Ecke mit \(n\) Kanten gleich der Längeneinheit.

\NFolio{MK08}{287}Von solchen rechtwinkligen Ecken giebt es nun in einem Raume von \(n\) Dimensionen (genau so wie im speciellen Falle \(n=3\)) immer zwei Arten, die innerhalb dieses Raumes nicht in allen ihren entsprechenden Kanten zugleich zur Deckung zu bringen sind. Eine Art können wir als durch die Ecke \(O(E_1E_2\ldots E_n)\) der Coordinatenaxen definirt betrachten. Dann entsteht die zweite Art durch Spiegelung dieser Ecke an irgend einer \((n-1)\)-dimensionalen Ebene, und durch die nämliche Spiegelung muss aus der zuerst gefundenen Ecke \(O(P_1P_2\ldots P_n)\) eine zweite zu \(f\) gehörige Ecke hervorgehen. Der Spiegelung an einer Ebene:
\[\varphi_1\xi_1+\varphi_2\xi_2+\cdots+\varphi_n\xi_n=0\]
entspricht die Umwandlung der Coefficienten \(\pi_{ab}\) in:
\[\pi_{ab}-2\left(\frac{\pi_{1b}\varphi_1+\pi_{2b}\varphi_2+\cdots+\pi_{nb}\varphi_n}{\varphi_1^2+\varphi_2^2+\cdots+\varphi_n^2}\right)\varphi_a\quad (a,b=1,2,\ldots n).\]
Man überzeugt sich leicht, dass dabei die Quadratsumme der linearen Formen \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) den Ausdruck \(f\) ungeändert beibehält, die Determinante \(|\pi_{ab}|\) hingegen in den entgegengesetzten Werth übergeht, was eben das Zeichen dafür ist, dass in der That eine Ecke neuer Art gewonnen ist.

Ueberhaupt können wir nämlich in \(n\) Dimensionen zwei Arten von \(n\)-kantigen wirklichen Ecken unterscheiden, in diesem Sinne: \(n\)-kantige Ecken gleicher Art sind durch continuirliche Abänderungen, ohne dass sie aufhören, wirkliche Ecken zu bleiben, zum Zusammenfallen in allen ihren entsprechenden Kanten zu bringen; bei \(n\)-kantigen Ecken ungleicher Art ist solches nicht möglich. Dass \(n\) Strecken \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\) eine \emph{wirkliche} Ecke bilden, heisst soviel, wie dass sie auf ein Parallelepipedum von nichtverschwindendem \(n\)-dimensionalem Inhalte führen. Den fraglichen Inhalt können wir als eine Art von Product auffassen und \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n\) schreiben. Wir haben es alsdann mit der sogenannten \emph{äusseren Multiplication} von Strecken zu thun (es ist das wieder eine Bezeichnung von \emph{Grassmann}), für welche neben dem distributiven und dem associativen Gesetze offenbar die Regel gilt, dass das Product einer Strecke in sich selbst Null ist, woraus für zwei Strecken \(\mathfrak{l}\) und \(\mathfrak{m}\) durch Betrachtung von \((\mathfrak{l}+\mathfrak{m})(\mathfrak{l}+\mathfrak{m})\) sich \(\mathfrak{l}\mathfrak{m}=-\mathfrak{m}\mathfrak{l}\) ergiebt; und mit Hülfe dieser Regeln folgt aus (\(4^{a}\).): \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n=|\pi_{ab}|\mathfrak{e}_1\mathfrak{e}_2\ldots\mathfrak{e}_n\). Das Nichtverschwinden der Determinante \(|\pi_{ab}|\) ist hiernach für die Bildung einer wirklichen Ecke charakteristisch, und nach dem Vorzeichen dieser Determinante richtet sich dann, wie man leicht einsieht, die Art der Ecke.

\NFolio{MK08}{288}In dem aus einer Ecke \((\mathfrak{p}_1,\mathfrak{p}_2,\ldots\mathfrak{p}_n)\) folgenden Parallelepipedum befindet sich der betreffenden Ecke diametral gegenüber eine Ecke mit den Kanten \(-\mathfrak{p}_1\), \(-\mathfrak{p}_2\), \(\ldots\) \(-\mathfrak{p}_n\); diese zweite Ecke gehört offenbar zu derselben quadratischen Form, ergiebt aber bei ungeradem \(n\) ein entgegengesetztes Kantenproduct. Bei ungeradem \(n\) sind demnach die Parallelepipeda, welche aus zwei zusammengehörigen Ecken ungleicher Art entstehen, im Wesentlichen identisch, sie erscheinen nur verschieden aufgefasst, während bei geradem \(n\) eine Deckung solcher zweier Parallelepipeda in der Regel erst innerhalb eines dimensionsreicheren Raumes zu erzielen sein wird.~---

Da die quadratische Form \(f\) als Ausdruck eines parallelepipedisch geordneten, regelmässigen Punktsystems in einem gegebenen Raume, wie wir sehen, eine Zweideutigkeit bestehen lässt, so erscheint es vielleicht angebrachter, als solchen Ausdruck die \emph{lineare} Form:
\[\mathfrak{p}_1x_1+\mathfrak{p}_2x_2+\cdots+\mathfrak{p}_nx_n=\mathfrak{p}\]
zu nehmen. In dieser sind die Coefficienten allerdings nicht reine Zahlen, sie bedeuten vielmehr Strecken, bestimmt in Richtung und Länge; aber durch ausschliessliche Betrachtung dieser Strecken sind keine weiteren Zahlgrössen zu entnehmen, als eben die Coefficienten von \(f\). Das Volumen \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n\) setzen wir immer als von Null verschieden voraus. Nach der vorhin erklärten Ausdrucksweise würde \(f\) als das innere Product dieser linearen Form \(\mathfrak{p}\) in sich selbst, als ihr inneres Quadrat, zu bezeichnen sein.

\Head{\SecKey{1-s5}\HeadMark{1-h37}{5. Anschauliche Auslegung des Aequivalenzbegriffs}5.\NL Anschauliche Auslegung des Aequivalenzbegriffs.}
Ist ein, auf irgend eine Weise in parallelepipedischer Anordnung gegebenes regelmässiges Punktsystem \(\mathfrak{P}^{(n)}\) noch weiterer solcher Anordnungen fähig?

Bei jeder solchen Anordnung müsste jeder Punkt des Systems als Ausgangspunkt einer, in \(n\) anderen Punkten des Systems endenden Ecke eines jedesmal gleichen Parallelepipedum erscheinen, in dessen Bereich --- wenn die dem Punkte nicht anliegenden Begrenzungsflächen immer vollständig ausgeschlossen werden --- kein weiterer Punkt des Systems fallen dürfte. Verbinden wir also zunächst einen beliebigen Punkt \(O\) des Systems mit \(n\) beliebigen anderen Punkten des Systems, die nur nicht sämmtlich mit \(O\) zusammen \NFolio{MK08}{289}bereits in einer \((n-1)\)-dimensionalen Ebene liegen sollen. Die Strecken von \(O\) nach diesen \(n\) Punkten mögen \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\ldots\) \(\mathfrak{q}_n\) heissen. Da diese Strecken lauter Punkte des Systems verbinden, so werden sie mit den für die gegebene Anordnung charakteristischen Strecken \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\) durch irgend welche Relationen:
\[\mathfrak{q}_b=s_{1b}\mathfrak{p}_1+s_{2b}\mathfrak{p}_2+\cdots+s_{nb}\mathfrak{p}_n\quad (b=1,2,\ldots n)\]
mit lauter ganzzahligen Coefficienten \(s_{ab}\) verbunden sein, die nur ein nichtverschwindendes Volumen \(\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_n\) (d. i. eine nichtverschwindende Determinante \(|s_{ab}|\)) zu ergeben haben; und deshalb wird dann weiter auch jede beliebige, von \(O\) aus construirte Strecke \(\mathfrak{q}_1y_1+\mathfrak{q}_2y_2+\cdots+\mathfrak{q}_ny_n=\mathfrak{q}\) mit ganzzahligen Bestimmungsstücken \(y_1\), \(y_2\), \(\ldots\) \(y_n\) auf einen Punkt des Systems auslaufen müssen.

Ein von \(O\) aus, der eben genannten linearen Form \(\mathfrak{q}\) gemäss, in parallelepipedischer Anordnung aufgebautes Punktsystem \(\mathfrak{Q}\) wird also ganz in dem vorausgesetzten Punktsysteme \(\mathfrak{P}\) enthalten sein. Dieses System \(\mathfrak{Q}\) wird mit \(\mathfrak{P}\) zusammenfallen, also eine neue parallelepipedische Anordnung von \(\mathfrak{P}\) darbieten, wenn die Parallelepipeda von \(\mathfrak{Q}\) in ihren Bereichen --- dieselben in dem früher festgesetzten Sinne genommen --- ausser ihrer jedesmaligen Hauptecke keine weiteren Punkte von \(\mathfrak{P}\) enthalten. Jedenfalls enthält nun jedes dieser Parallelepipeda gleichviele Punkte aus \(\mathfrak{P}\), sagen wir \(s\), und an lauter entsprechenden Stellen, da die Parallelverschiebungen, durch welche \(\mathfrak{Q}\) mit sich selbst zur Deckung kommt, ja nichts weiter als ein Theil der Deckbewegungen von \(\mathfrak{P}\) sind. In 2. sahen wir, dass innerhalb eines unendlich grossen \(n\)-dimensionalen Würfels aus dem Punktsysteme \(\mathfrak{P}\) im Durchschnitt ein Punkt auf einen Raumtheil gleich dem Volumen \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n\) kommt, und nun sollen offenbar \(s\) solcher Punkte im Durchschnitt auf einen Raumtheil gleich dem Volumen \(\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_n=|s_{ab}|\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n\) kommen. Mithin kann die Zahl \(s\) nur den absoluten Werth der Determinante \(|s_{ab}|\) vorstellen, und die Bedingung für eine neue parallelepipedische Anordnung des Punktsystems \(\mathfrak{P}\) lautet: \(|s_{ab}|=\pm 1\). Es ist geometrisch evident, dass bei Erfüllung dieser Bedingung umgekehrt auch \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\) als lineare Functionen von \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\ldots\) \(\mathfrak{q}_n\) lauter ganzzahlige Coefficienten werden aufweisen müssen.

Die Form \(\mathfrak{q}\) geht aus der Form \(\mathfrak{p}=\mathfrak{p}_1x_1+\mathfrak{p}_2x_2+\cdots+\mathfrak{p}_nx_n\) vermittelst der Substitution:
\[x_a=s_{a1}y_1+s_{a2}y_2+\cdots+s_{an}y_n\quad (a=1,2,\ldots n)\]
hervor, und es ist klar, dass durch dieselbe Substitution aus der quadratischen \NFolio{MK08}{290}Form \(\mathfrak{p}|\mathfrak{p}=f\) eine quadratische Form \(g\) entsteht, welche als das innere Quadrat von \(\mathfrak{q}\) erscheinen wird. Die Eigenschaften der zugehörigen Punktsysteme machen es verständlich, dass man die, durch eine solche lineare Substitution mit ganzzahligen Coefficienten aus einer Form \(f\) hervorgehende Form \(g\) als \emph{enthalten} in der Form \(f\) bezeichnet, ebenso, dass man sie der Form \(f\) \emph{äquivalent} nennt, wenn die Determinante \(|s_{ab}|=\pm 1\) ist. Man spricht von eigentlicher oder uneigentlicher Aequivalenz, je nachdem \(|s_{ab}|=1\) oder \(=-1\) ist, je nachdem also die für \(f\) und \(g\) übereinstimmenden Punktsysteme aus Ecken gleicher oder ungleicher Art herzuleiten sind. Da bei ungeradem \(n\) vermöge der Substitution \(x_1=-y_1\), \(x_2=-y_2\), \(\ldots\) \(x_n=-y_n\) jede Form sich selbst auch uneigentlich äquivalent ist, so hat diese letztere Unterscheidung nur bei geradem \(n\) einen Werth; natürlich können auch hier unter Umständen Formen einander eigentlich und uneigentlich äquivalent zu gleicher Zeit sein.

Eine \emph{Klasse} von äquivalenten Formen entspricht nun dem Inbegriff aller möglichen parallelepipedischen Anordnungen eines Punktsystems \(\mathfrak{P}\).

\Head{\SecKey{1-s6}\HeadMark{1-h43}{6. Von dem Minimum einer wesentlich positiven quadratischen Form}6.\NL Von dem Minimum einer wesentlich positiven quadratischen Form.}
In einem parallelepipedisch geordneten, regelmässigen Punktsysteme \(\mathfrak{P}^{(n)}\) denken wir uns um irgend einen Punkt \(O\) des Systems als Centrum zwei \(n\)-dimensionale Kugeln construirt; der Radius der einen sei die kleinste der Höhen des Elementarparallelepipedum, der Radius der anderen die kleinste der Längen seiner Kanten. Nach \Go{or-eq-28-3}{(3.)} kann in das Innere der ersten Kugel ausser \(O\) kein weiterer Punkt des Systems fallen; dagegen liegen gewiss zwei solcher Punkte an den Enden eines bestimmten Durchmessers der zweiten, mithin jedenfalls nicht kleineren Kugel. Nach 1. oder 3. können wir alle Punkte bestimmen, welche in der Schicht zwischen den beiden Kugeln, die Begrenzungen mit eingerechnet, sich vorfinden; ihre Anzahl ist nach den dortigen Sätzen eine beschränkte. Unter diesen Punkten werden dann ein oder vielleicht mehrere Paare vorhanden sein, welche dem Punkte \(O\) am nächsten liegen. Die Entfernung dieser nächstgelegenen Punkte von \(O\) bezeichnen wir mit \(\sqrt{M}\); wegen der Regelmässigkeit des Punktsystems ist dieses dann überhaupt die kleinste Entfernung zweier Punkte, welche im Systeme vorkommt. Zugleich ist \(M\) die kleinste, von Null verschiedene Grösse, welche durch die, zur gegebenen Anordnung des Systems gehörige quadratische Form \(f\) mittelst ganzer Zahlen darstellbar \NFolio{MK08}{291}ist; wir nennen \(M\) das \emph{Minimum} dieser Form \(f\). Fast evident erscheint nun die folgende wichtige Eigenschaft:

\emph{Die kleinste Entfernung zweier Punkte in einem regelmässigen Punktsysteme kann nicht einen gewissen, durch die mittlere Dichtigkeit des Systems bestimmten Betrag übersteigen.}

Denn denken wir uns um jeden Punkt des Systems einen \(n\)-dimensionalen Würfel von der Kante \(\frac{1}{\sqrt{n}}\sqrt{M}\) abgegrenzt, indem wir jedesmal den Punkt als Mittelpunkt des Würfels nehmen, --- wir können uns etwa alle diese Würfel parallel orientirt vorstellen ---, so sind die vom Mittelpunkte am weitesten abliegenden Punkte eines solchen Würfels jedesmal seine Eckpunkte, und die Entfernung dieser vom Mittelpunkte beträgt das \(\frac{1}{2}\sqrt{n}\)-fache der Kante, also hier \(\frac{1}{2}\sqrt{M}\). Wegen der Bedeutung der Länge \(\sqrt{M}\) können daher diese Würfel sich niemals durchdringen, sie können höchstens unter Umständen in ihren Eckpunkten zusammentreffen, müssen im Uebrigen aber ausserhalb ihrer Seitenflächen noch einen freien Raum zwischen sich lassen. Ziehen wir diesen freien Raum in Betracht, so kommt also in einem, überallhin gleichmässig ins Unendliche ausgedehnten Raume auf einen Raumtheil gleich dem Volumen eines der Würfel im Durchschnitt weniger als ein Punkt des Systems. Dieses Volumen muss also nach den Betrachtungen in 2. kleiner sein als das Volumen des Elementarparallelepipedum, d. h. wir haben:
\[\left(\frac{1}{\sqrt{n}}\sqrt{M}\right)^{n}<\sqrt{\Delta},\]
oder:
\[M<n\sqrt[n]{\Delta},\tag{\(6^{a}\).}\]
womit unsere Behauptung erwiesen ist. In dem sehr einfachen Falle \(n=1\), den wir hier stillschweigend übergangen haben, müsste in diesen Formeln offenbar das Gleichheitszeichen statt \(<\) genommen werden.

Wir haben so den folgenreichen Satz von Herrn \emph{Hermite} über das Minimum einer positiven quadratischen Form in das rechte Licht gesetzt und zugleich in \(n\sqrt[n]{\Delta}\) eine sehr viel engere Grenze für dieses Minimum gefunden, als sie, die kleinsten Zahlen \(n\) ausgenommen, bisher bekannt ist (s. unten 10.). Wir können aber sofort auch diese Grenze noch einschränken. Construiren wir nämlich um jeden Punkt des Systems als Mittelpunkt \NFolio{MK08}{292}eine \(n\)-dimensionale Kugel mit dem Radius \(\frac{1}{2}\sqrt{M}\), so müssen auch diese, den vorhin construirten Würfeln umschriebenen Kugeln sich gegenseitig vollständig ausschliessen und zwischen sich noch einen freien Raum lassen, und es muss also auch das Volumen einer solchen Kugel kleiner sein als das Volumen des Elementarparallelepipedum. Nun beträgt das Volumen einer \(n\)-dimensionalen Kugel vom Radius 1 bekanntlich:
\[\frac{\{\Gamma(\frac{1}{2})\}^{n}}{\Gamma\left(1+\frac{n}{2}\right)},\]
d. i. je nachdem \(n\) gerade oder ungerade ist:
\[\frac{\pi^{\frac{n}{2}}}{1.2.3\cdots\frac{n}{2}}\text{ oder }\frac{2^{\frac{n+1}{2}}\pi^{\frac{n-1}{2}}}{1.3.5\ldots n};\]
also finden wir:
\[\frac{\{\Gamma(\frac{1}{2})\}^{n}}{\Gamma\left(1+\frac{n}{2}\right)}(\frac{1}{2}\sqrt{M})^{n}<\sqrt{\Delta}.\tag{\(6^{b}\).}\]
Durch Benutzung des asymptotischen Ausdrucks der \(\Gamma\)-Function folgt daraus leicht:
\[M<\frac{2n}{\pi e}\sqrt[n]{n\pi e^{\frac{1}{3n}}}\sqrt[n]{\Delta},\]
sodass diese zweite Grenze für das Minimum bei grossen Werthen von \(n\) ungefähr das \(\frac{2}{\pi e}=0,234\ldots\)fache der früher gefundenen ausmacht. Später werden wir noch engere Grenzen für das Minimum kennen lernen.

\Head{\SecKey{1-s7}\HeadMark{1-h48}{7. Anwendung auf die Theorie der algebraischen Zahlen}7.\NL Anwendung auf die Theorie der algebraischen Zahlen.}
Eine der ersten Anwendungen, welche Herr \emph{Hermite} von der Existenz einer Grenze für das Minimum positiver quadratischer Formen gemacht hat, betraf die Theorie der algebraischen Zahlen. Die grossen Fortschritte, welche auf diesem Gebiete seitdem erzielt sind, und andererseits die im Vorhergehenden gefundene natürlichere Grenze für das Minimum ermöglichen es uns, diese Anwendung wesentlich zu vertiefen und sie zugleich in vollkommenerer Form zur Darstellung zu bringen.

\NFolio{MK08}{293}Es sei \(\theta\) eine Wurzel einer irreductiblen ganzzahligen Gleichung von einem Grade \(n\), welcher grösser als Eins sei; und es bedeute \(\mathfrak{o}\) das System aller ganzen algebraischen Zahlen, welche unter den rationalen Functionen von \(\theta\) mit ganzzahligen Coefficienten überhaupt zu finden sind. Es sei ferner \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) irgend eine Reihe von \(n\) Zahlen aus \(\mathfrak{o}\), für welche das Quadrat der Determinante
\[|\omega_k^{(h)}|\quad (h,k=1,2,\ldots n)\]
aus den \(n\) conjugirten Reihen von Null verschieden und dazu dem absoluten Betrage nach möglichst klein ausfalle, und der dabei eintretende Werth dieses Quadrats, die sogenannte \emph{Discriminante} von \(\mathfrak{o}\), heisse \(D\). Das System \(\mathfrak{o}\) stimmt dann genau überein mit den Werthen der Form
\[\omega_1x_1+\omega_2x_2+\cdots+\omega_nx_n=\omega\]
für alle möglichen ganzen Zahlen \(x_1\), \(x_2\), \(\ldots\) \(x_n\), und diese Werthe sind unter einander alle verschieden\Fn{\emph{Kronecker,} Grundzüge einer arithmetischen Theorie der algebraischen Grössen. Festschrift zu Herrn \emph{Kummer}s Doctorjubiläum. Dieses Journal Bd. 92. S. 99. --- \emph{Dedekind,} Allgemeine Zahlentheorie (Suppl. XI zu den Vorlesungen über Zahlentheorie von \emph{Dirichlet,} III. Aufl.). --- Für unsern speciellen Zweck liegen die \emph{Dedekind}schen Begriffsbestimmungen besonders günstig; auf das soeben genannte Werk beziehen sich im Folgenden die Citate mit dem Buchstaben \emph{D.}}. Wenden wir dieselben Zeichen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) für die Unbestimmten einer beliebigen, wesentlich positiven Form \(f\) mit entsprechender Zahl \(n\) an, so kann daher ein, dieser Form \(f\) gemäss parallelepipedisch aufgebautes regelmässiges Punktsystem \(\mathfrak{O}\) gewissermassen als Träger des gesammten Zahlensystems \(\mathfrak{o}\) betrachtet werden; wir haben nur festzusetzen, welcher Punkt der Zahl \(\omega=0\) entsprechen soll.

Unter einem \emph{Ideal} des Gebietes \(\mathfrak{o}\) versteht man nach Herrn \emph{Dedekind} jedes in \(\mathfrak{o}\) enthaltene und nicht aus der Zahl Null allein bestehende Zahlensystem \(\mathfrak{a}\), dessen Inhalt keine Bereicherung erfahren könnte, weder wenn man Summen und Differenzen aus seinen Zahlen, noch wenn man Producte aus seinen Zahlen in Zahlen aus \(\mathfrak{o}\) hinzunehmen wollte (\emph{D.} § 168). Als Träger eines Ideals \(\mathfrak{a}\) erscheint ein, im Punktsysteme \(\mathfrak{O}\) im Sinne von 5. enthaltenes, ebenfalls parallelepipedischer Anordnungen fähiges, regelmässiges \(n\)-dimensionales Punktsystem \(\mathfrak{A}\); der Quotient aus der mittleren Dichtigkeit des Punktsystems \(\mathfrak{O}\) und der mittleren Dichtigkeit dieses darin enthaltenen Punktsystems \(\mathfrak{A}\) heisst die \emph{Norm} des Ideals \(\mathfrak{a}\), in Zeichen: \(\operatorname{Nm}(\mathfrak{a})\). Es giebt immer nur eine beschränkte Anzahl von Idealen, welche dieselbe \NFolio{MK08}{294}Norm haben. Das System \(\mathfrak{o}\), selbst ein Ideal, ist offenbar das einzige von der Norm 1. Die Gesammtheit aller Zahlen in \(\mathfrak{o}\), welche durch eine bestimmte, von Null verschiedene Zahl \(\eta\) aus \(\mathfrak{o}\) theilbar sind, constituirt ein sogenanntes \emph{Hauptideal} \(\mathfrak{o}\eta\); die Norm eines solchen ist der absolute Werth der Norm von \(\eta\), d. i. des Products der \(n\) conjugirten Zahlen \(\eta'\), \(\eta''\), \(\ldots\) \(\eta^{(n)}\), welche zu den einzelnen \(n\) Wurzeln der irreductiblen Ausgangsgleichung in derselben Beziehung stehen wie die Zahl \(\eta\) zu der Wurzel \(\theta\) dieser Gleichung.

Unter dem \emph{Producte} \(\mathfrak{a}\mathfrak{b}\) zweier Ideale \(\mathfrak{a}\) und \(\mathfrak{b}\) versteht man den Inbegriff aller Zahlen, welche sich als ein Product aus einer Zahl in \(\mathfrak{a}\) und einer Zahl in \(\mathfrak{b}\) oder als Summe mehrerer solcher Producte darstellen lassen; das Product \(\mathfrak{a}\mathfrak{b}\) ist wieder ein Ideal und seine Norm das Product der Normen von \(\mathfrak{a}\) und von \(\mathfrak{b}\) (\emph{D.} § 170). Beziehungen zwischen Producten aus Idealen lassen ganz analoge Folgerungen zu wie Beziehungen zwischen Producten aus rationalen ganzen Zahlen; das Ideal \(\mathfrak{o}\) spielt dabei die Rolle der Zahl 1.

Zu jeder, von Null verschiedenen Zahl \(\mu\) eines Ideals \(\mathfrak{a}\) giebt es ein bestimmtes Ideal \(\mathfrak{m}\), welches die Gleichung \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{m}\) befriedigt und also die Fähigkeit besitzt, durch sein Hinzutreten als Factor das Ideal \(\mathfrak{a}\) in ein Hauptideal zu verwandeln (\emph{D.} § 175). Die Ideale werden nach den Multiplicatoren classificirt, welche geeignet sind, sie in Hauptideale zu verwandeln und über diese Multiplicatoren wollen wir nun einen wichtigen Satz ableiten. Zu dem Ende legen wir jedoch eine quadratische Form \(f\) von besonderer Beschaffenheit zu Grunde, nämlich wir setzen:
\[f=\sum_{h}\lambda_h(\text{abs. }\omega_1^{(h)}x_1+\omega_2^{(h)}x_2+\cdots+\omega_n^{(h)}x_n)^{2}\quad (h=1,2,\ldots n);\]
die linearen Formen in diesem Ausdrucke sollen die \(n\) mit der Form \(\omega\) conjugirten Formen vorstellen; unter \((\text{abs.})^{2}\) soll das Quadrat des absoluten Betrags einer solchen Form verstanden werden, die Variabeln als reelle Grössen gedacht; ferner sollen die \(\lambda_h\) beliebige positive Constanten bedeuten. Ein solches \(f\) ist eine wesentlich positive quadratische Form, und die Determinante dieser Form hat den Ausdruck \(\prod\limits_{h}\lambda_h\text{ abs. }D\), unter \(\text{abs. }D\) den absoluten Werth der Discriminante \(D\) verstanden. Die mittlere Dichtigkeit in dem, zu einem Ideal \(\mathfrak{a}\) gehörigen Punktsysteme \(\mathfrak{A}\) wird demnach
\[1:\operatorname{Nm}(\mathfrak{a})\sqrt{\prod_{h}\lambda_h\text{ abs. }D}\] \NFolio{MK08}{295}betragen. Fassen wir nun in dem Punktsysteme \(\mathfrak{A}\) einen Punkt in's Auge, welcher möglichst nahe dem Nullpunkte liegt, und benutzen wir die in (\(6^{a}\).) gegebene Grenze für die kleinste Entfernung zweier Punkte in einem regelmässigen Punktsysteme, so können wir aus dem Orte dieses Punkts \(n\) Zahlen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) erschliessen, für welche
\[\omega_1x_1+\omega_2x_2+\cdots+\omega_nx_n=\mu\]
eine Zahl in \(\mathfrak{a}\) ist, und zugleich erweist sich für diese Zahlen der Ausdruck
\[\sum_{h}\lambda_h(\text{abs. }\mu^{(h)})^{2}<n\sqrt[n]{\prod_{h}\lambda_h(\operatorname{Nm}\mathfrak{a})^{2}\text{ abs. }D}\quad (h=1,2,\ldots n).\]
Ein besonderer Nachdruck ist aus einem bald ersichtlichen Grunde darauf zu legen, dass hier das Zeichen \(<\) und nicht etwa \(\leqq\) sich einfindet. Benutzen wir nun, dass eine Summe von \(n\) positiven Grössen niemals kleiner ist als das \(n\)-fache der \(n\)ten Wurzel aus dem Producte der \(n\) Grössen, und setzen wir zugleich \((\operatorname{Nm}\mu)^{2}\) für \(\prod\limits_{h}(\text{abs. }\mu^{(h)})^{2}\), so können wir aus der vorstehenden Ungleichung die weitere entnehmen:
\[n\sqrt[n]{\prod_{h}\lambda_h(\operatorname{Nm}\mu)^{2}}<n\sqrt[n]{\prod_{h}\lambda_h(\operatorname{Nm}\mathfrak{a})^{2}\text{ abs. }D}\quad (h=1,2,\ldots n).\]
Ist \(\mathfrak{m}\) das Ideal, welches die Gleichung \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{m}\) befriedigt, so haben wir \(\operatorname{Nm}(\mathfrak{a})\operatorname{Nm}(\mathfrak{m})=\pm\operatorname{Nm}(\mu)\), und wir finden demnach:
\[\operatorname{Nm}(\mathfrak{m})<\sqrt{\text{abs. }D}.\]
\emph{Zu jedem Ideal giebt es behufs Herstellung eines Hauptideals mindestens einen Multiplicator, bei welchem die Norm weniger beträgt als die Wurzel aus dem absoluten Werthe der Discriminante.}

Als eine specielle Folgerung geht daraus der bekannte Satz hervor, dass eine endliche Anzahl von Multiplicatoren ausreichend ist, um alle Ideale in Hauptideale zu verwandeln\Fn{Dieser Satz ist auf Herrn \emph{Kronecker} zurückzuführen. Vgl. die Bemerkungen auf S. 64 der Festschrift zu Herrn \emph{Kummer}s Doctorjubiläum, dieses Journal Bd. 92.}. Eine andere, sehr bemerkenswerthe Folgerung ist diese: Da die Norm eines Ideals eine ganze Zahl, mindestens gleich Eins ist, so ergiebt die letzte Ungleichung \(1<\sqrt{\text{abs. }D}\), also muss \(D\) von \(\pm 1\) verschieden sein, d. h.:

\emph{Jede Discriminante enthält Primzahlen als Factoren.}

Diese das Wesen der algebraischen Zahlen tief berührende Eigenschaft findet sich auf Seite 21 der unten citirten Festschrift von Herrn \NFolio{MK08}{296}\emph{Kronecker} ausgesprochen; doch ist ein Beweis dieser Eigenschaft bisher nicht veröffentlicht worden.

Ueberhaupt kommen die kleinsten positiven wie negativen Zahlen bis zu gewissen von der jedesmaligen Ordnung \(n\) abhängigen Grenzen als Werthe von Discriminanten nicht vor.

Denn benutzen wir die zweite in 6. gefundene Grenze für das Minimum einer positiven quadratischen Form, so finden wir im Uebrigen nach genau demselben Verfahren, wie bei der ersten Grenze, eine schärfere Ungleichung, nämlich die folgende:
\[\operatorname{Nm}(\mathfrak{m})<\frac{\Gamma\left(1+\frac{n}{2}\right)}{\{\Gamma(\frac{1}{2})\}^{n}}\frac{2^{n}}{n^{\frac{n}{2}}}\sqrt{\text{abs. }D},\tag{\(7^{b}\).}\]
und diese können wir wieder mit der Ungleichung \(1\leqq\operatorname{Nm}(\mathfrak{m})\) verbinden; so zeigt sich, dass der absolute Werth einer Discriminante \(n\)ter Ordnung sicherlich immer die Grösse \(\frac{\left(\frac{\pi e}{2}\right)^{n}}{n\pi e^{\frac{1}{3n}}}\) übertrifft.

Die zuletzt gefundene Grenze für die Norm eines Multiplicators wollen wir noch in einem Beispiele anwenden. Herr \emph{Wolfskehl}\Fn{Dieses Journal Bd. 99. S. 173.} hat vor Kurzem den Nachweis geliefert, dass der zweite Factor der Klassenanzahl für die aus den 13ten Wurzeln der Einheit gebildeten Zahlen gleich Eins ist. Dieser Nachweis erforderte ausser einer Benutzung der \emph{Reuschle}schen Tafeln noch recht verwickelte Rechnungen. Wir können hier einfacher zu demselben Satze gelangen und noch hinzufügen, dass die gleiche Erscheinung auch bei den 17ten und 19ten Wurzeln der Einheit eintritt; ja später werden wir sogar durch ähnliche Mittel dieses Resultat noch weiter auszudehnen im Stande sein.

Stellt \(\lambda\) eine ungerade Primzahl vor, so bedeutet der zweite Factor der Klassenanzahl für die aus den \(\lambda\)ten Einheitswurzeln gebildeten Zahlen --- wir machen augenblicklich von der \emph{Kummer}schen Terminologie Gebrauch --- dasselbe wie die Klassenanzahl für die aus den \(\frac{\lambda-1}{2}\) zweigliedrigen Perioden dieser Einheitswurzeln gebildeten Zahlen. Die Discriminante des Systems dieser letzteren Zahlen hat den Ausdruck \(\lambda^{\frac{1}{2}(\lambda-3)}\); setzen \NFolio{MK08}{297}wir in die Ungleichung (\(7^{b}\).) diese Grösse für \(D\) und zugleich \(\frac{\lambda-1}{2}\) für \(n\), so erlangt die rechte Seite dort folgende Werthe:
\[\begin{array}{rllllll} \text{für }\lambda= & 5, & 7, & 11, & 13, & 17, & 19, \\ & 1,\ldots & 2,\ldots & 13,\ldots & 34,\ldots & 311,\ldots & 1027,\ldots \end{array}\]
Bis zu diesen Grenzen hätten wir also höchstens die Normen der Multiplicatoren zur Hervorbringung wirklicher Zahlen zu suchen, und wenn alle Zahlen bis zu diesen Grenzen sich in wirkliche Factoren zerlegen lassen sollten, so kommen in den hier betrachteten Fällen ideale Multiplicatoren und demgemäss auch ideale Zahlen überhaupt nicht vor. Nun entnehmen wir aus den \emph{Reuschle}schen Tafeln, dass für die soeben aufgezählten Werthe von \(\lambda\) alle Zahlen unter 1000 sich in wirkliche Factoren zerlegen lassen. Wir haben also nur noch in Bezug auf \(\lambda=19\) festzustellen, dass hier die Primzahlen zwischen 1000 und 1027, das sind 1009, 1013, 1019, 1021, ebenfalls einer solchen Zerlegung innerhalb des durch die entsprechenden zweigliedrigen Perioden bestimmten Gebiets fähig sind. Nun gehören in Bezug auf die Primzahl 19 die Zahlen 1009 und 1021 zum Exponenten 18, die Zahl 1013 zum Exponenten 9; diese Zahlen sind also in dem fraglichen Zahlengebiet der zweigliedrigen Perioden selbst noch Primzahlen. Die Zahl 1019 endlich gehört modulo 19 zum Exponenten 6, ihre Primfactoren werden also von den drei sechsgliedrigen Perioden der 19ten Einheitswurzeln abhängen. Diese sind die Wurzeln der Gleichung \(\eta^{3}+\eta^{2}-6\eta-7=0\), deren Discriminante den Werth \(D=19^{2}\) hat. Da nun in dem durch diese Wurzeln bestimmten Gebiete nach den \emph{Reuschle}schen Tafeln die Zahlen bis zu \(\sqrt{D}=19\) in wirkliche Factoren zerlegbar sind, so können in diesem Gebiete ideale Theiler nicht existiren, und demnach muss auch 1019 in drei wirkliche Factoren zerlegt werden können.

\Center{(Fortsetzung in einem der nächsten Hefte.)}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{2}{No. 2}{2. Théorèmes arithmétiques (1891)}
\Source{\emph{C.\ R.\ Acad.\ Sci.\ Paris} 112 (1891), pp.~209--212. English, somewhat shortened: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~322--324.}
\PaperTitle{Théorèmes arithmétiques.}
\NFolio{MK09}{261}\Center{IX.}
\Center{Extrait d'une lettre de M. H. \Sp{Minkowski} à M. \Sp{Hermite}.}
\Center{(Comptes rendus de l'Académie des Sciences, t. 112, pp. 209--212.)}
»La méthode géométrique de mon travail\Fn{\emph{Über die positiven quadratischen Formen und über kettenbruchähnliche Algorithmen} (Journal de Crelle, t. 107, p. 278). Diese Ges. Abhandlungen, Bd. I, S. 243--260.}, traduite en langue purement analytique, conduit à ce théorème susceptible d'une application très étendue:

»\emph{Soit \(n\) un nombre plus grand que \(1\); soient \(\xi\), \(\eta\), \(\zeta\), \(\ldots\), \(n\) formes linéaires indépendantes à \(n\) variables \(x\), \(y\), \(z\) \(\ldots\). Parmi ces formes, soient \(\beta\) paires d'imaginaires conjugées\Sic{2} et les autres \(n-2\beta=\alpha\) formes réelles. L'un ou l'autre des nombres \(\alpha\) et \(\beta\) peut aussi être égal à zéro. Soit \(\Delta\) le déterminant des formes \(\xi\), \(\eta\), \(\zeta\), \(\ldots\). Soit enfin \(p\) une quantité quelconque \(\geqq 1\). On peut toujours assigner à \(x\), \(y\), \(z\), \(\ldots\) des valeurs entières, de sorte que la somme}
\[(\operatorname{abs.}\xi)^{p}+(\operatorname{abs.}\eta)^{p}+(\operatorname{abs.}\zeta)^{p}+\cdots\]
\emph{soit différente de zéro et en même temps plus petite que la quantité}
\[\left\{\left(\frac{2}{\pi}\right)^{\beta}\frac{\Gamma\left(1+\frac{n}{p}\right)}{\left[\Gamma\left(1+\frac{1}{p}\right)\right]^{\alpha}2^{-\frac{2\beta}{p}}\left[\Gamma\left(1+\frac{2}{p}\right)\right]^{\beta}}\operatorname{abs.}\Delta\right\}^{\frac{p}{n}},\]
\emph{qui est elle-même plus petite que}
\[n(\operatorname{abs.}\Delta)^{\frac{p}{n}}.\]
Ici abs. signifie «valeur absolue de» et \(\Gamma\) désigne la fonction gamma.

»En suivant une voie indiquée dans vos admirables lettres à Jacobi, je tirerai du théorème que je viens d'exposer plusieurs conclusions fondamentales sur les nombres algébriques.

\NFolio{MK09}{262}»Soit un corps algébrique quelconque, irréductible et d'ordre \(n\), et soit \(\xi\) une forme linéaire qui, pour toutes les valeurs entières de ses \(n\) variables \(x\), \(y\), \(z\), \(\ldots\), représente tous les entiers algébriques de ce corps; soient, de plus, \(\eta\), \(\zeta\), \(\ldots\) les \(n-1\) formes conjuguées à \(\xi\). Le discriminant du corps est représenté par le carré du déterminant \(\Delta\), et ce carré est un entier rationnel \(D\) du signe \((-1)^{\beta}\). En faisant usage de l'inégalité
\[(\operatorname{abs.}\xi\eta\zeta\ldots)^{p}\leqq\left[\frac{(\operatorname{abs.}\xi)^{p}+(\operatorname{abs.}\eta)^{p}+(\operatorname{abs.}\zeta)^{p}+\cdots}{n}\right]^{n},\]
et en remarquant que \(\operatorname{abs.}\xi\eta\zeta\ldots\) est un entier \(\geqq 1\), pourvu que \(x\), \(y\), \(z\), \(\ldots\) soient des entiers et qu'ils ne s'évanouissent pas tous, les inégalités du théorème énoncé entraîneront celles-ci:
\[1<\left\{\left(\frac{2}{\pi}\right)^{\beta}\frac{n^{-\frac{n}{p}}\Gamma\left(1+\frac{n}{p}\right)}{\left[\Gamma\left(1+\frac{1}{p}\right)\right]^{\alpha}2^{-\frac{2\beta}{p}}\left[\Gamma\left(1+\frac{2}{p}\right)\right]^{\beta}}\right\}^{2}\operatorname{abs.}D<\operatorname{abs.}D.\]

»Faisant d'abord abstraction du terme intermédiaire, nous avons ainsi démontré le postulat profond de M. \Sp{Kronecker}\Fn{Journal de Crelle, t. 92, (Werke, Bd. II, S. 269).}, que chaque discriminant est différent de \(\pm 1\), c'est-à-dire que \emph{chaque discriminant contient des nombres premiers comme facteurs.} C'est là un détail bien digne d'attention. Tout nombre algébrique irrationnel a ainsi ses nombres premiers critiques, comme toute fonction algébrique irrationnelle a ses points d'embranchement.

»Le terme dont nous n'avons pas tenu compte nous fournit pour la valeur absolue d'un discriminant des limites inférieures plus complètes. Ces autres limites, où figure encore le nombre \(\beta\), s'accroissant indéfiniment avec l'ordre \(n\), il est évident qu'\emph{un nombre donné quelconque ne peut être discriminant que pour un nombre fini d'ordres \(n\).}

»De quelle manière fixera-t-on le mieux la quantité \(p\), assujettie jusqu'à présent à la seule condition de ne pas être moindre que l'unité? On se convaincra aisément que les limites dont nous venons de parler devront s'agrandir aussi longtemps que la valeur de \(p\) décroît. Ce n'est donc pas quand \(p\) est égal à \(2\), valeur qui répond aux formes quadratiques, mais dans le cas de \(p=1\), que ces limites seront le plus avancées. Il en résulte enfin ce théorème:

»\emph{Le discriminant d'un corps algébrique, faisant partie de \(n\) corps conjugués dont \(2\beta\) sont imaginaires et \(n-2\beta\) réels, est en valeur absolue toujours plus grand que}
\[\left[\left(\frac{\pi}{4}\right)^{\beta}\frac{n^{n}}{2\cdot 3\ldots n}\right]^{2}.\]

\NFolio{MK09}{263}»Par exemple, un discriminant du deuxième ordre doit être ou \(>4\) ou \(<-2\), \(\ldots\). Les valeurs les plus petites \(5\) et \(-3\) se trouvent dans les équations \(\omega^{2}+\omega-1=0\) et \(\omega^{2}+\omega+1=0\).

»Un discriminant du troisième ordre doit être ou \(>20\), \(\ldots\) ou \(<-12\), \(\ldots\). De la limite précise du minimum des formes quadratiques positives ternaires on aurait tiré, en suivant une marche tout analogue, les inégalités \(D\geqq 13,5\) ou \(\leqq -13,5\). La limite que nous avons trouvée plus haut n'est donc pas, il est vrai, une limite précise, mais malgré cela elle nous fournit déjà des résultats que les formes quadratiques n'ont pas encore donnés.»

\selectlanguage{german}\frenchspacing
\UnitStart{3}{No. 3}{3. Ueber Geometrie der Zahlen (1891)}
\Source{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 1 (1891), pp.~64--65. English: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~324--325.}
\PaperTitle{\NFolio{MK10}{64}Ueber Geometrie der Zahlen.}
\Center{Von}
\Center{\textbf{H. Minkowski} (Bonn).}
Wenn man für den Raum rechtwinklige Coordinaten einführt, so entsprechen den Systemen von drei \Sp{ganzen} Zahlen discrete Punkte, welche derart über den Raum verstreut liegen, dass sie eine gewisse Nähe in Bezug auf jede beliebige Raumstelle erreichen. Den Inbegriff aller dieser Punkte mit lauter Coordinaten, die ganze Zahlen sind, nennt der Vortragende das dreidimensionale \Sp{Zahlengitter}; unter dem Titel „\Sp{Geometrie der Zahlen}“ begreift er geometrische Studien über das dreidimensionale Zahlengitter und über das entsprechende Gebilde in der Ebene, und in weiterem Sinne auch die Ausdehnung der Ergebnisse solcher Studien auf Mannigfaltigkeiten beliebiger Ordnung. Natürlich besitzt jede Aussage über die Zahlengitter einen rein arithmetischen Kern. Das Wort „Geometrie“ erscheint aber durchaus am Platze im Hinblick auf Fragestellungen, zu welchen die geometrische Anschauung verhilft, und auf Untersuchungsmethoden, welche fortwährend durch geometrische Begriffe ihre Richtung angewiesen erhalten.

Der Vortragende hat sich in Betreff der Zahlengitter hauptsächlich zwei Fragen gestellt; sie ergänzen einander in gewisser Beziehung, und Folgendes ist ihnen gemeinsam: Es handelt sich, wenn speciell vom Raume gesprochen wird, jedesmal um eine sehr allgemeine Kategorie von Körpern, welche so construirt werden, dass sie einen bestimmten Punkt des Zahlengitters --- es sei dies etwa der Nullpunkt --- in gewisser Weise umschliessen, und es soll dann jedesmal bei diesen Körpern eine gewisse Eigenschaft in Bezug auf das Zahlengitter allein durch die Grösse des Inhalts der Körper zu Stande kommen.

Die erste Kategorie von Körpern besteht aus allen denjenigen Körpern, welche im Nullpunkte einen Mittelpunkt haben, und deren Begrenzung nach aussen hin nirgends concav ist; und die fragliche Eigenschaft für diese Kategorie lautet: Wenn der Inhalt eines Körpers dieser Kategorie \(\geqq 2^{3}\) ist, so schliesst der Körper notwendig noch weitere Punkte des Zahlengitters ausser dem Nullpunkte ein.

Die zweite Kategorie von Körpern ist noch umfassender; sie besteht aus allen Körpern, welche den Nullpunkt enthalten, und deren Oberfläche, vom Nullpunkte aus gesehen, nach jeder Richtung hin nur einen Punkt darbietet; und die fragliche Eigenschaft für diese zweite Kategorie lautet: Wenn der Inhalt eines Körpers dieser Kategorie
\NFolio{MK10}{65}\[\leqq 1+\frac{1}{2^{3}}+\frac{1}{3^{3}}+\frac{1}{4^{3}}+\cdots\]
ist, so können stets Deformationen des Körpers angegeben werden, bei welchen der Inhalt sich nicht ändert, der Nullpunkt fest bleibt und gerade Linien gerade Linien bleiben, und nach deren Ausführung alle Punkte des Zahlengitters mit Ausnahme des Nullpunkts ihren Ort ausserhalb des Körpers finden.

Der Vortragende weist auf die ausserordentliche Tragweite dieser, in ihrer Allgemeinheit ebenso einfach wie plausibel klingenden Sätze hin.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{4}{No. 4}{4. Lettre à M. Hermite (1893)}
\Source{\emph{Bull.\ Sci.\ Math.} (2) 17 (1893), pp.~24--29. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~325--327.}
\PaperTitle{Extrait d'une lettre adressée à M. Hermite.}
\NFolio{MK11}{266}\Center{XI.}
\Center{(Bulletin des Sciences mathématiques, 2e série, t. XVII, pp. 24--29.)}
Veuillez bien permettre, Monsieur, que je vous donne un rapide résumé de mon Ouvrage.\Fn{[Note of this edition.] The book is \emph{Geometrie der Zahlen}, whose first part appeared in 1896. The edition of 1911 names it here.} La plus grande partie du livre traite des fonctions \(\varphi\) à \(n\) variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\), qui, comme la racine carrée d'une forme quadratique positive, satisfont aux conditions
\[\EqKey{or-eq-84-A}\left\{\begin{gathered}\varphi(x_1, x_2, \ldots, x_n)>0,\quad\text{si l'on n'a pas}\quad x_1=0,\quad x_2=0,\quad\ldots,\quad x_n=0,\\ \varphi(0, 0, \ldots, 0)=0,\\ \varphi(tx_1, tx_2, \ldots, tx_n)=t\varphi(x_1, x_2, \ldots, x_n),\quad\text{si}\quad t>0,\end{gathered}\right.\tag{A}\]
\[\EqKey{or-eq-84-B}\varphi(x_1+y_1, x_2+y_2, \ldots, x_n+y_n)\leqq\varphi(x_1, x_2, \ldots, x_n)+\varphi(y_1, y_2, \ldots, y_n),\tag{B}\]
\[\EqKey{or-eq-84-C}\varphi(-x_1, -x_2, \ldots, -x_n)=\varphi(x_1, x_2, \ldots, x_n).\tag{C}\]

Soient \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_\nu\) un nombre fini de formes linéaires à coefficients réels et aux variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\), et parmi ces formes soient \(n\) formes à déterminant différent de zéro. Soit
\[\Phi(x_1, x_2, \ldots, x_n)\]
le maximum parmi les valeurs absolues de \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_\nu\). Une telle fonction \(\Phi\) satisfera évidemment aux conditions d'une fonction \(\varphi\).

J'établis d'abord ce théorème:

\(\varphi\) étant une solution quelconque de \Go{or-eq-84-A}{(A)}, \Go{or-eq-84-B}{(B)}, \Go{or-eq-84-C}{(C)}, et \(\delta\) une quantité positive choisie à volonté, on peut toujours trouver des fonctions \(\Phi\) comme je viens de les caractériser, de sorte que, pour toutes les valeurs possibles de \(x_1\), \(x_2\), \(\ldots\), \(x_n\), on ait
\[1\leqq\frac{\varphi}{\Phi}<1+\delta.\]

Il en résulte que l'intégrale \(\int\int\ldots\int dx_1dx_2\ldots dx_n\) étendue sur le domaine \(\varphi(x_1,\penalty300  x_2,\penalty300  \ldots,\penalty300  x_n)\leqq 1\) aura toujours une valeur déterminée. Soit \(J\) cette valeur. Je démontre alors que \emph{l'on peut toujours trouver des nombres entiers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) pour lesquels on ait}
\[\EqKey{or-eq-88-I}0<\varphi(x_1, x_2, \ldots, x_n)\leqq\frac{2}{\sqrt[n]{J}}.\tag{I}\]

\NFolio{MK11}{267}J'ajoute ce théorème supplémentaire:

Le cas qu'il n'existe pas de nombres entiers \(x_1\), \(x_2\), \(\ldots\), \(x_n\), pour lesquels on ait
\[0<\varphi(x_1, x_2, \ldots, x_n)<\frac{2}{\sqrt[n]{J}},\]
ne peut se présenter que chez des fonctions \(\Phi\) provenant d'un nombre \(\nu\) de formes linéaires \(\leqq 2^{n}-1\).

La plus simple application du théorème \Go{or-eq-88-I}{(I)} est la suivante:

\(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\) étant \(n\) formes linéaires à coefficients réels quelconques et à déterminant égal à \(\pm 1\), on peut toujours donner à \(x_1\), \(x_2\), \(\ldots\), \(x_n\) des valeurs entières qui ne s'évanouissent pas toutes et de sorte que les valeurs absolues de \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\) soient toutes \(\leqq 1\).

L'énoncé plus exact de ce théorème est que l'on peut trouver des nombres entiers \(x_1\), \(x_2\), \(\ldots\), \(x_n\), qui ne s'évanouissent pas tous, et de sorte que les valeurs absolues de \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\) soient toutes \(<1\), excepté le cas où les formes \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\), par une substitution linéaire à coefficients entiers et à déterminant \(\pm 1\), peuvent être transformées de manière que, abstraction faite de l'ordre, elles deviennent
\[x_1,\quad a_{21}x_1+x_2,\quad\ldots,\quad a_{n1}x_1+a_{n2}x_2+\cdots+x_n.\]

Ainsi, par exemple, \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\) étant des quantités réelles quelconques et \(T\) une quantité \(>1\), il y aura des nombres entiers \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\), \(x_n\), parmi lesquels \(x_n\) est différent de zéro, de sorte que les valeurs absolues de
\[x_1-a_1x_n,\quad x_2-a_2x_n,\quad\ldots,\quad x_{n-1}-a_{n-1}x_n,\quad\frac{x_n}{T^{n}}\]
soient toutes \(<\frac{1}{T}\), excepté le cas où \(T\) est un nombre entier, et \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\), abstraction faite de l'ordre, ont des expressions \(\frac{T_1}{T}\), \(\frac{T_2}{T^{2}}\), \(\ldots\), \(\frac{T_{n-1}}{T^{n-1}}\), dans lesquelles \(T_1\), \(T_2\), \(\ldots\), \(T_{n-1}\) sont des nombres entiers premiers à \(T\).

En appliquant le théorème \Go{or-eq-88-I}{(I)} à la fonction \(\Phi\) qui est définie à l'aide des \(2n-2\) formes
\[x_1-a_1x_n\pm\frac{x_n}{S},\quad x_2-a_2x_n\pm\frac{x_n}{S},\quad\ldots,\quad x_{n-1}-a_{n-1}x_n\pm\frac{x_n}{S},\]
on conclut que l'on peut toujours trouver des nombres entiers \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\), \(x_n\), sans diviseur commun et parmi lesquels \(x_n\) est positif, de sorte que les valeurs absolues de
\[\frac{x_1}{x_n}-a_1,\quad\frac{x_2}{x_n}-a_2,\quad\ldots,\quad\frac{x_{n-1}}{x_n}-a_{n-1}\] \NFolio{MK11}{268}soient plus petites qu'une quantité positive \(\varepsilon\) choisie à volonté, et en même temps
\[<\frac{n-1}{nx_n^{\frac{n}{n-1}}}.\]

A l'aide de certaines autres fonctions \(\varphi\), on obtient les théorèmes analogues pour les quantités complexes.

Les théorèmes que j'ai exposés dans ma dernière lettre sont aussi des conséquences spéciales du théorème \Go{or-eq-88-I}{(I)}. De ce théorème découlent enfin les théorèmes de \Sp{Dirichlet} sur les unités complexes.

Ensuite j'établis cette généralisation du théorème \Go{or-eq-88-I}{(I)}:

Pour toute fonction \(\varphi\), satisfaisant aux conditions \Go{or-eq-84-A}{(A)}, \Go{or-eq-84-B}{(B)}, \Go{or-eq-84-C}{(C)}, on peut trouver \(n^{2}\) nombres entiers \(l_{hk}\) à déterminant différent de zéro, de sorte que l'on ait
\[\varphi(l_{11}, l_{21}, \ldots, l_{n1})\varphi(l_{12}, l_{22}, \ldots, l_{n2})\ldots\varphi(l_{1n}, l_{2n}, \ldots, l_{nn})\leqq\frac{2^{n}}{J}.\]

Le déterminant \(|l_{hk}|\) sera alors toujours \(\leqq 1\cdot 2\ldots n\).

Je fais aussi quelques remarques sur les cas extrêmes de cette relation. Des applications de ce théorème, je ne cite ici que ces deux:

Soient \(a_{hk}(h,\penalty300  k=1,\penalty300  2,\penalty300  \ldots,\penalty300  n)\) \(n^{2}\) quantités réelles à déterminant différent de zéro, et soit \(D\) la valeur absolue de ce déterminant. Il y aura ou \(n^{2}\) nombres entiers \(l_{hk}\) à déterminant différent de zéro, de sorte que le système composé
\[\begin{pmatrix}a_{11}&\ldots&a_{1n}\\ \hdotsfor{3}\\ a_{n1}&\ldots&a_{nn}\end{pmatrix}\begin{pmatrix}l_{11}&\ldots&l_{1n}\\ \hdotsfor{3}\\ l_{1n}\Sic{3}&\ldots&l_{nn}\end{pmatrix}=\begin{pmatrix}b_{11}&\ldots&b_{1n}\\ \hdotsfor{3}\\ b_{n1}&\ldots&b_{nn}\end{pmatrix}\]
satisfasse à toutes les \(n^{n}\) inégalités
\[\pm b_{h_1 1}b_{h_2 2}\ldots b_{h_n n}<D,\quad(h_1=1, 2, \ldots, n; h_2=1, 2, \ldots, n; \ldots; h_n=1, 2, \ldots, n),\]
ou \(n^{2}\) nombres entiers \(l_{hk}\) à déterminant \(\pm 1\), de sorte que ce système composé, après une permutation convenable des lignes, prenne une forme
\[\begin{pmatrix}c_{11}&\ldots&c_{1n}\\ \hdotsfor{3}\\ c_{n1}&\ldots&c_{nn}\end{pmatrix},\]
satisfaisant aux conditions
\[\begin{gathered}c_{hk}=0,\quad h>k,\\ 0<c_{11}\leqq c_{22}\leqq\cdots\leqq c_{nn},\\ 0\leqq c_{hk}<c_{hh},\quad h<k.\end{gathered}\]

Une forme quadratique positive à \(n\) variables et à déterminant \(D\) peut toujours, par une substitution à coefficients entiers et à déterminant différent \NFolio{MK11}{269}de zéro \(\left[\text{dont la valeur absolue est }<2^{n}\frac{\Gamma\left(1+\frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^{n}}\right]\), être transformée en une forme \(\sum b_{hk}y_hy_k\), satisfaisant aux conditions
\[\begin{gathered}0<b_{11}\leqq b_{22}\leqq\cdots\leqq b_{nn},\quad\pm 2b_{hk}\leqq b_{hh},\quad(h<k),\\ b_{11}b_{22}\ldots b_{nn}<\left[\frac{2^{n}\Gamma\left(1+\frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^{n}}\right]^{2}D.\end{gathered}\]

Dans un autre Chapitre, je donne une nouvelle démonstration des théorèmes que \Sp{Kronecker} a établis dans son Mémoire \emph{Näherungsweise ganzzahlige Auflösung linearer Gleichungen} (Werke, Bd. III, 1, S. 47).

Enfin je procède à la méthode de réduction des formes quadratiques positives que vous avez donnée en dernier lieu dans vos lettres à \Sp{Jacobi}. Il résulte de vos développements que l'on peut transformer toute forme quadratique positive \(f\) à \(n\) variables par une substitution à coefficients entiers et à déterminant \(\pm 1\) en une forme \(\sum b_{hk}y_hy_k\), qui satisfait à toutes les inégalités
\[\sum b_{hk}p_hp_k\geqq b_{mm},\]
où \(m\) est un des nombres \(1\), \(2\), \(\ldots\), \(n\) et où \(p_1\), \(p_2\), \(\ldots\), \(p_n\) sont des nombres entiers quelconques, pour lesquels le plus grand diviseur commun de \(p_m\), \(p_{m+1}\), \(\ldots\), \(p_n\) est égal à \(1\).

Je démontre que parmi ces inégalités on trouve un nombre fini d'où dérivent toutes les autres.

Pour une forme donnée \(f\), il y aura, en général, \(2^{n-1}\) formes satisfaisant à ces inégalités, et qui se déduiront d'une seule par les \(2^{n}\) substitutions
\[y_1=\pm z_1,\quad y_2=\pm z_2,\quad\ldots,\quad y_n=\pm z_n.\]
Ces inégalités étant linéaires dans les coefficients \(b_{hk}\), on en conclut que, pour la somme
\[\chi(D+1)+\chi(D+2)+\cdots+\chi(D+d),\]
\(\chi(\Delta)\) désignant le nombre des classes de formes à coefficients entiers et à déterminant \(\Delta\), il existe une expression asymptotique
\[\gamma D^{\frac{n-1}{2}}d.\]

Je démontre que l'on a
\[\gamma=\frac{\Gamma\left(\frac{2}{2}\right)\Gamma\left(\frac{3}{2}\right)\ldots\Gamma\left(\frac{n}{2}\right)}{\left[\Gamma\left(\frac{1}{2}\right)\right]^{2+3+\cdots+n}}S_2S_3\ldots S_n,\] \NFolio{MK11}{270}\(S_h\) désignant la somme
\[1+\frac{1}{2^{h}}+\frac{1}{3^{h}}+\frac{1}{4^{h}}+\cdots.\]
A l'aide de ce résultat, j'arrive enfin au théorème suivant:

\emph{\(\psi(x_1, \ldots, x_n)\) étant une fonction quelconque, continue aux variables \(x_1\), \(\ldots\), \(x_n\) et satisfaisant aux conditions} \Go{or-eq-84-A}{(A)} \emph{des fonctions \(\varphi\)} [\emph{ou aux conditions} \Go{or-eq-84-A}{(A)} \emph{et} \Go{or-eq-84-C}{(C)}], \emph{et \(J\) désignant la valeur de l'intégrale \(\int\ldots\int dx_1\ldots dx_n\) étendue sur le domaine \(\psi(x_1, \ldots, x_n)\leqq 1\), on peut toujours trouver \(n^{2}\) quantités réelles \(a_{hk}\) à déterminant \(1\), de sorte que la relation}
\[0<\psi(a_{11}y_1+\cdots+a_{1n}y_n, \ldots, a_{n1}y_1+\cdots+a_{nn}y_n)\leqq\sqrt[n]{\frac{S_n}{J}}\left(\text{ou }\leqq\sqrt[n]{\frac{2S_n}{J}}\right)\]
\emph{ne soit vérifiée par aucun système de nombres entiers \(y_1\), \(\ldots\), \(y_n\).}

En appliquant ce théorème à la fonction \(\psi=\sqrt{x_1^{2}+\cdots+x_n^{2}}\), il résulte une certaine limite inférieure de la limite précise du minimum des formes quadratiques positives, et cette limite donne lieu à l'observation suivante:

\(\beta_n\sqrt[n]{D}\) désignant la limite précise du minimum des formes quadratiques positives à \(n\) variables et à déterminant \(D\), on a
\[\lim_{n=\infty}\left(\frac{\log\beta_n}{\log n}\right)=1.\]

\selectlanguage{german}\frenchspacing
\UnitStart{5}{No. 5}{5. Eigenschaften von ganzen Zahlen (1896)}
\Source{\emph{Mathematical Papers Read at the International Mathematical Congress, Chicago} 1893 (1896), pp.~201--207. \href{https://www.numdam.org/article/NAM_1896_3_15__393_0.pdf}{French translation by L. Laugel (1896)}. English, shortened: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~325 and 327--333.}
\PaperTitle{\NFolio{MK12}{201}UEBER EIGENSCHAFTEN VON GANZEN ZAHLEN, DIE DURCH RÄUMLICHE ANSCHAUUNG ERSCHLOSSEN SIND.}
\Center{VON}
\Center{H. MINKOWSKI \Name{in} BONN.}
\noindent \Name{In} der Zahlentheorie wird, wie in jedem anderen Gebiete der Analysis, häufig die Erfindung mittelst geometrischer Ueberlegungen vor sich gehen, während schliesslich vielleicht nur die analytischen Verificationen mitgetheilt werden. Ich würde deshalb schon an sich nicht in der Lage sein, mein Thema zu erschöpfen; es ist dies auch nicht meine Absicht. Ich will hier ganz allein von demjenigen geometrischen Gebilde sprechen, welches die einfachste Beziehung zu den ganzen Zahlen hat, von dem \emph{Zahlengitter.} Darunter hat man, irgend welche Parallelcoordinaten \(x\), \(y\), \(z\) im Raume vorausgesetzt, den Inbegriff derjenigen Punkte \(x\), \(y\), \(z\) zu verstehen, für welche \(x\), wie \(y\), wie \(z\) ganze Zahlen sind; der besseren Anschaulichkeit wegen denke man sich unter \(x\), \(y\), \(z\) gewöhnliche rechtwinklige Coordinaten.

Eine Figur, die sich als ein Ausschnitt aus dem Zahlengitter darstellt, ist es, die man beim Beweise der Multiplicationsregel \((ab)c=a(bc)\) heranzuziehen pflegt. Ich würde des Weiteren die wichtigen Relationen über grösste Ganze zu erwähnen haben, die \Sp{Dirichlet} (Crelle, Bd. 47, Ueber ein die Division betreffendes Problem) auf geometrischem Wege erhalten hat. Ich will mich jedoch hier auf Fragen beschränken, bei denen der Begriff des Unendlichen hineinspielt, nämlich das \emph{ganze} Gitter, nicht bloss Ausschnitte daraus in Betracht kommen. (Das Folgende giebt in der Hauptsache Einiges aus meinem Buche “Geometrie der Zahlen” (1895, bei B. G. Teubner) wieder, wobei ich bemerke, dass dort die Beschränkung auf Systeme aus \emph{drei} ganzen Zahlen nicht statthat.)

I. Der wichtigste Begriff, der mit dem Zahlengitter in Zusammenhang \NFolio{MK12}{202}steht, ist der des \emph{Volumens} eines Körpers; dieser Begriff bildet dann weiter die Grundlage für den Begriff des dreifachen Integrals. Man nehme jeden Punkt des Zahlengitters zum Mittelpunkt eines Würfels mit Seitenflächen parallel den Coordinatenebenen und von der Kante 1; zu einem Würfel soll stets die Begrenzung miteingerechnet werden. Man erlangt so ein Netz \(N\) von Würfeln, welches den Raum lückenlos erfüllt, und die einzelnen Würfel darin sind unter einander in ihren inneren Punkten durchweg verschieden. Nun sei \(K\) irgend eine solche Punktmenge, welche sich ganz auf eine endliche Anzahl von Würfeln aus \(N\) vertheilt. Man dilatire diese Menge \(K\) von einem beliebigen Punkte \(p\) im Raume aus in allen Richtungen in einem beliebigen Verhältnisse \(\Omega:1\). Aus \(K\) entstehe so \(K_{\Omega}^{p}\). Sodann sei \(a_{\Omega}^{p}\) die Anzahl aller \emph{der} Würfel aus \(N\), in welchen jeder einzige Punkt sich als ein \emph{innerer} Punkt von \(K_{\Omega}^{p}\) erweist, und es sei \(u_{\Omega}^{p}\) die Anzahl aller Würfel aus \(N\), welche überhaupt \emph{mindestens einen} Punkt von \(K_{\Omega}^{p}\) enthalten. Dann convergiren nach dem, was C. \Sp{Jordan} (\emph{Journ. de Math.} 4 sér., t. 8. 1892, p. 77) gezeigt hat, immer \(\Omega^{-3}.a_{\Omega}^{p}\) und \(\Omega^{-3}.u_{\Omega}^{p}\) für ein unendlich wachsendes \(\Omega\), unabhängig von \(p\), je nach einem bestimmten Grenzwerthe \(A\) und \(U\), dem \emph{inneren} und dem \emph{äusseren} Volumen von \(K\). Man spricht vom \emph{Volumen} von \(K\) \emph{schlechthin,} wenn sich \(A=U\) herausstellt.

II. Die tieferen Eigenschaften des Zahlengitters nun hängen mit einer Verallgemeinerung des Begriffs der \emph{Länge einer geraden Linie} zusammen, bei der allein der Satz, dass in einem Dreiecke die Summe zweier Seiten niemals kleiner als die dritte ist, erhalten bleibt.

Man denke sich eine Function \(S(ab)\) von zwei beliebig variabeln Punkten \(a\) und \(b\) zunächst nur mit folgenden Eigenschaften: (1) Es soll \(S(ab)\) immer positiv sein, wenn \(b\) von \(a\) verschieden ist, und Null, wenn \(b\) und \(a\) identisch sind; (2) Sind \(a\), \(b\), \(c\), \(d\) vier Punkte und darunter \(b\) von \(a\) verschieden, und besteht zwischen ihnen eine Beziehung \(d-c=t(b-a)\) mit positivem \(t\), so soll immer \(S(cd)=tS(ab)\) sein; die genannte Beziehung ist im Sinne des barycentrischen Calculs aufzufassen und bedeutet, dass \(cd\) und \(ab\) Strecken von gleicher Richtung und mit Längen (im gewöhnlichen Sinne) im Verhältnisse \(t:1\) sind. Zum Unterschiede von der gewöhnlichen Länge möge \(S(ab)\) \emph{Strahldistanz von \(a\) nach \(b\)} heissen.

\NFolio{MK12}{203}Es sei \(o\) der Nullpunkt; offenbar werden alle Werthe \(S(ab)\) festgelegt sein, sowie die Menge der Punkte \(u\) gegeben ist, für welche \(S(ou)\leqq 1\) ist; diese Punktmenge heisse der \emph{Aichkörper} der Strahldistanzen, es wird zu ihm in jeder Richtung von \(o\) aus eine Strecke von \(o\) aus mit endlicher, nicht verschwindender Länge gehören müssen.

Wenn nun ferner für irgend drei Punkte \(a\), \(b\), \(c\) immer
\[\EqKey{or-eq-120-3}S(ac)\leqq S(ab)+S(bc)\tag{3}\]
ist, sollen die Strahldistanzen \emph{einhellig} heissen. Dann besitzt ihr Aichkörper die Eigenschaft, dass mit irgend zwei Punkten \(u\), \(v\) in ihm immer die ganze Strecke \(uv\) zu diesem Körper gehört, und andererseits ist jeder \emph{nirgends concave Körper} mit dem Nullpunkt im Inneren Aichkörper für ganz bestimmte einhellige Strahldistanzen.

Mit \(E(ab)\) werde die halbe Kante desjenigen Würfels mit Seitenflächen parallel den Coordinatenebenen bezeichnet, der \(a\) als Mittelpunkt hat und seine Begrenzung durch \(b\) schickt. Die \(E(ab)\) sind als die einfachsten einhelligen \(S(ab)\) anzusehen. Die vollständige analytische Auflösung der Bedingungen (1), (2), \Go{or-eq-120-3}{(3)} habe ich im ersten Kap. meiner G. d. Z. gegeben. Es zeigt sich, dass auf Grund von \Go{or-eq-120-3}{(3)} insbesondere immer die Function \(S(ab)\) eine \emph{stetige} der Coordinaten von \(a\) und von \(b\) ist, ferner zwei positive Grössen \(g\) und \(G\) vorhanden sind, so dass man
\[gE(ab)\leqq S(ab)\leqq GE(ab)\]
für alle \(a\) und \(b\) hat, endlich der Aichkörper ein bestimmtes Volumen \(I\) besitzt. Die Bedeutung von \(g\) und \(G\) ist offenbar die, dass der Würfel \(E(ou)\leqq\frac{1}{G}\) ganz im Aichkörper enthalten ist und letzterer seinerseits ganz im Würfel \(E(ou)\leqq\frac{1}{g}\).

\emph{Wechselseitig} sollen die \(S(ab)\) heissen, wenn durchweg
\[S(ba)=S(ab)\tag{4}\]
ist. Solches hat dann und nur dann Statt, wenn der Aichkörper den Nullpunkt als \emph{Mittelpunkt} hat.

III. Es giebt im Zahlengitter offenbar Punkte \(r\), für die \(E(or)=1\) ist. Irgend welche \emph{einhellige} \(S(ab)\) vorausgesetzt, wird für diese Gitterpunkte \(r\) dann \(S(or)\leqq G\) sein. Diese letztere \NFolio{MK12}{204}Bedingung nun kann überhaupt nur von solchen Punkten \(r\) erfüllt werden, für welche \(S\Sic{4}(or)\leqq\frac{G}{g}\) ist, und dieser Bedingung wieder genügen sicher nur eine endliche Anzahl Gitterpunkte. Aus \emph{diesen} Gitterpunkten muss dann nothwendig die \emph{kleinste} Strahldistanz \(M\) zu ersehen sein, welche von \(o\) nach allen anderen Gitterpunkten zusammengenommen existirt und die nun jedenfalls \(\leqq G\) ist. Wird sodann für einen beliebigen ersten Gitterpunkt \(a\) der Körper \(S(au)\leqq\frac{1}{2}M\), für einen beliebigen anderen Gitterpunkt \(c\) der Körper \(S(uc)\leqq\frac{1}{2}M\) construirt, so sind solche zwei Körper zufolge \Go{or-eq-120-3}{(3)} in ihren inneren Punkten durchweg verschieden. Werden nun die Strahldistanzen auch noch \emph{wechselseitig} vorausgesetzt, so ist der zweite Körper mit \(S(cu)\leqq\frac{1}{2}M\) identisch, und stossen dann also die verschiedenen Körper \(S(au)\leqq\frac{1}{2}M\) für die verschiedenen Gitterpunkte \(a\) höchstens in den Begrenzungen zusammen.

Nun sei \(\Omega\) irgend eine positive und gerade ganze Zahl, und man construire die hier bezeichneten Körper für die sämmtlichen im Würfel \(E(ou)\leqq\frac{\Omega}{2}\) enthaltenen \((\Omega+1)^{3}\) Gitterpunkte
\[x,y,z=0,\pm 1,\pm 2,\ldots\pm\frac{\Omega}{2}.\]
Aus \(S(au)\leqq\frac{1}{2}M\leqq\frac{1}{2}G\) folgt \(E(au)\leqq\frac{1}{2}\frac{G}{g}\), und werden deshalb alle diese Körper in dem Würfel \(E(ou)\leqq\frac{1}{2}\left(\Omega+\frac{G}{g}\right)\) enthalten sein, dessen Volumen \(\left(\Omega+\frac{G}{g}\right)^{3}\) beträgt. Indem sie nun sämmtlich aus einander liegen und je vom Volumen \(\left(\frac{M}{2}\right)^{3}I\) sind, geht daraus die Ungleichung
\[\left(\Omega+\frac{G}{g}\right)^{3}\geqq(\Omega+1)^{3}\left(\frac{M}{2}\right)^{3}I\]
hervor; nun stellen \(M\) und \(I\) bestimmte Grössen vor und \(\Omega\) kann beliebig gross genommen werden, mithin entnimmt man daraus:
\[\EqKey{or-eq-124-5}1\geqq\left(\frac{M}{2}\right)^{3}I,\tag{5}\]
\emph{muss es also mindestens einen, von \(o\) verschiedenen Gitterpunkt \(q\) geben, für den \(S(oq)\leqq\frac{2}{\sqrt[3]{I}}\) ist.}

\NFolio{MK12}{205}Das hiermit gewonnene Theorem über die nirgends concaven Körper mit Mittelpunkt scheint mir zu den fruchtbarsten in der ganzen Zahlentheorie zu gehören. Ich hatte es, durch das Studium der Aufsätze von \Sp{Dirichlet} und von \Sp{Hermite} über quadratische Formen (Crelle, Bd. 40, S. 209 u. S. 261) angeregt, zunächst für die Ellipsoide gefunden (Crelle, Bd. 107, S. 291); ein noch grösseres Interesse aber bieten die Folgerungen dar, welche dieses Theorem hinsichtlich linearer Formen zulässt und von denen ich sogleich einige hervorheben werde.

Das Gleichheitszeichen in \Go{or-eq-124-5}{(5)} tritt dann und nur dann ein, wenn die Körper \(S(au)\leqq\frac{1}{2}M\) um die einzelnen Gitterpunkte \(a\) den Raum \emph{lückenlos} erfüllen. Dazu muss vor Allem die vollständige Begrenzung des Aichkörpers durch eine endliche Anzahl von Ebenen, und zwar durch nicht mehr als \(2(2^{3}-1)\) Ebenen, gebildet werden; nämlich es muss dann jede ebene Wand von \(S(a\Sic{5}u)\leqq M\) noch exclusive des Randes mindestens einen Gitterpunkt \(x\), \(y\), \(z\) enthalten, und können für derartige Gitterpunkte in zwei, nicht in Bezug auf \(o\) symmetrischen Wänden niemals \(x\), \(y\), \(z\) gleiche Reste modulo 2 ergeben, wie auch für keinen dieser Punkte \(x,\penalty300 y,\penalty300 z\equiv 0,\penalty300 0,\penalty300 0\Mod{2}\) sein können. Das Gleichheitszeichen in \Go{or-eq-124-5}{(5)} tritt beispielsweise niemals für ein Octaeder ein.

IV. Es seien \(\xi\), \(\eta\), \(\zeta\) drei lineare Formen in \(x\), \(y\), \(z\) mit einer von Null verschiedenen Determinante \(D\), es seien entweder alle drei reell, oder \(\xi\) reell und \(\eta\), \(\zeta\) zwei Formen mit conjugirt imaginären Coefficienten; weiter sei \(p\) irgend eine reelle Grösse. Der durch
\[\EqKey{or-eq-127-6}\left(\frac{|\xi|^{p}+|\eta|^{p}+|\zeta|^{p}}{3}\right)^{\frac{1}{p}}\leqq 1\tag{6}\]
definirte Körper \(K_p\) stellt dann, sowie \(p\geqq 1\) ist, einen nirgends concaven Körper vor; für das Volumen \(I_p\) dieses Körpers findet man:
\[I_p=\frac{2^{3}}{\lambda_p^{3}|D|},\quad \lambda_p^{3}=\frac{3^{-\frac{3}{p}}\Gamma\left(1+\frac{3}{p}\right)}{\left\{\Gamma\left(1+\frac{1}{p}\right)\right\}^{3}}\text{ oder }=\frac{2}{\pi}\frac{3^{-\frac{3}{p}}\Gamma\left(1+\frac{3}{p}\right)}{\Gamma\left(1+\frac{1}{p}\right)2^{-\frac{2}{p}}\Gamma\left(1+\frac{2}{p}\right)};\]
es zeigt sich ferner, dass für einen Körper \(K_p\), wenn \(p\) endlich ist, in \Go{or-eq-124-5}{(5)} niemals das Gleichheitszeichen in Betracht kommt. Man gewinnt so den Satz:

\NFolio{MK12}{206}\emph{Ist \(p\geqq 1\), so giebt es immer ganze Zahlen \(x\), \(y\), \(z\), die nicht sämmtlich Null sind und für welche man}
\[\left(\frac{|\xi|^{p}+|\eta|^{p}+|\zeta|^{p}}{3}\right)^{\frac{1}{p}}<\lambda_p|D|^{\frac{1}{3}}\]
\emph{hat.}

Hält man \(x\), \(y\), \(z\) fest, so nimmt der Ausdruck links in \Go{or-eq-127-6}{(6)}, wenn nicht gerade \(|\xi|=|\eta|=|\zeta|\) ist, in welchem Falle dieser Ausdruck von \(p\) unabhängig sein würde, mit \(p\) für alle Werthe \(p\geqq 0\) continuirlich ab (sogar für alle \(p\), wenn keine der Grössen \(|\xi|\), \(|\eta|\), \(|\zeta|\) Null ist). Es wird danach ein jeder Körper \(K_p\) in allen anderen von diesen Körpern mit kleinerem \(p\) enthalten sein und also \(\frac{1}{I_p}\) und \(\lambda_p\) mit \(p\) continuirlich zunehmen; für \(p=\infty\) convergirt \(\lambda_p^{3}\) nach 1, bez. \(\frac{2}{\pi}\). Für \(p=\infty\) geht \(K_p\) in das Parallelepipedum \(-1\leqq\xi\leqq 1\), \(-1\leqq\eta\leqq 1\), \(-1\leqq\zeta\leqq 1\) oder den elliptischen Cylinder \(-1\leqq\xi\leqq 1\), \(\eta^{2}+\zeta^{2}\Sic{6}\leqq 1\) über; \(K_1\) hingegen stellt ein Octaeder oder einen Doppelkegel vor. Endlich wird aus der Function links in \Go{or-eq-127-6}{(6)} für \(p=0\) das geometrische Mittel \(\sqrt[3]{|\xi\eta\zeta|}\), so dass man den Satz hinzufügen kann:

Es giebt immer ganze Zahlen \(x\), \(y\), \(z\), die nicht sämmtlich Null sind und für welche man \(|\xi\eta\zeta|<\lambda_1^{3}|D|\), um so mehr also \(<|D|\), hat.

Diese Sätze und die analogen für \(n\) lineare Formen mit \(n\) Variabeln lassen insbesondere fundamentale Anwendungen in der Theorie der algebraischen Zahlen zu, beim Beweise der \Sp{Dirichlet}schen Sätze über die complexen Einheiten, der Endlichkeit der Anzahl der Idealclassen, und sie haben zuerst den wichtigen Nachweis ermöglicht, dass in der Discriminante eines jeden algebraischen Zahlkörpers immer mindestens eine Primzahl aufgeht.

V. Es seien \(a\) und \(b\) irgend zwei reelle Grössen und \(t\) eine beliebige Grösse \(>1\). Die Anwendung der Sätze in III. auf das Parallelepipedum
\[-1\leqq x-az\leqq 1,\ -1\leqq y-bz\leqq 1,\ -1\leqq\frac{z}{t}\leqq 1\]
führt dazu, dass es immer ganze Zahlen \(x\), \(y\), \(z\) giebt, für welche
\[0<z\leqq t^{\frac{2}{3}},\quad |x-az|<\frac{1}{t^{\frac{1}{3}}},\quad |y-bz|<\frac{1}{t^{\frac{1}{3}}}\] \NFolio{MK12}{207}ist. Dieses Resultat, jedoch nur für den Fall ganzzahliger Werthe von \(t\), hat bereits \Sp{Kronecker} (Berichte d. Berl. Akad. 1884, S. 1073) mittelst des scheinbar trivialen, dessen ungeachtet aber äusserst erfolgreichen Princips (s. \Sp{Dirichlet}, Verallgemeinerung eines Satzes aus der Lehre von den Kettenbrüchen, Werke Bd. I. S. 636) bewiesen, dass, wenn eine Anzahl von Grössensystemen in eine kleinere Anzahl von Bereichen fallen, mindestens zwei Systeme darunter in einen und denselben Bereich zu liegen kommen müssen; es ist dies einer der wenigen Fälle, wo bereits dieses einfachere Princip wesentlich gleiche Folgerungen ermöglicht wie das arithmetische Theorem in III.

Die Betrachtung des Octaeders
\[|x-az|+\left|\frac{z}{t}\right|\leqq 1,\quad |y-bz|+\left|\frac{z}{t}\right|\leqq 1\]
(\(t\geqq 3\) vorausgesetzt), zeigt die Existenz von ganzen Zahlen \(x\), \(y\), \(z\), für welche die Ausdrücke hier links beide \(<\left(\frac{3}{t}\right)^{\frac{1}{3}}\) ausfallen und zugleich \(z>0\) ist, und für solche Zahlen findet man dann noch:
\[\left|\frac{x}{z}-a\right|<\frac{2}{3z^{\frac{3}{2}}},\quad \left|\frac{y}{z}-b\right|<\frac{2}{3z^{\frac{3}{2}}}.\]

Diese Sätze weisen auf einen Weg, auf dem mit Erfolg die Ergebnisse der Lehre von den Kettenbrüchen zu verallgemeinern sind.

VI. Betrachtet man beliebige einhellige und wechselseitige \(S(ab)\), so erscheint \(2^{3}\) als kleinste obere Grenze für \(M^{3}I\). Beschränkt man sich auf solche \(S(ab)\), deren Aichkörper aus \emph{einem} gegebenen Körper durch alle möglichen linearen Transformationen hervorgehen, so findet man auch in dieser beschränkten Classe von Functionen bereits immer solche, für welche
\[M^{3}I>1+\frac{1}{2^{3}}+\frac{1}{3^{3}}+\frac{1}{4^{3}}+\ldots\]
ist. Der Nachweis dieses Satzes erfordert eine arithmetische Theorie der continuirlichen Gruppe aus allen linearen Transformationen.

Endlich ist zu erwähnen, dass die Ungleichung \(M^{3}I\leqq 2^{3}\) für die nirgends concaven Körper mit Mittelpunkt noch eine wesentliche Verallgemeinerung zulässt, auf die ich indess hier nicht mehr eingehen will.

\Name{Bonn}, \emph{im Juni} 1893.

\selectlanguage{german}\frenchspacing
\UnitStart{6}{No. 6}{6. Zur Theorie der Kettenbrüche (1896)}
\Source{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 13 (1896), pp.~41--60. \href{https://www.numdam.org/article/ASENS_1896_3_13__41_0.pdf}{French translation by L. Laugel}. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, chapter~X. German text from \emph{Gesammelte Abhandlungen} I (1911), pp.~278--292.}
\PaperTitle{Zur Theorie der Kettenbrüche.\Fn{[Note of this edition.] The journal has a French translation by L.~Laugel, \emph{Généralisation de la théorie des fractions continues}. The text given here is Minkowski's own German, which the edition of 1911 printed from his manuscript.}}
\NFolio{MK18}{278}\Center{XIII.}
\Center{(Annales de l'École Normale supérieure, \(3^{\text{e}}\) série, t. XIII, pp. 41--60.)}
Durch das Studium der Aufsätze von Herrn \Sp{Hermite} in den Bänden 40, 41 und 47 des Crelleschen Journals (Oeuvres, T. I, p. 94, p. 100, p. 164, p. 193, p. 200) bin ich zu einigen Verallgemeinerungen der Theorie der Kettenbrüche geführt, über die ich im folgenden kurz berichten will.

I. Ich werde zunächst von den Annäherungen an \emph{eine einzelne reelle Größe} mittels rationaler Brüche sprechen.

Es sei \(\Omega\) irgendein Wert \(\geqq 1\). Für eine beliebige reelle Größe \(a\), welche weder eine ganze Zahl noch die Hälfte einer ganzen Zahl ist, kann man in folgender Weise eine Folge von ganzen Zahlen \(p_n\), \(q_n\) \((n=0,\penalty300 1,\penalty300 2,\penalty300 \ldots)\) bestimmen. Zuerst sei \(p_0=1\), \(q_0=0\); es sei \(f_0\) die nächste ganze Zahl an \(a\) und \(p_1=f_0\), \(q_1=1\). Sodann sei für ein \(n\geqq 1\) und solange als \(p_n-aq_n\neq 0\) ist, \(\varepsilon_n\) das Vorzeichen von \(\frac{p_{n-1}-aq_{n-1}}{p_n-aq_n}\), und es werde der absolute Betrag dieses Quotienten \(=e_n+r_n\) gesetzt, so daß \(e_n\) eine ganze Zahl und \(0\leqq r_n<1\) ist; hernach mache man \(s_n=e_n-\varepsilon_n\frac{q_{n-1}}{q_n}\), und, wenn \(r_n=0\) ist, \(f_n=e_n\), wenn aber \(r_n>0\) ist, \(f_n=e_n\) oder \(=e_n+1\), je nachdem
\[\EqKey{or-eq-142-A}\frac{(s_n+1)^{\Omega}-1}{1-(1-r_n)^{\Omega}}\begin{matrix}> \\ \text{oder} \\ \leqq\end{matrix}\frac{s_n^{\Omega}-1}{1-r_n^{\Omega}}\tag{A}\]
ist, endlich \(p_{n+1}=f_np_n-\varepsilon_np_{n-1}\), \(q_{n+1}=f_nq_n-\varepsilon_nq_{n-1}\). Man hat alsdann:
\[\frac{p_n}{q_n}=f_0-\cfrac{\varepsilon_1}{f_1-\begin{array}{ll}\ddots & \\ & f_{n-2}-\cfrac{\varepsilon_{n-1}}{f_{n-1}}\end{array}}\quad (n=1,2,\ldots),\]
und die Reihe der Zahlen \(p_n\), \(q_n\) besitzt folgende Eigenschaften:

\NFolio{MK18}{279}1. Wenn \(a\) rational ist, bricht die Reihe mit irgendeinem Index \(\nu\) ab, für den \(\frac{p_{\nu}}{q_{\nu}}=a\) ist.

2. Man hat \(0<q_1<q_2<\cdots\).

3. Die Zahlen \(p_n\) und \(q_n\) sind immer relativ prim; man hat
\[p_nq_{n+1}-q_np_{n+1}=\delta_n=\varepsilon_1\ldots\varepsilon_n.\]

4. Man setze \(t_0=\infty\), und, wenn \(n\geqq 1\) ist,
\[|p_{n-1}-aq_{n-1}|^{\Omega}+t_nq_{n-1}^{\Omega}=|p_n-aq_n|^{\Omega}+t_nq_n^{\Omega}=T_n;\]
es sind dann \(t_0\), \(t_1\), \(t_2\), \(\ldots\) und \(T_1\), \(T_2\), \(\ldots\) Reihen von fortwährend abnehmenden positiven Größen, und sie konvergieren nach Null, wenn \(a\) irrational ist. Dabei ist immer\Fn{[Note of this edition.] The edition of 1911 refers at this place to \emph{Geometrie der Zahlen}, p.~122.}
\[T_n\leqq\frac{\left[\Gamma\left(1+\frac{2}{\Omega}\right)\right]^{\frac{\Omega}{2}}}{\left[\Gamma\left(1+\frac{1}{\Omega}\right)\right]^{\Omega}}\sqrt{t_n}.\]
Ist \(a\) rational, so werde noch \(t_{\nu+1}=0\) gesetzt.

5. Ist \(t\) irgendein positiver Wert, der nicht in der Reihe \(t_0\), \(t_1\), \(t_2\), \(\ldots\) vorkommt, und \(t_n>t>t_{n+1}\), und ist \(x\), \(y\) irgendein von 0, 0, von \(p_n\), \(q_n\) und von \(-p_n\), \(-q_n\) verschiedenes System von ganzen Zahlen, so hat man immer
\[|x-ay|^{\Omega}+t|y|^{\Omega}>|p_n-aq_n|^{\Omega}+t|q_n|^{\Omega}.\FnM{or1}\]\par\nobreak \FnT{or1}{[Note of this edition.] The French translation of 1896, \emph{Généralisation de la théorie des fractions continues}, has a sixth section here, which the edition of 1911 gives in a note. It says: if \(a\) is irrational and a root of an equation of the second degree with rational coefficients, there are an index \(l\) and a number \(\mu\) such that from \(n=l\) on we always have \[f_n=f_{n+\mu},\quad \varepsilon_{n+1}=\varepsilon_{n+1+\mu}.\]}

Besonders bemerkenswert sind folgende Spezialfälle dieser Entwicklung:

1) \(\Omega=\infty\). Alsdann hat man für ein \(n\geqq 1\) immer \(f_n=e_n\), \(\varepsilon_{n+1}=-1\), und \(\frac{p_1}{q_1}\), \(\frac{p_2}{q_2}\), \(\ldots\) sind die Näherungsbrüche der gewöhnlichen Kettenbruchentwicklung für \(a\), mit Ausschluß des ersten Näherungsbruches, falls der Überschuß von \(a\) über die größte in \(a\) enthaltene ganze Zahl \(>\frac{1}{2}\) ist.

2) \(\Omega=2\). Die Ungleichungen \Go{or-eq-142-A}{(A)} werden hier
\[\frac{1}{r_n}\begin{matrix}> \\ \text{oder} \\ \leqq\end{matrix}\frac{2s_n+1}{s_n+2},\]
und nach der Eigenschaft 5. wird man diejenige Entwicklung in einen Kettenbruch vor sich haben, auf welche Herr \Sp{Hermite} im 41. Bande des Crelleschen Journals, S. 195 (Oeuvres, T. I, p. 108) geführt wurde.

\NFolio{MK18}{280}3) \(\Omega=1\). Die Ungleichungen \Go{or-eq-142-A}{(A)} gehen dann in
\[\frac{1}{r_n}+\frac{1}{s_n}\begin{matrix}> \\ \text{oder} \\ \leqq\end{matrix}2\]
über. Man hat immer \(T_n\leqq\sqrt{2t_n}\) und tritt hier das Zeichen \(=\) nur ein, wenn man \(a=\frac{2PQ\mp 1}{2Q^2}\) \((Q>0)\) hat und dabei \(P\), \(Q\) ganze Zahlen ohne gemeinsamen Teiler sind, und zwar alsdann nur für einen Index \(n\), für welchen \(t_n=\frac{1}{2Q^2}\), \(q_{n-1}<Q<q_n\) wird. Man wird danach für jeden Index \(n\):
\[\left|\frac{p_n}{q_n}-a\right|<\frac{1}{2q_n^2}\]
haben. --- Ist weiter \(b\) eine beliebige reelle Größe, so erfüllen für mindestens ein System von ganzen Zahlen \(X\), \(Y\), für die man
\[X-1<\frac{q_nb}{\delta_{n-1}}<X+1,\quad Y-1<\frac{-q_{n-1}b}{\delta_{n-1}}<Y+1\]
hat, \(x=p_{n-1}X+p_nY\), \(y=q_{n-1}X+q_nY\) die Ungleichung:
\[|x-ay-b|+t_n|y|<\sqrt{t_n}.\]
Wenn von den Gleichungen \(x-ay=0\), \(x-b=0\), \(x-ay-b=0\) keine in ganzen Zahlen \(x\), \(y\) lösbar ist, existieren hiernach unendlich viele verschiedene ganze Zahlen \(x\), \(y\), für welche
\[y\neq 0,\quad |x-ay-b|<\frac{1}{4|y|}\]
ist. Dieses Theorem hat Herr \Sp{Hermite} im 88. Bande des Crelleschen Journals, S. 15 (Oeuvres, T. III) mit der weniger scharfen Grenze \(\sqrt{\frac{2}{27}}\) an Stelle von \(\frac{1}{4}\) gegeben.

II. Nunmehr betrachte ich den folgenden Ausdruck
\[\varphi=\left|\frac{\xi}{\varrho}\right|^{\Omega}+\left|\frac{\eta}{\sigma}\right|^{\Omega}+\left|\frac{\zeta}{\tau}\right|^{\Omega};\]
darin seien \(\xi\), \(\eta\), \(\zeta\) drei lineare Formen mit drei Variablen \(x\), \(y\), \(z\), mit lauter \emph{reellen} Koeffizienten und einer von Null verschiedenen Determinante \(\Delta\), und \(\varrho\), \(\sigma\), \(\tau\) positive Parameter. Indem man anstatt \(\xi\), \(\eta\), \(\zeta\) auch das System \(-\xi\), \(-\eta\), \(-\zeta\) behandeln kann, möge \(\Delta>0\) vorausgesetzt werden. Auf diesen Ausdruck \(\varphi\) lassen sich dieselben Gesichtspunkte in Anwendung bringen, die mich zu den Sätzen in I. geführt haben.

Man deute \(x\), \(y\), \(z\) als Parallelkoordinaten (z. B. rechtwinklige) für die Punkte im Raume. Durch die Bedingung \(\varphi\leqq 1\) wird dann, so oft \(\Omega\) einen Wert \(\geqq 1\) hat, jedesmal ein \emph{konvexer} Körper definiert, z. B. für \NFolio{MK18}{281}\(\Omega=1\) ein \emph{Oktaeder}, für \(\Omega=2\) ein \emph{Ellipsoid}, für \(\Omega=\infty\) das \emph{Parallelepipedum}, das von den sechs Ebenen
\[\xi=\pm\varrho,\quad \eta=\pm\sigma,\quad \zeta=\pm\tau\]
begrenzt wird. Dieses Parallelepipedum werde ich mit \(\{\varrho,\sigma,\tau\}\) bezeichnen und seine drei begrenzenden Ebenenpaare der Reihe nach seine \(\xi\)-, \(\eta\)-, \emph{\(\zeta\)-Seiten} nennen.

Im vorhergehenden trat die gewöhnliche Kettenbruchentwicklung gerade bei der Annahme \(\Omega=\infty\) zutage; im folgenden will ich mich deshalb auf diese Annahme beschränken.

1. Das System aller Punkte mit ganzzahligen Koordinaten \(x\), \(y\), \(z\) heiße das \emph{Gitter} und ein einzelner Punkt daraus ein \emph{Gitterpunkt}. Die Substitution \(x=-x^*\), \(y=-y^*\), \(z=-z^*\) führt das Gitter und desgleichen ein jedes \(\{\varrho,\sigma,\tau\}\) in sich über. Ein \(\{\varrho,\sigma,\tau\}\) heiße \emph{frei}, wenn es in seinem \emph{Inneren} keinen Gitterpunkt außer dem Nullpunkte enthält. Ein freies \(\{\varrho,\sigma,\tau\}\), welches diese Eigenschaft bei noch so kleiner Vergrößerung eines beliebigen seiner Parameter jedesmal verliert, werde ein \emph{äußerstes} Parallelepipedum für \(\xi\), \(\eta\), \(\zeta\) genannt; ein solches wird also mit mindestens einem Gitterpunkte im Inneren einer jeden Seitenfläche versehen sein müssen. Nach einem Satze, den ich im Bulletin des Sciences mathématiques, janvier 1893, \emph{Lettre à M. Hermite} (diese Ges. Abhandlungen Bd. I, S. 266) zum ersten Male ausgesprochen habe, hat man in einem freien \(\{\varrho,\sigma,\tau\}\) immer
\[\varrho\sigma\tau\leqq\Delta,\]
d. h. ein \(\{\varrho,\sigma,\tau\}\), wofür \(\varrho\sigma\tau=\Delta\) ist, muß immer außer dem Nullpunkte noch weitere Gitterpunkte, sei es im Inneren, sei es nur an der Grenze, enthalten. Auf diesen Umstand kann man die Ermittlung eines äußersten \(\{\varrho,\sigma,\tau\}\) gründen.

2. Eine lineare Substitution werde ich hier, ohne die Variablen zu benennen, bloß durch das quadratische System der Koeffizienten bezeichnen, wobei aus den einzelnen Gleichungen die Horizontalreihen entstammen sollen; und ein System von linearen Formen denke man sich zum Zwecke seiner Bezeichnung als eine lineare Substitution.

Um einige Besonderheiten auszuschließen, deren Berücksichtigung nur etwas mehr Raum erfordern, aber keinerlei Schwierigkeiten bereiten würde, setze ich von nun an voraus, \emph{daß von den drei Formen \(\xi\), \(\eta\), \(\zeta\) keine einzige für ganzzahlige Werte \(x\), \(y\), \(z\) außer für 0, 0, 0 verschwinde.} Es gelten dann folgende Sätze:

\emph{Ist \(\{a,g,l\}\) ein äußerstes Parallelepipedum für \(\xi\), \(\eta\), \(\zeta\), so hat man immer}
\[\EqKey{or-eq-158-1}agl<\Delta.\tag{1}\] \NFolio{MK18}{282}\emph{Es enthält \(\{a,g,l\}\) genau einen Gitterpunkt auf jeder Seitenfläche, auf den gegenüberliegenden Flächen Gitterpunkte mit entgegengesetzten Koordinaten. Man kann darunter immer auf eine und nur eine Weise drei Gitterpunkte \(r\), \(s\), \(t\); \(r'\), \(s'\), \(t'\); \(r''\), \(s''\), \(t''\) auf nicht gegenüberliegenden Flächen \(\xi=\varepsilon a\), \(\eta=\varepsilon'g\), \(\zeta=\varepsilon''l\) finden, so daß \(\varepsilon\varepsilon'\varepsilon''=+1\) ist, und wenn das System \(\varepsilon\xi\), \(\varepsilon'\eta\), \(\varepsilon''\zeta\) durch}
\[P=\begin{pmatrix}r, & r', & r'' \\ s, & s', & s'' \\ t, & t', & t''\end{pmatrix}\text{ \emph{in} }\Phi=\begin{pmatrix}a, & \pm b, & \pm c \\ \pm f, & g, & \pm h \\ \pm j, & \pm k, & l\end{pmatrix}\]
\emph{übergeht, die Größen \(a\), \(b\), \(c\), \(f\), \(g\), \(h\), \(j\), \(k\), \(l\) sämtlich positiv sind und ihre Vorzeichen eines der folgenden sechs Systeme ergeben:}
\[\begin{array}{ccc|ccc|ccc|ccc|ccc|ccc} & \text{I.} & & & \text{II.} & & & \text{III.} & & & \text{IV.} & & & \text{V.} & & & \text{VI.} & \\ \hline + & + & + & + & - & - & + & - & - & + & + & - & + & - & + & + & - & - \\ - & + & - & + & + & + & - & + & - & - & + & + & + & + & - & - & + & - \\ - & - & + & - & - & + & + & + & + & + & - & + & - & + & + & - & - & + \end{array}\]
\emph{Dabei erweist sich dann die Determinante von \(P\) in den Fällen} I. \emph{bis} V. \emph{gleich 1, im Falle} VI. \emph{gleich 0, und hat man}
\[\EqKey{or-eq-158-2}a>b,\quad a>c;\quad g>h,\quad g>f;\quad l>j,\quad l>k,\tag{2}\]
\emph{und dazu noch je nach den einzelnen Fällen, die hier durch ihre Nummer kenntlich gemacht sind, folgende weitere Bedingungen:}
\[\begin{array}{c|c|c} \text{I.} & \text{II.} & \text{III.} \\ \hline b+c>a, & h+f>g, & j+k>l, \\ f>h\text{ oder }j>k & k>j\text{ oder }b>c & c>b\text{ oder }h>f \end{array}\]
\[\begin{array}{c|c|c} \text{IV.} & \text{V.} & \text{VI.} \\ \hline b>c\text{ oder }h>f\text{ oder }j>k & c>b\text{ oder }f>h\text{ oder }k>j & b+c=a,h+f=g,j+k=l. \end{array}\]
Von den hier durch das Wort \emph{oder} verbundenen zwei oder drei Bedingungen hat jedesmal \emph{wenigstens eine} statt.

Es heiße \(\{a,g,l\}\) in den Fällen I.---V. von der \emph{ersten}, im Falle VI. von der \emph{zweiten Art}, und von der Substitution \(P\), welche ihrerseits \(\{a,g,l\}\) vollkommen bestimmt, sage man, sie sei eine zu \(\xi\), \(\eta\), \(\zeta\) \emph{gehörende} Substitution.

\emph{Ist eine ganzzahlige Substitution \(P\) mit der Determinante 1 so beschaffen, daß durch sie \(\varepsilon\xi\), \(\varepsilon'\eta\), \(\varepsilon''\zeta\) mit geeigneten Vorzeichen \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) in ein System \(\Phi\) übergehen, welches eine der vorstehenden Bedingungen} I. \emph{bis} V. \emph{erfüllt, so ist sie stets eine zu \(\xi\), \(\eta\), \(\zeta\) gehörende Substitution.}

3. Man bilde für ein äußerstes \(\{a,g,l\}\) die Systeme \(P\) und \(\Phi\). Ist darin \(b>c\), so befindet sich in \(\{b,g,l\}\) der Gitterpunkt \(r'\), \(s'\), \(t'\) auf dem \NFolio{MK18}{283}\emph{Rande} einer \(\xi\)- und einer \(\eta\)-Seite und der Gitterpunkt \(r''\), \(s''\), \(t''\) im \emph{Inneren} einer \(\zeta\)-Seite. Es muß dann \(\left\{b,\frac{\Delta}{bl},l\right\}\), dem in \Go{or-eq-158-1}{(1)} liegenden Satze zufolge, ein bestimmtes äußerstes \(\{b,g_1,l\}\) mit einem Parameter \(g_1>g\) enthalten, und dieses wird dann \emph{unter allen möglichen äußersten \(\{a_0,g_0,l_0\}\), in welchen \(g_0\geqq g\), \(l_0\geqq l\) und \(a_0<a\) ist, dasjenige mit größtem Parameter \(a_0\)} sein. Wenn \(b<c\) ist, kommt die nämliche Eigenschaft einem gewissen äußersten \(\{c,g,l_1\}\) \((l_1>l)\) zu. Dieses so in jedem Falle bestimmte \(\{b,g_1,l\}\), beziehlich \(\{c,g,l_1\}\) heiße \emph{der \(\xi\)-Nachbar von \(\{a,g,l\}\)}. Zu diesem \(\xi\)-Nachbar kann man wieder den \(\xi\)-Nachbar bilden usf. ins Unendliche, dabei kommt man offenbar auf lauter verschiedene äußerste Parallelepipeda für \(\xi\), \(\eta\), \(\zeta\). Analog kann man sodann einen \emph{\(\eta\)-Nachbar} und einen \emph{\(\zeta\)-Nachbar} von \(\{a,g,l\}\) definieren. \(\{a,g,l\}\) selbst wird, je nachdem \(b>c\) oder \(b<c\) ist, der \(\eta\)-Nachbar oder der \(\zeta\)-Nachbar seines \(\xi\)-Nachbars sein. Nun besteht der folgende Hauptsatz:

\emph{Von einem beliebigen äußersten Parallelepipedum für \(\xi\), \(\eta\), \(\zeta\) ausgehend kommt man durch fortgesetzte Bildung aller Nachbarn zu allen vorhandenen äußersten Parallelepipeda für \(\xi\), \(\eta\), \(\zeta\).}

Denn es seien irgend zwei verschiedene äußerste Parallelepipeda \(\{a,g,l\}\) und \(\{a_0,g_0,l_0\}\) gegeben. Da keines im anderen enthalten sein kann, ist bei jedem mindestens ein Parameter größer und also auch bei einem nur \emph{ein} Parameter größer; so sei etwa \(a>a_0\), \(g<g_0\), \(l\leqq l_0\). Die beiden Parallelepipeda haben dann \(\Pi=\{a_0,g,l\}\) gemeinsam. Man bilde das System \(P\) für \(\{a,g,l\}\); der Punkt \(r'\), \(s'\), \(t'\) darin kann nicht im \emph{Inneren} von \(\{a_0,g_0,l_0\}\) liegen und ist daher \(b\geqq a_0\). Wenn nun \(b>c\) oder aber \(b<c\) und dabei \(l<l_0\) ist, wird der \(\xi\)-Nachbar von \(\{a,g,l\}\), der dann \(\{b,g_1,l\}\) \((g_1>g)\) oder \(\{c,g,l_1\}\) \((l_1>l)\) lautet, mit \(\{a_0,g_0,l_0\}\) ein Parallelepipedum \(\Pi_1\) gemein haben, \emph{welches \(\Pi\) enthält und dabei größer ist.} Ist aber \(b<c\) und zugleich \(l=l_0\), so hat der \(\xi\)-Nachbar von \(\{a,g,l\}\), der dann \(\{c,g,l_1\}\) \((l_1>l)\) lautet, zwar mit \(\{a_0,g_0,l_0\}\) wieder nur \(\Pi\), aber, indem dann \(c>a_0\), \(g<g_0\), \(l_1>l_0\) ist, dem eben behandelten Falle gemäß, mit dem \(\eta\)-Nachbar von \(\{a_0,g_0,l_0\}\) gewiß ein Parallelepipedum \(\Pi_1\) gemein, \emph{das \(\Pi\) enthält und dabei größer ist.} Die zwei Parallelepipeda, die hier jedesmal auf das mit \(\Pi_1\) bezeichnete Parallelepipedum führen, können nun identisch sein, anderenfalls operiere man mit ihnen wie mit den beiden, von welchen man ausging, usw. Dem in \Go{or-eq-158-1}{(1)} enthaltenen Satze zufolge muß nun jedes äußerste Parallelepipedum, das \(\Pi\) enthält, ganz im Inneren von \(\left\{\frac{\Delta}{gl},\frac{\Delta}{la_0},\frac{\Delta}{a_0g}\right\}\) liegen. Für die drei Parameter bei \(\Pi\), \(\Pi_1\), usw. kommen daher nur eine endliche Anzahl von Werten in Frage, und eine \emph{endliche} Anzahl von Schritten, wie der hier bezeichnete, muß zu einer \NFolio{MK18}{284}vollständigen Verbindung von \(\{a,g,l\}\) und \(\{a_0,g_0,l_0\}\) durch Nachbarn führen.

Es bilden so alle vorhandenen äußersten \(\{a,g,l\}\) eine bestimmte \emph{Kette, in welcher an jedem Gliede in gewisser Weise unmittelbar seine drei Nachbarn haften und dadurch ein Zusammenhang aller Glieder zustande kommt.}

\emph{Man findet die Nachbarn eines äußersten \(\{a,g,l\}\) zweiter Art stets sämtlich von der ersten Art.} Um die ganze zu \(\xi\), \(\eta\), \(\zeta\) gehörige Kette von äußersten Parallelepipeda zu bilden, wird man nun von einem Gliede der ersten Art in ihr ausgehen; dann bedarf man nur des \emph{Algorithmus}, durch den man von einem äußersten \(\{a,g,l\}\) \emph{der ersten Art} zu einem beliebigen Nachbar, und, falls dieser von der zweiten Art wird, weiter direkt zu den Nachbarn dieses Nachbars gelangt. Man bilde die Systeme \(P\) und \(\Phi\) für \(\{a,g,l\}\), und es sei
\[\begin{pmatrix}A, & F, & J \\ B, & G, & K \\ C, & H, & L\end{pmatrix}\]
das adjungierte System zu \(\Phi\), das System, welches symbolisch durch \(\Delta\Phi^{-1}\) anzudeuten wäre. Es wird hinreichen, den \(\xi\)-Nachbar von \(\{a,g,l\}\) und noch unter der Annahme \(b>c\) zu behandeln, indem die übrigen möglichen Fälle aus diesem durch die geeigneten Permutationen von \(\xi\), \(\eta\), \(\zeta\) und der zugehörigen Bezeichnungen hervorgehen; dabei ist zu beachten, daß in \(\Phi\) den Formen \(\xi\), \(\eta\), \(\zeta\) nicht bloß die Horizontalreihen, sondern ebenso die Vertikalreihen einzeln zugeordnet sind.

Man erhält, wenn \(b>c\) ist, den \(\xi\)-Nachbar von \(\{a,g,l\}\) durch den nachstehend dargestellten Algorithmus. Voran steht dabei jedesmal, welcher von den Fällen I. bis V. aus 2. bei dem Systeme \(\Phi\) zutreffen soll. Die Klammer [ ] dient in der bekannten Weise als Zeichen für \emph{größte Ganze}. Die aufgeschriebene Substitution ist jedesmal die, mit welcher \(P\) rechts zu multiplizieren ist, um die zu dem \(\xi\)-Nachbar gehörende Substitution zu erhalten; die drei Einheiten daneben sind die Quotienten aus den Einheiten \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) für den \(\xi\)-Nachbar und für \(\{a,g,l\}\); die römische Nummer darunter besagt, welche von den sechs Vorzeichenkombinationen aus 2. sich bei dem \(\xi\)-Nachbar einstellt.

\Head{\HeadMark{6-h167}{Fall II. und Fall V}Fall II. und Fall V.}
Von den doppelten Vorzeichen bezieht sich das obere auf den Fall II., das untere auf den Fall V.
\[\left[\frac{G}{F}\right]=M,\quad \left[\frac{\pm H}{F}\right]=N;\quad a-bM-cN=u,\quad \pm j+kM-lN=v.\]
\NFolio{MK18}{285}\[\begin{array}{llr|l|l|r} & & & m & n & \delta \\ \hline \text{1)} & u<c, & v>k & M-1 & N+1 & +1 \\ \text{2)} & u<b-c, & v<0 & M & N-1 & -1 \\ \text{3), 4)} & u<b, & \text{aber nicht 1) noch 2)} & M & N & \\ & & \text{3)}\quad v>0 & & & -1 \\ & & \text{4)}\quad v<0 & & & +1 \\ \text{5)} & u>b, & v>0 & M & N+1 & +1 \\ \text{6)} & u>b, & v<0 & M+1 & N & -1 \end{array}\]
\[\begin{pmatrix}0, & \mp\delta, & 0 \\ \pm\delta, & \mp\delta m, & 0 \\ 0, & -\delta n, & 1\end{pmatrix}\quad \begin{gathered}\mp\delta,\mp\delta,+1; \\ \delta=+1,\text{ I.};\quad \delta=-1,\text{ IV.}\end{gathered}\]

\Head{\HeadMark{6-h169}{Fall I}Fall I.}
\noindent 1) \(j>k\),
\[\begin{pmatrix}0, & -1, & 0 \\ 1, & 1, & 0 \\ 0, & 0, & 1\end{pmatrix}\quad \begin{gathered}+,+,+; \\ \text{V.}\end{gathered}\]
2) \(j<k\),
\[\begin{pmatrix}0, & 1, & 0 \\ 1, & -1, & 0 \\ 0, & -1, & -1\end{pmatrix}\quad \begin{gathered}+,-,-; \\ \text{III.}\end{gathered}\]

\Head{\HeadMark{6-h171}{Fall III}Fall III.}
\noindent 1) \(a+c<2b\),
\[\begin{pmatrix}0, & 1, & 0 \\ 1, & 1, & 0 \\ 0, & -1, & -1\end{pmatrix}\quad \begin{gathered}-,+,-; \\ \text{II.}\end{gathered}\]

\Head{\HeadMark{6-h173}{Fall IV}Fall IV.}
\noindent 1) \(a<2b\), \(f<h\), \(j+k<l\),
\[\begin{pmatrix}0, & -1, & 0 \\ 1, & 1, & 0 \\ 0, & 0, & 1\end{pmatrix}\quad \begin{gathered}+,+,+; \\ \text{II.}\end{gathered}\]

\Head{\HeadMark{6-h175}{Fall III., 2) und Fall IV., 2)}Fall III., 2) und Fall IV., 2).}
Die Bedingungen bei 1) sollen alsdann nicht erfüllt sein. Von den doppelten Vorzeichen bezieht sich im folgenden durchweg das obere auf den Fall III., das untere auf den Fall IV.
\NFolio{MK18}{286}\[\begin{pmatrix}0, & 0, & 0 \\ -1, & 1, & 0 \\ 0, & \mp 1, & \pm 1\end{pmatrix}\quad \begin{gathered}\pm,+,\pm; \\ \text{VI.}\end{gathered}\]

Von der zweiten Art wird also der \(\xi\)-Nachbar nur unter diesen letzten Umständen. Alsdann ist der Weg, um von \(\{a,g,l\}\) direkt zu den Nachbarn des \(\xi\)-Nachbars überzugehen, durch folgende Tabelle vorgezeichnet. Darin haben jedesmal die hingeschriebene Substitution, die daneben stehenden Einheiten und römischen Ziffern dieselbe Bedeutung für das gesuchte Parallelepipedum, wie die entsprechenden Zeichen oben für den \(\xi\)-Nachbar. Die Herleitung von \(m\), \(n\), \(\delta\) hat in den späteren Fällen nach derselben Regel wie im ersten Falle zu erfolgen.

\Head{\HeadMark{6-h178}{Algorithmus für den ξ-Nachbar des ξ-Nachbars}Algorithmus für den \(\xi\)-Nachbar des \(\xi\)-Nachbars.}
1) \(b-c>c\);
\[\begin{gathered}\left[\frac{\pm G}{F}\right]=M,\quad \left[\frac{\pm G+H}{F}\right]=N; \\ a-(b-c)M-cN=u,\quad -j+(l-k)M-lN=v; \\ b-c=u^0,\quad c=u',\quad l-k=v'.\end{gathered}\]
\[\begin{array}{llr|l|l|r} & & & m & n & \delta \\ \hline \text{1)} & u<u', & v>v' & M-1 & N+1 & +1 \\ \text{2)} & u<u', & v'>v>0 & M & N+1 & -1 \\ \text{3)} & u>u', & v>0 & M & N+1 & +1 \\ \text{4)} & u<u^0, & v<0 & M & N & +1 \\ \text{5)} & u>u^0, & v<0 & M+1 & N+1 & -1 \end{array}\]
\[\begin{pmatrix}0, & \mp\delta, & 0 \\ -1, & -\delta m, & 0 \\ \pm 1, & \pm\delta(m-n), & \mp\delta\end{pmatrix}\quad \begin{gathered}\pm 1,-\delta,\mp\delta; \\ \delta=+1,\text{ V.};\quad \delta=-1,\text{ III.}\end{gathered}\]

2) \(b-c<c\);
\[\begin{gathered}\left[\frac{\pm K+L}{J}\right]=M,\quad \left[\frac{\pm K}{L}\Sic{7}\right]=N; \\ a-cM-(b-c)N=u,\quad \pm f+hM-(g+h)N=v; \\ c=u^0,\quad b-c=u',\quad h=v'.\end{gathered}\]
\[\begin{pmatrix}0, & 0, & \mp\delta \\ 0, & -\delta, & -\delta n \\ \mp 1, & \pm\delta, & \mp\delta(m-n)\end{pmatrix}\quad \begin{gathered}\pm 1,-\delta,\mp\delta; \\ \delta=+1,\text{ IV.};\quad \delta=-1,\text{ II.}\end{gathered}\]
\emph{Der \(\eta\)-Nachbar des \(\xi\)-Nachbars} ist \(\{a,g,l\}\) selbst.

\NFolio{MK18}{287}\Head{\HeadMark{6-h181}{Algorithmus für den ζ-Nachbar des ξ-Nachbars}Algorithmus für den \(\zeta\)-Nachbar des \(\xi\)-Nachbars.}
1) \(k<l-k\);
\[\begin{gathered}\left[\frac{-H}{F}\right]=M,\quad \left[\frac{\mp G-H}{F}\right]=N; \\ j-(l-k)M-kN=u,\quad -a+(b-c)M-bN=v; \\ l-k=u^0,\quad k=u',\quad b-c=v'.\end{gathered}\]
\[\begin{pmatrix}0, & \mp\delta, & 0 \\ \delta, & -\delta(m-n), & -1 \\ 0, & \pm\delta m, & \pm 1\end{pmatrix}\quad \begin{gathered}\mp\delta,-\delta,\pm 1; \\ \delta=+1,\text{ IV.};\quad \delta=-1,\text{ I.}\end{gathered}\]

2) \(k>l-k\);
\[\text{2)}_1\quad j>k,\quad \begin{pmatrix}\pm 1, & 0, & 0 \\ 0, & 1, & 1 \\ \mp 1, & \mp 1, & 0\end{pmatrix}\quad \begin{gathered}\pm,+,\pm; \\ \text{II.}\end{gathered}\]

\(\text{2)}_2\) \(j<k\),
\[\text{im Falle III., 2): }\begin{pmatrix}-1, & 0, & 0 \\ -1, & -1, & 1 \\ 1, & 1, & 0\end{pmatrix}\quad \begin{gathered}-,-,+; \\ \text{V.}\end{gathered}\]
\[\text{im Falle IV., 2): }\begin{pmatrix}1, & 0, & 0 \\ 0, & -1, & 1 \\ 0, & -1, & 0\end{pmatrix}\quad \begin{gathered}+,-,-; \\ \text{V.}\end{gathered}\]

4. Es sei ein reeller algebraischer Zahlkörper dritten Grades \(\Theta\) gegeben, dessen konjugierte Körper \(\Theta'\), \(\Theta''\) ebenfalls reell sind, also mit einer \emph{positiven} Diskriminante \(D\). Es seien \(\alpha\), \(\beta\), \(\gamma\) drei ganze Zahlen aus \(\Theta\) von solcher Art, daß die Form \(\xi=\alpha x+\beta y+\gamma z\) für die rationalen ganzzahligen Werte von \(x\), \(y\), \(z\) \emph{alle} ganzen Zahlen aus \(\Theta\) darstellt; \(\eta=\xi'\) und \(\zeta=\xi''\) seien die konjugierten Formen zu \(\xi\) in den Körpern \(\Theta'\) und \(\Theta''\). Die Determinante von \(\xi\), \(\eta\), \(\zeta\) ist dann \(\sqrt{D}\), und zwar möge sie gleich dem positiven Werte dieser Wurzel angenommen werden, indem auch \(-\alpha\), \(-\beta\), \(-\gamma\) die Stelle von \(\alpha\), \(\beta\), \(\gamma\) übernehmen können. Das Produkt \(\xi\eta\zeta=Nm\xi\) ist eine Form in \(x\), \(y\), \(z\) mit lauter \emph{rationalen ganzzahligen} Koeffizienten von der Diskriminante \(D\). Wendet man auf diese Form eine Substitution \(P\) der zu \(\xi\), \(\eta\), \(\zeta\) gehörigen Kette an, so entsteht eine Form \(\varphi\), wieder mit rationalen ganzzahligen Koeffizienten, von der Diskriminante \(D\) oder 0, je nachdem die Determinante von \(P\) Eins oder Null ist; dabei ergeben sich aus den Ungleichungen 2.\Go{or-eq-158-1}{(1)} und 2.\Go{or-eq-158-2}{(2)} gewisse, nur von \(D\) abhängige obere Grenzen für die Beträge aller Koeffizienten in \(\varphi\). \emph{Es gehen danach aus \(Nm\xi\) durch die sämtlichen unendlich vielen Substitutionen \(P\) überhaupt nur eine endliche Anzahl verschiedener Formen} \NFolio{MK18}{288}\emph{\(\varphi\) hervor.} Unter einer \emph{Einheit} des Körpers \(\Theta\) soll eine \emph{ganze} Zahl aus \(\Theta\) mit der Norm 1 verstanden werden.

Es seien nun \(P\) und \(Q\) \emph{zwei verschiedene} Substitutionen der Kette zu \(\xi\), \(\eta\), \(\zeta\), welche \(\xi\eta\zeta\) in \emph{ein und dieselbe} Form \(\varphi\) transformieren. Durch \(P\) mögen \(\xi\), \(\eta\), \(\zeta\) in \(\Xi\), \(\mathrm{H}\), \(\mathrm{Z}\) übergehen; durch \(Q\) müssen dann \(\xi\), \(\eta\), \(\zeta\) in dieselben Formen bis auf Faktoren übergehen, und dabei kann mit Rücksicht auf die Ungleichungen 2.\Go{or-eq-158-2}{(2)} auch \emph{keine Änderung in der Reihenfolge der Formen} eintreten, so daß aus \(\xi\), \(\eta\), \(\zeta\) durch \(Q\) der Reihe nach wird \(\omega\Xi\), \(\omega'\mathrm{H}\), \(\omega''\mathrm{Z}\). Dabei erweisen sich dann \(\omega\), \(\omega'\), \(\omega''\) als konjugierte Zahlen aus den Körpern \(\Theta\), \(\Theta'\), \(\Theta''\) und hat man \(\omega\omega'\omega''=1\). Der Faktor \(\omega\) wird also eine Einheit darstellen, sowie er eine \emph{ganze} algebraische Zahl ist. Dies wird nun immer der Fall sein, wenn \(P\) und \(Q\) die Determinante 1 haben. Denn alsdann geht durch \(QP^{-1}\) das System \(\xi\), \(\eta\), \(\zeta\) in \(\omega\xi\), \(\omega'\eta\), \(\omega''\zeta\), und also, wenn \(E\) die identische Substitution, \(w\) einen unbestimmten Parameter bedeutet, durch \(QP^{-1}-wE\) (bei Anwendung einer bekannten Symbolik) \(\xi\), \(\eta\), \(\zeta\) in \((\omega-w)\xi\), \((\omega'-w)\eta\), \((\omega''-w)\zeta\) über; danach ist die Determinante von \(QP^{-1}-wE\) gleich \((\omega-w)(\omega'-w)(\omega''-w)\) und diese Relation erweist \(\omega\) als ganze Zahl.

Auf zwei verschiedene Substitutionen \(P\) und \(Q\) von der Determinante 1, welche \(Nm\xi\) in ein und dieselbe Form \(\varphi\) transformieren, wird man z. B. mit Hilfe einer hinreichend verlängerten solchen Reihe von äußersten Parallelepipeda kommen können, in welcher jedes Parallelepipedum der \(\xi\)-Nachbar des vorhergehenden ist. Dabei stellt sich dann offenbar eine Einheit \(\omega\) heraus, für welche von den Beträgen der Zahlen \(\omega\), \(\omega'\), \(\omega''\) der erste \(<1\), der zweite und dritte \(>1\) sind. Analog kann man eine Einheit \(\omega\) finden, für welche von diesen Beträgen der zweite \(<1\), der dritte und erste \(>1\), oder endlich der dritte \(<1\), der erste und zweite \(>1\) sind. Es leuchtet ein, daß von solchen drei Einheiten je zwei immer \emph{unabhängig}, d. h. nicht als Potenzen einer einzigen Einheit darstellbar sind.

Durch eine Substitution \(O\) von der Determinante 1 geht das Gitter immer in sich selbst über, und wird aus einem äußersten Parallelepipedum mit einer Substitution \(P\) daher wieder ein äußerstes Parallelepipedum, mit der Substitution \(O^{-1}P\), das freilich nicht derselben Kette anzugehören braucht. Ist andererseits \(\omega\) eine ganze Zahl aus \(\Theta\), so geht immer \(\omega\xi\) aus \(\xi\) durch eine bestimmte ganzzahlige Substitution \(O\) hervor; durch dieselbe geht dann \(\omega'\eta\) aus \(\eta\) und \(\omega''\zeta\) aus \(\zeta\) hervor, und wird dabei die Determinante von \(O\) also gleich \(\omega\omega'\omega''\), d. i. gleich 1, sowie \(\omega\) eine Einheit vorstellt. Daraus ersieht man nun: \emph{Ist \(\{\lambda,\mu,\nu\}\) irgendein äußerstes Parallelepipedum für \(\xi\), \(\eta\), \(\zeta\), \(P\) die dazu gehörige Substitution, \(\omega\) irgendeine Einheit aus \(\Theta\), \(O\) die ganzzahlige Substitution, welche \(\xi\) in \(\omega\xi\) transformiert,} \NFolio{MK18}{289}\emph{so ist auch \(\left\{\frac{\lambda}{|\omega|},\frac{\mu}{|\omega'|},\frac{\nu}{|\omega''|}\right\}\) immer ein äußerstes Parallelepipedum für \(\xi\), \(\eta\), \(\zeta\), es gehört dazu die Substitution \(O^{-1}P\) und transformiert diese \(Nm\xi\) in genau dieselbe Form \(\varphi\) wie \(P\).} Zwei in der hier erörterten Beziehung zueinander stehende äußerste Parallelepipeda mögen \emph{äquivalent} heißen.

Es entspringt daraus nun folgendes Verfahren, \emph{alle} Einheiten des Körpers \(\Theta\) zu finden. Man gehe von irgendeinem äußersten Parallelepipedum für \(\xi\), \(\eta\), \(\zeta\) aus, bilde die Form \(\varphi\) dazu, konstruiere einen Nachbar, bilde die Form \(\varphi\) für ihn, und man setze immer von den erhaltenen Parallelepipeda aus die Bildung von Nachbarn und der Formen \(\varphi\) dazu fort, soweit als dies angeht, ohne daß man zwei Parallelepipeda erster Art mit derselben Form \(\varphi\) und zudem beide mit zwei gleichbenannten Nachbarn in der Reihe hat. Man kommt so notwendig auf eine begrenzte Anzahl von äußersten Parallelepipeda, welche man eine \emph{Fundamentalreihe} für die zu \(\xi\), \(\eta\), \(\zeta\) gehörige Kette nennen kann. Man bilde nun für zwei unter den erhaltenen Parallelepipeda \(\{\lambda,\mu,\nu\}\), welchen dieselbe Form \(\varphi\) entspricht, immer den Quotienten aus ihren Parametern \(\lambda\); falls dieser eine ganze Zahl wird, stellt er, mit einem geeigneten Vorzeichen versehen, eine Einheit vor; man kommt so auf eine endliche Anzahl von Einheiten, aus welchen durch Multiplikation und Division alle vorhandenen Einheiten des Körpers \(\Theta\) abzuleiten sind. Es müssen sich nach dem Obigen darunter gewiß zwei unabhängige Einheiten finden, und kann man immer leicht auch zwei solche Einheiten ermitteln, aus welchen allein schon durch Multiplikation und Division \emph{alle} Einheiten hervorgehen.~---

Der in diesem Aufsatze dargelegte Algorithmus, um die Einheiten in einem kubischen Körper mit positiver Diskriminante zu finden, ist durchaus analog der Lösung der \Sp{Pell}schen Gleichung durch Bildung einer Periode reduzierter indefiniter binärer quadratischer Formen, wofern man die Reduktionsbedingungen von \Sp{Gauß} verwendet. Auf die kubischen Körper mit negativer Diskriminante kann ich an dieser Stelle nicht mehr eingehen.

Der einfachste Körper \(\Theta\) wird durch \(2\cos\frac{2\pi}{7}\) bestimmt\Fn{In der Abhandlung \emph{De la réduction des formes quadratiques ternaires positives et de son application aux irrationnelles du troisième degré} (Annales de l'École Normale supérieure, \(2^{\text{e}}\) série, supplément au tome IX) hat Herr L. \Sp{Charve} unter anderen Beispielen diesen Körper ebenfalls behandelt.}; \(\vartheta=2\cos\frac{2\pi}{7}\), \(\vartheta'=2\cos\frac{4\pi}{7}\), \(\vartheta''=2\cos\frac{6\pi}{7}\) sind drei konjugierte \emph{ganze} algebraische Zahlen; sie haben angenähert die Werte
\[\vartheta=1,25,\quad \vartheta'=-0,45,\quad \vartheta''=-1,80\] \NFolio{MK18}{290}und sind danach die Wurzeln der Gleichung
\[\vartheta^{3}+\vartheta^{2}-2\vartheta-1=0.\]
Die Diskriminante dieser Gleichung ist 49, also ein Quadrat, \(\Theta\) somit ein \Sp{Abel}scher Körper. Man hat
\[(\vartheta'-\vartheta)(\vartheta''-\vartheta)(\vartheta''-\vartheta')=-7,\]
und entnimmt daraus
\[\vartheta'=\vartheta^{2}-2,\quad \vartheta''=-\vartheta^{2}-\vartheta+1\]
und die aus diesen durch zyklische Permutation von \(\vartheta\), \(\vartheta'\), \(\vartheta''\) hervorgehenden Relationen. Man kann nun oben
\[\alpha,\beta,\gamma=-1,\quad -\vartheta,\quad -\vartheta^{2}\]
nehmen. Dann sind die Koeffizienten in \(\xi\), \(\eta\), \(\zeta\):
\[\begin{pmatrix} -1, & -1,25, & -1,55 \\ -1, & 0,45, & -0,20 \\ -1, & 1,80, & -3,25 \end{pmatrix}.\]
Es gehen jetzt \(-\xi\), \(-\eta\), \(\zeta\) durch
\[P=\begin{pmatrix} 0, & 1, & 1 \\ 1, & 0, & 0 \\ 0, & 0, & -1 \end{pmatrix}\]
in
\[\Phi=\begin{pmatrix} 1,25, & 1, & -0,55 \\ -0,45, & 1, & 0,80 \\ 1,80, & -1, & 2,25 \end{pmatrix}=\begin{pmatrix} \vartheta, & 1, & 1-\vartheta^{2} \\ \vartheta', & 1, & 1-\vartheta'^{2} \\ -\vartheta'', & -1, & -1+\vartheta''^{2} \end{pmatrix}\]
über. Dieses System \(\Phi\) genügt den Bedingungen 2. IV. und ist somit \(\{\vartheta,1,-1+\vartheta''^{2}\}=(\Phi)\) ein äußerstes Parallelepipedum zu \(\xi\), \(\eta\), \(\zeta\) und \(P\) die dazu gehörige Substitution. Es geht sodann \(\xi\eta\zeta\) durch \(P\) in
\[\varphi=-x^{3}-y^{3}-z^{3}+2x^{2}y+2y^{2}z+2z^{2}x+xy^{2}+yz^{2}+zx^{2}+xyz\]
über. Der Umstand, daß diese Form \(\varphi\) bei den zyklischen Permutationen von \(x\), \(y\), \(z\) ungeändert bleibt, setzt in Evidenz, daß \(\Theta\) ein Abelscher Körper ist. \emph{Man nimmt hier auch sofort eine charakteristische Eigenschaft aller in analoger Weise in bezug auf Abelsche Körper gebildeten Ketten wahr.}

Bei der Bestimmung des \(\xi\)-, wie des \(\eta\)-, wie des \(\zeta\)-Nachbars von \((\Phi)\) wird nun jedesmal die gleiche Regel Anwendung finden, hier die Regel für den Fall IV., 2), so daß diese Nachbarn sämtlich von der zweiten Art werden. Dabei wird aus \(\Phi\):
\NFolio{MK18}{291}\[\begin{aligned} \Psi&=\begin{pmatrix} 1, & -0,45, & -0,55 \\ -1, & 1,80, & -0,80 \\ -1, & -1,25, & 2,25 \end{pmatrix} \\ \Psi'&=\begin{pmatrix} 1,25, & -0,55, & -0,70 \\ -0,45, & 0,80, & -0,35 \\ -1,80, & -2,25, & 4,05 \end{pmatrix} \\ \Psi''&=\begin{pmatrix} 2,25, & -1, & -1,25 \\ -0,55, & 1, & -0,45 \\ -0,80, & -1, & 1,80 \end{pmatrix}, \end{aligned}\]
und \(\varphi\) geht jedesmal in dieselbe Form
\[\psi=x^{3}+y^{3}+z^{3}-x^{2}y-y^{2}z-z^{2}x-2xy^{2}-2yz^{2}-2zx^{2}+2\Sic{8}xyz\]
von der Diskriminante Null über. Der \(\xi\)-Parameter in den zugehörigen äußersten Parallelepipeda \((\Psi)\), \((\Psi')\), \((\Psi'')\) ist \(1\), \(\vartheta\), \(1+\vartheta\), und indem die Quotienten dieser Größen sich als ganze Zahlen erweisen, sind diese Parallelepipeda äquivalent. Nun ist umgekehrt \((\Phi)\) der \(\eta\)-, \(\zeta\)-, \(\xi\)-Nachbar von \((\Psi)\), \((\Psi')\), \((\Psi'')\) und werden daher alle Nachbarn von \((\Psi)\), \((\Psi')\), \((\Psi'')\) mit \((\Phi)\) äquivalente Parallelepipeda sein. In \((\Phi)\), \((\Psi)\), \((\Psi')\), \((\Psi'')\) hat man somit bereits eine Fundamentalreihe der zu \(\xi\), \(\eta\), \(\zeta\) gehörigen Kette erlangt, und man kommt zu dem Resultate, daß die Einheiten \(\vartheta\), \(\frac{-1}{1+\vartheta}=\vartheta'\), \(\frac{-1-\vartheta}{\vartheta}=\vartheta''\), zwischen denen noch die Beziehung \(\vartheta\vartheta'\vartheta''=1\) besteht, durch ihre Potenzen und deren Produkte alle Einheiten des Körpers \(\Theta\) ergeben. Es entsprechen diesen Einheiten die Transformationen
\[\begin{pmatrix} 0, & 1, & -1 \\ 1, & 0, & 0 \\ -1, & 0, & -1 \end{pmatrix},\quad \begin{pmatrix} 0, & 0, & 1 \\ 0, & -1, & -1 \\ 1, & -1, & 0 \end{pmatrix},\quad \begin{pmatrix} -1, & -1, & 0 \\ -1, & 0, & 1 \\ 0, & 1, & 0 \end{pmatrix}\]
der Form \(\varphi\) in sich selbst.~---

Mit leichten Modifikationen lassen sich die Sätze der Abschnitte 2. und 3. auch auf solche lineare Formen ausdehnen, durch welche die Null rational darstellbar ist. Für drei Formen von der besonderen Gestalt
\[x+ay+bz,\quad y+cz,\quad z\]
hat man offenbar immer in \(\{1,1,1\}\) ein äußerstes Parallelepipedum und damit einen ganz bestimmten Ausgangspunkt für die zu den Formen gehörige Kette. Aus den Sätzen dieses Abschnittes entnimmt man leicht, daß, wenn \(\alpha\), \(\beta\), \(\gamma\), \(\xi\), \(\eta\), \(\zeta\) die oben festgesetzte Bedeutung für den kubischen Körper \(\Theta\) haben, jede Substitution \(P\) der zu \(\xi\), \(\eta\), \(\zeta\) gehörenden Kette, in deren Parallelepipedum \(\{\lambda,\mu,\nu\}\) die Quotienten \(\frac{\mu}{\lambda}\), \(\frac{\nu}{\mu}\) gewisse Größen \NFolio{MK18}{292}übersteigen, auch in der zu den Formen
\[x+\frac{\beta}{\alpha}y+\frac{\gamma}{\alpha}z,\quad y+\frac{\alpha\gamma'-\alpha'\gamma}{\alpha\beta'-\alpha'\beta}z,\quad z\]
gehörigen Kette auftreten muß. Derjenige Satz, welcher diesem bei zwei linearen Formen entspricht, ist genau der Satz von \Sp{Lagrange}, daß für eine reelle quadratische Irrationalzahl die Entwicklung in einen gewöhnlichen Kettenbruch sich periodisch gestaltet.

Ich werde bei nächster Gelegenheit auf die Untersuchung dreier Formen von der Gestalt
\[x-az,\quad y-bz,\quad z,\]
worin \(a\), \(b\) beliebige reelle Größen sind, und eine andere, damit zusammenhängende und weit bemerkenswertere Verallgemeinerung dieses Satzes von \Sp{Lagrange} zurückkommen.

\Right{\Sp{Königsberg}, den 15. Oktober 1894.}
\selectlanguage{german}\frenchspacing
\UnitStart{7}{No. 7}{7. Lehrsätze über convexe Polyeder (1897)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1897), pp.~198--219. \href{https://www.mathnet.ru/eng/rm8872}{Russian translation by D. A. Raikov (1936)}.}
\PaperTitle{\NFolio{MK22}{198}Allgemeine Lehrsätze über die convexen Polyeder.}
\Center{Von}
\Center{Hermann Minkowski in Zürich.}
\Center{Vorgelegt von David Hilbert in der Sitzung vom 31. Juli 1897.}
Ein \Sp{convexer Körper} ist vollständig dadurch gekennzeichnet\Fn{Geometrie der Zahlen, I. Lieferung, Leipzig bei B. G. Teubner, 1896; S. 200. Ich habe dort die betreffenden Gebilde \Sp{nirgends concave} Körper genannt, hier will ich mich der kürzeren Bezeichnung \Sp{convex} bedienen.}, daß er eine abgeschlossene Punktmenge ist, innere Punkte besitzt, und daß jede gerade Linie, die innere Punkte von ihm aufnimmt, mit seiner Begrenzung stets zwei Punkte gemein hat (niemals mehr als zwei Punkte, falls auch die convexen Körper, die sich in's Unendliche erstrecken, mit in Betracht gezogen werden). Infolge dieses einfachen Charakters spielen diese Gebilde eine gewisse Rolle bei der Behandlung einiger partieller Differentialgleichungen, die in der mathematischen Physik auftreten. Neuerdings habe ich in dem Buche „Geometrie der Zahlen“ gezeigt, daß auch merkwürdige arithmetische Beziehungen sich an die convexen Körper knüpfen. Einen besonderen Reiz bieten die Sätze über convexe Körper noch durch den Umstand dar, daß sie in der Regel für diese ganze Kategorie von Gebilden ohne jede Ausnahme Geltung haben.

Der vorliegende Aufsatz entstand bei Gelegenheit von Versuchen, den folgenden Satz zu beweisen, den ich seit längerer Zeit vermuthete und dessen elementare Fassung nicht auf die Schwierigkeiten seiner Verificirung schließen läßt: Wenn aus einer endlichen Anzahl von lauter \Sp{Körpern}\Fn{Unter den „Körpern mit Mittelpunkt“ dürfen hier, wie aus \Go{or-7-tV}{Lehrsatz V} (S. 19) der Arbeit leicht ersichtlich ist, jedenfalls beliebige abgeschlossene Punktmengen mit Mittelpunkt, denen eine bestimmte Größe der Oberfläche zukommt, verstanden werden.} \Sp{mit Mittelpunkt}, \NFolio{MK22}{199}die unter einander nur in den Begrenzungen zusammenstoßen, sich ein \Sp{convexer} Körper aufbaut, so hat dieser stets ebenfalls einen Mittelpunkt.

Ich behandle hier nur diejenigen convexen Körper, die ihre ganze Begrenzung in einer endlichen Anzahl von Ebenen liegen haben und auch sich nicht in's Unendliche erstrecken; ich entwickele über die eindeutige Festlegung eines derartigen \Sp{Polyeders} unter Verwendung der \Sp{Inhalte seiner Seitenflächen} einige Theoreme, die durch ihren leicht verständlichen Inhalt und andererseits die zu ihrem Nachweise erforderlichen Methoden Beachtung verdienen. Diese Theoreme sowie ihre Ausdehnung auf beliebige convexe Körper werfen auch ein neues Licht auf die Eigenschaft der Kugel, unter allen Körpern von gleicher Oberfläche das größte Volumen zu besitzen.

\Head{\SecKey{7-s1}\HeadMark{7-h202}{§ 1. Vorbemerkungen}§ 1. Vorbemerkungen.}
1. Es seien rechtwinklige Coordinaten \(x\), \(y\), \(z\) zu Grunde gelegt. Wenn von einer Richtung \((\alpha, \beta, \gamma)\) gesprochen wird, so soll gemeint sein, daß \(\alpha\), \(\beta\), \(\gamma\) die Cosinus der Neigungswinkel der Richtung gegen die Richtungen der Coordinatenaxen sind. Es sei \(\mathfrak{P}\) ein \Sp{convexes Polyeder} mit \(n\) Seitenflächen, die in beliebiger Ordnung numerirt sein mögen. Es sei \(J\) das Volumen von \(\mathfrak{P}\), \(F_{\nu}\) (\(\nu=1, \ldots n\)) der Flächeninhalt der \(\nu^{\text{ten}}\) Seitenfläche, mithin \(O=F_1+\cdots+F_n\) die Größe der Oberfläche von \(\mathfrak{P}\). Es sei ferner \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) die Richtung einer auf der \(\nu^{\text{ten}}\) Seitenfläche nach dem \Sp{Aeußeren} von \(\mathfrak{P}\) hin errichteten Normalen. Die \(n\) Richtungen \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) sind verschieden und jedenfalls derart, daß darunter sich irgend drei \Sp{unabhängige} finden, d. h. daß sie nicht alle einer einzigen Ebene angehören können.

Es sei \(\mathfrak{p}\) irgend ein innerer Punkt von \(\mathfrak{P}\), und es sei \(p_{\nu}\) für \(\nu=1, \ldots n\) die Länge des von \(\mathfrak{p}\) auf die \(\nu^{\text{te}}\) Seitenfläche von \(\mathfrak{P}\) gefällten Perpendikels. Hält man den Punkt \(\mathfrak{p}\) und die Richtungen \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) fest, betrachtet hingegen die Längen \(p_{\nu}\) als veränderlich, so ändert sich das Polyeder \(\mathfrak{P}\) und mit ihm sein Volumen \(J\) gemäß der Differentialformel:
\[\EqKey{or-eq-204-1}dJ=F_1dp_1+\cdots+F_ndp_n. \tag{1}\]
Will man diese Formel auf den Unterschied des Volumens derjenigen zwei Polyeder anwenden, die aus \(\mathfrak{P}\) durch \Sp{Dilatation} vom Punkte \(\mathfrak{p}\) aus in allen Richtungen in einem Verhältnisse \(t:1\), beziehlich \(t+dt:1\) entstehen, so hat man \(F_{\nu}\) durch \(F_{\nu}t^2\) und \(dp_{\nu}\) \NFolio{MK22}{200}durch \(p_{\nu}dt\) zu ersetzen. Wird die hervorgehende Formel nach \(t\) zwischen 0 und 1 integrirt, so ergiebt sich
\[\EqKey{or-eq-204-2}3J=F_1p_1+\cdots+F_np_n. \tag{2}\]

Benutzen wir statt \(\mathfrak{p}\) irgend einen anderen Punkt in \(\mathfrak{P}\), der die relativen Coordinaten \(a\), \(b\), \(c\) in Bezug auf \(\mathfrak{p}\) haben mag, so haben wir \(p_{\nu}\) durch \(p_{\nu}-(a\alpha_{\nu}+b\beta_{\nu}+c\gamma_{\nu})\) zu ersetzen. Weil \(a\), \(b\), \(c\) innerhalb gewisser Grenzen beliebig sind, so führt die Formel \Go{or-eq-204-2}{(2)} zu
\[\EqKey{or-eq-205-3}\sum F_{\nu}\alpha_{\nu}=0, \quad \sum F_{\nu}\beta_{\nu}=0, \quad \sum F_{\nu}\gamma_{\nu}=0, \tag{3}\]
wo die Summen sich auf die Werthe \(\nu=1, \ldots n\) beziehen. Die \(n\) Richtungen \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) sind also weiter jedenfalls derart, daß diese drei Gleichungen \Go{or-eq-205-3}{(3)} eine Auflösung in \Sp{positiven} Größen \(F_{\nu}\) zulassen.

2. Es sei \((\alpha, \beta, \gamma)\) irgend eine Richtung und \(\Theta\) das \Sp{Maximum}, \(\vartheta\) das \Sp{Minimum} von \(\varphi=\alpha x+\beta y+\gamma z\) im Bereiche des Polyeders \(\mathfrak{P}\), so liegt \(\mathfrak{P}\) zwischen den zwei parallelen Ebenen \(\varphi=\vartheta\) und \(\varphi=\Theta\) eingeschlossen und kann \(\Theta-\vartheta=d\) als die \Sp{Breite} des Polyeders in der Richtung \((\alpha, \beta, \gamma)\) bezeichnet werden. Projicirt man die gesammte Oberfläche des Polyeders senkrecht auf die Ebene \(\varphi=\vartheta\), so wird von der Projection ein gewisses Polygon in dieser Ebene im ganzen Inneren doppelt überlagert, und ist danach der Flächeninhalt dieses Polygons gewiß \(<\frac{1}{2}O\). Sodann schließt derjenige Cylinder, der senkrecht auf diesem Polygon steht und die Höhe \(d\) hat, so daß er von der Ebene \(\varphi=\vartheta\) bis zur Ebene \(\varphi=\Theta\) reicht, das Polyeder \(\mathfrak{P}\) ganz in sich ein, und daraus folgt
\[\EqKey{or-eq-206-4}\frac{1}{2}Od>J. \tag{4}\]

Es sei \(\mathfrak{s}\) der \Sp{Schwerpunkt} von \(\mathfrak{P}\) und \(s\) sein Abstand von der Ebene \(\varphi=\Theta\). Nimmt man irgend einen Punkt aus \(\mathfrak{P}\) in der Ebene \(\varphi=\vartheta\), so zerlegt sich das Polyeder \(\mathfrak{P}\) in die Pyramiden, welche diesen Punkt als Spitze und die einzelnen, nicht durch ihn gehenden Seitenflächen von \(\mathfrak{P}\) als Grundflächen haben; diese Pyramiden stoßen unter einander nur in den Begrenzungen zusammen. Da in einer Pyramide der Abstand des Schwerpunkts von der Basis \(1/4\) der Höhe beträgt, so hat in jeder dieser Pyramiden der Schwerpunkt von der Ebene \(\varphi=\Theta\) einen Abstand \(\geqq\frac{1}{4}d\), und daher ist auch \(s\geqq\frac{1}{4}d\); mit Hülfe von \Go{or-eq-206-4}{(4)} folgt daher
\[s>\frac{J}{2O}. \tag{5}\]

Da dieses Resultat für jede beliebige Richtung \((\alpha, \beta, \gamma)\) gilt, \NFolio{MK22}{201}so ist danach die Kugel vom Radius \(\frac{J}{2O}\) mit \(\mathfrak{s}\) als Mittelpunkt ganz im Inneren von \(\mathfrak{P}\) enthalten; daraus folgt
\[J>\frac{4\pi}{3}\left(\frac{J}{2O}\right)^3, \quad \frac{O^3}{J^2}>\frac{\pi}{6}.\]

Betrachtet man weiter irgend einen Punkt aus \(\mathfrak{P}\) in der Ebene \(\varphi=\vartheta\), irgend einen Punkt aus \(\mathfrak{P}\) in der Ebene \(\varphi=\Theta\) und dazu den größten Kreis dieser Kugel in der parallelen Ebene \(\varphi=\Theta-s\), so enthält das Polyeder mit diesem Kreis und den zwei Punkten sogleich die zwei Kegel, welche die Fläche dieses Kreises als Basis und ihre Spitze beziehlich in jenen zwei Punkten haben; daraus folgt
\[\EqKey{or-eq-209-6}\frac{1}{3}\pi\left(\frac{J}{2O}\right)^2d<J. \tag{6}\]

Ersetzt man \((\alpha, \beta, \gamma)\) durch \((-\alpha, -\beta, -\gamma)\), so vertauschen sich die Rollen der Ebenen \(\varphi=\vartheta\) und \(\varphi=\Theta\), und anstatt \(s\geqq\frac{1}{4}d\) gewinnt man die weitere Ungleichung \(s\leqq\frac{3}{4}d\).

Die Werthe von \(s\) und \(d\) für die Richtung \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) mögen \(s_{\nu}\) und \(d_{\nu}\) heißen. Für einen beliebigen Punkt \(\mathfrak{p}\) im Inneren von \(\mathfrak{P}\) gilt offenbar stets
\[\EqKey{or-eq-211-7}p_{\nu}<d_{\nu}. \tag{7}\]
Nimmt man endlich für den Punkt \(\mathfrak{p}\), auf den sich \Go{or-eq-204-2}{(2)} bezieht, den Schwerpunkt \(\mathfrak{s}\) des Polyeders, so zeigt sich, daß der größte unter den Abstäuden\Sic{9} \(s_{\nu}\) vorkommende Werth \(\geqq\frac{3J}{O}\) sein muß. Verbindet man diesen Umstand mit \(s_{\nu}\leqq\frac{3}{4}d_{\nu}\) und mit der Ungleichung \Go{or-eq-209-6}{(6)}, so folgt
\[\frac{O^3}{J^2}>\frac{\pi}{3}. \tag{8}\]

3. Als \Sp{convexen Bereich} will ich überhaupt jede abgeschlossene Punktmenge bezeichnen, zu der mit irgend zwei Punkten stets auch die ganze sie verbindende Strecke gehört; ein \Sp{convexer Körper} bedeutet dann einen solchen convexen Bereich, der auch \Sp{innere} Punkte enthält, d. h. nicht ganz in einer Ebene gelegen ist.

Unter einer \Sp{Stützebene} eines convexen Bereichs verstehe ich eine Ebene, die nicht zu beiden Seiten von sich Punkte des Bereichs liegen hat und selbst mindestens einen Punkt des Bereichs enthält. Ein convexer Bereich besitzt durch jeden Punkt \NFolio{MK22}{202}seiner Begrenzung wenigstens eine Stützebene. Wenn ferner ein convexer Bereich sich \Sp{nicht in's Unendliche} erstreckt, giebt es zu jeder Richtung \((\alpha, \beta, \gamma)\) eine und nur eine Stützebene des Bereichs mit dieser Richtung als Normale und so, daß auf \Sp{der} Seite der Ebene, nach welcher die Richtung weist, kein Punkt des Bereichs liegt. Die Gleichung der betreffenden Stützebene ist \(\alpha x+\beta y+\gamma z=r^*\), wenn \(r^*\) das \Sp{Maximum} von \(\alpha x+\beta y+\gamma z\) im Bereiche bedeutet.~---

Es seien jetzt irgend \(n\) verschiedene Richtungen \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) für \(\nu=1, \ldots n\) gegeben, so, daß darunter drei unabhängige sich finden und daß die drei Gleichungen
\[\EqKey{or-eq-214-9}\sum H_{\nu}\alpha_{\nu}=0, \quad \sum H_{\nu}\beta_{\nu}=0, \quad \sum H_{\nu}\gamma_{\nu}=0 \tag{9}\]
eine Lösung in \Sp{positiven} Werthen \(H_{\nu}\) zulassen. Dann läßt sich zunächst zeigen, daß es jedenfalls ein Polyeder giebt mit \(n\) Seitenflächen, bei welchem jene Richtungen als die der äußeren Normalen der Flächen auftreten. In der That, durch die \(n\) Ungleichungen
\[\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z-1\leqq 0 \quad (\nu=1, \ldots n) \tag{10}\]
wird ein convexer Bereich \(\Pi\) definirt. Die \(n\) Ebenen \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z=1\) sind Tangentialebenen der Kugel \(x^2+y^2+z^2\leqq 1\). Also enthält \(\Pi\) diese Kugel, und es wird die Begrenzung des Bereichs \(\Pi\) von \(n\), aber nicht schon von weniger Stützebenen geliefert. Ist jetzt \(x\), \(y\), \(z\) ein Punkt aus \(\Pi\), so stellt \(p_{\nu}=1-\alpha_{\nu}x-\beta_{\nu}y-\gamma_{\nu}z\) die Länge des von \(x\), \(y\), \(z\) auf die \(\nu^{\text{te}}\) jener Ebenen gefällten Perpendikels vor; unter Verwendung der vorausgesetzten Lösung von \Go{or-eq-214-9}{(9)} folgt dann \(\sum H_{\nu}p_{\nu}=\sum H_{\nu}\). Da die Größen \(H_{\nu}\) alle \(>0\) sind, ergiebt sich hieraus, daß die Längen \(p_{\nu}\) nicht über eine gewisse Grenze hinausgehen. Da nun unter jenen \(n\) Ebenen sich drei solche finden, die sich nur in einem Punkte schneiden, ist danach \(\Pi\) in einem gewissen Parallelepipedum enthalten und kann sich also nicht in's Unendliche erstrecken; somit ist \(\Pi\) ein Polyeder, das der gestellten Forderung entspricht. Das Volumen von \(\Pi\) werde \(=\frac{1}{\varrho^3}\) gesetzt.

Wir bezeichnen die Linearform \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z\) mit \(\varphi_{\nu}\). Es seien nun \(r_{\nu}\) für \(\nu=1, \ldots n\) irgend welche \(n\) Größen \(\geqq 0\), und es sei etwa \(r\) der größte darunter vorkommende Werth; dann wird durch
\[\varphi_{\nu}-r_{\nu}\leqq 0 \quad (\nu=1, \ldots n) \tag{11}\]
ein convexer Bereich --- er heiße \(\mathfrak{P}(r_{\nu})\) --- definirt, der ganz in \NFolio{MK22}{203}demjenigen Polyeder liegt, welches durch Dilatation des Polyeders \(\Pi\) vom Nullpunkte aus im Verhältnisse \(r:1\) entsteht. Es kann \(\mathfrak{P}(r_{\nu})\) ein Polyeder mit \(n\) oder mit weniger Seitenflächen von nicht verschwindenden Inhalten werden oder auch sich auf die Fläche eines convexen Polygons in einer Ebene oder auf eine Strecke oder gar auf den Nullpunkt allein reduciren.

Wenn \(\mathfrak{P}(r_{\nu})\) nicht ein Polyeder mit \(n\) Polygonen als Begrenzung wird, so brauchen nicht alle \(n\) Ebenen \(\varphi_{\nu}=r_{\nu}\) wirklich Punkte der Begrenzung des Polyeders zu enthalten. Es sei allgemein \(r_{\nu}^*\) das \Sp{Maximum} von \(\varphi_{\nu}\) im Bereiche \(\mathfrak{P}(r_{\nu})\), so ist jedenfalls \(r_{\nu}^*\leqq r_{\nu}\) und dann \(\mathfrak{P}(r_{\nu})\) identisch mit \(\mathfrak{P}(r_{\nu}^*)\); die Ebenen \(\varphi_{\nu}=r_{\nu}^*\) sind nunmehr sämmtlich Stützebenen dieses Bereichs. Die so bestimmten Größen \(r_{\nu}^*\) mögen \Sp{tangentiale Parameter} von \(\mathfrak{P}(r_{\nu})\) heißen.

Ein solcher Bereich \(\mathfrak{P}(r_{\nu})\) wird nun, da er sich nicht in's Unendliche erstreckt, stets ein bestimmtes Volumen \(J=J(r_{\nu})\) besitzen, wobei jedenfalls
\[\EqKey{or-eq-217-12}J\leqq\left(\frac{r}{\varrho}\right)^3 \tag{12}\]
sein wird; ferner wird das Gebiet von \(\mathfrak{P}(r_{\nu})\) in der Ebene \(\varphi_{\nu}=r_{\nu}^*\), welches allgemein die \(\nu^{\text{te}}\) \Sp{Seitenfläche} von \(\mathfrak{P}(r_{\nu})\) genannt werden möge, einen bestimmten Flächeninhalt \(F_{\nu}\) besitzen; es kann \(J\) und jedes \(F_{\nu}\) auch Null sein. Diese Größen \(J\) und \(F_{\nu}\) (\(\nu=1, \ldots n\)) sind offenbar im ganzen durch \(r_1\geqq 0\), \(\ldots\) \(r_n\geqq 0\) definirten Gebiete \Sp{stetige} Functionen von \(r_1\), \(\ldots\) \(r_n\).

Wenn für \(\mathfrak{P}(r_{\nu})\) alle Größen \(F_{\nu}>0\) ausfallen, sind die Werthe \(r_{\nu}\) ohne Weiteres tangentiale Parameter. --- Sind für zwei Bereiche \(\mathfrak{P}(q_{\nu})\) und \(\mathfrak{P}(r_{\nu})\) die Systeme \(q_{\nu}\) und \(r_{\nu}\) tangentiale Parameter, so stellen für \(\mathfrak{P}((1-t)q_{\nu}+tr_{\nu})\), wenn \(0<t<1\) ist, die Werthe \((1-t)q_{\nu}+tr_{\nu}\) ebenfalls tangentiale Parameter vor. Daraus ist zu erkennen, daß die Menge derjenigen Systeme \(r_{\nu}\), welche tangentiale Parameter sind, einen convexen Körper in der \(n\)-fachen Mannigfaltigkeit aller Systeme \(r_{\nu}\) bilden. Die Begrenzung dieses Körpers wird von einer endlichen Anzahl von Stützebenen geliefert, die sämmtlich durch den Punkt \(r_1=0\), \(\ldots\) \(r_n=0\) gehen, sodaß der Körper ein Kegel mit diesem Punkte als Spitze ist; derselbe ist leicht mittelst seiner Kanten zu charakterisiren, doch gehe ich auf diese Untersuchung, die für das Folgende entbehrlich ist, nicht weiter ein. --- Wenn von zwei Bereichen \(\mathfrak{P}(q_{\nu})\) und \(\mathfrak{P}(r_{\nu})\), von denen keiner sich auf den Nullpunkt allein reducire, der eine aus dem anderen durch \Sp{Dilatation und Translation} hervorgeht, \NFolio{MK22}{204}d. h. beide \Sp{ähnlich und ähnlich gelegen} sind, so besteht zwischen ihren tangentialen Parametern \(q_{\nu}^*\) und \(r_{\nu}^*\) ein System von Gleichungen
\[q_{\nu}^*=a\alpha_{\nu}+b\beta_{\nu}+c\gamma_{\nu}+dr_{\nu}^* \tag{13}\]
mit bestimmten Werthen \(a\), \(b\), \(c\), \(d\); dabei ist noch stets \(d>0\); wenn \(J(r_{\nu})>0\) ist, hat man \(d=\frac{\sqrt[3]{J(q_{\nu})}}{\sqrt[3]{J(r_{\nu})}}\).

\Head{\SecKey{7-s2}\HeadMark{7-h219}{§ 2. Die Grundlagen der Untersuchung}§ 2. Die Grundlagen der Untersuchung.}
4. Herr Hermann \Sp{Brunn}\Fn{\Sp{Ueber Ovale und Eiflächen}, S. 23, Inaugural-Dissertation, München 1887; \Sp{Ueber Curven ohne Wendepunkte}, S. 50, Habilitationsschrift, München 1889.} hat den folgenden Satz entwickelt: Wenn ein convexer Körper durch drei parallele Ebenen \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) geschnitten wird, von denen die mittlere \(\mathfrak{B}\) den Abstand zwischen \(\mathfrak{A}\) und \(\mathfrak{C}\) im Verhältnisse \(t:1-t\) theilt, und es haben die Schnittfiguren des Körpers in \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) die Flächeninhalte \(A\), \(B\), \(C\), so besteht die Ungleichung
\[\sqrt{B}\geqq(1-t)\sqrt{A}+t\sqrt{C};\]
dabei gilt hier das Zeichen \(=\) nur dann, wenn der Theil des Körpers zwischen den Ebenen \(\mathfrak{A}\) und \(\mathfrak{C}\) sei es ein Cylinder, sei es ein Kegelstumpf mit den Grundflächen in diesen Ebenen, sei es ein Kegel mit der Grundfläche in der einen und der Spitze in der anderen dieser Ebenen ist. Eine entsprechende Eigenschaft der ebenen convexen Figuren ist sehr einfach einzusehen, und die Methode von \Sp{Brunn} zum Nachweis jener Ungleichung ist wesentlich ein Schluß von 2 auf 3 Dimensionen, wobei die Schnitte des convexen Körpers mit allen denjenigen Ebenen zu Hülfe genommen werden, welche die Schnittfigur in \(\mathfrak{A}\) in einer Schaar paralleler Linien schneiden und gleichzeitig die Schnittfigur in \(\mathfrak{C}\) jedesmal in zwei Stücke von gleichem Verhältniß der Flächeninhalte wie die Schnittfigur in \(\mathfrak{A}\) zerlegen. Besondere Schwierigkeiten macht die strenge Erledigung der Grenzfälle, in welchen das Zeichen \(=\) in jener Ungleichung eintritt\Fn{Geometrie der Zahlen, §§ 56--57. --- H. \Sp{Brunn}, Referat über eine Arbeit: Exacte Grundlagen für eine Theorie der Ovale, Sitzungsber. d. math.-physik. Classe der bayer. Akad. d. Wiss. 1894, Bd. XXIV, S. 101.}.

\Sp{Brunn} hat auch bereits bemerkt, daß die eben erwähnten \NFolio{MK22}{205}Sätze sich auf convexe Körper in Mannigfaltigkeiten von mehr als drei Dimensionen ausdehnen lassen. Die hierzu erforderlichen Entwickelungen sind vollständig und in analytischer Form in den §§ 56--57 meiner „Geometrie der Zahlen“ auseinandergesetzt.

5. Hier nun werden uns die betreffenden Sätze für eine Mannigfaltigkeit von 4 Dimensionen dienlich sein; diese lassen sich auch leicht als Sätze über convexe Körper in 3 Dimensionen fassen. Ich gehe wieder nur auf die Behandlung von Polyedern ein.

Es seien die \(n\) Richtungen \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) für \(\nu=1, \ldots n\) wie in 3. beschaffen, und es sollen alle dort erklärten Bezeichnungen für sie Verwendung finden. Es seien \(q_{\nu}\) (\(\nu=1, \ldots n\)) und \(r_{\nu}\) (\(\nu=1, \ldots n\)) zwei Systeme von jedesmal \(n\) Größen \(\geqq 0\), so wird durch
\[0\leqq t\leqq 1, \quad \alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z-(1-t)q_{\nu}-tr_{\nu}\leqq 0, \quad (\nu=1, \ldots n)\]
ein convexer Bereich in der Mannigfaltigkeit der vier Variabeln \(x\), \(y\), \(z\), \(t\) definirt. Liegt dieser Bereich ganz in einer dreidimensionalen Ebene, so sind alle Größen \(J((1-t)q_{\nu}+tr_{\nu})\) für \(0\leqq t\leqq 1\) gleich Null. Anderenfalls haben wir, wenn wir den in Rede stehenden Satz auf die Schnitte dieses Bereichs mit \Sp{den} drei Ebenen anwenden, die durch \(t=0\), durch \(t=1\) und durch einen beliebigen Werth \(t>0\) und \(<1\) bestimmt sind, für letzteren Werth \(t\) die Ungleichung zu verzeichnen:
\[\EqKey{or-eq-223-14}\sqrt[3]{J((1-t)q_{\nu}+tr_{\nu})}\geqq(1-t)\sqrt[3]{J(q_{\nu})}+t\sqrt[3]{J(r_{\nu})}; \tag{14}\]
des Weiteren tritt, wenn wir noch die \(q_{\nu}\) für \(\mathfrak{P}(q_{\nu})\) und die \(r_{\nu}\) für \(\mathfrak{P}(r_{\nu})\) als tangentiale Parameter voraussetzen, in dieser Ungleichung insbesondere das Gleichheitszeichen dann und nur dann ein, wenn alle \(q_{\nu}\) oder alle \(r_{\nu}\) Null sind oder die Bereiche \(\mathfrak{P}(q_{\nu})\) und \(\mathfrak{P}(r_{\nu})\) aus einander durch Dilatation und Translation hervorgehen, also Beziehungen
\[q_{\nu}=a\alpha_{\nu}+b\beta_{\nu}+c\gamma_{\nu}+dr_{\nu} \quad (d>0)\]
statthaben.~---

Sind \(J(q_{\nu})\) und \(J(r_{\nu})\) beide \(>0\) und wird \(\frac{\sqrt[3]{J(q_{\nu})}}{\sqrt[3]{J(r_{\nu})}}=d\) gesetzt, so geht \Go{or-eq-223-14}{(14)} vermöge der Substitution \(\frac{(1-t)d}{t}=\frac{1-\tau}{\tau}\) bei Multiplication mit \(\frac{\tau}{t}\) in
\[\sqrt[3]{J((1-\tau)\frac{q_{\nu}}{d}+\tau r_{\nu})}\geqq(1-\tau)\sqrt[3]{J\left(\frac{q_{\nu}}{d}\right)}+\tau\sqrt[3]{J(r_{\nu})}=\sqrt[3]{J(r_{\nu})}\] \NFolio{MK22}{206}über. Man erkennt daraus, daß die Ungleichung \Go{or-eq-223-14}{(14)} wesentlich auf den einfacheren Satz hinausläuft: Hat man \(J(q_{\nu})=J(r_{\nu})\), so gilt für \(0<t<1\) stets \(J((1-t)q_{\nu}+tr_{\nu})\geqq J(r_{\nu})\).

6. Wir schreiben nun \(\sqrt[3]{J((1-t)q_{\nu}+tr_{\nu})}=j(t)\). Diese Function \(j(t)\) ist im Intervalle \(0\leqq t\leqq 1\) eine stetige Function von \(t\), und aus der allgemein aufgefassten Regel \Go{or-eq-223-14}{(14)} geht des Weiteren
\[\EqKey{or-eq-225-15}j(t)\geqq\frac{t_1-t}{t_1-t_0}j(t_0)+\frac{t-t_0}{t_1-t_0}j(t_1) \tag{15}\]
für \(0\leqq t_0<t<t_1\leqq 1\) hervor. Diese Ungleichung lehrt, daß, wenn wir \(t\), \(u\) als Parallelcoordinaten eines Punktes in einer zweidimensionalen Ebene \(\mathfrak{E}\) deuten, durch \(0\leqq t\leqq 1\), \(u=j(t)\), kurz ausgedrückt, ein nach der Seite der wachsenden \(u\) hin \Sp{convexer Zug} in dieser Ebene geliefert wird; derselbe kann auch geradlinige Strecken aufweisen oder selbst eine einzige Strecke sein.

Nun wollen wir speciell annehmen, daß die \(q_{\nu}\) und die \(r_{\nu}\) und somit auch alle Systeme \((1-t)q_{\nu}+tr_{\nu}\) für \(0\leqq t\leqq 1\) tangentiale Parameter sind und weder alle \(q_{\nu}\) noch alle \(r_{\nu}\) Null sind, noch auch \(\mathfrak{P}(q_{\nu})\) und \(\mathfrak{P}(r_{\nu})\) aus einander durch Dilatation und Translation hervorgehen. Dann gilt nach den Ausführungen in 5. in der Ungleichung \Go{or-eq-225-15}{(15)} stets das Zeichen \(>\) und enthält daher der ebengenannte convexe Zug keine geradlinige Strecke. Es sei \(J\) das Volumen, \(F_{\nu}\) der Flächeninhalt der \(\nu^{\text{ten}}\) Seitenfläche von \(\mathfrak{P}((1-t)q_{\nu}+tr_{\nu})\) und \(t\) dabei irgend ein Werth \(>0\) und \(<1\); aus der Gleichung \Go{or-eq-204-1}{(1)} entnimmt man dann leicht, daß durch
\[(1-\overline{t})(F_1q_1+\cdots+F_nq_n)+\overline{t}(F_1r_1+\cdots+F_nr_n)=3J^{\frac{2}{3}}\overline{u},\]
\(\overline{t}\), \(\overline{u}\) als Coordinaten eines variabeln Punktes in \(\mathfrak{E}\) gedacht, die einzige vorhandene Tangente an diesen convexen Zug im Punkte \(t\), \(u=j(t)\) dargestellt wird. Der Schnittpunkt dieser Tangente mit der Geraden \(\overline{t}=1\) hat die Ordinate
\[\overline{u}=\frac{F_1r_1+\cdots+F_nr_n}{3J^{\frac{2}{3}}};\]
nach der Natur \Sp{eines nach der Seite der wachsenden \(u\) hin convexen Zuges ohne geradlinige Strecken} wird daher der Ausdruck
\[\EqKey{or-eq-226-16}\frac{F_1r_1+\cdots+F_nr_n}{3J^{\frac{2}{3}}}, \tag{16}\]
(in welchem \(r_1\), \(\ldots\) \(r_n\) fest und \(J\), \(F_1\), \(\ldots\) \(F_n\) mit \(t\) variabel sind), \NFolio{MK22}{207}eine \Sp{mit wachsendem \(t\)} von \(t=0\) bis \(t=1\) \Sp{beständig abnehmende Function} von \(t\) sein. Insbesondere also wird dieser Ausdruck für \(t=0\) stets größer als für \(t=1\), d. h. \(>J^{\frac{1}{3}}\) sein.

\Head{\SecKey{7-s3}\HeadMark{7-h227}{§ 3. Die einer Kugel umbeschriebenen Polyeder}§ 3. Die einer Kugel umbeschriebenen Polyeder.}
7. Nehmen wir speciell alle Größen \(r_{\nu}=1\), also für \(\mathfrak{P}(r_{\nu})\) das Polyeder \(\Pi\) aus 3., so geht der Ausdruck \Go{or-eq-226-16}{(16)} in
\[\frac{O}{3J^{\frac{2}{3}}}\]
über, wo \(J\) das Volumen, \(O=F_1+\cdots+F_n\) die Gesammtoberfläche von \(\mathfrak{P}((1-t)q_{\nu}+t)\) darstellt. Für das Polyeder \(\Pi\) ist zufolge \Go{or-eq-204-2}{(2)}: \(3J=O\), also, wenn das Volumen von \(\Pi\) wie in der Zeile vorher\Sic{10} mit \(\frac{1}{\varrho^3}\) bezeichnet wird, \(\frac{O}{3J^{\frac{2}{3}}}=\frac{1}{\varrho}\).

Mit Bezug auf \Sp{die} Fälle, in welchen \(\frac{O^3}{J^2}\) in der unbestimmten Form \(\frac{0}{0}\) erscheint, sei Folgendes bemerkt. Hat ein Bereich \(\mathfrak{P}(p_{\nu})\) ein Volumen \(J>0\) und sind die \(p_{\nu}\) tangentiale Parameter, so gilt nach \Go{or-eq-211-7}{(7)} und \Go{or-eq-209-6}{(6)} für ihn stets \(p_{\nu}<\frac{12}{\pi}J^{\frac{1}{3}}\left(\frac{O^3}{J^2}\right)^{\frac{2}{3}}\). Läßt man nun die \(p_{\nu}\) als tangentiale Parameter sich stetig verändern und nach Grenzwerthen convergiren, die nicht sämmtlich Null sind, während \(J\) dabei nach Null convergire, so wird daher das Verhältniß \(\frac{O^3}{J^2}\) dabei stets \Sp{über jede Grenze hinaus} wachsen, selbst wenn auch \(O\) zugleich nach Null convergirt.

Die hier erlangten Resultate sprechen wir folgendermaßen aus:

\SecKey{7-tI}\Sp{Lehrsatz I. Es seien \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) für \(\nu=1, \ldots n\) irgend \(n\) verschiedene Richtungen so, daß darunter drei unabhängige sind und die Gleichungen}
\[\sum H_{\nu}\alpha_{\nu}=0, \quad \sum H_{\nu}\beta_{\nu}=0, \quad \sum H_{\nu}\gamma_{\nu}=0\]
\Sp{eine Auflösung in \(n\) positiven Größen \(H_{\nu}\) zulassen. Dann und nur dann existiren Polyeder \(\mathfrak{P}\) mit \(n\) oder weniger Seitenflächen, bei welchen die Richtungen der äußeren Normalen der Flächen zu jenen \(n\) Richtungen gehören. Unter diesen Polyedern giebt es} \NFolio{MK22}{208}\Sp{solche mit \(n\) Flächen, die Kugeln umbeschrieben sind; es sind dies diejenigen, welche dem Polyeder \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z\leqq 1\) (\(\nu=1, \ldots n\)) ähnlich und ähnlich gelegen sind. Unter allen Polyedern \(\mathfrak{P}\) haben diese letzteren das Minimum von \(\frac{O^3}{J^2}\), des Verhältnisses der dritten Potenz der Oberfläche zum Quadrat des Volumens.}

\Sp{Ist ferner \(\mathfrak{P}_0\) ein beliebiges unter den Polyedern \(\mathfrak{P}\), das nicht zu den eben erwähnten speciellen Polyedern gehört, und construirt man zu den \(n\) Stützebenen von \(\mathfrak{P}_0\) mit den Richtungen \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) als äußeren Normalen Parallelebenen in einem Abstande \(l\) nach dem Aeußeren des Polyeders hin, so begrenzen diese ein gewisses Polyeder \(\mathfrak{P}_l\); dann ist für diese Polyeder \(\mathfrak{P}_l\) die Function \(\frac{O^3}{J^2}\) eine mit wachsendem \(l\) beständig abnehmende, und sie convergirt für \(l=\infty\) nach jenem Minimumwerthe von \(\frac{O^3}{J^2}\).}

Dilatirt man vom Nullpunkte aus ein jedes Polyeder \(\mathfrak{P}_l\) zu einem Polyeder \(\overline{\mathfrak{P}}_l\) mit einer Oberfläche \(=\frac{3}{\varrho^3}\), so ist für diese Polyeder \(\overline{\mathfrak{P}}_l\) \Sp{das Volumen eine mit \(l\) beständig wachsende Größe}, und es deckt sich \(\overline{\mathfrak{P}}_{\infty}\) mit \(\Pi\).

Der erste Theil des \Go{or-7-tI}{Lehrsatzes I} ist bereits von Herrn L. \Sp{Lindelöf}\Fn{Propriétés générales des polyèdres qui, sous une étendue superficielle donnée, renferment le plus grand volume, Math. Ann. Bd. 2, S. 150. --- Mémoire couronné par l'Académie Royale des Sciences de Berlin du prix Steiner en 1880.} durch interessante, ganz andersartige Betrachtungen bewiesen worden. Hier hat sich nicht allein die betreffende Maximumeigenschaft des Polyeders \(\Pi\) herausgestellt, es hat sich zugleich für jedes Polyeder \(\mathfrak{P}\), das nicht \(\Pi\) ähnlich und ähnlich gelegen ist, ein ganz bestimmter einfacher Uebergang zu einem Polyeder dieser Art ergeben, wobei das Verhältniß \(\frac{O^3}{J^2}\) beständig abnimmt und nach seinem Minimumwerthe convergirt.

Wenn man in derselben Weise, wie wir soeben die Ungleichung \Go{or-eq-223-14}{(14)} und die Bemerkungen über das Eintreten des Gleichheitszeichens in ihr behandelt haben, von den entsprechenden Sätzen über beliebige convexe Körper Gebrauch macht, so kommt man zu den Sätzen:

\NFolio{MK22}{209}\Sp{Unter allen convexen Körpern besitzen die Kugeln das Minimum von \(\frac{O^{3}}{J^{2}}\). Ist \(\mathfrak{K}_{0}\) ein convexer Körper, der keine Kugel vorstellt, und construirt man zu jeder Stützebene von \(\mathfrak{K}_{0}\) eine parallele Ebene im Abstande \(l\) auf der dem Körper abgewandten Seite der Ebene, so begrenzen diese sämmtlichen Parallelebenen jedesmal wieder einen convexen Körper \(\mathfrak{K}_{l}\); dann ist für diese Körper \(\mathfrak{K}_{l}\) die Function \(\frac{O^{3}}{J^{2}}\) eine mit wachsendem \(l\) beständig abnehmende, und sie convergirt für \(l=\infty\) nach ihrem Werthe für Kugeln. Während für eine Kugel \(O^{3}=36\pi J^{2}\) gilt, besteht danach für jeden convexen Körper, der keine Kugel ist, die bekannte Ungleichung \(O^{3}>36\pi J^{2}\).}

Die Begrenzung von \(\mathfrak{K}_{l}\) wird von der \Sp{äusseren Parallelfläche} im Abstande \(l\) zur Begrenzung von \(\mathfrak{K}_{0}\) gebildet, und an diese Bemerkung knüpft sich leicht eine Ausdehnung der letzten Sätze auch auf nicht convexe Körper, wie ich bei einer anderen Gelegenheit auseinandersetzen will.

\Head{\SecKey{7-s4}\HeadMark{7-h238}{§ 4. Bestimmung eines convexen Polyeders unter Verwendung der Größen der Seitenflächen}§ 4. Bestimmung eines convexen Polyeders unter Verwendung der Größen der Seitenflächen.}
8. Es mögen alle Bezeichnungen wie in 5. Geltung haben, und man setze allgemein \(\sqrt[3]{J(r_{\nu})}=\psi(r_{\nu})\); die Ungleichung \Go{or-eq-223-14}{(14)} geht dann in
\[\EqKey{or-eq-239-17}\psi((1-t)q_{\nu}+tr_{\nu})\geqq(1-t)\psi(q_{\nu})+t\psi(r_{\nu})\tag{17}\]
über. Es sei nun \(\mathfrak{W}\) in der Mannigfaltigkeit der \(n+1\) Variabeln \(r_{1}\), \(\ldots\) \(r_{n}\), \(w\) der durch
\[r_{1}\geqq 0,\ldots r_{n}\geqq 0,\quad 0\leqq w\leqq\psi(r_{\nu})\]
definirte Bereich. Aus \Go{or-eq-239-17}{(17)} ist zu ersehen, daß mit irgend zwei Punkten, die diesem Bereiche \(\mathfrak{W}\) angehören, stets jeder Punkt der sie verbindenden Strecke zu ihm gehört. Da überdies wegen der Stetigkeit von \(\psi(r_{\nu})\) als Function der \(r_{\nu}\) dieser Bereich in jener Mannigfaltigkeit eine abgeschlossene Punktmenge ist, so stellt er einen \Sp{convexen Körper} in derselben vor, freilich einen solchen, der sich auch in's Unendliche erstreckt. Wegen der Beziehung \(\psi(tr_{\nu})=t\psi(r_{\nu})\) (\(t\geqq 0\)) ist \(\mathfrak{W}\) ein Kegel mit der Spitze im Nullpunkte \(r_{1}=0\), \(\ldots\) \(r_{n}=0\).

\NFolio{MK22}{210}Es sei weiter \(\mathfrak{V}\) die Menge der durch
\[r_{1}\geqq 0,\ldots r_{n}\geqq 0,\quad w=\psi(r_{\nu})\]
definirten Punkte. Die \Sp{Begrenzung} von \(\mathfrak{W}\) wird von den Punkten aus \(\mathfrak{W}\), für welche \(w=0\) ist, und zudem von der Menge \(\mathfrak{V}\) gegildet\Sic{11}. Nach der Natur eines convexen Körpers giebt es daher durch jeden Punkt von \(\mathfrak{V}\) mindestens eine (\(n\)-dimensionale) \Sp{Stützebene} an \(\mathfrak{W}\), also eine Ebene, die \(\mathfrak{W}\) ganz auf einer Seite liegen hat, abgesehen von den Punkten aus \(\mathfrak{W}\), die sie selbst enthält.

Sind \(p_{1}\), \(\ldots\) \(p_{n}\) lauter Werthe \(>0\), und ist \(J\) das Volumen, \(F_{\nu}\) der Flächeninhalt der \(\nu^{\text{ten}}\) Seitenfläche von \(\mathfrak{P}(p_{\nu})\), so besitzt, wie man leicht aus der Gleichung \Go{or-eq-204-1}{(1)} erkennt, die Menge \(\mathfrak{V}\) im Punkte \(r_{1}=p_{1}\), \(\ldots\) \(r_{n}=p_{n}\), \(w=\psi(p_{\nu})\) die durch die Gleichung
\[3J^{\frac{2}{3}}w=F_{1}r_{1}+\cdots+F_{n}r_{n}\]
dargestellte Ebene als \Sp{Tangentialebene}. Diese Ebene ist somit die einzige Ebene durch den Punkt, welche überhaupt Stützebene an \(\mathfrak{W}\) sein könnte, und demnach gilt dann für jeden beliebigen Punkt \(r_{1}\), \(\ldots\) \(r_{n}\), \(w\) in \(\mathfrak{W}\) stets
\[\EqKey{or-eq-241-18}3J^{\frac{2}{3}}w\leqq F_{1}r_{1}+\cdots+F_{n}r_{n}.\tag{18}\]

9. Wir können nunmehr den folgenden Lehrsatz beweisen:

\SecKey{7-tII}\Sp{Lehrsatz II. Es seien \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) für \(\nu=1,\ldots n\) irgend \(n\) Richtungen, unter denen sich drei unabhängige finden, und \(F_{\nu}\) für \(\nu=1,\ldots n\) irgend \(n\) gegebene positive Größen so, daß}
\[\sum F_{\nu}\alpha_{\nu}=0,\quad\sum F_{\nu}\beta_{\nu}=0,\quad\sum F_{\nu}\gamma_{\nu}=0\]
\Sp{ist, endlich sei \(\mathfrak{o}\) irgend ein gegebener Punkt; dann existirt stets ein und nur ein convexes Polyeder mit \(\mathfrak{o}\) als Schwerpunkt und mit \(n\) Seitenflächen, wobei je eine Seitenfläche die Richtung \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) als äußere Normale und \(F_{\nu}\) als Flächeninhalt hat.}

\Sp{Beweis.} Wir setzen der Einfachheit halber \(\mathfrak{o}\) als den Nullpunkt der Coordinaten voraus. Wir machen in Bezug auf die gegebenen \(n\) Richtungen \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) von den in 3. und 8. eingeführten Bezeichnungen Gebrauch und bilden dazu gemäß 8. die Punktmengen \(\mathfrak{W}\) und \(\mathfrak{V}\) in einer \(n+1\) fachen Mannigfaltigkeit.

Zunächst wollen wir annehmen, daß ein Bereich \(\mathfrak{P}(p_{\nu})\) je mit \(F_{\nu}\) als Größe der \(\nu^{\text{ten}}\) Seitenfläche und mit \(\mathfrak{o}\) als Schwerpunkt bereits bekannt ist, und wir beweisen, daß es nicht noch einen \Sp{anderen} Bereich derselben Art geben kann. Da alle \(F_{\nu}>0\) sein sollen, \NFolio{MK22}{211}stellen die \(p_{\nu}\) gewiß \Sp{tangentiale Parameter} vor; da sie jedenfalls nicht alle Null sind, folgt aus \Go{or-eq-204-2}{(2)}: \(J(p_{\nu})>0\), und da nunmehr der Schwerpunkt gewiß ein \Sp{innerer} Punkt in \(\mathfrak{P}(p_{\nu})\) ist, fallen die Größen \(p_{\nu}\) sämmtlich \(>0\) aus. Nach \Go{or-eq-241-18}{(18)} gilt für ein jedes System \(r_{1}\geqq 0\), \(\ldots\) \(r_{n}\geqq 0\), da alsdann \(r_{1}\), \(\ldots\) \(r_{n}\), \(w=\psi(r_{\nu})\) ein Punkt in \(\mathfrak{W}\) ist, stets
\[3(\psi(p_{\nu}))^{2}\psi(r_{\nu})\leqq F_{1}r_{1}+\cdots+F_{n}r_{n}.\]
Jetzt sei \(\mathfrak{P}(q_{\nu})\) gleichfalls ein Bereich mit \(\mathfrak{o}\) als Schwerpunkt und \(F_{\nu}\) als Größe der \(\nu^{\text{ten}}\) Seitenfläche, so ist \(F_{1}q_{1}+\cdots+F_{n}q_{n}=3(\psi(q_{\nu}))^{3}\) und folgt daher mit Rücksicht auf die vorstehende Ungleichung \(\psi(p_{\nu})\leqq\psi(q_{\nu})\). Genau so würde \(\psi(q_{\nu})\leqq\psi(p_{\nu})\) hervorgehen und also müßte zunächt\Sic{12} \(\psi(p_{\nu})=\psi(q_{\nu})\) sein. Dann würde also der Punkt \(r_{1}=q_{1}\), \(\ldots\) \(r_{n}=q_{n}\), \(w=\psi(q_{\nu})\) in der Stützebene
\[3(\psi(p_{\nu}))^{2}w=F_{1}r_{1}+\cdots+F_{n}r_{n}\]
durch den Punkt \(r_{1}=p_{1}\), \(\ldots\) \(r_{n}=p_{n}\), \(w=\psi(p_{\nu})\) an \(\mathfrak{W}\) liegen. Mit diesen zwei Punkten in einer Stützebene müßte die ganze sie verbindende Strecke zur Begrenzung von \(\mathfrak{W}\), also zu \(\mathfrak{V}\), gehören; es würde demnach in der Ungleichung
\[\psi((1-t)p_{\nu}+tq_{\nu})\geqq(1-t)\psi(p_{\nu})+t\psi(q_{\nu})\quad\text{ für }0<t<1\]
stets das Gleichheitszeichen gelten. Dies hätte nach den Bemerkungen bei \Go{or-eq-223-14}{(14)} zur Folge, daß das System \(q_{\nu}\) von der Form
\[q_{\nu}=a\alpha_{\nu}+b\beta_{\nu}+c\gamma_{\nu}+dp_{\nu}\]
mit einem Coefficienten \(d>0\) wäre. Dabei wäre nun \(d\) das Verhältniß \(\sqrt[3]{J(q_{\nu})}:\sqrt[3]{J(r_{\nu})}\Sic{13}\), also \(=1\), und da auch die Schwerpunkte von \(\mathfrak{P}(p_{\nu})\) und \(\mathfrak{P}(q_{\nu})\) übereinstimmen sollen, so hätte man weiter \(a=0\), \(b=0\), \(c=0\); also wäre \(\mathfrak{P}(q_{\nu})\) nicht von \(\mathfrak{P}(p_{\nu})\) verschieden.

Ich will jetzt den Schnitt von \(\mathfrak{W}\) durch die Ebene \(w=1\) mit \(\mathfrak{W}'\) bezeichnen. Ferner bedeute \(\frac{1}{\varrho^{3}}\) das Volumen des speciellen Polyeders \(\mathfrak{P}(r_{\nu}=1)\); der Punkt \(r_{1}=\varrho\), \(\ldots\) \(r_{n}=\varrho\), \(w=1\) liegt dann in \(\mathfrak{W}'\) und \(\mathfrak{V}\). Es mögen nun irgend welche positive Werthe \(F_{\nu}\) von der im Lehrsatze angegebenen Beschaffenheit vorausgesetzt werden; es sei \(F\) das Minimum unter diesen Werthen. Für jeden Punkt \(r_{1}=r_{1}'\), \(\ldots\) \(r_{n}=r_{n}'\), \(w=1\) in \(\mathfrak{W}'\) gilt dann, wenn \(r'\) das Maximum unter den Werthen \(r_{\nu}'\) bedeutet, mit Rücksicht auf \Go{or-eq-217-12}{(12)}:
\[\EqKey{or-eq-246-19}F_{1}r_{1}'+\cdots+F_{n}r_{n}'\geqq Fr'\geqq F\varrho\sqrt[3]{J(r_{\nu}')}\geqq F\varrho.\tag{19}\]
Für den Punkt \(r_{1}'=\varrho\), \(\ldots\) \(r_{n}'=\varrho\), \(w=1\) in \(\mathfrak{W}'\) wird \(F_{1}r_{1}'+\cdots+F_{n}r'\Sic{14}=(\sum F_{\nu})\varrho\).

\NFolio{MK22}{212}Nun wird durch die Bedingung \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'\leqq(\sum F_{\nu})\varrho\) aus \(\mathfrak{W}'\) ein bestimmter convexer Bereich ausgesondert, in dem für alle Coordinaten \(r_{\nu}'\) obere Grenzen bestehen. In diesem endlichen Bereich wird der Ausdruck \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'\) ein bestimmtes Minimum besitzen, das zufolge \Go{or-eq-246-19}{(19)} jedenfalls \(>0\) ausfallen wird und welches \(3l^{2}\) heißen möge. Es sei \(r_{1}=p_{1}'\), \(\ldots\) \(r_{n}=p_{n}'\), \(w=1\) ein Punkt aus \(\mathfrak{W}'\), in dem dieses Minimum eintritt. Dieses Minimum ist zugleich das Minimum von \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'\) im ganzen Bereiche \(\mathfrak{W}'\), und also gilt in \(\mathfrak{W}'\) stets \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'\geqq 3l^{2}\) und somit im Bereiche \(\mathfrak{W}\), der ein Kegel mit der Spitze im Nullpunkte ist, stets \(F_{1}r_{1}+\cdots+F_{n}r_{n}\geqq 3l^{2}w\). Die Ebene
\[\EqKey{or-eq-247-20}F_{1}r_{1}+\cdots+F_{n}r_{n}=3l^{2}w\tag{20}\]
ist nunmehr eine Stützebene durch den Punkt \(r_{1}=p_{1}'\), \(\ldots\) \(r_{n}=p_{n}'\), \(w=1\) an \(\mathfrak{W}\), dieser Punkt somit jedenfalls ein Punkt aus \(\mathfrak{V}\), mithin das Volumen von \(\mathfrak{P}(p_{\nu}')\) gleich 1. Es seien \(a\), \(b\), \(c\) die Coordinaten des Schwerpunkts von \(\mathfrak{P}(p_{\nu}')\) und allgemein
\[q_{\nu}'=p_{\nu}'-a\alpha_{\nu}-b\beta_{\nu}-c\gamma_{\nu},\]
so sind wegen \(J(p_{\nu}')=1\) alle Größen \(q_{\nu}'>0\); es entsteht nun \(\mathfrak{P}(q_{\nu}')\) durch Translation aus \(\mathfrak{P}(p_{\nu}')\) und hat den Nullpunkt \(\mathfrak{o}\) als Schwerpunkt. Wegen der für die Größen \(F_{\nu}\) vorausgesetzten drei linearen Gleichungen liegt auch der Punkt \(r_{1}=q_{1}'\), \(\ldots\) \(r_{n}=q_{n}'\), \(w=1\) in der Ebene \Go{or-eq-247-20}{(20)}. Da durch diesen Punkt nur eine Stützebene an \(\mathfrak{W}\) geht, so leuchtet ein, daß für das Polyeder \(\mathfrak{P}(q_{\nu}')\) der Inhalt der \(\nu^{\text{ten}}\) Seitenfläche \(=\frac{F_{\nu}}{l^{2}}\) ausfällt. Das Polyeder \(\mathfrak{P}(lq_{\nu}')\) ist dann ein solches mit \(F_{\nu}\) als Größe der \(\nu^{\text{ten}}\) Seitenfläche und \(\mathfrak{o}\) als Schwerpunkt, trägt mithin genau den im Lehrsatze geforderten Charakter.

10. Es seien die \(n\) Richtungen \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) wieder so beschaffen, daß der Bereich \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z\leqq 1\) sich nicht in's Unendliche erstreckt, und es seien \(F_{\nu}\) (\(\nu=1,\ldots n\)) irgend \(n\) Größen \(\geqq 0\), so daß \(\sum F_{\nu}\alpha_{\nu}=0\), \(\sum F_{\nu}\beta_{\nu}=0\), \(\sum F_{\nu}\gamma_{\nu}=0\) ist. Es sollen diese Größen nicht sämmtlich Null sein, sodaß \(F_{1}+\cdots+F_{n}=O>0\) ist; sie brauchen aber jetzt nicht sämmtlich \(>0\) zu sein.

Wir betrachten diejenigen Richtungen \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\), zu denen ein \(F_{\nu}>0\) gegeben ist. Haben wir \Sp{erstens} den Fall, daß unter diesen Richtungen schon drei unabhängige vorkommen, so giebt es nach dem \Go{or-7-tII}{Lehrsatze II} unter den Bereichen \(\mathfrak{P}(r_{\nu})\) zu den gegebenen \(n\) Richtungen ein und nur ein Polyeder \(\mathfrak{P}(p_{\nu})\) je mit \(F_{\nu}\) als Größe der \(\nu^{\text{ten}}\) Seitenfläche für \(\nu=1,\ldots n\) und noch mit \NFolio{MK22}{213}beliebigem Schwerpunkte; wir wollen dann unter \(\mathrm{J}(F_{\nu})\) das Volumen dieses Polyeders verstehen. \Sp{Zweitens} mögen dagegen alle jene Richtungen \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\), für welche ein \(F_{\nu}>0\) gegeben ist, einer einzigen Ebene \(\mathrm{E}\) angehören. Nähern wir uns dann dem gegebenen Systeme \(F_{\nu}\) irgendwie vermittelst solcher Systeme \(F_{\nu}^{(0)}\), die dem zuerst genannten Falle entsprechen, und construiren für diese jedesmal das zugehörige Polyeder \(\mathfrak{P}(p_{\nu}^{(0)})\) wie soeben, so convergirt für diese Polyeder \(\mathfrak{P}(p_{\nu}^{(0)})\) die senkrechte Projection ihrer Oberfläche auf die Ebene \(\mathrm{E}\) schließlich nach Null; es wird damit für diese Polyeder auch die kleinste unter ihren \Sp{Breiten} \(d\) (s. 2) in den Richtungen dieser Ebene und zufolge der Formel \Go{or-eq-206-4}{(4)}: \(\frac{1}{2}Od>J\) also auch \(\mathrm{J}(F_{\nu}^{(0)})\) stets nach Null convergiren. In diesem zweiten Falle setzen wir demgemäß \(\mathrm{J}(F_{\nu})=0\). Endlich werde, wenn alle Größen \(F_{\nu}=0\) sind, ebenfalls \(\mathrm{J}(F_{\nu})=0\) gesetzt.

Auf solche Weise ist nun für jedes System \(F_{\nu}\) in dem durch
\[\EqKey{or-eq-250-21}F_{\nu}\geqq 0,\quad\sum F_{\nu}\alpha_{\nu}=0,\quad\sum F_{\nu}\beta_{\nu}=0,\quad\sum F_{\nu}\gamma_{\nu}=0\tag{21}\]
definirten Bereiche der Werth \(\mathrm{J}(F_{\nu})\) eindeutig festgelegt und stellt dieser Werth, wie aus dem \Go{or-7-tII}{Lehrsatze II} und den eben gemachten Bemerkungen leicht ersichtlich ist, eine stetige Function der \(F_{\nu}\) in diesem ganzen Bereiche vor.

Wir setzen nun \((\mathrm{J}(F_{\nu}))^{\frac{2}{3}}=\Psi(F_{\nu})\). Dann gilt, wenn \(G_{\nu}\) und \(H_{\nu}\) (\(\nu=1,\ldots n\)) irgend zwei Systeme in dem Bereiche \Go{or-eq-250-21}{(21)} sind und noch \(\Psi(H_{\nu})>0\) ist, für jeden Werth \(t>0\) und \(<1\) stets
\[\Psi((1-t)G_{\nu}+tH_{\nu})\geqq(1-t)\Psi(G_{\nu})+t\Psi(H_{\nu}),\]
und zwar tritt das Zeichen \(=\) hier nur dann ein, wenn \(G_{1}:\ldots:G_{n}=H_{1}:\ldots:H_{n}\) ist.

Daß in dem zuletzt bezeichneten Falle diese Ungleichung und zwar mit dem Zeichen \(=\) erfüllt ist, leuchtet ohne Weiteres ein. Nehmen wir nun an, es sei nicht \(G_{1}:\ldots:G_{n}=H_{1}:\ldots:H_{n}\). Nach \Go{or-eq-241-18}{(18)} gilt für jedes System von Größen \(r_{\nu}\geqq 0\) stets
\[\EqKey{or-eq-252-22}G_{1}r_{1}+\cdots+G_{n}r_{n}\geqq 3\Psi(G_{\nu})\psi(r_{\nu}),\tag{22}\]
\[\EqKey{or-eq-252-23}H_{1}r_{1}+\cdots+H_{n}r_{n}\geqq 3\Psi(H_{\nu})\psi(r_{\nu}).\tag{23}\]
Wegen \(\Psi(H_{\nu})>0\) und \(t>0\) giebt es ein bestimmtes Polyeder \(\mathfrak{P}(p_{\nu})\) mit \((1-t)G_{\nu}+tH_{\nu}\) als Größe der \(\nu^{\text{ten}}\) Seitenfläche und dem Nullpunkt als Schwerpunkt. Für dieses Polyeder hat man dann
\[((1-t)G_{1}+tH_{1})p_{1}+\cdots+((1-t)G_{n}+tH_{n})p_{n}=3\Psi((1-t)G_{\nu}+tH_{\nu})\psi(p_{\nu}).\]
Es sind dabei die \(p_{\nu}\) sämmtlich \(>0\) und geht daher durch den Punkt \(r_{1}=p_{1}\), \(\ldots\) \(r_{n}=p_{n}\), \(w=\psi(p_{\nu})\) nur eine Stützebene an \(\mathfrak{W}\); \NFolio{MK22}{214}nun gelten die Ungleichungen \Go{or-eq-252-22}{(22)}, \Go{or-eq-252-23}{(23)} auch für \(r_{1}=p_{1}\), \(\ldots\) \(r_{n}=p_{n}\); aus dem eben angeführten Grunde und weil nicht
\[(1-t)G_{1}+tH_{1}:\ldots:(1-t)G_{n}+tH_{n}=H_{1}:\ldots:H_{n}\]
ist, hat dabei in der zweiten jedenfalls das Zeichen \(>\) statt. Man erhält somit aus ihnen
\[((1-t)G_{1}+tH_{1})p_{1}+\cdots+((1-t)G_{n}+tH_{n})p_{n}>3((1-t)\Psi(G_{\nu})+t\Psi(H_{\nu}))\psi(p_{\nu});\]
der Vergleich dieser Relation mit der davor angegebenen liefert unmittelbar die zu beweisende Ungleichung.

Es sei jetzt \(O\) eine beliebige positive Größe. Unter allen Polyedern \(\mathfrak{P}(r_{\nu})\) mit einer Gesammtoberfläche \(=O\) giebt es, wie schon in 7. ausgeführt wurde, ein, bis auf Translationen völlig bestimmtes Polyeder wirklich mit \(n\) Seitenflächen, welches einer Kugel umbeschrieben ist. Es sei \(\Phi_{\nu}\) die Größe der \(\nu^{\text{ten}}\) Seitenfläche bei diesem Polyeder. Ist dann \(F_{\nu}\) (\(\nu=1,\ldots n\)) irgend ein, von dem Systeme der \(\Phi_{\nu}\) (\(\nu=1,\ldots n\)) verschiedenes System von Größen \(\geqq 0\) im Bereiche \Go{or-eq-250-21}{(21)} und gleichfalls mit der Summe \(F_{1}+\cdots+F_{n}=\mathrm{O}\), so gilt nach dem \Go{or-7-tI}{Lehrsatze I} stets \(\Psi(F_{\nu})<\Psi(\Phi_{\nu})\). Betrachtet man nun \(t\), \(u\) als Parallelcoordinaten in einer Ebene und faßt die Punkte \(0\leqq t\leqq 1\), \(u=\Psi((1-t)F_{\nu}+t\Phi_{\nu})\) in's Auge, so bilden diese Punkte nach den vorhin gewonnenen Ungleichungen daselbst einen nach der Seite der wachsenden \(u\) hin convexen Zug, und nach der eben gemachten Bemerkung hat dabei \(u\) für \(t=1\) seinen größten Werth. Nach der Natur eines solchen Zuges muß nun, wenn auf demselben \(u\) zugleich mit \(t\) am größten ist, auf seiner ganzen Ausdehnung \(u\) mit abnehmendem \(t\) beständig abnehmen. Danach stellt \(\mathrm{J}((1-t)F_{\nu}+t\Phi_{\nu})\) im Intervalle \(0\leqq t\leqq 1\) eine mit wachsendem \(t\) beständig wachsende Function vor. Damit ist ein sehr bemerkenswerther \Sp{neuer Proceß} gefunden, um \Sp{von einem beliebigen der Polyeder \(\mathfrak{P}(r_{\nu})\), welches nicht einer Kugel und zwar mit \(n\) Berührungen umbeschrieben ist, zu einem Polyeder \(\mathfrak{P}(r_{\nu})\) dieser besonderen Art überzugehen so, daß die Oberfläche sich nicht ändert und das Volumen beständig wächst.}

\Head{\SecKey{7-s5}\HeadMark{7-h254}{§ 5. Convexe Körper mit Mittelpunkt}§ 5. Convexe Körper mit Mittelpunkt.}
11. Es sei jetzt \(n\) eine gerade Zahl \(=2m\) und die \(2m\) Richtungen \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) (\(\nu=1,\ldots 2m\)) sollen aus \(m\) Paaren entgegengesetzter Richtungen bestehen. Sowie sich unter diesen \(2m\) Richtungen drei unabhängige finden, was wir jetzt voraussetzen wollen, \NFolio{MK22}{215}zeigt sich bereits, daß der Bereich \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z-1\leqq 0\) (\(\nu=1,\ldots n\)) ganz im Endlichen liegt; denn es begrenzen alsdann die sechs Ebenen \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z=1\) zu diesen drei Richtungen und den drei ihnen entgegengesetzten ein Parallelepipedum, welches jenen Bereich ganz in sich schließt.

Es sei
\[\EqKey{or-eq-256-24}\alpha_{m+\mu}=-\alpha_{\mu},\ \beta_{m+\mu}=-\beta_{\mu},\ \gamma_{m+\mu}=-\gamma_{\mu}\quad(\mu=1,\ldots m).\tag{24}\]
Wir wollen nun von den Bereichen \(\mathfrak{P}(r_{\nu})\) zu den \(2m\) gegebenen Richtungen nur diejenigen betrachten, bei welchen \(r_{m+\mu}=r_{\mu}\) für \(\mu=1,\ldots m\) ist; einen solchen Bereich bezeichnen wir durch \(\mathfrak{P}\{r_{\mu}\}\), er ist stets ein Bereich mit dem Nullpunkt als \Sp{Mittelpunkt}, und haben wir dabei stets \(F_{m+\mu}=F_{\mu}\) (\(\mu=1,\ldots m\)), unter \(F_{\nu}\) die Größe der \(\nu^{\text{ten}}\) Seitenfläche des Bereichs verstanden. Bezeichnen wir das Volumen von \(\mathfrak{P}\{r_{\mu}\}\) mit \(J\{r_{\mu}\}\), so folgt aus \Go{or-eq-223-14}{(14)} sogleich
\[\sqrt[3]{J\{(1-t)q_{\mu}+tr_{\mu}\}}\geqq(1-t)\sqrt[3]{J\{q_{\mu}\}}+t\sqrt[3]{J\{r_{\mu}\}},\]
und auch die Bemerkungen über das Eintreten des Gleichheitszeichens in \Go{or-eq-223-14}{(14)} sind sinngemäß auf diese Ungleichung zu übertragen. Setzen wir \(\sqrt[3]{J\{r_{\mu}\}}=\psi\{r_{\mu}\}\), so ist danach der durch
\[r_{1}\geqq 0,\ldots r_{m}\geqq 0,\quad 0\leqq w\leqq\psi\{r_{\mu}\}\]
definirte Bereich in der Mannigfaltigkeit der \(m+1\) Variabeln \(r_{1}\), \(\ldots\) \(r_{m}\), \(w\) ein \Sp{convexer Körper}; und durch jeden Punkt, wo \(r_{1}>0\), \(\ldots\) \(r_{m}>0\), \(w=\psi\{r_{\mu}\}\) ist, giebt es stets nur eine Stützebene an diesen Körper.

Erwägen wir nun, daß für beliebige \(2m\) Größen \(F_{\nu}\geqq 0\) (\(\nu=1,\ldots 2m\)), bei welchen \(F_{m+\mu}=F_{\mu}\) (\(\mu=1,\ldots m\)) ist, wegen \Go{or-eq-256-24}{(24)} die Gleichungen \(\sum F_{\nu}\alpha_{\nu}=0\), \(\sum F_{\nu}\beta_{\nu}=0\), \(\sum F_{\nu}\gamma_{\nu}=0\) stets erfüllt sind, so gelangen wir durch ganz entsprechende Ueberlegungen wie in 9. zu dem Satze:

\SecKey{7-tIII}\Sp{Lehrsatz III. Es seien \((\alpha_{\mu},\beta_{\mu},\gamma_{\mu})\) für \(\mu=1,\ldots m\) irgend \(m\) verschiedene Richtungen, von denen auch keine zwei einander entgegengesetzt sind und unter denen sich drei unabhängige finden, ferner seien \(F_{\mu}\) für \(\mu=1,\ldots m\) irgend \(m\) positive Größen, und \(\mathfrak{o}\) ein gegebener Punkt; dann giebt es stets ein und nur ein convexes Polyeder mit \(\mathfrak{o}\) als Mittelpunkt und mit \(2m\) paarweise parallelen Seitenflächen, von denen je ein Paar als Richtungen der äußeren Normalen} \NFolio{MK22}{216}\Sp{\((\alpha_{\mu},\beta_{\mu},\gamma_{\mu})\) und \((-\alpha_{\mu},-\beta_{\mu},-\gamma_{\mu})\) und als Größe der Seitenfläche \(F_{\mu}\) haben.}

Wir ziehen hieraus und aus \Go{or-7-tII}{Lehrsatz II} sogleich die weitere Folgerung:

\SecKey{7-tIV}\Sp{Lehrsatz IV. Ein convexes Polyeder mit einer geraden Anzahl von Seitenflächen, wobei diese paarweise parallel und von gleichem Flächeninhalt sind, ist stets ein Polyeder mit Mittelpunkt.}

Denn es sei \(n=2m\) die Anzahl der Seitenflächen des Polyeders, \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) für \(\nu=1,\ldots n\) die Richtung der äußeren Normalen, \(F_{\nu}\) die Größe seiner \(\nu^{\text{ten}}\) Seitenfläche, und man habe \(\alpha_{m+\mu}=-\alpha_{\mu}\), \(\beta_{m+\mu}=-\beta_{\mu}\), \(\gamma_{m+\mu}=-\gamma_{\mu}\), \(F_{m+\mu}=F_{\mu}\) (\(\mu=1,\ldots m\)), endlich sei \(\mathfrak{o}\) der Schwerpunkt des Polyeders. Nach dem \Go{or-7-tII}{Lehrsatze II} kann es überhaupt nur \Sp{ein} convexes Polyeder, also nur das vorgelegte geben, bei welchem alle die eben erwähnten Stücke in der betreffenden Weise eintreten; andererseits ist nach \Go{or-7-tIII}{Lehrsatz III} zu diesen Stücken speciell ein convexes Polyeder mit \(\mathfrak{o}\) als Mittelpunkt vorhanden; mithin ist das vorgelegte Polyeder nothwendig ein Polyeder mit Mittelpunkt.

12. Wir können weiter den Satz aufstellen:

\SecKey{7-tV}\Sp{Lehrsatz V. Wenn irgend welche} (nicht nothwendig convexe) \Sp{Polyeder in endlicher Anzahl, von denen jedes einen Mittelpunkt hat und die unter einander nur in Punkten der Begrenzungen zusammenstoßen, durch ihre Vereinigung ein convexes Polyeder erfüllen, so hat dieses zusammengesetzte convexe Polyeder stets ebenfalls einen Mittelpunkt.}

Denn betrachten wir irgend eine Seitenfläche \(\mathfrak{F}\) dieses so zusammengesetzten convexen Polyeders \(\mathfrak{P}\). Es sei \((\alpha,\beta,\gamma)\) die Richtung der äußeren Normale von \(\mathfrak{F}\). Unter den Einzelpolyedern, deren Vereinigung \(\mathfrak{P}\) vorstellt, finden sich dann nothwendig ebenfalls solche, welche sei es eine, sei es mehrere Seitenflächen mit \((\alpha,\beta,\gamma)\) als Richtung der äußeren Normalen darbieten. Bei jedem hier in Betracht kommenden Einzelpolyeder treten, da das Polyeder jedesmal einen Mittelpunkt besitzt, symmetrisch in Bezug auf diesen, zu den Seitenflächen mit der äußeren Normalenrichtung \((\alpha,\beta,\gamma)\) ebensoviele Seitenflächen mit der äußeren Normalenrichtung \((-\alpha,-\beta,-\gamma)\) auf; und irgend zwei einander auf diese Weise entsprechende Seitenflächen haben stets gleichen Flächeninhalt. Bilden wir den gesammten Flächeninhalt aller bei den Einzelpolyedern auftretenden Seitenflächen mit der äußeren Normalenrichtung \NFolio{MK22}{217}\((\alpha,\beta,\gamma)\) und subtrahiren davon den gesammten Flächeninhalt aller bei ihnen auftretenden Seitenflächen mit der äußeren Normalenrichtung \((-\alpha,-\beta,-\gamma)\), so muß daher die Differenz \(=0\) sein. Nun wird, soweit diese verschiedenen Seitenflächen im Inneren von \(\mathfrak{P}\) liegen, hier die Gesammtheit der Seitenflächen der ersteren Stellung genau überdeckt von der Gesammtheit der Seitenflächen der anderen Stellung; also verschwindet für sich der Theil jener Differenz, welcher sich auf Seitenflächen bezieht, die (abgesehen vielleicht von Punkten ihres Randes) in's Innere von \(\mathfrak{P}\) fallen. Weiter setzen diejenigen von den Seitenflächen der ersteren Stellung, welche auf die Begrenzung von \(\mathfrak{P}\) fallen, hier eben die Seitenfläche \(\mathfrak{F}\) von \(\mathfrak{P}\) zusammen. Nunmehr leuchtet ein, daß noch Seitenflächen der anderen Stellung übrig bleiben, welche zusammen eine begrenzende Seitenfläche von \(\mathfrak{P}\) mit der äußeren Normalenrichtung \((-\alpha,-\beta,-\gamma)\) und genau von einem Flächeninhalt gleich dem von \(\mathfrak{F}\) ergeben müssen. Es sind danach die Seitenflächen des convexen Polyeders \(\mathfrak{P}\) paarweise parallel und von gleichem Flächeninhalt. Nach dem \Go{or-7-tIV}{Lehrsatze IV} ist somit \(\mathfrak{P}\) ein Polyeder mit Mittelpunkt.

\Head{\SecKey{7-s6}\HeadMark{7-h265}{§ 6. Convexe Restbereiche}§ 6. Convexe Restbereiche.}
Die Gesammtheit der Punkte \(x\), \(y\), \(z\), für welche sowohl \(x\), wie \(y\), wie \(z\) ganze rationale Zahlen sind, soll das \Sp{Zahlengitter} heißen; ein einzelner Punkt daraus heiße ein \Sp{Gitterpunkt}. Unter einem \Sp{convexen Restbereich} soll ein convexer Körper \(\mathfrak{K}\) von solcher Art verstanden werden, daß \(\mathfrak{K}=\mathfrak{K}_{0,0,0}\) und die Gesammtheit derjenigen Körper \(\mathfrak{K}_{a,b,c}\), die aus \(\mathfrak{K}_{0,0,0}\) durch die Translationen vom Nullpunkte 0, 0, 0 nach den verschiedenen anderen Gitterpunkten \(a\), \(b\), \(c\) hervorgehen, den ganzen Raum \Sp{lückenlos} überdecken, und zwar so, daß irgend zwei von diesen Körpern \Sp{höchstens in Punkten der Begrenzung} zusammenstoßen.

\SecKey{7-tVI}\Sp{Lehrsatz VI. Ein jeder convexe Restbereich ist ein convexes Polyeder mit Mittelpunkt und wird von nicht mehr als \(2(2^{3}-1)\) Seitenflächen begrenzt; dabei ist weiter jede Seitenfläche ein convexes Polygon mit Mittelpunkt.}

\Sp{Beweis.} Es sei \(\mathfrak{K}=\mathfrak{K}_{0,0,0}\) ein convexer Restbereich; man erkennt sofort, daß \(\mathfrak{K}\) nicht einen ganz im Endlichen gelegenen convexen Körper von einem Volumen \(>1\) enthalten kann und somit selbst ganz im Endlichen liegen muß; also wird \(\mathfrak{K}\) auch nur mit einer endlichen Anzahl der anderen Körper \(\mathfrak{K}_{a,b,c}\) in \NFolio{MK22}{218}Punkten der Begrenzung zusammenstoßen. Da der Körper \(\mathfrak{K}\) von jedem dieser Körper \(\mathfrak{K}_{a,b,c}\), mit dem er zusammentrifft, durch eine gemeinsame Stützebene geschieden werden kann, so daß die gemeinschaftlichen Punkte beider Körper in dieser Ebene und im Uebrigen der eine ganz auf der einen, der andere ganz auf der anderen Seite von ihr liegt, so leuchtet zuvörderst ein, daß \(\mathfrak{K}\) jedenfalls ein von einer endlichen Anzahl von Ebenen begrenztes convexes Polyeder ist.

Wir wollen unter \(\mathfrak{L}\) denjenigen Körper verstehen, der zu \(\mathfrak{K}\) symmetrisch in Bezug auf den Nullpunkt liegt; dann ist \(\mathfrak{L}\) ebenfalls ein convexer Restbereich, sodaß die sämmtlichen Körper \(\mathfrak{L}_{a,b,c}\), die aus \(\mathfrak{L}\) durch die Translationen nach den einzelnen Gitterpunkten \(a\), \(b\), \(c\) entstehen, den ganzen Raum erfüllen und dabei je zwei unter ihnen stets in den inneren Punkten durchweg verschieden sind. Es wird nun unter allen diesen Polyedern \(\mathfrak{L}_{a,b,c}\) eine endliche Anzahl von solchen geben, welche in's Innere von \(\mathfrak{K}\) eintreten; und der Körper \(\mathfrak{K}\) erscheint dann genau zusammengesetzt aus den einzelnen Polyedern, welche \(\mathfrak{K}\) mit diesen einzelnen Körpern \(\mathfrak{L}_{a,b,c}\) gemein hat. Nun ist ein Bereich \(\mathfrak{L}_{a,b,c}\) jedes mal symmetrich\Sic{15} zu \(\mathfrak{K}\) in Bezug auf den Punkt \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\); ein Polyeder, welches \(\mathfrak{K}\) und \(\mathfrak{L}_{a,b,c}\) gemein haben, wird danach ein Polyeder mit \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\) als Mittelpunkt sein. Es erscheint also \(\mathfrak{K}\) zerlegt in eine endliche Anzahl von Polyedern mit Mittelpunkt; nach dem \Go{or-7-tV}{Lehrsatze V} ist daher \(\mathfrak{K}\) selbst ein Polyeder mit Mittelpunkt.

Da durch eine Translation eines convexen Restbereichs offenbar stets wieder ein solcher Bereich hervorgeht, so wollen wir jetzt der Einfachheit wegen annehmen, es habe \(\mathfrak{K}\) den Nullpunkt als Mittelpunkt. Betrachten wir nun irgend eine Seitenfläche \(\mathfrak{S}\) von \(\mathfrak{K}=\mathfrak{K}_{0,0,0}\), so giebt es unter allen übrigen Polyedern \(\mathfrak{K}_{a,b,c}\) eines oder mehrere, welche sich an diese Seitenfläche mit einem Flächenstück (nicht bloß mit Punkten einer Kante) anlegen. Ist \(\mathfrak{K}_{a,b,c}\) ein derartiges Polyeder, so ist das Flächenstück aus \(\mathfrak{S}\), das \(\mathfrak{K}\) und \(\mathfrak{K}_{a,b,c}\) gemein haben, da \(\mathfrak{K}_{a,b,c}\) symmetrisch zu \(\mathfrak{K}\) in Bezug auf den Punkt \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\) ist, ein Polygon mit \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\) als Mittelpunkt. Danach erscheint das convexe Polygon \(\mathfrak{S}\) zerlegt in Polygone mit Mittelpunkt, und von diesen ist noch leicht ersichtlich, daß sie unter einander nur in den Rändern zusammentreffen können. Nun gilt ein dem \Go{or-7-tV}{Satze V} ganz entsprechender \NFolio{MK22}{219}Satz für zwei Dimensionen, und danach ist die Fläche \(\mathfrak{S}\) nothwendig selbst ein Polygon mit Mittelpunkt.

Wie sich ferner ergeben hat, liegt auf der Fläche \(\mathfrak{S}\), noch von ihrem Rande abgesehen, mindestens ein Punkt \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\), wo \(a\), \(b\), \(c\) ganze Zahlen sind. Dabei können \(a\), \(b\), \(c\) niemals sämmtlich gerade Zahlen sein, weil die Gitterpunkte im Inneren der betrachteten Polyeder liegen.

Andererseits kann kein Punkt \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\), bei dem \(a\), \(b\), \(c\) ganze Zahlen, aber nicht sämmtlich Null sind, in's Innere von \(\mathfrak{K}\) fallen; denn sonst hätte \(\mathfrak{K}\) mit dem Körper \(\mathfrak{K}_{a,b,c}\) einen inneren Punkt gemein. Es sei nun \(\overline{\mathfrak{S}}\) eine Seitenfläche von \(\mathfrak{K}\), die von \(\mathfrak{S}\) und auch von der zu \(\mathfrak{S}\) parallelen Seitenfläche verschieden ist, und \(\frac{\overline{a}}{2}\), \(\frac{\overline{b}}{2}\), \(\frac{\overline{c}}{2}\) ein in dieser Seitenfläche, aber nicht auf ihrem Rande gelegener Punkt mit ganzen Zahlen \(\overline{a}\), \(\overline{b}\), \(\overline{c}\); dann kann nicht \(\overline{a}\equiv a\), \(\overline{b}\equiv b\), \(\overline{c}\equiv c\ \ModB{\mon{2}}\) sein, da sonst \(\frac{\overline{a}+a}{4}\), \(\frac{\overline{b}+b}{4}\), \(\frac{\overline{c}+c}{4}\) ein Punkt der eben besprochenen Art im Inneren von \(\mathfrak{K}\) wäre. Da es nun im ganzen \(2^{3}-1\) nach 2 incongruente und von 0, 0, 0 \(\mkern-8mu\ModB{\mon{2}}\) verschiedene Systeme \(a\), \(b\), \(c\) \(\mkern-8mu\ModB{\mon{2}}\) giebt, so besteht danach die Begrenzung von \(\mathfrak{K}\) aus höchstens \(2(2^{3}-1)\) Seitenflächen.

Die \Go{or-7-tI}{Lehrsätze I}--VI sind hier nur für convexe Polyeder im Raume von 3 Dimensionen ausgesprochen, sie sind mit ihren hier auseinandergesetzten Beweisen unmittelbar auf Mannigfaltigkeiten von beliebig vielen Veränderlichen zu übertragen.

\Right{Zürich, den 22. Juli 1897.}
\selectlanguage{german}\frenchspacing
\UnitStart{8}{No. 8}{8. Kriterium für algebraische Zahlen (1899)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1899), pp.~64--88. English, with additions: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, chapter~IX, pp.~334--370.}
\PaperTitle{\NFolio{MK13}{64}Ein Kriterium für die algebraischen Zahlen.}
\Center{Von}
\Center{\textbf{Hermann Minkowski} in Zürich.}
\Center{Vorgelegt in der Sitzung vom 11. Februar 1899 von D. \Sp{Hilbert}.}
Im Jahre 1770 hat \Sp{Lagrange}\Fn{Abh. der Akad. zu Berlin, Bd. XXIV, 1770; Werke, Bd. II, S. 603 u. folgende.} gezeigt, daß die Entwickelung einer reellen irrationalen Größe in einen gewöhnlichen Kettenbruch immer dann und nur dann periodisch ausfällt, wenn die Größe Wurzel einer quadratischen Gleichung mit rationalen Coefficienten ist. Dieser Satz giebt offenbar ein vollständiges Mittel zur Unterscheidung der reellen algebraischen Zahlen zweiten Grades von allen anderen Größen. Seit jener Entdeckung von \Sp{Lagrange} durfte man vermuthen, daß ein allgemeinerer Satz existire, der ein vollständiges Kriterium für die reellen (oder complexen) algebraischen Zahlen beliebigen \(n\)-ten Grades giebt und der für \(n=2\) und reelle Zahlen eben auf jenen Satz von \Sp{Lagrange} hinauskommt. Eine solche Verallgemeinerung wird zum ersten Male\Fn{Ueber bisherige Versuche in dieser Richtung s. P. \Sp{Bachmann}, Vorles. über die Natur der Irrationalzahlen, 1892, Vorl. II und Vorl. X.} im Folgenden dargelegt.

\Head{\SecKey{8-s1}\HeadMark{8-h279}{§ 1. Arithmetische Hülfssätze}§ 1. Arithmetische Hülfssätze.}
1. Ich beginne mit der Ableitung einiger Hülfssätze, auf welche sich die späteren Beweisführungen gründen werden.

Es seien \(\xi_1\), \(\ldots\) \(\xi_\nu\) eine Reihe linearer homogener Formen mit den \(n\) reellen Variabeln \(x_1\), \(\ldots\) \(x_n\) und mit irgend welchen reellen oder complexen Coefficienten; nur soll das System der Gleichungen \NFolio{MK13}{65}\(\xi_1=0\), \(\ldots\) \(\xi_\nu=0\) bloß durch das \Sp{eine reelle} Werthsystem \(x_1=0\), \(\ldots\) \(x_n=0\) befriedigt werden können.

Der größte unter den absoluten Beträgen von \(x_1\), \(\ldots\) \(x_n\) vorkommende Betrag soll mit \(\max|x_k|\) bezeichnet werden. Setzt man für \(x_1\), \(\ldots\) \(x_n\) irgend welche reellen Werthe, so soll der größte unter den absoluten Beträgen von \(\xi_1\), \(\ldots\) \(\xi_\nu\) vorkommende Betrag mit \(\max|\xi_\varkappa(x_1,\ldots x_n)|\) und zugleich mit \(f(x_1,\ldots x_n)\) bezeichnet werden.

Man hat dann
\[\EqKey{or-eq-283-1}f(-x_1,\ldots-x_n)=f(x_1,\ldots x_n),\tag*{1)}\]
\[\EqKey{or-eq-283-2}f(tx_1,\ldots tx_n)=tf(x_1,\ldots x_n),\text{ wenn }t>0\text{ ist}.\tag*{2)}\]
Die Function \(f(x_1,\ldots x_n)\) ist eine stetige der Argumente \(x_1\), \(\ldots\) \(x_n\) und hat daher in dem durch \(\max|x_k|=1\) definirten \Sp{abgeschlossenen} Bereiche (d. i. auf der \Sp{Begrenzung} des durch \(-1\leqq x_1\leqq 1\), \(\ldots\) \(-1\leqq x_n\leqq 1\) definirten Würfels) ein bestimmtes Minimum \(g\), das wegen der an die \(\xi_1\), \(\ldots\) \(\xi_\nu\) oben gestellten Anforderung gewiß \(>0\) ist, und ein bestimmtes Maximum \(G\). Sodann ist wegen \Go{or-eq-283-2}{2)} stets
\[\EqKey{or-eq-283-3}g\max|x_k|\leqq f(x_1,\ldots x_n)\leqq G\max|x_k|.\tag*{3)}\]

Endlich hat man, wenn \(a_1\), \(\ldots\) \(a_n\) und \(b_1\), \(\ldots\) \(b_n\) zwei reelle Systeme sind, stets
\[\EqKey{or-eq-284-4}f(a_1+b_1,\ldots a_n+b_n)\leqq f(a_1,\ldots a_n)+f(b_1,\ldots b_n).\tag*{4)}\]
Denn für jede einzelne der linearen Formen \(\xi_\iota\) gilt
\[\begin{gathered} |\xi_\iota(a_1+b_1,\ldots a_n+b_n)|\leqq|\xi_\iota(a_1,\ldots a_n)|+|\xi_\iota(b_1,\ldots b_n)| \\ \leqq\max|\xi_\varkappa(a_1,\ldots a_n)|+\max|\xi_\varkappa(b_1,\ldots b_n)| \end{gathered}\]
und daher auch \(\max|\xi_\varkappa(a_1+b_1,\penalty300 \ldots a_n+b_n)|\leqq\max|\xi_\varkappa(a_1,\penalty300 \ldots a_n)|+\max|\xi_\varkappa(b_1,\penalty300 \ldots b_n)|\).

Hat man \(f(a_1,\ldots a_n)\leqq 1\) und \(f(b_1,\ldots b_n)\leqq 1\) und ist \(0<t<1\), so folgt nach den Regeln \Go{or-eq-284-4}{4)} und \Go{or-eq-283-2}{2)}
\[\EqKey{or-eq-285-5}f((1-t)a_1+tb_1,\ldots(1-t)a_n+tb_n))\Sic{16}\leqq(1-t)f(a_1,\ldots a_n)+tf(b_1,\ldots b_n)\leqq 1.\tag*{5)}\]

Nach den Eigenschaften \Go{or-eq-285-5}{5)} und \Go{or-eq-283-1}{1)} ist der durch \(f(x_1,\ldots x_n)\leqq 1\) definirte Bereich \(K\) in der Mannigfaltigkeit der \(x_1\), \(\ldots\) \(x_n\) ein \Sp{nirgends concaver Körper} und hat das System \(x_1=0\), \(\ldots\) \(x_n=0\) (den Nullpunkt) als \Sp{Mittelpunkt}. Der Bereich \(K\) liegt wegen \Go{or-eq-283-3}{3)} ganz im Würfel \(\max|x_k|\leqq\frac{1}{g}\) eingeschlossen und enthält in sich den Würfel \(\max|x_k|\leqq\frac{1}{G}\). Das \(n\)-fache Integral \NFolio{MK13}{66}\(\int dx_1\ldots dx_n\), über den Bereich \(K\) erstreckt, (das Volumen von \(K\)) hat einen bestimmten positiven endlichen Werth \(J\).\Fn{Man kann die Zahl \(\nu\) oben auch unbegrenzt wachsen lassen, wenn man die Bedingung hinzufügt, daß in allen Formen \(\xi_\iota\) die Beträge der Coefficienten unter einer Grenze bleiben, und kommt dadurch zu dem Begriffe eines beliebigen nirgends concaven Körpers mit dem Nullpunkt als Mittelpunkt. Alle im \Go{or-8-s1}{§ 1} abgeleiteten Sätze gelten unverändert für jeden solchen Körper.}

2. Der Inbegriff aller Systeme \(x_1\), \(\ldots\) \(x_n\), bei welchen sowohl \(x_1\), wie \(x_2\), \(\ldots\) wie \(x_n\) ganze Zahlen sind, soll das \Sp{Zahlengitter}, die einzelnen Systeme daraus sollen \Sp{Gitterpunkte} heißen.

Eine Reihe von Systemen \(x_1=p_1^{(h)}\), \(\ldots\) \(x_n=p_n^{(h)}\) (\(h=1,\ldots m\) und \(m\leqq n\)) soll \Sp{unabhängig} heißen, wenn in der aus ihnen zu bildenden Matrix \(\|p_k^{(h)}\|\) nicht jede \(m\)-reihige Determinante Null ist.

Es seien \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) für \(h=1\), \(\ldots\) \(n\) irgend \(n\) unabhängige Gitterpunkte, also die Substitution \(P\):
\[\EqKey{or-eq-289-6}x_k=p_k^{(1)}z_1+\cdots+p_k^{(n)}z_n\quad (k=1,\ldots n)\tag*{6)}\]
eine ganzzahlige mit von Null verschiedener Determinante. Dann giebt es bekanntlich eine ganzzahlige Substitution \(A\) mit einer Determinante \(=\pm 1\):
\[\EqKey{or-eq-289-7}x_k=a_k^{(1)}y_1+\cdots+a_k^{(n)}y_n\quad (k=1,\ldots n),\tag*{7)}\]
sodaß die Formeln für \(P^{-1}A\) werden:
\[\EqKey{or-eq-289-8}z_1=\gamma_1^{(1)}y_1+\cdots+\gamma_1^{(n)}y_n,\ldots z_n=\gamma_n^{(n)}y_n\quad (\gamma_h^{(k)}=0,h>k)\tag*{8)}\]
und dabei ferner die Ungleichungen erfüllt sind:
\[\EqKey{or-eq-289-9}0<\gamma_h^{(h)}\leqq 1,\quad 0\leqq\gamma_h^{(k)}<\gamma_h^{(h)}(h<k).\tag*{9)}\]

In der That, unter allen Gitterpunkten, deren Coordinaten von der Form \(x_k=\gamma_1p_k^{(1)}\) mit \(0<\gamma_1\leqq 1\) (\(k=1,\ldots n\)) sind, wird es einen geben, für den \(\gamma_1\) am kleinsten ist; es sei für ihn \(\gamma_1=\gamma_1^{(1)}\), \(x_k=a_k^{(1)}\). Dann kann man unter allen Gitterpunkten mit Coordinaten von der Form \(x_k=\gamma_1p_k^{(1)}+\gamma_2p_k^{(2)}\) (\(k=1,\ldots n\)) und den Umständen \(0\leqq\gamma_1<\gamma_1^{(1)}\), \(0<\gamma_2\leqq 1\) einen finden, für den \(\gamma_2\) so klein als möglich ist; es sei für ihn \(\gamma_2=\gamma_2^{(2)}\), \(\gamma_1=\gamma_1^{(2)}\), \(x_k=a_k^{(2)}\), u. s. f. Zuletzt kann man unter den Gitterpunkten mit Coordinaten von der Form \(x_k=\gamma_1p_k^{(1)}+\cdots+\gamma_np_k^{(n)}\) und \(0\leqq\gamma_1<\gamma_1^{(1)}\), \(\ldots\) \(0\leqq\gamma_{n-1}<\gamma_{n-1}^{(n-1)}\), \(0<\gamma_n\leqq 1\) einen finden, für den \(\gamma_n\) möglichst klein ist; für ihn sei \(\gamma_n=\gamma_n^{(n)}\), \(\ldots\) \(\gamma_1=\gamma_1^{(n)}\), \(x_k=a_k^{(n)}\).

Nunmehr wird man, wenn \(x_k\) (\(k=1,\ldots n\)) ein beliebiger Gitterpunkt ist, successive \(y_n\), \(y_{n-1}\), \(\ldots\) \(y_1\) als ganze Zahlen so bestimmen \NFolio{MK13}{67}können, daß in der Umformung
\[\begin{gathered} x_k-(y_na_k^{(n)}+y_{n-1}a_k^{(n-1)}+\cdots+y_1a_k^{(1)})=\gamma_np_k^{(n)}+\gamma_{n-1}p_k^{(n-1)}+\cdots+\gamma_1p_k^{(1)} \\ (k=1,\ldots n) \end{gathered}\]
sich \(0\leqq\gamma_n<\gamma_n^{(n)}\), \(0\leqq\gamma_{n-1}<\gamma_{n-1}^{(n-1)}\), \(\ldots\) \(0\leqq\gamma_1<\gamma_1^{(1)}\) ergiebt. Dann muß, da die linken Seiten jedenfalls Coordinaten eines Gitterpunktes sind, nach der Bedeutung von \(\gamma_n^{(n)}\), \(\ldots\) \(\gamma_1^{(1)}\) hier nothwendig \(\gamma_n=0\), \(\gamma_{n-1}=0\), \(\ldots\) \(\gamma_1=0\) sein; es folgen also die Relationen von der Form \Go{or-eq-289-7}{7)}, woraus nach den Ausdrücken der \(a_k^{(h)}\) weiter die Formeln \Go{or-eq-289-8}{8)} hervorgehen. Zu jedem Systeme von ganzen Zahlen \(x_1\), \(\ldots\) \(x_n\) gehören so vermöge \Go{or-eq-289-7}{7)} bestimmte ganzzahlige Werthe \(y_1\), \(\ldots\) \(y_n\). Es müssen also in der Auflösung von \Go{or-eq-289-7}{7)}:
\[y_h=b_h^{(1)}x_1+\cdots+b_h^{(n)}x_n\quad (h=1,\ldots n),\tag*{10)}\]
wie die Einführung der \(n\) Systeme \(x_j=1\), \(x_k=0\) (\(k\gtrless j\)) für \(j=1\), \(\ldots\) \(n\) zeigt, alle Coefficienten \(b_h^{(j)}\) ganze Zahlen sein. Somit ist auch ihre Determinante \(|b_h^{(j)}|\) eine ganze Zahl, und da dieselbe der reciproke Werth der ebenfalls ganzzahligen Determinante \(|a_k^{(h)}|\) ist, so folgt nothwendig, daß diese: \(|a_k^{(h)}|=\pm 1\) ist.

3. Betrachten wir wieder die in 1. definirte Function \(f=f(x_1,\ldots x_n)\). Es giebt wegen \Go{or-eq-283-3}{3)} nur eine endliche Anzahl von Gitterpunkten, für welche \(f\) eine gegebene Größe nicht überschreitet. Andererseits gilt nach \Go{or-eq-283-3}{3)} \(f\leqq G\) jedenfalls bei den \(n\) \Sp{unabhängigen} Systemen \(x_j=1\), \(x_k=0\) (\(k\gtrless j\)) für \(j=1\), \(\ldots\) \(n\). Man bestimme nun unter allen \Sp{vom Nullpunkte verschiedenen} Gitterpunkten, bei welchen \(f\leqq G\) ist, einen ersten Gitterpunkt \(p_1^{(1)}\), \(\ldots\) \(p_n^{(1)}\), so daß \(f(p_1^{(1)},\ldots p_n^{(1)})=F_1\) möglichst klein ist, sodann einen zweiten, \Sp{von diesem ersten unabhängigen} Gitterpunkt \(p_1^{(2)}\), \(\ldots\) \(p_n^{(2)}\), so daß \(f(p_1^{(2)},\ldots p_n^{(2)})=F_2\) möglichst klein ist, u. s. f. bis zu einem \(n\)-ten Gitterpunkt \(p_1^{(n)}\), \(\ldots\) \(p_n^{(n)}\), so daß schließlich die \Sp{Determinante} \(|p_k^{(h)}|\gtrless 0\) ist und für diesen letzten \(f(p_1^{(n)},\ldots p_n^{(n)})=F_n\) möglichst klein ausfällt. Bei jedem einzelnen der zu wählenden Gitterpunkte hat man jedenfalls die Auswahl zwischen einem Paare entgegengesetzter Systeme (\(p_1\), \(\ldots\) \(p_n\) und \(-p_1\), \(\ldots\) \(-p_n\)), unter Umständen aber zwischen einer gewissen Anzahl solcher Paare; trotz der dabei zugelassenen Willkühr aber ist das System der \(n\) Werthe \(F_1\), \(F_2\), \(\ldots\) \(F_n\) von vorn herein ein völlig bestimmtes.

In der That, jedenfalls ist
\[\EqKey{or-eq-293-11}F_1\leqq F_2\leqq\ldots\leqq F_n.\tag*{11)}\]
Wir denken uns nun für die \(n\) Gitterpunkte \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) (\(h=1,\ldots n\)), \NFolio{MK13}{68}an welche die Betrachtungen in 2. anknüpften, die hier ausgewählten \(n\) Gitterpunkte gesetzt und können alsdann sämmtliche dort eingeführten Bezeichnungen hier übernehmen. Vermöge der Substitution \(A\) entsprechen sich genau die Gitterpunkte \(x_1\), \(\ldots\) \(x_n\) und die ganzzahligen Systeme \(y_1\), \(\ldots\) \(y_n\). Nach der Bedeutung der Werthe \(F_j\) hat man für einen Gitterpunkt, bei dem \(z_j\), \(z_{j+1}\), \(\ldots\) \(z_n\) nicht sämmtlich Null sind oder also \(y_j\), \(y_{j+1}\), \(\ldots\) \(y_n\) nicht sämmtlich Null sind, stets \(f(x_1,\ldots x_n)\geqq F_j\). Hat man nun irgend \(n\) unabhängige Gitterpunkte \(x_1^{(h)}\), \(\ldots\) \(x_n^{(h)}\) für \(h=1\), \(\ldots\) \(n\), so daß also die Determinante \(|x_k^{(h)}|\neq 0\) ist, und entsprechen ihnen vermöge der Substitution \Go{or-eq-289-7}{7)} die Systeme \(y_1^{(h)}\), \(\ldots\) \(y_n^{(h)}\), so ist auch die Determinante \(|y_k^{(h)}|\neq 0\); es können daher, wenn \(j\) einen der Werthe \(1\), \(\ldots\) \(n\) bedeutet, nicht bei \(j\) oder gar mehr der Punkte alle \(n-j+1\) Größen \(y_j\), \(y_{j+1}\), \(\ldots\) \(y_n\) gleich Null sein, es sind also stets für mindestens \(n-j+1\) der Punkte die Werthe \(f(x_1,\ldots x_n)\geqq F_j\). Ordnet man also die \(n\) Werthe \(f(x_1^{(h)},\ldots x_n^{(h)})\) der Größe nach in die Reihe \(F_1^{*}\), \(\ldots\) \(F_n^{*}\), so ist stets \(F_j^{*}\geqq F_j\) (\(j=1,\ldots n\)), [also auch \(\prod\limits_{h}^{1,n}f(x_1^{(h)},\ldots x_n^{(h)})\geqq F_1\ldots F_n\), wobei das Gleichheitszeichen nur statthat, wenn die \(n\) Werthe \(f(x_1^{(h)},\ldots x_n^{(h)})\) abgesehen von der Reihenfolge mit \(F_1\), \(\ldots\) \(F_n\) zusammenfallen]. Danach sind die Werthe \(F_1\), \(\ldots\) \(F_n\) vollkommen bestimmt als das kleinste mögliche System von \(n\) Werthen der Function \(f(x_1,\ldots x_n)\) für \(n\) unabhängige Gitterpunkte.

In dem fünften Kapitel meines Buches „Geometrie der Zahlen“ (I. Heft, Leipzig, 1896) nun habe ich nachgewiesen, daß stets die Ungleichung
\[F_1\ldots F_nJ\leqq 2^{n}\]
gilt, wo \(J\) das Volumen des Bereichs \(f(x_1,\ldots x_n)\leqq 1\) ist. Der Beweis dieser Ungleichung erfordert mancherlei Ausführungen. Für die im Folgenden beabsichtigten Folgerungen kommt es jedoch nur darauf an, daß sich für \(F_1\ldots F_nJ\) überhaupt irgend eine, nur von \(n\) und nicht weiter von der Function \(f(x_1,\ldots x_n)\) abhängende obere Grenze angeben läßt. Durch wesentlich einfachere Ueberlegungen als a. a. O. läßt sich nun Folgendes nachweisen.

\SecKey{8-tI}\emph{Hülfssatz I.} \Sp{Es gilt für den nirgends concaven Bereich \(f(x_1,\ldots x_n)\leqq 1\) die Ungleichung:}
\[\EqKey{or-eq-295-12}F_1\ldots F_nJ\leqq n!2^{n}.\tag*{12)}\]

4. Um den Beweis dieser Ungleichung anzubahnen, ermitteln wir zunächst zu den einmal gewählten \(n\) Gitterpunkten \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) \NFolio{MK13}{69}für \(h=1\), \(\ldots\) \(n\) die Substitution \Go{or-eq-289-7}{7)} und führen damit gewisse neue Variabeln \(y_1\), \(\ldots\) \(y_n\) ein. Es sei \(K\) der Körper \(f(x_1,\ldots x_n)\leqq 1\), und wir wollen für \(j=1\), \(\ldots\) \(n\) unter \(K_j^{+}\) bez. \(K_j^{-}\) das Gebiet aus \(K\) verstehen, für das \(y_j\geqq 0\), bez. \(y_j\leqq 0\) und zudem, (wenn \(j<n\) ist), \(y_{j+1}=0\), \(\ldots\) \(y_n=0\) ist; die Vereinigung von \(K_j^{+}\) und \(K_j^{-}\) heiße \(K_j\); der Bereich \(K_n\) wird nichts anderes als \(K\) selbst.

Es sei \(y_1=\delta_1^{(1)}\), \(y_2=0\), \(\ldots\) \(y_n=0\) der Punkt (das System \(y_1\), \(\ldots\) \(y_n\)) aus \(K_1^{+}\), für den \(y_1\) am größten ist, sodann \(y_1=\delta_1^{(2)}\), \(y_2=\delta_2^{(2)}\), \(y_3=0\), \(\ldots\) \(y_n=0\) ein solcher Punkt aus \(K_2^{+}\), für den \(y_2\) möglichst groß ist, u. s. f., schließlich \(y_1=\delta_1^{(n)}\), \(y_2=\delta_2^{(n)}\), \(\ldots\) \(y_n=\delta_n^{(n)}\) ein solcher Punkt aus \(K_n^{+}\), für den \(y_n\) möglichst groß ist. Dabei sind natürlich \(\delta_1^{(1)}\), \(\delta_2^{(2)}\), \(\ldots\) \(\delta_n^{(n)}\) positiv. Diese Systeme mögen auch kurz die Punkte \(\mathfrak{d}_1\), \(\mathfrak{d}_2\), \(\ldots\) \(\mathfrak{d}_n\) und die ihnen entgegengesetzten Systeme die Punkte \(-\mathfrak{d}_1\), \(-\mathfrak{d}_2\), \(\ldots\) \(-\mathfrak{d}_n\) heißen.

Wir führen nun die Substitution ein:
\[\EqKey{or-eq-298-13}y_1=\delta_1^{(1)}v_1+\cdots+\delta_1^{(n)}v_n,\ldots y_n=\delta_n^{(n)}v_n\quad (\delta_h^{(k)}=0,h>k),\tag*{13)}\]
und wir setzen ihre Determinante \(\delta_1^{(1)}\delta_2^{(2)}\ldots\delta_n^{(n)}=\Delta\). Für den Punkt \(\mathfrak{d}_j\) hat man dann \(v_j=1\), \(v_k=0\) (\(k\gtrless j\)); als ein Körper, der den Nullpunkt zum Mittelpunkt hat, enthält \(K\) mit \(\mathfrak{d}_j\) jedesmal auch den Punkt \(-\mathfrak{d}_j\), d. i. \(v_j=-1\), \(v_k=0\) (\(k\gtrless j\)), und mit diesen \(2n\) Systemen \(\pm\mathfrak{d}_1\), \(\ldots\) \(\pm\mathfrak{d}_n\) enthält \(K\) als ein nirgends concaver Körper (wegen \Go{or-eq-285-5}{5)}) sogleich den ganzen durch
\[\EqKey{or-eq-298-14}|v_1|+|v_2|+\cdots+|v_n|\leqq 1\tag*{14)}\]
definirten Bereich (für \(n=3\) stellt dieser Bereich ein Oktaeder vor).

Es läßt sich nun ein zweiter einfacher Bereich (ein Parallelepipedum) angeben, welcher seinerseits ganz den Körper \(K\) in sich enthält. Es habe \(j\) einen der Werthe \(1\), \(\ldots\) \(n-1\). Wir suchen einen Ausdruck \(\varphi=v_j+\varepsilon^{(j+1)}v_{j+1}+\cdots+\varepsilon^{(n)}v_n\) mit geeigneten Constanten \(\varepsilon^{(j+1)}\), \(\ldots\) \(\varepsilon^{(n)}\) herzustellen, sodaß in \(K\) durchweg \(\varphi\leqq 1\) ist.

Zunächst gilt in \(K_j\): \(v_j\leqq 1\). Wir bilden nun \(\varphi=v_j+\varepsilon v_{j+1}\) mit irgend einer Constante \(\varepsilon\). In \(K_j\) ist \(v_{j+1}=0\), \(v_j\leqq 1\), also \(\varphi\leqq 1\). Sowie \(\varepsilon\leqq-1\) ist, hat man für den Punkt \(-\mathfrak{d}_{j+1}\), für den \(v_{j+1}=-1\), \(v_j=0\) ist, \(\varphi\geqq 1\); dann muß in \(K_{j+1}^{+}\) \Sp{durchweg} \(\varphi\leqq 1\) sein. Denn hätte man \(\varphi>1\) für irgend einen Punkt in \(K_{j+1}^{+}\), so würde die Strecke von diesem Punkte nach \(-\mathfrak{d}_{j+1}\) das Gebiet \(K_j\) in einem Punkte treffen, für den ebenfalls \(\varphi>1\) wäre. Sowie andererseits \(\varepsilon>1\) ist, hat man in \(K_{j+1}^{+}\) für den Punkt \(\mathfrak{d}_{j+1}\) jedenfalls \(\varphi>1\). Danach ist das \Sp{Maximum} des Ausdrucks \NFolio{MK13}{70}\(\varphi=v_j+\varepsilon v_{j+1}\) für ein gegebenes \(\varepsilon\) im Bereiche \(K_{j+1}^{+}\) sicher \(>1\), wenn \(\varepsilon>1\) ist, und sicher \(\leqq 1\), wenn \(\varepsilon\leqq-1\) ist. Dieses Maximum aber ist offenbar eine Function von \(\varepsilon\), die sich mit \(\varepsilon\) stetig ändert, und wird es daher einen bestimmten \Sp{größten} Werth \(\varepsilon=\varepsilon_j^{(j+1)}\) geben, im Intervalle \(-1\leqq\varepsilon\leqq 1\) gelegen, für den dieses Maximum noch \(\leqq 1\), d. h. für den in \(K_{j+1}^{+}\) noch durchweg \(\varphi\leqq 1\) ist. Dann ist für jeden Werth \(\varepsilon\), der \(>\varepsilon_j^{(j+1)}\) ist, in \(K_{j+1}^{+}\) nothwendig irgendwo auch \(\varphi>1\) und daher, weil in \(K_j\) überall \(\varphi\leqq 1\) sein muß, in \(K_{j+1}^{-}\) nothwendig überall \(\varphi\leqq 1\); letzteres muß dann auch noch für den Grenzwerth \(\varepsilon=\varepsilon_j^{(j+1)}\) gelten, und also ist für diesen Werth im ganzen Bereich \(K_{j+1}\) stets \(\varphi\leqq 1\).

Falls auch noch \(j+1<n\) ist, betrachten wir weiter den neuen Ausdruck \(\varphi=v_j+\varepsilon_j^{(j+1)}v_{j+1}+\varepsilon v_{j+2}\) mit irgend einer Constante \(\varepsilon\). In \(K_{j+1}\) ist \(v_{j+2}=0\) und also stets \(\varphi\leqq 1\). Für ein \(\varepsilon\leqq-1\) und den Punkt \(-\mathfrak{d}_{j+2}\) in \(K_{j+2}^{-}\) ist \(\varphi\geqq 1\) und daher in \(K_{j+2}^{+}\) nothwendig überall \(\varphi\leqq 1\). Dagegen ist für ein \(\varepsilon>1\) in \(K_{j+2}^{+}\) insbesondere \(\varphi>1\) für den Punkt \(\mathfrak{d}_{j+2}\). Nunmehr wird es einen bestimmten \Sp{größten} Werth \(\varepsilon=\varepsilon_j^{(j+2)}\) geben, im Intervalle \(-1\leqq\varepsilon\leqq 1\) gelegen, für den in \(K_{j+2}^{+}\) noch überall \(\varphi\leqq 1\) ist. Dann ist für jeden Werth \(\varepsilon>\varepsilon_j^{(j+2)}\) in \(K_{j+2}^{+}\) irgendwo \(\varphi>1\) und daher in \(K_{j+2}^{-}\) überall \(\varphi\leqq 1\), und dieses letztere muß schließlich auch für den Grenzwerth \(\varepsilon=\varepsilon_j^{(j+2)}\) gelten. Mithin ist \(\varphi=v_j+\varepsilon_j^{(j+1)}v_{j+1}+\varepsilon_j^{(j+2)}v_{j+2}\) in \(K_{j+2}\) durchweg \(\leqq 1\).

Es ist nun klar, wie man fortzuschreiten hat, wenn noch \(j+2<n\) ist, und daß man schließlich zu einem Ausdrucke
\[\varphi_j=v_j+\varepsilon_j^{(j+1)}v_{j+1}+\cdots+\varepsilon_j^{(n)}v_n\]
mit bestimmten Coefficienten \(\varepsilon_j^{(j+1)}\), \(\ldots\) \(\varepsilon_j^{(n)}\) kommen wird von solcher Art, daß in \(K_n\), d. i. in \(K\) überall \(\varphi_j\leqq 1\) ist. Weil \(K\) ein Körper mit dem Nullpunkt als Mittelpunkt ist, nimmt \(-\varphi_j\) in \(K\) dieselbe Werthmenge an wie \(\varphi_j\), und also ist dann in \(K\) auch \(-\varphi_j\leqq 1\), d. h. \(\varphi_j\geqq-1\).

Endlich hat man noch für \(\varphi_n=v_n\) in \(K\) stets \(\pm\varphi_n\leqq 1\).

Man kann auf solche Weise \(n\) Formen herstellen:
\[\varphi_1=v_1+\varepsilon_1^{(2)}v_2+\cdots+\varepsilon_1^{(n)}v_n,\quad \varphi_2=v_2+\cdots+\varepsilon_2^{(n)}v_n,\ldots\varphi_n=v_n,\tag*{15)}\]
sodaß \(K\) ganz in dem Bereiche
\[-1\leqq\varphi_1\leqq 1,\quad -1\leqq\varphi_2\leqq 1,\ldots-1\leqq\varphi_n\leqq 1\tag*{16)}\]
enthalten ist.

Nun ist über diesen Bereich ausgedehnt das Integral \(\int dx_1\ldots dx_n=\int dy_1\ldots dy_n=\Delta.\int dv_1\ldots dv_n=\Delta.\int d\varphi_1\ldots d\varphi_n=2^{n}\Delta\), wo \(\Delta\) \NFolio{MK13}{71}die Determinante der Gleichungen \Go{or-eq-298-13}{13)} bedeutet, und also folgt, weil \(K\) in diesem Bereiche enthalten ist:
\[\EqKey{or-eq-305-17}J\leqq 2^{n}\Delta.\tag*{17)}\]

Andererseits ist für den Bereich \Go{or-eq-298-14}{14)} das Volumen \(\int dx_1\ldots dx_n=\Delta.\int dv_1\ldots dv_n=\frac{2^{n}}{n!}\Delta\) und hat man, weil dieser Bereich \Go{or-eq-298-14}{14)} ganz in \(K\) enthalten ist,
\[\frac{2^{n}}{n!}\Delta\leqq J.\tag*{18)}\]

5. Weil der Bereich \Go{or-eq-298-14}{14)} in \(K\) enthalten ist, hat man auf der Begrenzung von \(K\), d. h. wenn \(f(x_1,\ldots x_n)=1\) ist, \(|v_1|+\cdots+|v_n|\geqq 1=f(x_1,\ldots x_n)\). Wegen \Go{or-eq-283-2}{2)} und der entsprechenden Regel für den Ausdruck \(|v_1|+\cdots+|v_n|\) gilt dann allgemein für jedes beliebige System \(x_1\), \(\ldots\) \(x_n\):
\[\EqKey{or-eq-307-19}|v_1|+\cdots+|v_n|\geqq f(x_1,\ldots x_n).\tag*{19)}\]

Wir bilden für ein beliebiges System \(x_1\), \(\ldots\) \(x_n\) unter Benutzung der Substitutionen \Go{or-eq-289-7}{7)} und \Go{or-eq-298-13}{13)} den Ausdruck
\[\left|\frac{v_1}{F_1}\right|+\cdots+\left|\frac{v_n}{F_n}\right|=\psi(x_1,\ldots x_n).\tag*{20)}\]
Ist \(x_1\), \(\ldots\) \(x_n\) ein vom Nullpunkte verschiedener Gitterpunkt und für ihn unter seinen Zahlen \(y_1\), \(\ldots\) \(y_n\) etwa \(y_j\) die letzte von Null verschiedene, so ist nach der Bedeutung der Werthe \(F_1\), \(\ldots\) \(F_n\) für ihn \(f(x_1,\ldots x_n)\geqq F_j\); alsdann folgt aus \Go{or-eq-307-19}{19)}, indem, wenn \(j<n\) ist, für ihn \(v_{j+1}\), \(\ldots\) \(v_n\) Null sind, \(|v_1|+\cdots+|v_j|\geqq F_j\) und mit Rücksicht auf \Go{or-eq-293-11}{11)} weiter
\[\psi(x_1,\ldots x_n)=\left|\frac{v_1}{F_1}\right|+\cdots+\left|\frac{v_j}{F_j}\right|\geqq\frac{|v_1|+\cdots+|v_j|}{F_j}\geqq 1.\]
Danach kann sich für keinen einzigen Gitterpunkt außer dem Nullpunkte \(\psi(x_1,\ldots x_n)<1\) herausstellen. Der durch
\[\EqKey{or-eq-308-21}\psi(x_1,\ldots x_n)\leqq 1\tag*{21)}\]
definirte nirgends concave Bereich (für \(n=3\) ein Oktaeder) enthält also außer dem Nullpunkte keinen Gitterpunkt im \Sp{Inneren} (d. h. die Begrenzung ausgenommen). Das Integral \(\int dx_1\ldots dx_n\) über diesen Bereich ist \(=F_1\ldots F_n\cdot\frac{2^{n}\Delta}{n!}\).

\NFolio{MK13}{72}Sind \(x_1=2r_1\), \(\ldots\) \(x_n=2r_n\) und \(x_1=2s_1\), \(\ldots\) \(x_n=2s_n\) irgend zwei verschiedene Systeme von je \(n\) \Sp{geraden} ganzen Zahlen, so können daher die zwei ihnen entsprechenden Bereiche
\[\psi(x_1-2r_1,\ldots x_n-2r_n)\leqq 1,\quad \psi(x_1-2s_1,\ldots x_n-2s_n)\leqq 1\]
niemals einen inneren Punkt gemein haben. Denn da man analog zu \Go{or-eq-284-4}{4)} und \Go{or-eq-283-1}{1)}
\[\begin{gathered} 2\psi(s_1-r_1,\ldots s_n-r_n)\leqq\psi(x_1-2r_1,\ldots x_n-2r_n)+\psi(2s_1-x_1,\ldots 2s_n-x_n) \\ \psi(2s_1-x_1,\ldots 2s_n-x_n)=\psi(x_1-2s_1,\ldots x_n-2s_n) \end{gathered}\]
hat, würde in solchem Falle \(2\psi(s_1-r_1,\ldots s_n-r_n)<2\) hervorgehen, läge also der vom Nullpunkte verschiedene Gitterpunkt \(s_1-r_1\), \(\ldots\) \(s_n-r_n\) im Inneren des Bereiches \Go{or-eq-308-21}{21)}.

Man hat im Bereiche \Go{or-eq-308-21}{21)} stets \(|v_j|\leqq F_j\leqq G\), sodann, wenn \(\delta\) den größten\Sic{17} Betrag unter den Beträgen der \(\delta_h^{(j)}\) in \Go{or-eq-298-13}{13)} ist, \(|y_h|\leqq n\delta G\), und wenn \(a\) den größten\Sic{18} Betrag unter den Beträgen der \(a_k^{(h)}\) in \Go{or-eq-289-7}{7)} ist, weiter \(|x_k|\leqq n^{2}a\delta G\), welche Grenze \(d\) heiße. In \(\psi(x_1-2r_1,\ldots x_n-2r_n)\leqq 1\) gilt dann, wenn \(r\) der größte Betrag unter denen von \(r_1\), \(\ldots\) \(r_n\) ist, \(|x_k-2r_k|\leqq d\), \(|x_k|\leqq 2r+d\).

Nun sei \(\Omega\) irgend eine positive ganze Zahl und man betrachte alle diejenigen Gitterpunkte mit geraden Coordinaten \(2r_1\), \(\ldots\) \(2r_n\), für welche jede der Grössen \(r_k\) einen der Werthe \(0\), \(\pm 1\), \(\ldots\) \(\pm\Omega\) hat. Von den zugehörigen Bereichen \(\psi(x_1-2r_1,\ldots x_n-2r_n)\leqq 1\) haben keine zwei einen inneren Punkt gemein. Sie liegen alle im Würfel
\[-(2\Omega+d)\leqq x_k\leqq(2\Omega+d)\quad (k=1,\ldots n)\]
eingeschlossen. Die Anzahl dieser Bereiche ist \((2\Omega+1)^{n}\) und jeder hat dasselbe Volumen wie der Bereich \Go{or-eq-308-21}{21)}. Danach folgt
\[(2\Omega+1)^{n}.F_1\ldots F_n\frac{2^{n}}{n!}\Delta\leqq(4\Omega+2d)^{n}.\tag*{22)}\]

Läßt man hierin die ganze Zahl \(\Omega\) unbegrenzt wachsen, so geht
\[\EqKey{or-eq-312-23}F_1\ldots F_n\frac{2^{n}}{n!}\Delta\leqq 2^{n}\tag*{23)}\]
hervor, d. h. das Volumen des Bereichs \Go{or-eq-308-21}{21)} muß \(\leqq 2^{n}\) sein. Vermittelst \Go{or-eq-305-17}{17)} folgt daraus in der That der zu erweisende \Go{or-8-tI}{Hülfssatz I}.

6. Ferner ist von Interesse:

\SecKey{8-tII}\emph{Hülfssatz II.} \Sp{Die Determinante \(|p_k^{(h)}|\) für \(n\) unabhängige Gitterpunkte \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) (\(h=1,\ldots n\)), welche \(f(p_1^{(h)},\ldots p_n^{(h)})=F_h\) ergeben, ist stets dem Betrage nach \(\leqq n!\)}

\NFolio{MK13}{73}Nämlich auch der durch
\[\EqKey{or-eq-315-24}|z_1|+\cdots+|z_n|\leqq 1\tag*{24)}\]
definirte Bereich enthält keinen Gitterpunkt außer dem Nullpunkte im Inneren. Denn ist \(x_1\), \(\ldots\) \(x_n\) ein vom Nullpunkte verschiedener Punkt im \Sp{Inneren} dieses Bereichs und von den Größen \(z_1\), \(\ldots\) \(z_n\) für ihn \(z_j\) die letzte von Null verschiedene, so folgt aus \Go{or-eq-289-6}{6)} vermöge \Go{or-eq-284-4}{4)}, \Go{or-eq-283-1}{1)}, \Go{or-eq-283-2}{2)}
\[\begin{gathered} f(x_1,\ldots x_n)\leqq|z_1|f(p_1^{(1)},\ldots p_n^{(1)})+\cdots+|z_j|f(p_1^{(j)},\ldots p_n^{(j)}) \\ \leqq(|z_1|+\cdots+|z_j|)F_j<F_j; \end{gathered}\]
nun ist auch unter den Grössen \(y_1\), \(\ldots\) \(y_n\) für ihn \(y_j\) die letzte von Null verschiedene und kann hiernach der Punkt kein Gitterpunkt sein. Auf Grund derselben Ueberlegungen wie vorhin für den analogen Bereich \Go{or-eq-308-21}{21)} folgt nunmehr, daß auch das Volumen von \Go{or-eq-315-24}{24)} sicher \(\leqq 2^{n}\) ist. Dieses Volumen ist gleich \(\frac{2^{n}}{n!}\), multiplicirt in den Betrag der Determinante \(|p_k^{(h)}|\); mithin ist dieser Betrag \(\leqq n!\)

Das gleiche Resultat ergiebt sich bereits in folgender Weise. Der Betrag der Determinante \(|p_k^{(h)}|\) ist nach \Go{or-eq-289-6}{6)}, \Go{or-eq-289-7}{7)}, \Go{or-eq-289-8}{8)} gleich dem reciproken Werth des Productes \(\gamma_1^{(1)}\ldots\gamma_n^{(n)}\). Für den Gitterpunkt \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) ist \(z_h=1\), \(z_k=0\) (\(k\gtrless h\)), also \(y_h=\frac{1}{\gamma_h^{(h)}}\), \(y_k=0\) (\(k>h\)). Da nun dieser Punkt zum Bereiche \(f\left(\frac{x_1}{F_h},\cdots\frac{x_n}{F_h}\right)\leqq 1\) gehört, muß für ihn nach der Bedeutung der Größen \(\delta_h^{(h)}\) in 4. sich \(\frac{y_h}{F_h}\leqq\delta_h^{(h)}\) erweisen. Also ist \(\frac{1}{\gamma_h^{(h)}}\leqq F_h\delta_h^{(h)}\), mithin \(\frac{1}{\gamma_1^{(1)}\ldots\gamma_n^{(n)}}\leqq F_1\ldots F_n\Delta\), woraus vermöge \Go{or-eq-312-23}{23)} der \Go{or-8-tII}{Hülfssatz II} hervorgeht.

Nach \Go{or-eq-289-6}{6)}, \Go{or-eq-289-7}{7)}, \Go{or-eq-289-8}{8)} sind die Coefficienten \(\gamma_h^{(k)}\) in \Go{or-eq-289-8}{8)} rationale Zahlen mit der Determinante \(|p_k^{(h)}|\) als Nenner, also mit einem Generalnenner \(\leqq n!\) Nach den Ungleichungen \Go{or-eq-289-9}{9)} kommen daher für diese Coefficienten, also für die ganze Substitution \(P^{-1}A\) von vorn herein eine nur von \(n\) abhängende Anzahl von möglichen Ausdrücken in Betracht.

7. Endlich fügen wir die folgende Bemerkung hinzu. Für das System \(x_k=a_k^{(h)}\) (\(k=1,\ldots n\)) in \Go{or-eq-289-7}{7)} ist \(x_k=\gamma_1^{(h)}p_k^{(1)}+\cdots+\gamma_h^{(h)}p_k^{(h)}\). Indem nun die Größen \(\gamma_1^{(h)}\), \(\ldots\) \(\gamma_h^{(h)}\) sämmtlich \(\geqq 0\) und \(\leqq 1\) sind, folgt aus \Go{or-eq-284-4}{4)} und \Go{or-eq-283-2}{2)}:
\[f(a_1^{(h)},\ldots a_n^{(h)})\leqq f(p_1^{(1)},\ldots p_n^{(1)})+\cdots+f(p_1^{(h)},\ldots p_n^{(h)})\leqq hF_h.\] \NFolio{MK13}{74}Berücksichtigt man nun \Go{or-eq-295-12}{12)}, so zeigt sich, daß für die \(n\) ganzzahligen Systeme \(a_1^{(h)}\), \(\ldots\) \(a_n^{(h)}\) (\(h=1,\ldots n\)), \Sp{deren Determinante \(|a_k^{(h)}|=\pm 1\) ist}, die Ungleichung
\[f(a_1^{(1)},\ldots a_n^{(1)})\ldots f(a_1^{(n)},\ldots a_n^{(n)})\leqq(n!)^{2}2^{n}\frac{1}{J}\tag*{25)}\]
erfüllt ist.

\Head{\SecKey{8-s2}\HeadMark{8-h319}{§ 2. Ein Kriterium für die algebraischen Zahlen nten Grades}§ 2. Ein Kriterium für die algebraischen Zahlen \(n^{\text{ten}}\) Grades.}
8. Eine reelle oder complexe Größe \(a\) heißt eine \Sp{algebraische Zahl} und zwar \(n^{\text{ten}}\) \Sp{Grades}, wenn sie einer algebraischen Gleichung \(n^{\text{ten}}\) Grades
\[x_1+x_2a+\cdots+x_na^{n-1}+x_{n+1}a^{n}=0\quad (x_{n+1}\neq 0)\]
mit rationalen ganzzahligen Coefficienten \(x_1\), \(x_2\), \(\ldots\) \(x_n\), \(x_{n+1}\), deren letzter \(\neq 0\) ist, und nicht bereits einer Gleichung derselben Art von niedrigerem Grade genügt. Dieses ist die \Sp{Definition} der algebraischen Zahlen \(n^{\text{ten}}\) Grades. Im Folgenden will ich nun ein \Sp{Theorem} entwickeln, \Sp{wonach die Entscheidung, ob eine gegebene reelle oder complexe Größe \(a\) eine algebraische Zahl \(n^{\text{ten}}\) Grades ist oder nicht, bereits durch Betrachtung der Werthe des Ausdrucks}
\[\EqKey{or-eq-320-26}\xi=x_1+x_2a+\cdots+x_na^{n-1}\tag*{26)}\]
\Sp{für rationale ganze Zahlen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) geliefert werden kann.}

Es sei \(r\) irgend eine positive ganze Zahl, und wir lassen für \(x_1\), \(\ldots\) \(x_n\) in \Go{or-eq-320-26}{26)} alle diejenigen Systeme von ganzen Zahlen zu, wobei jede Zahl dem Betrage nach \(\leqq r\) ist, also der Reihe \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\) \(\pm r\) angehört, mit Ausschluß des einen Systems \(x_1=0\), \(\ldots\) \(x_n=0\). Unter den betreffenden Systemen kommen gewiß Vereine von \(n\) \Sp{unabhängigen} (d. h. mit nicht verschwindender Determinante \(|x_k^{(h)}|\)) vor; z. B. sind die \(n\) Systeme \(x_h^{(h)}=1\), \(x_k^{(h)}=0\) (\(k\gtrless h\)) für \(h=1\), \(\ldots\) \(n\) unabhängig. Wir suchen unter allen jenen Systemen ein erstes \(x_1=p_1^{(1)}\), \(\ldots\) \(x_n=p_n^{(1)}\) aus, so daß der Betrag von \(\xi\) möglichst klein ausfällt. Da wir dabei jedenfalls die Wahl zwischen Paaren entgegengesetzter Systeme haben, wollen wir das System noch derart voraussetzen, daß die letzte von Null verschiedene der Zahlen \(p_k^{(1)}\) größer als Null ist. Es sei für das System \(\xi=\alpha_1\). Sodann wählen wir unter jenen Systemen ein zweites, von \(p_1^{(1)}\), \(\ldots\) \(p_n^{(1)}\) unabhängiges System \(x_1=p_1^{(2)}\), \(\ldots\) \(x_n=p_n^{(2)}\) aus, wofür nächstdem der Betrag von \(\xi\) möglichst klein ausfällt, und es sei \NFolio{MK13}{75}wieder unter den Zahlen \(p_k^{(2)}\) die letzte nicht verschwindende \(>0\). Für dieses zweite System sei \(\xi=\alpha_2\). Wir fahren so fort, bis wir schließlich unter jenen Systemen ein \(n^{\text{tes}}\) von den früheren unabhängiges System \(x_1=p_1^{(n)}\), \(\ldots\) \(x_n=p_n^{(n)}\) erlangen, wofür wieder der Betrag von \(\xi\) möglichst klein ist, und es sei auch von den Zahlen \(p_k^{(n)}\) die letzte von Null verschiedene \(>0\). Für dieses \(n^{\text{te}}\) System sei \(\xi=\alpha_n\). Dann hat endlich die Substitution \(P\):
\[\EqKey{or-eq-321-27}x_k=p_k^{(1)}z_1+p_k^{(2)}z_2+\cdots+p_k^{(n)}z_n\quad (k=1,2,\ldots n)\tag*{27)}\]
eine von Null verschiedene Determinante, und es geht \(\xi\) durch \(P\) in
\[\EqKey{or-eq-321-28}\xi P=\chi=\alpha_1z_1+\alpha_2z_2+\cdots+\alpha_nz_n\tag*{28)}\]
über. Dabei ist jedenfalls
\[\EqKey{or-eq-321-29}|\alpha_1|\leqq|\alpha_2|\leqq\ldots\leqq|\alpha_n|.\tag*{29)}\]
Unter speciellen Umständen in Bezug auf die Größe \(a\) ist es möglich, daß die Systeme \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) durch die angegebenen Bedingungen noch nicht eindeutig bestimmt sind, die Festsetzung von \(P\) für das gegebene \(r\) also noch in mehrfacher Weise geschehen kann. Durch entsprechende Betrachtungen wie in 3. aber erkennt man, daß jedenfalls das System der \(n\) absoluten Beträge \(|\alpha_1|\), \(|\alpha_2|\), \(\ldots\) \(|\alpha_n|\) durch die Zahl \(r\) völlig eindeutig bestimmt ist. Es heiße \(P\) eine \Sp{zur Zahl \(r\) gehörende Substitution}.

Man bilde nun eine zur Zahl \(r_1=1\) gehörende Substitution \(P_1\). Diese kann auch noch zu \(r=2\), \(3\), \(\ldots\) gehören. Gehört sie nicht zu jeder Zahl \(r\), so sei der größte Werth \(r\), zu dem sie gehört, \(r=r_2-1\), (wo \(r_2\geqq 2\) ist). Es sei sodann \(P_2\) eine zu \(r_2\) gehörende Substitution, und sie gehöre zu den Zahlen \(r\), die \(\geqq r_2\) und \(<r_3\) sind. Sodann sei \(P_3\) eine zu \(r_3\) gehörende Substitution u. s. f. Wir wollen noch die Festsetzung treffen, daß, wenn für eine dieser Substitutionen \(P_\iota\) in der zugehörigen Form \(\xi P_\iota=\chi\) ein Theil der Coefficienten \(\alpha_1\), \(\ldots\) \(\alpha_n\) (etwa \(\alpha_1\), \(\ldots\) \(\alpha_j\)) \(=0\) wird, die betreffenden Verticalreihen \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) (\(h=1,\ldots j\)) für alle folgenden Substitutionen \(P_\varkappa\) (\(\varkappa>\iota\)) unverändert beibehalten werden sollen. Die so entstehende (sei es abbrechende, sei es unendliche) Reihe von Substitutionen \(P_1\), \(P_2\), \(P_3\), \(\ldots\) soll die zu \(a\) gehörende \Sp{Kette von Substitutionen} heißen.

Es sei allgemein \(\chi_\iota=\alpha_1^{(\iota)}z_1+\cdots+\alpha_n^{(\iota)}z_n\) die Form, in welche \(\xi\) durch \(P_\iota\) übergeht. Man hat für zwei aufeinanderfolgende Substitutionen \(P_\iota\), \(P_{\iota+1}\) der Kette:
\[\EqKey{or-eq-323-30}|\alpha_1^{(\iota+1)}|\leqq|\alpha_1^{(\iota)}|,\ldots|\alpha_n^{(\iota+1)}|\leqq|\alpha_n^{(\iota)}|\quad (\iota=1,2,\ldots),\tag*{30)}\] \NFolio{MK13}{76}wo jedenfalls nicht alle \(n\) Gleichheitszeichen auf einmal gelten können; denn sonst würde ja \(P_\iota\) auch zur Zahl \(r_{\iota+1}\) gehören, während sie nur zu den Werthen \(r\geqq r_\iota\) und \(\leqq r_{\iota+1}-1\) gehört. In \(P_\iota\) sind jedesmal die Beträge aller Coefficienten \(\leqq r_\iota\) und ist wenigstens einer darunter \(>r_\iota-1\), also eben \(=r_\iota\). Man erkennt nach diesen Umständen, daß die Reihe der Zahlen \(r_1\), \(r_2\), \(r_3\), \(\ldots\) eine durch die Größe \(a\) völlig bestimmte ist.

9. Ohne an die Aufgabe der einfachsten successiven Ermittlung der Kettenglieder näher heranzutreten, beweise ich nur den folgenden Satz, der bei der Behandlung dieser Aufgabe die wesentlichsten Dienste leistet.

\Sp{Für eine jede Substitution der Kette ist die Determinante dem Betrage nach \(\leqq n!\)}

Es sei \(P\) in \Go{or-eq-321-27}{27)} eine Substitution der Kette, zu einer Zahl \(r\) gehörend, und \(\chi\) in \Go{or-eq-321-28}{28)} die Form, in welche \(\xi\) durch \(P\) übergeht. Dann kann der durch
\[\EqKey{or-eq-326-31}|z_1|+\cdots+|z_n|\leqq 1\tag*{31)}\]
definirte Bereich im Inneren (d. h. soweit das Zeichen \(<\) gilt), keinen Gitterpunkt außer dem Nullpunkte enthalten. Denn ist \(z_1\), \(\ldots\) \(z_n\) irgend ein, von \(0\), \(\ldots\) \(0\) verschiedenes System im Inneren dieses Bereichs \Go{or-eq-326-31}{31)} und von diesen Größen \(z_j\) die letzte von Null verschiedene, so hat man dafür
\[\xi=\alpha_1z_1+\cdots+\alpha_jz_j,\ x_k=p_k^{(1)}z_1+\cdots+p_k^{(j)}z_j.\]

Ist \Sp{erstens} \(|\alpha_j|>0\), so folgt \(|\xi|\leqq|\alpha_j|(|z_1|+\cdots+|z_j|\Sic{19}<|\alpha_j|\), \(|x_k|\leqq r(|z_1|+\cdots+|z_j|)<r\); alsdann ist das betreffende System \(x_1\), \(\ldots\) \(x_n\) kein Gitterpunkt, denn für einen Gitterpunkt, bei dem die Beträge \(|x_k|\leqq r\) sind und \(z_j\neq 0\) ist, muß \(|\xi|\geqq|\alpha_j|\) sein.

Ist \Sp{zweitens} \(\alpha_j=0\), so sei \(P_\varkappa\) die erste Substitution der Kette, für welche sich \(\alpha_1^{(\varkappa)}=\cdots=\alpha_j^{(\varkappa)}=0\) findet, während, wenn \(\varkappa>1\) ist, in der zu \(P_{\varkappa-1}\) gehörenden Form \(\chi_{\varkappa-1}\) der erste nicht verschwindende Coefficient \(\alpha_{j'}^{(\varkappa-1)}\) mit einem Index \(j'\leqq j\) sei. Dann ist also \(r_\varkappa\) die kleinste Zahl, für welche die ersten \(j'\) Verticalreihen einer zugehörigen Substitution sämmtlich \(\xi=0\) machen. Nun gehören zufolge einer in 8. getroffenen Festsetzung die ersten \(j\) Verticalreihen von \(P\) bereits zu \(P_\varkappa\) und, wenn \(\varkappa>1\) und \(j'>1\) ist, die ersten \(j'-1\) Verticalreihen von \(P\) bereits zu \(P_{\varkappa-1}\). Für das System \(z_1\), \(\ldots\) \(z_n\) folgt jetzt \(\xi=0\), \(|x_k|\leqq r_\varkappa(|z_1|+\cdots+|z_j|)<r_\varkappa\). Im Falle \(\varkappa=1\) ist \(r_1=1\) und kann also \(x_1\), \(\ldots\) \(x_n\) hier kein Gitterpunkt sein. Ist aber \(\varkappa>1\) und wäre \(x_1\), \(\ldots\) \(x_n\) hier ein Gitterpunkt, so wäre derselbe, da \(z_j\neq 0\) ist, ja vom Nullpunkte verschieden und zudem, falls \(j'>1\) ist, auch von den \NFolio{MK13}{77}Gitterpunkten in den ersten \(j'-1\) Verticalreihen von \(P_{\varkappa-1}\) unabhängig; also würde bereits zu einer gewissen Zahl \(<r_\varkappa\) eine Substitution gehören müssen, in welcher mindestens \(j'\) Verticalreihen sämmtlich \(\xi=0\) machen.

Aus dem Umstande, daß \Go{or-eq-326-31}{31)} keinen Gitterpunkt im Inneren enthält, folgt wie im ersten Beweise des \Go{or-8-tII}{Hülfssatzes II} (s. 6.), daß die Determinante \(|p_k^{(h)}|\) von \(P\) dem Betrage nach \(\leqq n!\) ist.

10. Es sei \(n>1\). Ferner wollen wir von dem Falle absehen, daß \(n=2\) und \(a\) complex ist; alsdann würde \(|\xi|=|x_1+ax_2|\) unter einer gegebenen Grenze nur für eine endliche Anzahl von ganzzahligen Systemen \(x_1\), \(x_2\) liegen, wäre also die Substitutionenkette zu \(a\) jedenfalls eine abbrechende; andererseits ist eine complexe Größe \(a=b+ic\) dann und nur dann eine algebraische Zahl zweiten Grades, wenn \(b\) sowie \(c^{2}\) rational sind.

Auf Grund der in 8. entwickelten Begriffe entsteht nun folgendes vollständige

\Head{\HeadMark{8-h332}{Kriterium für die algebraischen Zahlen nten Grades:}Kriterium für die algebraischen Zahlen \(n^{\text{ten}}\) Grades:}
Es sei \(a\) eine beliebige reelle oder complexe Größe, im ersten Falle \(\sigma=1\), im zweiten \(\sigma=2\) und \(n>\sigma\). Es sei
\[\xi=x_1+ax_2+\cdots+a^{n-1}x_n,\]
sodann \(P_1\), \(P_2\), \(P_3\), \(\ldots\) die zu \(a\) gehörige Kette von Substitutionen mit \(n\) Variabeln und \(\chi_1\), \(\chi_2\), \(\chi_3\), \(\ldots\) seien die Formen, in welche \(\xi\) durch \(P_1\), \(P_2\), \(P_3\), \(\ldots\) übergeht.

1° \Sp{Ist \(a\) nicht eine algebraische Zahl \(n^{\text{ten}}\) oder niederen Grades, so bricht die Kette niemals ab und alle Gleichungen \(\chi_1=0\), \(\chi_2=0\), \(\ldots\) sind verschieden}, (d. h. keine zwei der Formen \(\chi_1\), \(\chi_2\), \(\ldots\) unterscheiden sich bloß durch einen Factor). In jeder Form \(\chi_\varkappa\) sind alle Coefficienten von Null verschieden.

2° \Sp{Ist \(a\) eine algebraische Zahl \(n^{\text{ten}}\) Grades, so bricht die Kette niemals ab, unter den Gleichungen \(\chi_1=0\), \(\chi_2=0\), \(\ldots\) kommen nur eine} \textbf{endliche} \Sp{Anzahl verschiedener vor}, (d. h. alle diese unendlich vielen Formen entstehen aus einer endlichen Anzahl unter ihnen durch Multiplication mit Factoren), \Sp{in jeder Form \(\chi_\varkappa\) sind alle Coefficienten von Null verschieden.}

3° Ist \(a\) eine algebraische Zahl \(n-m^{\text{ten}}\) Grades, wo \(m>0\) und \(n-m>\sigma\) ist, so bricht die Kette niemals ab, unter den Gleichungen \(\chi_1=0\), \(\chi_2=0\), \(\ldots\) kommen nur eine endliche Anzahl verschiedener vor, in den Formen \(\chi_\varkappa\) sind von einer gewissen an stets die \(m\) ersten Coefficienten \(=0\), die übrigen \(n-m\) sind beständig von Null verschieden.

\NFolio{MK13}{78}4° Ist \(a\) eine algebraische Zahl \(\sigma^{\text{ten}}\) Grades (also reell und rational oder complex und vom zweiten Grade), so bricht die Kette nach einer endlichen Anzahl von Gliedern ab.

11. Wir beginnen den Nachweis dieses Satzes mit der Feststellung, daß, wenn zwei der Gleichungen \(\chi_1=0\), \(\chi_2=0\), \(\ldots\) identisch sind, die Größe \(a\) nothwendig eine algebraische Zahl \(n^{\text{ten}}\) oder niederen Grades ist.

Es seien also \(\chi_\iota\) und \(\chi_\varkappa\) zwei unter jenen Formen, die sich bloß durch einen Factor \(\theta\) unterscheiden, so daß \(\chi_\varkappa=\theta\chi_\iota\) ist. Es sei \(\iota<\varkappa\), so ist zufolge der Bemerkungen bei \Go{or-eq-323-30}{30)} der Betrag \(|\theta|<1\). Es seien \(P_\iota\) und \(P_\varkappa\) die Substitutionen der Kette, welche \(\xi\) in \(\chi_\iota\) und \(\chi_\varkappa\) überführen. Durch \(P_\varkappa P_\iota^{-1}\) geht dann \(\xi\) in \(\theta\chi_\iota P_\iota^{-1}\), d. i. in \(\theta\xi\) über. Es sei
\[|q_h^{(k)}|\quad (h,k=1,\ldots n),\tag*{32)}\]
\(h\) als den Index der Horizontal-, \(k\) als den Index der Verticalreihen gedacht, das Coefficientensystem der Substitution \(P_\varkappa P_\iota^{-1}\), so ergiebt die Vergleichung der Coefficienten in den Formen \(\theta\xi\) und \(\xi P_\varkappa P_\iota^{-1}\):
\[\EqKey{or-eq-339-33}\theta a^{k-1}=q_1^{(k)}+aq_2^{(k)}+\cdots+a^{n-1}q_n^{(k)}\quad (k=1,\ldots n).\tag*{33)}\]
Die Coefficienten \(q_h^{(k)}\) sind sämmtlich rationale Zahlen. Man entnimmt aus diesen Gleichungen, daß die Determinante
\[\EqKey{or-eq-339-34}|\theta e_h^{(k)}-q_h^{(k)}|=0\quad \left(\begin{gathered} e_h^{(k)}=0,\ h\gtrless k;\ e_h^{(h)}=1 \\ h,k=1,\ldots n \end{gathered}\right)\tag*{34)}\]
ist, eine Gleichung, die symbolisch \(|\theta P_\iota P_\iota^{-1}-P_\varkappa P_\iota^{-1}|=0\) geschrieben werden kann.

Nimmt man zwei auf einander folgende der Gleichungen \Go{or-eq-339-33}{33)}, für \(k=j\) und \(k=j+1\) (\(j=1,\ldots n-1\)), so entsteht aus ihnen durch Elimination von \(\theta\):
\[\EqKey{or-eq-340-35}q_1^{(j+1)}+a(q_2^{(j+1)}-q_1^{(j)})+\cdots+a^{n-1}(q_n^{(j+1)}-q_{n-1}^{(j)})-a^{n}q_n^{(j)}=0.\tag*{35)}\]
Man hat \(n-1\) solcher Gleichungen für \(j=1\), \(\ldots\) \(n-1\).

\Sp{Entweder} ist nun wenigstens eine unter ihnen so beschaffen, daß in ihr nicht alle Coefficienten der Potenzen von \(a\) Null sind; dann erweist sich durch die betreffende Gleichung die Größe \(a\) als eine algebraische Zahl \(u^{\text{ton}}\Sic{20}\) oder niederen Grades.

\Sp{Oder} aber, es wären die Ausdrücke in \(a\) auf den linken Seiten der Gleichungen \Go{or-eq-340-35}{35)} für \(j=1\), \(\ldots\) \(n-1\) sämmtlich identisch gleich Null; dann hätte man
\[q_1^{(j+1)}=0,\ q_2^{(j+1)}=q_1^{(j)},\ldots q_n^{(j+1)}=q_{n-1}^{(j)},\ 0=q_n^{(j)}\tag*{36)}\]
für \(j=1\), \(\ldots\) \(n-1\), also zuvörderst
\NFolio{MK13}{79}\[q_1^{(2)}=0, q_1^{(3)}=0, \ldots q_1^{(n)}=0; \quad q_n^{(1)}=0, q_n^{(2)}=0, \ldots q_n^{(n-1)}=0,\]
sodann allgemein, wenn \(k>h\) ist, \(q_h^{(k)}=q_{h-1}^{(k-1)}=\cdots=q_1^{(k-h+1)}=0\), und wenn \(k<h\) ist, \(q_h^{(k)}=q_{h+1}^{(k+1)}=\cdots=q_n^{(n-h+k)}=0\), endlich noch \(q_1^{(1)}=q_2^{(2)}=\cdots=q_n^{(n)}\), welcher Werth \(=q\) gesetzt werde. Nunmehr würden die Gleichungen \Go{or-eq-339-33}{33)} in \(\theta a^{k-1}=qa^{k-1}\) \((k=1,\ldots n)\) übergehen; man fände \(\theta=q\) und hätte allgemein \(q_h^{(k)}=qe_h^{(k)}\), also \(P_\varkappa P_\iota^{-1}=qP_\iota P_\iota^{-1}\), mithin \(P_\varkappa=\theta P_\iota\); jeder Coefficient in \(P_\varkappa\) wäre gleich dem entsprechenden Coefficienten aus \(P_\iota\), multiplicirt in \(\theta\). Nun hat von den Coefficienten in \(P_\varkappa\) wenigstens einer einen Betrag \(=r_\varkappa\) und die Beträge der Coefficienten in \(P_\iota\) sind sämmtlich \(\leqq r_\iota\); es würde somit \(r_\varkappa\leqq|\theta|r_\iota\) folgen, was mit \(r_\varkappa>r_\iota\) und \(|\theta|<1\) im Widerspruch stünde. Die zweite Annahme, daß keine der Gleichungen \Go{or-eq-340-35}{34)}\Sic{21} eine Bedingung für \(a\) giebt, ist danach unzulässig, und mithin ist nothwendig \(a\) eine algebraische Zahl \(n^{\text{ten}}\) oder niederen Grades.

12. Wir ziehen jetzt die Ergebnisse des \Go{or-8-s1}{§ 1} heran. Es sei \(\varepsilon\) eine beliebige positive Größe; wir nehmen für die linearen Formen \(\xi_1\), \(\xi_2\), \(\ldots\), an welche die Betrachtungen in \Go{or-8-s1}{§ 1} anknüpfen, die \(n+1\) Formen
\[x_1, \ldots x_n \text{ und } \frac{\xi}{\varepsilon}=\frac{1}{\varepsilon}(x_1+ax_2+\cdots+a^{n-1}x_n).\]
Der Körper \(K\) wird dann der durch
\[-1\leqq x_1\leqq 1, \ldots -1\leqq x_n\leqq 1, \quad |\xi|\leqq\varepsilon \tag*{37)}\]
bestimmte Bereich. In diesem Bereich ist offenbar stets
\[|\xi|\leqq 1+|a|+\cdots+|a^{n-1}|,\]
welche Größe \(C^*\) heiße; wir wollen deshalb jedenfalls \(\varepsilon\leqq C^*\) voraussetzen. Wir haben nach \Go{or-eq-295-12}{12)} die fundamentale Ungleichung
\[\EqKey{or-eq-343-12b}F_1\ldots F_nJ\leqq n!\,2^n, \tag*{12b)}\]
wo \(J\) das Volumen von \(K\) ist und die Bedeutung von \(F_1\), \(\ldots\) \(F_n\) aus 3. zu ersehen ist.

Es werde \(\sigma=1\) gesetzt, wenn \(a\) reell ist, \(\sigma=2\), wenn \(a\) complex ist, und im letzteren Falle setze man \(\xi=\eta+i\zeta\), so daß \(\eta\) und \(\zeta\) Formen mit reellen Coefficienten sind. Die Bedingung \(|\xi|\leqq\varepsilon\) kommt für \(\sigma=1\) auf \(-\varepsilon\leqq\xi\leqq\varepsilon\), für \(\sigma=2\) auf \(\eta^2+\zeta^2\leqq\varepsilon^2\) hinaus. Denkt man sich zu \(\xi\), bez. zu \(\eta\), \(\zeta\) weitere \(n-\sigma\) reelle lineare Formen \(v_1\), \(\ldots\) \(v_{n-\sigma}\) hinzugenommen, so daß \(n\) Formen mit einer Determinante 1 entstehen, so erkennt man, daß mit nach \NFolio{MK13}{80}Null abnehmendem \(\varepsilon\) das Verhältniß \(\frac{J}{2\varepsilon}\) für \(\sigma=1\) oder \(\frac{J}{\pi\varepsilon^2}\) für \(\sigma=2\) nach dem Werthe des über den Bereich
\[|\xi|=0, \quad -1\leqq x_1\leqq 1, \ldots -1\leqq x_n\leqq 1\]
erstreckten Integrals \(\int dv_1\ldots dv_{n-\sigma}\), also nach einer bestimmten positiven Größe convergirt. Danach wird man eine endliche von \(a\) abhängende, \Sp{von} \(\varepsilon\) aber \Sp{unabhängige} Größe \(M\) angeben können, sodaß für alle Werthe \(\varepsilon\leqq C^*\) stets
\[\left(\frac{n!\,2^n}{J}\right)^{\frac{1}{\sigma}}\varepsilon\leqq M \tag*{38)}\]
ist. Die Ungleichung \Go{or-eq-343-12b}{12b)} geht dann in
\[\EqKey{or-eq-344-39}\varepsilon(F_1\ldots F_n)^{\frac{1}{\sigma}}\leqq M \tag*{39)}\]
über. Wegen \(F_1\leqq\ldots\leqq F_n\) erhält man daraus insbesondere
\[\EqKey{or-eq-344-40}\varepsilon F_1^{\frac{n}{\sigma}}\leqq M \tag*{40)}\]
und ferner
\[\EqKey{or-eq-344-41}\varepsilon^\sigma F_1^{n-1}F_n\leqq M^\sigma. \tag*{41)}\]
Nunmehr sollen einige Folgerungen aus diesen Ungleichungen \Go{or-eq-344-40}{40)} und \Go{or-eq-344-41}{41)} entwickelt werden.

13. Wenn in einer Form \(\chi\) zur Kette der erste Coefficient \(\alpha_1=0\) ausfällt, erweist sich durch diese Gleichung \(a\) als eine algebraische Zahl \(n-1^{\text{ten}}\) oder niederen Grades. Eine solche Beschaffenheit von \(a\) wollen wir zunächst ausschließen. Dann ist also für jedes Kettenglied gewiß \(|\alpha_1|>0\). Wir zeigen, daß alsdann im Verlauf der Kette der Betrag \(|\alpha_1|\) schließlich unter jede Grenze sinken muß.

Es sei \(P\) in \Go{or-eq-321-27}{27)} eine zur Zahl \(r\) gehörende Substitution, \(\chi\) in \Go{or-eq-321-28}{28)} die zugehörige Transformirte von \(\xi\). Wir nehmen in 12. den Parameter \(\varepsilon=\frac{|\alpha_1|}{r}\); (diese Größe ist \(\leqq C^*\), weil \(|p_1^{(1)}|\), \(\ldots\) \(|p_n^{(1)}|\leqq r\) ist). Man hat hier ein von \(0\), \(\ldots\) \(0\) verschiedenes ganzzahliges System \(x_1\), \(\ldots\) \(x_n\), wofür \(|x_k|\leqq r\) \((k=1,\ldots n)\) und \(\left|\frac{\xi}{\varepsilon}\right|=\frac{|\alpha_1|}{\left|\frac{\alpha_1}{r}\right|}=r\) ist, aber kein System dieser Art, wofür stets \(|x_k|<r\) und \(\left|\frac{\xi}{\varepsilon}\right|<r\) wäre. Nach der Bedeutung von \(F_1\) (s. 3.) ist daher dann \(F_1=r\). \NFolio{MK13}{81}Die Ungleichung \Go{or-eq-344-40}{40)} ergiebt nunmehr
\[|\alpha_1|\leqq Mr^{-\frac{n-\sigma}{\sigma}}. \tag*{42)}\]

Diese Abschätzung für \(|\alpha_1|\) zeigt in der That, daß mit wachsendem \(r\) der Werth \(|\alpha_1|\) schließlich unter jede Grenze sinken muß\Fn{Sind \(\alpha\), \(\beta\) zwei reelle Größen und ist \(0<|\beta|\leqq|\alpha|\), so hat man eine ganze Zahl \(y\), so daß \(|\alpha+y\beta|\leqq\frac{1}{2}|\beta|\) ist. Sind \(\alpha\), \(\beta\), \(\gamma\) drei reelle oder complexe Größen, sodaß \(0<|\gamma|\leqq|\beta|\leqq|\alpha|\) und \(\frac{\gamma}{\beta}=\delta+i\varepsilon\) nicht reell, also \(\varepsilon\neq 0\) ist, so kann man zwei reelle Größen \(v\), \(w\) finden, sodaß \(\alpha+v\beta+w\gamma=\alpha+(v+\delta w)\beta+iw\varepsilon\beta=0\) ist, und sind dann \(z\) und \(y\) zwei ganze Zahlen, sodaß \(|z-w|\leqq\frac{1}{2}\) und \(|y+\delta z-v-\delta w|\leqq\frac{1}{2}\) ist, so wird \(|\alpha+y\beta+z\gamma|\leqq\frac{1}{\sqrt{2}}|\beta|\). Mit diesen Hülfsmitteln kann man direct einsehen, daß in den Formen \(\chi\) zur Kette sogar \(|\alpha_n|\) schließlich unter jede Grenze sinkt, mit Ausnahme des Falles, daß \(n=3\), \(a\) complex und der reelle Theil von \(a\) rational ist, in welchem Falle nur \(|\alpha_1|\) und \(|\alpha_2|\) unter jede Grenze sinken, aber für \(|\alpha_3|\) eine positive untere Grenze besteht, und ferner der Fälle, daß \(a\) eine algebraische Zahl \(\sigma^{\text{ten}}\) Grades ist, in welchen Fällen die Kette mit einem letzten Gliede abbricht.}. In den bezeichneten Fällen, in denen \(\alpha_1\) niemals Null werden kann, hat infolgedessen die Kette nothwendig einen unendlichen Verlauf, sie kann niemals abbrechen.

Insbesondere bricht auf diese Weise die Kette niemals ab, wenn \(a\) \Sp{nicht} eine algebraische Zahl \(n^{\text{ten}}\) oder niedrigeren Grades ist. Verbindet man hiermit das Ergebniß aus 11, wonach unter derselben Voraussetzung niemals zwei der Formen \(\chi_\varkappa\) sich bloß durch einen Factor unterscheiden, so ist zunächst der Punkt 1° unseres Kriteriums völlig sichergestellt.

14. Um den Punkt 2° zu erweisen, nehmen wir nunmehr an, daß \(a\) als eine algebraische Zahl \(n^{\text{ten}}\) Grades gegeben ist. In diesem Falle können wir außer mit der Ungleichung \Go{or-eq-344-39}{39)} noch mit dem Satze operiren, daß die \Sp{Norm} einer von Null verschiedenen \Sp{ganzen} algebraischen Zahl eine von Null verschiedene \Sp{ganze rationale} Zahl und daher dem Betrage nach \(\geqq 1\) ist.

Es sei
\[g_0a^n+g_1a^{n-1}+\cdots+g_n=0 \tag*{43)}\]
die Gleichung \(n^{\text{ten}}\) Grades mit rationalen ganzen Coefficienten ohne gemeinsamen Theiler und positivem \(g_0\), der \(a\) genügt. Es sei, wenn \(a\) complex, \(\sigma=2\) ist, \(a^\circ\) die zu \(a\) conjugirt imaginäre Größe. Die Wurzeln jener Gleichung \(n^{\text{ten}}\) Grades außer \(a\), bez. außer \(a\) und \(a^\circ\) mögen \(a'\), \(a''\), \(\ldots\) \(a^{(n-\sigma)}\) heißen. Ferner sollen die zu einer Zahl \(\xi\) des Körpers von \(a\) conjugirten Zahlen in den Körpern von \((a^\circ)\), \(a'\), \(\ldots\) \(a^{(n-\sigma)}\) mit \((\xi^\circ)\), \(\xi'\), \(\ldots\) \(\xi^{(n-\sigma)}\) bezeichnet werden.

\NFolio{MK13}{82}Das Multiplum \(g_0a\) ist eine \Sp{ganze} algebraische Zahl \(n^{\text{ten}}\) Grades. Infolgedessen ist für ein ganzzahliges, von \(0\), \(\ldots\) \(0\) verschiedenes System \(x_1\), \(\ldots\) \(x_n\) der Werth von \(g_0^{n-1}\xi\) stets eine von Null verschiedene \Sp{ganze} Zahl im Körper von \(a\) und daher deren Norm in diesem Körper \(Nm(g_0^{n-1}\xi)=g_0^{n(n-1)}\xi(\xi^\circ)\xi'\ldots\xi^{(n-\sigma)}\) dem Betrage nach \(\geqq 1\); der eingeklammerte Factor \(\xi^\circ\) kommt für \(\sigma=2\) in Betracht und dann ist \(|\xi^\circ|=|\xi|\). Es sei \(C\) der größte Werth unter den \(n-\sigma\) Ausdrücken \(1+|a^{(j)}|+\cdots+|a^{(j)}|^{n-1}\) für \(j=1,\ldots n-\sigma\). Sind \(x_1\), \(\ldots\) \(x_n\) in ihren Beträgen \(\leqq r\), wo \(r\) eine positive Größe ist, so hat man
\[\EqKey{or-eq-351-44}|\xi^{(j)}|\leqq Cr \quad (j=1,\ldots n-\sigma) \tag*{44)}\]
und entsteht nunmehr die Ungleichung \(g_0^{n(n-1)}C^{n-\sigma}|\xi|^\sigma r^{n-\sigma}\geqq 1\) oder
\[\EqKey{or-eq-351-45}|\xi|^\sigma r^{n-\sigma}\geqq b^\sigma, \tag*{45)}\]
wo \(b\) eine gewisse nur von \(a\), nicht von der Größe von \(r\) abhängende Constante vorstellt.

Es sei wieder \(P\) die zu einer ganzen Zahl \(r\) gehörende Substitution der Kette und \(\chi\) in \Go{or-eq-321-28}{28)} die Form \(\xi P\). Dann geht, wenn für \(x_1\), \(\ldots\) \(x_n\) die erste Verticalreihe von \(P\) genommen wird, aus \Go{or-eq-351-45}{45)} zuvörderst
\[\EqKey{or-eq-352-46}|\alpha_1|\geqq br^{-\frac{n-\sigma}{\sigma}} \tag*{46)}\]
hervor.

Es sei sodann \(\varepsilon\) wieder eine beliebige positive Größe \(\leqq C^*\) und betrachten wir die Ungleichung \Go{or-eq-344-41}{41)} dafür. Nach der Bedeutung von \(F_1\) in 12. hat man ein von \(0\), \(\ldots\) \(0\) verschiedenes ganzzahliges System \(x_1\), \(\ldots\) \(x_n\), wofür \(|x_k|\leqq F_1\) \((k=1,\ldots n)\) und \(\left|\frac{\xi}{\varepsilon}\right|\leqq F_1\), also \(|\xi|\leqq\varepsilon F_1\) ist. Die Ungleichung \Go{or-eq-351-45}{45)} ergiebt daher \((\varepsilon F_1)^\sigma F_1^{n-\sigma}\geqq b^\sigma\) oder
\[\varepsilon F_1^{\frac{n}{\sigma}}\geqq b. \tag*{47)}\]
Führt man die hierdurch angewiesene untere Grenze in \Go{or-eq-344-41}{41)} ein, so folgt
\[\EqKey{or-eq-353-48}\varepsilon F_n^{\frac{n}{\sigma}}\leqq B, \tag*{48)}\]
wo \(B=\frac{M^n}{b^{n-1}}\) wieder eine nur von \(a\), nicht von \(\varepsilon\) abhängende Constante vorstellt.

Nunmehr wollen wir speciell \(\varepsilon=\frac{|\alpha_n|}{r}\) nehmen, wo \(\alpha_n\) der \NFolio{MK13}{83}letzte Coefficient in \(\chi\) ist. Dann ist \(F_n=r\); denn man hat hier \(n\) unabhängige ganzzahlige Systeme \(x_1\), \(\ldots\) \(x_n\), für welche \(|x_k|\leqq r\) \((k=1,\ldots n)\) und \(\left|\frac{\xi}{\varepsilon}\right|\leqq\frac{|\alpha_n|}{\left|\frac{\alpha_n}{r}\right|}=r\) ist, aber nach der Bedeutung von \(|\alpha_n|\) jedenfalls nicht \(n\) unabhängige ganzzahlige Systeme \(x_1\), \(\ldots\) \(x_n\), für welche \(|x_k|<r\) \((k=1,\ldots n)\) und \(\left|\frac{\xi}{\varepsilon}\right|<r\) wäre. Die Formel \Go{or-eq-353-48}{48)} ergiebt nunmehr
\[\EqKey{or-eq-354-49}|\alpha_n|\leqq Br^{-\frac{n-\sigma}{\sigma}}. \tag*{49)}\]
Wir stellen \Go{or-eq-352-46}{46)}, \Go{or-eq-354-49}{49)} und \Go{or-eq-321-29}{29)} zusammen in:
\[\EqKey{or-eq-354-50}br^{-\frac{n-\sigma}{\sigma}}\leqq|\alpha_1|\leqq\ldots\leqq|\alpha_n|\leqq Br^{-\frac{n-\sigma}{\sigma}}. \tag*{50)}\]

Man ersieht daraus zunächst, daß im Verlauf der Kette selbst \(|\alpha_n|\) schließlich unter jede Grenze sinkt. Die Kette bricht also jedenfalls niemals ab.

Gewisse weitere Ungleichungen erschließen wir für die Normen der Zahlen \(\alpha_k\) \((k=1,\ldots n)\) und für ihre conjugirten Zahlen \(\alpha_k^{(j)}\). Nach \Go{or-eq-351-44}{44)} werden wir, da die Zahlen der \(k^{\text{ten}}\) Verticalreihe von \(P\), welche \(\xi=\alpha_k\) machen, \(\leqq r\) sind,
\[\EqKey{or-eq-356-51}|\alpha_k^{(j)}|\leqq Cr \quad (j=1,\ldots n-\sigma) \tag*{51)}\]
haben. Nehmen wir dazu die in \Go{or-eq-354-49}{49)} erhaltene obere Grenze für \(|\alpha_k|\), womit noch im Falle \(\sigma=2\) sich \(|\alpha_k^\circ|\) deckt, so folgt
\[\EqKey{or-eq-356-52}|Nm(g_0^{n-1}\alpha_k)|\leqq g_0^{n(n-1)}B^\sigma C^{n-\sigma}, \tag*{52)}\]
wo die Grenze rechts nur von \(a\), nicht von der Zahl \(r\) abhängig erscheint. Nun ist \(Nm(g_0^{n-1}\alpha_k)\) eine ganze rationale Zahl und daher nach dieser Ungleichung nur einer endlichen Anzahl von Werthen bei allen möglichen Werthen von \(r\) fähig.

Andererseits hat man, indem diese Zahl \(Nm(g_0^{n-1}\alpha_k)\) von Null verschieden ist:
\[|Nm(g_0^{n-1}\alpha_k)|=g_0^{n(n-1)}|\alpha_k(\alpha_k^\circ)\alpha_k'\ldots\alpha_k^{(n-\sigma)}|\geqq 1. \tag*{53)}\]
Führt man hierin für \(|\alpha_k|(|\alpha_k^\circ|)\) die obere Grenze aus \Go{or-eq-354-50}{50)} und für die Beträge \(|\alpha_k'|\), \(\ldots\) \(|\alpha_k^{(n-\sigma)}|\) mit Ausnahme eines Factors \(|\alpha_k^{(j)}|\) die obere Grenze aus \Go{or-eq-356-51}{51)} ein, so folgt für diesen noch übrigen Betrag:
\[\EqKey{or-eq-357-54}|\alpha_k^{(j)}|\geqq cr \quad (j=1,\ldots n-\sigma), \tag*{54)}\]
wo \(c=\frac{1}{g_0^{n(n-1)}B^\sigma C^{n-\sigma-1}}\) wieder nur von \(a\), nicht von \(r\) abhängig ist.

\NFolio{MK13}{84}Sind nun \(h\), \(k\) irgend zwei der Indices \(1\), \(2\), \(\ldots\) \(n\), so hat man wegen \Go{or-eq-354-50}{50)}:
\[\left|\frac{\alpha_k}{\alpha_h}\right|\left(=\left|\frac{\alpha_k^\circ}{\alpha_h^\circ}\right|\right)\leqq\frac{B}{b} \tag*{55)}\]
und aus \Go{or-eq-356-51}{51)} und \Go{or-eq-357-54}{54)}:
\[\left|\frac{\alpha_k^{(j)}}{\alpha_h^{(j)}}\right|\leqq\frac{C}{c} \quad (j=1,\ldots n-\sigma). \tag*{56)}\]
Zudem sind \(g_0^{n-1}\alpha_h\) und \(g_0^{n-1}\alpha_k\) und alle ihre conjugirten Zahlen ganze algebraische Zahlen und liegt nach \Go{or-eq-356-52}{52)} die ganze rationale Zahl \(|Nm(g_0^{n-1}\alpha_h)|\) unter einer bestimmten von \(a\) allein abhängenden Grenze. Aus diesen Umständen geht hervor, daß in der algebraischen Gleichung \(n^{\text{ten}}\) Grades für \(t\):
\[\EqKey{or-eq-358-57}Nm(g_0^{n-1}\alpha_h)\cdot\left(t-\frac{\alpha_k}{\alpha_h}\right)\left(\left(t-\frac{\alpha_k^\circ}{\alpha_h^\circ}\right)\right)\left(t-\frac{\alpha_k'}{\alpha_h'}\right)\cdots\left(t-\frac{\alpha_k^{(n-\sigma)}}{\alpha_h^{(n-\sigma)}}\right)=0 \tag*{57)}\]
alle \(n+1\) Coefficienten der linken Seite ganze rationale Zahlen sind und in ihren Beträgen unterhalb bestimmter nur von \(a\) abhängender Grenzen liegen. Danach kommen für die Coefficienten dieser Gleichung von vorn herein für alle \(r\) nur eine endliche Anzahl von Werthsystemen und also für ein jedes Verhältniß \(\frac{\alpha_k}{\alpha_h}\) von vorn herein für alle \(r\) nur eine endliche Anzahl von algebraischen Zahlen in Betracht. Mithin können in der That die sämmtlichen unendlich vielen Linearformen \(\chi_1\), \(\chi_2\), \(\ldots\) der Kette hier, wo \(a\) eine algebraische Zahl \(n^{\text{ten}}\) Grades ist, nur eine \Sp{endliche} Anzahl von verschiedenen Verhältnissen \(\alpha_1:\alpha_2:\ldots:\alpha_n\) der Coefficienten darbieten, sie gehen also sämmtlich aus einer endlichen Anzahl unter ihnen durch Multiplication mit Factoren hervor. Damit ist der Punkt 2° unseres Kriteriums völlig erwiesen.

15. Wir können noch eine Bemerkung über die Natur derjenigen Factoren \(\theta\) hinzufügen, die hier in Beziehungen \(\chi_\varkappa=\theta\chi_\iota\) auftreten und die als Quotienten von Zahlen im Körper von \(a\) jedenfalls auch in diesem Körper liegen.

Zu jeder Substitution \(P_\iota\) der Kette kann man nach der in 2. auseinandergesetzten Methode eine ganzzahlige Substitution \(A_\iota\) mit einer Determinante \(\pm 1\) bestimmen, sodaß die Coefficienten in \(P_\iota^{-1}A_\iota\) den in \Go{or-eq-289-8}{8)} und \Go{or-eq-289-9}{9)} für die Zahlen \(\gamma_h^{(k)}\) angegebenen Bedingungen entsprechen. In dieser Substitution \(P_\iota^{-1}A_\iota\) sind die Coefficienten rationale Zahlen mit der Determinante von \(P_\iota\) als Nenner. Letztere ist nach dem in 9. Bewiesenen stets dem Betrage nach \(\leqq n!\) Nach den Bedingungen \Go{or-eq-289-8}{8)} und \Go{or-eq-289-9}{9)} kommen dadurch für \NFolio{MK13}{85}alle Coefficienten von \(P_\iota^{-1}A_\iota\) von vorn herein nur eine endliche Anzahl verschiedener Werthe in Frage. Verbindet man damit das soeben in 14. erzielte Resultat, so erkennt man, daß auch für den Inbegriff der Gleichung \(\chi_\iota=0\) und der Substitution \(P_\iota^{-1}A_\iota\) zusammen in der ganzen unendlichen Kette nur eine endliche Anzahl von verschiedenen Bestimmungen vorkommen.

Hat man nun für zwei Indices \(\iota\) und \(\varkappa\) sowohl \(\chi_\varkappa=\theta\chi_\iota\), wo \(\theta\) ein Factor ist, als auch \(P_\varkappa^{-1}A_\varkappa=P_\iota^{-1}A_\iota\), so wird \(P_\varkappa P_\iota^{-1}=A_\varkappa A_\iota^{-1}\), also eine ganzzahlige Substitution mit einer Determinante \(\pm 1\). Durch diese Substitution geht die Linearform \(\xi\) (in \Go{or-eq-320-26}{26)}) in \(\theta\xi\) über, während \(A_\iota A_\iota^{-1}\), d. i. die identische Substitution, \(\xi\) in \(\xi\) überführt. Für den Factor \(\theta\) erhält man dadurch eine Gleichung \(n^{\text{ten}}\) Grades, welche sich in der oben bei \Go{or-eq-339-34}{34)} erklärten symbolischen Weise \(|\theta A_\iota A_\iota^{-1}-A_\varkappa A_\iota^{-1}|=0\) oder \(|\theta A_\iota-A_\varkappa|=0\) schreiben läßt. In dieser Gleichung sind alle Coefficienten ganze rationale Zahlen und ist sowohl der erste wie der letzte Coefficient gleich \(\pm 1\). Also ist dann sowohl \(\theta\) wie \(\frac{1}{\theta}\) eine ganze algebraische Zahl, mithin \(\theta\) eine Einheit in dem Zahlenkörper von \(a\). Sonach gilt der Zusatz: Unter den Formen \(\chi_1\), \(\chi_2\), \(\ldots\) der Kette kann man eine endliche Anzahl angeben so, daß aus ihnen alle Formen der Kette durch Multiplication mit solchen Factoren hervorgehen, welche \Sp{Einheiten} im Körper von \(a\) sind.

Ist \(\chi_\iota=\alpha_1z_1+\cdots+\alpha_nz_n\), \(\chi_\varkappa=\beta_1z_1+\cdots+\beta_nz_n\) und sind \(r_\iota\), \(r_\varkappa\) die Zahlen, zu denen \(P_\iota\), \(P_\varkappa\) gehören, so hat man ferner nach \Go{or-eq-356-51}{51)} und \Go{or-eq-357-54}{54)}
\[cr_\iota\leqq|\alpha_k^{(j)}|\leqq Cr_\iota, \quad cr_\varkappa\leqq|\beta_k^{(j)}|\leqq Cr_\varkappa \quad \left(\begin{gathered} k=1,\ldots n, \\ j=1,\ldots n-\sigma \end{gathered}\right);\]
indem \(\beta_k=\theta\alpha_k\) ist, folgt daraus
\[\frac{c}{C}\frac{r_\varkappa}{r_\iota}\geqq|\Sic{22}\theta^{(j)}|\leqq\frac{C}{c}\frac{r_\varkappa}{r_\iota} \quad (j=1,\ldots n-\sigma).\]
Man hat sodann die von den Zahlen \(r_\iota\), \(r_\varkappa\) freie Beziehung
\[\frac{c^2}{C^2}\leqq\left|\frac{\theta^{(j_*)}}{\theta^{(j)}}\right|\leqq\frac{C^2}{c^2} \quad (j_*\neq j; j, j_*=1,\ldots n-\sigma). \tag*{58)}\]
Für die Einheiten \(\theta\), auf die man hier geführt wird, liegen also die Verhältnisse der Beträge der \(n-\sigma\) conjugirten Werthe \(\theta'\), \(\ldots\) \(\theta^{(n-\sigma)}\) stets zwischen zwei von vorn herein anzuweisenden Grenzen, ein Umstand, der für die weitere Erforschung der Substitutionenketten \NFolio{MK13}{86}zu algebraischen Zahlen \(n^{\text{ten}}\) Grades von hervorragender Bedeutung ist.

16. Es sei jetzt \(a\) eine algebraische Zahl \(n-m^{\text{ten}}\) Grades, wo \(m>0\) und \(<n\) ist, und es sei
\[\EqKey{or-eq-363-59}g_{n-m}+g_{n-m-1}a+\cdots+g_0a^{n-m}=0 \tag*{59)}\]
die Gleichung \(n-m^{\text{ten}}\) Grades mit rationalen ganzen Coefficienten ohne gemeinsamen Theiler und positivem \(g_0\), der \(a\) genügt. Es sei unter den Beträgen der Coefficienten dieser Gleichung der größte Werth \(g^*\). Man entnimmt aus \Go{or-eq-363-59}{59)}
\[g_{n-m}a^{h-1}+g_{n-m-1}a^h+\cdots+g_0a^{n-m+h-1}=0 \quad (h=1,\ldots m),\]
d. i. \(x_1+ax_2+\cdots+a^{n-1}x_n=0\) für gewisse \(m\) besondere, von \(0\), \(\ldots\) \(0\) verschiedene ganzzahlige Systeme \(x_1\), \(\ldots\) \(x_n\). Diese \(m\) Systeme sind von einander unabhängig, denn schreibt man sie in \(m\) Verticalreihen auf, so hat man in den letzten \(m\) Horizontalreihen der entstehenden Matrix, welche die Werthe \(x_{n-m+1}\), \(\ldots\) \(x_n\) enthalten, ein quadratisches Schema, wobei in der Hauptdiagonale alle Elemente \(=g_0\) und unterhalb derselben alle Elemente \(=0\) sind, ein Schema also, das die von Null verschiedene Determinante \(g_0^m\) ergiebt. Alle jene Zahlen \(x_1\), \(\ldots\) \(x_n\) sind ferner dem Betrage nach \(\leqq g^*\).

Es sei nun \(P\) eine zur Zahl \(r\) gehörende Substitution der Kette und \(\chi\) die Form, in welche \(\xi\) durch \(P\) übergeht. Aus dem eben Gesagten erkennt man, daß, sowie \(r\geqq g^*\) ist, in \(\chi\) jedenfalls \(\alpha_1=0\), \(\ldots\) \(\alpha_m=0\) sein muß. Dagegen muß stets \(\alpha_{m+1}\) von Null verschieden bleiben. Denn hätte man \(m+1\) unabhängige ganzzahlige Systeme \(x_1\), \(\ldots\) \(x_n\), wofür \(\xi=0\) ausfiele, so würde man aus den betreffenden \(m+1\) Gleichungen durch \(m\) Mal hintereinander vorgenommene Elimination der jedesmal sich darbietenden höchsten Potenz von \(a\) schließlich eine Gleichung für \(a\) mit rationalen Coefficienten von einem Grade \(<n-m\) gewinnen können.

Es sei wieder \(\sigma=1\) oder \(=2\), je nachdem \(a\) reell oder complex ist, und im letzteren Falle sei \(a^\circ\) die zu \(a\) conjugirt imaginäre Zahl. Ferner seien \(a'\), \(a''\), \(\ldots\) \(a^{(n-m-\sigma)}\) die Wurzeln der Gleichung \(n-m^{\text{ten}}\) Grades für \(a\) außer \(a\), bez. außer \(a\) und \(a^\circ\). Endlich, wenn \(\alpha\) eine Zahl im Körper von \(a\) bedeutet, so seien allgemein \((\alpha^\circ)\), \(\alpha'\), \(\ldots\) \(\alpha^{(n-m-\sigma)}\) die conjugirten Zahlen in den Körper \(n\)\Sic{23} von \((a^\circ)\), \(a'\), \(\ldots\) \(a^{(n-m-\sigma)}\).

Wir können jetzt die in 14. gewonnenen Sätze über die Substitutionenkette \(n\)\Sic{24} mit \(n\) Variabeln zu algebraischen Zahlen \(n^{\text{ten}}\) Grades in der Weise heranziehen, daß wir die Zahl \(n\) dort durch den \NFolio{MK13}{87}Werth \(n-m\) hier ersetzen. Das in \Go{or-eq-354-49}{49)} liegende Resultat zeigt alsdann, daß man im gegenwärtigen Falle zur beliebigen Zahl \(r\) stets \(n-m\) ganzzahlige Systeme \(y_1=y_1^{(k)}\), \(\ldots\) \(y_{n-m}=y_{n-m}^{(k)}\) \((k=1,\ldots n-m)\) mit von Null verschiedener Determinante finden kann, so daß alle Zahlen \(y_h^{(k)}\) darin dem Betrage nach \(\leqq r\) sind, und daß für jedes einzelne dieser \(n-m\) Systeme
\[|y_1+ay_2+\cdots+a^{n-m-1}y_{n-m}|\leqq\overline{B}r^{-\frac{n-m-\sigma}{\sigma}}\]
ausfällt, wo \(\overline{B}\) eine gewisse nur von \(a\), nicht von \(r\) abhängende Constante ist. Setzt man zu jedem dieser Systeme \(y_1\), \(\ldots\) \(y_{n-m}\) dann \(x_1=y_1\), \(\ldots\) \(x_{n-m}=y_{n-m}\), \(x_{n-m+1}=0\), \(\ldots\) \(x_n=0\), so bekommt man \(n-m\) ganzzahlige Systeme \(x_1\), \(\ldots\) \(x_n\), die von den oben erwähnten speciellen \(m\) solchen Systemen unabhängig sind. Danach wird man, sowie \(r\geqq g^*\) ist, außer \(|\alpha_1|=\cdots=|\alpha_m|=0\) weiter stets
\[\EqKey{or-eq-366-60}0<|\alpha_{m+1}|\leqq\ldots\leqq|\alpha_n|\leqq\overline{B}r^{-\frac{n-m-\sigma}{\sigma}} \tag*{60)}\]
haben.

Es sei jetzt zuvörderst \(n-m>\sigma\). Alsdann erkennt man aus \Go{or-eq-366-60}{60)}, daß die Beträge \(|\alpha_{m+1}|\), \(\ldots\) \(|\alpha_n|\) im Verlauf der Kette unter jede Grenze sinken, ohne jemals Null zu werden; die Kette bricht also jedenfalls nicht ab. Man hat ferner stets
\[\EqKey{or-eq-367-61}|\alpha_k^{(j)}|\leqq\overline{C}r \quad \left(\begin{gathered} k=m+1,\ldots n, \\ j=1,\ldots n-m-\sigma \end{gathered}\right), \tag*{61)}\]
wenn \(\overline{C}\) der größte unter den Werthen \(1+|a^{(j)}|+\cdots+|a^{(j)}|^{n-1}\) \((j=1,\ldots n-m-\sigma)\) ist. Andererseits ist \(g_0a\) eine ganze algebraische Zahl, desgleichen daher jede Zahl \(g_0^{n-1}\alpha_k\) \((k=m+1,\ldots n)\), und da diese Zahlen von Null verschieden sind, müssen mithin ihre Normen im Körper von \(a\) dem Betrage nach \(\geqq 1\) sein; man hat also
\[g_0^{(n-m)(n-1)}|\alpha_k|^\sigma|\alpha_k'\ldots\alpha_k^{(n-m-\sigma)}|\geqq 1 \quad (k=m+1,\ldots n). \tag*{62)}\]
Führt man hierin für \(n-m-\sigma\) der \(n-m-\sigma+1\) absoluten Beträge \(|\alpha_k|\), \(|\alpha_k'|\), \(\ldots\) \(|\alpha_k^{(n-m-\sigma)}|\) die in \Go{or-eq-366-60}{60)} bez. \Go{or-eq-367-61}{61)} angewiesenen oberen Grenzen ein, so erhält man für den noch übrigen dieser Beträge eine untere Grenze; man findet
\[|\alpha_k|\geqq\overline{b}r^{-\frac{n-m-\sigma}{\sigma}}, |\alpha_k^{(j)}|\geqq\overline{c}r \quad \left(\begin{gathered} k=m+1,\ldots n, \\ j=1,\ldots n-m-\sigma \end{gathered}\right) \tag*{63)}\]
mit gewissen von \(r\) nicht abhängenden Constanten \(\overline{b}\) und \(\overline{c}\), und daraus folgt dann
\[\EqKey{or-eq-367-64}\left|\frac{\alpha_k}{\alpha_h}\right|\left(=\left|\frac{\alpha_k^\circ}{\alpha_h^\circ}\right|\right)\leqq\frac{\overline{B}}{\overline{b}}, \quad \left|\frac{\alpha_k^{(j)}}{\alpha_h^{(j)}}\right|\leqq\frac{\overline{C}}{\overline{c}} \quad \left(\begin{gathered} h, k=m+1,\ldots n; h\gtrless k \\ j=1,\ldots n-m-\sigma \end{gathered}\right). \tag*{64)}\] \NFolio{MK13}{88}Andererseits findet man aus \Go{or-eq-366-60}{60)} und \Go{or-eq-367-61}{61)} die von \(r\) nicht abhängende Größe \(g_0^{(n-m)(n-1)}\overline{B}^\sigma\overline{C}^{n-m-\sigma}\) als obere Grenze für die Beträge der Normen von \(g_0^{n-1}\alpha_k\) \((k=m+1,\ldots n)\). Aus \Go{or-eq-367-64}{64)} und aus diesem letzten Umstande schließt man endlich durch die entsprechende Ueberlegung wie bei \Go{or-eq-358-57}{57)}, daß für die Verhältnisse der Coefficienten \(\alpha_{m+1}\), \(\ldots\) \(\alpha_n\) in \(\chi\) (die Zahl \(r\geqq g^*\) angenommen) nur eine endliche Anzahl von algebraischen Zahlen in Betracht kommen. Danach sind in der That sämmtliche Formen \(\chi_1\), \(\chi_2\), \(\ldots\) der Kette aus einer endlichen Anzahl unter ihnen durch Multiplication mit Factoren abzuleiten. Damit ist der Punkt 3° des Kriteriums erwiesen. Indem man noch den Umstand heranzieht, daß auch im gegenwärtigen Falle nach 9. die Determinante jeder Substitution der Kette dem Betrage nach \(\leqq n!\) ist, kann man wieder hinzufügen, daß sich unter den Formen \(\chi_1\), \(\chi_2\), \(\ldots\) eine endliche Anzahl hervorheben läßt, aus denen alle diese Formen durch Multiplication mit solchen Factoren entstehen, welche \Sp{Einheiten} in dem Zahlenkörper von \(a\) sind.

Es sei endlich \(n-m=\sigma\). Ist \(\sigma=2\), also \(a\) complex, so bleiben in \(\chi\) für \(r\geqq g^*\) allein die Coefficienten \(\alpha_{n-1}\), \(\alpha_n\) von Null verschieden. In den quadratischen Gleichungen
\[(t-g_0^{n-1}\alpha_{n-1})(t-g_0^{n-1}\alpha_{n-1}^\circ)=0, \quad (t-g_0^{n-1}\alpha_n)(t-g_0^{n-1}\alpha_n^\circ)=0\]
sind die Coefficienten ganze rationale Zahlen und hat man durch \Go{or-eq-366-60}{60)} von \(r\) unabhängige obere Grenzen für die Beträge derselben. Danach kommen für \(\alpha_{n-1}\), \(\alpha_n\) nur eine endliche Anzahl von Werthen in Betracht. Da nun nach einer Bemerkung bei \Go{or-eq-323-30}{30)} alle Formen \(\chi_\varkappa\) der Kette verschieden ausfallen, muß danach die Kette nach einer endlichen Anzahl von Gliedern abbrechen. --- Ist \(\sigma=1\), also \(a\) reell und rational, so bleibt für \(r\geqq g^*\) nur \(\alpha_n\) von Null verschieden, dabei ist \(g_0^{n-1}\alpha_n\) eine ganze rationale Zahl und liegt zufolge \Go{or-eq-366-60}{60)} dem Betrage nach unterhalb einer gewissen von \(r\) unabhängigen Grenze. Die Kette bricht daher auch hier nach einer endlichen Anzahl von Gliedern ab. Damit ist auch der letzte Punkt des in 10. aufgestellten Satzes bewiesen.

\Right{Zürich, den 9. Februar 1899.}
\selectlanguage{german}\frenchspacing
\UnitStart{9}{No. 9}{9. Zur Theorie der Einheiten (1900)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1900), pp.~90--93}
\PaperTitle{\NFolio{MK14}{90}Zur Theorie der Einheiten in den algebraischen Zahlkörpern.}
\Center{Von}
\Center{Hermann Minkowski in Zürich.}
\Center{Vorgelegt von D. Hilbert in der Sitzung vom 3. Marz\Sic{25} 1900.}
In der Theorie der algebraischen Zahlen ist die Frage von Interesse, ob in einem beliebigen \Sp{Galois}'schen Körper stets eine Einheit existirt, welche unter ihren conjugirten Zahlen ein vollständiges System unabhängiger Einheiten des Körpers darbietet. Durch die folgenden Betrachtungen wird diese Frage in bejahendem Sinne entschieden.

1. Ich benutze dabei hauptsächlich den nachstehenden Satz über das Nichtverschwinden einer gewissen Determinante:

\Sp{Hülfssatz.} \emph{Sind in einer \(m\)-reihigen Determinante}
\[A=|a_{hk}| \quad (h, k=1, 2,\ldots m)\]
\emph{von \(m^2\) reellen Größen alle Glieder \(a_{hk}\) außerhalb der Hauptdiagonale (also für \(h\gtrless k\)) \(<0\) und sind ferner die Summen}
\[a_{h1}+a_{h2}+\cdots+a_{hm}=s_h \quad (h=1, 2,\ldots m)\]
\emph{der Glieder in den einzelnen Horizontalreihen durchweg \(>0\), so ist die Determinante stets \(>0\).}

\Sp{Beweis.} Für \(m=1\) ist der Satz selbstverständlich. Um ihn für einen bestimmten Werth \(m>1\) zu erweisen, nehmen wir an, daß er für alle kleineren Werthe des \(m\) bereits sicher gestellt sei. Wir setzen \(a_{hh}=s_h+a_{hh}\Sic{26}\) \((h=1, 2,\ldots m)\) und entwickeln die Determinante \(A\) nach den \(m\) Größen \(s_1\), \(s_2\), \(\ldots\) \(s_m\). Das von \(s_1\), \(s_2\), \(\ldots\) \(s_m\) freie Glied dieser Entwickelung wird eine \(m\)-reihige Determinante \(A^*\), bei welcher in jeder Horizontalreihe die Summe aller Glieder Null ist und welche daher den Werth Null hat. Weiter wird der \NFolio{MK14}{91}Coefficient eines Products \(s_{k_1}s_{k_2}\cdots s_{k_l}\), wenn \(l\geqq 1\) und \(<m\) ist, eine Determinante von \(m-l\), also weniger als \(m\) Reihen, in welcher alle Glieder außerhalb der Hauptdiagonale negativ sind und in jeder Horizontalreihe die Summe der Glieder größer als die Summe der Glieder der entsprechenden Horizontalreihe von \(A^*\), also gewiß \(>0\) ist. Auf Grund der von uns gemachten Voraussetzung erweist sich daher jeder dieser Coefficienten \(>0\). Außerdem erscheint in jener Entwickelung noch das Glied \(s_1s_2\ldots s_m\). Nach dieser Zusammensetzung der Determinante \(A\) aus lauter positiven Termen ist sie offenber\Sic{27} \(>0\).

2. Es sei jetzt \(\theta\) eine \Sp{algebraische Zahl \(n^{\text{ten}}\) Grades} und unter den \(n\) verschiedenen conjugirten algebraischen Zahlen \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_n\), von denen \(\theta\) ein Werth ist, seien \(r\) reelle und \(\frac{1}{2}(n-r)\) Paare von conjugirt imaginären Zahlen vorhanden. Von dem Falle \(n=2\), \(r=0\) wollen wir absehen. Wir setzen \(r+\frac{1}{2}(n-r)=m+1\), und wir wollen annehmen, daß in der Reihe der \(m+1\) ersten Zahlen \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{m+1}\) die sämmtlichen reellen jener Zahlen und ferner je eine Zahl aus jedem der Paare conjugirt imaginärer Zahlen sich befinden; zudem möge die Zahl \(\theta\) selbst unter diesen \(m+1\) Zahlen vorhanden sein. Ist \(\varepsilon\) eine Einheit in dem algebraischen Körper von \(\theta\), so wollen wir mit \(l_h(\varepsilon)\) für \(h=1, 2,\ldots m+1\) den reellen Theil des Logarithmus der zu \(\varepsilon\) conjugirten Zahl im Körper von \(\theta_h\) oder das Doppelte dieses reellen Theils verstehen, je nachdem die Zahl \(\theta_h\) reell oder imaginär ist. Da die Norm einer Einheit gleich \(\pm 1\) ist, gilt dann stets:
\[\EqKey{or-eq-377-1}l_1(\varepsilon)+l_2(\varepsilon)+\cdots+l_{m+1}(\varepsilon)=0. \tag*{1)}\]

Wie \Sp{Dirichlet} gezeigt hat. kann man in dem Körper von \(\theta\) stets eine Einheit derart bestimmen, daß von ihren conjugirten Zahlen in den Körpern von \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{m+1}\) alle bis auf eine Zahl in einem beliebig angenommenen dieser Körper absolute Beträge \(<1\) haben. Es sei in solcher Weise \(\varepsilon^{(h)}\) für \(h=1, 2,\ldots m\) eine Einheit, für welche \(l_1(\varepsilon^{(h)})\), \(\ldots\) \(l_{h-1}(\varepsilon^{(h)})\), \(l_{h+1}(\varepsilon^{(h)})\), \(\ldots\) \(l_{m+1}(\varepsilon^{(h)})\), also sämmtliche Werthe \(l_k(\varepsilon^{(h)})\) für \(k\gtrless h\) \Sp{negativ} ausfallen. Dann ist mit Rücksicht auf \Go{or-eq-377-1}{1)}:
\[l_1(\varepsilon^{(h)})+\cdots+l_h(\varepsilon^{(h)})+\cdots+l_m(\varepsilon^{(h)})>0.\]
Die Determinante
\[|l_k(\varepsilon^{(h)})| \quad (h, k=1, 2,\ldots m)\]
trägt danach diesen Charakter, daß in ihr jeder Coefficient außerhalb der Hauptdiagonale negativ ist und die Summe der Glieder in jeder Horizontalreihe positiv ist. Dem Hülfssatze in 1. zufolge \NFolio{MK14}{92}ist daher diese Determinante \(>0\). Somit bilden die hier charakterisirten Einheiten \(\varepsilon^{(1)}\), \(\varepsilon^{(2)}\), \(\ldots\) \(\varepsilon^{(m)}\) ein \Sp{vollständiges} System von unabhängigen Einheiten im Körper von \(\theta\).

Bei der Methode, welche \Sp{Dirichlet} zur Herstellung eines vollständigen Systems von unabhängigen Einheiten in einem Zahlkörper gegeben hat, werden die Einheiten des Systems successive bestimmt, wobei zur Ermittlung einer weiteren Einheit, so lange das System noch nicht vollständig ist, gewisse Determinanten aus den Logarithmen der früher bestimmten Einheiten und ihrer conjugirten Zahlen bekannt sein müssen. Nach dem hier Auseinandergesetzten ist es dagegen stets möglich, Einheiten in der erforderlichen Anzahl gesondert, jede für sich, zu bestimmen mit dem Erfolge, daß sie zusammen ein vollständiges System unabhängiger Einheiten ergeben.

3. Es sei jetzt der Körper von \(\theta\) ein \Sp{Galois}'scher Körper, sodaß sich jede der Zahlen \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_n\) als eine rationale Function mit rationalen Coefficienten von jeder anderen dieser Zahlen darstellen läßt. Es sei in solcher Weise
\[\theta_h=R_h(\theta), \theta=S_h(\theta_h) \quad (h=1, 2,\ldots n),\]
wo \(R_h\), \(S_h\) Zeichen für rationale Function mit rationalen Coefficienten sind, so gilt \(S_h(R_h(\theta))=\theta\) und infolgedessen auch allgemein \(S_h(R_h(\theta_k))=\theta_k\) für jeden Index \(k=1, 2,\ldots n\). Je nachdem \(\theta\) reell oder imaginär ist, sind auch die conjugirten Zahlen alle reell oder alle imaginär, und hat man also \(m+1=n\) oder \(=\frac{1}{2}n\).

Wir bestimmen im Körper von \(\theta\) eine Einheit \(\varepsilon=f(\theta)\), wo \(f(\theta)\) eine rationale Function mit rationalen Coefficienten von \(\theta\) bedeute, so daß von den \(m+1\) conjugirten Zahlen \(f(\theta_1)\), \(f(\theta_2)\), \(\ldots\) \(f(\theta_{m+1})\) alle mit Ausnahme der einen Zahl \(f(\theta)\) absolute Beträge \(<1\) haben. Sodann sei \(\varepsilon_h\) für \(h=1, 2,\ldots m+1\) die conjugirte Zahl zu \(\varepsilon\) in dem Körper von \(\theta_h\), also \(\varepsilon_h=f(\theta_h)=f(R_h(\theta))\); dabei ist \(\varepsilon_h\) jedesmal selbst eine Zahl im Körper von \(\theta\) und sind deren conjugirte Zahlen in den Körpern von \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{m+1}\) bezüglich
\[\EqKey{or-eq-381-2}f(R_h(\theta_1)), f(R_h(\theta_2)),\ldots f(R_h(\theta_{m+1})). \tag*{2)}\]
Nun hat man bei beliebigen Werthen \(h\), \(k\) aus der Reihe \(1\), \(2\), \(\ldots\) \(m+1\) stets \(R_h(\theta_k)=R_h(R_k(\theta))=\theta_g\), wo \(g\) einen der Indices \(1\), \(2\), \(\ldots\) \(n\) bedeutet. Dabei kann nicht für zwei verschiedene Indices \(k\) bei demselben Index \(h\) hier derselbe Werth \(\theta_g\) und können auch nicht conjugirt imaginäre Werthe \(\theta_g\) resultiren, da aus dieser Relation umgekehrt \(\theta_k=S_h(\theta_g)\) folgt und unter den Zahlen \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{m+1}\) keine zwei gleich oder conjugirt imaginär sind. Danach sind die \NFolio{MK14}{93}absoluten Beträge der Größen in \Go{or-eq-381-2}{2)} abgesehen von der Reihenfolge identisch mit den Beträgen der Größen \(f(\theta_1)\), \(f(\theta_2)\), \(\ldots\) \(f(\theta_{m+1})\), es ist also einer jener Beträge \(>1\) und die \(m\) anderen sind sämmtlich \(<1\), und zwar ist für denjenigen Index \(k\) der Betrag \(|f(R_h(\theta_k))|>1\), für den \(R_h(\theta_k)\) gleich \(\theta\) bezüglich gleich der conjugirt imaginären Zahl, also \(\theta_k\) gleich \(S_h(\theta)\) bezüglich gleich der conjugirt imaginären Zahl ist. Für verschiedene Werthe \(h\) der Reihe \(1\), \(2\), \(\ldots\) \(m+1\) wird der hier in Betracht kommende Index \(k\) aus der Reihe \(1\), \(2\), \(\ldots\) \(m+1\) jedesmal ein anderer sein. Nach den Auseinandersetzungen in 2. bilden nunmehr irgend \(m\) der Zahlen \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_{m+1}\) ein vollständiges System von unabhängigen Einheiten in dem \Sp{Galois}'schen Körper von \(\theta\). Auf diese Weise resultirt der Satz:

\emph{In einem Galois'schen Körper kann man stets eine solche Einheit angeben, daß eine jede Einheit dieses Körpers ein Product aus einer Einheitswurzel und aus Potenzen dieser Einheit und ihrer conjugirten Einheiten mit rationalen Exponenten ist.}

Da ein jeder algebraischer Körper ein Unterkörper eines \Sp{Galois}'schen Körpers ist und seine Einheiten dann zugleich als Einheiten des \Sp{Galois}'schen Körpers auftreten, ist hierdurch zugleich ein bemerkenswerther Satz über die Einheiten in einem beliebigen algebraischen Körper gewonnen.

\Right{\Sp{Zürich}, den 23. Februar 1900.}
\selectlanguage{german}\frenchspacing
\UnitStart{10}{No. 10}{10. Annäherung an eine reelle Grösse (1901)}
\Source{\emph{Math.\ Ann.} 54 (1901), pp.~91--124}
\PaperTitle{\NFolio{MK15}{91}Ueber die Annäherung an eine reelle Grösse durch rationale Zahlen.}
\Center{Von}
\Center{\Name{Hermann Minkowski} in Zürich.}
Obwohl die Theorie der Annäherung an eine reelle Grösse mit Hülfe von Kettenbrüchen seit \Sp{Euler} und \Sp{Lagrange} noch mannigfache Behandlung erfahren hat, scheint einer der interessantesten Sätze auf diesem Gebiete bisher nicht bemerkt worden zu sein. Nämlich unter den verschiedenen möglichen Kettenbruchentwicklungen für eine reelle Grösse \(a\), wobei die Theilzähler \(\pm 1\) und die Theilnenner positive ganze Zahlen sind, giebt es eine bestimmte Art der Entwicklung (und zwar die am besten convergirende), \emph{für welche die sämmtlichen Näherungsbrüche \(\frac{x}{y}\) sich von vornherein in einfachster Weise charakterisiren lassen: Als Zähler und Nenner der einzelnen Näherungsbrüche erscheinen dabei genau die sämmtlichen Paare von ganzen Zahlen \(x\), \(y\), für die \(y>0\) ist, \(x\) und \(y\) relativ prim sind und dazu die Bedingung}
\[|(x-ay)y|<\frac{1}{2}\]
\emph{erfüllt ist.} Von dem Falle, dass \(a\) gleich einer ganzen Zahl \(+\frac{1}{2}\) ist, hat man hierbei abzusehen.\Fn{Bekanntlich lässt sich eine nach fallenden Potenzen von \(z\) fortschreitende convergente Reihe \[f(z)=c_{-m}z^m+c_{-m+1}z^{m-1}+\cdots+c_0+\frac{c_1}{z}+\frac{c_2}{z^2}+\cdots\] in einen Kettenbruch \[F_0(z)+\frac{1|}{|F_1(z)}+\frac{1|}{|F_2(z)}+\cdots\] umwandeln, sodass \(F_0(z)\) eine ganze rationale Function von \(z\) und \(F_1(z)\), \(F_2(z)\), \(\cdots\) ganze rationale Functionen von \(z\) mindestens vom Grade 1 sind. Dabei gilt der Satz: Ein Quotient \(\frac{P(z)}{Q(z)}\) zweier relativ primer ganzer rationaler Functionen von \(z\) ist immer dann und nur dann Näherungsbruch dieses Kettenbruchs, wenn die Entwicklung von \[(P(z)-f(z)Q(z))Q(z)\] nach fallenden Potenzen von \(z\) mit einer Potenz von \(z\), deren Exponent negativ ist, beginnt. Der Satz, den ich im Texte angebe, stellt das wohl von manchem Mathematiker vermisste Analogon in der Grössenlehre zu diesem Satze der Functionenlehre vor.}

\NFolio{MK15}{92}Auf die betreffende noch durch weitere bemerkenswerthe Eigenschaften ausgezeichnete Kettenbruchentwicklung habe ich bereits an anderer Stelle\Fn{Annales de l'École Normale supérieure, \(3^{\text{e}}\) série, t. XIII; 1896.} hingewiesen, ohne jedoch damals wahrzunehmen, dass die eben erwähnte Ungleichung für die Näherungsbrüche diese Entwicklung bereits vollständig charakterisirt.

Im Folgenden gebe ich eine auf geometrischen Betrachtungen gegründete und dadurch sehr anschauliche \emph{Theorie des Systems zweier linearer Formen \(\alpha x+\beta y\), \(\gamma x+\delta y\)} mit \emph{beliebigen} reellen Coefficienten und mit \emph{ganzzahligen} Unbestimmten. Eine Anwendung der dabei zu Tage tretenden Resultate auf die specielleren Ausdrücke \(x-ay\), \(y\) liefert dann insbesondere jene Sätze über die Annäherung an eine Grösse \(a\).

\Head{\SecKey{10-s1}§ 1.}
\SecKey{10-tI}\Sp{Satz I.} \emph{Sind \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) zwei lineare Formen mit beliebigen reellen Coefficienten \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) und einer Determinante \(\alpha\delta-\beta\gamma=1\), so giebt es stets ganze Zahlen \(x\), \(y\), die nicht beide Null sind und für welche}
\[|\xi\eta|\leqq\frac{1}{2}\]
\emph{ausfällt.}

Wird auf die Form \(\xi\eta\) eine \emph{ganzzahlige} Substitution \(x=pX+p'Y\), \(y=qX+q'Y\) mit einer \emph{Determinante} \(\pm 1\) angewandt, so nennen wir \(\xi\eta\) der transformirten Form in den neuen Variabeln \(X\), \(Y\) \emph{äquivalent.} Zugleich mit dem \Go{or-10-tI}{Satze I} beweisen wir den folgenden

\Sp{Zusatz.} \emph{Ist \(\xi\eta\) weder mit der Form \(XY\) noch mit der Form \(\frac{1}{2}(X^2-Y^2)\) äquivalent, so giebt es stets ganze Zahlen \(x\), \(y\), wofür \(\xi\neq 0\), \(\eta\neq 0\) und \(|\xi\eta|<\frac{1}{2}\) ausfällt.}

\Sp{Beweis.} Wir deuten \(x\), \(y\) als irgend welche Parallelcoordinaten in einer Ebene, wobei noch für jede der zwei Coordinaten die Entfernung Eins parallel ihrer Axe in willkürlicher Weise angenommen sein kann. Es sei \(O\) der \emph{Nullpunkt} \((x=0, y=0)\). Bedeutet \(A\) einen von \(O\) verschiedenen Punkt \(x=p\), \(y=q\), so soll der zu ihm in Bezug auf \(O\) symmetrische Punkt \(x=-p\), \(y=-q\) jedesmal mit \(A_0\) bezeichnet werden.

\NFolio{MK15}{93}Die Gesammtheit derjenigen Punkte, für welche \(x\) wie \(y\) ganze Zahlen sind, heisse das \emph{Zahlengitter}, und die einzelnen Punkte daraus sollen \emph{Gitterpunkte} heissen.

Sind \(\varrho\), \(\sigma\) positive Parameter, so bilden die vier Punkte \(R\), \(R_0\), \(S\), \(S_0\), für welche \(\xi=\varrho\), \(\eta=0\); \(\xi=-\varrho\), \(\eta=0\); \(\xi=0\), \(\eta=\sigma\); \(\xi=0\), \(\eta=-\sigma\) ist, die Ecken für ein Parallelogramm mit \(O\) als Mittelpunkt und mit den Linien \(\xi=0\), \(\eta=0\) als \emph{Diagonalen.} Ein solches Parallelogramm werde mit \(\mathfrak{P}(\varrho, \sigma)\) bezeichnet. Seine vier Seiten besitzen die Gleichungen \(\pm\frac{\xi}{\varrho}\pm\frac{\eta}{\sigma}=1\), wo für die zwei Vorzeichen alle vier Combinationen \(+\), \(+\); \(-\), \(+\); \(-\), \(-\); \(+\), \(-\) in Betracht kommen, und der Bereich von \(\mathfrak{P}(\varrho, \sigma)\) wird daher durch
\[\left|\frac{\xi}{\varrho}\right|+\left|\frac{\eta}{\sigma}\right|\leqq 1\]
dargestellt.

Wir können nun von so kleinen Werthen für \(\varrho\) und \(\sigma\) ausgehen, dass das zugehörige Parallelogramm \(\mathfrak{P}(\varrho, \sigma)\) jedenfalls keinen Gitterpunkt ausser dem Nullpunkte \(O\) in sich fasst. Dann lassen wir \(\varrho\) und \(\sigma\) \emph{unter Festhaltung der Grösse ihres Verhältnisses} \(\varrho:\sigma\) wachsen. Dabei dehnt sich \(\mathfrak{P}(\varrho, \sigma)\) nach allen Richtungen von \(O\) aus in gleichem Maasse aus. Wir müssen daher schliesslich zu gewissen Werthen \(\varrho\), \(\sigma\) kommen, wobei \(\mathfrak{P}(\varrho, \sigma)\) auf seiner \emph{Begrenzung} weitere Gitterpunkte aufnimmt, während immer noch \(O\) der einzige Gitterpunkt im \emph{Inneren} von \(\mathfrak{P}(\varrho, \sigma)\) ist. Es sei bei diesen Werthen \(\varrho\), \(\sigma\), bei denen wir nun verweilen, \(A\) \((x=p, y=q)\) ein Gitterpunkt auf der Begrenzung von \(\mathfrak{P}(\varrho, \sigma)\). Da zugleich mit \(A\) auch der Gitterpunkt \(A_0\) \((x=-p, y=-q)\) auf der Begrenzung von \(\mathfrak{P}(\varrho, \sigma)\) auftritt, so können wir annehmen, für \(A\) sei \(\eta>0\) oder \(\eta=0\), \(\xi>0\). Wir setzen für \(A\): \(\xi=\varepsilon\lambda\), \(\eta=\mu\), so dass \(\mu\geqq 0\), \(\lambda\geqq 0\), \(\varepsilon=\pm 1\) ist.

Die ganzen Zahlen \(p\), \(q\) haben gewiss keinen gemeinsamen Theiler \(>1\), weil die Strecke \(OA\) keinen Gitterpunkt zwischen \(O\) und \(A\) enthält. Wir bestimmen zwei ganze Zahlen \(r\), \(s\) irgendwie so, dass \(ps-qr=\varepsilon\) ist, und setzen
\[x=p\overline{X}+rY, \quad y=q\overline{X}+sY.\]
Dabei werde \(\varepsilon\xi=\lambda\overline{X}+\overline{\lambda}Y\), \(\eta=\mu\overline{X}+\overline{\mu}Y\). Dann haben \(\varepsilon\xi\), \(\eta\) in \(\overline{X}\), \(Y\) die Determinante \(\varepsilon\varepsilon=1\) und folgt
\[\EqKey{or-eq-398-1}Y=\lambda\eta-\mu\varepsilon\xi. \tag{1}\]

Die Gitterpunkte \(x\), \(y\) werden genau die Punkte mit ganzzahligen Bestimmungsstücken \(\overline{X}\), \(Y\). Diese Punkte ergeben auf der Linie \(Y=0\), d. i. der Geraden durch \(O\) und \(A\) die unendliche Punktreihe zu den Werthen \(\overline{X}=\cdots-2,\penalty300  -1,\penalty300  0,\penalty300  1,\penalty300  2,\penalty300  \cdots\), wobei \(\overline{X}=0\) den Nullpunkt, \NFolio{MK15}{94}\(\overline{X}=1\) den Punkt \(A\) liefert und alle diese Punkte sich in einem constanten Abstande \(=OA\) folgen. Sodann bilden sie auf einer jeden der zu \(Y=0\) parallelen Geraden \(Y=1\), \(Y=-1\), \(Y=2\), \(Y=-2\), \(\cdots\) jedesmal eine äquidistante Punktreihe mit dem gleichen constanten Abstande \(=OA\) zwischen benachbarten Punkten. Von diesen sämmtlichen einander parallelen Geraden sind \(Y=1\) und \(Y=-1\) die zwei an \(Y=0\) nächstgelegenen.

\Figs{\OneFig{MK15_094.1}{1}}
1. Wir nehmen zunächst an, dass \(A\) \emph{nicht} eine \emph{Ecke} von \(\mathfrak{P}(\varrho, \sigma)\), also \(\lambda>0\), \(\mu>0\) ist.\Fn{Wie die Buchstaben \(R\) und \(R_0\) in der Figur eingetragen sind, ist darin \(\varepsilon=1\) für den Punkt \(A\) angenommen. Die Gitterpunkte sind hier und in den weiteren Figuren durch kleine Kreise angedeutet.} Es sei \(F\) der Punkt \(\xi=-\varepsilon\lambda\), \(\eta=\mu\). Das Parallelogramm mit den Ecken \(A\), \(F\), \(A_0\), \(F_0\) ist durch \(-\lambda\leqq\xi\leqq\lambda\), \(-\mu\leqq\eta\leqq\mu\) definirt und befindet sich, von den Ecken abgesehen, ganz im Inneren des Parallelogramms \(\mathfrak{P}(\varrho, \sigma)\).

Nehmen wir weiter an, dass \(A\) auch \emph{nicht Mitte} einer Seite von \(\mathfrak{P}(\varrho, \sigma)\) ist. Die zu \(A_0OA\) parallele Gerade durch \(F\) trifft dann die Begrenzung von \(\mathfrak{P}(\varrho, \sigma)\) ausser in \(F\) in einem zweiten Punkte \(G\), so dass die Strecke \(FG\) offenbar \emph{grösser} als \(OA\) ist. Ebenso würde jede parallele Gerade zu \(A_0OA\), die in dem Streifen zwischen \(A_0OA\) und \(FG\) verläuft, eine Strecke \(>OA\) ganz im Inneren von \(\mathfrak{P}(\varrho, \sigma)\) liegen haben. Da nun im Inneren von \(\mathfrak{P}(\varrho, \sigma)\) sich kein Gitterpunkt ausser \(O\) befindet, welcher Punkt auf \(Y=0\) liegt, müssen danach die Geraden \(Y=\pm 1\) ausserhalb des durch die Parallelen \(FG\) und \(F_0G_0\) begrenzten Streifens verlaufen, d. h. für den Punkt \(F\) muss jedenfalls \(|Y|<1\) sein. Nun hat man für \(F\): \(Y=2\lambda\mu\), also folgt
\[2\lambda\mu<1.\]
Danach ist der Gitterpunkt \(A\) hier von der im \Go{or-10-tI}{Satze I} und dem Zusatze geforderten Beschaffenheit.

2. Ist \(A\) \emph{Mitte} einer Seite von \(\mathfrak{P}(\varrho, \sigma)\), also \(\lambda=\frac{1}{2}\varrho\), \(\mu=\frac{1}{2}\sigma\), so ist \(A_0OA\), also die Gerade \(Y=0\) parallel einer Seite von \(\mathfrak{P}(\varrho, \sigma)\). Jede Parallele zu \(A_0OA\), welche in's Innere von \(\mathfrak{P}(\varrho, \sigma)\) eintritt, hat dann mit \(\mathfrak{P}(\varrho, \sigma)\) eine Strecke \(=A_0OA>OA\) gemein. Die Geraden \(Y=\pm 1\) können daher nicht in's Innere von \(\mathfrak{P}(\varrho, \sigma)\) eintreten, \(\mathfrak{P}(\varrho, \sigma)\) liegt also ganz in dem Streifen \(-1\leqq Y\leqq 1\). Insbesondere gilt danach für den Punkt \(F\): \(Y\leqq 1\), d. h. man hat
\NFolio{MK15}{95}\[2\lambda\mu\leqq 1.\]
Der Punkt \(A\) hat also wieder die im \Go{or-10-tI}{Satze I} verlangte Beschaffenheit.

Das Gleichheitszeichen in dieser Ungleichung, (dessen Eintreten zugleich \(\varrho\sigma=2\) bedeuten würde), hat dann Statt, wenn eine Seite von \(\mathfrak{P}(\varrho, \sigma)\) auf die Gerade \(Y=1\) fällt. Da diese Seite an Länge \(=2OA\) ist, so enthält sie alsdann entweder \emph{innerhalb} jeder ihrer durch \(F\) getrennten Hälften je einen Gitterpunkt, in welchem Falle für diese Gitterpunkte nach dem bereits in 1. Ausgeführten sich \(\xi\neq 0\), \(\eta\neq 0\), \(|\xi\eta|<\frac{1}{2}\) herausstellt, oder aber es sind auf ihr sowohl beide Ecken wie die Mitte \(F\) Gitterpunkte. In diesem zweiten Falle wären in \(\mathfrak{P}(\varrho, \sigma)\) alle vier Mitten der Seiten Gitterpunkte. Wir können dann \(A\) als die Mitte von \(RS\), d. h. \(\varepsilon=1\) voraussetzen. Ist für \(F\) hier \(Y=1\), \(\overline{X}=g\) und setzt man \(\overline{X}=X+gY\), so sind \(A\left(\xi=\frac{1}{2}\varrho, \eta=\frac{1}{2}\sigma\right)\) und \(F\left(\xi=-\frac{1}{2}\varrho, \eta=\frac{1}{2}\sigma\right)\) durch \(X=1\), \(Y=0\) und \(X=0\), \(Y=1\) bestimmt, und hat man daher
\[\xi=\frac{1}{2}\varrho(X-Y), y\Sic{28}=\frac{1}{2}\sigma(X+Y), \varrho\sigma=2, \xi\eta=\frac{1}{2}(X^2-Y^2).\]

3. Endlich nehmen wir an, dass der Gitterpunkt \(A\) eine \emph{Ecke} von \(\mathfrak{P}(\varrho, \sigma)\), also dafür \(\xi=0\) oder \(\eta=0\) sei; dann ist selbstverständlich für diesen Punkt \(|\xi\eta|=0<\frac{1}{2}\). In jedem Falle entpricht\Sic{29} somit der Gitterpunkt \(A\) den Bedingungen des \Go{or-10-tI}{Satzes I}.

Um auch noch den Zusatz unter den letzten Umständen als richtig zu erkennen, stellen wir uns \(A\) etwa als die Ecke \(R\) \((\xi=\varrho, \eta=0)\) von \(\mathfrak{P}(\varrho, \sigma)\) vor. Dann ist nach \Go{or-eq-398-1}{(1.)}: \(Y=\varrho\eta\). Nunmehr halten wir \(\varrho\) fest und denken uns den Parameter \(\sigma\) als veränderlich. Dabei bleibt die Diagonale \(R_0R\) \((A_0OA)\) von \(\mathfrak{P}(\varrho, \sigma)\) auf \(Y=0\) fest, während sich die Endpunkte \(S_0\), \(S\) der anderen Diagonale auf der Linie \(\xi=0\) verschieben. Bei hinreichend kleinem \(\sigma\) liegt \(\mathfrak{P}(\varrho, \sigma)\) ganz im Bereiche \(-1<Y<1\), enthält dann also gewiss keinen Gitterpunkt ausser \(A_0\), \(O\), \(A\). Wird \(\sigma=\frac{1}{\varrho}\), so erreicht \(\mathfrak{P}(\varrho, \sigma)\) die Gerade \(Y=1\) mit der Ecke \(S\) \((\xi=0, \eta=\sigma)\). Fällt dabei diese Ecke zugleich in einen Gitterpunkt, so sei für ihn \(Y=1\), \(\overline{X}=g\). Setzt man alsdann \(\overline{X}=X+gY\), so gilt für \(S\): \(\xi=0\), \(\eta=\sigma\); \(X=0\), \(Y=1\), für \(R\): \(\xi=\varrho\), \(\eta=0\); \(X=1\), \(Y=0\), also hat man in diesem Falle:
\[\xi=\varrho X, \quad \eta=\sigma Y, \quad \varrho\sigma=1, \quad \xi\eta=XY.\]

Fällt hingegen der Punkt \(\xi=0\), \(\eta=\frac{1}{\varrho}\) nicht in einen Gitterpunkt, so kann man \(\sigma\) über \(\frac{1}{\varrho}\) hinaus wachsen lassen, ohne dass zunächst neue \NFolio{MK15}{96}Gitterpunkte in \(\mathfrak{P}(\varrho, \sigma)\) eintreten. Dabei wird die Strecke, welche der Bereich von \(\mathfrak{P}(\varrho, \sigma)\) aus der Linie \(Y=1\) herausschneidet und deren variable Endpunkte \(J\), \(K\) heissen mögen, nach beiden Enden zu immer ausgedehnter und wird sich schliesslich einer dieser zwei Fälle ereignen:

Entweder fällt, so lange noch diese Strecke \(JK<OA\) ist, einer ihrer Endpunkte (wie in Fig. 2 der Punkt \(J\)) in einen Gitterpunkt \(A'\) auf der Geraden \(Y=1\). Dabei reicht dann wegen \(JK<\frac{1}{2}A_0OA\) das Parallelogramm \(\mathfrak{P}(\varrho, \sigma)\) noch nicht an \(Y=2\) heran, enthält also gewiss keinen Gitterpunkt ausser \(O\), \(A\), \(A_0\), \(A'\), \(A_0'\), und zugleich liegt der Punkt \(A'\) auf \(Y=1\) näher an \(S\) (wofür \(Y<2\) ist), als an dem anderen Endpunkte (\(A_0\) in Fig. 2) der durch ihn gehenden Seite von \(\mathfrak{P}(\varrho, \sigma)\), also ist \(A'\) keinenfalls Mitte dieser Seite. In diesem Falle gilt für \(A'\) nach den früheren Bemerkungen \(\xi\neq 0\), \(\eta\neq 0\), \(|\xi\eta|<\frac{1}{2}\).

\Figs{\OneFig{MK15_096.2}{2}}
Der andere mögliche Fall ist, dass erst, wenn die Strecke \(JK\) bis zur Länge \(OA\) gewachsen ist, ihre beiden Endpunkte in Gitterpunkte zu liegen kommen. In dieser Endlage stösst dann \(\mathfrak{P}(\varrho, \sigma)\) gerade mit der Ecke \(S\) auf \(Y=2\), sodass auch hier noch \(\mathfrak{P}(\varrho, \sigma)\) keinen Gitterpunkt ausser \(O\) im Inneren enthält, aber in den Mitten aller vier Seiten Gitterpunkte aufweist. In diesem Falle erweist sich, wie schon oben unter 2. ausgeführt ist, \(\xi\eta\) als äquivalent mit \(\frac{1}{2}(X^2-Y^2)\). Werden alle erörterten Einzelheiten zusammengefasst, so tritt die Richtigkeit des zum \Go{or-10-tI}{Satze I} gemachten Zusatzes hervor.~---

Den Beweis der Ungleichung \(2\lambda\mu\leqq 1\) für den Gitterpunkt \(A\) und damit des \Go{or-10-tI}{Satzes I} können wir auch durch folgende, auf dem Begriffe des \emph{Flächeninhalts} beruhende Betrachtung erhalten, die noch zu einem weiter reichenden Resultate führt.

Da wir im Hinblick auf die festzustellende Relation \(|\xi\eta|\leqq\frac{1}{2}\) die Rolle der Formen \(\xi\), \(\eta\) vertauschen, auch \(\xi\) durch \(-\xi\) ersetzen können, wobei freilich als Werth der Determinante von \(\xi\), \(\eta\) auch \(-1\) zuzulassen ist, so dürfen wir ohne wesentliche Einschränkung annehmen, \(A\) falle auf die Seite \(RS\) von \(\mathfrak{P}(\varrho, \sigma)\) und noch derart, dass \(RA\leqq AS\) ist, d. h. wir setzen \(\varepsilon=1\) und \(\frac{\lambda}{\varrho}\geqq\frac{\mu}{\sigma}\) voraus. Indem \(A\) auf der Begrenzung von \(\mathfrak{P}(\varrho, \sigma)\) liegt, hat man
\[\EqKey{or-eq-412-2}\frac{\lambda}{\varrho}+\frac{\mu}{\sigma}=1, \tag{2}\]
also \(\frac{\lambda}{\varrho}=\frac{1}{2}+\omega\), \(\frac{\mu}{\sigma}=\frac{1}{2}-\omega\), \(\frac{\lambda\mu}{\varrho\sigma}=\frac{1}{4}-\omega^2\leqq\frac{1}{4}\). Nun werden wir \NFolio{MK15}{97}beweisen, dass für ein Parallelogramm wie \(\mathfrak{P}(\varrho, \sigma)\), welches einen Gitterpunkt \(A\) auf der Berandung, im Inneren aber \(O\) als einzigen Gitterpunkt enthält, stets
\[\EqKey{or-eq-412-3}\varrho\sigma\leqq 2 \tag{3}\]
gilt. Daraus folgt dann unmittelbar \(\lambda\mu\leqq\frac{1}{2}\). Dieser Satz \Go{or-eq-412-3}{(3)} ist aber einschneidender.

Der \emph{Flächeninhalt} von \(\mathfrak{P}(\varrho, \sigma)\), d. h. das Doppelintegral \(\int\int dxdy\), über diesen Bereich erstreckt, ist, da \(\xi\), \(\eta\) die Determinante \(\pm 1\) in \(x\), \(y\) haben, \(=4\cdot\frac{1}{2}\varrho\sigma=2\varrho\sigma\). Es seien nun \(H\), \(K\) (Fig. 1) die Schnittpunkte von \(Y=1\) mit den Geraden \(S_0R_0\) und \(RS\). Wegen \Go{or-eq-412-2}{(2)} haben die Formen \(\frac{\xi}{\varrho}+\frac{\eta}{\sigma}\) und \(Y\) die Determinante 1 in den Variabeln \(\overline{X}\), \(Y\) und dann eine Determinante \(\pm 1\) in \(x\), \(y\). Also ist der Flächeninhalt des Parallelogramms \(K_0H_0KH\) gleich 4.

Tritt nun die Strecke \(HK\) in das \emph{Innere} von \(\mathfrak{P}(\varrho, \sigma)\) ein, so liegt \(K\) auf \(RS\) zwischen \(A\) und \(S\) und hat \(HK\) mit \(\mathfrak{P}(\varrho, \sigma)\) eine Strecke \(JK\) gemein, die nothwendig \(\leqq OA\) ist, weil kein Gitterpunkt ausser \(O\) im Inneren von \(\mathfrak{P}(\varrho, \sigma)\) liegt. Wegen \(JK\leqq OA\) liegt \(J\) auf \(R_0S\) und so, dass \(R_0J\geqq JS\) ist. Infolgedessen ist der Flächeninhalt des Dreiecks \(JKS\) nicht grösser als der des Dreiecks \(JHR_0\). Nun entsteht das Parallelogramm \(RSR_0S_0\) aus dem Parallelogramm \(K_0H_0KH\), indem von letzterem die Dreiecke \(J_0H_0R\) und \(JHR_0\) fortgenommen und die Dreiecke \(J_0K_0S_0\) und \(JKS\) von nicht grösserem Flächeninhalte hinzugefügt werden. Daraus folgt für die Flächeninhalte der zwei Parallelogramme das Verhältniss \(2\varrho\sigma\leqq 4\).

Tritt jedoch die Strecke \(HK\) überhaupt nicht in das Innere von \(\mathfrak{P}(\varrho, \sigma)\) ein, so ist das Parallelogramm \(RSR_0S_0\) ganz im Parallelogramme \(K_0H_0KH\) enthalten und daher ebenfalls \(2\varrho\sigma\leqq 4\).

\Head{\SecKey{10-s2}§ 2.}
1. Es mögen \(\xi\) und \(\eta\) dieselbe Bedeutung wie in \Go{or-10-tI}{Satz I} haben. Wir wollen jedoch jetzt von vornherein die besonderen Fälle ausschliessen, dass die Form \(\xi\eta\) der Variabeln \(x\), \(y\) mit der Form \(XY\) oder mit der Form \(\frac{1}{2}(X^2-Y^2)\) der Variabeln \(X\), \(Y\) äquivalent ist. Von diesen Ausnahmefällen abgesehen, gilt der

\SecKey{10-tII}\Sp{Satz II.} \emph{Sind \(x=p\), \(y=q\) zwei relativ prime ganze Zahlen, wofür \(|\xi|>0\) und \(|\xi\eta|<\frac{1}{2}\) ausfällt, so kann man stets zwei ganze Zahlen} \NFolio{MK15}{98}\emph{\(x=p'\), \(y=q'\) finden, so dass \(pq'-qp'=\pm 1\) ist und für welche ebenfalls \(|\xi\eta|<\frac{1}{2}\) ist, aber \(|\xi|\) kleiner ausfällt als für das erstere System.}

\Sp{Beweis.} Da wir anstatt \(p\), \(q\) ebensogut das System \(-p\), \(-q\) zu Grunde legen können, nehmen wir an, für \(x=p\), \(y=q\) sei \(\xi=\varepsilon\lambda\), \(\eta=\mu\) und dabei \(\mu>0\), \(\lambda>0\), \(\varepsilon=\pm 1\) oder \(\mu=0\), \(\lambda>0\), \(\varepsilon=1\). Wir bestimmen zwei ganze Zahlen \(r\), \(s\) irgendwie so, dass
\[ps-qr=\varepsilon\]
ist, und setzen
\[x=p\overline{X}+rY, \quad y=q\overline{X}+sY.\]
Alsdann sei
\[\varepsilon\xi=\lambda\overline{X}+\overline{\lambda}Y, \quad \eta=\mu\overline{X}+\overline{\mu}Y,\]
so folgt noch
\[\lambda\overline{\mu}-\mu\overline{\lambda}=1, \quad Y=\lambda\eta-\mu\varepsilon\xi=\varepsilon(py-qx).\]

Wir bezeichnen den Gitterpunkt \(x=p\), \(y=q\) \((\xi=\varepsilon\lambda, \eta=\mu)\) mit \(A\), ferner, wenn \(\mu>0\) ist, mit \(F\) den Punkt \(\xi=-\varepsilon\lambda\), \(\eta=\mu\). Für \(F\) wird \(Y=2\lambda\mu\), d. i. \(Y<1\) auf Grund unserer Voraussetzung über den Gitterpunkt \(A\). Die Geraden \(Y=\pm 1\) schliessen also das Parallelogramm mit den Ecken \(A\), \(F\), \(A_0\), \(F_0\) ganz zwischen sich ein, ohne es zu treffen, so dass insbesondere \(F\) und \(F_0\) gewiss nicht Gitterpunkte sind.

\Figs{\OneFig{MK15_098.3}{3}}
Die Gerade \(Y=1\) trifft nun die Linien \(\xi=-\varepsilon\lambda\), \(\xi=0\), \(\xi=\varepsilon\lambda\) in drei Punkten \(H\), \(I\Sic{30}\), \(K\) (Fig. 3), für die \(\eta=\frac{1-\lambda\mu}{\lambda}\), \(\eta=\frac{1}{\lambda}\), \(\eta=\frac{1+\lambda\mu}{\lambda}\) ist, welche Grössen sämmtlich \(>\mu\) sind. Da \(HJ=JK=OA\) ist, so werden auf dieser Geraden \(Y=1\) entweder die drei Punkte \(H\), \(J\), \(K\) Gitterpunkte sein, oder es liegt ein Gitterpunkt \(B\) innerhalb der Strecke \(HJ\) und ein Gitterpunkt \(C\) innerhalb der Strecke \(JK\). In diesem letzteren Falle sei dann \(M\) der Schnittpunkt der Geraden \(FB\) (oder \(A_0B\) im Falle \(\mu=0\)) mit der Geraden \(\xi=0\) und \(N\) der Schnittpunkt der Geraden \(AC\) mit der Geraden \(\xi=0\).

Wir bezeichnen nun mit \(A'\) \((x=p', y=q')\) \emph{erstens}, wenn \(J\) ein Gitterpunkt ist, diesen Gitterpunkt, \emph{zweitens}, wenn in \(J\) kein Gitterpunkt \NFolio{MK15}{99}fällt und wenn zugleich \(M\) näher an \(O\) liegt als \(N\), also \(OM<ON\) ist, den Gitterpunkt \(B\), \emph{drittens}, wenn in \(J\) kein Gitterpunkt fällt und dabei \(OM\geqq ON\) ist, den Gitterpunkt \(C\). Da \(A'\) auf \(Y=1\) liegt, gilt jedesmal \(pq'-qp'=\varepsilon=\pm 1\). Für \(A'\) können wir sodann \(\xi=\varepsilon'\lambda'\), \(\eta=\mu'\) setzen, sodass \(\lambda'=0\) im ersten, \(\varepsilon'=-\varepsilon\), \(\lambda'>0\) im zweiten, \(\varepsilon'=\varepsilon\), \(\lambda'>0\) im dritten Falle ist, ferner in jedem Falle \(\lambda'<\lambda\), \(\mu'>\mu\). Im ersten Falle denken wir uns noch \(\varepsilon'=-\varepsilon\). Wir wollen ferner hier unter \(\mathfrak{P}(\varrho, \sigma)\) mit den Ecken \(RSR_0S_0\) speciell dasjenige völlig bestimmte Parallelogramm mit \(\xi=0\), \(\eta=0\) als Diagonalen verstehen, dessen Berandung sowohl den Punkt \(A\), wie den Punkt \(A'\) aufnimmt. Die Ecke \(S(\xi=0, \eta=\sigma)\) kommt dabei im ersten Falle in \(J\), im zweiten in \(M\), im dritten in \(N\) zu liegen. Wir können nun zeigen, dass in jedem Falle dieses Parallelogramm \(\mathfrak{P}(\varrho, \sigma)\) keinen Gitterpunkt ausser \(O\) im Inneren enthält und dass darin auch \(A'\) nicht Mitte einer Seite ist. Aus diesen Umständen folgt nach den Betrachtungen in \Go{or-10-s1}{§ 1}, dass \(\lambda'\mu'<\frac{1}{2}\) ist, und da zudem \(\lambda>\lambda'\geqq 0\) gilt, wird danach in der That der Gitterpunkt \(p'\), \(q'\) von der im \Go{or-10-tII}{Satze II} geforderten Beschaffenheit sein. Wir unterscheiden nun die genannten drei Fälle:

Ist \emph{erstens} \(J\) ein Gitterpunkt, \(A'=J\), so erreicht das Parallelogramm \(\mathfrak{P}(\varrho, \sigma)\) die Gerade \(Y=1\) nur im Punkte \(J\). Dieses Parallelogramm enthält daher keinen Gitterpunkt ausser \(O\) im Inneren und \(A\), \(A_0\), \(J\), \(J_0\) auf der Begrenzung. Dabei werden \(J\), \(J_0\) die Ecken \(S\), \(S_0\). Da ferner \(H\) ausserhalb dieses Parallelogramms \(\mathfrak{P}(\varrho, \sigma)\) fällt, so liegt wegen \(OH=AJ\) der Punkt \(A\) von \(S\) weiter entfernt als die Mitte \(\xi=\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) der Seite, welche \(A\) und \(S\) enthält. Man hat also \(\lambda>\frac{\varrho}{2}\), \(\mu<\frac{\sigma}{2}\). Andererseits gilt \(\lambda'=0<\frac{\varrho}{2}\), \(\mu'=\sigma>\frac{\sigma}{2}\). --- Zu bemerken ist noch, dass hier jedenfalls \(\mu>0\) ist. Denn wäre \(\mu=0\), also auch \(A\) eine Ecke in \(\mathfrak{P}(\varrho, \sigma)\), so enthielte dieses Parallelogramm in den vier Ecken Gitterpunkte. Dann wäre nach \Go{or-10-s1}{§ 1}, 3. die Form \(\xi\eta\) der Variabeln \(x\), \(y\) äquivalent mit der Form \(XY\) der Variabeln \(X\), \(Y\).

Wir verfolgen jetzt die Annahme, dass \(J\) kein Gitterpunkt ist. Es bedeute noch \(G\) den Schnittpunkt der Geraden \(FB\) mit der Geraden \(Y=0\); dieser Punkt liegt im Falle \(\mu>0\) auf der Verlängerung von \(A_0O\) über \(A_0\) hinaus, im Falle \(\mu=0\) fällt er mit \(A_0\) zusammen. Aus den zwei ähnlichen Dreiecken \(GOM\) und \(BJM\) einerseits und aus den zwei ähnlichen Dreiecken \(OAN\) und \(JCN\) andererseits erhält man die Proportionen
\[\EqKey{or-eq-425-1}\frac{JM}{OJ+JM}=\frac{BJ}{GO}, \quad \frac{JN}{OJ+JN}=\frac{JC}{OA}. \tag{1}\]

\NFolio{MK15}{100}Der \emph{zweite} der obigen Fälle, \(A'=B\), hat Statt, wenn \(J\) kein Gitterpunkt ist und dabei \(OM<ON\) ist. Der gezeichneten Figur 3 ist speciell dieser Fall zu Grunde gelegt. Dabei giebt dann \(FBM\) (\(A_0BM\) für \(\mu=0\)) eine Seite von \(\mathfrak{P}(\varrho, \sigma)\) ab. Für den Punkt \(M\) gilt hier stets \(Y<2\). Denn entweder hat man \(BJ<JC\); wegen \(BJ+JC=A_0O\) ist dann \(BJ<\frac{1}{2}A_0O\leqq\frac{1}{2}GO\) und folgt aus \Go{or-eq-425-1}{(1)}: \(JM<OJ\). Ist aber \(BJ\geqq JC\), so ist wegen \(BJ+JC=OA\) jetzt \(JC\leqq\frac{1}{2}OA\) und folgt aus der zweiten Relation in \Go{or-eq-425-1}{(1)}: \(JN\leqq OJ\), und um so mehr gilt dann \(JM<OJ\). In jedem Falle ist dann weiter \(OM<2OJ\), d. h. eben \(Y<2\) für den Punkt \(M\).

Das Parallelogramm \(\mathfrak{P}(\varrho, \sigma)\) liegt somit hier ganz im Bereiche \(-2<Y<2\). Von der Geraden \(Y=1\) enthält es eine Strecke mit \(B\) als einem Endpunkte und mit einem Punkte zwischen \(J\) und \(C\) als anderem Endpunkte, von der Geraden \(Y=0\) enthält es die Strecke \(A_0OA\). Von Gitterpunkten finden sich also darin allein \(O\) im Inneren und \(A\), \(A_0\), \(B\), \(B_0\) auf der Begrenzung. Da ferner \(BC=OA\) ist, die Strecke \(BC\) bei \(B\) in's Innere von \(\mathfrak{P}(\varrho, \sigma)\) eintritt, aber \(C\) ausserhalb \(\mathfrak{P}(\varrho, \sigma)\) fällt, so liegt \(B\) an \(S(=M)\) \emph{näher} als die Mitte \(\xi=-\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) der \(B\) und \(S\) enthaltenden Seite von \(\mathfrak{P}(\varrho, \sigma)\), man hat also \(\lambda'<\frac{\varrho}{2}\), \(\mu'>\frac{\sigma}{2}\); und andererseits liegt deshalb der Punkt \(A\) von der Ecke \(S(=M)\) \emph{weiter} ab als die Mitte \(\xi=\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) der \(A\) und \(S\) enthaltenden Seite von \(\mathfrak{P}(\varrho, \sigma)\), mithin ist \(\lambda>\frac{\varrho}{2}\), \(\mu<\frac{\sigma}{2}\).

Ueber die Ermittlung des Gitterpunktes \(A'\) in diesen beiden ersten Fällen bemerken wir Folgendes: Man hat für \(A'\) hier \(\xi=-\varepsilon\lambda'\), \(\eta=\mu'\) und \(0\leqq\lambda'<\lambda\), andererseits \(\overline{X}=g\), \(Y=1\), wo \(g\) eine ganze Zahl ist, und dann \(p'=r+gp\), \(q'=s+gq\). Nun folgt \(-\varepsilon\lambda'=\varepsilon(\overline{\lambda}+g\lambda)\), also soll \(0\leqq-\overline{\lambda}-g\lambda<\lambda\) oder \(0\leqq-\frac{\overline{\lambda}}{\lambda}-g<1\) sein. Danach ist \(g\) die grösste in \(-\frac{\overline{\lambda}}{\lambda}\) enthaltene ganze Zahl:
\[g=\left[-\frac{\overline{\lambda}}{\lambda}\right].\]

Die Relation \(Y=1\) für \(A'\) ist gleichbedeutend mit \(\lambda\mu'+\mu\lambda'=1\). Ist nun \(-\frac{\overline{\lambda}}{\lambda}\) genau eine ganze Zahl, so wird \(\lambda'=0\), \(A'=J\). Anderenfalls wird \(\lambda'>0\) und ist der Punkt \(M\) auf der Geraden \(FB\) (\(A_0B\) für \(\mu=0\)) bestimmt durch \(\xi=0\), \(\frac{\eta-\mu'}{\xi+\varepsilon\lambda'}=\frac{\eta-\mu}{\xi+\varepsilon\lambda}\), also für \(M\): \(\eta(\lambda-\lambda')=\lambda\mu'-\mu\lambda'=2\lambda\mu'-1\), der Punkt \(N\) auf der Geraden \(AC\) hingegen \NFolio{MK15}{101}ist, da \(C\) hier den Werthen \(\xi=-\varepsilon\lambda'+\varepsilon\lambda\), \(\eta=\mu'+\mu\) entspricht, bestimmt durch \(\xi=0\), \(\frac{\eta-\mu'-\mu}{\xi+\varepsilon\lambda'-\varepsilon\lambda}=\frac{\eta-\mu}{\xi-\varepsilon\lambda}\), also für \(N\): \(\eta\lambda'=\lambda\mu'+\mu\lambda'=1\). Die Relation \(OM<ON\) kommt danach auf \(\frac{2\lambda\mu'-1}{\lambda-\lambda'}<\frac{1}{\lambda'}\) d. i., da \(\lambda>0\) ist, auf \(2\lambda'\mu'<1\) hinaus.

Endlich nehmen wir als \emph{dritten} Fall den, dass \(J\) kein Gitterpunkt ist und dabei \(OM\geqq ON\) gilt. Dann hat für \(A'(\xi=\varepsilon'\lambda', \eta=\mu')\) der Punkt \(C\) einzutreten, so dass \(\varepsilon'=\varepsilon\) ist. Für \(B\) ist dann \(\xi=-\varepsilon(\lambda-\lambda')\), \(\eta=\mu'-\mu\); es folgt also zunächst \(\mu'-\mu>\mu\). Die Relation \(OM\geqq ON\) kommt hier nach der eben gemachten Ausführung auf \(2(\lambda-\lambda')(\mu'-\mu)\geqq 1\) hinaus.

Es sei zunächst \(OM>ON\). Aus \(JM>JN\) folgt nach \Go{or-eq-425-1}{(1)}, da \(GO\geqq OA\) ist, \(BJ>JC\). Diese Beziehung ist hier gleichbedeutend mit \(\lambda-\lambda'>\lambda'\). Wegen \(BJ+JC=OA\) hat man sodann \(JC<\frac{1}{2}OA\), und wegen \Go{or-eq-425-1}{(1)} daher \(JN<OJ\). Danach gilt für den Punkt \(N\) jedenfalls \(Y<2\). Das Parallelogramm \(\mathfrak{P}(\varrho, \sigma)\) reicht also nicht an \(Y=2\) heran. Von der Geraden \(Y=1\) enthält es eine Strecke mit einem Punkte zwischen \(B\) und \(J\) als einem Endpunkte und mit dem anderen Endpunkte in \(C\), von der Geraden \(Y=0\) enthält es die Strecke \(A_0OA\). Danach enthält es keinen Gitterpunkt ausser \(O\) und \(A\), \(A_0\), \(C\), \(C_0\). Da ferner \(B\) ausserhalb dieses Parallelogramms liegt und \(AC=OB\) ist, so ist \(AC\) grösser als die Hälfte der \(A\) und \(C\) enthaltenden Seite von \(\mathfrak{P}(\varrho, \sigma)\) und befindet sich daher \(C\) näher an \(S(=N)\) und \(A\) weiter von \(S\) als die Mitte \(\xi=\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) dieser Seite; man hat also \(\lambda'<\frac{\varrho}{2}<\lambda\), \(\mu'>\frac{\sigma}{2}>\mu\).

Jetzt sei \(OM=ON\), sodass \(M\) mit \(N\) zusammenfällt. Nehmen wir zudem \(\mu>0\) an, so dass \(A\) nicht Ecke in \(\mathfrak{P}(\varrho, \sigma)\) wird, so ist \(GO>A_0O\) und daher wieder \(BJ>JC\), \(\lambda-\lambda'>\lambda'\), und gelten alle Ueberlegungen wie vorhin, nur dass ausser \(A\), \(A_0\), \(C\), \(C_0\) noch die Gitterpunkte \(B\) und \(B_0\) auf die Begrenzung von \(\mathfrak{P}(\varrho, \sigma)\) zu liegen kommen. Weil \(OB\) parallel \(AC\) ist, wird dabei \(B\) Mitte einer Seite von \(\mathfrak{P}(\varrho, \sigma)\), also \(\lambda-\lambda'=\frac{\varrho}{2}\), \(\mu'-\mu=\frac{\sigma}{2}\), dagegen ist, weil \(OB=AC\) und weder \(A\) noch \(C\) eine Ecke von \(\mathfrak{P}(\varrho, \sigma)\) ist, weder \(C\) noch \(A\) Mitte einer Seite von \(\mathfrak{P}(\varrho, \sigma)\); man hat wieder \(\lambda'<\frac{\varrho}{2}<\lambda\), \(\mu'>\frac{\sigma}{2}>\mu\).

Hat man schliesslich \(OM=ON\) \emph{und dazu} \(\mu=0\), so ist \(A_0OA\) Diagonale von \(\mathfrak{P}(\varrho, \sigma)\) und fällt \(G\) mit \(A_0\) zusammen. Dann folgt \(BJ=JC=\frac{1}{2}OA\), also \(\lambda-\lambda'=\lambda'\) und weiter \(JN=OJ\), \(CN=AC=OB\). Unter diesen Umständen reicht \(\mathfrak{P}(\varrho, \sigma)\) mit der Ecke \(S\) gerade an \(Y=2\) \NFolio{MK15}{102}heran, es enthält wieder im Inneren ausser \(O\) keinen Gitterpunkt, aber nicht bloss \(B\), sondern auch \(C\) ist darin Mitte einer Seite. Für \(B\) wie für \(C\) gilt dann \(|\xi\eta|=\frac{1}{2}\). Es wäre dieses derjenige Fall, wo \(\xi\eta\) sich als äquivalent mit der Form \(\frac{1}{2}(X^2-Y^2)\) erweist, ein Fall, der vorweg ausgeschlossen wurde.

Aus den Betrachtungen in \Go{or-10-s1}{§ 1} folgt nunmehr in jedem Falle, dass der Gitterpunkt \(A'\) den Forderungen des \Go{or-10-tII}{Satzes II} entspricht. Zur Bestimmung dieses Gitterpunktes \(x=p'\), \(y=q'\) aus dem Gitterpunkte \(A\) hat sich zugleich die folgende \Sp{Regel} herausgestellt:

\emph{Man bezeichne mit \(g\) die grösste in \(-\frac{\overline{\lambda}}{\lambda}\) enthaltene ganze Zahl und setze \(h=g\) oder \(h=g+1\), je nachdem}
\[(-\overline{\lambda}-\lambda g)(\overline{\mu}+\mu g)<\text{ oder }\geqq\frac{1}{2}\]
\emph{ist. Dann hat man \(p'=r+ph\), \(q'=s+qh\).}

2. Verändern wir die Parameter \(\varrho\), \(\sigma\) des in 1. betrachteten Parallelogramms \(\mathfrak{P}(\varrho, \sigma)\) in der Weise, dass \(\sigma\) verkleinert wird, also \(S\) und \(S_0\) näher an \(O\) heranrücken, dass aber die Seiten noch fortwährend durch \(A\), \(A_0\) (und \(F\), \(F_0\)) gehen, so erhalten wir, so lange die Abnahme von \(\sigma\) eine gewisse Grenze nicht erreicht, ein neues Parallelogramm mit \(\xi=0\), \(\eta=0\) als Diagonalen, welches offenbar keine anderen Gitterpunkte ausser \(A_0\), \(O\), \(A\) enthält. Daraus geht der Satz hervor:

\SecKey{10-tIII}\Sp{Satz III.} \emph{Ist ein Gitterpunkt \(x=p\), \(y=q\) so beschaffen, dass die Zahlen \(p\), \(q\) relativ prim sind und dafür \(|\xi\eta|<\frac{1}{2}\) ausfällt, so kann man stets Parallelogramme}
\[\left|\frac{\xi}{\varrho}\right|+\left|\frac{\eta}{\sigma}\right|\leqq 1\]
\emph{construiren, welche den Gitterpunkt auf der Begrenzung liegen haben und ausser den drei Punkten \(x, y=p, q\); \(0, 0\); \(-p, -q\) überhaupt keinen Gitterpunkt enthalten.}

Wenn andererseits für einen Gitterpunkt \(x=p\), \(y=q\) ein Parallelogramm der hier bezeichneten Art existirt, so zeigt der Beweis zum \Go{or-10-tI}{Satze I}, dass umgekehrt stets \(p\), \(q\) relativ prim sind und dafür \(|\xi\eta|<\frac{1}{2}\) ausfällt.

Auf Grund dieses \Go{or-10-tIII}{Satzes III} beweisen wir über das Verhältniss der in 1. mit \(A\) und \(A'\) bezeichneten zwei Gitterpunkte den folgenden wichtigen \Sp{Zusatz}:

\emph{Es kann keinen von \(A\), \(A_0\), \(A'\), \(A_0'\) verschiedenen Gitterpunkt \(x\), \(y\) geben,} \NFolio{MK15}{103}\emph{für den ebenfalls \(x\), \(y\) relativ prim sind und ebenfalls \(|\xi\eta|<\frac{1}{2}\), dabei aber \(\lambda\geqq|\xi|\geqq\lambda'\) wäre.}

\Sp{Beweis.} Nehmen wir an, es existirte ein Gitterpunkt \(A^*\) der hier bezeichneten Art, und es sei für ihn \(|\xi|=\lambda^*\), \(|\eta|=\mu^*\). Wir hezeichnen\Sic{31} (Fig. 4) mit \(E\) den Punkt \(\xi=\lambda\), \(\eta=\mu\), mit \(E'\) den Punkt \(\xi=\lambda'\), \(\eta=\mu'\), mit \(R\) und \(S\) die Schnittpunkte der Geraden \(EE'\) mit \(\eta=0\) und \(\xi=0\), weiter mit \(L\) den Punkt \(\xi=\lambda\), \(\eta=0\), mit \(L'\) den Punkt \(\xi=\lambda'\), \(\eta=0\), endlich mit \(E^*\) den Punkt \(\xi=\lambda^*\), \(\eta=\mu^*\). Nach dem \Go{or-10-tIII}{Satze III} müsste es zufolge unserer Voraussetzungen möglich sein, ein Parallelogramm \(\mathfrak{P}(\varrho^*, \sigma^*)\) mit \(\xi=0\), \(\eta=0\) als Diagonalen zu construiren, dessen Begrenzung den Punkt \(A^*\) aufnimmt, welches aber weder \(A\) noch \(A'\) enthielte. Sind \(R^*\), \(S^*\) die Ecken \(\xi=\varrho^*\), \(\eta=0\) und \(\xi=0\), \(\eta=\sigma^*\) dieses Parallelogramms, so enthält die Strecke \(R^*S^*\) den Punkt \(E^*\), es darf aber weder \(E\), noch \(E'\) dem Dreiecke \(OR^*S^*\) angehören. Da nun nach Voraussetzung \(E^*\) in dem Parallelstreifen \(\lambda'\leqq\xi\leqq\lambda\) liegt und noch dafür \(\eta\geqq 0\) ist, müsste danach \(E^*\) sich nothwendig im Viereck \(L'LEE'\) und dabei nicht auf der Seite \(EE'\) desselben befinden. Aber das Parallelogramm \(RSR_0S_0\) enthält im Inneren \(O\) als einzigen Gitterpunkt, danach kann \(E^*\) nicht in \(L'LEE'\) bei Ausschluss der Strecke \(EE'\) liegen. Ein Gitterpunkt, wie wir ihn in \(A^*\) angenommen haben, kann also nicht existiren.

\Figs{\OneFig{MK15_103.4}{4}}
In entsprechender Weise leuchtet ein, dass es keinen von \(A\), \(A_0\), \(A'\), \(A_0'\) verschiedenen Gitterpunkt geben kann, für den ebenfalls \(x\), \(y\) relativ prim sind und ebenfalls \(|\xi\eta|<\frac{1}{2}\), dabei aber \(\mu\leqq|\eta|\leqq\mu'\) wäre.

3. Durch die aus \(A\) und \(A'\) entnommene Substitution
\[x=pX+p'Y, \quad y=qX+q'Y, \tag*{\(T\))}\]
deren Determinante \(pq'-qp'=\pm 1\) ist, geht die Form \(\xi\eta\) in eine äquivalente Form
\[\varphi X^2+\chi XY+\psi Y^2=(\varepsilon\lambda X+\varepsilon'\lambda'Y)(\mu X+\mu'Y)\]
über.

Man erhält zunächst die Gleichung \(\chi^2-4\varphi\psi=1\).

Sodann ist \(\varphi=\varepsilon\lambda\mu\), \(\psi=\varepsilon'\lambda'\mu'\) und gilt \(|\varphi|<\frac{1}{2}\), \(|\psi|<\frac{1}{2}\). Weiter hat man, wenn \(\varepsilon'=-\varepsilon\) ist, \(\lambda\mu'+\mu\lambda'=1\), \(\lambda>\lambda'\geqq 0\), \(\mu'>\mu\geqq 0\) und \(\chi=\varepsilon(\lambda\mu'-\mu\lambda')=\varepsilon(1-2\mu\lambda')\); also ist in diesem Falle \(0<\varepsilon\chi\leqq 1\). Wenn dagegen \(\varepsilon'=\varepsilon\) ist, hat man \(\lambda\mu'-\mu\lambda'=1\), \(\lambda>2\lambda'>0\), \(\mu'>2\mu\geqq 0\) \NFolio{MK15}{104}und \(\chi=\varepsilon(\lambda\mu'+\mu\lambda')=\varepsilon(1+2\mu\lambda')\); da hier \(2\mu\lambda'<\mu'\lambda'<\frac{1}{2}\) ist, folgt also \(1\leqq\varepsilon\chi<\frac{3}{2}\). Die Relation \((\lambda-\lambda')(\mu'-\mu)\geqq\frac{1}{2}\), die in diesem zweiten Falle besteht, ergiebt \(\varepsilon(\chi-\varphi-\psi)\geqq\frac{1}{2}\). --- Die Vorzeichen \(\varepsilon\) und \(\varepsilon'\) entnimmt man hiernach bereits aus dem Werthe von \(\chi\) allein, ausser wenn gerade \(\chi=\pm 1\) (also \(\varphi=0\) oder \(\psi=0\)) ist.

Da aus \(pq'-qp'=\pm 1\) schon hervorgeht, dass \(p\) und \(q\) einerseits und andererseits \(p'\) und \(q'\) relativ prim sind, so sind die besonderen Umstände, welche hier für die zwei Gitterpunkte \(A(\xi=\varepsilon\lambda, \eta=\mu)\) und \(A'(\xi=\varepsilon'\lambda', \eta=\mu')\) gelten, völlig zusammengefasst in den Beziehungen: \(\lambda>0\); \(\mu>0\), \(\varepsilon=\pm 1\) oder \(\mu=0\), \(\varepsilon=1\); \(pq'-qp'=\varepsilon\), ferner \emph{entweder:}
\[\varepsilon'=-\varepsilon, \quad \lambda>\lambda'\geqq 0, \quad \lambda\mu<\frac{1}{2}, \quad \lambda'\mu'<\frac{1}{2}\]
\emph{oder:}
\[\varepsilon'=\varepsilon, \quad \lambda>\lambda'>0, \quad \lambda\mu<\frac{1}{2}, \quad (\lambda-\lambda')(\mu'-\mu)\geqq\frac{1}{2}.\]

Bemerkenswerth ist noch, dass bei dieser zweiten Reihe von Bedingungen für \(\varepsilon'=\varepsilon\) die Ungleichung \(\lambda\mu<\frac{1}{2}\) eine Folge der übrigen Ungleichungen ist. Denn man hat hier \(\lambda\mu'-\lambda'\mu=1\). Aus
\[(\lambda-\lambda')(\mu'-\mu)\geqq\frac{1}{2}\]
und \(\lambda>\lambda'\) folgt zuvörderst \(\mu'>\mu\); sodann kann diese Ungleichung ersetzt werden durch
\[\lambda\mu'+\lambda'\mu-\lambda\mu-\lambda'\mu'\geqq\frac{1}{2}(\lambda\mu'-\lambda'\mu),\]
d. i.
\[\frac{1}{2}\lambda\mu'+\frac{3}{2}\lambda'\mu-\lambda\mu-\lambda'\mu'\geqq 0\]
oder
\[\frac{1}{2}(\lambda-\lambda')(\mu'-2\mu)\geqq\frac{1}{2}\lambda'(\mu'-\mu).\]
Daraus folgt \(\mu'-2\mu>0\). Ersetzt man weiter hier \(\lambda\mu'\) durch \(1+\lambda'\mu\), so entsteht endlich
\[\frac{1}{2}+2\lambda'\mu\geqq\lambda\mu+\lambda'\mu', \quad \text{also} \quad \frac{1}{2}\geqq\lambda\mu+\lambda'(\mu'-2\mu),\]
und daraus entnimmt man in der That \(\frac{1}{2}>\lambda\mu\).

\NFolio{MK15}{105}\Head{\SecKey{10-s3}§ 3.}
Fassen wir die Resultate des \Go{or-10-s1}{§ 1} und \Go{or-10-s2}{§ 2} zusammen und nehmen die Sätze hinzu, welche daraus bei Vertauschung der Rollen von \(\xi\) und \(\eta\), bei Ersetzung von \(\xi\), \(\eta\) durch \(\eta\), \(-\xi\), hervorgehen, so entsteht der folgende

\SecKey{10-tIV}\Sp{Satz IV.} \emph{Es seien \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) zwei lineare Formen mit beliebigen reellen Coefficienten und einer Determinante \(\alpha\delta-\beta\gamma=1\); jedoch sei die Form \(\xi\eta\) in \(x\), \(y\) nicht äquivalent mit der Form \(XY\) oder der Form \(\frac{1}{2}(X^2-Y^2)\) in \(X\), \(Y\). Alsdann lassen sich die sämmtlichen Systeme von ganzen Zahlen \(x\), \(y\), für welche \(x\), \(y\) relativ prim sind und \(|\xi\eta|<\frac{1}{2}\) und zudem \(\eta>0\), bez. \(\eta=0\), \(\xi>0\) ist, in eine Reihe nach wachsendem Werthe \(\eta\) ordnen. Dabei sind sie zugleich nach abnehmendem Werthe \(|\xi|\) geordnet.}

\emph{Für je zwei auf einander folgende Systeme \(x=p\), \(y=q\) und \(x=p'\), \(y=q'\) in der Reihe gilt dann stets}
\[pq'-qp'=\pm 1.\]

\emph{Diese Reihe weist ein bestimmtes erstes System auf, wofür \(\eta=0\), \(\xi>0\), also \(\frac{x}{\delta}=\frac{y}{-\gamma}\) und \(>0\) ist, wenn \(\frac{\delta}{-\gamma}\) rational ist; sie weist ein bestimmtes letztes System auf, wofür \(\xi=0\), \(\eta>0\), also \(\frac{x}{-\beta}=\frac{y}{\alpha}\) und \(>0\) ist, wenn \(\frac{-\beta}{\alpha}\) rational ist. Sie ist ohne ein erstes System, wenn \(\frac{\delta}{-\gamma}\) irrational ist, ohne ein letztes System, wenn \(\frac{-\beta}{\alpha}\) irrational ist; sie ist nach Anfang und Ende hin unbegrenzt, wenn sowohl \(\frac{\delta}{-\gamma}\) wie \(\frac{-\beta}{\alpha}\) irrational sind.}

\emph{Ist die Reihe ohne ein letztes System, so convergirt in ihrem Verlaufe \(|\xi|\) nach Null und wächst \(\eta\) über jede Grenze; ist sie ohne ein erstes System, so wächst bei umgekehrter Folge der Systeme in ihr \(|\xi|\) über jede Grenze und convergirt \(\eta\) nach Null.}

Diese zuletzt erwähnte Thatsache folgt aus dem Umstande, dass überhaupt nur für eine endliche Anzahl von Systemen der Reihe \(|\xi|\) oder \(\eta\) zwischen gegebenen positiven Grenzen liegen kann. Denn soll etwa \(\varrho_1\geqq|\xi|\geqq\varrho_0>0\) sein, so folgt aus \(|\xi\eta|<\frac{1}{2}\) und \(|\xi|\geqq\varrho_0\) noch \(|\eta|<\frac{1}{2\varrho_0}\); in einem Parallelogramme \(|\xi|\leqq\varrho_1\), \(|\eta|\leqq\frac{1}{2\varrho_0}\) liegen aber stets nur eine endliche Anzahl von Gitterpunkten \(x\), \(y\).

Die Reihe der hier in Betracht kommenden Gitterpunkte \(x\), \(y\), nach wachsendem Werthe ihres \(\eta\) geordnet, soll die \emph{Kette zu} den Formen \(\xi\), \(\eta\) \NFolio{MK15}{106}heissen, ein einzelner Gitterpunkt \(x=p\), \(y=q\) daraus ein \emph{Kettenglied}, ferner die mittelst zweier auf einander folgender Kettenglieder \(x=p\), \(y=q\) und \(x=p'\), \(y=q'\) gebildete Substitution
\[x=pX+p'Y, \quad y=qX+q'Y\]
eine \emph{Substitution der Kette} heissen.

Wir bezeichnen die nach einander auftretenden Kettenglieder mit
\[p_i, q_i \quad (i=\cdots-2, -1, 0, 1, 2, \cdots),\]
wobei wir, wenn ein erstes Glied vorhanden ist, \emph{diesem} Gliede und anderenfalls einem beliebig gewählten Gliede den Index 0 ertheilen wollen. Für \(x=p_i\), \(y=q_i\) setzen wir \(\xi=\varepsilon_i\lambda_i\), \(\eta=\mu_i\), so dass \(\mu_i\geqq 0\), \(\lambda_i\geqq 0\), \(\varepsilon_i=\pm 1\) sei. Ferner schreiben wir allgemein, soweit die Indices in Betracht kommen,
\[\frac{\varepsilon_i}{\varepsilon_{i-1}}=\vartheta_i.\]
Für ein etwa vorhandenes erstes Glied ist \(\varepsilon_0=1\). Für einen etwa vorhandenen letzten Index \(i=w\), wobei dann \(\lambda_w=0\) wäre, denken wir uns \(\vartheta_w=-1\) gewählt. Die Substitution
\[x=p_{i-1}X_i+p_iY_i, \quad y=q_{i-1}X_i+q_iY_i\]
oder kurz \(\begin{pmatrix} p_{i-1}, & p_i \\ q_{i-1}, & q_i \end{pmatrix}\) bezeichnen wir mit \(T_i\).

Man hat dann allgemein:
\[\lambda_{i-1}>\lambda_i, \quad \mu_{i-1}<\mu_i,\]
ferner
\[\EqKey{or-eq-458-1}\lambda_{i-1}\mu_i-\vartheta_i\mu_{i-1}\lambda_i=1, \quad p_{i-1}q_i-q_{i-1}p_i=\varepsilon_{i-1}. \tag{1}\]

Die am Schlusse von \Go{or-10-s2}{§ 2}, 1 entwickelte Regel, welche überhaupt dazu verhilft, aus einem Kettengliede das nächstfolgende abzuleiten, ergiebt einen einfachen Zusammenhang zwischen drei auf einander folgenden Kettengliedern: \(p_{i-1}\), \(q_{i-1}\); \(p_i\), \(q_i\); \(p_{i+1}\), \(q_{i+1}\). Wir können \(p_i\), \(q_i\) mit dem Gitterpunkte \(p\), \(q\) (\(\varepsilon_i\) mit \(\varepsilon\), \(\lambda_i\) mit \(\lambda\)) und \(p_{i+1}\), \(q_{i+1}\) mit \(p'\), \(q'\) aus \Go{or-10-s2}{§ 2} identificiren. Für die Zahlen \(r\), \(s\) dort, welche der Bedingung \(p_is-q_ir=\varepsilon_i\) zu genügen haben, kann man dann mit Rücksicht auf \Go{or-eq-458-1}{(1)}: \(s=-\vartheta_iq_{i-1}\), \(r=-\vartheta_ip_{i-1}\) einführen, und dabei wird
\[\xi=\varepsilon_i\overline{\lambda}=-\vartheta_i\varepsilon_{i-1}\lambda_{i-1}.\]
Also ist dann \(\overline{\lambda}\) durch \(-\lambda_{i-1}\) zu ersetzen. Dadurch entsteht die folgende \emph{Regel:}

\emph{Man bezeichne mit \(g_i\) die grösste in \(\frac{\lambda_{i-1}}{\lambda_i}\) enthaltene ganze Zahl und setze \(h_i=g_i\) oder \(=g_i+1\), je nachdem}
\NFolio{MK15}{107}\[(\lambda_{i-1}-g_i\lambda_i)(g_i\mu_i-\vartheta_i\mu_{i-1})<\text{ \emph{oder} }\geqq\frac{1}{2}\]
\emph{ist, dann gilt}
\[p_{i+1}=-\vartheta_ip_{i-1}+h_ip_i, \quad q_{i+1}=-\vartheta_iq_{i-1}+h_iq_i\]
\emph{und überdies wird \(\vartheta_{i+1}=-1\) im ersten, \(=1\) im zweiten Falle.}

Man erhält hiernach
\[\EqKey{or-eq-461-2}\begin{aligned} & \begin{pmatrix} p_{i-1}, & p_i \\ q_{i-1}, & q_i \end{pmatrix}\begin{pmatrix} 0, & -\vartheta_i \\ 1, & h_i \end{pmatrix}=\begin{pmatrix} p_i, & p_{i+1} \\ q_i, & q_{i+1} \end{pmatrix}, \\ & \begin{pmatrix} \varepsilon_{i-1}\lambda_{i-1}, & \varepsilon_i\lambda_i \\ \mu_{i-1}, & \mu_i \end{pmatrix}\begin{pmatrix} 0, & -\vartheta_i \\ 1, & h_i \end{pmatrix}=\begin{pmatrix} \varepsilon_i\lambda_i, & \varepsilon_{i+1}\lambda_{i+1} \\ \mu_i, & \mu_{i+1} \end{pmatrix}. \end{aligned} \tag{2}\]
Es wird also
\[\begin{aligned} p_{i-1}X_i+p_iY_i&=p_iX_{i+1}+p_{i+1}Y_{i+1}, \\ q_{i-1}X_i+q_iY_i&=q_iX_{i+1}+q_{i+1}Y_{i+1} \end{aligned}\]
vermöge
\[X_i=-\vartheta_iY_{i+1}, \quad Y_i=X_{i+1}+h_iY_{i+1}.\]

Setzt man allgemein \(-\frac{X_i}{Y_i}=t_i\), so gilt daher weiter
\[\EqKey{or-eq-462-3}\frac{-p_{i-1}t_i+p_i}{-q_{i-1}t_i+q_i}=\frac{-p_it_{i+1}+p_{i+1}}{-q_it_{i+1}+q_{i+1}}, \tag{3}\]
während
\[\EqKey{or-eq-462-4}t_i=\frac{\vartheta_i}{h_i-t_{i+1}} \tag{4}\]
ist. Dabei ist zu bemerken, dass Zähler und Nenner der rechten Seite von \Go{or-eq-462-3}{(3)} genau die Ausdrücke sind, die bei der naturgemässen Umformung des Zählers oder des Nenners der linken Seite je in einen Quotienten zweier ganzer Functionen von \(t_{i+1}\) als die Zähler dieser beiden Quotienten erscheinen. Aus \Go{or-eq-462-3}{(3)} und \Go{or-eq-462-4}{(4)} erhält man sogleich allgemeiner:
\[\EqKey{or-eq-462-5}\frac{-p_{i-1}t_i+p_i}{-q_{i-1}t_i+q_i}=\frac{-p_{k-1}t_k+p_k}{-q_{k-1}t_k+q_k}, \quad i<k, \tag{5}\]
wenn
\[\EqKey{or-eq-462-6}t_i=\frac{\vartheta_i}{h_i-\frac{\vartheta_{i+1}}{h_{i+1}-\ddots-\frac{\vartheta_{k-1}}{h_{k-1}-t_k}}} \tag{6}\]
ist, und dabei gilt über die Entstehung von Zähler und Nenner der rechten Seite in \Go{or-eq-462-5}{(5)} aus Zähler und Nenner der linken Seite eine ganz entsprechende Bemerkung wie bei den Beziehungen \Go{or-eq-462-3}{(3)} und \Go{or-eq-462-4}{(4)}.

Ebenso wie \(\xi\), \(\eta\) haben \(\eta\), \(-\xi\) die Determinante 1. Die Kette zu \(\eta\), \(-\xi\) ist im Wesentlichen die umgekehrte Kette zu \(\xi\), \(\eta\). Durchläuft \(p_i\), \(q_i\) die Gitterpunkte der Kette zu \(\xi\), \(\eta\) in umgekehrter Reihenfolge, \NFolio{MK15}{108}d. h. sodass die Indices \(i\) abnehmen, so hat man dabei in den Systemen \(x=-\varepsilon_ip_i\), \(y=-\varepsilon_iq_i\), (für welche \(-\xi\geqq 0\) ausfällt), die Glieder der Kette zu \(\eta\), \(-\xi\). Ueber den Fortgang in dieser letzteren Kette sei noch die aus \Go{or-eq-461-2}{(2)} folgende Beziehung:
\[\EqKey{or-eq-463-7}\begin{pmatrix} -\varepsilon_{i+1}p_{i+1}, & -\varepsilon_ip_i \\ -\varepsilon_{i+1}q_{i+1}, & -\varepsilon_iq_i \end{pmatrix}\begin{pmatrix} 0, & -\vartheta_{i+1} \\ 1, & h_i \end{pmatrix}=\begin{pmatrix} -\varepsilon_ip_i, & -\varepsilon_{i-1}p_{i-1} \\ -\varepsilon_iq_i, & -\varepsilon_{i-1}q_{i-1} \end{pmatrix} \tag{7}\]
angemerkt.

\Head{\SecKey{10-s4}§ 4.}
An die Sätze in \Go{or-10-s2}{§ 2} schliesst sich folgendes Theorem an:

\SecKey{10-tV}\Sp{Satz V.} \emph{Sind \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) zwei lineare Formen mit beliebigen reellen Coefficienten und einer Determinante \(\alpha\delta-\beta\gamma=1\) und sind \(\xi_0\), \(\eta_0\) irgend welche gegebene reelle Grössen, so giebt es stets ganze Zahlen \(x\), \(y\), für welche}
\[|(\xi-\xi_0)(\eta-\eta_0)|\leqq\frac{1}{4}\]
\emph{ausfällt.}

\Sp{Beweis.} Betrachten wir vorweg die Fälle, dass es eine ganzzahlige Substitution mit einer Determinante \(\pm 1\) giebt, durch welche die Form \(\xi\eta\) der Variabeln \(x\), \(y\) in die Form \(XY\) oder in die Form \(\frac{1}{2}(X^2-Y^2)\) der neuen Variabeln \(X\), \(Y\) übergehe. Dem Werthsysteme \(\xi=\xi_0\), \(\eta=\eta_0\) entspreche dabei das System \(X=X_0\), \(Y=Y_0\), so erweist sich vermöge jener Substitution
\[(\xi-\xi_0)(\eta-\eta_0)=(X-X_0)(Y-Y_0), \text{ bez. }=\frac{1}{2}((X-X_0)^2-(Y-Y_0)^2).\]
Bestimmen wir nun \(X\) und \(Y\) als ganze Zahlen so, dass \(|X-X_0|\leqq\frac{1}{2}\), \(|(Y-Y_0)|\leqq\frac{1}{2}\) ist, so wird im ersten Falle, wo \(\xi\eta\) äquivalent \(XY\) ist, \(|(\xi-\xi_0)(\eta-\eta_0)|\leqq\frac{1}{4}\). Dabei ist zu bemerken, dass das Gleichheitszeichen hier unter gewissen Umständen wirklich in Betracht kommt, nämlich wenn sowohl \(X_0\) wie \(Y_0\) gleich ganzen Zahlen vermehrt um \(\frac{1}{2}\) sind. --- Im zweiten Falle, wo \(\xi\eta\) äquivalent \(\frac{1}{2}(X^2-Y^2)\) ist, stellt sich sogar \(|(\xi-\xi_0)(\eta-\eta_0)|\leqq\frac{1}{8}\) heraus.

Nunmehr schliessen wir die Fälle aus, dass \(\xi\eta\) äquivalent mit \(XY\) oder mit \(\frac{1}{2}(X^2-Y^2)\) ist.

Betrachten wir irgend eine Substitution
\[x=pX+p'Y, \quad y=qX+q'Y\] \NFolio{MK15}{109}der zu \(\xi\), \(\eta\) gehörigen Kette. Wir bezeichnen den Gitterpunkt \(p\), \(q\) mit \(A\), den Gitterpunkt \(p'\), \(q'\) mit \(A'\). Nach \Go{or-10-s2}{§ 2} haben wir ein ganz bestimmtes Parallelogramm \(RSR_0S_0\) oder \(\mathfrak{P}(\varrho, \sigma)\): \(\left|\frac{\xi}{\varrho}\right|+\left|\frac{\eta}{\sigma}\right|\leqq 1\), dessen Berandung sowohl \(A\), wie \(A'\) aufnimmt. Der grösseren Anschaulichkeit wegen wollen wir in der Zeichnungsebene die Coordinaten \(x\), \(y\) derart interpretiren, dass dieses Parallelogramm \(\mathfrak{P}(\varrho, \sigma)\) ein \emph{Quadrat} im gewöhnlichen Sinne wird. Für \(p\), \(q\) sei \(\xi=\varepsilon\lambda\), \(\eta=\mu\), \((\lambda\geqq 0, \mu\geqq 0, \varepsilon=\pm 1)\), für \(p'\), \(q'\) sei \(\xi=\varepsilon'\lambda'\), \(\eta=\mu'\), \((\lambda'\geqq 0, \mu'\geqq 0, \varepsilon'=\pm 1)\). Wir haben nun die beiden, auch in \Go{or-10-s2}{§ 2} unterschiedenen Fälle \(\varepsilon'=-\varepsilon\) und \(\varepsilon'=\varepsilon\) gesondert zu untersuchen.

1°. Es sei zunächst \(\varepsilon'=-\varepsilon\) und \(\lambda>\lambda'\geqq 0\), \(\mu'>\mu\geqq 0\). Ein gleichzeitiges Eintreten von \(\mu=0\) und \(\lambda'=0\) ist dadurch ausgeschlossen, dass \(\xi\eta\) nicht äquivalent \(XY\) sein soll. Es sei \(M\) die Seitenmitte \(\xi=\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) und \(M'\) die Seitenmitte \(\xi=-\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) in \(\mathfrak{P}(\varrho, \sigma)\). Nach den Bemerkungen in \Go{or-10-s2}{§ 2} kommen \(A\) und \(A'\) derart auf der Berandung von \(\mathfrak{P}(\varrho, \sigma)\) zu liegen, dass bei einer Umlaufung derselben in einem gewissen Sinne sich \(A\), \(M\), \((S)\), \(A'\), \(M'\), \(A_0\), \(M_0\), \((S_0)\), \(A_0'\), \(M_0'\) folgen (s. Fig. 5; um die Figur nicht zu compliciren, sind darin die Seiten von \(\mathfrak{P}(\varrho, \sigma)\) nicht ausgezogen); \(A\) ist von \(M\), \(A'\) von \(M'\) verschieden.

Da wir die Rollen von \(\xi\) und \(\eta\) vertauschen, anstatt \(\xi\), \(\eta\) auch \(\eta\), \(-\xi\) zu Grunde legen können, so dürfen wir noch die Annahme \(\lambda'\mu'\geqq\lambda\mu\) machen; (weil nicht zugleich \(\lambda'=0\), \(\mu=0\) sein kann, wird dann gewiss \(\lambda'>0\), also \(A'\) von \(S\) verschieden sein). Da auf jeder Seite des Quadrates \(\mathfrak{P}(\varrho, \sigma)\) der Werth \(\left|\frac{\xi\eta}{\varrho\sigma}\right|\) stets von der Mitte der Seite nach ihren Enden hin abnimmt und dabei auf allen vier Seiten gleichen Werth erhält bei der nämlichen \emph{Entfernung} von der Seitenmitte, den Begriff der Entfernung im gewöhnlichen Sinne genommen, so läuft jene Annahme darauf hinaus, dass \(A'M'\leqq AM\) sein soll.

Wir construiren weiter das Quadrat \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\), dessen Ecken auf \(\eta=0\), \(\xi=0\) halb so grosse Entfernungen von \(O\) haben wie \(R\), \(R_0\), \(S\), \(S_0\). Die Berandung von \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) nimmt die Punkte \(X=\pm\frac{1}{2}\), \(Y=0\) und \(X=0\), \(Y=\pm\frac{1}{2}\) auf. Legen wir sodann um jeden einzigen Gitterpunkt als Mittelpunkt ein Quadrat, welches dem Quadrate \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) gleich und in den Seiten parallel gestellt ist, so ergeben diese Quadrate das Bild der in Fig. 5 mit ausgezogener Umrandung gezeichneten Quadrate. Die einzelnen Gitterpunkte sind in dieser Figur durch ihre Coordinaten \(X\), \(Y\) \NFolio{MK15}{110}angedeutet. Das erste Quadrat \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) um den Nullpunkt stösst mit Stücken seiner Seiten an die Quadrate mit den Mittelpunkten \(A\), \(A'\), \(A_0\), \(A_0'\), während es die übrigen Quadrate überhaupt nicht trifft. Danach liegen jene Quadrate offenbar so, dass keine zwei in einander eingreifen, und zwischen sich lassen sie noch lauter gleiche und parallel liegende Lücken in Form von Rechtecken, welche die einzelnen Punkte \(X+\frac{1}{2}\), \(Y+\frac{1}{2}\) mit ganzzahligen \(X\), \(Y\) zu Mittelpunkten haben.

Es sei beispielsweise \(GHJK\) die rechteckige Lücke mit dem Mittelpunkte \(X=\frac{1}{2}\), \(Y=\frac{1}{2}\) oder \(L\), so dass die Seiten \(GH\), \(HJ\), \(JK\), \(KG\)

\Figs{\OneFig{MK15_110.5}{5}}
\noindent sich an die Quadrate mit den Mittelpunkten \(X, Y=0, 0\); \(1, 0\); \(1, 1\); \(0, 1\) anlegen. Da \(AH\), \(M'GM\), \(A'K\) sämmtlich parallel der Linie \(\eta=0\) sind, so ist \(GH=MA\leqq MS\) und \(GK=M'A'<M'S\), also \(GH\geqq GK\) und überdies \(\frac{1}{2}RS\geqq GH\), \(\frac{1}{2}RS>GK\); (man beachte, dass \(A'\) nicht in \(S\) fällt). In jeder der rechteckigen Lücken ist daher eine Seite kleiner, die andere höchstens so gross als die Seite des Quadrates \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\).

Unter dem \Sp{Inhalt} einer Figur wollen wir den Werth des Integrales \(\int\int dXdY\) über ihre Fläche verstehen. Der Inhalt des Quadrates \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) ist dann, weil \(\alpha\delta-\beta\gamma=1\), \(pq'-qp'=\pm 1\) ist, gleich \(\frac{1}{2}\varrho\sigma\) und der Inhalt des Rechteckes \(GHJK\) ist \(<\frac{1}{2}\varrho\sigma\). Nun kommt \NFolio{MK15}{111}in der ganzen Ebene auf jeden Gitterpunkt \(X=X^*\), \(Y=Y^*\) einerseits ein Parallelogramm \(-\frac{1}{2}\leqq X-X^*\leqq\frac{1}{2}\), \(-\frac{1}{2}\leqq Y-Y^*\leqq\frac{1}{2}\) vom Inhalte 1, wobei diese Parallelogramme die ganze Ebene lückenlos erfüllen, ohne gegenseitig in einander einzudringen, andererseits kommt hier auf jeden Gitterpunkt \(X^*\), \(Y^*\) ein Quadrat mit dem Mittelpunkte \(X^*\), \(Y^*\) vom Inhalte \(\frac{1}{2}\varrho\sigma\) und ein Rechteck mit dem Mittelpunkte \(X^*+\frac{1}{2}\), \(Y^*+\frac{1}{2}\) von einem gewissen Inhalte \(<\frac{1}{2}\varrho\sigma\), und alle diese Quadrate und Rechtecke erfüllen ebenfalls die ganze Ebene lückenlos, ohne gegenseitig in einander einzudringen. Danach folgt offenbar
\[\frac{1}{2}\varrho\sigma<1<2\cdot\frac{1}{2}\varrho\sigma. \tag{1}\]

Es verhalte sich die Entfernung des Punktes \(O\) von der Geraden \(GH\) zu der des Punktes \(L\) von dieser Geraden, also \(\frac{1}{2}M'S:\frac{1}{2}M'A'\) wie \(1:\varkappa-1\), dabei ist \(1<\varkappa<2\). Construiren wir dann das Quadrat \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\) mit \(O\) als Mittelpunkt, dessen Seiten denen von \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) parallel sind, so geht dessen Berandung durch \(L\) und wird deshalb dieses Quadrat eine Hälfte der Lücke \(GHJK\) vollständig überdecken. Legen wir nun um jeden Gitterpunkt als Mittelpunkt ein diesem Quadrate \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\) gleiches und parallel gestelltes Quadrat, so werden daher diese Quadrate zweiter Art, die in Fig. 5 mit gestrichelter Berandung gezeichnet sind, jedenfalls die \emph{ganze} Ebene, ohne Lücken zu lassen, überdecken. Also wird der Punkt, für den die Bestimmungsstücke \(\xi\), \(\eta\) gleich den gegebenen Werthen \(\xi_0\), \(\eta_0\) sind, in wenigstens eines dieser Quadrate fallen müssen; für den Gitterpunkt \(x\), \(y\), welcher der Mittelpunkt des betreffenden Quadrates ist, gilt dann
\[\EqKey{or-eq-477-2}\left|\frac{\xi-\xi_0}{\varrho}\right|+\left|\frac{\eta-\eta_0}{\sigma}\right|\leqq\frac{\varkappa}{2}. \tag{2}\]

In das Innere des Quadrates \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\) dringen von allen übrigen dieser Quadrate zweiter Art nur die vier Quadrate mit den Mittelpunkten \(A\), \(A_0\), \(A'\), \(A_0'\). Dabei liegen diese vier Quadrate selbst völlig auseinander, auch reichen sie nicht bis an den Nullpunkt \(O\) heran. Danach zeigt sich, dass die Gesammtheit dieser Quadrate zweiter Art die Ebene so überdecken, dass sie kein Gebiet mehr als \Sp{zweifach} überlagern, während noch gewisse \(\ulcorner\lrcorner\) förmige Partieen mit den einzelnen Gitterpunkten als Mittelpunkten vorhanden sind, die jedesmal nur je einem dieser Quadrate \NFolio{MK15}{112}angehören. Infolgedessen ist der Inhalt des Quadrates \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\) nothwendig \(<2\), d. h. man hat
\[\EqKey{or-eq-478-3}\frac{1}{2}\varkappa^2\varrho\sigma<2. \tag{3}\]

Aus \Go{or-eq-477-2}{(2)} folgt, weil das geometrische Mittel zweier Beträge nicht grösser als ihr arithmetisches Mittel ist,
\[\left|\frac{(\xi-\xi_0)(\eta-\eta_0)}{\varrho\sigma}\right|\leqq\left(\frac{\varkappa}{4}\right)^2,\]
und daraus mit Rücksicht auf \Go{or-eq-478-3}{(3)}
\[|(\xi-\xi_0)(\eta-\eta_0)|<\frac{1}{4}.\]

2°. Zweitens sei \(\varepsilon'=\varepsilon\) und \(\lambda>\lambda'>0\), \(\mu'>\mu\geqq 0\). Die Punkte \(A\) und \(A'\) werden hier von einer und derselben Seite von \(\mathfrak{P}(\varrho, \sigma)\) aufgenommen, wobei weder \(A\) noch \(A'\) in die Mitte der Seite fallen und \(A\), aber nicht \(A'\) eine Ecke sein kann. Die Länge der betreffenden Seite ist \(\leqq 2AA'\).

Gehen wir nunmehr zu dem Quadrat \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) über und construiren um jeden Gitterpunkt als Mittelpunkt ein diesem gleiches und parallel gestelltes Quadrat, so liefern diese Quadrate das Bild der in Fig. 6 mit ausgezogener Umrandung gezeichneten Quadrate. Die Gitterpunkte sind dort durch ihre Coordinaten \(X\), \(Y\) bezeichnet. Diese verschiedenen Quadrate nun greifen nicht in einander ein und lassen zwischen sich im Allgemeinen wieder lauter gleiche und parallel gelagerte rechteckige Lücken mit den einzelnen Punkten \(X+\frac{1}{2}\), \(Y+\frac{1}{2}\) für ganzzahlige \(X\), \(Y\) als Mittelpunkten. Diese Lücken kommen nur zum Fortfall, wenn auch der Gitterpunkt \(X=-1\), \(Y=1\) auf die Begrenzung von \(\mathfrak{P}(\varrho, \sigma)\) fällt, (wenn \((\lambda-\lambda')(\mu'-\mu)=\frac{1}{2}\) ist). Es sei, wenn nicht dieser Specialfall statthat, \(GHJK\) die rechteckige Lücke mit dem Mittelpunkte \(L\): \(X=\frac{1}{2}\), \(Y=\frac{1}{2}\), wobei \(GH\), \(HJ\), \(JK\), \(KG\) ihre an die Quadrate um \(X, Y=0, 0\); \(1, 0\); \(1, 1\); \(0, 1\) anstossenden Seiten seien. Dann ist die Seite \(GK\) gleich der Seite des Quadrates \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\), die Seite \(GH\) kleiner als diese Seite. Der Grenzfall, dass \(GH=GK\) wäre, würde nur eintreten, wenn \(A\) und \(A'\) beide in Ecken von \(\mathfrak{P}(\varrho, \sigma)\) fielen, was dadurch ausgeschlossen ist, dass \(\xi\eta\) nicht äquivalent der Form \(XY\) sein soll. Nunmehr erweist sich durch eine entsprechende Ueberlegung wie in 1°, dass der Inhalt des Quadrates \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) zusammen mit dem des Rechteckes \(GHJK\) gleich 1 sein muss, woraus
\NFolio{MK15}{113}\[\frac{1}{2}\varrho\sigma\leqq 1<2\cdot\frac{1}{2}\varrho\sigma \tag{1}\]
hervorgeht. Die Gleichung \(\frac{1}{2}\varrho\sigma=1\) hat statt, wenn die Lücken zum Fortfall kommen, also \(H\) mit \(G\), \(J\) mit \(K\) zusammenfällt.

Es verhalte sich die Entfernung des Punktes \(A\) von der Geraden \(HJ\) zu der des Punktes \(L\) von dieser Geraden wie \(1:\varkappa-1\), so ist \(1\leqq\varkappa<2\).

\Figs{\OneFig{MK15_113.6}{6}}
\noindent Construiren wir nun das Quadrat \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\), so wird es die Hälfte der Lücke mit dem Mittelpunkte \(X=-\frac{1}{2}\), \(Y=\frac{1}{2}\) vollständig überdecken. Legen wir dann gleiche und parallel gestellte Quadrate um jeden Gitterpunkt als Mittelpunkt, so erfüllen daher diese Quadrate jedenfalls die ganze Ebene. Also wird derjenige Punkt, für den die Bestimmungsstücke \(\xi\), \(\eta\) die gegebenen Werthe \(\xi=\xi_0\), \(\eta=\eta_0\) haben, in wenigstens eines dieser Quadrate fallen müssen; alsdann gilt für den Gitterpunkt \(x\), \(y\), welcher der Mittelpunkt des betreffenden Quadrates ist,
\[\EqKey{or-eq-484-2}\left|\frac{\xi-\xi_0}{\varrho}\right|+\left|\frac{\eta-\eta_0}{\sigma}\right|\leqq\frac{\varkappa}{2}. \tag{2}\]

Andererseits überdecken diese neuen Quadrate keinen Theil der Ebene mehr als \emph{zweimal}, während noch gewisse Rechtecke mit den einzelnen Gitterpunkten als Mittelpunkten da sind, welche jedesmal nur je einem dieser Quadrate angehören. Infolgedessen muss der Inhalt des Quadrates \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\) kleiner als 2, also
\NFolio{MK15}{114}\[\EqKey{or-eq-485-3}\frac{1}{2}\varkappa^2\varrho\sigma<2 \tag{3}\]
sein. Aus \Go{or-eq-484-2}{(2)} und \Go{or-eq-485-3}{(3)} ergiebt sich wie oben
\[|(\xi-\xi_0)(\eta-\eta_0)|<\frac{1}{4}.\]
Damit ist der \Go{or-10-tV}{Satz V} vollständig bewiesen.~---

Wir bemerken noch Folgendes: Aus \(1<\varrho\sigma\) und \(\varkappa^2\varrho\sigma<4\) entnimmt man \(\varkappa^2<4\). Aus \Go{or-eq-484-2}{(2)} erhält man daher \(|\xi-\xi_0|<\varrho\); nach \Go{or-10-s2}{§ 2} ist aber stets \(\varrho<2\lambda\). Hat nun die Kette zu \(\xi\), \(\eta\) kein letztes Glied, ist also \(\frac{-\beta}{\alpha}\) irrational, so convergirt im Verlaufe ihrer Glieder die Grösse \(\lambda\) nach Null. In solchem Falle kann man daher einen Gitterpunkt \(x\), \(y\) bestimmen, wofür \(|(\xi-\xi_0)(\eta-\eta_0)|<\frac{1}{4}\) ausfällt und zudem \(|\xi-\xi_0|\) unter einer beliebig vorgeschriebenen positiven Grösse liegt.

\Head{\SecKey{10-s5}5.\Sic{32}}
Es sei jetzt \(a\) eine beliebige reelle Grösse, und wir setzen \(\xi=x-ay\), \(\eta=y\). Die Form \((x-ay)y\) ist nur dann äquivalent mit der Form \(XY\), wenn \(a\) eine ganze Zahl ist, und nur dann äquivalent mit \(\frac{1}{2}(X^2-Y^2)\), wenn \(a\) gleich einer ganzen Zahl vermehrt um \(\frac{1}{2}\) ist. Von diesen zwei Fällen wollen wir absehen. Die Kette zu \(\xi\), \(\eta\) hat hier ein bestimmtes erstes Glied \(p_0\), \(q_0\); für dasselbe soll \(\frac{p_0}{1}=\frac{q_0}{0}\) und \(>0\) sein, also hat man \(p_0=1\), \(q_0=0\). Für das zweite Kettenglied \(p_1\), \(q_1\) soll \(p_0q_1-q_0p_1=\varepsilon_0=1\), also \(q_1=1\) und \(|(p_1-aq_1)q_1|<\frac{1}{2}\) sein; also ist dann \(p_1\) gleich der an der Grösse \(a\) \Sp{nächstgelegenen} ganzen Zahl \(h_0\), für die \(|h_0-a|<\frac{1}{2}\) ist. Setzt man sodann in den Formeln \Go{or-eq-462-5}{(5)} und \Go{or-eq-462-6}{(6)} des \Go{or-10-s3}{§ 3}: \(i=1\), \(t^k\Sic{33}=0\), so resultirt \(\frac{p_k}{q_k}=h_0-t_1\). Die in \Go{or-10-s3}{§ 3} erhaltenen Resultate führen nunmehr zu folgendem Satze:

\SecKey{10-tVI}\Sp{Satz VI.} \emph{Es sei \(a\) eine beliebige reelle Grösse, jedoch weder eine ganze Zahl, noch gleich einer ganzen Zahl \(+\frac{1}{2}\). Man bilde in folgender Weise eine Reihe von ganzzahligen Systemen \(p_i\), \(q_i\) \((i=0,\penalty300  1,\penalty300  2,\penalty300  \cdots)\).}

\emph{Zunächst sei \(p_0=1\), \(q_0=0\), sodann \(q_1=1\) und \(p_1=h_0\) die an der Grösse \(a\) nächstgelegene ganze Zahl so, dass \(|h_0-a|<\frac{1}{2}\) ist. Allgemein, wenn man bis zu einem Systeme \(p_i\), \(q_i\) gelangt ist, wofür noch \(p_i-aq_i\neq 0\)} \NFolio{MK15}{115}\emph{ausfällt, stelle man den Quotienten \(\frac{p_{i-1}-aq_{i-1}}{p_i-aq_i}\) her. Es sei \(\vartheta_i\) sein Vorzeichen und \(g_i\) die grösste in dem absoluten Betrage dieses Quotienten enthaltene ganze Zahl, weiter \(h_i=g_i\) oder \(=g_i+1\), je nachdem}
\[|((p_{i-1}-aq_{i-1})-\vartheta_ig_i(p_i-aq_i))(g_iq_i-\vartheta_iq_{i-1})|<\text{ \emph{oder} }\geqq\frac{1}{2}\]
\emph{ist. Man setze sodann}
\[p_{i+1}=h_ip_i-\vartheta_ip_{i-1}, \quad q_{i+1}=h_iq_i-\vartheta_iq_{i-1}.\]

\emph{Der auf diese Weise ermittelten Reihe von Systemen \(p_i\), \(q_i\) kommen folgende Eigenschaften zu:}

1°. \emph{Wenn \(a\) rational ist, bricht die Reihe mit einem gewissen System \(p_w\), \(q_w\) ab, wofür \(p_w-aq_w=0\) ist. Wenn \(a\) irrational ist, so lässt sich die Reihe dieser Systeme unbegrenzt fortsetzen.}

2°. \emph{Für je zwei auf einander folgende Systeme gilt stets}
\[p_iq_{i+1}-q_ip_{i+1}=\vartheta_1\vartheta_2\cdots\vartheta_i=\pm 1.\]
\emph{Die Zahlen \(p_i\), \(q_i\) sind stets relativ prim.}

3°. \emph{Man hat}
\[\frac{p_k}{q_k}=h_0-\frac{\vartheta_1|}{|h_1}-\frac{\vartheta_2|}{|h_2}-\cdots-\frac{\vartheta_{k-1}|}{|h_{k-1}}, \quad (k=1, 2, \cdots).\]
\emph{Dabei sind \(p_k\) und \(q_k\) selbst denjenigen Ausdrücken gleich, die bei der naturgemässen Darstellung der rechten Seite als Quotient zweier ganzer Functionen der \(h_i\) und \(\vartheta_i\) den Zähler bez. Nenner abgeben.}

4°. \emph{Man hat}
\[\begin{gathered} 0<q_1<q_2<q_3\cdots, \\ \frac{1}{2}>|p_1-aq_1|>|p_2-aq_2|>|p_3-aq_3|, \cdots. \end{gathered}\]
\emph{Um so mehr nehmen die Beträge \(\left|\frac{p_k}{q_k}-a\right|\) mit wachsendem Index ab. Wenn \(a\) irrational ist, convergiren die Brüche \(\frac{p_k}{q_k}\) mit wachsendem Index nach der Grösse \(a\).}

5°. \Sp{Für jedes der Systeme \(p_k\), \(q_k\) \((k=1, 2, \cdots)\) gilt}
\[|(p_k-aq_k)q_k|<\frac{1}{2}.\]

\Sp{Umgekehrt: Ist \(x\), \(y\) irgend ein System von relativ primen ganzen Zahlen, wofür \(y>0\) und}
\[|(x-ay)y|<\frac{1}{2}\]
\Sp{gilt, so findet sich das Zahlenpaar \(x\), \(y\) stets unter den Systemen \(p_k\), \(q_k\) \((k=1, 2, \cdots)\).}

\NFolio{MK15}{116}Aus dem \Go{or-10-tV}{Satze V} entnimmt man noch: \emph{Sind \(b\), \(c\) irgend zwei weitere reelle Grössen, so kann man stets ganze Zahlen \(x\), \(y\) finden, so dass}
\[|(x-ay-b)(y-c)|<\frac{1}{4}\]
\emph{ist, und zwar, wenn \(a\) irrational ist, noch derart, dass zugleich \(|x-ay-b|\) unter einer beliebig kleinen positiven Grösse liegt.}\Fn{\Sp{Tschebyscheff} hat (in einem russisch geschriebenen Aufsatze in den Mémoires der Petersburger Academie, t. X, Appendix 4, 1866) gezeigt, dass, wenn \(a\), \(b\) reelle Grössen sind, stets ganze Zahlen \(x\), \(y\) existiren, wofür \(|(x-ay-b)y|<\frac{1}{2}\) ist. \Sp{Hermite} hat (Crelle's Journal, Bd. 88, 1880) bewiesen, dass der Ausdruck links durch ganze Zahlen \(x\), \(y\) kleiner als \(\sqrt{\frac{2}{27}}\) gemacht werden kann. Der Satz im Texte ergiebt ein schärferes Resultat, weil \(\frac{1}{4}<\sqrt{\frac{2}{27}}\) ist.}

Die hier definirte Kettenbruchentwicklung mit den Näherungsbrüchen \(\frac{p_1}{q_1}\), \(\frac{p_2}{q_2}\), \(\cdots\) zur Annäherung an die Grösse \(a\) soll der \Sp{Diagonalkettenbruch} für \(a\) heissen, mit Rücksicht darauf, dass diese Näherungsbrüche zu den Parallelogrammen mit den Linien \(x-ay=0\) und \(y=0\) als \Sp{Diagonalen} in einer ganz entsprechenden Beziehung stehen, wie die Näherungsbrüche bei der gewöhnlichen Kettenbruchentwicklung
\[a=l_0+\frac{1|}{|l_1}+\frac{1|}{|l_2}+\cdots,\]
wo \(l_0\) eine ganze Zahl, \(l_1\), \(l_2\), \(\cdots\) lauter positive Zahlen sind, zu den Parallelogrammen mit dem Nullpunkt als Mittelpunkt und mit Seiten \Sp{parallel} zu \(x-ay=0\), \(y=0\). Für diese \Sp{gewöhnliche} (auch sogenannte \Sp{regelmässige} oder \Sp{normale}) Kettenbruchentwicklung würde ich alsdann den charakteristischeren Namen \Sp{Parallelkettenbruch} in Vorschlag bringen.

Nach einem bekannten Satze von \Sp{Lagrange} kommt jedes Zahlenpaar \(x\), \(y\), wobei \(x\), \(y\) relativ prim sind, \(y>0\) und \(\left|\frac{x}{y}-a\right|<\frac{1}{2y^2}\) ist, als Zähler und Nenner eines Näherungsbruches der gewöhnlichen Kettenbruchentwicklung für \(a\) vor. Danach erscheinen alle Näherungsbrüche des Diagonalkettenbruches für \(a\) auch unter den Näherungsbrüchen des Parallelkettenbruches für \(a\) und wird also, falls nicht beide Entwicklungen zusammenfallen, der Parallelkettenbruch stets langsamer convergiren.

Der Diagonalkettenbruch für \(a\) möge mit \(a=DK\begin{pmatrix} & \vartheta_1,\penalty300  & \vartheta_2,\penalty300  & \cdots \\ h_0,\penalty300  & h_1,\penalty300  & h_2,\penalty300  & \cdots \end{pmatrix}\), der Parallelkettenbruch für \(a\) mit \(a=PK(l_0,\penalty300  l_1,\penalty300  l_2,\penalty300  \cdots)\) bezeichnet werden. Die schon vorhin angedeutete geometrische Auffassung der \NFolio{MK15}{117}Parallelkettenbrüche, welche der hier gegebenen Ableitung der Diagonalkettenbrüche entspricht, führt leicht zu folgendem Satze:

\emph{Um aus der Reihe der Systeme \(p_i\), \(q_i\) \((i=0,\penalty300 1,\penalty300 2,\penalty300 \cdots)\) für den Diagonalkettenbruch von \(a\) die Reihe der Zähler und Nenner der sämmtlichen Näherungsbrüche des Parallelkettenbruches von \(a\) zu erhalten, hat man nur die erstere Reihe in der Weise zu erweitern, dass, so oft eine Zahl \(\vartheta_i=1\) (für ein \(i\geqq 1\)) ausfällt, zwischen die beiden Systeme \(p_{i-1}\), \(q_{i-1}\) und \(p_i\), \(q_i\) noch das neue System \(p_i-p_{i-1}\), \(q_i-q_{i-1}\) eingefügt wird.}

Man leitet aus diesem Satze die nachstehende \Sp{Regel} ab, welche erlaubt, aus einem Diagonalkettenbruche \(a=DK\begin{pmatrix} & \vartheta_1,\penalty300  & \vartheta_2,\penalty300  & \cdots \\ h_0,\penalty300  & h_1,\penalty300  & h_2,\penalty300  & \cdots\end{pmatrix}\) sogleich den Parallelkettenbruch \(a=PK(l_0,\penalty300 l_1,\penalty300 l_2,\penalty300 \cdots)\) zu entnehmen:

\emph{Aus der Reihe der Zahlen \(h_0\), \(h_1\), \(h_2\), \(\cdots\) entsteht die Reihe der Zahlen \(l_0\), \(l_1\), \(l_2\), \(\cdots\), indem an Stelle einer jeden Zahl \(h_i\) substituirt wird:}
\[\begin{array}{llll} h_i, & \text{\emph{wenn}} & \vartheta_i=-1, & \vartheta_{i+1}=-1, \\ h_i-1, & \text{\emph{wenn}} & \vartheta_i=1, & \vartheta_{i+1}=-1, \\ h_i-1,1, & \text{\emph{wenn}} & \vartheta_i=-1, & \vartheta_{i+1}=1, \\ h_i-2,1, & \text{\emph{wenn}} & \vartheta_i=1, & \vartheta_{i+1}=1 \end{array}\]
\emph{ist; dabei hat man sich noch \(\vartheta_0=-1\) zu denken und dann von dieser Vorschrift auch für \(i=0\) Gebrauch zu machen.}

Die Diagonalkettenbrüche sind hiernach nicht bloss wegen der einfacheren Charakterisirung ihrer Näherungsbrüche leichter zu handhaben, sie enthalten auch alle Einzelheiten über die darzustellenden Grössen, welche die Parallelkettenbrüche erkennen lassen.

\Sp{Beispiel}: Der Parallelkettenbruch für \(\sqrt{13}\) ist
\[PK(3,1,1;\ 1,1,6,1,1;\ 1,1,6,1,1;\cdots)\]
mit den Näherungsbrüchen
\[\frac{3}{1},\frac{4}{1},\frac{7}{2};\frac{11}{3},\frac{18}{5},\frac{119}{33},\frac{137}{38},\frac{256}{71};\frac{393}{109},\frac{649}{180},\frac{4287}{1189},\frac{4936}{1369},\frac{9223}{2558};\cdots,\]
der Diagonalkettenbruch für \(\sqrt{13}\) ist
\[DK\begin{pmatrix} & +, & -, & +, & +, & -, & +, & +, & \cdots \\ 4, & 2; & 2, & 8, & 2; & 2, & 8, & 2; & \cdots\end{pmatrix}\]
mit den Näherungsbrüchen
\[\frac{4}{1},\frac{7}{2};\frac{18}{5},\frac{137}{38},\frac{256}{71};\frac{649}{180},\frac{4936}{1369},\frac{9223}{2558};\cdots\]
d. i. dem \(2,3;\) \(5,7,8;\) \(\cdots\) \(5k\), \(5k+2\), \(5k+3;\) \(\cdots\)ten Näherungsbruch der ersteren Entwicklung.

\NFolio{MK15}{118}Dagegen würde diejenige Kettenbruchentwicklung
\[K\begin{pmatrix} & \vartheta_1, & \vartheta_2, & \cdots \\ h_0, & h_1, & h_2, & \cdots\end{pmatrix}=h_0-\frac{\vartheta_1|}{|h_1}-\frac{\vartheta_2|}{|h_2}-\cdots,\]
wobei \(\vartheta_1=\pm 1\), \(\vartheta_2=\pm 1\), \(\cdots\) und die \(h_1\), \(h_2\), \(\cdots\) positive ganze Zahlen sind derart, dass die Reste \(-\frac{\vartheta_k|}{|h_k}-\frac{\vartheta_{k+1}|}{|h_{k+1}}-\cdots\) stets zwischen \(-\frac{1}{2}\) und \(\frac{1}{2}\) liegen, für \(\sqrt{13}\):
\[K\begin{pmatrix} & 1, & 1, & -1, & 1, & 1, & -1, & 1, & \cdots \\ 4, & 3; & 2, & 7, & 3; & 2, & 7, & 3; & \cdots\end{pmatrix}\]
sein mit den Näherungsbrüchen
\[\frac{4}{1},\frac{11}{3};\frac{18}{5},\frac{137}{38},\frac{393}{109};\frac{649}{180},\frac{4936}{1369},\frac{14159}{3927};\cdots\]
d. i. dem \(2,4;\) \(5,7,9;\) \(\cdots\) \(5k\), \(5k+2\), \(5k+4;\) \(\cdots\)ten Näherungsbruche des Parallelkettenbruches für \(\sqrt{13}\). Also erfüllt bei dieser Art der Entwicklung einerseits nicht jeder Näherungsbruch \(\frac{x}{y}\) die Bedingung
\[\left|\frac{x}{y}-\sqrt{13}\right|<\frac{1}{2y^2},\]
andererseits kommt nicht jeder Bruch \(\frac{x}{y}\) mit dieser Eigenschaft unter den Näherungsbrüchen vor.

Der Diagonalkettenbruch für die Basis der natürlichen Logarithmen lautet:
\[e=DK\begin{pmatrix} & 1, & -1, & 1, & -1, & \cdots & 1, & -1, & \cdots \\ 3, & 3, & 2, & 5, & 2, & \cdots & 2m+1, & 2, & \cdots\end{pmatrix}.\]
Die Zähler und Nenner der Näherungsbrüche dieses Kettenbruches geben also die sämmtlichen Auflösungen der Bedingung
\[-\frac{1}{2}<(x-ey)y<\frac{1}{2}\]
in relativ primen positiven ganzen Zahlen \(x\), \(y\).

\Head{\SecKey{10-s6}§ 6.}
1. Ein unendlicher Diagonalkettenbruch
\[DK\begin{pmatrix} & \vartheta_1, & \vartheta_2, & \cdots \\ h_0, & h_1, & h_2, & \cdots\end{pmatrix}\tag{1}\]
für eine irrationale Grösse \(a\) soll \Sp{periodisch} heissen, wenn es eine positive Zahl \(v\) giebt, so dass von einem gewissen Index \(j\) an stets
\[\EqKey{or-eq-510-2}\vartheta_k=\vartheta_{k+v},\quad h_k=h_{k+v}\quad (k=j,j+1,j+2,\cdots)\tag{2}\]
ist. Das System der Werthe
\NFolio{MK15}{119}\[\begin{pmatrix}\vartheta_j, & \vartheta_{j+1}, & \cdots, & \vartheta_{j+v-1} \\ h_j, & h_{j+1}, & \cdots, & h_{j+v-1}\end{pmatrix}\]
heisse dann eine \Sp{Periode} des Kettenbruches.

Wir beweisen zunächst die folgende Thatsache:

\emph{Ist der Diagonalkettenbruch für eine irrationale Grösse \(a\) periodisch, so ist \(a\) Wurzel einer quadratischen Gleichung mit rationalen Coefficienten.}

Wir verwenden für die Kette zu den Formen \(\xi=x-ay\), \(\eta=y\) die in \Go{or-10-s3}{§ 3} eingeführten Bezeichnungen. Durch die Substitution
\[T_i=\begin{pmatrix}p_{i-1}, & p_i \\ q_{i-1}, & q_i\end{pmatrix}\]
geht \(\xi\) in \(\varepsilon_{i-1}\lambda_{i-1}X_i+\varepsilon_i\lambda_iY_i\) über, man hat also die Formel der Composition:
\[(1,-a)\,T_i=(\varepsilon_{i-1}\lambda_{i-1},\varepsilon_i\lambda_i).\]
Aus \Go{or-10-s3}{§ 3}, Gleich. \Go{or-eq-461-2}{(2)} leitet man allgemeiner die Regel
\[\begin{gathered}(\varepsilon_{i-1}\lambda_{i-1},\varepsilon_i\lambda_i)\begin{pmatrix}0, & -\vartheta_i \\ 1, & h_i\end{pmatrix}\begin{pmatrix}0, & -\vartheta_{i+1} \\ 1, & h_{i+1}\end{pmatrix}\cdots\begin{pmatrix}0, & -\vartheta_{k-1} \\ 1, & h_{k-1}\end{pmatrix}=(\varepsilon_{k-1}\lambda_{k-1},\varepsilon_k\lambda_k), \\ i<k\end{gathered}\]
ab, und daraus entnimmt man insbesondere eine Beziehung:
\[\varepsilon_k\lambda_k=\varepsilon_{i-1}\lambda_{i-1}r_{i,k}+\varepsilon_i\lambda_is_{i,k},\]
wo \(r_{i,k}\), \(s_{i,k}\) gewisse ganze Zahlen sind, die bloss von den Werthen \(\vartheta_i\), \(h_i\), \(\vartheta_{i+1}\), \(h_{i+1}\), \(\cdots\), \(\vartheta_{k-1}\), \(h_{k-1}\) abhängen. Da mit unbegrenzt wachsendem \(k\) die Grösse \(\lambda_k\) nach Null convergirt, ersieht man danach, dass das Verhältniss \(\frac{\varepsilon_{i-1}\lambda_{i-1}}{\varepsilon_i\lambda_i}\) durch die unendliche Reihe der Grössen \(\vartheta_k\), \(h_k\) für die sämmtlichen Indices \(k\geqq i\) vollständig bestimmt ist.

Wenn nun mit irgend einem Werthe \(v\) für alle Indices \(k\geqq j\) die Beziehungen \Go{or-eq-510-2}{(2)} statthaben, muss daher nothwendig
\[\frac{\varepsilon_{j+v-1}\lambda_{j+v-1}}{\varepsilon_{j+v}\lambda_{j+v}}=\frac{\varepsilon_{j-1}\lambda_{j-1}}{\varepsilon_j\lambda_j}\]
sein. Setzen wir \(\frac{\varepsilon_{j+v-1}\lambda_{j+v-1}}{\varepsilon_{j-1}\lambda_{j-1}}=\tau\), wobei \(0<|\tau|<1\) sein wird, so folgt
\[\varepsilon_{j+v-1}\lambda_{j+v-1}=\tau\varepsilon_{j-1}\lambda_{j-1},\quad \varepsilon_{j+v}\lambda_{j+v}=\tau\varepsilon_j\lambda_j.\]
Nun hat man
\[(1,-a)\,T_{j+v}=(\tau\varepsilon_{j-1}\lambda_{j-1},\tau\varepsilon_j\lambda_j),\quad (\varepsilon_{j-1}\lambda_{j-1},\varepsilon_j\lambda_j)\,T_j^{-1}=(1,-a)\]
daraus entsteht
\[(1,-a)\,T_{j+v}T_j^{-1}=(\tau,-\tau a).\] \NFolio{MK15}{120}Bezeichnet man mit \(\begin{pmatrix}\mathrm{p}, & \mathrm{r} \\ \mathrm{q}, & \mathrm{s}\end{pmatrix}\) das Coefficientenschema der Substitution \(T_{j+v}T_j^{-1}\), so bedeutet diese letzte Formel
\[\mathrm{p}-a\mathrm{q}=\tau,\quad \mathrm{r}-a\mathrm{s}=-\tau a.\]
Daraus erhält man
\[(\mathrm{r}-a\mathrm{s})+(\mathrm{p}-a\mathrm{q})a=0\]
und hierin kann nicht \(\mathrm{q}=0\) sein, denn sonst müsste \(\mathrm{p}=\tau\) sein, während \(\tau\) keine ganze Zahl ist, da \(|\tau|\) zwischen 0 und 1 fällt.

2. Wir beweisen jetzt die Umkehrung der eben festgestellten Thatsache:

\Sp{Satz} VII. \emph{Ist eine irrationale Grösse \(a\) Wurzel einer quadratischen Gleichung mit rationalen Coefficienten, so ist der Diagonalkettenbruch für \(a\) stets periodisch.}

\Sp{Beweis}. Es sei
\[n_0a^2+n_1a+n_2=0\]
diejenige Gleichung für \(a\), in der \(n_0\), \(n_1\), \(n_2\) relativ prime ganze Zahlen sind und \(n_0>0\) ist. Man hat \(a=\frac{-n_1\pm\sqrt{n_1^2-4n_0n_2}}{2n_0}\), so dass die ganze Zahl \(D=n_1^2-4n_0n_2\) positiv und wegen der vorausgesetzten Irrationalität von \(a\) jedenfalls nicht das Quadrat einer ganzen Zahl ist. Die zweite Wurzel jener Gleichung \(\frac{-n_1\mp\sqrt{D}}{2n_0}\) werde mit \(\bar{a}\) bezeichnet.

Wir setzen
\[\xi=x-ay=\alpha x+\beta y,\quad \eta=\frac{1}{a-\bar{a}}(x-\bar{a}y)=\gamma x+\delta y,\quad \zeta=y.\]
Dabei haben \(\xi\), \(\eta\) ebenso wie \(\xi\), \(\zeta\) die Determinante 1, und gilt eine Beziehung:
\[\zeta=\eta+b\xi,\quad b=-\frac{1}{a-\bar{a}}=\mp\frac{n_0}{\sqrt{D}}.\]
Sodann entsteht
\[\pm\sqrt{D}\xi\eta=f=n_0x^2+n_1xy+n_2y^2.\]

Wir betrachten nunmehr die Kette zu den Formen \(\xi\), \(\eta\). Diese Kette wird jedenfalls nach beiden Seiten unbegrenzt sein. Wir verwenden für diese Kette die in \Go{or-10-s3}{§ 3} eingeführten Bezeichnungen. Ausserdem mögen \(\xi_i\), \(\eta_i\) die Ausdrücke bedeuten, in welche \(\xi\), \(\eta\) durch die Substitution
\[x=p_{i-1}X_i+p_iY_i,\quad y=q_{i-1}X_i+q_iY_i\tag{\(T_i\)}\]
übergehen, und es bedeute \(\mathrm{T}_i\) das quadratische Schema \(\begin{pmatrix}\varepsilon_{i-1}\lambda_{i-1}, & \varepsilon_i\lambda_i \\ \mu_{i-1}, & \mu_i\end{pmatrix}\) der Coefficienten von \(\xi_i\), \(\eta_i\), wobei dann \(\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}T_i=\mathrm{T}_i\) gilt.

Durch die ganzzahlige Substitution \(T_i\), deren Determinante \(\pm 1\) ist, geht die Form \(f=\pm\sqrt{D}\xi\eta\) in eine Form
\NFolio{MK15}{121}\[f_i=\pm\sqrt{D}\xi_i\eta_i=N_0X_i^2+N_1X_iY_i+N_2Y_i^2\]
über. Dabei sind \(N_0\), \(N_1\), \(N_2\) ganze rationale Zahlen und folgt \(N_1^2-4N_0N_2=D\); da \(D\) nicht eine Quadratzahl ist, hat man gewiss \(N_0\neq 0\), \(N_2\neq 0\). Zudem bestehen dabei nach \Go{or-10-s2}{§ 2}, 3 diese Beziehungen:

\emph{entweder}
\[\frac{N_2}{N_0}<0,\quad \frac{N_1}{N_0}>0,\quad |N_0|<\frac{1}{2}\sqrt{D},\quad |N_2|<\frac{1}{2}\sqrt{D},\quad |N_1|<\sqrt{D}\]

\emph{oder}
\[\begin{gathered}\frac{N_2}{N_0}>0,\quad \frac{N_1}{N_0}>0,\quad |N_0|<\frac{1}{2}\sqrt{D},\quad |N_2|<\frac{1}{2}\sqrt{D},\quad \sqrt{D}<|N_1|<\frac{3}{2}\sqrt{D}, \\ |N_1-N_0-N_2|>\frac{1}{2}\sqrt{D}.\end{gathered}\]
In jedem Falle kommen hiernach für die ganzzahligen Coefficienten \(N_0\), \(N_1\), \(N_2\) einer Form \(f_i\) von vornherein nur eine endliche Anzahl von möglichen Werthsystemen in Betracht. Man wird also jedenfalls irgend zwei Indices \(i=j\) und \(i=j+v\), wo \(v>0\) ist, finden können, für welche die beiden Formen \(f_j\) und \(f_{j+v}\) in den Coefficienten \(N_0\), \(N_1\), \(N_2\) übereinstimmen.

Ersetzt man \(X_{j+v}\), \(Y_{j+v}\) in den Formen \(\xi_{j+v}\), \(\eta_{j+v}\) durch die Zeichen \(X_j\), \(Y_j\) der Variabeln in \(\xi_j\), \(\eta_j\), so werden dadurch Beziehungen
\[\xi_{j+v}=\mathrm{A}\xi_j+\mathrm{B}\eta_j,\quad \eta_{j+v}=\Gamma\xi_j+\Delta\eta_j\]
hergestellt, wobei die Coefficienten \(\mathrm{A}\), \(\mathrm{B}\), \(\Gamma\), \(\Delta\) durch \(\mathrm{T}_{j+v}=\begin{pmatrix}\mathrm{A}, & \mathrm{B} \\ \Gamma, & \Delta\end{pmatrix}\mathrm{T}_j\) bestimmt sind, und vermöge dieser Beziehungen muss dann \(\xi_{j+v}\eta_{j+v}=\xi_j\eta_j\) entstehen. Vergleicht man die Coefficienten von \(\xi_j^2\), \(\eta_j^2\), \(\xi_j\eta_j\) auf beiden Seiten dieser Gleichung, so folgt \(\mathrm{A}\Gamma=0\), \(\mathrm{B}\Delta=0\), \(\mathrm{A}\Delta+\mathrm{B}\Gamma=1\). Danach muss entweder
\[\EqKey{or-eq-523-3}\mathrm{B}=0,\quad \Gamma=0,\quad \mathrm{A}=\frac{1}{\Delta}=\tau;\quad \xi_{j+v}=\tau\xi_j,\quad \eta_{j+v}=\frac{1}{\tau}\eta_j\tag{3}\]
oder
\[\mathrm{A}=0,\quad \Delta=0,\quad \mathrm{B}=\frac{1}{\Gamma}=\tau;\quad \xi_{j+v}=\tau\eta_j,\quad \eta_{j+v}=\frac{1}{\tau}\xi_j\tag{3*}\]
mit einem von Null verschiedenen Factor \(\tau\) sein. Die zweite Art von Beziehungen aber ist unmöglich, weil in der Form \(\eta_j\) der zweite Coefficient einen grösseren absoluten Betrag hat als der erste Coefficient, in der Form \(\xi_{j+v}\) aber das Entgegengesetzte statthaben muss. Also gelten nothwendig die Beziehungen \Go{or-eq-523-3}{(3)} und die Vergleichung der Coefficienten in \(\eta_j\) und \(\eta_{j+v}\) zeigt noch, dass \(\tau\) positiv und \(<1\) ist.

Die Gleichungen \Go{or-eq-523-3}{(3)} ergeben
\[\mathrm{T}_{j+v}=\begin{pmatrix}\tau, & 0 \\ 0, & \frac{1}{\tau}\end{pmatrix}\mathrm{T}_j,\quad \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}T_{j+v}T_j^{-1}=\begin{pmatrix}\tau, & 0 \\ 0, & \frac{1}{\tau}\end{pmatrix}\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}.\] \NFolio{MK15}{122}Ist \(\begin{pmatrix}\mathrm{p}, & \mathrm{r} \\ \mathrm{q}, & \mathrm{s}\end{pmatrix}\) das Coefficientenschema der Substitution \(T_{j+v}T_j^{-1}\), wobei \(\mathrm{p}\), \(\mathrm{q}\), \(\mathrm{r}\), \(\mathrm{s}\) ganze Zahlen sind und \(\mathrm{p}\mathrm{s}-\mathrm{q}\mathrm{r}=\pm 1\) ist, so verwandeln sich hiernach \(\xi\), \(\eta\), wenn man darin \(x\), \(y\) durch \(\mathrm{p}x+\mathrm{r}y\), \(\mathrm{q}x+\mathrm{s}y\) ersetzt, in die Ausdrücke \(\tau\xi\), \(\frac{1}{\tau}\eta\). Diese zwei Ausdrücke ergeben dasselbe Product wie \(\xi\) und \(\eta\). Durch die umgekehrte Substitution werden \(\xi\), \(\eta\) in \(\frac{1}{\tau}\xi\), \(\tau\eta\) übergehen. Hat man nun einen Gitterpunkt \(x\), \(y\), für den \(x\), \(y\) relativ prim sind und \(\xi=\varepsilon\lambda\), \(\eta=\mu\) \((\mu>0,\ \lambda>0,\ \varepsilon=\pm 1)\), \(\lambda\mu<\frac{1}{2}\) ist, so existirt dann also ein anderer Gitterpunkt, für den ebenfalls \(x\), \(y\) relativ prim sind und \(\xi=\tau\varepsilon\lambda\), \(\eta=\frac{1}{\tau}\mu\) ist, und ferner ein Gitterpunkt, für den \(x\), \(y\) relativ prim sind und \(\xi=\frac{1}{\tau}\varepsilon\lambda\), \(\eta=\tau\mu\) ist; und diese zwei weiteren Gitterpunkte müssen dann ebenso wie der erste als Glieder der Kette zu \(\xi\), \(\eta\) auftreten.

Nach \Go{or-eq-523-3}{(3)} haben wir \(\varepsilon_{j+v}\lambda_{j+v}=\tau\varepsilon_j\lambda_j\), \(\mu_{j+v}=\frac{1}{\tau}\mu_j\). Nun müssen weiter die Punkte \(\xi=\varepsilon_{j+v+1}\lambda_{j+v+1}\), \(\eta=\mu_{j+v+1}\) und \(\xi=\tau\varepsilon_{j+1}\lambda_{j+1}\), \(\eta=\frac{1}{\tau}\mu_{j+1}\), welche beide als Glieder der Kette auftreten, identisch sein. Denn hätte man \(\mu_{j+v+1}>\frac{1}{\tau}\mu_{j+1}\), so würde der Punkt \(\xi=\tau\varepsilon_{j+1}\lambda_{j+1}\), \(\eta=\frac{1}{\tau}\mu_{j+1}\) ein Kettenglied sein, für das \(\mu_{j+v}<\eta<\mu_{j+v+1}\) wäre, während \(\eta=\mu_{j+v}\) und \(\eta=\mu_{j+v+1}\) ja zwei auf einander folgenden Kettengliedern entsprechen. Hätte man dagegen \(\mu_{j+v+1}<\frac{1}{\tau}\mu_{j+1}\), so würde \(\xi=\frac{1}{\tau}\varepsilon_{j+v+1}\lambda_{j+v+1}\), \(\eta=\tau\mu_{j+v+1}\) ein Kettenglied sein, wofür \(\mu_j<\eta<\mu_{j+1}\) wäre, was ebenfalls nicht möglich ist. Also muss \(\mu_{j+v+1}=\frac{1}{\tau}\mu_{j+1}\) sein und müssen sodann jene zwei Punkte zusammenfallen.

Auf dieselbe Art erschliesst man successive weiter
\[\EqKey{or-eq-526-4}\varepsilon_{k+v}\lambda_{k+v}=\tau\varepsilon_k\lambda_k,\quad \mu_{k+v}=\frac{1}{\tau}\mu_k\tag{4}\]
für \(k=j+2\), \(j+3\), \(\cdots\). Sodann kann man in der Reihe der Indices rückwärts gehen und diese Beziehungen \Go{or-eq-526-4}{(4)}, welche auch für \(k=j-1\) bereits durch \Go{or-eq-523-3}{(3)} feststehen, nach einander für \(k=j-2\), \(j-3\), \(\cdots\) erhalten. Also gelten diese Beziehungen \Go{or-eq-526-4}{(4)} überhaupt für jeden möglichen Index \(k\). Man hat nunmehr für jeden Index \(i\): \(\mathrm{T}_{i+v}=\begin{pmatrix}\tau, & 0 \\ 0, & \frac{1}{\tau}\end{pmatrix}\mathrm{T}_i\); andererseits gilt nach \Go{or-10-s3}{§ 3}, \Go{or-eq-461-2}{(2)} die Regel \(\mathrm{T}_{i+1}=\mathrm{T}_i\begin{pmatrix}0, & -\vartheta_i \\ 1, & h_i\end{pmatrix}\). Wendet \NFolio{MK15}{123}man die erstere Formel für zwei auf einander folgende Indices \(i=k\), \(i=k+1\) an und hernach die letztere für \(i=k\) und \(i=k+v\), so folgt zuerst \(\mathrm{T}_{k+v}^{-1}\mathrm{T}_{k+v+1}=\mathrm{T}_k^{-1}\mathrm{T}_{k+1}\) und sodann:
\[\EqKey{or-eq-526-5}\vartheta_{k+v}=\vartheta_k,\quad h_{k+v}=h_k\quad (k=\cdots-2,-1,0,1,2,\cdots).\tag{5}\]
Nach diesen Beziehungen \Go{or-eq-526-5}{(5)} kann die Kette zu \(\xi\), \(\eta\) als \Sp{vollkommen periodisch} bezeichnet werden.

Wir ziehen endlich auch die Form \(\zeta=y\) heran. Für ein jedes Glied \(x=p_i\), \(y=q_i\) der Kette zu den Formen \(\xi\), \(\eta\) gilt \(\eta>0\) und \(|\xi\eta|<\frac{1}{2}\). Gleichzeitig ist dabei \(\sqrt{D}|\xi\eta|\) stets eine rationale ganze Zahl. Indem diese Zahl \(<\frac{1}{2}\sqrt{D}\) ist, kann sie nicht die grösste in \(\frac{1}{2}\sqrt{D}\) enthaltene ganze Zahl überschreiten. Wir setzen letztere ganze Zahl \(\left[\frac{1}{2}\sqrt{D}\right]=\frac{1}{2}\sqrt{D}-d\), dabei wird \(0<d<1\). Aus \(\sqrt{D}|\xi\eta|\leqq\frac{1}{2}\sqrt{D}-d\) folgt mit Rücksicht auf \(\zeta=y=\eta+b\xi\):
\[|\xi\zeta|\leqq\frac{1}{2}-\frac{d}{\sqrt{D}}+|b\xi^2|,\quad \zeta\geqq\eta-|b\xi|.\]
Nun nimmt, wenn man die Reihe der Kettenglieder zu \(\xi\), \(\eta\) durchläuft, darin sowohl \(|\xi|\) wie \(\left|\frac{\xi}{\eta}\right|\) beständig ab. Geht man soweit in dieser Reihe, dass \(|b\xi^2|<\frac{d}{\sqrt{D}}\) und \(\left|\frac{\xi}{\eta}\right|<\frac{1}{|b|}\) ist, so hat man dann also \(|\xi\zeta|<\frac{1}{2}\), \(\zeta>0\) und müssen daher die betreffenden Systeme \(x=p_i\), \(y=q_i\), die man nun antrifft, sämmtlich auch Glieder der Kette zu den Formen \(\xi\), \(\zeta\) sein.

Ist umgekehrt \(x\), \(y\) ein Glied der Kette zu den Formen \(\xi\), \(\zeta\), so ist dafür \(\zeta>0\) und \(|\xi\zeta|<\frac{1}{2}\); daraus folgt
\[\sqrt{D}|\xi\eta|<\frac{1}{2}\sqrt{D}+|\sqrt{D}b\xi^2|,\quad \eta\geqq\zeta-|b\xi|.\]
Geht man nun in der Reihe der Kettenglieder zu \(\xi\), \(\zeta\) soweit, dass \(|\sqrt{D}b\xi^2|\leqq 1-d\) und \(\left|\frac{\xi}{\zeta}\right|<\frac{1}{|b|}\) ist, so folgt hier \(\eta>0\) und andererseits \(\sqrt{D}|\xi\eta|<\left[\frac{1}{2}\sqrt{D}\right]+1\). Da aber \(\sqrt{D}|\xi\eta|\) hierbei stets eine ganze rationale Zahl wird, muss dann überhaupt \(\sqrt{D}|\xi\eta|\leqq\left[\frac{1}{2}\sqrt{D}\right]<\frac{1}{2}\sqrt{D}\), mithin \(|\xi\eta|<\frac{1}{2}\) sein. Danach findet sich alsdann das betreffende System \(x\), \(y\) stets auch unter den Gliedern der Kette zu \(\xi\), \(\eta\).

Auf diese Weise stimmen überhaupt die zu \(\xi\), \(\eta\) und die zu \(\xi\), \(\zeta\) gehörige Kette von gewissen zwei Gliedern an in dem ganzen weiteren Verlaufe ihrer Kettenglieder völlig mit einander überein. Da nun die einzelnen Werthe \(\vartheta_i\), \(h_i\) in einer Kette jedesmal aus drei auf einander \NFolio{MK15}{124}folgenden Kettengliedern abzuleiten sind, so werden sich danach auch die Relationen \Go{or-eq-526-5}{(5)} von einem gewissen Index an auf die Kette zu \(\xi=x-ay\), \(\zeta=y\) übertragen, d. h. eben der Diagonalkettenbruch für die Grösse \(a\) ist periodisch.

In entsprechender Beziehung wie der Diagonalkettenbruch für \(a\) zu der Kette steht, die zu den Formen \(\xi\), \(\eta\) gehört, steht der Diagonalkettenbruch für die conjugirte algebraische Zahl \(\bar{a}\) zu der Kette, die zu den Formen \((a-\bar{a})\eta\), \(-\frac{1}{a-\bar{a}}\xi\) oder, was auf dasselbe hinauskommt, zu \(\eta\), \(-\xi\) gehört. Der einfache Zusammenhang der Kette zu \(\xi\), \(\eta\) und der Kette zu \(\eta\), \(-\xi\) ist am Schlusse von \Go{or-10-s3}{§ 3} erörtert; aus der dort angegebenen Beziehung \Go{or-eq-463-7}{(7)} erhellt nun, dass, wenn \(\begin{pmatrix}\vartheta_j,\penalty300  & \vartheta_{j+1},\penalty300  & \cdots,\penalty300  & \vartheta_{j+v-1} \\ h_j,\penalty300  & h_{j+1},\penalty300  & \cdots,\penalty300  & h_{j+v-1}\end{pmatrix}\) eine Periode des Diagonalkettenbruches für \(a\) ist, \(\begin{pmatrix}\vartheta_j,\penalty300  & \vartheta_{j+v-1},\penalty300  & \cdots,\penalty300  & \vartheta_{j+1} \\ h_{j+v-1},\penalty300  & h_{j+v-2},\penalty300  & \cdots,\penalty300  & h_j\end{pmatrix}\) eine Periode des Diagonalkettenbruches für \(\bar{a}\) sein wird.

\Right{\Sp{Zürich}, den 31. December 1899.}
\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{11}{No. 11}{11. Quelques nouveaux théorèmes (1901)}
\Source{\emph{Bull.\ Sci.\ Math.} (2) 25 (1901), pp.~72--76}
\PaperTitle{QUELQUES NOUVEAUX THÉORÈMES SUR L'APPROXIMATION DES QUANTITÉS A L'AIDE DE NOMBRES RATIONNELS;}
\NFolio{MK16}{72}\Center{MÉLANGES.}
\Center{\Name{Par} M. H. MINKOWSKI.}
Dans plusieurs de ses Mémoires classiques sur la théorie des nombres M. Hermite s'est occupé de la recherche des minima de formes algébriques pour des valeurs entières des variables. Cette recherche l'a conduit à certaines approximations, dont il a mis parfaitement en évidence le \emph{caractère algébrique}. Mais pour la plupart des inégalités que l'on obtient dans ce domaine, il y a encore une grande difficulté à déterminer les \emph{limites les plus étroites} des inégalités et les \emph{formes extrêmes} auxquelles en chaque cas ces limites sont rattachées. Dans quelques cas particulièrement simples je donnerai ici de telles limites précises; pour les démonstrations, un peu longues, je dois renvoyer le lecteur au deuxième cahier de ma \emph{Géométrie des nombres}, qui paraîtra prochainement chez B.-G. Teubner.

\Head{I.}
\textbf{1.} \Name{Théorème.} --- \emph{Soient \(\varphi\), \(\chi\), \(\psi\), \(\omega\) quatre formes linéaires à trois variables \(x\), \(y\), \(z\), à coefficients réels quelconques et de sorte que l'on ait}
\[\varphi+\chi+\psi+\omega=0.\] \NFolio{MK16}{73}\emph{Supposons que le déterminant de trois de ces formes soit toujours différent de zéro et désignons sa valeur absolue par \(4D\).}

\emph{Alors il existe toujours trois nombres entiers \(x\), \(y\), \(z\), qui ne sont pas tous égaux à zéro et de sorte que toutes les quatre formes \(\varphi\), \(\chi\), \(\psi\), \(\omega\) soient en valeur absolue moindres que\Sic{34}}
\[\sqrt[3]{\frac{4D}{1-\left(\frac{2}{3}\right)^3}}.\]

La limite \(d=\sqrt[3]{\frac{108}{19}D}\) donnée ici est précise. En général, on peut aussi trouver des nombres entiers \(x\), \(y\), \(z\) différents du système 0, 0, 0 et tels que les valeurs absolues de \(\varphi\), \(\chi\), \(\psi\), \(\omega\) soient toutes \(<d\). Mais il y a un cas d'exception, où il sera impossible de satisfaire à cette autre condition, c'est lorsqu'il existe une substitution linéaire à coefficients entiers et à déterminant \(\pm 1\), transformant les formes \(\varphi\), \(\chi\), \(\psi\), \(\omega\), abstraction faite de l'ordre, en
\[d\left(X-\frac{2}{3}Y\right),\quad d\left(Y-\frac{2}{3}Z\right),\quad d\left(-\frac{2}{3}X+Z\right),\quad -\frac{1}{3}d(X+Y+Z).\]

\textbf{2.} Le théorème que nous venons d'énoncer est susceptible d'une interprétation géométrique, qui peut-être trouvera une application dans la cristallographie:

Imaginons un système d'octaèdres, tous congruents entre eux et parallèlement orientés, en nombre infini et placés dans l'espace de manière que deux de ces corps n'aient jamais une partie commune et que leurs centres de gravité forment un réseau parallélépipédique de points, comme Bravais l'a considéré dans sa théorie de la structure des cristaux. (Tous les octaèdres peuvent alors être déduits de l'un quelconque d'entre eux par le même système de translations.) Il y aura une situation où les lacunes laissées par les octaèdres seront les plus étroites, ou, ce qui est la même chose, l'espace occupé par les corps sera le plus grand possible; c'est la situation où chacun des octaèdres a au moins un point commun avec quatorze autres de ces corps, et alors \emph{le rapport de l'espace occupé par les octaèdres à l'espace laissé libre par ces corps sera de 18 à 1.}

\NFolio{MK16}{74}\textbf{3.} Soient \(\xi\), \(\eta\), \(\zeta\) trois formes en \(x\), \(y\), \(z\) à coefficients réels et à déterminant \(\pm D\), où \(D>0\). On pourra prendre dans le théorème du n° \textbf{1}:
\[\varphi=-\xi+\eta+\zeta,\quad \chi=\xi-\eta+\zeta,\quad \psi=\xi+\eta-\zeta,\quad \omega=-\xi-\eta-\zeta.\]
\emph{Il existe alors des nombres entiers \(x\), \(y\), \(z\) différents du système 0, 0, 0 et de sorte que l'on ait}
\[|\xi|+|\eta|+|\zeta|\leqq\sqrt[3]{\frac{108}{19}D}.\]
Dans le cas limite, pour lequel le signe \(=\) est réservé, on peut toujours faire en sorte que l'on n'ait pas à la fois \(|\xi|=|\eta|=|\zeta|\).

On en tire alors
\[|\xi\eta\zeta|<\frac{4}{19}D.\]
Or on doit remarquer que, dans cette dernière inégalité, le facteur \(\frac{4}{19}\) pourrait encore être remplacé par un nombre plus petit.

\textbf{4.} D'autre part, on peut aussi prendre dans le n° \textbf{1}:
\[\frac{\varphi}{\sqrt[3]{2}},\quad \frac{\chi}{\sqrt[3]{2}},\quad \frac{\psi}{\sqrt[3]{2}},\quad \frac{\omega}{\sqrt[3]{2}}=\xi+\zeta,\quad -\xi+\zeta,\quad \eta-\zeta,\quad -\eta-\zeta.\]
On voit alors qu'\emph{il existe des nombres entiers \(x\), \(y\), \(z\) différents du système 0, 0, 0 de sorte que l'on ait}
\[|\xi|+|\zeta|\leqq\sqrt[3]{\frac{54}{19}D},\quad |\eta|+|\zeta|\leqq\sqrt[3]{\frac{54}{19}D}.\]
Dans le cas limite où l'on doit prendre ici un des deux signes \(=\), on peut toujours faire en sorte que l'on n'ait ni \(\pm\xi=\zeta\) ni \(\pm\eta=\zeta\)\Sic{35}.

En faisant usage alors des inégalités
\[\left|\left(\frac{\xi}{2}\right)^2\zeta\right|\leqq\left(\frac{2\left|\frac{\xi}{2}\right|+|\zeta|}{3}\right)^3,\quad \left|\left(\frac{\eta}{2}\right)^2\zeta\right|\leqq\left(\frac{2\left|\frac{\eta}{2}\right|+|\zeta|}{3}\right)^3,\]
on trouve
\[|\xi^2\zeta|<\frac{8}{19}D,\quad |\eta^2\zeta|<\frac{8}{19}D.\]
Dans ces dernières inégalités, la limite n'est plus précise.

\NFolio{MK16}{75}\textbf{5.} Soient \emph{\(a\), \(b\) deux quantités réelles} quelconques. Posons, dans les inégalités du n° \textbf{4}:
\[\xi=x-az,\quad \eta=y-bz,\quad \zeta=\frac{z}{t^3},\]
\(t\) étant un paramètre positif. On voit qu'on peut trouver des nombres entiers \(x\), \(y\), \(z\), parmi lesquels \(z\) est positif, et de sorte que \(x-az\), \(y-bz\) soient en valeur absolue plus petites qu'une quantité \(\varepsilon\) donnée à volonté, et \emph{que dans cette approximation on ait en même temps}
\[\left|\frac{x}{z}-a\right|<\sqrt{\frac{8}{19}}\frac{1}{z^{\frac{3}{2}}},\quad \left|\frac{y}{z}-b\right|<\sqrt{\frac{8}{19}}\frac{1}{z^{\frac{3}{2}}}.\]

La constante \(\sqrt{\frac{8}{19}}=0,648\ldots\), qui entre ici, est plus petite que \(\frac{2}{3}\).

\Head{II.}
\textbf{6.} \Name{Théorème.} --- \emph{Soient \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) deux formes linéaires à coefficients complexes quelconques et soit \(D=|\alpha\delta-\beta\gamma|>0\). On peut toujours trouver, dans le corps algébrique de \(i=\sqrt{-1}\), des nombres entiers complexes \(x\), \(y\) différents du système 0, 0 de sorte que l'on ait}
\[|\xi|\leqq\sqrt{\frac{\sqrt{3}+1}{\sqrt{6}}D},\quad |\eta|\leqq\sqrt{\frac{\sqrt{3}+1}{\sqrt{6}}D}.\]

La limite \(d=\sqrt{\frac{\sqrt{3}+1}{\sqrt{6}}D}\) donnée ici est précise. En général, on aura aussi des nombres entiers complexes \(x\), \(y\neq 0,0\) de sorte que \(|\xi|<d\), \(|\eta|<d\). Mais dans un seul cas il sera impossible de satisfaire à ces autres inégalités; c'est lorsqu'il existe une substitution
\[x=pX+rY,\quad y=qX+sY,\]
où \(p\), \(q\), \(r\), \(s\) sont des nombres entiers dans le corps de \(i\) et le déterminant \(ps-qr=\pm 1\) ou \(\pm i\), de sorte que, par cette substitution, \NFolio{MK16}{76}\(\xi\), \(\eta\) soient transformées en
\[\lambda d\left\{X+\left[\frac{1}{2}-i\left(1-\frac{\sqrt{3}}{2}\right)\right]Y\right\},\quad \mu d\left\{\left[\frac{i}{2}+\left(1-\frac{\sqrt{3}}{2}\right)\right]X+Y\right\},\]
\(\lambda\) et \(\mu\) étant des quantités dont la valeur absolue est égale à 1.

\textbf{7.} \Name{Théorème.} --- \emph{Soient \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) deux formes linéaires à coefficients complexes quelconques et soit \(D=|\alpha\delta-\beta\gamma|>0\). On peut toujours trouver, dans le corps algébrique de \(j=\frac{-1+\sqrt{-3}}{2}\), des nombres entiers complexes \(x\), \(y\) différents du système 0, 0 de sorte que l'on ait}
\[|\xi|\leqq\sqrt{D},\quad |\eta|\leqq\sqrt{D}.\]

Cette limite \(d=\sqrt{D}\) est ici précise. En général, il y aura aussi des nombres entiers \(x\), \(y\neq 0,0\) de sorte que \(|\xi|\) et \(|\eta|\) soient \(<d\), excepté dans le cas où, dans le corps de \(j\), il existe une substitution linéaire à coefficients entiers et à déterminant égal à une unité du corps, à l'aide de laquelle \(\xi\), \(\eta\), abstraction faite de l'ordre, se changent en \(\lambda dX\), \(\mu d(\tau X+Y)\), \(\lambda\) et \(\mu\) étant des quantités dont la valeur absolue est égale à 1, et \(\tau\) une quantité complexe quelconque.

On remarquera ce fait intéressant que, de ces deux théorèmes correspondants, l'un, qui est relatif au corps algébrique de la \emph{troisième racine de l'unité}, est beaucoup plus simple que l'autre, relatif au corps algébrique de la \emph{quatrième racine de l'unité}.

\textbf{8.} Soit \emph{\(a\) une quantité complexe} quelconque. En posant
\[\xi=x-ay,\quad \eta=\frac{y}{t^2},\]
\(t\) étant un paramètre réel quelconque \(>1\), on voit que, \emph{dans le corps de \(\frac{-1+\sqrt{-3}}{2}\)} (mais pas dans le corps de \(\sqrt{-1}\)), \emph{il y aura toujours des nombres entiers complexes \(x\), \(y\) tels que}
\[0<|y|\leqq t,\quad |x-ay|<\frac{1}{t},\]
d'où l'on tire encore
\[|(x-ay)y|<1.\]

\selectlanguage{german}\frenchspacing
\UnitStart{12}{No. 12}{12. Länge, Oberfläche und Volumen (1901)}
\Source{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 9 (1901), pp.~115--121}
\PaperTitle{\NFolio{MK23}{115}Ueber die Begriffe Länge, Oberfläche und Volumen.}
\Center{Von Hermann Minkowski in Zürich.}
1. Der Begriff des Ausdehnungsintegrals in einer Mannigfaltigkeit: \(\int dx_{1}dx_{2}\ldots dx_{n}\), d. i. für \(n=3\) der Begriff des \Sp{Volumens eines Körpers}, gehört zu den elementarsten Begriffen in der Analysis des Unendlichen; es knüpft dieser Begriff unmittelbar an den Begriff der Anzahl an. (Vergl. C. \Sp{Jordan}, Cours d'Analyse, \(2^{\text{e}}\) éd., t. I p. 18--31.)

Wesentlich schwieriger als die Einführung des Volumenbegriffs ist die Begründung der \Sp{Länge einer Curve} als Grenze der Länge von Polygonen, die der Curve geeignet eingeschrieben sind, und der \Sp{Oberfläche einer krummen Fläche} als Grenze der Oberfläche von Polyedern, die in Bezug auf die Fläche geeignet construirt sind.

Man kann jedoch diese anderen Begriffe Länge und Oberfläche auch allein aus dem Begriffe des Volumens mittelst eines einfachen Grenzüberganges entwickeln:

Es sei \(C\) eine Curve. Um jeden Punkt von \(C\) als Mittelpunkt denke man sich eine Kugel mit dem Radius \(r\) abgegrenzt, unter \(r\) eine feste positive Größe verstanden. Die Menge aller derjenigen Punkte des Raumes, welche in das Innere oder die Begrenzung von wenigstens einer dieser Kugeln zu liegen kommen, definirt uns den \Sp{Bereich der Entfernung \(\leqq r\) von der Curve \(C\)}. Es sei \(V(r)\) das Volumen dieses Bereichs (falls ihm ein bestimmtes Volumen zukommt), so kann der Grenzwert von \(\frac{V(r)}{\pi r^{2}}\) für ein nach Null abnehmendes \(r\) (falls dieser Grenzwert existirt), als die \Sp{Länge der Curve \(C\)} eingeführt werden. --- Es sei \(F\) eine Fläche. Man construire \NFolio{MK23}{116}in entsprechender Weise den \Sp{Bereich der Entfernung \(\leqq r\) von \(F\)}. Es sei \(V(r)\) das Volumen dieses Bereichs, so kann der Grenzwert von \(\frac{V(r)}{2r}\) für ein nach Null abnehmendes \(r\) (vorausgesetzt, daß die Größe \(V(r)\) sowie dieser Grenzwert existirt), als die \Sp{Oberfläche der Fläche \(F\)} eingeführt werden.

Es ist einleuchtend, daß hierbei zunächst die Länge einer geradlinigen Strecke und die Oberfläche eines ebenen Dreiecks genau mit den gewöhnlich dafür angenommenen Werten sich ergeben; infolgedessen werden überhaupt in \Sp{regulären} Fällen Längen und Oberflächen in dem eben erklärten und andererseits in dem üblichen Sinne die gleichen Werte vorstellen.

2. Die soeben gegebene Definition einer Oberfläche führt uns zu einer bemerkenswerten Verallgemeinerung des Begriffs Oberfläche, indem wir an Stelle von Kugeln beliebige einander ähnliche und ähnlich gelegene convexe Körper verwenden. Ich werde mich hier auf die Betrachtung geschlossener Flächen beschränken.

Unter einem \Sp{convexen Körper} verstehe ich eine Punktmenge im Raume, welche abgeschlossen ist, die Eigenschaft hat, mit einer beliebigen Geraden stets entweder eine Strecke oder einen Punkt oder keinen Punkt gemein zu haben, und endlich nicht ganz in einer Ebene liegt. Eine \Sp{convexe Fläche} bedeute die vollständige Begrenzung eines convexen Körpers. Denken wir uns nun einen beliebigen convexen Körper \(K\) zu Grunde gelegt. Es sei \(G\) die Begrenzung von \(K\) und \(O\) irgend ein bestimmter innerer Punkt von \(K\). Ich will \(G\) die \Sp{Fläche der Distanz 1 von \(O\)} nennen (auch die \Sp{Aichfläche der Distanzen}). Ist \(P\) ein beliebiger Punkt und \(r\) eine positive Größe, so soll dann unter der \Sp{Fläche der Distanz \(r\) von \(P\)} diejenige convexe Fläche \(H\) verstanden werden, welche \(P\) umschließt und mit \(G\) ähnlich und ähnlich gelegen ist derart, daß je zwei \Sp{gleichgerichtete} Radienvectoren von \(P\) nach \(H\) und von \(O\) nach \(G\) stets in ihren Längen das constante Verhältniß \(r:1\) darbieten. Der von dieser Fläche \(H\) umschlossene convexe Körper ist dann der Bereich der Distanz \(\leqq r\) von \(P\).

Es sei nun \(F\) eine beliebige, ganz im Endlichen gelegene \Sp{geschlossene Fläche}, d. h. eine Punktmenge, mittelst deren der ganze Raum sich in zwei \Sp{abgeschlossene} Mengen, \(A\) und \(J\), zerlegt, von denen eine jede die Menge \(F\) als \Sp{vollständige} Begrenzung besitzt und welche sonst unter einander keinen Punkt gemein haben; dasjenige von diesen zwei durch \(F\) geschiedenen Raumgebieten, in dem keine Grenzen für die Coordinaten der Punkte \NFolio{MK23}{117}vorhanden sind, \(A\), heiße der \Sp{äußere Raum} von \(F\), das andere, \(J\), der \Sp{innere Raum} von \(F\). Wir denken uns um jeden Punkt von \(F\) den Körper der Distanz \(\leqq r\) von dem Punkte abgegrenzt. Es sei \(Q_{A}(r)\), bez. \(Q_{J}(r)\) der Teil des Gebiets \(A\), bez. des Gebiets \(J\), welcher von der Gesammtheit aller dieser Körper überdeckt wird, weiter \(V_{A}(r)\), bez. \(V_{J}(r)\) das Volumen von \(Q_{A}(r)\), bez. von \(Q_{J}(r)\), so heiße der Grenzwert von \(\frac{V_{A}(r)}{r}\), bez. \(\frac{V_{J}(r)}{r}\) für ein nach Null abnehmendes \(r\) die \Sp{verallgemeinerte Außenoberfläche}, bez. \Sp{Innenoberfläche} (abgekürzt v. AO. bez. v. JO.) von \(F\), immer stillschweigend vorausgesetzt, daß die betreffenden Volumina und Grenzen existiren. Die halbe Summe aus v. AO. und v. JO. von \(F\) heiße die \Sp{verallgemeinerte Oberfläche} von \(F\).

3. Die Existenz der hier in Frage kommenden Grenzwerte läßt sich in einfacher Weise darthun, wenn die zu behandelnde Fläche \(F\), ebenso wie die Aichfläche der Distanzen \(G\), \Sp{eine convexe Fläche} ist. Dann ist der innere Raum \(J\) von \(F\) ein convexer Körper, und es sei \(C_{0}\) sein Volumen. Der Raum \(Q_{A}(r)\) wird hier jedesmal außer von \(F\) noch von einer zweiten convexen Fläche \(F_{A}(r)\) begrenzt, der Fläche derjenigen Punkte in \(A\), für welche die kleinste Distanz von den Punkten in \(F\) gleich \(r\) ist.

Sind zunächst sowohl \(J\) wie \(K\) \Sp{Polyeder}, d. h. je von einer \Sp{endlichen} Anzahl von Ebenen vollständig begrenzt, so wird auch der von \(F_{A}(r)\) begrenzte convexe Körper bei beliebigem Werte des \(r\) ein Polyeder sein. Bei Zugrundelegung irgend eines Parallelcoordinatensystems erweisen sich alsdann die Coordinaten der Ecken von \(F_{A}(r)\) als ganze lineare Funktionen von \(r\), und vermöge der dreireihigen Determinanten für Volumina von Tetraedern erscheint hernach \(V_{A}(r)\) als eine bestimmte ganze Function dritten Grades von \(r\), d. h. \Sp{der vierte Differenzenquotient der Function \(V_{A}(r)\) ist gleich Null.}

Nun kann man eine beliebige convexe Fläche stets durch zwei Polyederflächen annähern, von denen die eine ganz im inneren Raume, die andere ganz im äußeren Raume der Fläche verläuft, und welche mit einander ähnlich und ähnlich gelegen sind, und zwar noch derart, daß dabei das lineare Dilatationsverhältnis zur Erzeugung der zweiten Polyederfläche aus der ersten beliebig nahe an 1 liegt. (Vergl. meine Geometrie der Zahlen S. 33). Wenden wir diesen Hülfssatz sowohl in Bezug auf die eine Fläche \(F\), wie auch in Bezug auf die Aichfläche \(G\) an, so zeigt sich, daß jene Eigenschaft des Verschwindens des vierten Differenzenquotienten von \(V_{A}(r)\) sich \NFolio{MK23}{118}von Polyederflächen sofort auf zwei beliebige convexe Flächen \(F\), \(G\) überträgt. Danach wird in allen Fällen das Volumen des von \(F_{A}(r)\) begrenzten Körpers einen Ausdruck haben:
\[W(r)=C_{0}+V_{A}(r)=C_{0}+3C_{1}r+3C_{2}r^{2}+C_{3}r^{3},\]
wo \(C_{0}\), \(C_{1}\), \(C_{2}\), \(C_{3}\) gewisse von \(r\) unabhängige Constanten sind.

Nunmehr wird \(3C_{1}\) die verallgemeinerte Außenoberfläche von \(F\).

Man erkennt leicht, daß bei Veränderung des Punktes \(O\) im Inneren von \(K\) die Größen \(C_{0}\), \(C_{1}\), \(C_{2}\), \(C_{3}\) sich nicht ändern, daß sie also nur von den zwei Flächen \(F\) und \(G\), nicht von dem Punkte \(O\) abhängen. Vertauscht man die Rollen dieser zwei Flächen, so treten an die Stelle von \(C_{0}\), \(3C_{1}\), \(3C_{2}\), \(C_{3}\) die Werte \(C_{3}\), \(3C_{2}\), \(3C_{1}\), \(C_{0}\). Es ist also \(C_{3}\) das Volumen von \(K\) und \(3C_{2}\) die v. Außenoberfläche von \(G\), wenn \(F\) als Aichfläche der Distanzen benutzt wird. Alle Größen \(C_{0}\), \(C_{1}\), \(C_{2}\), \(C_{3}\) sind danach positiv.

Für den hier eingeführten Begriff der v. Außenoberfläche heben wir als in \Sp{gewissem Sinne charakteristisch} die Eigenschaft hervor:

\Sp{Enthält ein convexer Körper einen anderen convexen Körper in sich, so besitzt stets die Begrenzung des ersteren Körpers eine grössere v. Außenoberfläche.}

Weiter läßt sich zeigen: Die v. Innenoberfläche einer convexen Fläche \(F\) ist gleich dem Werte, der für ihre v. Außenoberfläche entsteht, wenn die Aichfläche der Distanzen \(G\) durch die zu ihr in Bezug auf den Punkt \(O\) symmetrische Fläche ersetzt wird. Danach erweisen sich v. Außenoberfläche und v. Innenoberfläche für eine convexe Fläche \(F\) stets als gleich, wenn die Aichfläche eine \Sp{Fläche mit Mittelpunkt} ist.

Wird nunmehr \Sp{als Aichfläche eine Kugelfläche vom Radius 1} genommen, so erweist sich \(3C_{1}\) als die \Sp{Oberfläche} der convexen Fläche \(F\) \Sp{im üblichen Sinne}, während alsdann \(3C_{2}\) die gesammte mittlere Krümmung von \(F\) darstellt.

Endlich machen wir die folgende Bemerkung:

Sind \(F\) und \(G\) mit einander ähnlich und ähnlich gelegen (worunter der Fall einzubegreifen ist, daß die Flächen durch bloße Parallelverschiebung auseinander hervorgehen), so ergiebt sich
\[\frac{C_{0}}{C_{1}}=\frac{C_{1}}{C_{2}}=\frac{C_{2}}{C_{3}}=\sqrt[3]{\frac{C_{0}}{C_{3}}}.\]

4. Von diesen Betrachtungen will ich hier hauptsächlich Gebrauch machen, um einen \Sp{neuen} und \Sp{strengen Beweis} für den \NFolio{MK23}{119}Satz zu geben, \Sp{daß unter allen convexen Körpern von gleichem Volumen die Kugel die kleinste Oberfläche hat,} und um \Sp{zugleich diesen Satz auf einen inhaltreicheren und analytisch einfacheren zurückzuführen.}

Ich stütze mich dabei auf den folgenden, von Herrn H. \Sp{Brunn}\Fn{Inauguraldissertation, München 1887, S. 31. --- Herr \Sp{Brunn} hat freilich an der angeführten Stelle ausdrücklich die Meinung geäußert: „Zum Beweise der Maximaleigenschaft der Kugel läßt sich dieser Satz nicht verwenden“.} bewiesenen Satz:

Es seien \(J_{0}\) und \(J_{1}\) zwei beliebige convexe Körper, die nicht mit einander sowohl ähnlich wie ähnlich gelegen sind, vom Volumen \(W_{0}\) bez. \(W_{1}\). Verbindet man jeden Punkt von \(J_{0}\) mit jedem von \(J_{1}\) und teilt die Verbindungsstrecke jedesmal in einem festen Verhältnisse \(t:1-t\), wobei \(0<t<1\) ist, so erfüllt die Menge aller verschiedenen solchen Teilpunkte wieder einen convexen Körper \(J_{t}\) und gilt für dessen Volumen \(W_{t}\) die Ungleichung:
\[\sqrt[3]{W_{t}}>(1-t)\sqrt[3]{W_{0}}+t\sqrt[3]{W_{1}}.\]

Wir nehmen nun an, es seien die Flächen \(F\) und \(G\) nicht einander ähnlich und ähnlich gelegen, und können alsdann diesen Satz in der Weise anwenden, daß wir für \(J_{0}\) und \(J_{1}\) die zwei convexen Körper nehmen, welche von zwei der oben betrachteten Flächen \(F_{A}(r)\) für irgend zwei Werte \(r=r_{0}\) und \(r=r_{1}\) begrenzt werden; für \(J_{t}\) erscheint hierbei der von \(F_{A}(r)\) für \(r=(1-t)r_{0}+tr_{1}\) begrenzte Körper. Die entstehende Ungleichung kommt nun darauf hinaus, daß die durch
\[w=\sqrt[3]{W(r)}\]
für \(r\geqq 0\) dargestellte Curve, wenn man \(r\) und \(w\) als Abscisse und Ordinate in einer Ebene deutet, überall convex auf ihrer der \(r\)-Axe abgewandten Seite ist, oder anders formulirt, daß
\[\frac{d^{2}\sqrt[3]{W(r)}}{dr^{2}}<0\]
ist im ganzen Bereiche \(r\geqq 0\).

Führen wir den in 3. gewonnenen Ausdruck von \(W(r)\) ein, so muß danach
\[\begin{aligned}&-\frac{1}{2}[W(r)]^{\frac{5}{3}}\frac{d^{2}[W(r)]^{\frac{1}{3}}}{dr^{2}}\\&=(C_{1}^{2}-C_{0}C_{2})+(C_{1}C_{2}-C_{0}C_{3})r+(C_{2}^{2}-C_{1}C_{3})r^{2}\end{aligned}\] \NFolio{MK23}{120}für alle Werte \(r\geqq 0\) stets \(>0\) sein. Hierfür wieder sind die zwei Bedingungen
\[C_{1}^{2}-C_{0}C_{2}>0,\tag*{I)}\]
\[C_{2}^{2}-C_{1}C_{3}>0\tag*{II)}\]
oder also die Ungleichungen
\[\frac{C_{0}}{C_{1}}<\frac{C_{1}}{C_{2}}<\frac{C_{2}}{C_{3}}\]
erforderlich und hinreichend.

Beachten wir, daß wir die Rollen der beiden Flächen \(F\) und \(G\) vertauschen können und daß alsdann an Stelle der Größen \(C_{0}\), \(C_{1}\), \(C_{2}\), \(C_{3}\) diese Größen in umgekehrter Folge treten, so sehen wir, daß vermöge dieser Reciprocität die Ungleichung I), für \Sp{zwei beliebige convexe Flächen} genommen, bereits die Ungleichung II) in sich schließt.

Nun leiten wir aus I):
\[C_{1}^{4}>C_{0}^{2}C_{2}^{2},\]
dann aus II):
\[C_{0}^{2}C_{2}^{2}>C_{0}^{2}C_{1}C_{3},\]
also mit Elimination von \(C_{2}\):
\[C_{1}^{3}>C_{0}^{2}C_{3}\]
her. Nehmen wir jetzt für die Aichfläche der Distanzen eine Kugelfläche vom Radius 1, so ist
\[C_{3}=\frac{4\pi}{3},\]
ferner \(C_{0}\) das Volumen und \(3C_{1}\) die Oberfläche des von \(F\) begrenzten Körpers im gewöhnlichen Sinne; setzen wir
\[C_{0}=\frac{4\pi}{3}R^{3},\]
so folgt daher \(3C_{1}>4\pi R^{2}\), d. i. der Satz, daß unter allen convexen Körpern von gleichem Volumen die Kugel die kleinste Oberfläche besitzt.

Diese Eigenschaft der Kugel erscheint aber hier als Ausfluß des weit allgemeineren und analytisch einfacheren Theorems
\[C_{1}^{2}>C_{0}C_{2},\]
welches sich auf zwei beliebige convexe Körper bezieht. Dieses Theorem liefert im Speciellen, wenn man für einen der Körper die Kugel nimmt, zwei neue, die Kugel unter allen convexen Körpern charakterisirende Beziehungen: Nämlich unter allen convexen \NFolio{MK23}{121}Körpern von gleicher Oberfläche besitzt die Kugel erstens \Sp{die kleinste mittlere Krümmung}, zweitens \Sp{das größte Product aus Volumen und mittlerer Krümmung}. Aus beiden Sätzen zugleich resultirt als Folgerung jene bekannte isoperimetrische Eigenschaft der Kugel.

5. Der Schluß des Vortrags brachte noch ein Theorem über die Bestimmung einer geschlossenen convexen Fläche, wenn für sie in jedem Punkte die Gaußische Krümmung als Funktion der Normalenrichtung in dem Punkte beliebig vorgeschrieben ist.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{13}{No. 13}{13. Surfaces convexes fermées (1901)}
\Source{\emph{C.\ R.\ Acad.\ Sci.\ Paris} 132 (1901), pp.~21--24}
\PaperTitle{\NFolio{MK24}{21}GÉOMÉTRIE. --- Sur les surfaces convexes fermées.}
\Center{Note de M. H. Minkowski.}
« On sait que, parmi tous les corps de volume égal, la sphère a la plus petite surface. C'est ce théorème qui m'a conduit aux résultats suivants, concernant les surfaces convexes fermées.

» Pour plus de simplicité, je veux me restreindre à la considération de surfaces convexes ayant en chaque point un plan tangent déterminé et des rayons de courbure principaux finis et déterminés.

» 1. Soient \(\Omega\) la surface de la sphère de rayon 1, ayant son centre à l'origine \(O\), et \(\cos\psi\sin\vartheta\), \(\sin\psi\sin\vartheta\), \(\cos\vartheta\) les coordonnées d'un point quelconque \(\Pi\) de cette surface \(\Omega\).

» Soient \(K\) un corps convexe quelconque et
\[x\cos\psi\sin\vartheta+y\sin\psi\sin\vartheta+z\cos\vartheta=H\]
l'équation du plan tangent à la surface de \(K\), ayant la direction \(O\Pi\) comme normale extérieure. Il\Sic{36} est alors une fonction uniforme sur la surface \(\Omega\), et en assignant cette fonction \(H(\vartheta,\psi)\), le corps \(K\) est déjà parfaitement déterminé.

» En posant
\[\begin{aligned}R&=\frac{\partial^{2}H}{\partial\vartheta^{2}}+H,\\S&=\frac{1}{\sin\vartheta}\frac{\partial^{2}H}{\partial\vartheta\,\partial\psi}-\frac{\cos\vartheta}{\sin^{2}\vartheta}\frac{\partial H}{\partial\psi},\\T&=\frac{1}{\sin^{2}\vartheta}\frac{\partial^{2}H}{\partial\psi^{2}}+\frac{\cos\vartheta}{\sin\vartheta}\frac{\partial H}{\partial\vartheta}+H,\end{aligned}\] \NFolio{MK24}{22}la forme binaire quadratique \(Ru^{2}+2Suv+Tv^{2}\) sera toujours positive. On sait que \(R+T\) est la somme, \(RT-S^{2}\) le produit des rayons de courbure principaux au point où ce plan tangent touche la surface de \(K\).

» 2. Cela étant, soient \(K_{1}\), \(K_{2}\), \(K_{3}\) trois corps convexes quelconques; nous distinguerons les quantités \(H\), \(R\), \(S\), \(T\) relatives à ces corps par l'adjonction des indices respectifs 1, 2, 3.

» Je considère alors l'intégrale
\[\frac{1}{6}\int H_{1}(R_{2}T\Sic{37}-2S_{2}S_{3}+T_{2}R_{3})d\omega=A_{1,2,3}\]
étendue à tous les éléments \(d\omega=\sin\vartheta d\vartheta d\psi\) de la surface \(\Omega\).

» J'appelle la valeur de cette intégrale le \emph{volume mixte} des corps \(K_{1}\), \(K_{2}\), \(K_{3}\).

» Cette intégrale est toujours positive.

» \emph{La valeur de cette intégrale n'est pas changee\Sic{38} en permutant d'une manière quelconque l'ordre des trois corps, dont elle dépend.} De plus, cette intégrale reste invariable en faisant subir des translations quelconques à ces corps.

» Si les trois corps sont identiques, l'intégrale représentera le volume de ce corps unique.

» 3. Nous dirons que trois corps convexes \(K_{1}\), \(K_{2}\), \(K_{3}\) sont \emph{indépendants} lorsque entre leurs fonctions \(H_{1}\), \(H_{2}\), \(H_{2}\Sic{39}\) il n'existe aucune relation identique.
\[w_{1}H_{1}+w_{2}H_{2}+w_{3}H_{3}=x_{0}\cos\psi\sin\vartheta+y_{0}\sin\psi\sin\vartheta+z_{0}\cos\vartheta,\]
où \(w_{1}\), \(w_{2}\), \(w_{3}\), \(x_{0}\), \(y_{0}\), \(z_{0}\) sont des constantes quelconques indépendantes de \(\vartheta\) et \(\psi\).

» \(K_{1}\), \(K_{2}\), \(K_{3}\) étant des corps convexes quelconques, auxquels appartiennent les fonctions \(H_{1}\), \(H_{2}\), \(H_{3}\), et \(w_{1}\), \(w_{2}\), \(w_{3}\) étant des constantes quelconques toutes \(\geqq 0\), mais pas toutes égales à zéro, la fonction
\[A\Sic{40}=w_{1}H_{1}+w_{2}H_{2}+w_{3}H_{3}\]
déterminera toujours aussi un corps convexe \(K\). Le volume de ce corps est alors
\[f(w_{1},w_{2},w_{3})=\sum\sum\sum A_{i,k,l}w_{i}w_{k}w_{l}\quad(i,k,l=1,2,3),\]
où \(A_{i,k,l}\) désigne le volume mixte de \(K_{i}\), \(K_{k}\), \(K_{l}\). Alors, on a le théorème suivant:

\NFolio{MK24}{23}» \emph{La surface}
\[f(w_{1},w_{2},w_{3})=1,\]
\emph{où \(w_{1}\), \(w_{2}\), \(w_{3}\) sont regardées comme des coordonnées rectilignes, est, dans le domaine défini par \(w_{1}\geqq 0\), \(w_{2}\geqq 0\), \(w_{3}\geqq 0\), une surface convexe qui tourne sa convexité du côté opposé à l'origine.}

» \emph{De plus, si \(K_{1}\), \(K_{2}\), \(K_{3}\) sont indépendants, cette surface ne contient jamais trois points en ligne droite. Le déterminant}
\[\begin{vmatrix}A_{111}&A_{112}&A_{113}\\A_{121}&A_{122}&A_{123}\\A_{131}&A_{132}&A_{133}\end{vmatrix}\]
\emph{et les deux déterminants analogues, où le premier indice est remplacé successivement par les indices 2 et 3, sont alors positifs. En outre,}
\[\begin{vmatrix}A_{111}&A_{112}\\A_{121}&A_{122}\end{vmatrix}\]
\emph{et tous les déterminants correspondants sont négatifs.}

» En particulier on tire de là:

» \emph{\(K_{1}\), \(K_{2}\) étant des corps convexes quelconques, qui ne sont pas homothétiques, on a toujours les inégalités}
\[A_{111}A_{122}<A_{112}^{2},\quad A_{112}A_{222}<A_{122}^{2}.\]

» Ici \(A_{111}\) est le volume de \(K_{1}\). En prenant pour \(K_{2}\) spécialement une sphère de rayon 1, la quantité \(3A_{112}\) sera l'\emph{aire de la surface} de \(K_{1}\), et en outre \(3A_{122}\) sera la \emph{courbure moyenne totale} de cette surface; enfin on aura \(A_{222}=\frac{4\pi}{3}\). On est ainsi conduit au théorème suivant:

» \emph{Parmi tous les corps convexes ayant une surface de même grandeur, la sphère a: 1° le plus grand produit du volume et de la courbure moyenne, et 2° la plus petite courbure moyenne, d'où résulte qu'elle a enfin le plus grand volume.}

» Une autre conséquence de ces dernières inégalités est celle-ci:

» \emph{Si un corps convexe de volume égal à 1 n'est pas un cube avec des faces parallèles aux plans des coordonnées, la moyenne arithmétique des aires de ses trois projections sur les trois plans des coordonnées est toujours \(>1\).}

» 4. \emph{Soit \(G=G(\vartheta,\psi)\) une fonction uniforme et continue sur la surface de la sphère \(\Omega\), ayant en chaque point de cette surface une valeur positive} \NFolio{MK24}{24}\emph{et telle que les trois intégrales}
\[\int\frac{\cos\psi\sin\vartheta}{G}d\omega,\quad\int\frac{\sin\psi\sin\vartheta}{G}d\omega,\quad\int\frac{\cos\vartheta}{G}d\omega,\]
\emph{étendues sur la surface \(\Omega\), s'évanouissent toutes. Il existe alors toujours un corps convexe \(K\) tel qu'en un point quelconque de sa surface, où les cosinus directeurs de la normale extérieure sont \(\cos\psi\sin\vartheta\), \(\sin\psi\sin\vartheta\), \(\cos\vartheta\), la courbure totale est égale à \(G(\vartheta,\psi)\), et ce corps \(K\) est uniquement déterminé à une translation près.}

» En effet, parmi tous les corps convexes de volume égal à 1 on peut toujours déterminer un corps tel que, pour sa fonction \(H\), la valeur de l'intégrale
\[I=\int\frac{H}{G}d\omega\]
étendue à la surface \(\Omega\) soit \emph{la plus petite possible}. Ce corps est parfaitement déterminé à une translation près. Si pour ce corps l'intégrale \(I\) a la valeur \(\mu\), on en déduira, par une dilatation dans le rapport \(\sqrt{\mu}:1\), le corps cherché \(K\) pour lequel \(RT-S^{2}=\frac{1}{G}\). »

\selectlanguage{german}\frenchspacing
\UnitStart{14}{No. 14}{14. Periodische Approximationen (1902)}
\Source{\emph{Acta Math.} 26 (1902), pp.~333--351}
\PaperTitle{\NFolio{MK17}{333}ÜBER PERIODISCHE APPROXIMATIONEN ALGEBRAISCHER ZAHLEN}
\Center{VON}
\Center{HERMANN MINKOWSKI}
\Center{IN ZÜRICH.}
\Name{Abel} sagt an einer Stelle (Oeuvres, t. II, p. 217) mit Bezug auf das Problem der algebraischen Auflösung der Gleichungen: »Au lieu de demander une relation dont on ne sait pas si elle existe ou non, il faut demander si une telle relation est en effet possible». Eben diese Weisung befolgend, können wir auch einer anderen, noch unerledigten Aufgabe auf dem mannigfaltigen Gebiete der Auflösung der Gleichungen näherzutreten versuchen. Wir wollen hier die Frage behandeln:

\emph{Welche algebraische Zahlen besitzen analoge periodische Approximationen, wie sie die reellen algebraischen Zahlen zweiten Grades vermöge der Periodicität ihrer Entwicklungen in gewöhnliche Kettenbrüche aufweisen.}

\Head{\SecKey{14-s1}\HeadMark{14-h612}{§ 1. Periodische Substitutionenketten}§ 1. Periodische Substitutionenketten.}
1. Es sei \(\alpha\) eine beliebige Grösse und es werde \(l=1\) oder \(=2\) gesetzt, je nachdem \(\alpha\) reell oder complex ist. Wenn \(\alpha\) eine \emph{algebraische Zahl \(n^{\text{ten}}\) Grades}, d. h. eine Wurzel einer im Bereiche der rationalen Zahlen irreducibeln Gleichung \(n^{\text{ten}}\) Grades ist, so kann der Ausdruck
\[\xi=x_1+\alpha x_2+\ldots+\alpha^{n-1}x_n\]
für ganze rationale Zahlen \(x_1\), \(x_2\), \(\ldots\) \(x_n\), die nicht sämmtlich Null sind, niemals verschwinden, aber, wofern \(n>l\) ist, wohl dem Werthe Null beliebig nahe kommen. Wir machen hier stets die Annahme \(n>l\). Über \NFolio{MK17}{334}die Annäherungen dieser Form \(\xi\) an Null gelten dann, wie ich in dem Aufsatze »\emph{Ein Kriterium für die algebraischen Zahlen}» (\Sp{Göttinger Nachrichten} v. 11. Febr. 1899) gezeigt habe, die folgenden Sätze:

\emph{Wir können zur Zahl \(\alpha\) in Bezug auf jede beliebige reelle Grösse \(r\geqq 1\) stets eine Substitution}
\[x_h=s_h^{(1)}y_1+s_h^{(2)}y_2+\ldots+s_h^{(n)}y_n\quad (h=1,2,\ldots n)\tag*{S)}\]
\emph{mit folgenden Eigenschaften construiren:}

1° \emph{Alle Coefficienten \(s_h^{(k)}\) sind ganze rationale Zahlen, und gehen die Quotienten \(\frac{s_h^{(k)}}{r}\) dem Betrage nach nicht über eine gewisse, von \(r\) unabhängige Grösse hinaus.}

2° \emph{Die Determinante von \(S\) ist \(\neq 0\) und liegt dem Betrage nach unter einer gewissen, von \(r\) nicht abhängigen Grenze.}

3° \emph{Geht \(\xi\) durch \(S\) in}
\[\varphi=\rho_1y_1+\rho_2y_2+\ldots+\rho_ny_n\]
\emph{über, so liegen die Beträge von}
\[\rho_1r^{\frac{n-l}{l}},\rho_2r^{\frac{n-l}{l}},\ldots\rho_nr^{\frac{n-l}{l}}\]
\emph{sämmtlich unter einer gewissen, von \(r\) nicht abhängigen Grenze.}

4° \emph{Für die Verhältnisse \(\rho_1:\rho_2:\ldots:\rho_n\) kommen von vorn herein nur eine endliche Anzahl verschiedener Systeme in Betracht, die von \(r\) nicht abhängen.}

Diesen Bedingungen wird z. B., wie in jener Arbeit ausgeführt ist, stets genügt, wenn wir \(S\) unter allen denjenigen Substitutionen, für welche die Coefficienten \(s_h^{(k)}\) lauter Zahlen aus der Reihe 0, \(\pm 1\), \(\pm 2\), \(\ldots\) \(\pm[r]\) sind und die Determinante \(\neq 0\) ist, derart auswählen, dass dabei zunächst \(|\rho_1|\), nächstdem \(|\rho_2|\), \(\ldots\) endlich \(|\rho_n|\) möglichst klein werden. Dabei fällt dann die Determinante von \(S\) dem Betrage nach sicher stets \(\leqq\underline{|n}\) aus.

Durch die Substitution \(S\) erlangen wir zugleich gewisse rationale Approximationen für alle Zahlen des Körpers von \(\alpha\), wenn \(\alpha\) reell ist, bez., wenn \(\alpha\) complex ist, für alle reellen Zahlen \emph{des} Körpers, der aus dem Körper von \(\alpha\) und dem dazu conjugirt imaginären Körper zusammengesetzt ist.

\NFolio{MK17}{335}Umgekehrt gilt der Satz: \emph{Die Grösse \(\alpha\) ist, (\(n>l\) angenommen), nothwendig eine algebraische Zahl \(n^{\text{ten}}\) Grades, wenn für sie in Bezug auf jede reelle Grösse \(r\geqq 1\) stets eine den Bedingungen 1°, 2°, 3°, 4° entsprechende Substitution \(S\) hergestellt werden kann.}

2. Wir denken uns weiterhin \(\alpha\) stets als eine algebraische Zahl \(n^{\text{ten}}\) Grades und \(n>l\). Nehmen wir nun eine unbegrenzte Reihe wachsender Zahlen \(r_1\geqq 1\), \(r_2\), \(r_3\), \(\ldots\) an und construiren wir in der eben erörterten Weise zu diesen Zahlen Substitutionen \(S_1\), \(S_2\), \(S_3\), \(\ldots\). \emph{Eine derartige Substitutionenkette für die Zahl \(\alpha\) soll periodisch heissen, wenn die daraus vermöge der Compositionsformeln}
\[S_2=S_1Q_1,\quad S_3=S_2Q_2,\quad \ldots\quad S_{j+1}=S_jQ_j,\quad \ldots\]
\emph{hergeleitete Reihe von Substitutionen \(Q_1\), \(Q_2\), \(Q_3\), \(\ldots\), abgesehen von einer endlichen Anzahl von Gliedern am Anfange, in periodischer Wiederholung ein und derselben endlichen Folge von Substitutionen besteht}, wenn also ein Index \(j_0\) und eine positive Zahl \(p_0\) angebbar sind, sodass für jeden beliebigen Index \(j\geqq j_0\) stets \(Q_j=Q_{j+p_0}\) ist.

\emph{Wir fragen nach dem Charakter derjenigen algebraischen Zahlen \(\alpha\), für welche periodische Substitutionenketten existiren.}

3. Ist die Kette \(S_1\), \(S_2\), \(S_3\), \(\ldots\) für \(\alpha\) periodisch, so erhalten wir mit den soeben eingeführten Bezeichnungen
\[Q_j=S_j^{-1}S_{j+1};\quad S_j^{-1}S_{j+1}=S_{j+p_0}^{-1}S_{j+p_0+1},j\geqq j_0,\]
also
\[S_{j+p_0}S_j^{-1}=S_{j+p_0+1}S_{j+1}^{-1},\]
wenn \(j\geqq j_0\) ist. Setzen wir \(S_{j_0+p_0}S_{j_0}^{-1}=P_0\), so folgt daraus allgemein
\[S_{j+p_0}=P_0S_j,\quad S_{j+fp_0}=P_0^fS_j\]
für jeden Index \(j\geqq j_0\) und jeden Exponenten \(f=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\).

Es bedeute \(\varphi_j\) die Linearform, in welche \(\xi\) durch \(S_j\) übergeht. Unter den unendlich vielen Substitutionen \(S_{j_0+fp_0}\) für \(f=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\) werden wir, da nach 2° für ihre Determinanten und weiter nach 4° für die Verhältnisse \NFolio{MK17}{336}der Coefficienten \(\rho_1:\rho_2:\ldots:\rho_n\) in den zugehörigen Formen \(\varphi_{j_0+fp_0}\) nur eine endliche Anzahl von Werthsystemen in Betracht kommen, jedenfalls irgend zwei Substitutionen \(S_{j_0+cp_0}=S\) und \(S_{j_0+dp_0}=T\) \((d>c)\) in solcher Weise auffinden können, \emph{dass erstens \(TS^{-1}=P=P_0^{d-c}\) eine ganzzahlige Substitution mit der Determinante 1 wird und zudem zweitens in den beiden Formen \(\varphi_{j_0+cp_0}=\varphi\) und \(\varphi_{j_0+dp_0}=\psi\) die \(n\) Coefficienten jedesmal genau dieselben Verhältnisse besitzen}, dass also \(\psi=\vartheta\varphi\) gilt, wo \(\vartheta\) ein constanter Factor ist. (Die erstere Forderung wird z. B. gewiss erfüllt sein, wenn wir \(S\) und \(T\) derart auswählen, dass ihre Determinanten gleichen Werth haben und zudem in ihnen nach dieser Determinante als Modul je zwei entsprechende Coefficienten immer gleichrestig sind.) Der Factor \(\vartheta\) wird als Quotient der Coefficienten in \(\psi\) und \(\varphi\) wie diese Zahlen im Körper von \(\alpha\) liegen. Setzen wir \((d-c)p_0=p\), so gehen aus \(T=PS\), \(\psi=\vartheta\varphi\) vermöge \(Q_j=Q_{j+p}\) \((j\geqq j_0)\) die Beziehungen
\[S_{j+p}=PS_j,\quad \varphi_{j+p}=\vartheta\varphi_j\]
für jeden Index \(j\geqq j_0\) hervor. Wir erhalten sodann allgemeiner
\[S_{j+fp}=P^fS_j,\quad \varphi_{j+fp}=\vartheta^f\varphi_j\quad (j\geqq j_0)\]
für \(f=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\). Da in den Formen \(\varphi_j\) mit wachsendem Index \(j\) die Beträge der Coefficienten jedenfalls nach Null abnehmen, muss \(|\vartheta|<1\) sein.

4. Wenn \(\alpha\) complex ist, bedeute \(\alpha^0\) die zu \(\alpha\) conjugirt imaginäre Grösse. Die \(n-l\) Wurzeln der irreducibeln Gleichung für \(\alpha\) ausser \(\alpha\), bez. ausser \(\alpha\) und \(\alpha^0\) mögen \(\alpha'\), \(\alpha''\), \(\ldots\) \(\alpha^{(n-l)}\) heissen. Ferner bezeichnen wir die zu einer Zahl \(\vartheta\) oder einer Form \(\xi\) des Körpers von \(\alpha\) conjugirten Zahlen oder Formen in den Körpern von \((\alpha^0)\), \(\alpha'\), \(\ldots\) \(\alpha^{(n-l)}\) analog durch Hinzufügung oberer Indices (0), 1, \(\ldots\) \(n-l\). Durch die Substitution \(P=S_{j_0+p}S_{j_0}^{-1}\) geht \(\xi\) in \(\vartheta\xi\) und gehen daher wegen der Irreducibilität der Gleichung \(n^{\text{ten}}\) Grades für \(\alpha\) weiter \((\xi^0)\), \(\xi'\), \(\ldots\) \(\xi^{(n-l)}\) in \((\vartheta^0\xi^0)\), \(\vartheta'\xi'\), \(\ldots\) \(\vartheta^{(n-l)}\xi^{(n-l)}\) über. Bedeutet nun \(t\) einen unbestimmten Parameter, \(E\) die identische Substitution, so gehen \(\xi\), \(\ldots\) \(\xi^{(n-l)}\) durch die Substitution \(tE-P\) in \((t-\vartheta)\xi\), \(\ldots\) \((t-\vartheta^{(n-l)})\xi^{(n-l)}\) über und ist infolgedessen \(|tE-P|\), d. h. die \emph{Determinante} von \(tE-P\), gleich dem Producte \((t-\vartheta)\ldots(t-\vartheta^{(n-l)})\). Diese in \(t\) identisch erfüllte Beziehung zeigt, dass \(\vartheta\) der Gleichung \(|tE-P|=0\) \NFolio{MK17}{337}genügt. Indem \(P\) eine ganzzahlige Substitution und ihre Determinante 1 ist, erweist sich dadurch \(\vartheta\) als eine \emph{ganze Zahl} und als eine \emph{Einheit} im Körper von \(\alpha\).

5. Es sei nun \(a_0\) eine solche ganze rationale Zahl, dass \(a_0\alpha\) eine \emph{ganze} algebraische Zahl wird, so hat das Product \(a_0^{n-1}\xi\) als Coefficienten lauter \emph{ganze} algebraische Zahlen und \emph{sind} daher auch \emph{in jeder einzelnen Form \(a_0^{n-1}\varphi_j\) die bezüglichen \(n\) Coefficienten \(a_0^{n-1}\rho_k(k=1,2,\ldots n)\) stets lauter von Null verschiedene ganze algebraische Zahlen, also deren Normen im Körper von \(\alpha\) stets dem Betrage nach \(\geqq 1\)}. Wegen der Eigenschaft 1° der Substitutionen \(S_j\) liegt dabei jeder Betrag
\[\frac{|\rho_k^{(h)}|}{r_j}\quad (h=1,\ldots,n-l;k=1,2,\ldots,n)\]
nicht über einer gewissen von \(j\) unabhängigen Grenze. Verwenden wir nun die hierdurch gegebenen Ungleichungen für alle Indices \(h=1,\ldots n-l\) mit Ausnahme eines beliebigen Index \(g\) dieser Reihe und berücksichtigen wir ausserdem die Eigenschaft 3° für \(S_j\) und, falls \(l=2\) ist, noch die Beziehung \(|\rho_k|=|\rho_k^0|\), so gewinnen wir aus der Ungleichung
\[|Nm\,a_0^{n-1}\rho_k|\geqq 1\]
eine gewisse, von \(r_j\) unabhängige, \emph{positive untere} Grenze für den einen darin übrig bleibenden Factor \(\frac{|\rho_k^{(g)}|}{r_j}\). \emph{Danach befinden sich nun alle Beträge \(\frac{|\rho_k^{(g)}|}{r_j}\) in Bezug auf die Form \(\varphi_j\) zwischen zwei bestimmten endlichen positiven, von \(r_j\) unabhängigen Grenzen}, und werden infolgedessen weiter auch \emph{die Quotienten aus irgend zwei der je \(n-l\) conjugirten Werthe}
\[\rho_k',\rho_k'',\ldots\rho_k^{(n-l)}\quad (k=1,2,\ldots n)\]
bei sämmtlichen Formen \(\varphi_j\) stets absolut genommen zwischen zwei, unabhängig von den Werthen \(r_j\) feststehenden positiven endlichen Grenzen liegen. Beachten wir nun die Relationen \(\varphi_{j+fp}=\vartheta^f\varphi_j\) für \(f=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\), so zeigt sich schliesslich, dass auch die Beträge der Quotienten aus irgend zwei der je \(n-l\) Grössen
\[\vartheta'^f,\vartheta''^f,\ldots(\vartheta^{(n-l)})^f\] \NFolio{MK17}{338}zwischen gewissen zwei festen positiven endlichen Grenzen liegen müssen, \emph{und zwar gelten diese Grenzen für alle Werthe \(f=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) auf einmal}. Danach kann die Einheit \(\vartheta\) nicht anders beschaffen sein, als dass für sie die Gleichungen
\[|\vartheta'|=|\vartheta''|=\ldots=|\vartheta^{(n-l)}|\]
statthaben. Bezeichnen wir den gemeinsamen Werth dieser letzten Beträge mit \(\eta\) und setzen \(|\vartheta|=\varepsilon\), womit im Falle \(l=2\) noch \(|\vartheta^0|\) zusammenfällt, so geht die Gleichung \(Nm\,\vartheta=1\) in \(\varepsilon^l\eta^{n-l}=1\) über, und wegen \(\varepsilon<1\) folgt \(\eta>1\). Wir gelangen auf diese Weise zu dem Satze:

\emph{Damit eine algebraische Zahl \(n^{\text{ten}}\) Grades \(\alpha\) eine periodische Substitutionenkette besitze, muss es im Körper von \(\alpha\) eine Einheit \(\vartheta\) von einem Betrage \(<1\) geben, für welche die conjugirten Zahlen in den conjugirten Körpern (abgesehen von der Zahl \(\vartheta^0\) in dem Körper der conjugirt imaginären Zahl \(\alpha^0\), falls \(\alpha\) complex ist) sämmtlich unter einander gleichen Betrag haben.}

6. \emph{Die hier gefundene Bedingung ist zugleich hinreichend für das Vorhandensein einer periodischen Substitutionenkette zur Zahl \(\alpha\).} Denn nehmen wir an, es existire im Körper von \(\alpha\) eine Einheit \(\vartheta_0\) von dem fraglichen Charakter. Es bedeute dann \(P_0\) diejenige lineare Substitution, durch welche die \(n\) Formen \(\xi\), \((\xi^0)\), \(\ldots\) \(\xi^{(n-l)}\) in die Formen \(\vartheta_0\xi\), \((\vartheta_0^0\xi^0)\), \(\ldots\) \(\vartheta_0^{(n-l)}\xi^{(n-l)}\) übergehen; diese Substitution hat lauter \emph{rationale} Coefficienten und eine \emph{Determinante} \(=\pm 1\). Durch \(P_0^f\), wenn \(f\) eine der Zahlen 1, 2, 3, \(\ldots\) bedeutet, gehen dann \(\xi\), \(\ldots\) \(\xi^{(n-l)}\) in \(\vartheta_0^f\xi\), \(\ldots\) \((\vartheta_0^{(n-l)})^f\xi^{(n-l)}\) über. Da diese Potenzen \(\vartheta_0^f\) lauter \emph{ganze} algebraische Zahlen sind, werden, wie leicht zu sehen ist, in allen jenen Substitutionen \(P_0^f\) die Coefficienten solche ganze\Sic{41} rationale Zahlen sein, dass ihre Nenner nicht über eine gewisse, durch die Grösse \(\alpha\) bestimmte, aber von den Exponenten \(f\) unabhängige Zahl hinausgehen, während zugleich ihre Determinanten durchweg \(=\pm 1\) sind. Wir werden infolgedessen unter jenen unendlich vielen Substitutionen \(P_0^f\) gewiss irgend zwei solche, \(P_0^c\) und \(P_0^d\) \((d>c)\), finden können, dass \(P_0^d(P_0^c)^{-1}=P\) eine Substitution mit \emph{ganzzahligen} Coefficienten wird. Setzen wir dann \(\vartheta_0^{d-c}=\vartheta\), \(|\vartheta|^{-\frac{l}{n-l}}=\eta\), so haben wir in der Reihe
\[S_1=E,\quad S_2=P,\quad S_3=P^2,\quad \ldots\] \NFolio{MK17}{339}eine periodische Substitutionenkette für die Zahl \(\alpha\) mit den in 1. und 2. angegebenen Eigenschaften, wenn wir noch für die zugeordneten Grössen \(r_j\) die Festsetzung \(r_j=\eta^{j-1}(j=1,\penalty300 2,\penalty300 3,\penalty300 \ldots)\) treffen.

\Head{\SecKey{14-s2}\HeadMark{14-h630}{§ 2. Einheiten von besonderem Charakter}§ 2. Einheiten von besonderem Charakter.}
7. Wir wollen jetzt die Forderung der Existenz der besonderen Einheit \(\vartheta\) im Körper von \(\alpha\) weiter verfolgen. Die ganze Function \(n^{\text{ten}}\) Grades in \(t\):
\[F(t)=(t-\vartheta)\ldots(t-\vartheta^{(n-l)})\]
hat \emph{rationale ganze} Coefficienten; unter ihren Wurzeln haben \(l\) den Betrag \(\varepsilon<1\) und \(n-l\) den Betrag \(\eta>1\). Jeder im Bereiche der rationalen Zahlen irreducible Factor dieser Function \(F(t)\) verschwindet für wenigstens eine der Zahlen \(\vartheta\), \(\ldots\) \(\vartheta^{(n-l)}\) und muss daher, wegen der Irreducibilität der Gleichung mit den Wurzeln \(\alpha\), \(\ldots\) \(\alpha^{(n-l)}\), jedesmal für alle diese Zahlen \(\vartheta\), \(\ldots\) \(\vartheta^{(n-l)}\) verschwinden; infolgedessen ist \(F(t)\) nothwendig eine Potenz einer einzigen irreducibeln Function. Wegen der Beträge der Wurzeln sind nun offenbar nur diese beiden Fälle möglich: \emph{Entweder} ist \(F(t)\) selbst irreducibel und bestimmt alsdann \(\vartheta\) bereits den Körper von \(\alpha\), \emph{oder} es ist \(\alpha\) complex, \(l=2\), aber \(\vartheta=\vartheta^0\) reell und \(F(t)\) das Quadrat einer irreducibeln Function; in letzterem Falle bestimmt \(\vartheta\) einen reellen Unterkörper vom \(\frac{n^{\text{ten}}}{2}\) Grade des complexen Körpers von \(\alpha\). Wir bemerken noch, dass jede Potenz \(\vartheta^2\), \(\vartheta^3\), \(\ldots\) denselben Bedingungen genügt, wie sie hier für \(\vartheta\) vorausgesetzt werden.

8. Nach einem Satze von \Name{Dirichlet} giebt es in dem Körper der Zahl \(\alpha\), wenn nur \(n>l\) ist, gewiss eine solche Einheit, deren Betrag \(<1\) ist. Daraus ersehen wir bereits, dass im Körper von \(\alpha\) eine Einheit \(\vartheta\) der hier verlangten Art sich gewiss in folgenden Fällen vorfindet:

1° \emph{wenn \(\alpha\) reell und \(n=2\) ist}, 2° \emph{wenn \(\alpha\) reell ist, \(n=3\) und der Körper von \(\alpha\) zwei complexe conjugirte Körper besitzt,}

3° \emph{wenn \(\alpha\) complex und \(n=3\) ist}, 4° \emph{wenn \(\alpha\) complex ist, \(n=4\) und der Körper von \(\alpha\) lauter complexe conjugirte Körper besitzt.}

Denn in diesen Fällen besteht die Reihe \(\vartheta'\), \(\ldots\) \(\vartheta^{(n-l)}\) entweder in einer einzigen reellen Zahl oder zwei conjugirt imaginären, im Speciellen auch \NFolio{MK17}{340}zwei gleichen reellen Zahlen. Weiter haben wir im Körper von \(\alpha\) eine Einheit \(\vartheta\) der verlangten Art jedenfalls auch in folgenden Fällen:

5° \emph{wenn \(\alpha\) complex ist, \(n=4\) und der Körper von \(\alpha\) einen reellen Unterkörper zweiten Grades hat}, 6° \emph{wenn \(\alpha\) complex ist, \(n=6\) und der Körper von \(\alpha\) einen reellen Unterkörper dritten Grades besitzt, dessen zwei conjugirte Körper complex sind.}

Denn in diesen Fällen können wir für \(\vartheta\) eine reelle Einheit von einem Betrage \(<1\) in dem betreffenden Unterkörper von \(\alpha\) wählen, alsdann ist \(\vartheta^0=\vartheta\) und die Reihe \(\vartheta'\), \(\ldots\) \(\vartheta^{(n-l)}\) besteht aus zwei gleichen reellen bez. zwei gleichen Paaren conjugirt imaginärer Zahlen. Wir können jetzt den Satz beweisen:

\emph{Die hier aufgezählten sechs Fälle sind die einzigen, in denen der Körper von \(\alpha\) eine Einheit \(\vartheta\) der fraglichen Art aufweist, also die einzigen Fälle, in denen die Zahl \(\alpha\) periodische Substitutionenketten besitzt.}

9. Wir discutiren zuerst den Fall \emph{einer reellen Zahl \(\alpha\)}; hier ist \(l=1\), \(\vartheta=\pm\varepsilon\), \(\varepsilon\eta^{n-1}=1\). Wir haben folgende Möglichkeiten in's Auge zu fassen:

1) Unter den Zahlen \(\alpha'\), \(\ldots\) \(\alpha^{(n-1)}\) finden sich \emph{wenigstens zwei reelle}, etwa \(\alpha^{(h)}\) und \(\alpha^{(k)}\). Dann sind auch \(\vartheta^{(h)}\) und \(\vartheta^{(k)}\) reell, und da diese Zahlen nicht einander gleich sein können, aber denselben Betrag haben, müsste \(\vartheta^{(h)}=-\vartheta^{(k)}\) und daher \((\vartheta^{(h)})^2=(\vartheta^{(k)})^2\) sein. Aber die Zahl \(\vartheta^2=\varepsilon^2\) ist von ihren \(n-1\) conjugirten Zahlen verschieden, sie genügt daher ebenfalls einer irreducibeln Gleichung \(n^{\text{ten}}\) Grades, und müssten daher ihre \(n-1\) conjugirten Zahlen auch unter einander durchweg verschieden sein. Danach ist dieser Fall unmöglich.

2) Unter der\Sic{42} Zahlen \(\alpha'\), \(\ldots\) \(\alpha^{(n-1)}\) kommt \emph{nur eine reelle} Zahl, \(\alpha^{(g)}\), vor. Für \(n=2\) liegt dann der oben unter 1° aufgeführte Fall vor. Ist \(n>2\), so haben wir unter jenen Zahlen weiter wenigstens ein Paar conjugirt imaginärer Zahlen, etwa \(\alpha^{(h)}\) und \(\alpha^{(k)}\). Die Zahl \(\vartheta^2=\varepsilon^2\) genügt einer irreducibeln Gleichung \(n^{\text{ten}}\) Grades; unter den Wurzeln dieser Gleichung ist weiter eine \(=(\vartheta^{(g)})^2=\eta^2\) und sind die \(n-2\) übrigen dem Betrage nach \(=\eta^2\). Nun können wir eine Gleichung mit rationalen Coefficienten vom Grade \(\frac{n(n-1)}{2}\) angeben, welche die Producte aus je zwei verschiedenen der \(n\) \NFolio{MK17}{341}Grössen \(\vartheta\), \(\vartheta'\), \(\ldots\) \(\vartheta^{(n-1)}\) zu Wurzeln hat. Diese Gleichung besitzt \(n-1\) Wurzeln vom Betrage \(\varepsilon\eta\), die übrigen Wurzeln von\Sic{43} Betrage \(\eta^2\), darunter insbesondere die Wurzel \(\vartheta^{(h)}\vartheta^{(k)}=\eta^2\), sie müsste also auch alle anderen Wurzeln jener irreducibeln Gleichung \(n^{\text{ten}}\) Grades für \(\eta^2\) besitzen; sie hätte aber, da \(\varepsilon<1<\eta\) ist, gewiss nicht die Wurzel \(\varepsilon^2\). Danach ist dieser Fall für \(n>2\) unmöglich.

3) Die Zahlen \(\alpha'\), \(\ldots\) \(\alpha^{(n-1)}\) sind \emph{sämmtlich complex}, sie zerfallen dann in \(\frac{n-1}{2}\) Paare conjugirt imaginärer Grössen. Für \(n=3\) liegt der oben unter 2° aufgeführte Fall vor. Jetzt sei \(n>3\). Wir bilden die Gleichung \(\frac{n(n-1)^{\text{ten}}}{2}\) Grades mit rationalen Coefficienten, welche als Wurzeln die Producte aus je zwei der \(n\) Grössen \(\vartheta^{-n+1}\), \(\vartheta'^{-n+1}\), \(\ldots\) \((\vartheta^{(n-1)})^{-n+1}\) hat. Diese Gleichung besitzt \(n-1\) Wurzeln vom Betrage \((\varepsilon\eta)^{-n+1}=\eta^{(n-1)(n-2)}\) und im Übrigen lauter Wurzeln vom Betrage \(\eta^{-2(n-1)}=\varepsilon^2\), darunter \(\frac{n-1}{2}\) Wurzeln \(=\varepsilon^2=\vartheta^2\); sie müsste daher auch alle die Grössen \(\vartheta'^2\), \(\ldots\) \((\vartheta^{n-1)}\Sic{44})^2\) vom Betrage \(\eta^2\) zu Wurzeln besitzen, es müsste also \(\eta^2=\eta^{(n-1)(n-2)}\), d. h. \(n=3\) sein. Für \(n>3\) ist danach dieser Fall unmöglich.

10. Wir behandeln jetzt weiter den \emph{Fall einer complexen Zahl \(\alpha\)}; hier ist \(l=2\), \(\varepsilon^2\eta^{n-2}=1\).

\emph{Machen wir zunächst die Annahme, dass \(\vartheta=\vartheta^0\), also reell ist.} Die Grösse \(\vartheta\) ist dann Wurzel einer irreducibeln Gleichung \(\frac{n^{\text{ten}}}{2}\) Grades. Der Körper von \(\alpha\) besitzt also einen reellen Unterkörper von\Sic{45} Grade \(\frac{n}{2}\), und in diesem soll \(\vartheta\) eine Einheit von einem Betrage \(<1\) sein, für welche die conjugirten Zahlen in den conjugirten Körpern sämmtlich unter einander gleiche Beträge haben. Wir können daher die in 9. gemachten Ausführungen verwenden, und es muss entweder \(\frac{n}{2}=2\) sein oder aber \(\frac{n}{2}=3\) und dabei der Körper von \(\vartheta\) zwei complexe conjugirte Körper aufweisen. Wir kommen damit auf die oben unter 5° und 6° aufgezählten Umstände für den Körper von \(\alpha\).

\emph{Wir nehmen jetzt andererseits an, dass \(\vartheta\neq\vartheta^0\) sei.} Alsdann genügt \(\vartheta\) einer irreducibeln Gleichung \(n^{\text{ten}}\) Grades und bestimmt bereits völlig den Körper von \(\alpha\). Wir unterscheiden wieder drei Fälle:

\NFolio{MK17}{342}1) Unter den Zahlen \(\alpha'\), \(\ldots\) \(\alpha^{(n-2)}\) sind \emph{wenigstens zwei reelle} vorhanden, \(\alpha^{(h)}\) und \(\alpha^{(k)}\). Dann sind auch \(\vartheta^{(h)}\) und \(\vartheta^{(k)}\) reell, und da sie gleichen Betrag haben, aber verschieden sind, kann nur \(\vartheta^{(h)}=-\vartheta^{(k)}\) sein. Alsdann ist \((\vartheta^{(h)})^2=(\vartheta^{(k)})^2\). Die rationale Gleichung \(n^{\text{ten}}\) Grades mit den Wurzeln \(\vartheta^2\), \(\ldots\) \((\vartheta^{(n-2)})^2\) hat daher lauter Doppelwurzeln und muss infolgedessen \(\vartheta^2=(\vartheta^0)^2\) sein. Die Potenz \(\vartheta^2\) bestimmt somit einen reellen Unterkörper \(\frac{n^{\text{ten}}}{2}\) Grades für den Körper von \(\alpha\), und da überdies \((\vartheta^{(h)})^2\) reell ist, kann nach dem vorhin Bemerkten hier nur der unter 5° aufgeführte Fall mit \(n=4\) vorliegen.

2) Unter den Zahlen \(\alpha'\), \(\ldots\) \(\alpha^{(n-2)}\) ist \emph{nur eine reelle} Zahl, \(\alpha^{(g)}\), vorhanden. Für \(n=3\) liegt der unter 3° genannte Fall vor. Ist \(n>3\), so haben wir unter jenen Zahlen noch \(\frac{n-3}{2}\) Paare conjugirt imaginärer Grössen. Es ist \(\vartheta^{(g)}=\pm\eta\); da \(-\vartheta^{(g)}\) hier nicht derselben Gleichung mit rationalen Coefficienten wie \(\vartheta^{(g)}\) genügt, muss nothwendig auch \(\vartheta^0\neq-\vartheta\), also \((\vartheta^0)^2\neq\vartheta^2\) und daher \(\vartheta^2,\neq\varepsilon^2(\vartheta^0)^2\Sic{46}\neq\varepsilon^2\) sein. Danach ist die rationale Gleichung \(n^{\text{ten}}\) Grades mit den Wurzeln \(\vartheta^2\), \(\ldots\) \((\vartheta^{(n-2)})^2\) irreducibel und unter den Wurzeln dieser Gleichung sind zwei nicht reelle Wurzeln vom Betrage \(\varepsilon^2\) und ist ferner eine Wurzel \(=\eta^2\) vorhanden. Bilden wir nun die rationale Gleichung \(\frac{n(n-1)^{\text{ten}}}{2}\) Grades, welche die Producte aus je zwei der \(n\) Grössen \(\vartheta\), \(\ldots\) \(\vartheta^{(n-2)}\) zu Wurzeln hat, so besitzt diese Gleichung eine Wurzel \(=\varepsilon^2\), sodann \(2(n-2)\) Wurzeln vom Betrage \(\varepsilon\eta\), die übrigen Wurzeln vom Betrage \(\eta^2\) und darunter \(\frac{n-3}{2}\) Wurzeln \(=\eta^2\). Wegen der letzteren Wurzeln müsste sie aber alle Wurzeln jener irreducibeln Gleichung für \(\eta^2\) besitzen. Danach ist dieser Fall für \(n>3\) unmöglich.

3) Die Zahlen \(\alpha'\), \(\ldots\) \(\alpha^{(n-2)}\) sind \emph{sämmtlich complex}, zerfallen also in \(\frac{n-2}{2}\) Paare conjugirt imaginärer Grössen; \(n\) ist hier gerade. Für \(n=4\) liegt der oben unter 4° aufgeführte Fall vor. Jetzt sei \(n\geqq 6\). Bilden wir die Gleichung \(\frac{n(n-1)^{\text{ten}}}{2}\) Grades, welche die Producte aus je zwei der \(n\) Grössen \(\vartheta\), \(\ldots\) \(\vartheta^{(n-2)}\) zu Wurzeln hat, so besitzt diese Gleichung mit rationalen Coefficienten eine Wurzel \(=\varepsilon^2\), sodann \(2(n-2)\) Wurzeln vom Betrage \(\varepsilon\eta\), die übrigen Wurzeln vom Betrage \(\eta^2\), darunter \(\frac{n-2}{2}\) gleich \(\eta^2\). Bilden \NFolio{MK17}{343}wir andererseits die Gleichung \(\frac{n(n-1)^{\text{ten}}}{2}\) Grades, deren Wurzeln die \(-\frac{n-2^{\text{ten}}}{2}\) Potenzen der Wurzeln dieser letzten Gleichung sind, so hat diese neue Gleichung mit rationalen Coefficienten eine Wurzel \(=\varepsilon^{-(n-2)}=\eta^{\frac{(n-2)^2}{2}}\), sodann \(2(n-2)\) Wurzeln vom Betrage \((\varepsilon\eta)^{\frac{-(n-2)}{2}}=\eta^{\frac{(n-2)(n-4)}{4}}\), die übrigen Wurzeln vom Betrage \(\eta^{-(n-2)}=\varepsilon^2\), darunter \(\frac{n-2}{2}\) gleich \(\varepsilon^2\). Diese zweite Gleichung besitzt nun keine Wurzel vom Betrage \(\varepsilon\eta\), und wenn wir uns zuerst \(n>6\) denken, auch keine Wurzel vom Betrage \(\eta^2\). Im Falle \(n>6\) könnte daher der gemeinsame Factor der beiden eben gebildeten Gleichungen nur die eine Wurzel \(\varepsilon^2\) besitzen, es müsste dann also \(\varepsilon^2=\vartheta\vartheta^0\) rational sein; nun wäre aber \(\varepsilon^2\) ebenso wie \(\vartheta\) eine Einheit, eine algebraische Zahl von der Norm \(\pm 1\), es müsste daher nothwendig \(\varepsilon^2=1\) sein, was gegen die Voraussetzung \(\varepsilon<1\) wäre. Also ist die Annahme \(n>6\) hier unzulässig.

\emph{Im Falle \(n=6\)} endlich hat die zuerst erwähnte Gleichung eine Wurzel \(=\varepsilon^2\), 8 Wurzeln vom Betrage \(\varepsilon\eta\), 6 vom Betrage \(\eta^2\), die an zweiter Stelle gebildete Gleichung eine Wurzel \(=\eta^8\), 8 Wurzeln vom Betrage \(\eta^2\), 6 vom Betrage \(\varepsilon^2\), darunter 2 gleich \(\varepsilon^2\). Die im Bereiche der rationalen Zahlen irreducible Gleichung mit \(\varepsilon^2\) als Wurzel kann danach, da sie in diesen beiden Gleichungen als Factor eingeht, ausser \(\varepsilon^2\) nur Wurzeln vom Betrage \(\eta^2\) enthalten, und sie wird wegen \(\varepsilon^2\eta^4=1\) und da \(\varepsilon^2=\vartheta\vartheta^0\) jedenfalls eine Einheit vorstellt, im ganzen zwei solcher Wurzeln enthalten; diese zwei Wurzeln können dann einander weder gleich noch entgegengesetzt, also auch nicht reell \(=\pm\eta^2\) sein, sie müssen complex und zu einander conjugirt imaginär sein. Nehmen wir an, dass hier \(\vartheta'\) mit \(\vartheta''\) und \(\vartheta'''\) mit \(\vartheta^{(4)}\) conjugirt imaginär sind, so können wir annehmen, indem wir noch die Bezeichnungen von \(\vartheta'''\) und \(\vartheta^{(4)}\) vertauschen dürfen, die Wurzeln jener Gleichung für \(\varepsilon^2\) seien \(\vartheta\vartheta^0\), \(\vartheta'\vartheta'''\), \(\vartheta''\vartheta^{(4)}\).

Die Grösse \(\varepsilon^2\) bestimmt danach einen cubischen Körper, dessen zwei conjugirte Körper complex sind. Denken wir uns jetzt die im Bereiche der rationalen Zahlen irreducible ganze Function \(F(t)\), welche für \(t=\vartheta\) verschwindet, im Körper von \(\varepsilon^2\) in irreducible Factoren zerlegt, und es sei \(G(t)\) derjenige Factor darunter, welcher die Wurzel \(t=\vartheta\) erhält. Da \(\varepsilon^2\) reell ist, bekommt \(G(t)\) ebenfalls lauter reelle Coefficienten und wird daher mit der Wurzel \(\vartheta\) auch die conjugirt imaginäre Grösse \(\vartheta^0=\frac{\varepsilon^2}{\vartheta}\) als Wurzel \NFolio{MK17}{344}besitzen, sodass auch \(G\left(\frac{\varepsilon^2}{\vartheta}\right)=0\) ist. Alsdann muss die Gleichung \(G\left(\frac{\varepsilon^2}{t}\right)=0\) überhaupt für jede Wurzel der im Körper von \(\varepsilon^2\) irreducibeln Gleichung \(G(t)=0\) bestehen. Die Grössen \(\frac{\varepsilon^2}{\vartheta'}\), \(\frac{\varepsilon^2}{\vartheta''}\), \(\frac{\varepsilon^2}{\vartheta'''}\), \(\frac{\varepsilon^2}{\vartheta^{(4)}}\) aber besitzen sämmtlich den Betrag \(\frac{\varepsilon^2}{\eta}\neq\eta\) und \(\neq\varepsilon\) und sind daher nicht Wurzeln von \(F(t)=0\), also auch nicht Wurzeln von \(G(t)=0\), daher kann \(G(t)\) auch keine der Grössen \(\vartheta'\), \(\vartheta''\), \(\vartheta'''\), \(\vartheta^{(4)}\) als Wurzel haben; somit können wir einfach \(G(t)=(t-\vartheta)(t-\vartheta^0)\) schreiben. Danach ist \(\vartheta\) Wurzel einer quadratischen Gleichung im Körper von \(\varepsilon^2\) und besitzt der Körper sechsten Grades von \(\vartheta\), d. i. der Körper von \(\alpha\), in dem Körper von \(\varepsilon^2\) einen reellen Unterkörper dritten Grades, dessen zwei conjugirte Körper complex sind. Wir kommen also auf den oben unter 6° aufgezählten Fall.

Wir können die Bildungsweise des Körpers von \(\alpha\) unter den hier angenommenen Umständen noch genauer festlegen. Die zu \(G(t)\) conjugirten Functionen in den Körpern von \(\vartheta'\vartheta'''\) und \(\vartheta''\vartheta^{(4)}\) werden \((t-\vartheta')(t-\vartheta''')\) und \((t-\vartheta'')(t-\vartheta^{(4)})\) sein. Da \(|\vartheta'|=|\vartheta'''|\) ist, wird \(\frac{\vartheta'-\vartheta'''}{\vartheta'+\vartheta'''}\) rein imaginär, also \(\left(\frac{\vartheta'-\vartheta'''}{\vartheta'+\vartheta'''}\right)^2\) eine negative reelle Grösse sein. Diese Grösse liegt wie \(\vartheta'+\vartheta'''\) und \(\vartheta'\vartheta'''\) in dem Körper von \(\vartheta'\vartheta'''\); da sie nun reell ist, wird sie identisch mit ihrer conjugirten Grösse in dem conjugirt imaginären Körper von \(\vartheta''\vartheta^{(4)}\) und muss daher rational sein und daher gleichzeitig auch gleich der conjugirten Grösse \(\left(\frac{\vartheta-\vartheta^0}{\vartheta+\vartheta^0}\right)^2\) im Körper von \(\vartheta\vartheta^0\). Danach ist \(\frac{\vartheta}{\vartheta^0}\) entweder \(=\frac{\vartheta'}{\vartheta'''}\) oder \(=\frac{\vartheta'''}{\vartheta'}\). Da wir die Bezeichnung der Paare \(\vartheta'\), \(\vartheta''\) und \(\vartheta'''\), \(\vartheta^{(4)}\) vertauschen dürfen, können wir annehmen, es sei \(\frac{\vartheta}{\vartheta^0}=\frac{\vartheta'}{\vartheta'''}\); letzterer Werth ist weiter \(=\frac{\vartheta^{(4)}}{\vartheta''}\). Setzen wir \(\frac{\vartheta}{\vartheta^0}=\delta\), so ist \(\delta=\frac{\vartheta^2}{\vartheta\vartheta^0}\) und sind die conjugirten Zahlen dazu \(\frac{\vartheta'^2}{\vartheta'\vartheta'''}=\delta\), \(\frac{(\vartheta^{(4)})^2}{\vartheta''\vartheta^{(4)}}=\delta\) und die drei hierzu reciproken Werthe \(=\frac{1}{\delta}\). Dabei hat \(\delta\) den Betrag 1 und ist wie \(\vartheta\) eine Einheit; danach ist entweder \(\delta=-1\), oder es ist \(\delta\) eine solche Einheitswurzel, die einen Körper zweiten Grades bestimmt. Im ersteren Falle ist \(\vartheta^0=-\vartheta\), \(\vartheta=\pm i\varepsilon\), \(\vartheta^2=(\vartheta^0)^2\). Im zweiten Falle kämen für \(\delta\) zunächst \NFolio{MK17}{345}die dritten, vierten, sechsten Einheitswurzeln in Betracht. Nun folgt \(\vartheta=\delta^{\frac{1}{2}}\varepsilon\), \(\vartheta^0=\frac{1}{\delta^{\frac{1}{2}}}\varepsilon\) und weiter unter Verwendung von \(\varepsilon\eta^2=\varepsilon\vartheta'\vartheta''=1\) die Beziehung
\[Nm(\vartheta+\vartheta^0)=(\vartheta+\vartheta^0)(\vartheta'+\vartheta''')(\vartheta''+\vartheta^{(4)})=\frac{\delta+1}{\delta^{\frac{1}{2}}}\left(1+\frac{1}{\delta}\right)(1+\delta).\]
Danach muss noch \(\frac{\delta+1}{\delta^{\frac{1}{2}}}\) rational sein, und solches trifft nur zu, wenn \(\delta\) eine \emph{dritte} Einheitswurzel vorstellt, \(\delta^3=1\) ist. Dann folgt endlich \(\vartheta=\pm\frac{\varepsilon}{\delta}\), \(\vartheta^0=\pm\delta\varepsilon\), \(\vartheta^3=(\vartheta^0)^3\) und \(\vartheta+\vartheta^0=\mp\varepsilon\), sodass der Körper von \(\varepsilon^2\) auch die Grösse \(\varepsilon\) selbst enthält, und der Körper von \(\alpha\) aus dem Körper dritten Grades von \(\varepsilon\) und dem Körper zweiten Grades von \(\delta=\frac{-1\pm\sqrt{-3}}{2}\) zusammengesetzt ist.

\Head{\SecKey{14-s3}\HeadMark{14-h652}{§ 3. Die complexen cubischen Irrationalzahlen}§ 3. Die complexen cubischen Irrationalzahlen.}
11. \emph{In den Fällen, wo für die algebraische Zahl \(\alpha\) periodische Substitutionenketten möglich sind, entsteht nun die Aufgabe, eine solche Kette für \(\alpha\) bereits herzustellen, wenn allein \(\alpha\) seinem Werthe nach gegeben ist, die conjugirten algebraischen Zahlen von \(\alpha\) indess noch unbekannt sind.} Bei den reellen algebraischen Zahlen zweiten Grades wird gerade durch die periodische Entwickelung in einen gewöhnlichen Kettenbruch das hier Verlangte geleistet. Wir wollen nun zeigen, dass auch noch in einem anderen Falle, nämlich, wenn es sich um \emph{eine complexe Grösse \(\alpha\)} handelt, \emph{welche Wurzel einer irreducibeln Gleichung dritten Grades sein soll}, der hier gestellten Forderung entsprochen werden kann, und \emph{wir kommen dadurch zu einem völlig analogen Kriterium für die complexen algebraischen Zahlen dritten Grades, wie es durch} \Name{Lagrange} \emph{für die reellen algebraischen Zahlen zweiten Grades in der Periodicität der Kettenbruchentwickelung nachgewiesen worden ist.}

Es sei jetzt \(\alpha\) eine complexe Grösse, welche einer im Bereiche der rationalen Zahlen irreducibeln Gleichung dritten Grades genügt, so ist mit \(\alpha\) ohne Weiteres auch die conjugirt imaginäre Grösse \(\alpha^0\) gegeben; dagegen \NFolio{MK17}{346}haben wir uns der Kenntniss der dritten reellen Wurzel \(\alpha'\) jener Gleichung vorläufig zu entschlagen. Wir setzen
\[\xi=x_1+\alpha x_2+\alpha^2x_3.\]
Zu jeder ganzen rationalen Zahl \(r\geqq 1\) bestimmen wir eine Substitution \(S\):
\[x_h=s_h^{(1)}y_1+s_h^{(2)}y_2+s_h^{(3)}y_3\quad (h=1,2,3),\]
wobei jeder der Coefficienten \(s_h^{(k)}\) aus den Zahlen 0, \(\pm 1\), \(\pm 2\), \(\ldots\) \(\pm r\) entnommen und die Determinante \(\neq 0\) sein soll, derart, dass dabei in der Form
\[\varphi=\rho_1y_1+\rho_2y_2+\rho_3y_3,\]
in welche \(\xi\) durch \(S\) übergeht, zunächst \(|\rho_1|\) möglichst klein, nächstdem \(|\rho_2|\) möglichst klein, endlich \(|\rho_3|\) möglichst klein ausfällt. Bei den einzelnen Systemen \(s_1^{(k)}\), \(s_2^{(k)}\), \(s_3^{(k)}\) haben wir immer die Wahl unter Paaren entgegengesetzter Systeme \(x_1\), \(x_2\), \(x_3\) und \(-x_1\), \(-x_2\), \(-x_3\), und wir wollen die zusätzliche Annahme machen, dass in jeder Verticalreihe \(s_1^{(k)}\), \(s_2^{(k)}\), \(s_3^{(k)}\) von \(S\) die letzte von Null verschiedene Zahl stets \(>0\) ist. \emph{Alsdann ist die betreffende Substitution \(S\) durch die Zahl \(r\) vollkommen eindeutig bestimmt.} Wir können nämlich niemals für zwei Systeme \(x_1\), \(x_2\), \(x_3\), die \(\neq 0,0,0\), von einander verschieden und auch nicht einander entgegengesetzt sind, \(\xi=\rho\), \(\xi=\sigma\) und dabei \(|\rho|=|\sigma|\) finden. Denn alsdann wäre \(\frac{\rho\rho^0}{\sigma\sigma^0}=1\) und würde die Betrachtung der Norm von \(\frac{\rho}{\sigma}\) in Bezug auf den Körper von \(\alpha\) dazu führen, dass die zu \(\frac{\rho}{\sigma}\) conjugirte Zahl im Körper von \(\alpha'\) rational wäre. Dann aber wäre auch \(\frac{\rho}{\sigma}\) selbst rational, also nothwendig \(=\pm 1\), und müssten die vorausgesetzten zwei Systeme \(x_1\), \(x_2\), \(x_3\) eben entweder gleich oder entgegengesetzt sein. Die in dieser Weise durch \(r\) völlig bestimmte Substitution \(S\) entspricht, wie bereits in 1. erwähnt wurde, den dort aufgezählten Umständen; wir wollen von dieser Substitution \(S\) sagen, sie \emph{gehöre} zur Zahl \(r\).

Wir setzen jetzt \(r_1=1\) und ermitteln die zu \(r_1\) gehörende Substitution \(S_1\), diese Substitution kann auch noch zu \(r=2,3,\ldots\) gehören, es sei \(r_2-1\) die grösste ganze Zahl, zu der sie gehört; sodann sei \(S_2\) die zu \NFolio{MK17}{347}\(r_2\) gehörende Substitution, \(r_3-1\) die grösste ganze Zahl, zu der \(S_2\) gehört; \(S_3\) die zu \(r_3\) gehörende Substitution u. s. f. Alsdann gilt der folgende Satz:

\emph{Die in dieser Art hergestellte Substitutionenkette \(S_1\), \(S_2\), \(S_3\), \(\ldots\) für die complexe cubische Irrationalzahl \(\alpha\) ist stets periodisch.}

12. In der That, im Körper von \(\alpha\) können wir stets eine Einheit \(\vartheta_0\) angeben, deren Betrag \(<1\) ist, und noch so, dass \(\vartheta_0'>0\) ist; alsdann können wir, wie aus den Betrachtungen in 6. hervorgeht, eine solche Potenz dieser Einheit \(\vartheta_0^f=\vartheta\) \((f>0)\) ermitteln, dass die lineare Substitution \(P\), durch welche die Formen \(\xi\), \(\xi^0\), \(\xi'\) in \(\vartheta\xi\), \(\vartheta^0\xi^0\), \(\vartheta'\xi'\) übergehen, lauter \emph{ganzzahlige} Coefficienten hat; dabei ist \(\vartheta\vartheta^0\vartheta'>0\) und die Determinante von \(P\) gleich 1.

Wir schreiben nun die Auflösung von
\[\xi=x_1+\alpha x_2+\alpha^2x_3,\quad \xi^0=x_1+\alpha^0x_2+(\alpha^0)^2x_3,\quad \xi'=x_1+\alpha'x_2+\alpha'^2x_3\]
in der Form
\[x_h=\beta_h\xi+\beta_h^0\xi^0+\beta_h'\xi'\quad (h=1,2,3);\]
dabei sind \(\beta_h\), \(\beta_h^0\), \(\beta_h'\) jedesmal conjugirte Zahlen in den Körpern von \(\alpha\), \(\alpha^0\), \(\alpha'\).

Es sei jetzt \(S\):
\[x_h=s_h^{(1)}y_1+s_h^{(2)}y_2+s_h^{(3)}y_3\quad (h=1,2,3)\]
eine Substitution der oben gebildeten Kette und \(r\) die niedrigste Zahl, zu der diese Substitution \(S\) gehört, also \(r\) der grösste Werth unter den Beträgen der 9 Coefficienten \(s_h^{(k)}\), und es gehe \(\xi\) durch \(S\) in
\[\varphi=\rho_1y_1+\rho_2y_2+\rho_3y_3\]
über, so folgt
\[s_h^{(1)}y_1+s_h^{(2)}y_2+s_h^{(3)}y_3=\beta_h\varphi+\beta_h^0\varphi^0+\beta_h'\varphi'\]
und daraus
\[s_h^{(k)}=\beta_h\rho_k+\beta_h^0\rho_k^0+\beta_h'\rho_k'\quad (h,k=1,2,3).\]
Nach der in 1. erwähnten Eigenschaft 3° können wir eine, von \(\alpha\) allein abhängende, von \(r\) aber völlig unabhängige positive Constante \(M\) angeben, sodass \(|\rho_1|r^{\frac{1}{2}}\), \(|\rho_2|r^{\frac{1}{2}}\), \(|\rho_3|r^{\frac{1}{2}}\) bei jedem Werthe von \(r\) stets \(\leqq M\) sind, und nach 5. gelangen wir dann durch Betrachtung der Normen von \(\rho_1\), \(\rho_2\), \(\rho_3\) \NFolio{MK17}{348}unter Berücksichtigung des Umstandes, dass die Norm einer von Null verschiedenen \emph{ganzen} Zahl stets \(\geqq 1\) ist, zu einer weiteren, von \(r\) unabhängigen positiven Constante, die wir \(\frac{M}{N}\) schreiben wollen, sodass \(|\rho_1'|r^{-1}\), \(|\rho_2'|r^{-1}\), \(|\rho_3'|r^{-1}\) stets \(\geqq\frac{M}{N}\) sind.

Auf diese Ungleichungen gestützt, können wir jetzt gewisse Eigenschaften für die Substitution \(T=PS\) nachweisen, sowie nur \(r\) eine bestimmte Grösse übersteigt. Durch \(T=PS\) gehen die Formen \(\xi\), \(\xi^0\), \(\xi'\) in \(\vartheta\varphi\), \(\vartheta^0\varphi^0\), \(\vartheta'\varphi'\) über; ist
\[x_h=t_h^{(1)}y_1+t_h^{(2)}y_2+t_h^{(3)}y_3\quad (h=1,2,3)\]
der Ausdruck dieser Substitution \(T\), so folgt daher
\[t_h^{(k)}=\vartheta\beta_h\rho_k+\vartheta^0\beta_h^0\rho_k^0+\vartheta'\beta_h'\rho_k'\quad (h,k=1,2,3).\]
Alsdann haben wir
\[\frac{t_h^{(k)}}{s_h^{(k)}}=\vartheta'\frac{1+\frac{\vartheta\beta_h}{\vartheta'\beta_h'}\frac{\rho_k}{\rho_k'}+\frac{\vartheta^0\beta_h^0}{\vartheta'\beta_h'}\frac{\rho_k^0}{\rho_k'}}{1+\frac{\beta_h}{\beta_h'}\frac{\rho_k}{\rho_k'}+\frac{\beta_h^0}{\beta_h'}\frac{\rho_k^0}{\rho_k'}}.\]
Setzen wir \(|\vartheta|=\varepsilon\), wobei \(\vartheta'=\varepsilon^{-2}\) wird, und bezeichnen wir noch den grössten Werth unter den Beträgen \(\left|\frac{\beta_h}{\beta_h'}\right|\) für \(h=1,2,3\) mit \(\gamma\), so geht hieraus auf Grund der erwähnten Ungleichungen, \emph{wofern \(2\gamma Nr^{-\frac{3}{2}}<1\) ist}, einerseits
\[\frac{t_h^{(k)}}{s_h^{(k)}}\geqq\vartheta'\frac{1-2\varepsilon^3\gamma Nr^{-\frac{3}{2}}}{1+2\gamma Nr^{-\frac{3}{2}}}>\vartheta'\left(1-2(\varepsilon^3+1)\gamma Nr^{-\frac{3}{2}}\right),\]
andererseits
\[\frac{t_h^{(k)}}{s_h^{(k)}}\leqq\vartheta'\frac{1+2\varepsilon^3\gamma Nr^{-\frac{3}{2}}}{1-2\gamma Nr^{-\frac{3}{2}}}<\vartheta'\left(1+2(\varepsilon^3+1)\gamma Nr^{-\frac{3}{2}}\right)\]
hervor. Wir nehmen nunmehr die Zahl \(r\) überhaupt so gross an, dass die stärkere Bedingung
\[\EqKey{or-eq-660-I}2\vartheta'(\varepsilon^3+1)\gamma Nr^{-\frac{1}{2}}<\frac{1}{2}\tag{I}\] \NFolio{MK17}{349}erfüllt ist. Alsdann finden wir, indem alle Zahlen \(s_h^{(k)}\) dem Betrage nach \(\leqq r\) und wenigstens eine darunter \(=\pm r\) ist, die Beträge der Zahlen \(t_h^{(k)}\) sämmtlich \(<\vartheta'r+\frac{1}{2}\) und wenigstens einen unter diesen Beträgen \(>\vartheta'r-\frac{1}{2}\); es wird danach der grösste unter den Beträgen der 9 Coefficienten \(t_h^{(k)}\) \emph{gleich der an \(\vartheta'r\) nächstgelegenen ganzen Zahl} sein, die wir mit \(\overline{r}\) bezeichnen wollen. Ferner finden wir alle Zahlen \(s_h^{(k)}\neq 0\) und die Quotienten \(\frac{t_h^{(k)}}{s_h^{(k)}}>0\), und wird daher gewiss in \(T\) in jedem Systeme \(t_1^{(k)}\), \(t_2^{(k)}\), \(t_3^{(k)}\) die letzte von Null verschiedene Zahl, nämlich \(t_3^{(k)}>0\) sein, wie wir das entsprechende für \(S\) voraussetzen.

13. Aus den nämlichen Relationen, die wir soeben behandelten, ersehen wir andererseits die folgende Thatsache: Es sei \(T\) eine Substitution der in 11. für die Zahl \(\alpha\) gebildeten Kette, \(\overline{r}\) die kleinste Zahl, zu der \(T\) gehört, und \(\overline{r}>\vartheta'\). Bilden wir die Substitution \(S=P^{-1}T\), so bestehen zwischen je zwei entsprechenden Coefficienten \(t_h^{(k)}\) von \(T\) und \(s_h^{(k)}\) von \(S\), \emph{sowie nur \(\overline{r}\) der Ungleichung \(2\gamma N\overline{r}^{-\frac{3}{2}}<1\) genügt}, stets die Beziehungen
\[\frac{1}{\vartheta'}\left(1+2\left(\frac{1}{\varepsilon^3}+1\right)\gamma N\overline{r}^{-\frac{3}{2}}\right)>\frac{s_h^{(k)}}{t_h^{(k)}}>\frac{1}{\vartheta'}\left(1-2\left(\frac{1}{\varepsilon^3}+1\right)\gamma N\overline{r}^{-\frac{3}{2}}\right).\]
Setzen wir nun für \(\overline{r}\) die stärkere Ungleichung
\[\EqKey{or-eq-661-II}\frac{2}{\vartheta'}\left(\frac{1}{\varepsilon^3}+1\right)\gamma N\overline{r}^{-\frac{1}{2}}<\frac{1}{2}\tag{II}\]
voraus, so wird daher der grösste unter den Beträgen der Coefficienten \(s_h^{(k)}\) \emph{mit der an \(\vartheta'^{-1}\overline{r}\) nächstgelegenen ganzen Zahl} übereinstimmen.

14. Jetzt denken wir uns wieder, wie in 12., \(S\) als irgend eine Substitution jener Kette, und es soll dabei sowohl die niedrigste Zahl \(r\), zu der \(S\) gehört, der Bedingung \Go{or-eq-660-I}{(I)} entsprechen, wie auch die an \(\vartheta'r\) nächstgelegene ganze Zahl \(\overline{r}\) die Bedingung \Go{or-eq-661-II}{(II)} erfüllen. \emph{Alsdann können wir behaupten, dass \(T=PS\) jedesmal ebenfalls eine Substitution in jener Kette ist} und zu \(\overline{r}\) als niedrigster Zahl gehört. Denn in \(T\) sind wegen \Go{or-eq-660-I}{(I)} gewiss \NFolio{MK17}{350}alle Coefficienten \(t_h^{(k)}\) dem Betrage nach \(\leqq\overline{r}\), und zudem ist in jeder Verticalreihe von \(T\) die letzte von Null verschiedene Zahl \(>0\). Wäre nun die zur Zahl \(\overline{r}\) gehörende Substitution der Kette, \(T^*\), von \(T\) verschieden und würde durch sie \(\xi\) in \(\vartheta(\rho_1^*y_1+\rho_2^*y_2+\rho_3^*y_3)\) übergehen, so müsste dabei entweder \(|\rho_1^*|<|\rho_1|\) oder \(|\rho_1^*|=|\rho_1|\), \(|\rho_2^*|<|\rho_2|\) oder \(|\rho_1^*|=|\rho_1|\), \(|\rho_2^*|=|\rho_2|\), \(|\rho_3^*|<|\rho_3|\) sein. In der Substitution \(S^*=P^{-1}T^*\) würden dann wegen \Go{or-eq-661-II}{(II)} alle Coefficienten dem Betrage nach
\[<\frac{\overline{r}}{\vartheta'}+\frac{1}{2}<\frac{1}{\vartheta'}\left(\vartheta'r+\frac{1}{2}\right)+\frac{1}{2}<r+1,\]
also als ganze Zahlen auch \(\leqq r\) sein, und würde \(\xi\) durch \(S\Sic{47}\) in \(\rho_1^*y_1+\rho_2^*y_2+\rho_3^*y_3\) übergehen, wobei die soeben erwähnten Bedingungen statthätten. Danach könnte \(S\) nicht die zur Zahl \(r\) gehörende Substitution der Kette sein.

Ist andererseits \(T\) eine solche Substitution jener Kette, die zu einer Zahl \(\overline{r}>\vartheta'\) als niedrigster Zahl gehört, und erfüllt sowohl \(\overline{r}\) die Bedingung \Go{or-eq-661-II}{(II)} wie die an \(\vartheta'^{-1}\overline{r}\) nächstgelegene ganze Zahl \(r\) die Bedingung \Go{or-eq-660-I}{(I)}, so erkennen wir ganz analog, dass auch \(S=P^{-1}T\) jedesmal eine Substitution der Kette ist und zu \(r\) als niedrigster Zahl gehört.

15. Wir wählen jetzt in der Reihe \(r_1\), \(r_2\), \(r_3\), \(\ldots\) die Grösse \(r_{j_0}\) derart aus, dass die Ungleichung \Go{or-eq-660-I}{(I)} mit \(r=r_{j_0}\) und die Ungleichung \Go{or-eq-661-II}{(II)} mit \(\overline{r}=\vartheta'r_{j_0}-\frac{1}{2}\) erfüllt ist. Alsdann kommt mit der Substitution \(S_{j_0}\) in der Kette an irgend einer späteren Stelle die Substitution \(PS_{j_0}\) vor, sie sei etwa \(=S_{j_0+p}\); dabei wird \(r_{j_0+p}\) die an \(\vartheta'r_{j_0}\) nächstgelegene ganze Zahl. Jetzt gilt \Go{or-eq-660-I}{(I)} auch für jede Grösse \(r=r_j\), wobei \(j>j_0\) ist, und \Go{or-eq-661-II}{(II)} auch für jede Grösse \(\overline{r}=r_{j+p}\), wobei \(j>j_0\) ist. Mit \emph{jeder} Substitution \(S_j(j>j_0)\) wird daher auch die Substitution \(PS_j\) der Kette angehören und zwar als ein um so späteres Glied, je grösser \(j\) ist, und andererseits wird mit jeder Substitution \(S_{j+p}(j>j_0)\) auch \(P^{-1}S_{j+p}\) der Kette angehören, und zwar als ein um so späteres Glied, je grösser \(j\) ist. Daraus folgt dann, dass die Substitutionen \(PS_{j_0}\), \(PS_{j_0+1}\), \(PS_{j_0+2}\), \(\ldots\) \emph{sämmtlich} in der Kette auftreten, und zwar jede Substitution \emph{später} als die hier vorher genannte, dass aber andererseits in der Kette keine Substitution \emph{zwischen} diesen einzelnen Substitutionen vorkommen kann, dass mithin allgemein
\[PS_j=S_{j+p}\] \NFolio{MK17}{351}für \(j=j_0\), \(j_0+1\), \(j_0+2\), \(\ldots\) ist. Aus diesen Beziehungen entnehmen wir
\[S_j^{-1}S_{j+1}=S_{j+p}^{-1}S_{j+p+1}\]
für \(j\geqq j_0\), d. h. die Kette \(S_1\), \(S_2\), \(S_3\), \(\ldots\) ist in der That periodisch, w. z. z. w.

Es kann bewiesen werden, \emph{dass für eine jede Substitution \(S\) der Kette die Determinante nur die Werthe \(\pm 1\)} oder \(\pm 2\) \emph{haben kann}, und auf Grund dieser Thatsache lässt sich \emph{ein einfacher Algorithmus zur successiven Bildung der Substitutionen der Kette} aufstellen, wie ich an einer anderen Stelle auseinandersetzen werde.

\Right{Zürich, 1902.}
\selectlanguage{german}\frenchspacing
\UnitStart{15}{No. 15}{15. Volumen und Oberfläche (1903)}
\Source{\emph{Math.\ Ann.} 57 (1903), pp.~447--495}
\PaperTitle{\NFolio{MK26}{447}Volumen und Oberfläche.}
\Center{Von}
\Center{\Name{Hermann Minkowski} in Göttingen.}
Für die konvexen Körper gibt es einen elementaren Weg, um den Begriff der Oberfläche aus dem einfacheren Begriffe des Volumens heraus zu entwickeln, und in Verfolg dieses Weges gelangt man zu sehr bemerkenswerten Erweiterungen der Tatsache, wonach unter allen Körpern gleichen Volumens die Kugel die kleinste Oberfläche besitzt.

Liegt ein konvexer Körper \(\mathfrak{K}\) vor und versteht man unter \(x\), \(y\), \(z\) rechtwinklige Koordinaten eines Punktes aus \(\mathfrak{K}\), so nimmt ein linearer Ausdruck \(ux+vy+wz\), wo \(u\), \(v\), \(w\) feste Größen sind, in \(\mathfrak{K}\) immer einen bestimmten größten Wert \(H(u,v,w)\) an; und diese Funktion \(H(u,v,w)\) von drei beliebigen reellen Argumenten, die Stützebenenfunktion von \(\mathfrak{K}\), charakterisiert den konvexen Körper \(\mathfrak{K}\) vollkommen. Das Volumen des Körpers \(\mathfrak{K}\) erscheint als ein gewisser homogener Ausdruck dritten Grades \(V_H^3\) in den sämtlichen Werten \(H(u,v,w)\). Aus diesem Ausdrucke entspringt für drei beliebige konvexe Körper \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) eine polare Bildung, ein symbolisches Produkt \(V_{H_1}V_{H_2}V_{H_3}\), das gemischte Volumen der drei Körper \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\). Diese Größe ist invariant bei beliebigen Translationen der einzelnen Körper. Werden zwei der Körper mit einem bestimmten Körper \(\mathfrak{K}\), der dritte aber mit einer Kugel vom Radius 1 identifiziert, so ist das dreifache ihres gemischten Volumens die Oberfläche von \(\mathfrak{K}\).

Für die gemischten Volumina gilt der wichtige Satz: Für irgend drei Körper vom Volumen 1 wird das gemischte Volumen stets \(\geqq 1\) und nur dann \(=1\), wenn die drei Körper mit einander homothetisch sind. Daß jeder konvexe Körper, der keine Kugel ist, eine größere Oberfläche hat als eine Kugel von demselben Volumen, ist nur ein spezieller Fall dieses Satzes.

Diese fundamentale Ungleichung läßt weiter die folgende Auslegung zu: Man bezeichne in der Mannigfaltigkeit aller möglichen Funktionen \(H(u,v,w)\) von drei reellen Argumenten \(u\), \(v\), \(w\) eine einzelne Funktion \NFolio{MK26}{448}\(H(u,v,w)\) als einen „Punkt“, den Inbegriff der aus zwei Funktionen \(H_1\) und \(H_2\) abzuleitenden Funktionen \((1-t)H_1+tH_2\) für \(0\leqq t\leqq 1\) als die \(H_1\) und \(H_2\) verbindende „Strecke“; alsdann besitzt die Gesamtheit der Stützebenenfunktionen \(H\) zu allen denjenigen konvexen Körpern, welche ein Volumen \(\geqq 1\) haben, die Eigenschaft, mit irgend zwei Punkten stets die ganze sie verbindende Strecke zu enthalten, stellt also ein „konvexes Gebilde“ in jener Mannigfaltigkeit vor.

Geht man auf die Tangentialebenen des Gebildes ein, so ist sein konvexer Charakter gleichbedeutend mit folgendem Theorem:

Auf der Kugelfläche vom Radius 1 mit dem Nullpunkt als Mittelpunkt denke man sich Masse in einer beliebigen stetigen und durchweg positiven Flächendichtigkeit ausgebreitet, doch so, daß der Schwerpunkt der ganzen Belegung in den Nullpunkt fällt; alsdann existiert eine geschlossene konvexe Fläche, bei welcher an jeder Stelle das Produkt der Krümmungsradien gleich der Flächendichtigkeit an dem Punkte der Kugel mit gleicher Normale ist; und diese Fläche ist völlig bestimmt bis auf eine beliebige Translation, durch die man sie noch variieren kann.

In diesem Theorem erkennt man eine Aussage über eine gewisse quadratische partielle Differentialgleichung zweiter Ordnung, deren Lösbarkeit unter bestimmten Bedingungen hier durch eine eigenartige, wohl noch mancher weiteren Anwendungen fähige Methode sichergestellt wird.

\Head{\SecKey{15-s1}\HeadMark{15-h676}{§ 1. Stützebenenfunktion eines konvexen Körpers}§ 1.\NL Stützebenenfunktion eines konvexen Körpers.}
1. Es seien \(x\), \(y\), \(z\) rechtwinklige Koordinaten eines Punktes im Raume, und \(\mathfrak{M}\) bedeute eine \emph{abgeschlossene} Menge von Punkten \(x\), \(y\), \(z\), die ganz in einer Kugel von \emph{endlichem} Radius enthalten ist, aber nicht völlig in eine einzige Ebene fällt. Sind \(u\), \(v\), \(w\) irgend welche festen Werte, so hat der Ausdruck \(ux+vy+wz\) für die Gesamtheit der Punkte \(x\), \(y\), \(z\) in \(\mathfrak{M}\) ein bestimmtes \emph{Maximum}, das \(H(u,v,w)\) heiße.

\emph{Diese Funktion \(H(u,v,w)\) von drei beliebigen reellen Argumenten erfüllt} offenbar \emph{folgende Bedingungen} \Go{or-eq-678-1}{(1)}--\Go{or-eq-678-4}{(4)}:
\[\EqKey{or-eq-678-1}H(0,0,0)=0, \tag{1}\]
\[\EqKey{or-eq-678-2}H(tu,tv,tw)=tH(u,v,w), \tag{2}\]
wenn \(t>0\) ist. Sind \(u_1\), \(v_1\), \(w_1\) und \(u_2\), \(v_2\), \(w_2\) irgend zwei Systeme der Argumente, so gibt es in \(\mathfrak{M}\) immer wenigstens einen Punkt \(x\), \(y\), \(z\), wofür
\[(u_1+u_2)x+(v_1+v_2)y+(w_1+w_2)z=H(u_1+u_2,v_1+v_2,w_1+w_2)\]
wird, und da für diesen Punkt sicherlich
\NFolio{MK26}{449}\[u_1x+v_1y+w_1z\leqq H(u_1,v_1,w_1),\quad u_2x+v_2y+w_2z\leqq H(u_2,v_2,w_2)\]
ist, so gilt daher immer:
\[\EqKey{or-eq-678-3}H(u_1+u_2,v_1+v_2,w_1+w_2)\leqq H(u_1,v_1,w_1)+H(u_2,v_2,w_2). \tag{3}\]
Das Maximum von \(-(ux+vy+wz)\) in \(\mathfrak{M}\) ist \(H(-u,-v,-w)\), also gilt in \(\mathfrak{M}\) stets:
\[-H(-u,-v,-w)\leqq ux+vy+wz\leqq H(u,v,w).\]
Wenn die Werte \(u,\penalty300 v,\penalty300 w\neq 0,\penalty300 0,\penalty300 0\) sind, muß daher, da \(\mathfrak{M}\) nicht ganz in einer Ebene liegen soll, stets
\[\EqKey{or-eq-678-4}H(u,v,w)+H(-u,-v,-w)>0 \tag{4}\]
sein.

2. Eine Ebene, welche wenigstens einen Punkt der Begrenzung von \(\mathfrak{M}\) enthält, aber außer den Punkten, die sie mit \(\mathfrak{M}\) gemein hat, \(\mathfrak{M}\) ganz auf einer Seite von sich liegen läßt, nennen wir eine \emph{Stützebene an \(\mathfrak{M}\).}

\emph{Ist \(H(u,v,w)\) eine beliebige reelle Funktion von drei reellen Argumenten \(u\), \(v\), \(w\), welche allen den Bedingungen \Go{or-eq-678-1}{(1)}--\Go{or-eq-678-4}{(4)} genügt, so bezeichnen wir den Bereich \(\mathfrak{K}\) von Punkten \(x\), \(y\), \(z\), welcher durch die sämtlichen Ungleichungen}
\[\EqKey{or-eq-680-5}ux+vy+wz\leqq H(u,v,w) \tag{5}\]
\emph{für alle möglichen Wertsysteme \(u\), \(v\), \(w\) definiert ist, als einen konvexen Körper.}

Die Funktion \(H\) nennen wir die \emph{Stützebenenfunktion} von \(\mathfrak{K}\), da aus den Ungleichungen \Go{or-eq-680-5}{(5)} offenbar genau die Stützebenen an \(\mathfrak{K}\) zu erkennen sind.

Ist \(H(u,v,w)\) wie in 1. aus der Punktmenge \(\mathfrak{M}\) hergeleitet, so wird der durch die Ungleichungen \Go{or-eq-680-5}{(5)} definierte Bereich \(\mathfrak{K}\) \emph{der kleinste, \(\mathfrak{M}\) enthaltende konvexe Körper}, d. h. \(\mathfrak{K}\) ist ein notwendiger Bestandteil \emph{jedes} konvexen Körpers, der \(\mathfrak{M}\) ganz in sich aufnimmt.

Ist \(\mathfrak{K}^{*}\) ein zweiter konvexer Körper mit der Stützebenenfunktion \(H^{*}(u,v,w)\), so ist dann und nur dann \(\mathfrak{K}\) ganz in \(\mathfrak{K}^{*}\) enthalten, wenn stets
\[H(u,v,w)\leqq H^{*}(u,v,w)\]
ausfällt.

3. Ein konvexer Körper ist andererseits völlig durch die Eigenschaften zu charakterisieren, \emph{erstens}, daß jede Gerade mit ihm sei es eine Strecke, sei es einen Punkt, sei es keinen Punkt gemein hat, \emph{zweitens}, daß zu ihm wenigstens vier nicht in einer Ebene gelegene Punkte gehören.

4. Ist \(\mathfrak{p}\) ein beliebiger Punkt, so verstehen wir unter \(\mathfrak{K}+\mathfrak{p}\) den Körper, der aus \(\mathfrak{K}\) durch diejenige \emph{Translation} entsteht, durch welche der Nullpunkt nach \(\mathfrak{p}\) gelangt. Sind \(a\), \(b\), \(c\) die Koordinaten von \(\mathfrak{p}\), so wird die Stützebenenfunktion von \(\mathfrak{K}+\mathfrak{p}\):
\[H(u,v,w)+au+bv+cw.\]

\NFolio{MK26}{450}Unterwerfen wir \(\mathfrak{K}\) einer \emph{Dilatation} vom Nullpunkte aus nach allen Richtungen in einem festen positiven Verhältnisse \(t:1\), so bezeichnen wir den entstehenden Körper mit \(t\mathfrak{K}\); eine\Sic{48} Stützebenenfunktion wird \(tH(u,v,w)\).

5. Wir bezeichnen mit \(\mathfrak{G}\) die Kugel \(x^2+y^2+z^2\leqq 1\), vom Radius 1 mit dem Nullpunkt \(\mathfrak{o}\) als Mittelpunkt, mit \(\mathfrak{E}\) die Kugelfläche \(x^2+y^2+z^2=1\), mit \(\alpha\), \(\beta\), \(\gamma\) die Koordinaten eines beliebigen Punktes auf \(\mathfrak{E}\), bez. die \emph{Richtung} vom Nullpunkte nach diesem Punkte. Infolge der Eigenschaft \Go{or-eq-678-2}{(2)} sind alle Werte der Funktion \(H\) bereits durch deren Werte \(H(\alpha,\beta,\gamma)\) für die Punkte auf \(\mathfrak{E}\) bestimmt. Die Ungleichung
\[\alpha x+\beta y+\gamma z\leqq H(\alpha,\beta,\gamma)\]
bezeichnen wir als die \emph{Bedingung der Stützebene an \(\mathfrak{K}\) mit der äußeren Normale \((\alpha,\beta,\gamma)\).}

Die Funktion \(H(u,v,w)\) ist nach den Eigenschaften \Go{or-eq-678-1}{(1)}--\Go{or-eq-678-4}{(4)} eine \emph{stetige} Funktion ihrer Argumente, und besitzen infolgedessen die Werte \(H(\alpha,\beta,\gamma)\) auf \(\mathfrak{E}\) ein bestimmtes \emph{Maximum} \(G\). Ist ein Wert \(H(\alpha,\beta,\gamma)\leqq 0\), so ist nach \Go{or-eq-678-4}{(4)} der zugehörige Wert \(H(-\alpha,-\beta,-\gamma)\) positiv und von größerem Betrage; \(G\) ist daher jedenfalls \(>0\). Mit Hülfe von \Go{or-eq-678-3}{(3)} und \Go{or-eq-678-2}{(2)} gewinnen wir die Ungleichung
\[\EqKey{or-eq-688-6}|H(u-u_0,v-v_0,w-w_0\Sic{49})-H(u_0,v_0,w_0)|\leqq G\sqrt{u^2+v^2+w^2}. \tag{6}\]

\Head{\SecKey{15-s2}\HeadMark{15-h689}{§ 2. Annäherung an einen beliebigen konvexen Körper durch vollkommene Ovaloide}§ 2.\NL Annäherung an einen beliebigen konvexen Körper durch vollkommene Ovaloide.}
6. Ist \(\varphi=0\) die Gleichung einer Ebene und der konvexe Körper \(\mathfrak{K}\) ganz im Bereiche \(\varphi\leqq 0\) enthalten, so heißt \(\varphi\leqq 0\) ein \emph{Halbraum um \(\mathfrak{K}\).} Ist ein Halbraum \(\varphi\leqq 0\) um \(\mathfrak{K}\) so beschaffen, daß man \emph{nicht} \(\varphi=t_1\varphi_1+t_2\varphi_2\) setzen kann, so daß \(t_1>0\), \(t_2>0\) und \(\varphi_1\leqq 0\), \(\varphi_2\leqq 0\) zwei \emph{verschiedene} Halbräume um \(\mathfrak{K}\) sind, so heißt \(\varphi\leqq 0\) ein \emph{extremer Halbraum um \(\mathfrak{K}\).} Die Ebene \(\varphi=0\) ist dann jedenfalls eine Stützebene an \(\mathfrak{K}\) und heißt eine \emph{extreme Stützebene} an \(\mathfrak{K}\). Ein konvexer Körper mit einer \emph{endlichen} Anzahl von extremen Stützebenen heißt ein \emph{(konvexes) Polyeder.}

7. Unter einem \emph{vollkommenen Ovaloid} wollen wir einen konvexen Körper verstehen, bei dem die \emph{Begrenzung} durch eine \emph{analytische} Gleichung in den rechtwinkligen Koordinaten \(x\), \(y\), \(z\) definiert wird und überdies in jedem Punkte eine \emph{bestimmte} und immer nur eine \emph{Berührung erster Ordnung} eingehende \emph{Tangentialebene} besitzt.

8. \emph{Ist \(\mathfrak{K}\) ein beliebiger konvexer Körper mit dem Nullpunkte als innerem Punkt und \(\varepsilon\) eine beliebige positive Größe, so läßt sich stets ein vollkommenes Ovaloid \(\mathfrak{Q}\) bestimmen, so daß \(\mathfrak{Q}\) den Körper \(\mathfrak{K}\) enthält und selbst in \((1+\varepsilon)\mathfrak{K}\) enthalten ist.}

\NFolio{MK26}{451}Es sei \(H(u,v,w)\) die Stützebenenfunktion von \(\mathfrak{K}\). Da der Nullpunkt im Inneren von \(\mathfrak{K}\) liegt, ist jede Größe \(H(\alpha,\beta,\gamma)>0\). Es sei nun \(g\) das \emph{Minimum} der Werte \(H(\alpha,\beta,\gamma)\) auf der Kugelfläche \(\mathfrak{E}\), so ist auch \(g>0\). Wir denken uns den ganzen Raum durch ein \emph{Netz von} lauter gleichen \emph{Würfeln} mit einer Kante \(\delta\) erfüllt. Es sei \(\mathfrak{W}\) der Gesamtbereich aller derjenigen Würfel dieses Netzes, welche überhaupt wenigstens einen Punkt von \(\mathfrak{K}\) aufnehmen, und \(\mathfrak{P}\) der kleinste, diesen Bereich \(\mathfrak{W}\) ganz enthaltende konvexe Körper, so ist \(\mathfrak{P}\) ein Polyeder, und für jede Richtung \((\alpha,\beta,\gamma)\) ist der Abstand derjenigen Stützebene an \(\mathfrak{P}\), welche \((\alpha,\beta,\gamma)\) als äußere Normale hat, vom Nullpunkte einerseits \(\geqq H(\alpha,\beta,\gamma)\), andererseits
\[\leqq H(\alpha,\beta,\gamma)+\delta\sqrt{3}\leqq H(\alpha,\beta,\gamma)\left(1+\frac{\delta\sqrt{3}}{g}\right).\]
Danach enthält \(\mathfrak{P}\) den Körper \(\mathfrak{K}\) im Inneren und ist selbst ganz in \(\left(1+\frac{\delta\sqrt{3}}{g}\right)\mathfrak{K}\) enthalten.

Das Polyeder \(\mathfrak{P}\) besitze \(n\) Seitenflächen; da \(\mathfrak{P}\) den Nullpunkt im Inneren enthält, können wir die Bedingungen dieser \(n\) extremen Stützebenen an \(\mathfrak{P}\) in der Form
\[\EqKey{or-eq-694-7}\chi_1\leqq 1,\ \chi_2\leqq 1,\ \cdots\ \chi_n\leqq 1 \tag{7}\]
schreiben, so daß dabei \(\chi_1\), \(\chi_2\), \(\cdots\) \(\chi_n\) \emph{homogene} lineare Ausdrücke in \(x\), \(y\), \(z\) sind. Es sei nun \(\omega\) eine beliebige positive Größe, die wir \(>\lg n\) annehmen, und \(\mathfrak{Q}\) der durch die Ungleichung
\[\EqKey{or-eq-694-8}\Omega=e^{\omega\chi_1}+e^{\omega\chi_2}+\cdots+e^{\omega\chi_n}\leqq ne^{\omega} \tag{8}\]
bestimmte Bereich.

Dieser Bereich \(\mathfrak{Q}\) enthält jedenfalls das durch die Ungleichungen \Go{or-eq-694-7}{(7)} definierte Polyeder \(\mathfrak{P}\) in sich. Andererseits ist \(\mathfrak{Q}\) ganz in \(\left(1+\frac{\lg n}{\omega}\right)\mathfrak{P}\) enthalten; denn in jedem Punkte außerhalb des letzteren Polyeders erweist sich stets wenigstens eine der Größen \(\chi_1\), \(\chi_2\), \(\cdots\) \(\chi_n\) als \(>1+\frac{\lg n}{\omega}\) und die rechte\Sic{50} Seite in \Go{or-eq-694-8}{(8)} daher als \(>ne^{\omega}\). Nach der Lagenbeziehung von \(\mathfrak{P}\) zu \(\mathfrak{K}\) wird weiter \(\mathfrak{Q}\) den Körper \(\mathfrak{K}\) enthalten und selbst in
\[\left(1+\frac{\delta\sqrt{3}}{g}\right)\left(1+\frac{\lg n}{\omega}\right)\mathfrak{K}\]
enthalten sein. Wir können nun \(\delta\) so klein und \(\omega\) so groß annehmen, daß der hier stehende Faktor von \(\mathfrak{K}\) sich \(\leqq 1+\varepsilon\) erweist.

Die Begrenzung von \(\mathfrak{Q}\) ist die \emph{analytische} Fläche \(\Omega=ne^{\omega}\). Wir finden den Ausdruck
\[\frac{\partial\Omega}{\partial x}x+\frac{\partial\Omega}{\partial y}y+\frac{\partial\Omega}{\partial z}z=\omega\chi_1e^{\omega\chi_1}+\omega\chi_2e^{\omega\chi_2}+\cdots+\omega\chi_ne^{\omega\chi_n}, \tag{9}\] \NFolio{MK26}{452}mithin auf der Begrenzung von \(\mathfrak{Q}\) stets \(\geqq\omega e^{\omega}-\frac{n-1}{e}\); denn dort ist in jedem Punkte wenigstens eine der Größen \(\chi\geqq 1\) und andererseits gilt immer \(\zeta e^{\zeta}\geqq-\frac{1}{e}\). Mit Berücksichtigung von \(e^{\omega}>n\) ersehen wir hieraus, daß auf der Begrenzung von \(\mathfrak{Q}\) niemals \(\frac{\partial\Omega}{\partial x}\), \(\frac{\partial\Omega}{\partial y}\), \(\frac{\partial\Omega}{\partial z}\) gleichzeitig Null sein können, mithin in jedem Punkte dieser Begrenzung stets eine bestimmte Tangentialebene existiert.

Weiter finden wir, wenn \(x\), \(y\), \(z\) als lineare Funktionen eines Parameters \(t\) dargestellt werden, immer
\[\EqKey{or-eq-697-10}\frac{d^2\Omega}{dt^2}=\omega^2\left(\left(\frac{d\chi_1}{dt}\right)^2e^{\omega\chi_1}+\left(\frac{d\chi_2}{dt}\right)^2e^{\omega\chi_2}+\cdots+\left(\frac{d\chi_n}{dt}\right)^2e^{\omega\chi_n}\right)>0. \tag{10}\]
Aus dieser Beziehung folgt, daß auf einer beliebigen geradlinigen Strecke der Ausdruck \(\Omega(x,y,z)\) seinen größten Wert immer an wenigstens einem der Endpunkte annimmt, daß mithin \(\mathfrak{Q}\) mit irgend zwei Punkten stets die ganze sie verbindende Strecke enthält. Andrerseits ist aus \Go{or-eq-697-10}{(10)} ersichtlich, daß jede Tangentialebene an \(\mathfrak{Q}\) mit \(\mathfrak{Q}\) nur eine Berührung erster Ordnung eingeht. Nach allen diesen Umständen besitzt \(\mathfrak{Q}\) in der Tat die in unserem Satze verlangten Eigenschaften.

9. Auf Grund dieses Satzes können wir weiter zu einem gegebenen konvexen Körper \(\mathfrak{K}\), der den Nullpunkt \(\mathfrak{o}\) im Inneren enthält, mit einer Stützebenenfunktion \(H\), immer eine unendliche Reihe von vollkommenen Ovaloiden \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\cdots\) mit solchen Stützebenenfunktionen \(Q'\), \(Q''\), \(\cdots\) herstellen, daß die Reihe der Quotienten
\[\frac{Q'(\alpha,\beta,\gamma)}{H(\alpha,\beta,\gamma)},\ \frac{Q''(\alpha,\beta,\gamma)}{H(\alpha,\beta,\gamma)},\cdots\]
nach der Grenze 1 konvergiert und zwar \emph{gleichmäßig} für alle Systeme \(\alpha\), \(\beta\), \(\gamma\) auf der ganzen Kugelfläche \(\mathfrak{E}\). Trifft der hier bezeichnete Umstand zu, so wollen wir sagen, die Reihe der konvexen Körper \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\cdots\) hat den konvexen Körper \(\mathfrak{K}\) als \emph{Grenze}, oder \emph{konvergiert} nach \(\mathfrak{K}\).

Ist \(\mathfrak{p}\) ein beliebiger Punkt, so bezeichnen wir weiter den Körper \(\mathfrak{K}+\mathfrak{p}\), der \(\mathfrak{p}\) als inneren Punkt enthält, als \emph{Grenze} der Körper
\[\mathfrak{Q}'+\mathfrak{p},\ \mathfrak{Q}''+\mathfrak{p},\cdots.\]

\Head{\SecKey{15-s3}\HeadMark{15-h700}{§ 3. Volumen eines konvexen Körpers}§ 3.\NL Volumen eines konvexen Körpers.}
10. Jedem konvexen Körper kommt ein bestimmtes Volumen zu, ferner ein bestimmter Schwerpunkt, welcher stets ein innerer Punkt des Körpers ist.

\NFolio{MK26}{453}11. Wir führen für die Punkte \(\alpha\), \(\beta\), \(\gamma\) der Kugelfläche \(\mathfrak{E}\) Polarkoordinaten ein und setzen
\[\alpha=\sin\vartheta\cos\psi,\quad \beta=\sin\vartheta\sin\psi,\quad \gamma=\cos\vartheta,\]
wobei wir \(\vartheta\) und \(\psi\) in den Grenzen \(0\leqq\vartheta\leqq\pi\), \(0\leqq\psi\leqq 2\pi\) annehmen. Wir schreiben ferner
\[\begin{aligned}\alpha_1&=\frac{\partial\alpha}{\partial\vartheta}=\cos\vartheta\cos\psi,&\beta_1&=\frac{\partial\beta}{\partial\vartheta}=\cos\vartheta\sin\psi,&\gamma_1&=\frac{\partial\gamma}{\partial\vartheta}=-\sin\vartheta,\\ \alpha_2&=\frac{1}{\sin\vartheta}\frac{\partial\alpha}{\partial\psi}=-\sin\psi,&\beta_2&=\frac{1}{\sin\vartheta}\frac{\partial\beta}{\partial\psi}=\cos\psi,&\gamma_2&=\frac{1}{\sin\vartheta}\frac{\partial\gamma}{\partial\psi}=0;\end{aligned}\]
dabei ergeben die drei Gleichungen
\[\EqKey{or-eq-702-11}\xi=\alpha_1x+\beta_1y+\gamma_1z,\quad \eta=\alpha_2x+\beta_2y+\gamma_2z,\quad \zeta=\alpha x+\beta y+\gamma z \tag{11}\]
stets eine orthogonale Transformation der Koordinaten \(x\), \(y\), \(z\) mit einer Determinante \(=+1\).

12. Es sei \(\mathfrak{K}\) ein vollkommenes Ovaloid, \(\mathfrak{F}\) seine begrenzende Fläche, \(H(u,v,w)\) die Stützebenenfunktion von \(\mathfrak{K}\). Wir schreiben
\[H(\alpha,\beta,\gamma)=H(\vartheta,\psi)=H.\]
Die Stützebene an \(\mathfrak{K}\) mit der äußeren Normale \((\alpha,\beta,\gamma)\) hat die Gleichung
\[\EqKey{or-eq-703-12}\zeta=H(\vartheta,\psi); \tag{12}\]
sie ist hier zugleich Tangentialebene an \(\mathfrak{F}\) und berührt \(\mathfrak{F}\) in einem bestimmten Punkte \(\mathfrak{p}\). Die ganze Fläche \(\mathfrak{F}\) erscheint damit punktweise, durch parallele Normalen, auf die Kugelfläche \(\mathfrak{E}\) bezogen. Wir wollen nun unter \(x\), \(y\), \(z\), \(\alpha\), \(\beta\), \(\gamma\), \(\vartheta\), \(\psi\) speziell die betreffenden Bestimmungsstücke für den Punkt \(\mathfrak{p}\) verstehen und die Veränderungen dieser Größen beim Übergang zu einem anderen Punkte auf \(\mathfrak{F}\) durch Vorsetzen von \(\Delta\) andeuten; ferner sollen \(\Delta\xi\), \(\Delta\eta\), \(\Delta\zeta\) die Werte der Ausdrücke \Go{or-eq-702-11}{(11)} bedeuten, wenn darin \(\Delta x\), \(\Delta y\), \(\Delta z\) an die Stelle von \(x\), \(y\), \(z\) treten. Dann gilt auf \(\mathfrak{F}\) in einer gewissen Umgebung von \(\mathfrak{p}\) für \(\Delta\zeta\) eine Entwicklung nach Potenzen von \(\Delta\xi\), \(\Delta\eta\):
\[\Delta\zeta=-\frac{1}{2}(\mathrm{P}\Delta\xi^2+2\Sigma\Delta\xi\Delta\eta+\mathrm{T}\Delta\eta^2)+(\Delta\xi,\Delta\eta)_3+\cdots;\]
darin bilden die quadratischen Glieder eine definite negative Form, es ist also \(\mathrm{P}>0\), \(\mathrm{P}\mathrm{T}-\Sigma^2>0\). Wir können alsdann, da \(\mathrm{P}\mathrm{T}-\Sigma^2\neq 0\) ist, in einer gewissen Umgebung von \(\mathfrak{p}\) die Werte \(\Delta\xi\), \(\Delta\eta\) durch \(\frac{\partial\Delta\zeta}{\partial\Delta\xi}\) und \(\frac{\partial\Delta\zeta}{\partial\Delta\eta}\) ausdrücken, welche letzteren Größen sich sofort mittels \(\Delta\alpha\), \(\Delta\beta\), \(\Delta\gamma\) darstellen lassen. Daraus erkennen wir, daß die Koordinaten \(x\), \(y\), \(z\) des Punktes \(\mathfrak{p}\) von \(\mathfrak{F}\), wo die äußere Normale die Richtung \(\alpha\), \(\beta\), \(\gamma\) hat, und weiter der zugehörige Wert \(H(\alpha,\beta,\gamma)\) \emph{analytische} Funktionen der Größen \(\alpha\), \(\beta\), \(\gamma\) auf \(\mathfrak{E}\) sind.

\NFolio{MK26}{454}Da die Ebene \Go{or-eq-703-12}{(12)} Tangentialebene an \(\mathfrak{F}\) ist, haben wir
\[\EqKey{or-eq-704-13}\alpha\frac{\partial x}{\partial\vartheta}+\beta\frac{\partial y}{\partial\vartheta}+\gamma\frac{\partial z}{\partial\vartheta}=0, \quad \frac{1}{\sin\vartheta}\left(\alpha\frac{\partial x}{\partial\psi}+\beta\frac{\partial y}{\partial\psi}+\gamma\frac{\partial z}{\partial\psi}\right)=0, \tag{13}\]
und mit Rücksicht hierauf folgen aus den allgemeinen Formeln \Go{or-eq-702-11}{(11)} zur Bestimmung der Koordinaten \(x\), \(y\), \(z\) des Punktes \(\mathfrak{p}\) die Gleichungen:
\[\EqKey{or-eq-704-14}\xi=\frac{\partial H(\vartheta,\psi)}{\partial\vartheta}, \quad \eta=\frac{1}{\sin\vartheta}\frac{\partial H(\vartheta,\psi)}{\partial\psi}, \quad \zeta=H(\vartheta,\psi). \tag{14}\]

13. Um nun das Volumen \(V\) des Körpers \(\mathfrak{K}\) auszudrücken, zerlegen wir die Kugelfläche \(\mathfrak{E}\) in Flächenelemente \(d\omega=\sin\vartheta d\vartheta d\psi\); jedem Element \(d\omega\) entspricht als Abbild durch parallele Normalen ein Element \(df\) auf der Fläche \(\mathfrak{F}\), und wir konstruieren jedesmal die Pyramide mit dem Nullpunkt \(\mathfrak{o}\) als Spitze und dem Element \(df\) als Grundfläche; die Höhe dieser Pyramide, mit gewissem Vorzeichen genommen, ist \(=H(\alpha,\beta,\gamma)\) und ihr Volumen mit demselben Vorzeichen daher
\[\EqKey{or-eq-705-15}\frac{1}{3}Hdf=\frac{1}{3}\left|x,\frac{\partial x}{\partial\vartheta},\frac{\partial x}{\partial\psi}\right|d\vartheta d\psi. \tag{15}\]
(Wir bezeichnen hier und weiterhin eine dreireihige Determinante, in welcher die Glieder der ersten Reihe von der Koordinate \(x\) abhängen und die der zweiten und dritten in der entsprechenden Weise mit Hülfe des Zeichens \(y\) bez. \(z\) darzustellen sind, einfach durch Angabe bloß der ersten Reihe). Der Körper \(\mathfrak{K}\) ist nun derart das Aggregat aller jener Elementarpyramiden, daß sein Volumen genau
\[\EqKey{or-eq-705-16}V=\frac{1}{3}\int Hdf=\frac{1}{3}\int\int\left|x,\frac{\partial x}{\partial\vartheta},\frac{\partial x}{\partial\psi}\right|d\vartheta d\psi \tag{16}\]
wird, wo die Integrale über die ganze Fläche \(\mathfrak{F}\), bez. die ganze Kugelfläche \(\mathfrak{E}\) zu erstrecken sind.

14. Wir setzen jetzt
\[\begin{gathered}\alpha\frac{\partial^{2}x}{\partial\vartheta^{2}}+\beta\frac{\partial^{2}y}{\partial\vartheta^{2}}+\gamma\frac{\partial^{2}z}{\partial\vartheta^{2}}=-R, \quad \frac{1}{\sin\vartheta}\left(\alpha\frac{\partial^{2}x}{\partial\vartheta\partial\psi}+\beta\frac{\partial^{2}y}{\partial\vartheta\partial\psi}+\gamma\frac{\partial^{2}z}{\partial\vartheta\partial\psi}\right)=-S, \\ \frac{1}{\sin^{2}\vartheta}\left(\alpha\frac{\partial^{2}x}{\partial\psi^{2}}+\beta\frac{\partial^{2}y}{\partial\psi^{2}}+\gamma\frac{\partial^{2}z}{\partial\psi^{2}}\right)=-T.\end{gathered}\]
Durch Differentiation der zwei Gleichungen \Go{or-eq-704-13}{(13)} einmal nach \(\vartheta\), einmal nach \(\psi\) erhalten wir noch die Beziehungen
\[\begin{aligned}R&=\alpha_1\frac{\partial x}{\partial\vartheta}+\beta_1\frac{\partial y}{\partial\vartheta}+\gamma_1\frac{\partial z}{\partial\vartheta}, \quad S=\frac{1}{\sin\vartheta}\left(\alpha_1\frac{\partial x}{\partial\psi}+\beta_1\frac{\partial y}{\partial\psi}+\gamma_1\frac{\partial z}{\partial\psi}\right), \\ S&=\alpha_2\frac{\partial x}{\partial\vartheta}+\beta_2\frac{\partial y}{\partial\vartheta}+\gamma_2\frac{\partial z}{\partial\vartheta}, \quad T=\frac{1}{\sin\vartheta}\left(\alpha_2\frac{\partial x}{\partial\psi}+\beta_2\frac{\partial y}{\partial\psi}+\gamma_2\frac{\partial z}{\partial\psi}\right).\end{aligned}\]
Nun gilt
\[\Delta x=\frac{\partial x}{\partial\vartheta}\Delta\vartheta+\frac{\partial x}{\partial\psi}\Delta\psi+\frac{1}{2}\left(\frac{\partial^{2}x}{\partial\vartheta^{2}}\Delta\vartheta^{2}+2\frac{\partial^{2}x}{\partial\vartheta\partial\psi}\Delta\vartheta\Delta\psi+\frac{\partial^{2}x}{\partial\psi^{2}}\Delta\psi^{2}\right)+\cdots,\cdots;\] \NFolio{MK26}{455}aus den Gleichungen \Go{or-eq-702-11}{(11)} gewinnen wir dann mit Rücksicht auf die letzten Ausdrücke und auf \Go{or-eq-704-13}{(13)}:
\[\begin{gathered}\Delta\xi=R\Delta\vartheta+S\sin\vartheta\Delta\psi+\cdots, \quad \Delta\eta=S\Delta\vartheta+T\sin\vartheta\Delta\psi+\cdots, \\ \Delta\zeta=-\frac{1}{2}(R\Delta\vartheta^{2}+2S\sin\vartheta\Delta\vartheta\Delta\psi+T\sin^{2}\vartheta\Delta\psi^{2})+\cdots,\end{gathered}\]
und hieraus geht durch Elimination von \(\Delta\vartheta\) und \(\Delta\psi\) eine Entwicklung
\[\Delta\zeta=-\frac{1}{2}\left(\frac{T\Delta\xi^{2}-2S\Delta\xi\Delta\eta+R\Delta\eta^{2}}{RT-S^{2}}\right)+(\Delta\xi,\Delta\eta)_3+\cdots\]
hervor.

Wir entnehmen daraus für die in 12. benutzten Größen \(\mathrm{P}\), \(\Sigma\), \(\mathrm{T}\):
\[\mathrm{P}=\frac{T}{RT-S^{2}}, \quad \Sigma=\frac{-S}{RT-S^{2}}, \quad \mathrm{T}=\frac{R}{RT-S^{2}},\]
sodaß
\[RT-S^{2}=\frac{1}{\mathrm{P}\mathrm{T}-\Sigma^{2}}\]
\emph{das Produkt},
\[R+T=\frac{\mathrm{P}+\mathrm{T}}{\mathrm{P}\mathrm{T}-\Sigma^{2}}\]
\emph{die Summe der Hauptkrümmungsradien} der Fläche \(\mathfrak{F}\) im Punkte \(\mathfrak{p}\) darstellen, während von \(\frac{2S}{R-T}\) die Neigung der Krümmungskurven auf \(\mathfrak{F}\) durch \(\mathfrak{p}\) gegen die Richtungen \(\alpha_1\), \(\beta_1\), \(\gamma_1\); \(\alpha_2\), \(\beta_2\), \(\gamma_2\) abhängt.

Von den Relationen \Go{or-eq-704-14}{(14)} ausgehend, erhalten wir folgende Ausdrücke für \(R\), \(S\), \(T\) allein durch die Funktion \(H=H(\vartheta,\psi)\):
\[\EqKey{or-eq-708-17}\left\{\begin{aligned}R&=\frac{\partial^{2}H}{\partial\vartheta^{2}}+H, \\ S&=\frac{1}{\sin\vartheta}\frac{\partial^{2}H}{\partial\vartheta\partial\psi}-\frac{\cos\vartheta}{\sin^{2}\vartheta}\frac{\partial H}{\partial\psi}, \\ T&=\frac{1}{\sin^{2}\vartheta}\frac{\partial^{2}H}{\partial\psi^{2}}+\frac{\cos\vartheta}{\sin\vartheta}\frac{\partial H}{\partial\vartheta}+H.\end{aligned}\right. \tag{17}\]
Dabei wird immer \(R>0\), \(RT-S^{2}>0\), und in diesen Ungleichungen sind bereits die allgemeinen Bedingungen \Go{or-eq-678-1}{(1)}--\Go{or-eq-678-4}{(4)} für die Stützebenenfunktion \(H\) völlig eingeschlossen.

Setzen wir die Determinante \(\left|x,\frac{\partial x}{\partial\vartheta},\frac{\partial x}{\partial\psi}\right|\) zu ihrer linken Seite mit der Determinante \(1\) der Substitution \Go{or-eq-702-11}{(11)} zusammen, so finden wir sie \(=H(RT-S^{2})\sin\vartheta\), sodaß aus \Go{or-eq-705-15}{(15)}:
\[\EqKey{or-eq-709-18}df=(RT-S^{2})d\omega \tag{18}\]
und aus \Go{or-eq-705-16}{(16)}:
\[V=\frac{1}{3}\int H(RT-S^{2})d\omega \tag{19}\]
hervorgeht.

\NFolio{MK26}{456}\emph{Das Volumen \(V\) erscheint hiernach als ein gewisser homogener Ausdruck dritten Grades in den Werten \(H(\vartheta,\psi)\).}

15. Ist ein konvexer Körper \(\mathfrak{K}\) die Grenze einer unendlichen Reihe vollkommener Ovaloide \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\cdots\), so konvergieren die Volumina dieser Ovaloide nach dem Volumen von \(\mathfrak{K}\). Man erschließt diese Tatsache ganz allein mit Hülfe des Umstandes, daß, wenn ein Ovaloid ein anderes in sich enthält, das erstere stets ein größeres Volumen besitzt. Ferner konvergieren die Koordinaten der Schwerpunkte von \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\cdots\) nach den Koordinaten des Schwerpunktes von \(\mathfrak{K}\).

\Head{\SecKey{15-s4}\HeadMark{15-h712}{§ 4. Scharen konvexer Körper. Gemischtes Volumen dreier Körper}§ 4.\NL Scharen konvexer Körper. Gemischtes Volumen dreier Körper.}
16. Sind \(H_1\), \(H_2\), \(\cdots\) \(H_m\) die Stützebenenfunktionen von \(m\) konvexen Körpern \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\cdots\) \(\mathfrak{K}_m\), so genügt die Funktion
\[H(u,v,w)=t_1H_1(u,v,w)+t_2H_2(u,v,w)+\cdots+t_mH_m(u,v,w),\]
wenn die Parameter \(t_1\), \(t_2\), \(\cdots\) \(t_m\) sämtlich \(\geqq 0\), aber nicht durchweg \(=0\) sind, stets ebenfalls allen Bedingungen \Go{or-eq-678-1}{(1)}--\Go{or-eq-678-4}{(4)} in \Go{or-15-s1}{§ 1} und bildet daher wiederum die Stützebenenfunktion eines konvexen Körpers. Diesen Körper bezeichnen wir durch
\[\EqKey{or-eq-713-20}\mathfrak{K}=t_1\mathfrak{K}_1+t_2\mathfrak{K}_2+\cdots+t_m\mathfrak{K}_m \tag{20}\]
und die Gesamtheit aller in solcher Weise aus gegebenen Grundkörpern \(\mathfrak{K}_i\) herzuleitenden Körper \(\mathfrak{K}\) nennen wir eine \emph{Schar konvexer Körper.}

17. Sind \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\cdots\) \(\mathfrak{K}_m\) \emph{vollkommene Ovaloide}, so gilt das gleiche von jedem Körper \(\mathfrak{K}\) der Schar \Go{or-eq-713-20}{(20)}. Bezeichnen wir die Punkte auf den Begrenzungen von \(\mathfrak{K}\), \(\mathfrak{K}_i\), in welchen eine bestimmte (und die nämliche) äußere Normale \(\alpha\), \(\beta\), \(\gamma\) vorhanden ist, mit \(x\), \(y\), \(z\); \(x_i\), \(y_i\), \(z_i\), so finden wir auf Grund der Gleichungen \Go{or-eq-704-14}{(14)} die Beziehungen gültig:
\[\EqKey{or-eq-714-21}x=t_1x_1+t_2x_2+\cdots+t_nx_n\Sic{51},\cdots. \tag{21}\]
Stellen wir nun das Volumen \(V\) von \(\mathfrak{K}\) gemäß der Formel \Go{or-eq-705-16}{(16)} dar, so resultiert mit Rücksicht auf diese Gleichungen \Go{or-eq-714-21}{(21)} für \(V\) ein homogener Ausdruck dritten Grades in den Parametern \(t_i\):
\[\EqKey{or-eq-714-22}V=\sum V_{jkl}t_jt_kt_l \quad (j,k,l=1,2,\cdots m); \tag{22}\]
die Koeffizienten \(V_{jkl}\) mit nicht lauter gleichen Indizes denken wir uns dabei so eingeführt, daß sie bei Permutationen der Indizes sich nicht ändern. Ein jeder Koeffizient \(V_{jkl}\) ist allein von den drei zugehörigen Körpern \(\mathfrak{K}_j\), \(\mathfrak{K}_k\), \(\mathfrak{K}_l\) abhängig; wir bezeichnen ihn auch mit \(V(\mathfrak{K}_j,\mathfrak{K}_k,\mathfrak{K}_l)\) und nennen ihn das \emph{gemischte Volumen} der Körper \(\mathfrak{K}_j\), \(\mathfrak{K}_k\), \(\mathfrak{K}_l\).

\NFolio{MK26}{457}18. Betrachten wir nun das gemischte Volumen \(V_{123}=V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) dreier vollkommener Ovaloide \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\). Schreiben wir
\[J_{123}=\frac{1}{3}\int\int\left|x_1,\frac{\partial x_2}{\partial\vartheta},\frac{\partial x_3}{\partial\psi}\right|d\vartheta d\psi\]
und definieren die analogen Ausdrücke für die Permutationen der Indizes \(1\), \(2\), \(3\), so ist
\[6V_{123}=(J_{123}+J_{132})+(J_{231}+J_{213})+(J_{312}+J_{321}).\]
Nun gilt
\[\begin{aligned}\frac{1}{3}\int\int\frac{\partial}{\partial\vartheta}\left|x_1,x_2,\frac{\partial x_3}{\partial\psi}\right|d\vartheta d\psi&=J_{123}-J_{213}+\frac{1}{3}\int\int\left|x_1,x_2,\frac{\partial^{2}x_3}{\partial\vartheta\partial\psi}\right|d\vartheta d\psi, \\ \frac{1}{3}\int\int\frac{\partial}{\partial\psi}\left|x_1,x_2,\frac{\partial x_3}{\partial\vartheta}\right|d\vartheta d\psi&=J_{231}-J_{132}+\frac{1}{3}\int\int\left|x_1,x_2,\frac{\partial^{2}x_3}{\partial\vartheta\partial\psi}\right|d\vartheta d\psi.\end{aligned}\]
Die linken Seiten in diesen zwei Gleichungen sind gleich Null, weil die Integranden Differentialquotienten nach \(\vartheta\), bez. \(\psi\) sind und die Integrationen sich über die ganze Kugelfläche \(\mathfrak{E}\) erstrecken. Durch Subtraktion der damit hervorgehenden Relationen folgt nun
\[\EqKey{or-eq-715-23}J_{123}+J_{132}=J_{231}+J_{213}, \tag{23}\]
und durch cyklische Vertauschung von \(1\), \(2\), \(3\) hier finden wir weiter diese Ausdrücke \(=J_{312}+J_{321}\), sodaß sich
\[V_{123}=\frac{1}{2}(J_{123}+J_{132})\]
herausstellt.

Multiplizieren wir in \(J_{123}\) die Determinante \(\left|x_1,\frac{\partial x_2}{\partial\vartheta},\frac{\partial x_3}{\partial\psi}\right|\) zur linken Seite mit der Determinante \(1\) der Substitution \Go{or-eq-702-11}{(11)}, und bezeichnen wir die den Formeln \Go{or-eq-708-17}{(17)} gemäß herzustellenden Ausdrücke \(R\), \(S\), \(T\) für \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) mit den entsprechenden Indizes, so entsteht
\[J_{123}=\frac{1}{3}\int H_1(R_2T_3-S_2S_3)d\omega;\]
analog drücken wir \(J_{132}\) aus, und wir erhalten endlich
\[\EqKey{or-eq-716-24}V_{123}=\frac{1}{6}\int H_1(R_2T_3-2S_2S_3+T_2R_3)d\omega. \tag{24}\]
\emph{Nach der Gleichung} \Go{or-eq-715-23}{(23)} \emph{besteht für diesen Ausdruck die wichtige Eigenschaft, daß er bei beliebigen Permutationen von \(1\), \(2\), \(3\) seinen Wert nicht ändert.}

19. Wir knüpfen an diese Formel einige einfache Bemerkungen an. Die Größen \(R_3\), \(S_3\), \(T_3\) bleiben bei einer Translation von \(\mathfrak{K}_3\) ungeändert, mithin bleibt dabei auch \(V_{123}\) ungeändert, und da \(V_{123}=V_{231}=V_{132}\) ist, so folgt allgemein:

\NFolio{MK26}{458}\emph{Der Wert \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) bleibt bei beliebigen Translationen der einzelnen Körper \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) ungeändert.}

Der Ausdruck \(R_2T_3-2S_2S_3+T_2R_3\) ist als die Simultaninvariante zweier positiver binärer quadratischer Formen stets \(>0\). Hat \(\mathfrak{K}_1\) den Nullpunkt im Inneren liegen (was sich stets durch eine Translation von \(\mathfrak{K}_1\) hervorrufen läßt), so ist durchweg \(H_1(\vartheta,\psi)>0\) und also dann auch \(V_{123}>0\). Mit Rücksicht auf den eben bewiesenen Satz gilt daher allgemein:

\emph{Die Größe \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) ist stets \(>0\).}

Ist der Körper \(\mathfrak{K}_1\) in einem anderen vollkommenen Ovaloide \(\mathfrak{K}_1^{*}\) mit der Stützebenenfunktion \(H_1^{*}\) enthalten, so gilt stets \(H_1(\vartheta,\psi)\leqq H_1^{*}(\vartheta,\psi)\) und entnehmen wir aus \Go{or-eq-716-24}{(24)}:
\[V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\leqq V(\mathfrak{K}_1^{*},\mathfrak{K}_2,\mathfrak{K}_3). \tag{25}\]
Endlich bemerken wir die Regel: Ist \(t\) ein positiver Faktor, so gilt
\[\EqKey{or-eq-721-26}V(t\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)=tV(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3). \tag{26}\]

20. Sind die Körper \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) mit einem und demselben Körper \(\mathfrak{K}\) identisch, so wird \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) das \emph{Volumen} von \(\mathfrak{K}\).

Die Stützebenenfunktion der Kugel \(\mathfrak{G}(x^{2}+y^{2}+z^{2}\leqq 1)\) ist für die Systeme \(\alpha\), \(\beta\), \(\gamma\) auf \(\mathfrak{E}\) konstant \(=1\). Beziehen sich \(H\), \(R\), \(S\), \(T\) auf ein vollkommenes Ovaloid \(\mathfrak{K}\) und bezeichnen wir das Oberflächenelement dieses Körpers mit \(df\), seine ganze \emph{Oberfläche} mit \(O\), so folgt daher aus \Go{or-eq-716-24}{(24)}:
\[3V(\mathfrak{G},\mathfrak{K},\mathfrak{K})=\int(RT-S^{2})d\omega=\int df=O, \tag{27}\]
und durch \Go{or-eq-715-23}{(23)} gelangen wir noch zu dem Ausdrucke
\[O=3V(\mathfrak{K},\mathfrak{G},\mathfrak{K})=\frac{1}{2}\int H(R+T)d\omega. \tag{28}\]
Andrerseits wird
\[3V(\mathfrak{G},\mathfrak{G},\mathfrak{K})=\frac{1}{2}\int(R+T)d\omega=\int\frac{\frac{1}{2}(R+T)}{RT-S^{2}}df; \tag{29}\]
die Größe \(\frac{\frac{1}{2}(R+T)}{RT-S^{2}}\) hier bedeutet die mittlere Krümmung am Flächenelement \(df\) und können wir danach \(3V(\mathfrak{G},\mathfrak{G},\mathfrak{K})\) als \emph{das Integral der mittleren Krümmung} von \(\mathfrak{K}\) bezeichnen. Wir haben dann noch die Beziehung
\[3V(\mathfrak{G},\mathfrak{G},\mathfrak{K})=3V(\mathfrak{K},\mathfrak{G},\mathfrak{G})=\int Hd\omega. \tag{30}\]

21. Sind \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\cdots\) \(\mathfrak{K}_m\) beliebige konvexe Körper, so können wir nach \Go{or-15-s2}{§ 2} jeden dieser Körper \(\mathfrak{K}_i\) als Grenze einer Reihe vollkommener \NFolio{MK26}{459}Ovaloide \(\mathfrak{Q}_i\) darstellen. Auf Grund der in 19. abgeleiteten Regeln läßt sich dann zeigen, daß dabei ein jeder Ausdruck \(V(\mathfrak{Q}_j,\mathfrak{Q}_k,\mathfrak{Q}_l)\) immer nach einer bestimmten, von der Wahl der annähernden Ovaloide unabhängigen Grenze konvergiert, die wir mit \(V(\mathfrak{K}_j,\mathfrak{K}_k,\mathfrak{K}_l)\) bezeichnen und das \emph{gemischte Volumen von} \(\mathfrak{K}_j\), \(\mathfrak{K}_k\), \(\mathfrak{K}_l\) nennen. Es übertragen sich dann alle Regeln aus 19. und die Entwicklung \Go{or-eq-714-22}{(22)} sofort auf beliebige konvexe Körper.

Für die gemischten Volumina bestehen einige fundamentale Ungleichungen, die in dem Satze gipfeln, daß irgend drei Körper vom Volumen \(1\) stets ein gemischtes Volumen \(\geqq 1\) ergeben. Als Vorbereitung zum Nachweis dieser Ungleichungen behandeln wir zunächst die entsprechenden Fragen für die Ebene.

\Head{\SecKey{15-s5}\HeadMark{15-h726}{§ 5. Ovale. Gemischter Flächeninhalt zweier Ovale}§ 5.\NL Ovale. Gemischter Flächeninhalt zweier Ovale.}
22. Wir betrachten jetzt Figuren in einer Ebene \(z=\text{const.}\) Es sei \(H(u,v)\) eine reelle Funktion zweier reeller Argumente mit den Eigenschaften:
\[\begin{aligned}&H(0,0)=0, \quad H(tu,tv)=tH(u,v), \quad \text{wenn } t>0 \text{ ist}, \\ &H(u_1+u_2,v_1+v_2)\leqq H(u_1,v_1)+H(u_2,v_2), \\ &H(u,v)+H(-u,-v)>0, \quad \text{wenn } u,v\neq 0,0 \text{ ist}.\end{aligned}\]
Den durch die sämtlichen Ungleichungen
\[ux+vy\leqq H(u,v)\]
für alle möglichen Systeme \(u\), \(v\) definierten Bereich \(\mathfrak{F}\) von Punkten \(x\), \(y\) in der Ebene \(z=\text{const.}\) bezeichnen wir als ein \emph{Oval} in dieser Ebene, und wir nennen \(H(u,v)\) die \emph{Stützgeradenfunktion} dieses Ovals. Jedem solchen Oval \(\mathfrak{F}\) kommt ein bestimmter Flächeninhalt, ferner ein bestimmter Schwerpunkt zu; der Schwerpunkt wird stets ein innerer Punkt des Ovals.

Ist \(s\) ein positiver Wert \(>0\), so stellt \(sH(u,v)\) wieder die Stützgeradenfunktion eines Ovals vor, das wir dann \(s\mathfrak{F}\) nennen.

23. Wir bezeichnen ein Oval \(\mathfrak{F}\) als ein \emph{vollkommenes Oval}, wenn die Begrenzung von \(\mathfrak{F}\) durch eine \emph{analytische} Gleichung in \(x\), \(y\) gegeben ist und in jedem Punkte eine \emph{bestimmte} und immer nur eine \emph{Berührung erster Ordnung} eingehende \emph{Tangente} hat.

Ist \(\mathfrak{F}\) ein beliebiges Oval mit dem Nullpunkt als Schwerpunkt, und \(\varepsilon\) eine beliebige positive Größe, so kann man stets ein vollkommenes Oval \(\mathfrak{F}^{*}\), ebenfalls mit dem Nullpunkte als Schwerpunkt, finden, welches \(\mathfrak{F}\) enthält und selbst ganz in \((1+\varepsilon)\mathfrak{F}\) enthalten ist. Jedes Oval kann als \emph{Grenze} vollkommener Ovale mit dem nämlichen Schwerpunkt dargestellt werden.

\NFolio{MK26}{460}24. Es sei \(\mathfrak{F}\) ein vollkommenes Oval, \(H(u,v)\) seine Stützgeradenfunktion. Wir bezeichnen mit \(\alpha\), \(\beta\) die Koordinaten eines Punktes der Kreislinie \(x^{2}+y^{2}=1\) bez. die Richtung von \(x=0\), \(y=0\) nach diesem Punkte, führen \(\alpha=\cos\vartheta\), \(\beta=\sin\vartheta\), \(0\leqq\vartheta\leqq 2\pi\) ein und schreiben \(H(\alpha,\beta)=H(\vartheta)=H\). Der Krümmungsradius der Begrenzung von \(\mathfrak{F}\) in einem Punkte \(\mathfrak{p}\), wo die äußere Normale die Richtung \((\alpha,\beta)\) hat, wird \(R=H+\frac{\partial^{2}H}{\partial\vartheta^{2}}\) und der Flächeninhalt von \(\mathfrak{F}\) bekommt den Ausdruck:
\[\EqKey{or-eq-731-31}F=\frac{1}{2}\int\limits_{0}^{2\pi}H\left(H+\frac{\partial^{2}H}{\partial\vartheta^{2}}\right)d\vartheta. \tag{31}\]

Wir haben nun in Bezug auf den Flächeninhalt\Sic{52} \(\mathfrak{F}\) noch einige Bemerkungen zu entwickeln, die bald Anwendung finden werden.

Es sei \(a\) der kleinste, \(A\) der größte Wert von \(x\) in \(\mathfrak{F}\) und bezeichnen wir für ein \(x\geqq a\) und \(\leqq A\) mit \(y(x)\) die Länge der zur \(y\)-Achse parallelen Sehne von \(\mathfrak{F}\), auf welcher der betreffende Abszissenwert \(x\) konstant ist. Die Funktion \(y(x)\) ist im Inneren des Intervalls \(a\leqq x\leqq A\) regulär und an den Grenzen nähert sie sich stetig dem Werte Null. \emph{Ferner ist darin \(\frac{dy}{dx}\) eine mit wachsendem \(x\) stets abnehmende Funktion.} Infolgedessen ist weiter insbesondere
\[\frac{\int\limits_{a}^{x}\frac{dy}{dx}dx}{\int\limits_{a}^{x}dx}=\frac{y}{x-a}\]
eine stets abnehmende und analog \(\frac{y}{A-x}\) eine stets wachsende Funktion von \(x\).

Der Flächeninhalt \(F\) von \(\mathfrak{F}\) besitzt nun auch den Ausdruck
\[\EqKey{or-eq-734-32}F=\int\limits_{a}^{A}y(x)dx. \tag{32}\]

Setzen wir, wenn \(a\leqq x\leqq A\) ist,
\[\int\limits_{a}^{x}y(x)dx=\tau F,\]
so ist \(\tau=\tau(x)\) eine solche Funktion der oberen Grenze \(x\) dieses Integrals, welche \emph{kontinuierlich} von \(0\) bis \(1\) \emph{zunimmt}, während \(x\) von \(a\) bis \(A\) läuft, und \emph{können wir} daher \emph{umgekehrt die obere Grenze dieses Integrals als eine} \NFolio{MK26}{461}\emph{bestimmte Funktion \(x(\tau)\) des Wertes \(\tau\) im Intervalle \(0\leqq\tau\leqq 1\) einführen.} Dabei gilt
\[y\frac{dx}{d\tau}=F, \quad \frac{d(y^{2})}{d\tau}=2F\frac{dy}{dx}.\]
Nach der zweiten Gleichung hier wird \(\frac{d(y^{2})}{d\tau}\) eine mit wachsendem \(\tau\) stets abnehmende Funktion von \(\tau\); infolgedessen ist weiter \(\frac{y^{2}}{\tau}\) eine stets abnehmende, \(\frac{y^{2}}{1-\tau}\) eine stets zunehmende Funktion von \(\tau\).

Die Länge der Sehne \(\mathfrak{b}\mathfrak{c}\) von \(\mathfrak{F}\) auf der Geraden \(x=\frac{a+A}{2}\), also \(y\left(\frac{a+A}{2}\right)\), sei \(=h\). Die Tangenten an \(\mathfrak{F}\) in den Endpunkten dieser Sehne bilden mit den Geraden \(x=a\) und \(x=A\) ein Trapez, welches \(\mathfrak{F}\) ganz in sich enthält; also folgt
\[\EqKey{or-eq-736-33}(A-a)h\geqq F. \tag{33}\]
Andrerseits enthält \(\mathfrak{F}\) das Dreieck \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\) mit jener Sehne \(\mathfrak{b}\mathfrak{c}\) als Basis und der Spitze in dem Punkte \(\mathfrak{a}\) von \(\mathfrak{F}\), für den \(x=a\) ist; daher gilt
\[\frac{1}{4}(A-a)h<\tau\left(\frac{a+A}{2}\right)F,\]
woraus mit Rücksicht auf \Go{or-eq-736-33}{(33)} nun \(\tau\left(\frac{a+A}{2}\right)<\frac{1}{4}\Sic{53}\) hervorgeht; analog finden wir \(\tau\left(\frac{a+A}{2}\right)>\frac{3}{4}\Sic{54}\).

Für einen Wert \(\tau>\frac{3}{4}\) fällt danach stets \(x(\tau)>\frac{a+A}{2}\) aus; da \(\frac{y}{A-x}\) und \(\frac{y^{2}}{1-\tau}\) mit wachsendem \(x\) bez. \(\tau\) zunehmen, haben wir alsdann
\[\frac{y}{A-x}>\frac{h}{\frac{1}{2}(A-a)}, \quad (1-\tau)F=\int\limits_{x}^{A}ydx>\frac{(A-x)^{2}h}{A-a},\]
woraus mit Rücksicht auf \Go{or-eq-736-33}{(33)} sich
\[\EqKey{or-eq-737-34}A-x(\tau)<(A-a)\sqrt{1-\tau} \tag{34}\]
ergibt, und erhalten wir andrerseits
\[\EqKey{or-eq-737-35}\frac{y^{2}}{1-\tau}>\frac{h^{2}}{1-\tau\left(\frac{a+A}{2}\right)}>\frac{4}{3}h^{2}, \quad \frac{y^{2}}{\tau}>\frac{4}{3}\frac{(1-\tau)}{\tau}\frac{F^{2}}{(A-a)^{2}} \tag{35}\]

Nehmen wir an, der Schwerpunkt von \(\mathfrak{F}\) liege im Nullpunkte, so führt die Betrachtung der \(x\)-Koordinate des Schwerpunktes zur Gleichung
\[0=\frac{1}{F}\int\limits_{a}^{A}xydx=\int\limits_{0}^{1}xd\tau,\] \NFolio{MK26}{462}woraus durch partielle Integration
\[\EqKey{or-eq-738-36}A=\int\limits_{a}^{A}\tau dx, \quad A=F\int\limits_{0}^{1}\frac{\tau d\tau}{y} \tag{36}\]
folgt. Zerlegen wir \(\mathfrak{F}\) in die Dreiecke mit \(\mathfrak{a}\) als Spitze und den einzelnen Bogenelementen des Umfangs von \(\mathfrak{F}\) als Grundlinien, so ist für den Schwerpunkt eines jeden dieser Dreiecke offenbar \(A-x>\frac{1}{3}(A-a)\) und muß die gleiche Relation daher auch für den Schwerpunkt von \(\mathfrak{F}\) selbst gelten, d. h. wir haben
\[\EqKey{or-eq-738-37}A>\frac{A-a}{3}. \tag{37}\]

25. Es seien \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) zwei beliebige Ovale und \(H_1(u,v)\), \(H_2(u,v)\) ihre Stützgeradenfunktionen; alsdann bildet \((1-t)H_1(u,v)+tH_2(u,v)\), wenn \(t>0\) und \(<1\) ist, immer ebenfalls die Stützgeradenfunktion eines Ovals, das mit \(\mathfrak{F}=(1-t)\mathfrak{F}_1+t\mathfrak{F}_2\) bezeichnet werde. Dieser Herstellung von \(\mathfrak{F}\) steht folgende Erzeugungsweise desselben Ovals dual gegenüber. Man verbinde jeden Punkt \(\mathfrak{f}_1\) von \(\mathfrak{F}_1\) mit jedem Punkte \(\mathfrak{f}_2\) von \(\mathfrak{F}_2\) und teile immer die Verbindungsstrecke \(\mathfrak{f}_1\mathfrak{f}_2\) in einem Punkte \(\mathfrak{f}\) so, daß
\[\mathfrak{f}=(1-t)\mathfrak{f}_1+t\mathfrak{f}_2\]
ist (d. h. daß die Längen der Strecken \(\mathfrak{f}_1\mathfrak{f}\) und \(\mathfrak{f}\mathfrak{f}_2\) sich wie \(t:1-t\) verhalten). Die Menge aller verschiedenen Punkte \(\mathfrak{f}\), die auf diese Weise gefunden werden, bildet dann genau den Bereich des Ovals \(\mathfrak{F}\). Bei dieser Konstruktion von \(\mathfrak{F}\) denken wir uns zweckmäßig \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) in zwei verschiedenen Ebenen \(z=\text{const.}\), etwa \(\mathfrak{F}_1\) in \(z=0\) und \(\mathfrak{F}_2\) in \(z=1\) gelegen; alsdann stellt \(\mathfrak{F}=(1-t)\mathfrak{F}_1+t\mathfrak{F}_2\) den Schnitt des kleinsten, die beiden Ovale \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) ganz enthaltenden konvexen Körpers mit der Ebene \(z=t\) vor.

Der Flächeninhalt des Ovals \(\mathfrak{F}\) besitzt einen Ausdruck
\[\EqKey{or-eq-740-38}F=(1-t)^{2}F_{11}+2(1-t)tF_{12}+t^{2}F_{22}, \tag{38}\]
wobei \(F_{11}\) den Flächeninhalt von \(\mathfrak{F}_1\), \(F_{22}\) den von \(\mathfrak{F}_2\) und \(F_{12}\) eine weitere Konstante bedeutet, die wir den \emph{gemischten Flächeninhalt} von \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) nennen. \(F_{12}\) ändert sich nicht bei beliebigen Translationen von \(\mathfrak{F}_1\) oder von \(\mathfrak{F}_2\).

Sind \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) vollkommene Ovale, so finden wir, von der Formel \Go{or-eq-731-31}{(31)} ausgehend,
\[F_{12}=\frac{1}{2}\int\limits_{0}^{2\pi}H_1\left(H_2+\frac{\partial^{2}H_2}{\partial\vartheta^{2}}\right)d\vartheta=\frac{1}{2}\int\limits_{0}^{2\pi}H_2\left(H_1+\frac{\partial^{2}H_1}{\partial\vartheta^{2}}\right)d\vartheta,\]
worin \(H_1\) für \(H_1(\cos\vartheta,\sin\vartheta)\) und \(H_2\) für \(H_2(\cos\vartheta,\sin\vartheta)\) steht.

\NFolio{MK26}{463}Stellt \(\mathfrak{F}_2\) die Kreisfläche \(x^{2}+y^{2}\leqq 1\) vor, so ist \(H_2\) hier konstant \(=1\), \(F_{22}=\pi\) und wird \(2F_{12}\) die \emph{Länge des Umfangs} von \(\mathfrak{F}_1\).

26. Wir wollen nun den Satz beweisen, \emph{daß stets die Ungleichung gilt:}
\[\EqKey{or-eq-743-39}F_{12}\geqq\sqrt{F_{11}F_{22}}. \tag{39}\]
Diese Ungleichung ist gleichbedeutend mit folgender Beziehung für den in \Go{or-eq-740-38}{(38)} entwickelten Ausdruck \(F\):
\[\EqKey{or-eq-743-40}\sqrt{F}\geqq(1-t)\sqrt{F_{11}}+t\sqrt{F_{22}}. \tag{40}\]

Von besonderem Werte ist es, auch die Grenzfälle der Ungleichung \Go{or-eq-743-39}{(39)} mit aufzuklären. Wir werden den Zusatz gewinnen, \emph{daß in dieser Ungleichung dann und nur dann das Gleichheitszeichen eintritt, wenn \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) homothetisch sind} (d. h. aus einander durch Translation und Dilatation hervorgehen, mit einander ähnlich und ähnlich gelegen sind).

Wir denken uns der Einfachheit wegen den Schwerpunkt von \(\mathfrak{F}_1\) wie den von \(\mathfrak{F}_2\) im Nullpunkte gelegen (was stets durch Translation dieser Ovale zu erreichen ist). Alsdann sind \(H_1(\alpha,\beta)\) und \(H_2(\alpha,\beta)\) immer \(>0\). Auf der Kreislinie \(\alpha^{2}+\beta^{2}=1\) hat die daselbst stetige Funktion
\[\EqKey{or-eq-745-41}\frac{\sqrt{F_{11}}H_2(\alpha,\beta)}{\sqrt{F_{22}}H_1(\alpha,\beta)} \tag{41}\]
ein bestimmtes \emph{Maximum}, das wir \(D\) nennen. Dieser Wert hat die Bedeutung, daß das Oval \(\frac{1}{\sqrt{F_{22}}}\mathfrak{F}_2\) vom Flächeninhalt \(1\) im Oval \(\frac{s}{\sqrt{F_{11}}}\mathfrak{F}_1\) vom Flächeninhalt \(s^{2}\) enthalten ist, wenn \(s\geqq D\) ist, aber nicht ganz darin enthalten, wenn \(s<D\) ist. Sind \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) homothetisch, so decken sich die Ovale \(\frac{1}{\sqrt{F_{22}}}\mathfrak{F}_2\) und \(\frac{1}{\sqrt{F_{11}}}\mathfrak{F}_1\) und ist daher auch ihr gemischter Flächeninhalt \(=1\), also \(F_{12}=\sqrt{F_{11}F_{22}}\) und wird andrerseits \(D=1\).

Jetzt verfolgen wir die Annahme, daß \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) \emph{nicht homothetisch} sind. Alsdann muß \(D>1\) ausfallen. Wir werden nun eine Ungleichung aufstellen
\[\frac{F_{12}}{\sqrt{F_{11}F_{22}}}-1\geqq\Pi(D),\]
worin \(\Pi(D)\) eine stetige Funktion von \(D\) sein wird, die für ein \(D>1\) stets \(>0\) ist. Diese Beziehung setzt dann in Evidenz, daß stets \(F_{12}>\sqrt{F_{11}F_{22}}\) wird, wenn \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) nicht homothetisch sind.

\emph{Eine Beziehung von diesem Charakter mit einer stetigen Funktion \(\Pi(D)\) braucht offenbar nur für vollkommene Ovale erwiesen zu werden.} Durch unseren Hülfssatz in 23. über die Annäherung eines beliebigen Ovals durch vollkommene Ovale gilt sie dann sofort für alle Ovale.

\NFolio{MK26}{464}27. Es seien nunmehr \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) zwei vollkommene Ovale und sie seien nicht homothetisch. Wir drehen die Koordinatenachsen um den Nullpunkt derart, daß die positive \(x\)-Achse in eine solche Richtung fällt, wofür die Funktion \Go{or-eq-745-41}{(40)}\Sic{55} ihren größten Wert \(D\) erhält, d. h. also, wir nehmen
\[\EqKey{or-eq-748-42}\frac{\sqrt{F_{11}}H_2(1,0)}{\sqrt{F_{22}}H_1(1,0)}=D \tag{42}\]
an.

Es sei jetzt \(t\) irgend ein bestimmter Wert \(>0\) und \(<1\); wir gebrauchen für das Oval \(\mathfrak{F}=(1-t)\mathfrak{F}_1+t\mathfrak{F}_2\) die Zeichen \(a\), \(A\), \(y(x)\) in derselben Weise, wie sie für ein Oval \(\mathfrak{F}\) in 24. erklärt sind; die entsprechenden Größen für \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) bezeichnen wir mit \(a_1\), \(A_1\), \(y_1(x)\), \(a_2\), \(A_2\), \(y_2(x)\); insbesondere ist \(A_1=H_1(1,0)\), \(A_2=H_2(1,0)\). Alsdann bestehen für \(a\) und \(A\), den kleinsten bez. größten Wert von \(x\) in \(\mathfrak{F}\), die Ausdrücke
\[\EqKey{or-eq-749-43}a=(1-t)a_1+ta_2, \quad A=(1-t)A_1+tA_2. \tag{43}\]
Die Flächeninhalte von \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) stellen wir gemäß der Formel \Go{or-eq-734-32}{(32)} dar:
\[\EqKey{or-eq-749-44}F_{11}=\int\limits_{a_1}^{A_1}y_1(x)dx, \quad F_{22}=\int\limits_{a_2}^{A_2}y_2(x)dx. \tag{44}\]

Wir setzen nun, wenn \(a_1\leqq x_1\leqq A_1\), \(a_2\leqq x_2\leqq A_2\) ist,
\[\EqKey{or-eq-750-45}\int\limits_{a_1}^{x_1}y_1(x)dx=\tau F_{11}, \quad \int\limits_{a_2}^{x_2}y_2(x)dx=\tau F_{22} \tag{45}\]
und führen die oberen Grenzen dieser Integrale als Funktionen \(x_1(\tau)\), \(x_2(\tau)\) des Wertes \(\tau\) ein, der sich im Intervalle \(0\leqq\tau\leqq 1\) bewegt. Indem wir unter \(\tau\) in diesen beiden Funktionen ein und dasselbe Argument verstehen, wird ein gewisser Zusammenhang zwischen den zur \(y\)-Achse parallelen Sehnen von \(\mathfrak{F}_1\) und von \(\mathfrak{F}_2\) hergestellt\Fn{Die Idee dieser Zuordnung der parallelen Sehnen in zwei Ovalen nach dem Verhältnis der je zwei Flächenstücke, in welche sie die Ovale zerschneiden, rührt von Herrn H. \Sp{Brunn} her (vgl. \emph{Ovale und Eiflächen}, Inauguraldissertation, München, 1887, pag. 23).}.

Wir ziehen jetzt die in 25. angegebene Methode zur Erzeugung des Ovals \(\mathfrak{F}\) aus den Punkten von \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) heran und bringen sie zunächst auf die Punkte der Sehne \(\mathfrak{p}_1\mathfrak{q}_1\) von \(\mathfrak{F}_1\) auf der Geraden \(x=x_1(\tau)\) und der Sehne \(\mathfrak{p}_2\mathfrak{q}_2\) von \(\mathfrak{F}_2\) auf der Geraden \(x=x_2(\tau)\) in Anwendung; dadurch erkennen wir, daß zu \(\mathfrak{F}\) auf der Geraden
\[\EqKey{or-eq-751-46}x=(1-t)x_1(\tau)+tx_2(\tau) \tag{46}\] \NFolio{MK26}{465}jedenfalls alle diejenigen Punkte gehören müssen, welche diese Gerade aus dem Trapeze \(\mathfrak{p}_1\mathfrak{q}_1\mathfrak{q}_2\mathfrak{p}_2\) herausschneidet. Die Längen der Sehnen \(\mathfrak{p}_1\mathfrak{q}_1\) und \(\mathfrak{p}_2\mathfrak{q}_2\) sind \(y_1(x_1(\tau))\) bez. \(y_2(x_2(\tau))\); danach muß für die Länge \(y(x)\) der Sehne \(\mathfrak{p}\mathfrak{q}\) von \(\mathfrak{F}\) auf der durch \Go{or-eq-751-46}{(46)} angewiesenen Geraden jedenfalls die Ungleichung
\[\EqKey{or-eq-751-47}y(x)\geqq(1-t)y_1(x_1(\tau))+ty_2(x_2(\tau)) \tag{47}\]
gelten.

Für den Flächeninhalt \(F\) des Ovals \(\mathfrak{F}\) haben wir
\[F=\int\limits_{a}^{A}y(x)dx.\]
Nun wächst die durch \Go{or-eq-751-46}{(46)} gegebene Funktion \(x\) kontinuierlich und läuft nach \Go{or-eq-749-43}{(43)} in den Grenzen \(a\) bis \(A\), wenn \(\tau\) von \(0\) bis \(1\) zunimmt, und können wir sie daher als Variable in dieses Integral für \(F\) einführen. Schreiben wir zur Abkürzung \(x_1\), \(y_1\) und \(x_2\), \(y_2\) für \(x_1(\tau)\), \(y_1(x_1(\tau))\) und \(x_2(\tau)\), \(y_2(x_2(\tau))\) und machen von \Go{or-eq-751-47}{(47)} Gebrauch, so ergibt sich
\[F\geqq\int\limits_{0}^{1}((1-t)y_1+ty_2)\left((1-t)\frac{dx_1}{d\tau}+t\frac{dx_2}{d\tau}\right)d\tau.\]
Jetzt ziehen wir den Ausdruck \Go{or-eq-740-38}{(38)} für \(F\) heran und benutzen die Gleichungen \Go{or-eq-749-44}{(44)}; dadurch erhalten wir
\[2F_{12}\geqq\int\limits_{0}^{1}\left(y_1\frac{dx_2}{d\tau}+y_2\frac{dx_1}{d\tau}\right)d\tau.\]
Hier führen wir gemäß \Go{or-eq-750-45}{(45)}:
\[\frac{dx_1}{d\tau}=\frac{F_{11}}{y_1}, \quad \frac{dx_2}{d\tau}=\frac{F_{22}}{y_2}\]
ein, und wir erzielen endlich
\[\EqKey{or-eq-752-48}2\left(F_{12}-\sqrt{F_{11}F_{22}}\right)\geqq\int\limits_{0}^{1}\frac{\left(y_1\sqrt{F_{22}}-y_2\sqrt{F_{11}}\right)^{2}}{y_1y_2}d\tau. \tag{48}\]

Andrerseits haben wir der Formel \Go{or-eq-738-36}{(36)} zufolge:
\[A_1=F_{11}\int\limits_{0}^{1}\frac{\tau d\tau}{y_1}, \quad A_2=F_{22}\int\limits_{0}^{1}\frac{\tau d\tau}{y_2},\]
mithin
\[\EqKey{or-eq-753-49}\int\limits_{0}^{1}\frac{y_1\sqrt{F_{22}}-y_2\sqrt{F_{11}}}{y_1y_2}\tau d\tau=\frac{A_2}{\sqrt{F_{22}}}-\frac{A_1}{\sqrt{F_{11}}}=(D-1)\frac{A_1}{\sqrt{F_{11}}}>0. \tag{49}\]

\NFolio{MK26}{466}Mit Hülfe der letzteren Beziehung suchen wir eine positive untere Grenze für das Integral auf der rechten Seite in \Go{or-eq-752-48}{(48)} herzuleiten; dabei entsteht eine Schwierigkeit durch den Umstand, daß \(\frac{\tau}{\sqrt{y_1y_2}}\) bei Annäherung an \(\tau=1\) über jede Grenze hinauswächst. Es sei nun \(\delta\) eine positive Größe \(<\frac{1}{4}\), so gilt
\[F_{22}\int\limits_{1-\delta}^{1}\frac{\tau d\tau}{y_2}<F_{22}\int\limits_{1-\delta}^{1}\frac{d\tau}{y_2}=A_2-x_2(1-\delta);\]
mit Rücksicht auf \Go{or-eq-737-34}{(34)} und \Go{or-eq-738-37}{(37)} finden wir die rechte Seite hier \(<3A_2\sqrt{\delta}\), und wir erhalten aus \Go{or-eq-753-49}{(49)} die Ungleichung
\[\EqKey{or-eq-754-50}\int\limits_{0}^{1-\delta}\frac{y_1\sqrt{F_{22}}-y_2\sqrt{F_{11}}}{y_1y_2}\tau d\tau>\left(D(1-3\sqrt{\delta})-1\right)\frac{A_1}{\sqrt{F_{11}}}. \tag{50}\]

Die Ungleichung \Go{or-eq-752-48}{(48)} bleibt bestehen, wenn wir die Integration rechts nur bis zur oberen Grenze \(1-\delta\) erstrecken. Im Intervalle \(0\) bis \(1-\delta\) sind zufolge einer in 24. gemachten Bemerkung \(\frac{y_1}{\sqrt{\tau}}\) und \(\frac{y_2}{\sqrt{\tau}}\) beständig abnehmende Funktionen und haben wir mit Rücksicht auf \Go{or-eq-737-35}{(35)} und \Go{or-eq-738-37}{(37)} und auf \(\tau<1\) durchweg
\[\frac{y_1y_2}{\tau^{2}}>\frac{4}{27}\delta\frac{F_{11}F_{22}}{A_1A_2};\]
damit erhalten wir aus \Go{or-eq-752-48}{(48)} die Beziehung
\[2\left(F_{12}-\sqrt{F_{11}F_{22}}\right)\geqq\frac{4}{27}\delta\frac{F_{11}F_{22}}{A_1A_2}\int\limits_{0}^{1-\delta}\frac{\left(y_1\sqrt{F_{22}}-y_2\sqrt{F_{11}}\right)^{2}}{y_1^{2}y_2^{2}}\tau^{2}d\tau.\]

Bezeichnen wir den Integranden in \Go{or-eq-754-50}{(50)} zur Abkürzung mit \(\Psi\), so ist
\[\int\limits_{0}^{1-\delta}(\Psi+s)^{2}d\tau\]
für jeden reellen Wert von \(s\) stets \(\geqq 0\) und gilt infolgedessen
\[\EqKey{or-eq-756-51}\int\limits_{0}^{1-\delta}\Psi^{2}d\tau\geqq\frac{1}{1-\delta}\left(\int\limits_{0}^{1-\delta}\Psi d\tau\right)^{2}. \tag{51}\]
Diese Beziehung führt uns nun mit Rücksicht auf \Go{or-eq-754-50}{(50)} und, wenn wir noch hier rechts \(1-\delta\) im Nenner durch \(1\) ersetzen, zu
\[2\left(F_{12}-\sqrt{F_{11}F_{22}}\right)\geqq\frac{4}{27}\delta\frac{F_{11}F_{22}}{A_1A_2}\frac{A_1^{2}}{F_{11}}\left(D(1-3\sqrt{\delta})-1\right)^{2}.\]

\NFolio{MK26}{467}Das Maximum von \(3\sqrt{\delta}(D-1-3D\sqrt{\delta})\) tritt für \(3\sqrt{\delta}=\frac{D-1}{2D}\) ein, wobei \(\delta<\frac{1}{36}\), also gewiß \(<\frac{1}{4}\) ist, und wird \(=\frac{(D-1)^{2}}{4D}\). Mit diesem Werte von \(\delta\) entsteht, wenn wir noch von \Go{or-eq-748-42}{(42)} Gebrauch machen:
\[\frac{F_{12}}{\sqrt{F_{11}F_{22}}}-1\geqq\frac{1}{2^{3}\cdot 3^{5}}\frac{(D-1)^{4}}{D^{3}}. \tag{52}\]

In der hier geschriebenen Form (mit dem Zeichen \(\geqq\)) überträgt sich diese Relation unmittelbar auf beliebige Ovale; sie liefert in der Tat den Satz, \emph{daß stets \(F_{12}>\sqrt{F_{11}F_{22}}\) ist, wenn \(\mathfrak{F}_1\) und \(\mathfrak{F}_2\) nicht homothetisch sind.}

28. Nehmen wir für \(\mathfrak{F}_2\) eine Kreisfläche vom Radius \(1\), so bedeutet \(2F_{12}\) die Länge des Umfangs von \(\mathfrak{F}_1\), während \(F_{22}=\pi\) zu setzen ist. Die für diesen Fall aus \Go{or-eq-743-39}{(39)} entstehende Ungleichung
\[\frac{2F_{12}}{2\pi}\geqq\sqrt{\frac{F_{11}}{\pi}}\]
besagt, \emph{daß jedes Oval, welches von einem Kreise verschieden ist, immer kleineren Inhalt besitzt als ein Kreis von demselben Umfange. Diese Aussage läßt sich sogleich auch auf nicht konvexe Flächen ausdehnen}, indem zu jeder abgeschlossenen und zusammenhängenden Figur, welche nicht ein Oval vorstellt und welcher ein bestimmter Flächeninhalt und eine bestimmte Länge des Umfanges zukommt, immer ein bestimmtes kleinstes, die Figur ganz enthaltendes Oval gehört, und für dieses der Flächeninhalt größer, der Umfang kleiner ausfällt als für die Ausgangsfigur.

\Head{\SecKey{15-s6}\HeadMark{15-h760}{§ 6. Eine kubische Ungleichung für die gemischten Volumina}§ 6.\NL Eine kubische Ungleichung für die gemischten Volumina.}
29. Wir suchen jetzt die entsprechenden Tatsachen für den Raum abzuleiten. Zunächst schicken wir einige Hülfsbemerkungen voraus.

Es sei \(\mathfrak{K}\) ein vollkommenes Ovaloid, \(c\) der kleinste, \(C\) der größte Wert von \(z\) in \(\mathfrak{K}\); für jeden Wert \(z\geqq c\) und \(\leqq C\) bezeichnen wir mit \(\mathfrak{F}(z)\) den Schnitt von \(\mathfrak{K}\) mit der Ebene, in welcher der betreffende Wert \(z\) konstant ist, mit \((f(z))^{2}\) den Flächeninhalt von \(\mathfrak{F}(z)\). Für die Werte im Inneren des Intervalls \(c\leqq z\leqq C\) stellt \(\mathfrak{F}(z)\) Ovale vor und ist die Funktion \(f(z)\) immer regulär, an den Grenzen nähert sich \(f(z)\) stetig dem Werte Null. Ist \(c<z'<z<z''<C\), \(z=(1-t)z'+tz''\), so enthält das Schnittoval \(\mathfrak{F}(z)\), da \(\mathfrak{K}\) ein konvexer Körper ist, jedenfalls das ganze durch \((1-t)\mathfrak{F}(z')+t\mathfrak{F}(z'')\) dargestellte Oval in sich und gilt daher zufolge der Ungleichung \Go{or-eq-743-40}{(40)} sicherlich
\[f(z)\geqq(1-t)f(z')+tf(z'').\] \NFolio{MK26}{468}Auf Grund dieser Eigenschaften erkennen wir, wenn wir \(z\) und \(f\) als rechtwinklige Koordinaten in einer Ebene deuten, daß der Bereich
\[\EqKey{or-eq-762-53}c\leqq z\leqq C, \quad 0\leqq f\leqq f(z) \tag{53}\]
ein Oval in dieser Ebene vorstellt, und nimmt infolgedessen \(\frac{df(z)}{dz}\) mit wachsendem \(z\) beständig ab.

Das Volumen \(V\) von \(\mathfrak{K}\) drückt sich durch
\[V=\int\limits_{c}^{C}(f(z))^{2}dz \tag{54}\]
aus. Setzen wir nun, wenn \(c\leqq z\leqq C\) ist,
\[\int\limits_{c}^{z}(f(z))^{2}dz=\tau V,\]
so wächst \(\tau=\tau(z)\) kontinuierlich von \(0\) bis \(1\), während die obere Grenze \(z\) von \(c\) bis \(C\) zunimmt; wir können dann umgekehrt die obere Grenze \(z\) dieses Integrals als eine bestimmte Funktion \(z(\tau)\) des Wertes \(\tau\) einführen, die ihrerseits kontinuierlich von \(c\) bis \(C\) zunehmen wird, während \(\tau\) von \(0\) bis \(1\) wächst. Dabei gilt, wenn wir zur Abkürzung \(f(z(\tau))=f\) setzen,
\[f^{2}\frac{dz}{d\tau}=V.\]
Wir entnehmen daraus weiter
\[\frac{d(f^{3})}{d\tau}=3\frac{df}{dz}V,\]
sodaß auch \(\frac{d(f^{3})}{d\tau}\) mit wachsendem \(\tau\) beständig abnimmt; infolgedessen wird weiter \(\frac{f^{3}}{\tau}\) eine beständig abnehmende und andrerseits \(\frac{f^{3}}{1-\tau}\) eine beständig zunehmende Funktion von \(\tau\) sein.

Betrachten wir wieder das durch \Go{or-eq-762-53}{(53)} bestimmte Oval in seiner \(zf\)-Ebene. Es sei \(h\) die Länge derjenigen Sehne dieses Ovals, auf der \(z=\frac{c+C}{2}\) ist, also \(h=f\left(\frac{c+C}{2}\right)\). Die Tangente des Ovals im Endpunkte \(f=h\) dieser Sehne bildet mit den Geraden \(z=c\), \(z=C\) und \(f=0\) ein Trapez, in welchem das Oval ganz enthalten ist; dadurch ergibt sich
\[\EqKey{or-eq-764-55}V<\frac{4}{3}(C-c)h^{2}. \tag{55}\]
Andrerseits ist das Dreieck mit jener Sehne als Basis und der Spitze \(z=c\), \(f=0\) ganz im Bereiche \(z\leqq\frac{c+C}{2}\) des Ovals enthalten, und geht hieraus
\[\frac{1}{6}(C-c)h^{2}<\tau\left(\frac{c+C}{2}\right)V\] \NFolio{MK26}{469}hervor; mit Rücksicht auf die Relation \Go{or-eq-764-55}{(55)} erhalten wir sodann
\[\tau\left(\frac{c+C}{2}\right)>\frac{1}{8}.\]
Analog finden wir \(1-\tau\left(\frac{c+C}{2}\right)<\frac{1}{8}\Sic{56}\), also \(\tau\left(\frac{c+C}{2}\right)>\frac{7}{8}\Sic{57}\).

Für einen Wert \(\tau>\frac{7}{8}\) wird demnach immer \(z(\tau)>\frac{c+C}{2}\) sein; es folgt dann
\[\frac{f(z)}{C-z}>\frac{h}{\frac{1}{2}(C-c)}, \quad (1-\tau)V=\int\limits_{z}^{C}(f(z))^{2}dz>\frac{4}{3}\frac{(C-z)^{3}}{(C-c)^{2}}h^{2},\]
woraus mit Hülfe von \Go{or-eq-764-55}{(55)} die Ungleichung
\[\EqKey{or-eq-765-56}C-z(\tau)<(C-c)\sqrt[3]{1-\tau} \tag{56}\]
hervorgeht, und es ergibt sich ferner
\[\EqKey{or-eq-765-57}\frac{(f(z))^{3}}{1-\tau}>\frac{h^{3}}{1-\tau\left(\frac{c+C}{2}\right)}>\frac{8}{7}h^{3}, \quad \frac{(f(z))^{3}}{\tau}>\frac{8}{7}\frac{1-\tau}{\tau}\left(\frac{3}{4}\frac{V}{C-c}\right)^{\frac{3}{2}}, \tag{57}\]

Nehmen wir den Schwerpunkt von \(\mathfrak{K}\) im Nullpunkt gelegen an, so führt die Betrachtung der \(z\)-Koordinate dieses Schwerpunkts zur Gleichung
\[\EqKey{or-eq-766-58}0=\frac{1}{V}\int\limits_{c}^{C}zf^{2}dz=\int\limits_{0}^{1}zd\tau, \quad C=\int\limits_{c}^{C}\tau dz=V\int\limits_{0}^{1}\frac{\tau d\tau}{f^{2}}. \tag{58}\]
Zerlegen wir \(\mathfrak{K}\) in lauter Pyramiden mit der Spitze in demjenigen Punkte von \(\mathfrak{K}\), für den \(z=c\) ist, und mit den einzelnen Oberflächenelementen von \(\mathfrak{K}\) als Grundflächen, so ist für den Schwerpunkt einer jeden dieser Pyramiden \(C-z>\frac{1}{4}(C-c)\) und gilt daher die gleiche Relation auch für den Schwerpunkt von \(\mathfrak{K}\) selbst, d. h. man hat
\[\EqKey{or-eq-766-59}C-c<4C. \tag{59}\]

30. Es seien jetzt \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) zwei beliebige konvexe Körper mit den Stützebenenfunktionen \(H_1\) und \(H_2\) und \(t\) ein beliebiger Wert \(>0\) und \(<1\). Verbindet man jeden Punkt \(\mathfrak{k}_1\) von \(\mathfrak{K}_1\) mit jedem Punkte \(\mathfrak{k}_2\) von \(\mathfrak{K}_2\) und teilt die Strecke \(\mathfrak{k}_1\mathfrak{k}_2\) immer in dem Punkte \(\mathfrak{k}=(1-t)\mathfrak{k}_1+t\mathfrak{k}_2\), so erfüllt die Gesamtheit aller verschiedenen in dieser Weise entstehenden Punkte \(\mathfrak{k}\) genau den konvexen Körper \(\mathfrak{K}=(1-t)\mathfrak{K}_1+t\mathfrak{K}_2\), der als Stützebenenfunktion \(H=(1-t)H_1+tH_2\) besitzt (vgl. hierzu die Formel \Go{or-eq-714-21}{(21)} in \Go{or-15-s4}{§ 4}). Das Volumen dieses Körpers \(\mathfrak{K}\) wird durch einen Ausdruck
\[\EqKey{or-eq-767-60}V=(1-t)^{3}V_0+3(1-t)^{2}tV_1+3(1-t)t^{2}V_2+t^{3}V_3 \tag{60}\]
dargestellt, worin \(V_0\), \(V_1\), \(V_2\), \(V_3\) die gemischten Volumina
\[\EqKey{or-eq-767-61}V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_1), \quad V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_2), \quad V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_2), \quad V(\mathfrak{K}_2,\mathfrak{K}_2,\mathfrak{K}_2) \tag{61}\] \NFolio{MK26}{470}bedeuten, insbesondere also \(V_0\) das Volumen von \(\mathfrak{K}_1\) und \(V_3\) das von \(\mathfrak{K}_2\) vorstellt. Diese vier Konstanten bleiben bei beliebigen Translationen von \(\mathfrak{K}_1\) und von \(\mathfrak{K}_2\) ungeändert.

Wir wollen nun den Satz beweisen:

\emph{Für diese Konstanten im Ausdruck von \(V\) gilt stets die Ungleichung}
\[\EqKey{or-eq-769-62}V_1^{3}\geqq V_0^{2}V_3 \tag{62}\]
\emph{und zwar tritt hier das Gleichheitszeichen dann und nur dann ein, wenn \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) homothetisch sind} (auseinander durch Translation und Dilatation hervorgehen).

Wir denken uns von vornherein mit \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) solche Translationen vorgenommen, daß sowohl der Schwerpunkt von \(\mathfrak{K}_1\) wie der von \(\mathfrak{K}_2\) in den Nullpunkt zu liegen kommt. Alsdann sind die Stützebenenfunktionen dieser Körper, \(H_1(u,v,w)\) und \(H_2(u,v,w)\), für alle Argumente \(u,\penalty300 v,\penalty300 w\neq 0,\penalty300 0,\penalty300 0\) stets \(>0\). Es sei \(D\) das Maximum der Funktion
\[\EqKey{or-eq-770-63}\frac{\sqrt[3]{V_0}H_2(\alpha,\beta,\gamma)}{\sqrt[3]{V_3}H_1(\alpha,\beta,\gamma)} \tag{63}\]
auf der ganzen Kugelfläche \(\mathfrak{E}\) \((\alpha^{2}+\beta^{2}+\gamma^{2}=1)\); alsdann ist der Körper \(\frac{1}{\sqrt[3]{V_3}}\mathfrak{K}_2\) vom Volumen \(1\) im Körper \(\frac{s}{\sqrt[3]{V_0}}\mathfrak{K}_1\) vom Volumen \(s^{3}\) enthalten, wenn \(s\geqq D\) ist, aber nicht ganz darin enthalten, wenn \(s<D\) ist. Wenn \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) homothetisch sind, gilt \(D=1\) und entnehmen wir aus der Regel \Go{or-eq-721-26}{(26)} in 19., daß alsdann \(\frac{V_1}{V_0}=\frac{V_2}{V_1}=\frac{V_3}{V_2}\) und daher \(V_1^{3}=V_0^{2}V_3\) ist.

Sind \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) nicht homothetisch, was wir jetzt annehmen wollen, so fällt \(D>1\) aus, und wir werden zeigen, daß alsdann eine Ungleichung besteht:
\[\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1\geqq\Pi(D),\]
worin \(\Pi(D)\) eine stetige Funktion von \(D\) vorstellt, welche für ein \(D>1\) stets \(>0\) ausfällt. Eine derartige Relation mit einer \emph{stetigen} Funktion \(\Pi(D)\) braucht nur für vollkommene Ovaloide \(\mathfrak{K}_1\), \(\mathfrak{K}_2\) bewiesen zu werden; vermöge unseres Hülfssatzes aus \Go{or-15-s2}{§ 2} über die Annäherung beliebiger konvexer Körper durch vollkommene Ovaloide gilt sie dann sofort für alle konvexen Körper.

31. Es seien jetzt \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) zwei vollkommene Ovaloide und sie seien nicht einander homothetisch. Wir geben den Koordinatenachsen eine solche Lage, daß die positive \(z\)-Achse in eine Richtung fällt, wofür die Funktion \Go{or-eq-770-63}{(63)} ihren größten Wert \(D\) annimmt. Wir verwenden die Zeichen \(c\), \(C\), \(\mathfrak{F}(z)\), \(f(z)\) für den Körper \(\mathfrak{K}=(1-t)\mathfrak{K}_1+t\mathfrak{K}_2\), wie sie für den Körper \(\mathfrak{K}\) in 29. erklärt sind, und bezeichnen die entsprechenden Größen und Bereiche in Bezug auf \(\mathfrak{K}_1\) oder \(\mathfrak{K}_2\) analog unter Hinzufügung \NFolio{MK26}{471}des Index \(1\) oder \(2\). Alsdann ist \(C_1=H_1(1,0,0\Sic{58})\), \(C_2=H_2(1,0,0\Sic{59})\) und nach der eben gemachten Voraussetzung wird
\[\EqKey{or-eq-772-64}\frac{\sqrt[3]{V_0}C_2}{\sqrt[3]{V_3}C_1}=D>1. \tag{64}\]
Der kleinste und größte Wert von \(z\) in \(\mathfrak{K}\) bestimmen sich gemäß
\[c=(1-t)c_1+tc_2, \quad C=(1-t)C_1+tC_2. \tag{65}\]

Wir setzen nun, wenn \(c_1\leqq z_1\leqq C_1\), \(c_2\leqq z_2\leqq C_2\) ist,
\[\EqKey{or-eq-773-66}\int\limits_{c_1}^{z_1}(f_1(z))^{2}dz=\tau V_0, \quad \int\limits_{c_2}^{z_2}(f_2(z))^{2}dz=\tau V_3, \tag{66}\]
und führen umgekehrt die oberen Grenzen dieser zwei Integrale als Funktionen \(z_1(\tau)\), \(z_2(\tau)\) der Variablen \(\tau\) ein, die sich im Intervalle \(0\leqq\tau\leqq 1\) bewegt. Indem wir für \(\tau\) in beiden Funktionen dasselbe Argument verwenden, erhalten wir eine gewisse Zuordnung der Schnitte \(\mathfrak{F}_1(z_1(\tau))\) von \(\mathfrak{K}_1\) und \(\mathfrak{F}_2(z_2(\tau))\) von \(\mathfrak{K}_2\).

Andrerseits stellen wir das Volumen von \(\mathfrak{K}\) in der Formel
\[\EqKey{or-eq-774-67}V=\int\limits_{c}^{C}(f(z))^{2}dz \tag{67}\]
dar. Setzen wir
\[\EqKey{or-eq-774-68}z=(1-t)z_1(\tau)+tz_2(\tau), \tag{68}\]
so nimmt diese Funktion von \(\tau\), wenn \(\tau\) von \(0\) bis \(1\) läuft, kontinuierlich wachsend die Werte von \(c\) bis \(C\) an. Wir wenden nun die in 30. erörterte Konstruktion, welche aus den Punkten von \(\mathfrak{K}_1\) und von \(\mathfrak{K}_2\) die Punkte von \(\mathfrak{K}\) herzuleiten gestattet, speziell auf die Punkte \(\mathfrak{f}_1\) von \(\mathfrak{K}_1\) in seinem Schnitte \(\mathfrak{F}_1(z_1(\tau))\) und die Punkte \(\mathfrak{f}_2\) von \(\mathfrak{K}_2\) in seinem Schnitte \(\mathfrak{F}_2(z_2(\tau))\) an, wobei \(\tau\) irgend ein Wert \(>0\) und \(<1\) sei. Die Menge der dabei hervorgehenden Punkte \(\mathfrak{f}=(1-t)\mathfrak{f}_1+t\mathfrak{f}_2\) bildet alsdann genau den Bereich
\[\EqKey{or-eq-774-69}(1-t)\mathfrak{F}_1(z_1(\tau))+t\mathfrak{F}_2(z_2(\tau)) \tag{69}\]
in derjenigen Ebene \(z=\text{const.}\), die durch den Wert \(z\) in \Go{or-eq-774-68}{(68)} bestimmt ist; danach muß der zu diesem Werte \(z\) gehörige Schnitt \(\mathfrak{F}(z)\) von \(\mathfrak{K}\) gewiß den ganzen Bereich \Go{or-eq-774-69}{(69)} in sich enthalten. Ziehen wir die Relation \Go{or-eq-743-40}{(40)} aus 26. heran, so geht daraus
\[f(z)\geqq(1-t)f_1(z_1(\tau))+tf_2(z_2(\tau)) \tag{70}\]
hervor. Aus \Go{or-eq-774-67}{(67)} erhalten wir nunmehr, wenn wir für \(z_1(\tau)\), \(f_1(z_1(\tau))\), \(z_2(\tau)\), \(f_2(z_2(\tau))\) zur Abkürzung \(z_1\), \(f_1\), \(z_2\), \(f_2\) schreiben:
\[V\geqq\int\limits_{0}^{1}((1-t)f_1+tf_2)^{2}\left((1-t)\frac{dz_1}{d\tau}+t\frac{dz_2}{d\tau}\right)d\tau.\]

\NFolio{MK26}{472}Wir verwenden jetzt den Ausdruck \Go{or-eq-767-60}{(60)} für \(V\), machen noch von
\[V_0=\int\limits_{0}^{1}f_1^{2}\frac{dz_1}{d\tau}d\tau\]
Gebrauch und lassen endlich in der entstehenden Ungleichung die Größe \(t\) sich der Grenze Null nähern; dadurch kommen wir zur Ungleichung
\[3V_1\geqq\int\limits_{0}^{1}\left(f_1^{2}\frac{dz_2}{d\tau}+2f_1f_2\frac{dz_1}{d\tau}\right)d\tau.\]
Nach den Gleichungen \Go{or-eq-773-66}{(66)} haben wir
\[f_1^{2}\frac{dz_1}{d\tau}=V_0, \quad f_2^{2}\frac{dz_2}{d\tau}=V_3,\]
und so ergibt sich weiter
\[3V_1\geqq\int\limits_{0}^{1}\left(V_3\frac{f_1^{2}}{f_2^{2}}+2V_0\frac{f_2}{f_1}\right)d\tau.\]

Setzen wir
\[\frac{f_1}{\sqrt[3]{V_0}}=\varphi_1, \quad \frac{f_2}{\sqrt[3]{V_3}}=\varphi_2, \tag{71}\]
so läßt sich diese letzte Ungleichung in
\[\EqKey{or-eq-776-72}3\left(\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1\right)\geqq\int\limits_{0}^{1}\left(\frac{\varphi_1^{2}}{\varphi_2^{2}}-3+\frac{2\varphi_2}{\varphi_1}\right)d\tau=\int\limits_{0}^{1}\frac{(\varphi_1-\varphi_2)^{2}(\varphi_1+2\varphi_2)}{\varphi_1\varphi_2^{2}}d\tau \tag{72}\]
umwandeln.

Andrerseits haben wir gemäß \Go{or-eq-766-58}{(58)}:
\[\frac{C_1}{\sqrt[3]{V_0}}=\int\limits_{0}^{1}\frac{\tau d\tau}{\varphi_1^{2}}, \quad \frac{C_2}{\sqrt[3]{V_3}}=\int\limits_{0}^{1}\frac{\tau d\tau}{\varphi_2^{2}},\]
mithin
\[\EqKey{or-eq-777-73}\int\limits_{0}^{1}\frac{(\varphi_1-\varphi_2)(\varphi_1+\varphi_2)\tau}{\varphi_1^{2}\varphi_2^{2}}d\tau=\frac{C_2}{\sqrt[3]{V_3}}-\frac{C_1}{\sqrt[3]{V_0}}=(D-1)\frac{C_1}{\sqrt[3]{V_0}}>0. \tag{73}\]

Nehmen wir jetzt eine positive Größe \(\delta<\frac{1}{8}\) an, so wird unter Verwendung von \Go{or-eq-765-56}{(56)} und \Go{or-eq-766-59}{(59)}:
\[\int\limits_{1-\delta}^{1}\frac{\tau d\tau}{\varphi_2^{2}}<\int\limits_{1-\delta}^{1}\frac{d\tau}{\varphi_2^{2}}=\frac{C_2-z_2(1-\delta)}{\sqrt[3]{V_3}}<4\sqrt[3]{\delta}\frac{C_2}{\sqrt[3]{V_3}},\] \NFolio{MK26}{473}und mit Rücksicht hierauf folgt aus \Go{or-eq-777-73}{(73)}:
\[\EqKey{or-eq-778-74}\int\limits_{0}^{1-\delta}\frac{(\varphi_1-\varphi_2)(\varphi_1+\varphi_2)\tau}{\varphi_1^{2}\varphi_2^{2}}d\tau>\left(D(1-4\sqrt[3]{\delta})-1\right)\frac{C_1}{\sqrt[3]{V_0}}. \tag{74}\]

Die Ungleichung \Go{or-eq-776-72}{(72)} bleibt gültig, wenn wir auf der rechten Seite die Integration nur bis zur oberen Grenze \(1-\delta\) erstrecken. Bezeichnen wir den Integranden in \Go{or-eq-778-74}{(74)} mit \(\Psi\), so wird der Integrand in \Go{or-eq-776-72}{(72)}:
\[\EqKey{or-eq-779-75}\frac{(\varphi_1+2\varphi_2)\varphi_1^{3}\varphi_2^{2}}{(\varphi_1+\varphi_2)^{2}\tau^{2}}\Psi^{2}. \tag{75}\]
Nun ist im Intervalle \(0<\tau\leqq 1-\delta\) zufolge \Go{or-eq-765-57}{(57)} und \Go{or-eq-766-59}{(59)}:
\[\frac{\varphi_1^{2}}{\tau^{\frac{2}{3}}}>\frac{3}{7^{\frac{2}{3}}\cdot 4}\delta^{\frac{2}{3}}\frac{\sqrt[3]{V_0}}{C_1}, \quad \frac{\varphi_2^{2}}{\tau^{\frac{2}{3}}}>\frac{3}{7^{\frac{2}{3}}\cdot 4}\delta^{\frac{2}{3}}\frac{\sqrt[3]{V_3}}{C_2},\]
wobei von den zwei unteren Grenzen hier wegen \Go{or-eq-772-64}{(64)} die erste die größere ist; andrerseits hat man \(\frac{\varphi_1(\varphi_1+2\varphi_2)}{(\varphi_1+\varphi_2)^{2}}\geqq\frac{3}{4}\), wenn \(\varphi_1\geqq\varphi_2\) ist, und \(\frac{\varphi_2(\varphi_1+2\varphi_2)}{(\varphi_1+\varphi_2)^{2}}\geqq\frac{3}{4}\), wenn \(\varphi_2\geqq\varphi_1\) ist. Danach fällt der Faktor von \(\Psi^{2}\) in \Go{or-eq-779-75}{(75)} im Intervalle \(0<\tau\leqq 1-\delta\) stets
\[>\frac{27}{7^{\frac{4}{3}}\cdot 64}\frac{\sqrt[3]{V_0V_3}}{C_1C_2}\delta^{\frac{4}{3}}\]
aus. Auf Grund der auch schon früher verwandten Hülfsformel \Go{or-eq-756-51}{(51)} erhalten wir nunmehr:
\[3\left(\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1\right)>\frac{3^{3}}{7^{\frac{4}{3}}\cdot 2^{14}}\left(4\sqrt[3]{\delta}\right)^{4}\frac{\left(D(1-4\sqrt[3]{\delta})-1\right)^{2}}{D}.\]
Das Produkt \(\left(4\sqrt[3]{\delta}\right)^{2}\left(D-1-4\sqrt[3]{\delta}D\right)\) nimmt seinen größten Wert für \(4\sqrt[3]{\delta}=\frac{2(D-1)}{3D}\) an, wobei \(\delta<\frac{1}{216}\), also sicher \(<\frac{1}{8}\) ist, und wird dann \(=\frac{4(D-1)^{3}}{27D^{2}}\). Mit diesem Werte für \(\delta\) folgt endlich
\[\EqKey{or-eq-779-76}\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1\geqq\frac{1}{2^{10}\cdot 3^{4}\cdot 7^{\frac{4}{3}}}\frac{(D-1)^{6}}{D^{5}}. \tag{76}\]

In solcher Form überträgt sich diese Ungleichung sofort auf zwei beliebige konvexe Körper \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) und setzt in der Tat in Evidenz, \emph{daß, wenn \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) nicht homothetisch sind, stets}
\[V_1>\sqrt[3]{V_0^{2}V_3}\]
\emph{ausfällt.}

32. Vertauschen wir die Rollen von \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\), so treten, wie aus \Go{or-eq-767-61}{(61)} zu ersehen ist, an Stelle von \(V_0\), \(V_1\), \(V_2\), \(V_3\) diese Größen in umgekehrter \NFolio{MK26}{474}Folge und geht aus \(V_1\geqq\sqrt[3]{V_0^{2}V_3}\) die Ungleichung \(V_2\geqq\sqrt[3]{V_0V_3^{2}}\) hervor. Diese zwei Ungleichungen zusammen ergeben für den Ausdruck \(V\) in \Go{or-eq-767-60}{(60)} die Abschätzung
\[\EqKey{or-eq-781-77}\sqrt[3]{V}\geqq(1-t)\sqrt[3]{V_0}+t\sqrt[3]{V_3}. \tag{77}\]

Bezeichnen wir das \emph{Minimum} der Funktion \Go{or-eq-770-63}{(63)} auf der Kugelfläche \(\mathfrak{E}\) mit \(d\), so ist der Körper \(\frac{d}{\sqrt[3]{V_0}}\mathfrak{K}_1=\mathfrak{L}_1\) ganz im Körper \(\frac{1}{\sqrt[3]{V_3}}\mathfrak{K}_2=\mathfrak{L}_2\) enthalten; infolgedessen gilt:
\[V(\mathfrak{L}_2,\mathfrak{L}_2,\mathfrak{L}_2)\geqq V(\mathfrak{L}_1,\mathfrak{L}_1,\mathfrak{L}_2),\]
d. h.
\[1\geqq\frac{d^{2}V_1}{\sqrt[3]{V_0^{2}V_3}}, \quad \frac{1}{d^{2}}-1\geqq\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1.\]
Verbinden wir hiermit die Ungleichung \Go{or-eq-779-76}{(76)}, so folgt
\[\EqKey{or-eq-782-78}\frac{1}{d^{2}}-1\geqq\frac{1}{2^{10}\cdot 3^{4}\cdot 7^{\frac{4}{3}}}\frac{(D-1)^{6}}{D^{5}}. \tag{78}\]

Vertauschen wir die Rollen von \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\), so ist \(D\) durch \(\frac{1}{d}\) und \(d\) durch \(\frac{1}{D}\) zu ersetzen und dürfen wir mithin in dieser Relation \Go{or-eq-782-78}{(78)} noch \(D\) und \(\frac{1}{d}\) mit einander vertauschen.

33. Nehmen wir für \(\mathfrak{K}_2\) eine Kugel vom Radius \(1\), so ist \(V_3=\frac{4\pi}{3}\) und \(3V_1\) definiert uns die \emph{Oberfläche} von \(\mathfrak{K}_1\). Die aus \Go{or-eq-769-62}{(62)} entstehende Ungleichung
\[\sqrt[2]{\frac{3V_1}{4\pi}}\geqq\sqrt[3]{\frac{V_0}{\frac{4\pi}{3}}}\]
besagt:

\emph{Jeder konvexe Körper, welcher nicht eine Kugel ist, besitzt immer eine größere Oberfläche als eine Kugel von demselben Volumen}\Fn{Von der Literatur über diesen Satz seien erwähnt: \Sp{Steiner}, Ueber Maximum und Minimum bei den Figuren etc., Crelles Journ. Bd. 24, 1842 (auch Werke Bd. II). --- H. A. \Sp{Schwarz}, Gött. Nachr. 1884 (auch Ges. Abh. Bd. II). --- J. O. \Sp{Müller}, Inauguraldissertation, Göttingen 1903.}.

Es sei jetzt \(\mathfrak{K}_1\) zunächst ein vollkommenes Ovaloid. Wir bezeichnen mit \(df\) ein Element der Begrenzung von \(\mathfrak{K}_1\), mit \(\alpha\), \(\beta\), \(\gamma\) die äußere Normale dieses Elements, mit \(d\omega^{*}\) ein Element der Kugelfläche \(\mathfrak{E}\), mit \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) die äußere Normale von \(d\omega^{*}\). Alsdann hat die orthogonale Projektion der Begrenzung von \(\mathfrak{K}_1\) auf eine zur Richtung \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) senkrechte Ebene einen Flächeninhalt
\[P(\alpha^{*},\beta^{*},\gamma^{*})=\frac{1}{2}\int|\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}|df.\] \NFolio{MK26}{475}\emph{Das arithmetische Mittel aller Größen \(P(\alpha^{*},\beta^{*},\gamma^{*})\) in Bezug auf alle möglichen Richtungen \((\alpha^{*},\beta^{*},\gamma^{*})\) wird nun}
\[\frac{\int P(\alpha^{*},\beta^{*},\gamma^{*})d\omega^{*}}{\int d\omega^{*}}=\frac{1}{8\pi}\int\int|\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}|dfd\omega^{*}=\frac{1}{4}\int df=\frac{3}{4}V_1,\]
\emph{d. i. gleich dem vierten Teile der Oberfläche von \(\mathfrak{K}_1\).} Dieses Resultat überträgt sich sofort von vollkommenen Ovaloiden auf beliebige konvexe Körper. Verbinden wir damit den vorhin gefundenen Satz, so ergibt sich die Folgerung:

\emph{Jeder konvexe Körper, der nicht eine Kugel ist, besitzt stets unter den ihm umbeschriebenen Cylindern solche, welche einen größeren Querschnitt haben als die einer Kugel von demselben Volumen wie der Körper umbeschriebenen Cylinder.}

34. Wir nehmen ferner für \(\mathfrak{K}_2\) den Würfel von der Kante \(1\):
\[-\frac{1}{2}\leqq x\leqq\frac{1}{2}, \quad -\frac{1}{2}\leqq y\leqq\frac{1}{2}, \quad -\frac{1}{2}\leqq z\leqq\frac{1}{2};\]
für diesen Körper ist \(H_2(\alpha,\beta,\gamma)=\frac{1}{2}(|\alpha|+|\beta|+|\gamma|)\) und stellt infolgedessen \(3V_1=3V(\mathfrak{K}_2,\mathfrak{K}_1,\mathfrak{K}_1)\) nach \Go{or-eq-716-24}{(24)} und \Go{or-eq-709-18}{(18)} die Summe der Flächeninhalte der drei senkrechten Projektionen des Körpers \(\mathfrak{K}_1\) auf die drei Koordinatenebenen dar, während \(V_3=1\) ist. Aus unserer allgemeinen Ungleichung \Go{or-eq-769-62}{(62)} folgt hier der Satz:

\emph{Wird ein konvexer Körper vom Volumen \(V\) senkrecht auf drei zu einander orthogonale Ebenen projiziert, so ist die Summe der Flächeninhalte dieser drei Projektionen stets \(\geqq 3V^{\frac{2}{3}}\) und nur dann \(=3V^{\frac{2}{3}}\), wenn der Körper ein Würfel mit Seitenflächen parallel den drei Ebenen ist.} Unter solchen drei zu einander orthogonalen Projektionen des Körpers befindet sich dann gewiß wenigstens eine von einem Flächeninhalt \(\geqq V^{\frac{2}{3}}\).

\Head{\SecKey{15-s7}\HeadMark{15-h790}{§ 7. Weitere Ungleichungen für die gemischten Volumina}§ 7.\NL Weitere Ungleichungen für die gemischten Volumina.}
35. Es seien wieder \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) zwei beliebige konvexe Körper und es mögen für sie \(V_0\), \(V_1\), \(V_2\), \(V_3\) die bisherige Bedeutung (s. \Go{or-eq-767-61}{(61)}) haben. Das Volumen eines Körpers \(s_1\mathfrak{K}_1+s_2\mathfrak{K}_2\), wobei \(s_1>0\) und \(s_2>0\) ist, hat den Ausdruck
\[s_1^{3}V_0+3s_1^{2}s_2V_1+3s_1s_2^{2}V_2+s_2^{3}V_3.\]
Wenden wir diese Formel auf einen Körper
\[(1+t)\mathfrak{K}_1+ts\mathfrak{K}_2=\mathfrak{K}_1+t(\mathfrak{K}_1+s\mathfrak{K}_2)\]
an, wo \(t\) und \(s>0\) seien, und ordnen die entstehende Formel nach \(t\), so kommen wir zu folgender Bemerkung:

\NFolio{MK26}{476}Wenn \(\mathfrak{K}_1\), \(\mathfrak{K}_2\) durch \(\mathfrak{K}_1\), \(\mathfrak{K}_1+s\mathfrak{K}_2\) ersetzt werden, so treten an die Stelle von \(V_0\), \(V_1\), \(V_2\), \(V_3\) die Größen
\[V_0, \quad V_0+sV_1, \quad V_0+2sV_1+s^{2}V_2, \quad V_0+3sV_1+3s^{2}V_2+s^{3}V_3.\]
Aus der Ungleichung \(V_1^{3}-V_0^{2}V_3\geqq 0\) entsteht nun bei dieser Substitution die Ungleichung
\[\begin{aligned}&(V_0+sV_1)^{3}-V_0^{2}(V_0+3sV_1+3s^{2}V_2+s^{3}V_3) \\ &=s^{2}(3V_0(V_1^{2}-V_0V_2)+s(V_1^{3}-V_0^{2}V_3))\geqq 0.\end{aligned}\]
Lassen wir hierin die positive Größe \(s\) nach Null abnehmen, so gewinnen wir die folgende in den Größen \(V_i\) quadratische Ungleichung:
\[\EqKey{or-eq-792-79}V_1^{2}\geqq V_0V_2. \tag{79}\]

36. Vertauschen wir die Rollen der Körper \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\), so treten an die Stelle von \(V_0\), \(V_1\), \(V_2\), \(V_3\) diese Größen in umgekehrter Folge und aus \Go{or-eq-792-79}{(79)} geht die andere Ungleichung
\[\EqKey{or-eq-793-80}V_2^{2}\geqq V_1V_3 \tag{80}\]
hervor.

Andrerseits führen die zwei quadratischen Ungleichungen \Go{or-eq-792-79}{(79)} und \Go{or-eq-793-80}{(80)} bei Elimination von \(V_2\) zu
\[V_1^{3}\geqq\frac{V_0^{2}V_2^{2}}{V_1}\geqq V_0^{2}V_3,\]
mithin zurück zu der kubischen Ungleichung, von der wir ausgegangen sind, sodaß jene kubische Ungleichung und die quadratische \Go{or-eq-792-79}{(79)} einander gegenseitig zur Folge haben.

Doch besteht in der Abhängigkeit dieser Ungleichungen von einander ein wesentlicher Unterschied, insofern als die Grenzfälle der quadratischen Ungleichung sofort auch die Grenzfälle der kubischen ergeben, dagegen nicht umgekehrt aus den Bedingungen, unter welchen in der kubischen Ungleichung das Gleichheitszeichen statthat, vollkommen zu ersehen ist, wann das Gleichheitszeichen in der quadratischen eintritt.

37. Man kann nun die quadratische Ungleichung \(V_1^{2}\geqq V_0V_2\) auch auf einem direkten Wege durch analoge Überlegungen, wie sie zu der genaueren Ungleichung \Go{or-eq-779-76}{(76)} führten, herleiten und gelangt alsdann auch zur Kenntnis der Grenzfälle dieser quadratischen Ungleichung. Wir begnügen uns hier, das bezügliche Resultat ohne Beweis anzugeben.

Wir bezeichnen eine Stützebene \(\varphi\leqq 0\) an einen konvexen Körper \(\mathfrak{K}\) als eine \emph{Eckstützebene} an \(\mathfrak{K}\), wenn wir \(\varphi=t_1\varphi_1+t_2\varphi_2+t_3\varphi_3\) setzen können, sodaß \(t_1\), \(t_2\), \(t_3\) sämtlich \(>0\) und \(\varphi_1\leqq 0\), \(\varphi_2\leqq 0\), \(\varphi_3\leqq 0\) drei solche Stützebenen an \(\mathfrak{K}\) sind, deren äußere Normalenrichtungen \emph{unabhängig} sind, d. h. nicht einer einzigen Ebene angehören. Ein konvexer Körper \(\mathfrak{K}\) heiße ein \emph{Kappenkörper} eines konvexen Körpers \(\mathfrak{K}'\), wenn mit Ausnahme \NFolio{MK26}{477}nur von gewissen Eckstützebenen alle anderen Stützebenen an \(\mathfrak{K}\) zugleich auch Stützebenen an \(\mathfrak{K}'\) bilden. Der allgemeinste \emph{Kappenkörper einer Kugel} wird erhalten, indem man die Kugel als Grundbestandteil nimmt, auf ihrer Oberfläche eine endliche oder unendliche Anzahl von Kalotten bezeichnet, von denen keine die Größe einer halben Kugelfläche erreicht oder überschreitet und die untereinander höchstens in den Randpunkten zusammenstoßen, und sodann die Kugel auf jeder dieser Kalotten mit der Kegelkappe versieht, bei der die Kalotte als Basis dient und die Erzeugenden des Mantels die Kugel in dem Rande der Kalotte berühren.

Es besteht nun der Satz:

\emph{In der Ungleichung \(V_1^{2}\geqq V_0V_2\) für zwei beliebige konvexe Körper \(\mathfrak{K}_1\) und \(\mathfrak{K}_2\) hat dann und nur dann das Gleichheitszeichen statt, wenn \(\mathfrak{K}_1\) homothetisch mit \(\mathfrak{K}_2\) oder mit einem Kappenkörper von \(\mathfrak{K}_2\) ist.}

Bei einem vollkommenen Ovaloide kommen keine Eckstützebenen vor und kann ein solches daher niemals Kappenkörper eines anderen konvexen Körpers sein. Wenn also \(\mathfrak{K}_1\) ein vollkommenes Ovaloid ist, gilt in \(V_1^{2}\geqq V_0V_2\) das Gleichheitszeichen nur dann, wenn \(\mathfrak{K}_2\) und \(\mathfrak{K}_1\) selbst homothetisch sind.

Nehmen wir für \(\mathfrak{K}_2\) eine Kugel vom Radius \(1\), so ist \(V_0\) das Volumen, \(3V_1\) die Oberfläche, \(3V_2\) das Integral der mittleren Krümmung von \(\mathfrak{K}_1\) und \(V_3=\frac{4\pi}{3}\). Alsdann gilt \(V_1^{2}\geqq V_0V_2\) und hat hier das Gleichheitszeichen dann und nur dann statt, wenn \(\mathfrak{K}_1\) eine Kugel oder ein Kappenkörper einer Kugel ist. Zweitens gilt \(V_2^{2}\geqq V_1V_3\) und in dieser Ungleichung hat das Gleichheitszeichen dann und nur dann statt, wenn \(\mathfrak{K}_1\) selbst eine Kugel ist.

\emph{Danach liefern unter allen konvexen Körpern von gleicher Oberfläche die Kugeln und die Kappenkörper von Kugeln das Maximum des Produkts aus Volumen und Integral der mittleren Krümmung und andrerseits allein die Kugeln das Minimum des Integrals der mittleren Krümmung.} Aus diesen beiden Tatsachen zusammen folgt, daß unter allen konvexen Körpern von gleicher Oberfläche die Kugeln das größte Volumen darbieten.

38. Es seien jetzt \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) drei beliebige konvexe Körper; das Volumen eines Körpers \(\mathfrak{K}=s_1\mathfrak{K}_1+s_2\mathfrak{K}_2+s_3\mathfrak{K}_3\), wobei \(s_1,s_2,s_3\geqq 0\), aber nicht durchweg \(0\) sind, stellt sich durch eine ternäre kubische Form
\[V=\sum V_{jkl}s_js_ks_l\]
dar, wo jeder der Indizes die Werte \(1\), \(2\), \(3\) zu durchlaufen hat. Der Koeffizient \(V_{jkl}\) bedeutet das gemischte Volumen \(V(\mathfrak{K}_j,\mathfrak{K}_k,\mathfrak{K}_l)\).

Wir wenden nun die für zwei konvexe Körper nachgewiesene Ungleichung \(V_1^{2}-V_0V_2\geqq 0\) derart an, daß wir für den ersten Körper \NFolio{MK26}{478}\(p_1\mathfrak{K}_1+p_2\mathfrak{K}_2+p_3\mathfrak{K}_3\), für den zweiten \(q_1\mathfrak{K}_1+q_2\mathfrak{K}_2+q_3\mathfrak{K}_3\) nehmen, wobei \(p_1\), \(\cdots\) \(q_3\) lauter positive Parameter seien. Setzen wir
\[V_{jk1}p_1+V_{jk2}p_2+V_{jk3}p_3=P_{jk},\]
so wird hier
\[V_0=\sum P_{jk}p_jp_k, \quad V_1=\sum P_{jk}p_jq_k, \quad V_2=\sum P_{jk}q_jq_k.\]
Wir nehmen noch
\[q_1=tp_1+r_1, \quad q_2=tp_2+r_2, \quad q_3=tp_3+r_3\]
an; \emph{dabei können \(r_1\), \(r_2\), \(r_3\) beliebige reelle Werte bedeuten} und bei positiven \(p_1\), \(p_2\), \(p_3\) kann stets \(t\) so groß gewählt werden, daß auch \(q_1\), \(q_2\), \(q_3\) sämtlich \(>0\) sind. Die in Rede stehende Ungleichung verwandelt sich nunmehr in
\[\left(\sum P_{jk}p_jr_k\right)^{2}-\left(\sum P_{jk}p_jp_k\right)\left(\sum P_{jk}r_jr_k\right)\geqq 0.\]

Wir nehmen jetzt \(p_3=1\) an und lassen die positiven Werte \(p_1\), \(p_2\) sich der Grenze Null nähern; es entsteht dann hieraus:
\[(V_{133}r_1+V_{233}r_2)^{2}-V_{333}(V_{113}r_1^{2}+2V_{123}r_1r_2+V_{223}r_2^{2})\geqq 0\]
und dabei muß diese Ungleichung für beliebige Werte \(r_1\), \(r_2\) gelten. Setzen wir nun
\[\Delta^{(3)}=\begin{vmatrix}V_{113}, & V_{123}, & V_{133} \\ V_{213}, & V_{223}, & V_{233} \\ V_{313}, & V_{323}, & V_{333}\end{vmatrix}\]
und bezeichnen die adjungierte Unterdeterminante zum Element \(V_{jk3}\) hier mit \(W_{jk}^{(3)}\), so schreibt sich diese Ungleichung
\[\EqKey{or-eq-805-81}-W_{22}^{(3)}r_1^{2}+2W_{21}^{(3)}r_1r_2-W_{11}^{(3)}r_2^{2}\geqq 0. \tag{81}\]
Die Determinante der binären quadratischen Form rechts\Sic{60} hier ist \(V_{333}\Delta^{(3)}\) und folgt daher
\[\Delta^{(3)}\geqq 0.\]

Ferner haben wir insbesondere \(-W_{22}^{(3)}\geqq 0\), \(-W_{11}^{(3)}\geqq 0\). Ist nun etwa \(-W_{22}^{(3)}>0\), so geht vermöge der Beziehung
\[W_{22}^{(3)}W_{33}^{(3)}-(W_{23}^{(3)})^{2}=V_{113}\Delta^{(3)}\]
die Ungleichung
\[-W_{33}^{(3)}=V_{123}^{2}-V_{113}V_{223}\geqq 0\]
hervor. Analog erschließt man diese Ungleichung, wenn \(-W_{11}^{(3)}>0\) ist.

Hat man jedoch sowohl \(-W_{22}^{(3)}=0\) wie \(-W_{11}^{(3)}=0\), so muß, da die Ungleichung \Go{or-eq-805-81}{(81)} für beliebige \(r_1\) und \(r_2\) statthaben soll, durchaus auch \(W_{12}^{(3)}=0\) sein, und dann sind in \(\Delta^{(3)}\) die erste und dritte und ferner die zweite und dritte Reihe proportional und folgt dadurch
\[\Delta^{(3)}=0, \quad -W_{33}^{(3)}=0.\]

\NFolio{MK26}{479}In allen Fällen gilt hiernach
\[\EqKey{or-eq-808-82}V_{123}^{2}\geqq V_{113}V_{223}. \tag{82}\]
Verbinden wir diese Ungleichung mit den zwei Ungleichungen
\[\EqKey{or-eq-808-83}V_{113}^{3}\geqq V_{111}^{2}V_{333}, \quad V_{223}^{3}\geqq V_{222}^{2}V_{333}, \tag{83}\]
welche die Beziehung \(V_1^{3}\geqq V_0^{2}V_3\) für \(\mathfrak{K}_1\) und \(\mathfrak{K}_3\) bez. für \(\mathfrak{K}_2\) und \(\mathfrak{K}_3\) vorstellen, so gelangen wir durch Elimination von \(V_{113}\) und \(V_{223}\) zu
\[V_{123}^{3}\geqq V_{111}V_{222}V_{333}. \tag{84}\]
Dabei kann in dieser Ungleichung das Gleichheitszeichen nur statthaben, wenn in \emph{beiden} Ungleichungen \Go{or-eq-808-83}{(83)} das Gleichheitszeichen gilt. Damit kommen wir zu folgendem Satze:

\emph{Drei beliebige konvexe Körper vom Volumen \(1\)} \(\Big(\)hier \(\frac{1}{\sqrt[3]{V_{111}}}\mathfrak{K}_1\), \(\frac{1}{\sqrt[3]{V_{222}}}\mathfrak{K}_2\), \(\frac{1}{\sqrt[3]{V_{333}}}\mathfrak{K}_3\Big)\) \emph{ergeben stets ein gemischtes Volumen} \(\Big(\)nämlich \(\frac{V_{123}}{\sqrt[3]{V_{111}V_{222}V_{333}}}\Big)\), \emph{das \(\geqq 1\) und nur dann \(=1\) ist, wenn alle drei Körper einander homothetisch sind.}

Die frühere Ungleichung \(V_1^{3}\geqq V_0^{2}V_3\) geht aus diesem Satze, ebenso die Ungleichung \(V_1^{2}\geqq V_0V_2\) aus \Go{or-eq-808-82}{(82)} als spezieller Fall hervor, wenn der zweite und dritte Körper identisch gesetzt werden.

39. Es seien \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\cdots\) \(\mathfrak{K}_m\) \(m\) beliebige konvexe Körper. Wir wenden die Ungleichung \Go{or-eq-808-82}{(82)} für drei konvexe Körper an, indem wir für den ersten einen Körper \(\sum p_i\mathfrak{K}_i\), für den zweiten einen Körper \(\sum(tp_i+r_i)\mathfrak{K}_i\), für den dritten einen Körper \(\sum s_i\mathfrak{K}_i\) \((i=1,2,\cdots m)\) nehmen, wobei die \(r_i\) beliebige Größen und die Werte \(p_i\), \(tp_i+r_i\), \(s_i\) sämtlich positiv sind. Setzen wir
\[V(\mathfrak{K}_j,\mathfrak{K}_k,\mathfrak{K}_l)=V_{jkl}, \quad V_{jk1}s_1+V_{jk2}s_2+\cdots+V_{jkm}s_m=S_{jk},\]
so wird die betreffende Ungleichung
\[\left(\sum S_{jk}p_jr_k\right)^{2}-\left(\sum S_{jk}p_jp_k\right)\left(\sum S_{jk}r_jr_k\right)\geqq 0;\]
sie bedeutet, daß die quadratische Form \(\sum S_{jk}r_jr_k\) bei einer Transformation in ein Aggregat von Quadraten reeller unabhängiger linearer Formen mit positiven oder negativen Vorzeichen \emph{ein einziges Quadrat mit positivem und im übrigen lauter Quadrate mit negativem Vorzeichen} darbieten muß. Im besonderen muß danach die Determinante dieser Form mit \((-1)^{m-1}\) multipliziert, stets \(\geqq 0\) sein, d. h. für beliebige positive Werte \(s_1\), \(s_2\), \(\cdots\) \(s_m\) muß stets die Ungleichung
\[(-1)^{m-1}|V_{jk1}s_1+V_{jk2}s_2+\cdots+V_{jkm}s_m|\geqq 0 \tag{85}\]
bestehen.

\NFolio{MK26}{480}\Head{\SecKey{15-s8}\HeadMark{15-h812}{§ 8. Stetig gekrümmte konvexe Körper}§ 8.\NL Stetig gekrümmte konvexe Körper.}
40. Das allgemeine Theorem \(V_1^{3}\geqq V_0^{2}V_3\) für zwei beliebige konvexe Körper ist aufs engste mit gewissen Fragen über die Krümmung konvexer Körper verknüpft.

Sind \(\mathfrak{K}\) und \(\mathfrak{K}'\) zwei beliebige konvexe Körper, so wollen wir den Wert \(3V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})\) die \emph{Relativoberfläche von \(\mathfrak{K}\) in Bezug auf \(\mathfrak{K}'\)} nennen. Es seien \(H\) und \(H'\) die Stützebenenfunktionen von \(\mathfrak{K}\) und \(\mathfrak{K}'\). Wir nehmen \(\mathfrak{K}\) zunächst als ein vollkommenes Ovaloid an und verwenden dafür die in \Go{or-15-s3}{§ 3} eingeführten Bezeichnungen; alsdann gilt nach \Go{or-eq-716-24}{(24)} und \Go{or-eq-709-18}{(18)} der Ausdruck
\[\EqKey{or-eq-814-86}3V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})=\int H'(RT-S^{2})d\omega=\int H'df; \tag{86}\]
darin bedeutet \(df\) das Flächenelement der Begrenzung von \(\mathfrak{K}\), welches durch parallele Normalen dem Element \(d\omega\) der Kugelfläche \(\mathfrak{E}\) entspricht, und \(RT-S^{2}\) das Produkt der Hauptkrümmungsradien, die reziproke Gaußsche Krümmung, an der Stelle von \(df\).

Setzen wir \(H'=H+\delta H\), so hat der Körper \((1-t)\mathfrak{K}+t\mathfrak{K}'\), wenn \(t>0\) und \(<1\) ist, die Stützebenenfunktion \(H+t\delta H\). Die Differenz aus dem Volumen dieses Körpers und dem Volumen von \(\mathfrak{K}\) ist dann bis auf Größen von der Ordnung \(t^{2}\) gleich
\[t\int\delta H(RT-S^{2})d\omega=t\int\delta Hdf.\]

41. Diese Beziehungen, die jedenfalls bei einem vollkommenen Ovaloide \(\mathfrak{K}\) statthaben, veranlassen uns nun zu folgender Definition:

\emph{Ein konvexer Körper \(\mathfrak{K}\) soll stetig gekrümmt heißen, wenn für ihn eine auf der Kugeloberfläche \(\mathfrak{E}\) stetige und durchweg positive Funktion \(F=F(\alpha,\beta,\gamma)\) existiert derart, daß die Relativoberfläche von \(\mathfrak{K}\) in Bezug auf einen beliebigen konvexen Körper \(\mathfrak{K}'\) mit der Stützebenenfunktion \(H'\) immer den Ausdruck hat:}
\[\EqKey{or-eq-817-87}3V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})=\int H'Fd\omega. \tag{87}\]

Diese Funktion \(F(\alpha,\beta,\gamma)\) (oder \(F(\vartheta,\psi)\)) wollen wir dann die \emph{Krümmungsfunktion} des Körpers \(\mathfrak{K}\) nennen. Zunächst leuchtet ein, daß bei einem stetig gekrümmten Körper \(\mathfrak{K}\) diese Funktion jedenfalls eine durchaus bestimmte ist. Denn nehmen wir an, es gäbe für \(\mathfrak{K}\) noch eine zweite auf \(\mathfrak{E}\) stetige und positive Funktion \(F^{*}(\alpha,\beta,\gamma)\), welche in derselben \NFolio{MK26}{481}Weise wie \(F\) in \Go{or-eq-817-87}{(87)} eintreten könnte, so wäre dann für jeden beliebigen konvexen Körper \(\mathfrak{K}'\) stets
\[\EqKey{or-eq-818-88}\int H'F^{*}d\omega=\int H'Fd\omega, \quad \int H'(F^{*}-F)d\omega=0. \tag{88}\]
Da \(F^{*}-F\) auf \(\mathfrak{E}\) nicht durchweg Null ist, können wir auf \(\mathfrak{E}\) einen Punkt finden, wo \(F^{*}-F\neq 0\) ist, und hernach können wir, da \(F^{*}-F\) auf \(\mathfrak{E}\) stetig ist, eine ganze Kalotte um diesen Punkt bestimmen, (die wir kleiner als eine Halbkugel wählen), sodaß \(F^{*}-F\) daselbst überall \(\neq 0\) und also von konstantem Vorzeichen, etwa stets \(>0\) ist. Wir setzen auf die Kalotte die Kegelkappe, bei welcher die Kalotte die Basis bildet und die Erzeugenden des Mantels die Kugelfläche \(\mathfrak{E}\) im Rande der Kalotte berühren, und nehmen nun in der Gleichung \Go{or-eq-818-88}{(88)} für \(\mathfrak{K}'\) einmal den Körper, der aus der Kugel \(\mathfrak{G}\) und dieser Kappe besteht, ein andres Mal \(\mathfrak{G}\) selbst, so hat das Integral \(\int H'(F^{*}-F)d\omega\) im ersten Falle einen größeren Wert als im zweiten Falle und kann daher nicht in beiden Fällen Null sein.

42. Nehmen wir mit dem Körper \(\mathfrak{K}'\), für den \Go{or-eq-817-87}{(87)} gebildet ist, die Translation vom Nullpunkte nach einem Punkte \(a\), \(b\), \(c\) vor, so ist \(H'(\alpha,\beta,\gamma)\) durch
\[H'(\alpha,\beta,\gamma)+a\alpha+b\beta+c\gamma\]
zu ersetzen. Da nun hierbei der Wert \(3V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})\) sich nicht ändert und die Größen \(a\), \(b\), \(c\) völlig beliebig sind, so ersehen wir:

\emph{Die Krümmungsfunktion \(F\) für einen stetig gekrümmten Körper muß stets die drei Bedingungsgleichungen erfüllen:}
\[\EqKey{or-eq-820-89}\int\alpha Fd\omega=0, \quad \int\beta Fd\omega=0, \quad \int\gamma Fd\omega=0. \tag{89}\]

Andrerseits erhellt, daß, wenn wir mit \(\mathfrak{K}\) eine Translation vornehmen, dabei die Krümmungsfunktion invariant ist. Unter den sämtlichen, aus \(\mathfrak{K}\) durch Translationen abzuleitenden Körpern können wir einen bestimmten Körper durch die Lage des Schwerpunkts fixieren.

Ist \(t\) ein positiver Parameter, so hat \(t\mathfrak{K}\) die Krümmungsfunktion \(t^{2}F\), wenn \(F\) die Krümmungsfunktion von \(\mathfrak{K}\) ist; dieses folgt unmittelbar aus der Formel
\[3V(\mathfrak{K}',t\mathfrak{K},t\mathfrak{K})=3t^{2}V(\mathfrak{K}',\mathfrak{K},\mathfrak{K}).\]

43. Unsere weiteren Entwicklungen nun werden darauf gerichtet sein, den folgenden sehr bemerkenswerten Satz zu beweisen:

\emph{Ist \(F(\alpha,\beta,\gamma)\) eine auf der Kugelfläche \(\mathfrak{E}\) beliebig vorgeschriebene, daselbst stetige und durchweg positive Funktion, welche die drei Bedingungsgleichungen}
\[\int\alpha Fd\omega=0, \quad \int\beta Fd\omega=0, \quad \int\gamma Fd\omega=0\] \NFolio{MK26}{482}\emph{erfüllt, so gibt es immer einen stetig gekrümmten konvexen Körper \(\mathfrak{K}\) mit \(F(\alpha,\beta,\gamma)\) als Krümmungsfunktion, und dieser Körper ist bestimmt bis auf eine willkürliche Translation, durch die man ihn noch abändern kann}, also eindeutig festgelegt, wenn noch zusätzlich gefordert wird, daß sein Schwerpunkt im Nullpunkte liegen soll.

Wir beweisen zunächst den Nachsatz, daß den hier gestellten Forderungen, wenn überhaupt, jedenfalls nur durch einen einzigen Körper genügt werden kann. In der Tat, nehmen wir an, es sei ein konvexer Körper \(\mathfrak{K}\) gefunden mit \(F\) als Krümmungsfunktion und mit dem Schwerpunkte im Nullpunkte, und es sei \(H\) die Stützebenenfunktion von \(\mathfrak{K}\). Zunächst ist klar, daß unter den mit \(\mathfrak{K}\) homothetischen Körpern kein anderer diese beiden Eigenschaften mit \(\mathfrak{K}\) teilt.

Das Volumen von \(\mathfrak{K}\) ist durch
\[V=\frac{1}{3}\int HFd\omega\]
dargestellt. Ist sodann \(\mathfrak{K}'\) mit der Stützebenenfunktion \(H'\) und dem Volumen \(V'\) ein beliebiger konvexer Körper, der mit \(\mathfrak{K}\) nicht homothetisch ist, so ergibt das allgemeine Theorem \(\frac{V_1}{\sqrt[3]{V_3}}>\frac{V_0}{\sqrt[3]{V_0}}\) auf die Körper \(\mathfrak{K}\) und \(\mathfrak{K}'\) angewandt:
\[\frac{1}{3}\int\frac{H'}{\sqrt[3]{V'}}Fd\omega>\frac{1}{3}\int\frac{H}{\sqrt[3]{V}}Fd\omega. \tag{90}\]
Darin sind nun \(\frac{H}{\sqrt[3]{V}}\) und \(\frac{H'}{\sqrt[3]{V'}}\) die Stützebenenfunktionen der Körper
\[\mathfrak{L}=\frac{1}{\sqrt[3]{V}}\mathfrak{K} \text{ und } \mathfrak{L}'=\frac{1}{\sqrt[3]{V'}}\mathfrak{K}',\]
und diese zwei mit \(\mathfrak{K}\) bez. \(\mathfrak{K}'\) homothetischen Körper sind dadurch charakterisiert, daß sie ein Volumen \(=1\) haben.

Damit kommen wir zu folgendem Ergebnisse, welches zeigt, daß der Körper \(\mathfrak{K}\) eindeutig bestimmt ist.

\emph{Man betrachte für alle möglichen konvexen Körper \(\mathfrak{L}\) vom Volumen \(1\) das Integral}
\[J(\mathfrak{L})=\frac{1}{3}\int LFd\omega,\]
\emph{wobei \(L=L(\alpha,\beta,\gamma)\) die Stützebenenfunktion von \(\mathfrak{L}\) und \(F=F(\alpha,\beta,\gamma)\) die gegebene Funktion für die Argumente \(\alpha\), \(\beta\), \(\gamma\), die Normale in \(d\omega\), bedeute; gibt es einen stetig gekrümmten konvexen Körper \(\mathfrak{K}\) mit \(F\) als Krümmungsfunktion, so hat dieses Integral \(J(\mathfrak{L})\) für einen ganz bestimmten Körper \(\mathfrak{L}\) mit dem Nullpunkte als Schwerpunkt (und für die aus ihm durch} \NFolio{MK26}{483}\emph{Translationen hervorgehenden Körper) einen kleinsten Wert \(J\), und alsdann ist \(\mathfrak{K}\) identisch mit \(\sqrt{J}\mathfrak{L}\) oder geht aus letzterem Körper durch eine Translation hervor.}

44. Zugleich werden wir hierdurch auf ein gewisses Variationsproblem hingewiesen, das in nahem Zusammenhange mit der von uns zu behandelnden Aufgabe steht; und in der Tat erkennen wir sofort, daß die Differentialgleichung zu diesem Variationsproblem
\[RT-S^{2}=F(\vartheta,\psi)\]
wird, worin \(F\) die gegebene, den Gleichungen \Go{or-eq-820-89}{(89)} genügende Funktion ist, und die in \(R\), \(S\), \(T\) auftretende Funktion \(H(\vartheta,\psi)\) gefunden werden soll. Diese Gleichung ist nach den Ausdrücken von \(R\), \(S\), \(T\) in \Go{or-eq-708-17}{(17)} für \(H(\vartheta,\psi)\) eine quadratische Differentialgleichung zweiter Ordnung von dem \Sp{Monge-Ampère}schen Typus; sie transformiert sich, wenn wir auf der Oberfläche des gesuchten Körpers die Koordinate \(z\) als Funktion von \(x\), \(y\) einführen, in die Gleichung:
\[rt-s^{2}=f(p,q)\]
für diese Funktion \(z(x,y)\), wobei
\[\frac{\partial z}{\partial x}=p, \quad \frac{\partial z}{\partial y}=q, \quad \frac{\partial^{2}z}{\partial x^{2}}=r, \quad \frac{\partial^{2}z}{\partial x\partial y}=s, \quad \frac{\partial^{2}z}{\partial y^{2}}=t\]
gesetzt ist und
\[\frac{f(p,q)}{(1+p^{2}+q^{2})^{2}}=F\]
als eine beliebige eindeutige und stetige Funktion in
\[\alpha=\frac{-p}{\sqrt{1+p^{2}+q^{2}}}, \quad \beta=\frac{-q}{\sqrt{1+p^{2}+q^{2}}}, \quad \gamma=\frac{1}{\sqrt{1+p^{2}+q^{2}}}\]
vorgeschrieben sein kann, die nur den Gleichungen \Go{or-eq-820-89}{(89)} zu genügen hat.

Wir werden jetzt ein gewisses Problem mit einer nur \emph{endlichen} Anzahl von Parametern, sozusagen eine Art von Differenzengleichung erledigen und hernach von diesem Probleme aus durch einen Grenzübergang zur Lösung der hier gestellten Aufgabe, die von einer kontinuierlichen Funktion \(F\) handelt, gelangen.

\Head{\SecKey{15-s9}\HeadMark{15-h831}{§ 9. Bestimmung eines Polyeders durch die Normalen und die Inhalte der Seitenflächen}§ 9.\NL Bestimmung eines Polyeders durch die Normalen und die Inhalte der Seitenflächen.}
45. Es sei \(\mathfrak{P}\) ein beliebiges Polyeder mit \(n\) Seitenflächen, die in irgend einer Ordnung numeriert seien. Wir wollen annehmen, der Nullpunkt liege in \(\mathfrak{P}\) selbst, sei es im Inneren, sei es auf der Begrenzung von \(\mathfrak{P}\). Wir bezeichnen für \(i=1,2,\cdots n\) mit \((\alpha_i,\beta_i,\gamma_i)\) die äußere \NFolio{MK26}{484}Normale, mit \(F_i\) den Flächeninhalt der \(i^{\text{ten}}\) Seitenfläche von \(\mathfrak{P}\), mit \(p_i\) die Länge des vom Nullpunkt auf die Ebene dieser Fläche gefällten Lotes, endlich mit \(V\) das Volumen von \(\mathfrak{P}\).

Die Richtungen \((\alpha_i,\beta_i,\gamma_i)\) sind gewiß so beschaffen, daß sie nicht sämtlich \emph{einer} Ebene angehören; die Größen \(F_i\) sind sämtlich \(>0\). Bei einer Translation des Polyeders \(\mathfrak{P}\) bleiben alle Größen \(\alpha_i\), \(\beta_i\), \(\gamma_i\), \(F_i\) ungeändert.

Indem wir das Polyeder \(\mathfrak{P}\) nach der in \Go{or-15-s2}{§ 2} entwickelten Methode als Grenze von vollkommenen Ovaloiden darstellen und die Formel \Go{or-eq-814-86}{(86)} heranziehen, gewinnen wir die folgende Regel:

\emph{Ist \(\mathfrak{Q}\) ein beliebiger konvexer Körper, \(Q\) seine Stützebenenfunktion und setzen wir allgemein \(Q(\alpha_i,\beta_i,\gamma_i)=q_i\), so wird das gemischte Volumen}
\[\EqKey{or-eq-835-91}V(\mathfrak{Q},\mathfrak{P},\mathfrak{P})=\frac{1}{3}(F_1q_1+F_2q_2+\cdots+F_nq_n). \tag{91}\]

Insbesondere entnehmen wir daraus für das Volumen von \(\mathfrak{P}\) den Ausdruck
\[V=\frac{1}{3}(F_1p_1+F_2p_2+\cdots+F_np_n). \tag{92}\]

Genau so, wie wir aus \Go{or-eq-817-87}{(87)} die drei Gleichungen \Go{or-eq-820-89}{(89)} folgerten, schließen wir aus \Go{or-eq-835-91}{(91)} durch beliebige Translation des Körpers \(\mathfrak{Q}\) auf das notwendige Bestehen der drei Gleichungen:
\[\EqKey{or-eq-837-93}\sum F_i\alpha_i=0, \quad \sum F_i\beta_i=0, \quad \sum F_i\gamma_i=0 \quad (i=1,2,\cdots n). \tag{93}\]

Bezeichnen wir das Volumen von \(\mathfrak{Q}\) mit \(V_{*}\) und bilden wir unsere allgemeine Ungleichung \(\frac{3V_1}{\sqrt[3]{V_3}}\geqq\frac{3V_0}{\sqrt[3]{V_0}}\) in Bezug auf das Polyeder \(\mathfrak{P}\) als ersten und den Körper \(\mathfrak{Q}\) als zweiten Körper, so finden wir, daß stets
\[\EqKey{or-eq-838-94}\frac{F_1q_1+F_2q_2+\cdots+F_nq_n}{V_{*}^{\frac{1}{3}}}\geqq\frac{F_1p_1+F_2p_2+\cdots+F_np_n}{V^{\frac{1}{3}}} \tag{94}\]
ist und hierin das Gleichheitszeichen nur dann gilt, wenn \(\mathfrak{Q}\) mit \(\mathfrak{P}\) homothetisch ist.

Wir werden nunmehr den folgenden Satz beweisen\Fn{Diesen Satz habe ich zuerst in dem Aufsatze: \emph{Allgemeine Lehrsätze über die konvexen Polyeder}, Gött. Nachr. 1897 publiziert.}:

\emph{Es seien \(n\) beliebige Richtungen \((\alpha_i,\beta_i,\gamma_i)\) für \(i=1,2,\cdots n\) gegeben, die nicht sämtlich einer Ebene angehören, und dazu \(n\) beliebige positive Größen \(F_i\), sodaß die drei Gleichungen bestehen}
\[\sum F_i\alpha_i=0, \quad \sum F_i\beta_i=0, \quad \sum F_i\gamma_i=0 \quad (i=1,2,\cdots n);\] \NFolio{MK26}{485}\emph{alsdann gibt es stets ein Polyeder \(\mathfrak{P}\) mit \(n\) Seitenflächen, wofür die Richtungen \((\alpha_i,\beta_i,\gamma_i)\) die äußeren Normalen und die Größen \(F_i\) die Flächeninhalte dieser Seitenflächen bilden, und dieses Polyeder \(\mathfrak{P}\) ist vollkommen bestimmt bis auf eine beliebige Translation, durch die man dasselbe noch variieren kann}, also eindeutig festgelegt, wenn ferner noch die Lage seines Schwerpunktes beliebig vorgeschrieben wird.

46. Um zu einem Beweise dieses Satzes zu gelangen, fassen wir jetzt die Gesamtheit aller möglichen Polyeder mit \(n\) oder weniger Seitenflächen ins Auge, welche die äußeren Normalen der Seitenflächen nur unter den \(n\) Richtungen \((\alpha_i,\beta_i,\gamma_i)\) besitzen und welche ferner den Nullpunkt in sich schließen.

Sind \(q_1\), \(q_2\), \(\cdots\) \(q_n\) irgend welche \(n\) Größen, sämtlich \(\geqq 0\) und derart, daß die \(n\) Ungleichungen
\[\EqKey{or-eq-842-95}\alpha_ix+\beta_iy+\gamma_iz\leqq q_i \quad (i=1,2,\cdots n) \tag{95}\]
ein wirkliches Polyeder definieren, so bezeichnen wir dieses Polyeder mit \(\mathfrak{K}(q_1,q_2,\cdots q_n)\) oder \(\mathfrak{K}(q_i)\), sein Volumen mit \(V(q_1,q_2,\cdots q_n)\) oder \(V(q_i)\). Dabei kann auch ein Teil dieser Ungleichungen eine Folge der übrigen sein, das Polyeder also weniger als \(n\) wirkliche Seitenflächen besitzen. Wir bezeichnen ferner mit \(q_i^{*}\) den größten Wert von \(\alpha_ix+\beta_iy+\gamma_iz\) in \(\mathfrak{K}(q_i)\); für diejenigen Indizes \(i\), wobei \(\mathfrak{K}\) eine wirkliche Seitenfläche mit der Normale \((\alpha_i,\beta_i,\gamma_i)\) besitzt, ist immer \(q_i^{*}=q_i\), während wir bei den anderen Indizes nur \(q_i\geqq q_i^{*}\) behaupten können. Wir nennen \(q_1^{*}\), \(q_2^{*}\), \(\cdots\) \(q_n^{*}\) die \emph{tangentialen Parameter} von \(\mathfrak{K}(q_1,q_2,\cdots q_n)\); offenbar ist
\[\mathfrak{K}(q_1,q_2,\cdots q_n)=\mathfrak{K}(q_1^{*},q_2^{*},\cdots q_n^{*}).\]

Existiert nun ein Polyeder \(\mathfrak{P}=\mathfrak{K}(p_1,p_2,\cdots p_n)\) gemäß den Forderungen unseres Satzes, so zeigt die Ungleichung \Go{or-eq-838-94}{(94)}, daß unter allen vorhandenen Körpern \(\mathfrak{K}(q_1,q_2,\cdots q_n)\) eben dieses Polyeder \(\mathfrak{P}\) und die ihm homothetischen Körper den kleinsten Wert des Ausdrucks
\[\frac{F_1q_1+F_2q_2+\cdots+F_nq_n}{\left(V(q_1,q_2,\cdots q_n)\right)^{\frac{1}{3}}}\]
liefern. Daraus erhellt zunächst der letzte Teil jenes Satzes, daß nämlich das gesuchte Polyeder \(\mathfrak{P}\) gewiß nur auf eine Art, abgesehen von einer Translation, bestimmt werden kann.

Nunmehr wollen wir die wirkliche Existenz jenes Polyeders \(\mathfrak{P}\) dartun.

47. Wir zeigen vor allem, daß, wie die \(n\) Richtungen \((\alpha_i,\beta_i,\gamma_i)\) vorausgesetzt sind, gewiß irgend welche Polyeder \(\mathfrak{K}(q_1,q_2,\cdots q_n)\) vorhanden sind. In der Tat, der durch die \(n\) Ungleichungen
\[\EqKey{or-eq-845-96}\alpha_ix+\beta_iy+\gamma_iz\leqq 1 \quad (i=1,2,\cdots n) \tag{96}\]
definierte Bereich \(\mathfrak{K}(1,1,\cdots 1)=\mathfrak{K}(1)\) stellt ein solches Polyeder, und \NFolio{MK26}{486}zwar wirklich mit \(n\) Seitenflächen vor. Denn diese Ungleichungen sind die Bedingungen von \(n\) \emph{verschiedenen} Tangentialebenen an die Kugel \(\mathfrak{G}\); der Bereich enthält daher die Kugel \(\mathfrak{G}\) in sich und besitzt jene \(n\) Ebenen als extreme Stützebenen. Andrerseits kann dieser Bereich \(\mathfrak{K}(1)\) sich nicht ins Unendliche erstrecken; denn der Abstand eines beliebigen Punktes \(x\), \(y\), \(z\) in ihm von der \(i^{\text{ten}}\) jener Stützebenen wird
\[t_i=1-\alpha_ix-\beta_iy-\gamma_iz\geqq 0\]
und entnehmen wir aus den Gleichungen \Go{or-eq-837-93}{(93)} dann
\[\sum F_it_i=\sum F_i \quad (i=1,2,\cdots n).\]

Da die Werte \(F_i\) sämtlich \(>0\) sind, besteht hiernach für eine jede Größe \(t_i\) eine obere Grenze. Nun können wir unter den Stützebenen \Go{or-eq-845-96}{(96)} gewiß drei solche herausgreifen, die sich in einem Punkte schneiden; durch die oberen Grenzen der drei zugehörigen Größen \(t_i\) werden dann drei zu ihnen parallele Ebenen angewiesen, welche mit den ersteren zusammen ein Parallelepipedum bestimmen, in dem der Bereich \(\mathfrak{K}(1)\) ganz enthalten sein muß. Danach liegt dieser Bereich ganz im Endlichen. Das Volumen von \(\mathfrak{K}(1)\) setzen wir \(=\frac{1}{l^{3}}\), alsdann hat \(\mathfrak{K}(l,l,\cdots l)\) das Volumen \(1\). Weiter wird überhaupt für beliebige endliche Werte \(q_1\), \(q_2\), \(\cdots\) \(q_n\) der durch die Ungleichungen \Go{or-eq-842-95}{(95)} bestimmte Bereich ganz im Endlichen liegen und bei lauter positiven Werten \(q_i\) stets ein wirkliches Polyeder, wenn auch nicht immer mit \(n\) Seitenflächen, vorstellen.

48. Wir betrachten jetzt in der \(n\)-fachen Mannigfaltigkeit \(\mathfrak{M}\) von \(n\) beliebig veränderlichen reellen Größen \(q_1\), \(q_2\), \(\cdots\) \(q_n\) den Bereich \(\mathfrak{B}\) aller solchen Systeme \(q_1\), \(q_2\), \(\cdots\) \(q_n\), „Punkte“ \((q_i)\), \emph{wobei \(q_1\geqq 0\), \(q_2\geqq 0\), \(\cdots\) \(q_n\geqq 0\) ist und den Größen \(q_1\), \(q_2\), \(\cdots\) \(q_n\) ein Polyeder \(\mathfrak{K}(q_1,q_2,\cdots q_n)\) von einem Volumen}
\[V(q_1,q_2,\cdots q_n)\geqq 1\]
\emph{entspricht.}

Sind \((r_i)\) und \((s_i)\) \((i=1,2,\cdots n)\) zwei beliebige Punkte dieses Bereichs \(\mathfrak{B}\) und \((r_i^{*})\) bez. \((s_i^{*})\) die tangentialen Parameter von \(\mathfrak{K}(r_i)\) und \(\mathfrak{K}(s_i)\) und ist \(t\) ein Werth \(>0\) und \(<1\), so besitzt der aus diesen zwei Polyedern abzuleitende Bereich \((1-t)\mathfrak{K}(r_i)+t\mathfrak{K}(s_i)\) nach \Go{or-eq-781-77}{(77)} ein Volumen
\[\geqq\left((1-t)\sqrt[3]{V(r_i)}+t\sqrt[3]{V(s_i)}\right)^{3}\geqq((1-t)+t)^{3}=1.\]
Die Stützebenenfunktion des letzteren Bereichs hat für die Argumente \(\alpha_i\), \(\beta_i\), \(\gamma_i\) den Wert \((1-t)r_i^{*}+ts_i^{*}\), und danach ist dieser Bereich entweder identisch, oder, wenn nicht identisch, so doch jedenfalls ganz enthalten in dem Bereich
\[\alpha_ix+\beta_iy+\gamma_iz\leqq(1-t)r_i^{*}+ts_i^{*} \quad (i=1,2,\cdots n),\] \NFolio{MK26}{487}der dadurch gewiß auch ein Polyeder vorstellt, und um so mehr dann enthalten im Polyeder \(\mathfrak{K}((1-t)r_i+ts_i)\). Mithin ist für das letztere Polyeder notwendig ebenfalls das Volumen \(\geqq 1\), also
\[V((1-t)r_i+ts_i)\geqq 1.\]

Der Bereich \(\mathfrak{B}\) hat danach die Eigenschaft, mit irgend zwei Punkten \((r_i)\), \((s_i)\) stets die ganze sie verbindende „Strecke“ von Punkten \(((1-t)r_i+ts_i)\) zu enthalten, und ist deshalb als ein \emph{„konvexes Gebilde“} in der Mannigfaltigkeit \(\mathfrak{M}\) anzusprechen. Da \(V(q_1,q_2,\cdots q_n)\) eine stetige Function der Argumente ist, wird ferner der Bereich \(\mathfrak{B}\) \emph{abgeschlossen} sein und wird seine Begrenzung von denjenigen Punkten \((q_i)\) gebildet werden, für welche
\[V(q_1,q_2,\cdots q_n)=1\]
ist. Wir haben jetzt nach dem kleinsten Werte des mit den gegebenen positiven Größen \(F_i\) zu bildenden linearen Ausdrucks
\[\EqKey{or-eq-849-97}F_1q_1+F_2q_2+\cdots+F_nq_n \tag{97}\]
im ganzen Bereiche \(\mathfrak{B}\) zu fragen. Der Bereich \(\mathfrak{B}\) erstreckt sich ins Unendliche. Insbesondere ist \(q_1=q_2=\cdots=q_n=l\) ein Punkt aus \(\mathfrak{B}\). Nun wird durch die Ungleichung
\[F_1q_1+F_2q_2+\cdots+F_nq_n\leqq l(F_1+F_2+\cdots+F_n)\]
ein Teil von \(\mathfrak{B}\) bestimmt, der ganz im Endlichen liegt und zum mindesten jenen speziellen Punkt enthält. In diesem Teile hat der Ausdruck \Go{or-eq-849-97}{(97)} sicher einen bestimmten kleinsten Wert, welcher nun zugleich das Minimum dieses Ausdrucks \Go{or-eq-849-97}{(97)} im ganzen Bereiche \(\mathfrak{B}\) sein wird.

Dieser kleinste Wert von \Go{or-eq-849-97}{(97)} in \(\mathfrak{B}\) sei \(3V^{\frac{2}{3}}\), und es sei \(r_1\), \(r_2\), \(\cdots\) \(r_n\) ein Punkt in \(\mathfrak{B}\), für den dieser Wert eintritt. Der Punkt \((r_i)\) liegt dann jedenfalls auf der Begrenzung von \(\mathfrak{B}\), es stellt also \(\mathfrak{K}(r_i)\) ein Polyeder vom Volumen \(1\) vor. Nehmen wir mit diesem Polyeder diejenige Translation vor, wodurch sein Schwerpunkt in den Nullpunkt fällt, so treten an Stelle der Parameter \(r_i\) gewisse Werte \(r_i+a\alpha_i+b\beta_i+c\gamma_i\); für diese hat dann aber der Ausdruck \Go{or-eq-849-97}{(97)} genau denselben Wert, da wir für die Größen \(F_i\) die Gleichungen \Go{or-eq-837-93}{(93)} als bestehend angenommen haben. Danach können wir auch von vornherein uns die Parameter \(r_i\) so beschaffen denken, daß der Schwerpunkt von \(\mathfrak{K}(r_i)\) sich im Nullpunkte befindet. Alsdann sind notwendig die Größen \(r_1\), \(r_2\), \(\cdots\) \(r_n\) sämtlich \(>0\). Für alle Punkte \((q_i)\) in \(\mathfrak{B}\) gilt nun die Ungleichung
\[\EqKey{or-eq-850-98}F_1q_1+F_2q_2+\cdots+F_nq_n\geqq 3V^{\frac{2}{3}} \tag{98}\]
und haben wir hierin also die Bedingung einer „Stützebene“ an \(\mathfrak{B}\) durch den Punkt \((r_i)\), d. h. einer solchen Ebene, welche auf einer Seite von sich gar keinen Punkt von \(\mathfrak{B}\) liegen hat.

\NFolio{MK26}{488}Für das Polyeder \(\mathfrak{K}(r_1,r_2,\cdots r_n)\) bedeute allgemein \(\Phi_i\) den Flächeninhalt der Seitenfläche mit der äußeren Normale \((\alpha_i,\beta_i,\gamma_i)\), wobei wir \(\Phi_i=0\) zu setzen hätten, falls eine solche Seitenfläche im Polyeder nicht wirklich vorkäme. Alsdann können wir zeigen, daß die Ebene
\[\frac{1}{3}(\Phi_1q_1+\Phi_2q_2+\cdots+\Phi_nq_n)=1,\]
die jedenfalls durch den Punkt \((r_i)\) geht, die \emph{einzige} Stützebene an \(\mathfrak{B}\) durch diesen Punkt vorstellt, daß mithin die \(n\) Gleichungen
\[\EqKey{or-eq-851-99}\Phi_i=\frac{F_i}{V^{\frac{2}{3}}} \quad (i=1,2,\cdots n) \tag{99}\]
gelten müssen. Denn hätten nicht diese \(n\) Gleichungen sämtlich statt, so könnten wir in der durch \Go{or-eq-850-98}{(98)} dargestellten Stützebene an \(\mathfrak{B}\) einen Punkt \((r_i+s_i)\) finden, für den
\[\frac{1}{3}(\Phi_1s_1+\Phi_2s_2+\cdots+\Phi_ns_n)>0\]
ausfällt und noch alle Werte \(r_i+s_i>0\) sind. Nun ist \(V(r_i)=1\) und nach \Go{or-eq-835-91}{(91)} das gemischte Volumen
\[V(\mathfrak{K}(r_i+s_i),\mathfrak{K}(r_i),\mathfrak{K}(r_i))=1+\frac{1}{3}\sum\Phi_is_i>1;\]
infolgedessen wird das Volumen von \((1-t)\mathfrak{K}(r_i)+t\mathfrak{K}(r_i+s_i)\) dem Ausdrucke \Go{or-eq-767-60}{(60)} zufolge bei hinreichend kleinen positiven Werten \(t\) sicher \(>1\) und umsomehr nach den oben gemachten Bemerkungen dann
\[V((1-t)r_i+t(r_i+s_i))=V(r_i+ts_i)>1.\]
Dieses könnte aber nicht der Fall sein, weil der Punkt \((r_i+ts_i)\) in einer Stützebene an \(\mathfrak{B}\) liegt, somit gewiß nicht ein innerer Punkt von \(\mathfrak{B}\) sein kann.

Damit ist in der Tat bewiesen, daß die \(n\) Gleichungen \Go{or-eq-851-99}{(99)} gelten müssen. Setzen wir \(V^{\frac{1}{3}}r_i=p_i\), so besitzt alsdann das Polyeder \(\mathfrak{K}(p_i)\) zu den Normalen \((\alpha_i,\beta_i,\gamma_i)\) die Inhalte \(F_i\) der Seitenflächen, entspricht mithin genau den Forderungen unseres Satzes in 45.

\Head{\SecKey{15-s10}\HeadMark{15-h853}{§ 10. Bestimmung eines konvexen Körpers zu einer gegebenen Krümmungsfunktion}§ 10.\NL Bestimmung eines konvexen Körpers zu einer gegebenen Krümmungsfunktion.}
49. Auf den soeben gewonnenen Satz über Polyeder gründen wir nun den Beweis des Satzes in 43. über die Existenz eines stetig gekrümmten konvexen Körpers zu einer gegebenen Krümmungsfunktion. Dabei wird \NFolio{MK26}{489}uns namentlich die in \Go{or-eq-779-76}{(76)} abgeleitete untere Grenze für die Differenz \(V_1-\sqrt[3]{V_0^{2}V_3}\) von Nutzen sein.

Zunächst haben wir eine Bemerkung über gewisse Einteilungen auf der Kugelfläche \(\mathfrak{E}\) \((x^{2}+y^{2}+z^{2}=1)\) vorauszuschicken. Unter der \emph{Winkeldistanz} zweier Punkte \(\mathfrak{r}\) und \(\mathfrak{r}^{*}\) auf \(\mathfrak{E}\) wollen wir den Winkel \(\mathfrak{r}\mathfrak{o}\mathfrak{r}^{*}\) der Radien vom Nullpunkte \(\mathfrak{o}\) nach diesen Punkten verstehen. Es sei \(\theta\) ein beliebiger positiver Wert, den wir \(<\frac{\pi}{4}\) annehmen. Wir bestimmen auf \(\mathfrak{E}\) successive Punkte \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\cdots\) derart, daß die Winkeldistanz jedes folgenden Punktes von allen vorhergehenden \(>\theta\) ist. Da die Oberfläche von \(\mathfrak{E}\) eine endliche Größe hat, können wir eine solche Reihe von Punkten nicht unbegrenzt bilden, sondern \emph{wir gelangen} schließlich \emph{zu einer endlichen Reihe \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\cdots\) \(\mathfrak{r}_n\) derart, daß} nun \emph{für jeden beliebigen Punkt \(\mathfrak{r}\) auf \(\mathfrak{E}\) unter den \(n\) Winkeldistanzen von \(\mathfrak{r}\) nach \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\cdots\) \(\mathfrak{r}_n\) immer wenigstens eine \(\leqq\theta\) ausfällt.}

Es seien \(\xi_i\), \(\eta_i\), \(\zeta_i\) die Koordinaten von \(\mathfrak{r}_i\) \((i=1,2,\cdots n)\). Die \(n\) Ungleichungen
\[\xi_ix+\eta_iy+\zeta_iz\leqq 1 \quad (i=1,2,\cdots n)\]
bestimmen alsdann ein Polyeder mit \(n\) Seitenflächen \(\mathfrak{R}_i\), das ganz in der Kugel mit \(\mathfrak{o}\) als Mittelpunkt vom Radius \(\frac{1}{\operatorname{tg}\theta}\) enthalten ist. Die Pyramide \(\mathfrak{o}\mathfrak{R}_i\) mit \(\mathfrak{o}\) als Spitze und \(\mathfrak{R}_i\) als Basis schneidet aus der Kugelfläche \(\mathfrak{E}\) eine Partie \(\mathfrak{E}_i\) heraus, den Bereich aller der Punkte \(\mathfrak{r}\) auf \(\mathfrak{E}\), für welche die Winkeldistanz von dem betreffenden Punkte \(\mathfrak{r}_i\) nicht größer als von irgend einem der anderen \(n-1\) Punkte \(\mathfrak{r}_j\) \((j\gtrless i)\) ist. Es sei \(E_i\) der Flächeninhalt von \(\mathfrak{E}_i\); das Gebiet \(\mathfrak{E}_i\) enthält gewiß alle Punkte auf \(\mathfrak{E}\) mit einer Winkeldistanz \(\leqq\frac{\theta}{2}\) von \(\mathfrak{r}_i\) und ist selbst ganz enthalten im Gebiet aller Punkte auf \(\mathfrak{E}\) mit einer Winkeldistanz \(\leqq\theta\) von \(\mathfrak{r}_i\); daraus folgt
\[2\pi\left(1-\cos\frac{\theta}{2}\right)<E_i<2\pi(1-\cos\theta).\]
Da überdies
\[E_1+E_2+\cdots+E_n=4\pi\]
ist, so haben wir
\[\frac{1}{2}n\left(1-\cos\frac{\theta}{2}\right)<1<\frac{1}{2}n(1-\cos\theta).\]

50. Es sei nun \(F(\alpha,\beta,\gamma)\) die gegebene auf \(\mathfrak{E}\) durchweg stetige und positive Funktion, welche die drei Gleichungen
\[\EqKey{or-eq-857-100}\int\alpha Fd\omega=0, \quad \int\beta Fd\omega=0, \quad \int\gamma Fd\omega=0 \tag{100}\]
erfüllt und als Krümmungsfunktion eines gewissen konvexen Körpers erkannt werden soll.

\NFolio{MK26}{490}Verstehen wir unter \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) ebenfalls einen beliebigen Punkt auf \(\mathfrak{E}\), so stellt
\[S(\alpha^{*},\beta^{*},\gamma^{*})=\frac{1}{2}\int|\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}|F(\alpha,\beta,\gamma)d\omega \tag{101}\]
eine Funktion der Argumente \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) dar, welche gleichfalls auf \(\mathfrak{E}\) durchweg stetig und positiv sein wird, und besitzt diese Funktion dann auf \(\mathfrak{E}\) ein bestimmtes \emph{Minimum}, das wir \(S_0\) nennen und das auch noch \(>0\) sein wird.

51. Wir denken uns jetzt eine Massenbelegung der Kugelfläche \(\mathfrak{E}\) vorgenommen, wobei die Flächendichtigkeit an einem Punkte \(\alpha\), \(\beta\), \(\gamma\) durch \(F(\alpha,\beta,\gamma)\) dargestellt ist. Der Schwerpunkt der Belegung des Gebiets \(\mathfrak{E}_i\) wird alsdann, da der Sektor \(\mathfrak{o}\mathfrak{E}_i\) mit \(\mathfrak{o}\) als Spitze und \(\mathfrak{E}_i\) als Basis ein konvexer Körper ist und die Punkte auf \(\mathfrak{E}_i\) eine Winkeldistanz \(\leqq\theta\) von \(\mathfrak{r}_i\) haben, ein Punkt \(\mathfrak{q}_i\) sein, der eine Entfernung \(\varrho_i>\cos\theta\) und \(<1\) von \(\mathfrak{o}\) besitzt und so gelegen ist, daß der Strahl \(\mathfrak{o}\mathfrak{q}_i\) in seiner Verlängerung einen Punkt \(\mathfrak{p}_i\) innerhalb \(\mathfrak{E}_i\) trifft. Wir bezeichnen mit \(\alpha_i\), \(\beta_i\), \(\gamma_i\) die Koordinaten von \(\mathfrak{p}_i\), sodaß \(\varrho_i\alpha_i\), \(\varrho_i\beta_i\), \(\varrho_i\gamma_i\) die von \(\mathfrak{q}_i\) sind. Setzen wir noch
\[\EqKey{or-eq-859-102}\int\limits_{(\mathfrak{E}_i)}Fd\omega=\frac{F_i}{\varrho_i}, \tag{102}\]
so wird
\[\int\limits_{(\mathfrak{E}_i)}\alpha Fd\omega=\alpha_iF_i, \quad \int\limits_{(\mathfrak{E}_i)}\beta Fd\omega=\beta_iF_i, \quad \int\limits_{(\mathfrak{E}_i)}\gamma Fd\omega=\gamma_iF_i; \tag{103}\]
darin sind die vier Integrale über den Bereich \(\mathfrak{E}_i\) zu erstrecken. Für die damit eingeführten \(n\) Richtungen \(\alpha_i\), \(\beta_i\), \(\gamma_i\) und \(n\) positiven Größen \(F_i\) werden nunmehr auf Grund der Gleichungen \Go{or-eq-857-100}{(100)} die Beziehungen
\[\sum\alpha_iF_i=0, \quad \sum\beta_iF_i=0, \quad \sum\gamma_iF_i=0 \quad (i=1,2,\cdots n) \tag{104}\]
statthaben.

Jeder Punkt auf \(\mathfrak{E}\) besitzt von wenigstens einem der Punkte \(\mathfrak{r}_i\) eine Winkeldistanz \(\leqq\theta\), und sodann von dem zugehörigen Punkte \(\mathfrak{p}_i\) gewiß eine Winkeldistanz \(<2\theta\), weil immer \(\mathfrak{r}_i\) von \(\mathfrak{p}_i\) eine Winkeldistanz \(<\theta\) hat. Da wir nun \(2\theta<\frac{\pi}{2}\) vorausgesetzt haben, können hiernach die \(n\) Richtungen \(\alpha_i\), \(\beta_i\), \(\gamma_i\) gewiß nicht sämtlich in einer Ebene liegen.

Nach dem Satze in 45. wird es nunmehr ein ganz bestimmtes Polyeder \(\mathfrak{P}\) geben mit \(n\) Seitenflächen, den Richtungen \((\alpha_i,\beta_i,\gamma_i)\) als äußeren Normalen und den Größen \(F_i\) als Flächeninhalten dieser Seitenflächen, und zudem noch mit dem Schwerpunkte im Nullpunkte.

52. Wir haben jetzt noch einige allgemeinere Abschätzungen zur Sprache zu bringen.

\NFolio{MK26}{491}Ist \(\mathfrak{K}\) ein beliebiger konvexer Körper mit dem Schwerpunkte im Nullpunkte, \(H\) die Stützebenenfunktion von \(\mathfrak{K}\), so wollen wir das Integral
\[\EqKey{or-eq-863-105}\frac{1}{3}\int H(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma)d\omega=J(\mathfrak{K}) \tag{105}\]
schreiben. Es sei \(G\) das Maximum unter den Werten \(H(\alpha,\beta,\gamma)\) auf \(\mathfrak{E}\), also der Radius der kleinsten, den Körper \(\mathfrak{K}\) ganz in sich enthaltenden Kugel mit dem Nullpunkte als Mittelpunkt, und etwa \(G\alpha^{*}\), \(G\beta^{*}\), \(G\gamma^{*}\) ein solcher Punkt der Begrenzung von \(\mathfrak{K}\), der vom Nullpunkte die Entfernung \(G\) hat. Nach der Definition der Stützebenenfunktion ist dann sicherlich immer
\[\EqKey{or-eq-863-106}G(\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*})\leqq H(\alpha,\beta,\gamma). \tag{106}\]
Andrerseits haben wir, weil der Schwerpunkt von \(\mathfrak{K}\) sich im Nullpunkte befindet, mit Rücksicht auf die Ungleichung \Go{or-eq-766-59}{(59)} stets
\[\EqKey{or-eq-863-107}H(\alpha,\beta,\gamma)\leqq 3H(-\alpha,-\beta,-\gamma). \tag{107}\]

Wir wenden nun auf das Integral \Go{or-eq-863-105}{(105)} die Ungleichung \Go{or-eq-863-106}{(106)} für alle diejenigen Richtungen \(\alpha\), \(\beta\), \(\gamma\) an, wobei \(\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}\geqq 0\) ist, und machen für die anderen Richtungen von \Go{or-eq-863-107}{(107)} Gebrauch; beachten wir noch, daß zufolge der Gleichungen \Go{or-eq-857-100}{(100)} das Integral
\[\frac{1}{2}\int|\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}|F(\alpha,\beta,\gamma)d\omega,\]
erstreckt über die halben Kugelflächen von \(\mathfrak{E}\), wo \(\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}\geqq 0\) bez. \(\leqq 0\) gilt, beide Male denselben Wert hat, mithin, nach der in 50. erklärten Bedeutung der Größe \(S_0\), jedesmal \(\geqq\frac{1}{2}S_0\) sein muß, so folgt
\[\EqKey{or-eq-864-108}J(\mathfrak{K})\geqq\frac{1}{3}\left(S_0+\frac{1}{3}S_0\right)G=\frac{4}{9}S_0G. \tag{108}\]
Setzen wir
\[\int F(\alpha,\beta,\gamma)d\omega=O_0, \tag{109}\]
so wird andrerseits
\[\EqKey{or-eq-864-110}\frac{1}{3}O_0G\geqq J(\mathfrak{K}). \tag{110}\]

Bei der Annahme \(F(\alpha,\beta,\gamma)=1\), wobei die Relationen \Go{or-eq-857-100}{(100)} jedenfalls erfüllt sind, geht auf diese Weise insbesondere
\[\EqKey{or-eq-865-111}\frac{4\pi}{3}G\geqq\frac{1}{3}\int Hd\omega\geqq\frac{4\pi}{9}G \tag{111}\]
hervor.

Setzen wir \(H(\alpha_i,\beta_i,\gamma_i)=q_i\), so ist nach \Go{or-eq-835-91}{(91)} das gemischte Volumen
\[\EqKey{or-eq-866-112}V(\mathfrak{K},\mathfrak{P},\mathfrak{P})=\frac{1}{3}(F_1q_1+F_2q_2+\cdots+F_nq_n). \tag{112}\] \NFolio{MK26}{492}Jeder Punkt \(\alpha\), \(\beta\), \(\gamma\) auf \(\mathfrak{E}\) besitzt von wenigstens einem Punkte \(\alpha_i\), \(\beta_i\), \(\gamma_i\) eine Winkeldistanz \(<2\theta\), also eine geradlinige Distanz \(<2\sin\theta\) und gilt alsdann nach der Ungleichung \Go{or-eq-688-6}{(6)} in \Go{or-15-s1}{§ 1} immer:
\[|H(\alpha,\beta,\gamma)-H(\alpha_i,\beta_i,\gamma_i)|<2\sin\theta\cdot G.\]

Mit Hülfe dieser Beziehung und der Formeln \Go{or-eq-859-102}{(102)} gewinnen wir aus \Go{or-eq-863-105}{(105)} und \Go{or-eq-866-112}{(112)} einerseits:
\[\EqKey{or-eq-867-113}J(\mathfrak{K})>V(\mathfrak{K},\mathfrak{P},\mathfrak{P})-2\sin\theta\cdot O_0G, \tag{113}\]
andrerseits:
\[\EqKey{or-eq-867-114}\frac{1}{\cos\theta}V(\mathfrak{K},\mathfrak{P},\mathfrak{P})>J(\mathfrak{K})-2\sin\theta\cdot O_0G. \tag{114}\]

53. Die abgeleiteten Ungleichungen benutzen wir zunächst, um in Betreff der Ausdehnung des in 51. konstruierten Polyeders \(\mathfrak{P}\) gewisse Grenzen nachzuweisen. Es sei \(P(u,v,w)\) die Stützebenenfunktion von \(\mathfrak{P}\), \(N\) das Maximum unter den Werten \(P(\alpha,\beta,\gamma)\), ferner \(V\) das Volumen von \(\mathfrak{P}\). Aus \Go{or-eq-865-111}{(111)} entnehmen wir
\[\frac{4\pi}{3}N\geqq\frac{1}{3}\int P(\alpha,\beta,\gamma)d\omega\geqq\frac{4\pi}{9}N. \tag{115}\]
Die Oberfläche von \(\mathfrak{P}\) ist
\[F_1+F_2+\cdots+F_n<O_0 \text{ und } >\cos\theta\cdot O_0. \tag{116}\]
Wenden wir nun die allgemeinen Ungleichungen \(V_1^{3}\geqq V_0^{2}V_3\), \(V_2^{3}\geqq V_0V_3^{2}\) für zwei beliebige konvexe Körper auf das Polyeder \(\mathfrak{P}\) und die Kugel \(\mathfrak{G}\) an, so erhalten wir mit Rücksicht hierauf:
\[\EqKey{or-eq-868-117}\frac{1}{27}O_0^{3}>\frac{4\pi}{3}V^{2}, \quad \frac{4\pi}{3}N^{3}>V. \tag{117}\]

Aus \Go{or-eq-867-113}{(113)} gewinnen wir
\[\EqKey{or-eq-869-118}J(\mathfrak{P})>V-2\sin\theta\cdot O_0N \tag{118}\]
und aus \Go{or-eq-867-114}{(114)} und \Go{or-eq-864-108}{(108)}:
\[\EqKey{or-eq-869-119}\frac{V}{\cos\theta}>J(\mathfrak{P})-2\sin\theta\cdot O_0N\geqq\left(\frac{4}{9}S_0-2\sin\theta\cdot O_0\right)N. \tag{119}\]
Mit Hülfe der zweiten Ungleichung in \Go{or-eq-868-117}{(117)} folgt hieraus
\[\EqKey{or-eq-869-120}V^{\frac{2}{3}}>\left(\frac{3}{4\pi}\right)^{\frac{1}{3}}\cos\theta\left(\frac{4}{9}S_0-2\sin\theta\cdot O_0\right). \tag{120}\]

Wir nehmen nun einen Winkel \(\theta_0\) so klein an, daß jedenfalls
\[\sin\theta_0<\frac{2}{9}\frac{S_0}{O_0}\]
ist, und gewinnen dann aus \Go{or-eq-869-120}{(120)} eine von \(\theta\) unabhängige positive Größe \(V_0\) \NFolio{MK26}{493}und hernach aus der zweiten Ungleichung in \Go{or-eq-868-117}{(117)}\Sic{61} eine von \(\theta\) unabhängige Größe \(N_0\) derart, daß immer
\[\EqKey{or-eq-870-121}V\geqq V_0, \quad N_0\geqq N \tag{121}\]
statthat, wenn \(\theta\leqq\theta_0\) ist, was wir von nun an voraussetzen.

Das Polyeder \(\frac{1}{V^{\frac{1}{3}}}\mathfrak{P}\) hat das Volumen \(1\). Aus \Go{or-eq-869-119}{(119)} entnehmen wir
\[J\left(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\right)=\frac{1}{V^{\frac{1}{3}}}J(\mathfrak{P})<\left(\frac{4\pi}{3}\right)^{\frac{2}{3}}\frac{1}{\cos\theta_0}N_0^{2}+2\sin\theta_0\cdot\frac{O_0N_0}{V_0^{\frac{1}{3}}}; \tag{122}\]
die hier rechts stehende Größe setzen wir \(=\frac{4}{9}S_0M_0\), dann ist also
\[\EqKey{or-eq-871-123}J\left(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\right)<\frac{4}{9}S_0M_0. \tag{123}\]

54. Es sei jetzt \(\mathfrak{L}\) ein beliebiger konvexer Körper vom Volumen \(1\) und mit dem Nullpunkte als Schwerpunkt, \(L(u,v,w)\) die Stützebenenfunktion von \(\mathfrak{L}\). Wir fragen, unter welchen Umständen sich
\[\EqKey{or-eq-872-124}J(\mathfrak{L})\leqq J\left(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\right) \tag{124}\]
herausstellen kann. Nach der Formel \Go{or-eq-864-108}{(108)} und infolge der Ungleichung \Go{or-eq-871-123}{(123)} wird hierzu jedenfalls nötig sein, daß \(\mathfrak{L}\) ganz im Inneren der Kugel vom Radius \(M_0\) mit dem Nullpunkt als Mittelpunkt enthalten ist, daß also stets \(L(\alpha,\beta,\gamma)<M_0\) gilt. Nach \Go{or-eq-867-113}{(113)} ist sodann
\[\EqKey{or-eq-872-125}J(\mathfrak{L})>V(\mathfrak{L},\mathfrak{P},\mathfrak{P})-2\sin\theta\cdot O_0M_0. \tag{125}\]

Jetzt ziehen wir die Resultate des \Go{or-15-s6}{§ 6} heran. Bezeichnen wir mit \(D\) das Maximum unter den Quotienten
\[\EqKey{or-eq-873-126}\frac{V^{\frac{1}{3}}L(\alpha,\beta,\gamma)}{P(\alpha,\beta,\gamma)}, \tag{126}\]
so gilt nach \Go{or-eq-779-76}{(76)} die Ungleichung
\[\frac{V(\mathfrak{L},\mathfrak{P},\mathfrak{P})}{V^{\frac{2}{3}}}-1\geqq\varkappa\frac{(D-1)^{6}}{D^{5}}, \tag{127}\]
worin \(\varkappa\) die numerische Konstante \(\frac{1}{2^{10}\cdot 3^{4}\cdot 7^{\frac{4}{3}}}\) bedeutet. Aus \Go{or-eq-872-125}{(125)}, \Go{or-eq-872-124}{(124)}, \Go{or-eq-869-119}{(119)} und \Go{or-eq-870-121}{(121)} schließen wir nun
\[\left(\frac{1}{\cos\theta}-1\right)+2\sin\theta\cdot O_0\left(\frac{M_0}{V_0^{\frac{2}{3}}}+\frac{N_0}{V_0}\right)>\varkappa\frac{(D-1)^{6}}{D^{5}}. \tag{128}\]
Aus dieser Ungleichung entnehmen wir für \(D-1\) eine obere Grenze, die nach Null konvergiert, wenn \(\theta\) nach Null abnimmt.

\NFolio{MK26}{494}Andrerseits haben wir, wenn \(d\) das Minimum der Funktion \Go{or-eq-873-126}{(126)} bedeutet, nach \Go{or-eq-782-78}{(78)} und der an diese Ungleichung angeschlossenen Bemerkung:
\[D^{2}-1\geqq\varkappa\frac{(1-d)^{6}}{d}, \tag{129}\]
und hieraus ergibt sich weiter für \(1-d\) eine obere Grenze, die mit \(\theta\) zugleich nach Null konvergiert. Wir werden somit auch eine Größe \(\varepsilon\), die zugleich mit \(\theta\) nach Null konvergiert, angeben können, sodaß
\[1+\varepsilon\geqq D, \quad d\geqq\frac{1}{1+\varepsilon}\]
gilt, und wir haben damit das Resultat erlangt:

\emph{Soll}
\[J(\mathfrak{L})\leqq J\left(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\right)\]
\emph{ausfallen, so muß jedenfalls \(\mathfrak{L}\) ganz in \((1+\varepsilon)\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\) enthalten sein und selbst das Polyeder \(\frac{1}{1+\varepsilon}\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\) in sich enthalten, wobei \(\varepsilon\) eine gewisse vom Winkel \(\theta\) abhängende Größe bedeutet, die mit nach Null abnehmendem \(\theta\) ebenfalls nach Null konvergiert.}

55. Dieses Resultat zeigt uns sofort (s. 9.), daß, wenn wir den Winkel \(\theta\) nach Null abnehmen lassen, das Polyeder \(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\) nach einem bestimmten konvexen Körper \(\mathfrak{L}\) als Grenze konvergieren muß, welchem die Eigenschaft zukommen wird, daß für ihn unter allen konvexen Körpern vom Volumen \(1\) und dem Nullpunkt als Schwerpunkt das Integral
\[J(\mathfrak{L})=\frac{1}{3}\int L(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma)d\omega,\]
unter \(L\) die Stützebenenfunktion von \(\mathfrak{L}\) verstanden, den kleinsten Wert hat. Bezeichnen wir das betreffende Minimum dieses Integrals mit \(J\), so konvergiert gleichzeitig \(V^{\frac{2}{3}}\) nach \(J\) (s. \Go{or-eq-869-118}{(118)} und \Go{or-eq-869-119}{(119)}) und das Polyeder \(\mathfrak{P}\) nach dem Körper \(\mathfrak{K}=J^{\frac{1}{2}}\mathfrak{L}\).

Ist jetzt \(\mathfrak{K}'\) ein beliebiger konvexer Körper, \(H'\) seine Stützebenenfunktion, \(G'\) das Maximum der Werte \(H'(\alpha,\beta,\gamma)\), so folgt aus \Go{or-eq-867-113}{(113)}, \Go{or-eq-867-114}{(114)} und \Go{or-eq-864-110}{(110)}:
\[|J(\mathfrak{K}')-V(\mathfrak{K}',\mathfrak{P},\mathfrak{P})|<\left(\frac{1}{3}(1-\cos\theta)+2\sin\theta\right)O_0G'.\]
Da nun für ein nach Null abnehmendes \(\theta\) die Größe \(V(\mathfrak{K}',\mathfrak{P},\mathfrak{P})\) nach \NFolio{MK26}{495}\(V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})\) konvergiert, so ersehen wir hieraus, daß allgemein die Darstellung
\[V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})=J(\mathfrak{K}'), \text{ d. i. } =\frac{1}{3}\int H'Fd\omega\]
gilt. Danach ist in der Tat der gefundene konvexe Körper \(\mathfrak{K}\) ein stetig gekrümmter mit \(F(\alpha,\beta,\gamma)\) als Krümmungsfunktion, mithin der Beweis für den Satz in 43. vollständig erbracht.

56. Wir können diesen Satz über die Bestimmung eines konvexen Körpers zu einer gegebenen Krümmungsfunktion \(F\) auch auf Fälle ausdehnen, wo diese vorgelegte Funktion \(F\) nicht durchweg stetig ist. Insbesondere lassen sich alle konvexen Körper, welche in der Regel \emph{konstante} positive Krümmung und nur an singulären Stellen unendliche Krümmung besitzen, durch folgende Aussage charakterisieren:

Es seien auf der Kugelfläche \(\mathfrak{E}\) beliebige Partien \(\mathfrak{N}\) abgegrenzt, denen ein bestimmter und von Null verschiedener Flächeninhalt zukommt und so, daß der Schwerpunkt dieser Partien \(\mathfrak{N}\) für sich, wie der der ganzen Kugelfläche \(\mathfrak{E}\), im Nullpunkte liegt. Alsdann gibt es stets einen und nur einen konvexen Körper \(\mathfrak{K}\) mit dem Nullpunkte als Schwerpunkt, derart daß für jeden beliebigen konvexen Körper \(\mathfrak{K}'\) die Darstellung
\[V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})=\frac{1}{3}\int\limits_{(\mathfrak{N})}H'd\omega\]
gilt, wo \(H'\) die Stützebenenfunktion von \(\mathfrak{K}'\) bedeutet und das Integral nur über die Partien \(\mathfrak{N}\) der Kugelfläche \(\mathfrak{E}\) zu erstrecken ist.

\selectlanguage{german}\frenchspacing
\UnitStart{16}{No. 16}{16. Dichteste gitterförmige Lagerung (1904)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1904), pp.~311--355}
\PaperTitle{\NFolio{MK19}{311}Dichteste gitterförmige Lagerung kongruenter Körper.}
\Center{Von}
\Center{H. Minkowski.}
\Center{Vorgelegt in der Sitzung vom 25. Juni 1904.}
Wir beschäftigen uns hier mit folgendem Probleme: \Sp{Gegeben ist ein beliebiger Grundkörper \(K\). Lauter mit \(K\) kongruente und parallel orientirte Körper in unendlicher Anzahl sollen im Raume in gitterförmiger Anordnung derart gelagert werden, daß keine zwei der Körper in einander eindringen und daß dabei der von den Körpern erfüllte Teil des Raumes gegenüber dem von ihnen freigelassenen möglichst groß ist.}

Unter einer \Sp{gitterförmigen Anordnung} der Körper verstehen wir, daß entsprechende Punkte in ihnen ein parallelepipedisches Punktsystem (Gitter) bilden. Wir beschränken die Untersuchung auf konvexe Körper.

Die Lösung dieses Problems gestattet interessante Anwendungen in der Zahlenlehre und ist auch für die Theorie von der Struktur der Krystalle von Bedeutung\Fn{Vgl. in letzterer Hinsicht: \Sp{Lord Kelvin}, Baltimore lectures on molecular dynamics, London 1904, S. 618 u. flgde.}. Aus der Kenntniß der dichtesten Lagerung von \Sp{Kugeln} folgen (\Go{or-16-s7}{§ 7}) fast unmittelbar alle Tatsachen der \Sp{Gauß-Dirichlet}'schen Theorie der Parallelgitter (d. s. die Sätze über die arithmetische Reduktion der positiven ternären quadratischen Formen). Die dichteste Lagerung von \Sp{Oktaedern} (\Go{or-16-s9}{§ 9}) giebt Aufschlüsse über die simultane Approximation zweier Größen durch rationale Zahlen mit gleichem Nenner. Die hier abgeleiteten allgemeinen Theoreme über gewisse \NFolio{MK19}{312}Ungleichungen (\Go{or-16-s5}{§ 5}) endlich bilden in ihrer Anwendung auf Parallelepipede und Oktaeder, bez. auf Kreiscylinder und Doppelkegel die Grundlage für die zweckmäßigsten Algorithmen zur Ermittlung der Fundamentaleinheiten in den kubischen Zahlkörpern von positiver bz. negativer Diskriminante.

\Head{\SecKey{16-s1}\HeadMark{16-h886}{§ 1. Analytische Formulirung des Problems und Reduktion auf den Fall von Körpern mit Mittelpunkt}§ 1. Analytische Formulirung des Problems und Reduktion auf den Fall von Körpern mit Mittelpunkt.}
1. Es sei \(K\) ein beliebiger konvexer Körper. Wir führen rechtwinklige Koordinaten \(\xi\), \(\eta\), \(\zeta\) mit einem Punkte \(O\) als Anfangspunkt ein, den wir uns im Inneren von \(K\) denken. Es sei \(J\) das Volumen von \(K\). Sind \(\lambda\), \(\mu\), \(\nu\) irgend welche Werte, so werde der größte Wert des linearen Ausdrucks \(\lambda\xi+\mu\eta+\nu\zeta\) für die Punkte \(\xi\), \(\eta\), \(\zeta\) im ganzen Bereiche von \(K\) mit \(H(\lambda,\mu,\nu)\) bezeichnet. Diese Funktion \(H\) definirt den Körper \(K\) vollständig, sie heißt die \Sp{Stützebenenfunktion} von \(K\). Sie genügt den Bedingungen
\[\begin{gathered} \left.\begin{aligned} &H(0,0,0)=0,\quad H(\lambda,\mu,\nu)>0 \\ &H(t\lambda,t\mu,t\nu)=tH(\lambda,\mu,\nu) \end{aligned}\right\}(\lambda,\mu,\nu\neq 0,0,0;\ t>0), \\ H(\lambda_1+\lambda_2,\mu_1+\mu_2,\nu_1+\nu_2)\leqq H(\lambda_1,\mu_1,\nu_1)+H(\lambda_2,\mu_2,\nu_2), \end{gathered}\]
und jede Funktion \(H(\lambda,\mu,\nu)\), die diesen Bedingungen genügt, ist die Stützebenenfunktion eines konvexen Körpers mit \(O\) im Inneren\Fn{Math. Ann. Bd. 57, S. 447.}.

2. Bedeutet \(P\) einen Punkt \(\xi\), \(\eta\), \(\zeta\), so bezeichnen wir den Punkt \(-\xi\), \(-\eta\), \(-\zeta\) als \Sp{Gegenpunkt} von \(P\) und mit \(P'\).

Die Gegenpunkte zu den sämmtlichen Punkten von \(K\) bilden den konvexen Körper \(K'\) mit der Stützebenenfunktion
\[H'(\lambda,\mu,\nu)=H(-\lambda,-\mu,-\nu),\]
das Spiegelbild von \(K\) in Bezug auf den Punkt \(O\).

Die Funktion \(\frac{1}{2}(H(\lambda,\penalty300 \mu,\penalty300 \nu)+H(-\lambda,\penalty300 -\mu,\penalty300 -\nu))\) bildet alsdann die Stützebenenfunktion für einen gewissen konvexen Körper, den wir mit \(\frac{1}{2}(K+K')\) bezeichnen und der in \(O\) einen \Sp{Mittelpunkt} hat. Dieser Körper ist der Bereich aller solchen Punkte, welche irgendwie als Mitte einer Verbindungsstrecke eines Punktes von \(K\) mit einem Punkte von \(K'\) auftreten.

Ist z. B. \(K\) ein \Sp{Tetraeder}, so wird \(\frac{1}{2}(K+K')\) ein \Sp{Oktaeder} mit Flächen parallel den Flächen des Tetraeders.

Das Volumen von \(\frac{1}{2}(K+K')\) ist stets größer als das Volumen von \(K\), wenn \(K\) ein Körper ohne Mittelpunkt ist (l. c. \Go{or-15-s7}{§ 7}). Hat \NFolio{MK19}{313}\(K\) selbst einen Mittelpunkt, so entsteht \(K'\) und weiter \(\frac{1}{2}(K+K')\) durch bloße Translation aus \(K\).

3. Es sei
\[\EqKey{or-eq-893-1}\xi=\alpha_1x+\alpha_2y+\alpha_3z,\quad \eta=\beta_1x+\beta_2y+\beta_3z,\quad \zeta=\gamma_1x+\gamma_2y+\gamma_3z \tag{1}\]
eine beliebige lineare Substitution mit einer von Null verschiedenen Determinante, deren Betrag \(\Delta\) heiße. Wir betrachten das \Sp{Zahlengitter} in \(x\), \(y\), \(z\), d. i. das \Sp{parallelepipedische} System \((\mathfrak{G})\) aller derjenigen Punkte \(G\), für welche die Bestimmungsstücke \(x\), \(y\), \(z\) sämmtlich \Sp{ganze Zahlen} sind. Den Bereich
\[0\leqq x<1,\quad 0\leqq y<1,\quad 0\leqq z<1\]
nennen wir das \Sp{Grundparallelepiped} des Gitters \((\mathfrak{G})\), sein Volumen ist \(\Delta\). Durch Parallelverschiebung dieses Bereichs von \(O\) nach jedem einzelnen Punkte des Gitters erhalten wir eine lückenlose einfache Ueberdeckung des Raumes.

Wir denken uns ferner mit dem Körper \(K\) diese \Sp{Translationen des Gitters}, die Parallelverschiebungen vom Nullpunkte \(O\) nach den einzelnen Gitterpunkten \(G\) ausgeführt, und \Sp{wir nehmen an, daß alle so entstehenden Körper} \(K_G\) (den Körper \(K=K_O\) inbegriffen) \Sp{gesondert sind}, d. h. \Sp{unter einander höchstens in den Begrenzungen zusammenstoßen}.

\Sp{Zu diesem Ende wird bereits hinreichend sein, daß speciell der Körper \(K\) in keinen anderen der Körper \(K_G\) eindringt}. Ist nun \(G\) ein beliebiger, von \(O\) verschiedener Gitterpunkt, so muß es dann irgend eine Ebene geben, welche \(K\) von \(K_G\) sondert so, daß die ihnen etwa gemeinsamen Punkte in die Ebene fallen und im Uebrigen \(K\) ganz auf einer Seite, \(K_G\) ganz auf der anderen Seite dieser Ebene bleibt. Sind \(\lambda\), \(\mu\), \(\nu\) die Richtungskosinus des von \(O\) auf die Ebene gefällten Lotes, so hat die Ebene von \(O\) einen Abstand \(\geqq H(\lambda,\mu,\nu)\) und von \(G\) einen Abstand \(\geqq H(-\lambda,-\mu,-\nu)\); die dazu parallele Ebene durch \(G\) hat daher von \(O\) einen Abstand
\[\geqq H(\lambda,\mu,\nu)+H(-\lambda,-\mu,-\nu).\]
Der Gitterpunkt \(G\) liegt also außerhalb oder auf der Grenze desjenigen Körpers \(\mathfrak{K}=K+K'\), der durch Dilatation des Körpers \(\frac{1}{2}(K+K')\) vom Mittelpunkte \(O\) aus im Verhältnisse \(2:1\) entsteht. Daraus entnehmen wir insbesondere die Folgerung:

\Sp{Aus einem konvexen Körper \(K\) entstehen durch die Translationen eines Gitters \((\mathfrak{G})\) lauter gesonderte \NFolio{MK19}{314}Körper dann und nur dann, wenn die entsprechende Tatsache für den zu \(K\) gehörigen konvexen Körper \(\frac{1}{2}(K+K')\) mit Mittelpunkt statthat.}

4. Die Begrenzung von \(\mathfrak{K}=K+K'\) bezeichnen wir mit \(\mathfrak{F}\). Wir definiren eine Funktion \(\varphi(\xi,\eta,\zeta)\) für beliebige reelle Argumente, indem wir für die Punkte \(\xi\), \(\eta\), \(\zeta\) auf der Fläche \(\mathfrak{F}\) die Gleichung \(\varphi(\xi,\eta,\zeta)=1\), ferner allgemein
\[\varphi(t\xi,t\eta,t\zeta)=t\varphi(\xi,\eta,\zeta)\]
bei positivem \(t\) und \(\varphi(0,0,0)=0\) festsetzen.

Daß \(\mathfrak{K}\) ein konvexer Körper ist, findet in der allgemeinen Funktionalungleichung
\[\EqKey{or-eq-898-2}\varphi(\xi_1+\xi_2,\eta_1+\eta_2,\zeta_1+\zeta_2)\leqq\varphi(\xi_1,\eta_1,\zeta_1)+\varphi(\xi_2,\eta_2,\zeta_2), \tag{2}\]
und daß \(\mathfrak{K}\) in \(O\) einen Mittelpunkt hat, in der Funktionalgleichung
\[\varphi(-\xi,-\eta,-\zeta)=\varphi(\xi,\eta,\zeta)\]
seinen Ausdruck.

Wir setzen ferner mit Rücksicht auf die Substitution \Go{or-eq-893-1}{(1)}:
\[\varphi(\xi,\eta,\zeta)=f(x,y,z).\]
\Sp{Damit alle Körper \(K_G\) gesondert liegen, muß} alsdann \Sp{für jedes von \(0\), \(0\), \(0\) verschiedene ganzzahlige System \(x\), \(y\), \(z\) die Ungleichung}
\[\EqKey{or-eq-899-3}f(x,y,z)\geqq 1\quad (x,y,z\neq 0,0,0) \tag{3}\]
\Sp{bestehen.}

5. Im unendlichen Raume ist nunmehr einem jeden Gitterpunkt \(G\) einerseits genau ein Volumen \(=\Delta\) und andererseits ein mit \(K\) kongruenter Körper vom Volumen \(J\) zugeordnet, also muß jedenfalls
\[\EqKey{or-eq-900-4}J\leqq\Delta \tag{4}\]
sein, und wir werden sagen können, der von den Körper\Sic{62} \(K_G\) erfüllte Raum verhält sich zu dem ganzen unendlichen Raume wie \(J:\Delta\).

Wir bemerken insbesondere, daß die Körper \(K_G\) den Raum lückenlos erfüllen, wenn \(J=\Delta\) ist. Da nun das Volumen \(J^{*}\) von \(\frac{1}{2}(K+K')\) ebenfalls noch \(\leqq\Delta\), aber, wenn \(K\) keinen Mittelpunkt hat, \(>J\) ist, so schließen wir, daß eine lückenlose Ueberdeckung des Raumes durch die Körper \(K_G\) notwendig das Vorhandensein eines Mittelpunktes in \(K\) verlangt.

\Sp{Die Aufgabe, die wir uns zu stellen haben, ist nun, die Koefficienten \(\alpha_1\), \(\ldots\) \(\gamma_3\) der Substitution \Go{or-eq-893-1}{(1)}} \NFolio{MK19}{315}\Sp{derart zu wählen, daß, während die sämmtlichen Ungleichungen \Go{or-eq-899-3}{(3)} erfüllt sind, dabei der Betrag der Determinante \(\Delta\) möglichst klein ausfalle.}

\Head{\SecKey{16-s2}\HeadMark{16-h903}{§ 2. Hülfssatz über ganzzahlige Substitutionen}§ 2. Hülfssatz über ganzzahlige Substitutionen.}
6. Es seien \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) irgend drei von \(O\) verschiedene Punkte des Gitters in \(x\), \(y\), \(z\), welche in drei \Sp{unabhängigen}, d. h. nicht in eine Ebene fallenden Richtungen von \(O\) aus liegen, so entsteht die Frage, wie man von den vier Punkten \(O\), \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) aus dieses ganze Gitter \((\mathfrak{G})\) aufbauen kann.

Zu jedem Punkte \(P(x,y,z)\) im Raume gehören bestimmte Werte \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\), so daß der Vektor \(OP\) mit den Vektoren \(O\mathfrak{A}\), \(O\mathfrak{B}\), \(O\mathfrak{C}\) durch eine Relation
\[OP=\mathfrak{x}.O\mathfrak{A}+\mathfrak{y}.O\mathfrak{B}+\mathfrak{z}.O\mathfrak{C}\]
verbunden ist, und sind danach \(x\), \(y\), \(z\) gewisse lineare Formen in \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) mit \Sp{ganzzahligen} Koefficienten. Den Bereich
\[0\leqq\mathfrak{x}<1,\quad 0\leqq\mathfrak{y}<1,\quad 0\leqq\mathfrak{z}<1\]
bezeichnen wir kurz als das Parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\) und die Bestimmungsstücke \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) nennen wir die \Sp{zu diesem Parallelepiped gehörigen} Koordinaten.

Das Gitter \((\mathfrak{G})\) besitzt diese \Sp{Grundeigenschaft}: Sind \(G_0\), \(G_1\), \(G_2\) irgend drei Punkte des Gitters, so gehört derjenige Punkt \(G_3\), für den Vektor \(G_2G_3=G_0G_1\) ist, stets ebenfalls zum Gitter. Auf Grund dieses \Sp{parallelogrammatischen} Charakters des Gitters können wir durch die folgenden Forderungen drei gewisse Gitterpunkte \(A\), \(B\), \(C\) völlig eindeutig fixiren (Fig. 1):

1) es soll \(A\) von \(O\) verschieden sein und auf der Strecke \(O\mathfrak{A}\) möglichst nahe an \(O\) liegen;

2) es soll \(B\) in der Ebene \(O\mathfrak{A}\mathfrak{B}\) außerhalb der Geraden \(O\mathfrak{A}\) auf derselben Seite von ihr wie \(\mathfrak{B}\) zunächst möglichst nahe an dieser Geraden und nächstdem derart liegen, daß von \(O\) nach einem Punkte des Strahles \(O\mathfrak{B}\) ein Vektor
\[OB+X.OA\]
hinführt, wobei \(0\leqq X<1\) ist;

\Figs{\OneFig{MK19_315.1}{1}}
3) es soll \(C\) außerhalb der Ebene \(O\mathfrak{A}\mathfrak{B}\) nach derselben Seite \NFolio{MK19}{316}hin wie \(\mathfrak{C}\) zunächst möglichst nahe an dieser Ebene und nächstdem so liegen, daß von \(O\) nach einem Punkte des Strahles \(O\mathfrak{C}\) ein Vektor
\[OC+X.OA+Y.OB\]
hinführt, wobei \(0\leqq X<1\), \(0\leqq Y<1\) ist.

7. Nachdem \(A\), \(B\), \(C\) ermittelt sind, haben wir für jeden Punkt \(P\) im Raume eine bestimmte Vektorenrelation:
\[OP=X.OA+Y.OB+Z.OC.\]
Bei ganzzahligen \(X\), \(Y\), \(Z\) finden wir in \(P\) jedesmal einen Gitterpunkt aus \((\mathfrak{G})\) und sind infolgedessen \(x\), \(y\), \(z\) gleich linearen \Sp{ganzzahligen} Formen in \(X\), \(Y\), \(Z\). Nach der Bestimmungsweise von \(A\), \(B\), \(C\) aber kann es keinen Gitterpunkt \(x\), \(y\), \(z\) außer dem Nullpunkte geben, für den \(0\leqq Z<1\), \(0\leqq Y<1\), \(0\leqq X<1\) ist, und giebt es infolgedessen überhaupt keinen Gitterpunkt \(x\), \(y\), \(z\) außer denjenigen, für welche auch \(X\), \(Y\), \(Z\) ganzzahlige Werte haben, d. h. auch \(X\), \(Y\), \(Z\) sind lineare \Sp{ganzzahlige} Formen in \(x\), \(y\), \(z\). Mithin ist nicht bloß die Determinante der Formen \(x\), \(y\), \(z\) in \(X\), \(Y\), \(Z\), sondern auch deren reciproker Wert eine ganze Zahl und also diese Determinante \(\pm 1\), mithin das Gitter \((\mathfrak{G})\) völlig identisch mit dem Zahlengitter in \(X\), \(Y\), \(Z\). Wir kommen damit zu folgendem Satze:

\Sp{Sind \(x\), \(y\), \(z\) irgend welche lineare ganzzahlige Formen in \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) mit einer von Null verschiedenen Determinante, so kann man stets (und nur auf eine Weise) drei lineare ganzzahlige Formen \(X\), \(Y\), \(Z\) in \(x\), \(y\), \(z\) mit einer Determinante \(\pm 1\) einführen, daß Relationen}
\[X=a_1\mathfrak{x}+a_2\mathfrak{y}+a_3\mathfrak{z},\quad Y=b_2\mathfrak{y}+b_3\mathfrak{z},\quad Z=c_3\mathfrak{z}\]
\Sp{entstehen, wobei die ganzzahligen Koefficienten den Bedingungen}
\[a_1>0,\quad b_2>0,\quad c_3>0;\quad 0\leqq\frac{a_2}{b_2},\quad \frac{a_3}{c_3},\quad \frac{b_3}{c_3}<1\]
\Sp{genügen.}

Die Einführung der Variablen \(X\), \(Y\), \(Z\) anstatt \(x\), \(y\), \(z\) nennen wir die \Sp{Reduktion} des Zahlengitters \((\mathfrak{G})\) in Bezug auf das Parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\) und ferner bezeichnen wir \(O(ABC)\) als \Sp{reducirtes Grundparallelepiped}.

\NFolio{MK19}{317}\Head{\SecKey{16-s3}\HeadMark{16-h914}{§ 3. Zusammenrücken einer gitterförmigen Lagerung in drei Richtungen}§ 3. Zusammenrücken einer gitterförmigen Lagerung in drei Richtungen.}
8. Wir denken uns die 9 Koefficienten \(\alpha_1\), \(\ldots\) \(\gamma_3\) in \Go{or-eq-893-1}{(1)}, welche ein Gitter \((\mathfrak{G})\) in Bezug auf den Körper \(K\) orientiren, als stetig veränderliche Größen, während alle Ungleichungen \Go{or-eq-899-3}{(3)} bestehen sollen, also kein Gitterpunkt außer \(O\) in's \Sp{Innere} des Bereichs \(\mathfrak{K}=K+K'\) falle. Nach \Go{or-eq-900-4}{(4)} muß dabei stets \(\Delta\geqq J\) bleiben. Wir wollen nun zunächst zeigen:

\Sp{Ein Minimum von \(\Delta\) kann jedenfalls nur eintreten, während irgend drei Gitterpunkte in drei unabhängigen Richtungen von \(O\) aus auf die Begrenzung von \(\mathfrak{K}\) zu liegen kommen.}

In der Tat, nehmen wir an, auf der Begrenzung \(\mathfrak{F}\) von \(\mathfrak{K}\) liegen entweder a) gar keine Gitterpunkte oder b) nur ein Paar Gitterpunkte an den Enden eines Durchmessers durch \(O\) oder c) mehrere Paare von Gitterpunkten, aber nur in einer einzigen Ebene durch \(O\). Wir wählen dann drei Gitterpunkte \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) aus, die nicht mit \(O\) in einer Ebene liegen, entweder im Falle a) beliebig oder im Falle b) so, daß \(\mathfrak{A}\) auf \(\mathfrak{F}\) liegt, oder im Falle c) so, daß \(\mathfrak{A}\) und \(\mathfrak{B}\) auf \(\mathfrak{F}\) liegen. Wir führen nunmehr nach der in \Go{or-16-s2}{§ 2} dargelegten Methode die Reduktion des Gitters \((\mathfrak{G})\) in Bezug auf das Parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\) aus, und es sei \(O(ABC)\) das neu einzuführende reducirte Grundparallelepiped.

Wir variiren die Substitution \Go{or-eq-893-1}{(1)} in der Weise, daß wir \(A\) und \(B\) festhalten, dagegen \(C\) geradlinig auf den Punkt \(O\) zurücken lassen. Dabei verringert sich der Wert von \(\Delta\), des Volumens des Grundparallelepided\Sic{63}, während die auf \(\mathfrak{F}\) bereits vorhandenen Gitterpunkte völlig unberührt bleiben. Mit Rücksicht auf die Bedingung \(\Delta\geqq J\) wird die Variation schließlich auf einen Zustand auslaufen müssen, wobei irgend ein weiterer Gitterpunkt außerhalb der Ebene \(OAB\) auf \(\mathfrak{F}\) auftritt.

Da dieses Verfahren sich bei den dreierlei Umständen a), b), c) ausführen läßt, so können wir in der Tat das Gitter \((\mathfrak{G})\) unter Erhaltung der Relationen \Go{or-eq-899-3}{(3)} und kontinuirlicher Verringerung von \(\Delta\) so lange variiren, bis wir auf \(\mathfrak{F}\) drei Gitterpunkte \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) in drei unabhängigen Richtungen von \(O\) aus vorfinden.

9. Mit \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) zugleich liegen auch deren Gegenpunkte \(\mathfrak{A}'\), \(\mathfrak{B}'\), \(\mathfrak{C}'\) auf \(\mathfrak{F}\), und mit diesen sechs Punkten enthält \(\mathfrak{K}\) als konvexer Körper den ganzen Bereich des Oktaeders \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\), welches diese sechs Punkte als Ecken hat. Wir wollen dieses Oktaeder \NFolio{MK19}{318}kurz \Sp{das durch \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) bestimmte Oktaeder} nennen und mit Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) bezeichnen.

Enthält dieses Oktaeder außer \(O\) und den Ecken noch irgend einen weiteren Gitterpunkt \(G\), so gehört dieser auch zu \(\mathfrak{K}\) und befindet sich daher notwendig ebenfalls auf der Fläche \(\mathfrak{F}\). Es liege \(G\) etwa außerhalb der Ebene \(O\mathfrak{A}\mathfrak{B}\), so wird das Okt \((\mathfrak{A}\mathfrak{B}G)\) von kleinerem Volumen als das Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) sein. Daraus entnehmen wir das Resultat:

\Sp{Werden unter allen auf der Begrenzung von \(\mathfrak{K}\) irgend vorhandenen Gitterpunkten drei nicht mit \(O\) in einer Ebene gelegene Punkte \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) derart ausgewählt, daß das Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) ein möglichst kleines Volumen hat, so enthält dieses Oktaeder gewiß keinen Gitterpunkt außer den Ecken und dem Mittelpunkt.}

\Head{\SecKey{16-s4}\HeadMark{16-h923}{§ 4. Gitteroktaeder}§ 4. Gitteroktaeder.}
10. Ein Oktaeder \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) mit \(O\) als Mittelpunkt, dessen sechs Ecken Gitterpunkte sind, (die nicht in eine Ebene fallen), und welches außer \(O\) und den Ecken keinen Gitterpunkt enthält, soll ein \Sp{Gitteroktaeder} heißen. Wir fragen jetzt, wie können wir von einem solchen Oktaeder aus das ganze gegebene Gitter \((\mathfrak{G})\) herstellen.

Zu jedem Punkte \(P(x,y,z)\) gehören bestimmte Größen \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\), mit denen
\[OP=\mathfrak{x}.O\mathfrak{A}+\mathfrak{y}.O\mathfrak{B}+\mathfrak{z}.O\mathfrak{C}\]
gilt. Der Bereich des Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) ist dann durch
\[\EqKey{or-eq-925-5}|\mathfrak{x}|+|\mathfrak{y}|+|\mathfrak{z}|\leqq 1 \tag{5}\]
definirt.

Wir führen nach \Go{or-16-s2}{§ 2} die Reduktion des Zahlengitters in Bezug auf das Parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\) aus. Es sei \(O(ABC)\) das reducirte Grundparallelepiped und \(X\), \(Y\), \(Z\) seien die dazu gehörigen neuen Gitterkoordinaten, für welche sich Relationen
\[\EqKey{or-eq-926-6}X=a_1\mathfrak{x}+a_2\mathfrak{y}+a_3\mathfrak{z},\quad Y=b_2\mathfrak{y}+b_3\mathfrak{z},\quad Z=c_3\mathfrak{z} \tag{6}\]
mit den Bedingungen
\[a_1>0;\quad b_2>0,\quad 0\leqq\frac{a_2}{b_2}<1;\quad c_3>0,\quad 0\leqq\frac{a_3}{c_3},\quad \frac{b_3}{c_3}<1\]
herausstellen, während das vorgelegte Gitter \((\mathfrak{G})\) sich genau mit \NFolio{MK19}{319}den sämmtlichen ganzzahligen Systemen \(X\), \(Y\), \(Z\) deckt. Für \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) haben wir bez.
\[X,Y,Z=a_1,0,0;\quad a_2,b_2,0;\quad a_3,b_3,c_3.\]

Da innerhalb der Strecke \(O\mathfrak{A}\) im Gitteroktaeder kein Gitterpunkt liegt, so finden wir zunächst \(A=\mathfrak{A}\), \(a_1=1\).

Sodann lautet die Ungleichung \Go{or-eq-925-5}{(5)} für \(\mathfrak{z}=0\), also in der Ebene \(O\mathfrak{A}\mathfrak{B}\):
\[\left|X-\frac{a_2}{b_2}Y\right|+\left|\frac{Y}{b_2}\right|\leqq 1.\]
Wenn nun \(b_2>1\), also \(\geqq 2\) wäre, so könnten wir \(Y=1\), und, da \(0\leqq a_2<b_2\) ist, die Größe \(X=0\) bez. \(=1\) derart annehmen, daß \(\left|X-\frac{a_2}{b_2}\right|\leqq\frac{1}{2}\) ist; dann würde die Ungleichung hier erfüllt sein, und hätten wir damit in der Ebene \(O\mathfrak{A}\mathfrak{B}\) einen von \(O\), \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{B}\), \(\mathfrak{B}'\) verschiedenen und dem Oktaeder angehörigen Gitterpunkt gefunden, was der Natur eines Gitteroktaeders widerspricht. Also muß \(b_2=1\), \(a_2=0\) sein, und wir finden demnach \(B=\mathfrak{B}\).

Die Ungleichung \Go{or-eq-925-5}{(5)} lautet nunmehr
\[\EqKey{or-eq-929-7}\left|X-\frac{a_3}{c_3}Z\right|+\left|Y-\frac{b_3}{c_3}Z\right|+\left|\frac{Z}{c_3}\right|\leqq 1. \tag{7}\]

Wir unterscheiden mehrere Fälle. Ist \(c_3>1\) und \Sp{ungerade} \(=2d+1\), so setzen wir \(Z=1\) und können \(X=0\) bez. \(1\) und \(Y=0\) bez. \(1\) so annehmen, daß \(\left|X-\frac{a_3}{c_3}\right|<\frac{1}{2}\), \(\left|Y-\frac{b_3}{c_3}\right|<\frac{1}{2}\) ist. Dann wird die Summe links in der Ungleichung \Go{or-eq-929-7}{(7)}
\[\leqq\frac{d}{2d+1}+\frac{d}{2d+1}+\frac{1}{2d+1}=1;\]
wir hätten also einen von \(O\) und den Ecken verschiedenen Gitterpunkt im Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) gefunden, was nach Voraussetzung nicht sein darf.

Ist \(c_3>1\) und \Sp{gerade} \(=2d\), so können wir analog \(Z=1\) und \(X=0\) bez. \(1\), \(Y=0\) bez. \(1\) derart wählen, daß \(\left|X-\frac{a_3}{c_3}\right|\leqq\frac{1}{2}\), \(\left|Y-\frac{b_3}{c_3}\right|\leqq\frac{1}{2}\) ist. Dabei wird, wofern nicht in diesen beiden Ungleichungen zugleich das Gleichheitszeichen gilt, die Summe links in \Go{or-eq-929-7}{(7)}:
\[\leqq\frac{(d-1)+d+1}{2d}=1\] \NFolio{MK19}{320}ausfallen, und wäre Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) wieder nicht ein Gitteroktaeder. In dem eben erwähnten besonderen Falle aber hätten wir \(a_3=d\), \(b_3=d\), \(c_3=2d\) und, wenn \(d>1\) wäre, würde der Gitterpunkt \(X,\penalty300 Y,\penalty300 Z=1,\penalty300 1,\penalty300 2\) innerhalb der Strecke \(O\mathfrak{C}\), also im Inneren des Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) liegen.

Danach erkennen wir, daß für \(a_3\), \(b_3\), \(c_3\) allein die beiden Wertsysteme \(0\), \(0\), \(1\) oder \(1\), \(1\), \(2\) in Frage kommen.

In dem ersteren Falle werden die Gleichungen \Go{or-eq-926-6}{(6)}
\[X=\mathfrak{x},\quad Y=\mathfrak{y},\quad Z=\mathfrak{z}\]
und ist das ursprüngliche Zahlengitter \((\mathfrak{G})\) in \(x\), \(y\), \(z\) völlig identisch mit dem Zahlengitter in \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\). In diesem Falle bezeichnen wir das Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) als \Sp{Gitteroktaeder erster Art}.

Im zweiten Falle haben wir
\[X=\mathfrak{x}+\mathfrak{z},\quad Y=\mathfrak{y}+\mathfrak{z},\quad Z=2\mathfrak{z}.\]
Ganzzahlige Werte \(X\), \(Y\), \(Z\) entstehen einmal, wenn \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) ganze Zahlen sind, und ferner, wenn \(\mathfrak{x}-\frac{1}{2}\), \(\mathfrak{y}-\frac{1}{2}\), \(\mathfrak{z}-\frac{1}{2}\) ganze Zahlen sind. Insbesondere ist der Punkt \(C^{*}\):
\[\mathfrak{x}=\frac{1}{2},\quad \mathfrak{y}=\frac{1}{2},\quad \mathfrak{z}=\frac{1}{2},\]
d. i. der Mittelpunkt des Parallelepipeds \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\), ein Punkt des Gitters in \(x\), \(y\), \(z\). Das ganze ursprüngliche Gitter \((\mathfrak{G})\) besteht hier einmal aus dem Gitter in \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) und sodann aus den Punkten, die wir aus dem letzteren Gitter durch die Translation von \(O\) nach \(C^{*}\) ableiten. In diesem Falle bezeichnen wir das Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) als \Sp{Gitteroktaeder zweiter Art}. Das Volumen des Parallelepipeds \(O(ABC)\) ist hier die Hälfte des Volumens von \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\).

11. Wir können nunmehr folgenden Satz zur Charakterisirung der Gitteroktaeder aussprechen:

\Sp{Sind \(x_1\), \(y_1\), \(z_1\); \(x_2\), \(y_2\), \(z_2\); \(x_3\), \(y_3\), \(z_3\) die Koordinaten von drei Gitterpunkten \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), so ist das Oktaeder mit den Ecken \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{A}'\), \(\mathfrak{B}'\), \(\mathfrak{C}'\) ein Gitteroktaeder erster Art, wenn die Determinante aus jenen Koordinaten \(\pm 1\) ist, und ein Gitteroktaeder zweiter Art, wenn jene Determinante \(\pm 2\) ist und zudem}
\[\frac{1}{2}(x_1+x_2+x_3),\quad \frac{1}{2}(y_1+y_2+y_3),\quad \frac{1}{2}(z_1+z_2+z_3)\]
\Sp{gleich ganzen Zahlen sind.}

12. Wir fügen noch folgende Bemerkung hinzu. Die linke Seite in \Go{or-eq-929-7}{(7)} wird, wenn wir uns \(0\leqq a_3\leqq b_3\leqq c_3\) und \(c_3\geqq 2\) denken, sogar \(<1\) durch wenigstens eines der Systeme \(X,\penalty300 Y,\penalty300 Z=0,\penalty300 0,\penalty300 1\); \NFolio{MK19}{321}\(0,1,1\); \(1,1,1\), es sei denn, daß \(c_3=2d+1\) und dazu \(a_3,b_3=d,d\); \(d,d+1\); \(d+1,d+1\) oder \(c_3=2d\) und dazu \(a_3,b_3=d-1,d\); \(d,d+1\) bez. \(=d,d\) ist. In den letzteren Fällen hat die linke Seite von \Go{or-eq-929-7}{(7)} für das System \(X,\penalty300 Y,\penalty300 Z=1,\penalty300 1,\penalty300 2\) den Wert \(\frac{4}{2d+1}\) (\(<1\) für \(c_3>3\)) oder \(\frac{4}{2d}\) (\(<1\) für \(c_3>4\)) bez. \(\frac{2}{2d}\) (\(<1\) für \(c_3>2\)). Wir finden danach unter den eben genannten vier Systemen \(X\), \(Y\), \(Z\) immer wenigstens ein solches, wofür die linke Seite von \Go{or-eq-929-7}{(7)} sich \(<1\) erweist, außer wenn
\[a_3,b_3,c_3=0,1,2;\ 1,1,2;\ 1,2,2;\ 1,1,3;\ 1,2,3;\ 2,2,3;\ 1,2,4;\ 2,3,4\]
ist.

\Head{\SecKey{16-s5}\HeadMark{16-h938}{§ 5. Reduktion der unendlich vielen Ungleichungen des Problems auf eine endliche Anzahl}§ 5. Reduktion der unendlich vielen Ungleichungen des Problems auf eine endliche Anzahl.}
13. Wir nehmen wieder an, daß kein Gitterpunkt außer \(O\) im Inneren von \(\mathfrak{K}\) liegt, daß aber auf der Begrenzung \(\mathfrak{F}\) von \(\mathfrak{K}\) drei Gitterpunkte \(A\), \(B\), \(C\) --- wir ändern damit etwas die Bezeichnung --- vorhanden sind, die ein Gitteroktaeder erster oder zweiter Art bestimmen. Wir führen die Koordinaten \(X\), \(Y\), \(Z\) zum Parallelepiped \(O(ABC)\) ein und setzen die in 4. für \(\mathfrak{K}\) definirte Funktion
\[\varphi(\xi,\eta,\zeta)=F(X,Y,Z).\]
Die dort angegebenen Funktionalbedingungen gehen dann in
\[F(tX,tY,tZ)=tF(X,Y,Z),\quad t>0,\]
\[\EqKey{or-eq-939-8}F(X_1,Y_1,Z_1)+F(X_2,Y_2,Z_2)\geqq F(X_1+X_2,Y_1+Y_2,Z_1+Z_2), \tag{8}\]
\[F(-X,-Y,-Z)=F(X,Y,Z) \tag{9}\]
über. Indem die Punkte \(A\), \(B\), \(C\) auf \(\mathfrak{F}\) liegen, haben wir
\[\EqKey{or-eq-939-10}F(1,0,0)=1,\quad F(0,1,0)=1,\quad F(0,0,1)=1. \tag{10}\]

Weiter soll nun auf Grund unserer Voraussetzung die Ungleichung
\[\EqKey{or-eq-940-I}F(X,Y,Z)\geqq 1\quad (X,Y,Z\neq 0,0,0) \tag{I}\]
für jedes von \(0\), \(0\), \(0\) verschiedene ganzzahlige Wertsystem \(X\), \(Y\), \(Z\) gelten, und soll überdies, falls Okt \((ABC)\) ein Gitteroktaeder zweiter Art vorstellt, die Ungleichung
\[\EqKey{or-eq-940-II}F\left(X+\tfrac{1}{2},Y+\tfrac{1}{2},Z+\tfrac{1}{2}\right)\geqq 1 \tag{II}\] \NFolio{MK19}{322}für jedes beliebige ganzzahlige System \(X\), \(Y\), \(Z\) (das System \(0\), \(0\), \(0\) hier inbegriffen), gelten.

14. Wir wollen jetzt zeigen, daß infolge des Bestehens der drei Gleichungen \Go{or-eq-939-10}{(10)} von allen diesen Ungleichungen gewisse in \Sp{endlicher Anzahl} vorhandene das Bestehen aller übrigen nach sich ziehen.

In der Tat, greifen wir von den Ungleichungen \Go{or-eq-940-I}{(I)} zunächst diejenigen besonderen heraus, in denen die Zahlen \(X\), \(Y\), \(Z\) nur Werte \(0\) oder \(\pm 1\) haben, das sind die folgenden:
\[\EqKey{or-eq-942-11}F(\pm 1,\pm 1,0)\geqq 1,\quad F(\pm 1,0,\pm 1)\geqq 1,\quad F(0,\pm 1,\pm 1)\geqq 1, \tag{11}\]
\[\EqKey{or-eq-942-12}F(\pm 1,\pm 1,\pm 1)\geqq 1 \tag{12}\]
für alle möglichen Werte der einzelnen Vorzeichen \(\pm 1\).

Sollte nun, während alle Bedingungen \Go{or-eq-939-10}{(10)}, \Go{or-eq-942-11}{(11)}, \Go{or-eq-942-12}{(12)} bereits statthaben, irgend eine der Ungleichungen \Go{or-eq-940-I}{(I)} nicht gelten, so sei \(G\) \((X,\penalty300 Y,\penalty300 Z=a,\penalty300 b,\penalty300 c)\) ein Gitterpunkt, für den
\[F(a,b,c)<1\]
ist; wir können uns etwa \(0\leqq a\leqq b\leqq c\) \((c\geqq 2)\) vorstellen, da wir die Rollen von \(\pm X\), \(\pm Y\), \(\pm Z\) vertauschen können. Das Okt \((ABG)\) gehört dann mit allen Punkten, die außerhalb der Ebene \(OAB\) liegen, ganz zum Inneren von \(\mathfrak{K}\). Dieses Oktaeder ist durch
\[\left|X-\frac{a}{c}Z\right|+\left|Y-\frac{b}{c}Z\right|+\left|\frac{Z}{c}\right|\leqq 1\]
bestimmt. Aehnlich wie in 10. schließen wir nun, daß in diesem Oktaeder, falls nicht gerade \(a\), \(b\), \(c\) von der Form \(d\), \(d\), \(2d\) ist, stets wenigstens einer von den Gitterpunkten \(Z=1\), \(X=0\) oder \(1\), \(Y=0\) oder \(1\) auftritt. Der betreffende Gitterpunkt dürfte aber nach einer der Ungleichungen \Go{or-eq-942-11}{(11)}, \Go{or-eq-942-12}{(12)}\Sic{64} nicht ins Innere von \(\mathfrak{K}\) fallen. Mithin erkennen wir, daß zu den Ungleichungen \Go{or-eq-942-11}{(11)} und \Go{or-eq-942-12}{(12)} nur noch die folgenden
\[\EqKey{or-eq-943-13}F(\pm 1,\pm 1,\pm 2)\geqq 1,\quad F(\pm 1,\pm 2,\pm 1)\geqq 1,\quad F(\pm 2,\pm 1,\pm 1)\geqq 1 \tag{13}\]
hinzuzunehmen sind, um die Gesammtheit der Ungleichungen \Go{or-eq-940-I}{(I)} sicherzustellen. Wir haben damit den Satz gewonnen:

\Sp{Ist} Okt \((ABC)\) \Sp{ein Gitteroktaeder erster Art, so haben die Bedingungen \Go{or-eq-939-10}{(10)}, \Go{or-eq-942-11}{(11)}, \Go{or-eq-942-12}{(12)}, \Go{or-eq-943-13}{(13)} die Gesammtheit der unendlich vielen Ungleichungen \Go{or-eq-940-I}{(I)} zur Folge.}

Ist das Okt \((ABC)\) ein \Sp{Gitteroktaeder zweiter Art}, so haben wir unter den Ungleichungen \Go{or-eq-940-II}{(II)}, indem wir \(X\), \(Y\), \(Z\) \NFolio{MK19}{323}die Werte \(0\) und \(-1\) beilegen, insbesondere die Ungleichungen:
\[\EqKey{or-eq-945-14}F\left(\pm\tfrac{1}{2},\pm\tfrac{1}{2},\pm\tfrac{1}{2}\right)\geqq 1. \tag{14}\]
Wir werden nun zeigen:

\Sp{Ist} Okt \((ABC)\) \Sp{ein Gitteroktaeder zweiter Art, so reichen die Gleichungen \Go{or-eq-939-10}{(10)} und die Ungleichungen \Go{or-eq-945-14}{(14)} bereits aus, um die Gesammtheit der unendlich vielen Ungleichungen \Go{or-eq-940-I}{(I)} und \Go{or-eq-940-II}{(II)} nach sich zu ziehen.}

Zunächst folgen aus \Go{or-eq-945-14}{(14)} alle Ungleichungen \Go{or-eq-940-I}{(I)}, nämlich speciell die Ungleichungen \Go{or-eq-942-11}{(11)}, \Go{or-eq-942-12}{(12)}, \Go{or-eq-943-13}{(13)}. Denn wir schließen aus \Go{or-eq-945-14}{(14)} mit Rücksicht auf \Go{or-eq-939-8}{(8)}:
\[\begin{aligned} &F(1,1,1)\geqq 2, \\ &F(1,1,0)+F(0,0,1)\geqq F(1,1,1)\geqq 2,\quad F(1,1,0)\geqq 1, \\ &F(1,1,2)+F(0,0,-1)\geqq F(1,1,1),\quad F(1,1,2)\geqq 1, \end{aligned}\]
und ähnlich bei Aenderung der Vorzeichen der einzelnen Variabeln und bei den Permutationen ihrer Reihenfolge.

Was sodann die Ungleichungen \Go{or-eq-940-II}{(II)} anbelangt, so nehmen wir an, es seien die Ungleichungen \Go{or-eq-945-14}{(14)} erfüllt, es bestünde aber noch für einen Gitterpunkt \(G\left(X,Y,Z=a+\frac{1}{2},b+\frac{1}{2},c+\frac{1}{2}\right)\), wobei \(a\), \(b\), \(c\) ganze Zahlen sind, die Ungleichung
\[F\left(\frac{2a+1}{2},\frac{2b+1}{2},\frac{2c+1}{2}\right)<1;\]
wir können ohne wesentliche Beschränkung uns etwa
\[0\leqq\frac{2a+1}{2}\leqq\frac{2b+1}{2}\leqq\frac{2c+1}{2}\]
und \(2c+1\geqq 3\) denken. Nun enthält das Okt \((ABG)\), d. i. der Bereich
\[\left|X-\frac{2a+1}{2c+1}Z\right|+\left|Y-\frac{2b+1}{2c+1}Z\right|+\left|\frac{2Z}{2c+1}\right|\leqq 1\]
den Punkt \(X=\frac{1}{2}\), \(Y=\frac{1}{2}\), \(Z=\frac{1}{2}\); denn für diesen Punkt wird die hier links stehende Summe
\[\frac{(c-a)+(c-b)+1}{2c+1}\leqq 1;\]
also müßte auch \(F\left(\frac{1}{2},\frac{1}{2},\frac{1}{2}\right)<1\) sein im Widerspruch mit einer der Ungleichungen \Go{or-eq-945-14}{(14)}. Die Ungleichungen \Go{or-eq-945-14}{(14)} haben demnach in der Tat mit Rücksicht auf die drei Gleichungen \Go{or-eq-939-10}{(10)} alle Ungleichungen \Go{or-eq-940-I}{(I)} und \Go{or-eq-940-II}{(II)} zur Folge.

\NFolio{MK19}{324}15. Nach der Bemerkung in 12. finden wir, wenn für ein ganzzahliges System \(G(a,b,c)\) die Umstände \(0\leqq a\leqq b\leqq c\) und \(c\geqq 2\) statthaben und \(a\), \(b\), \(c\) nicht gerade mit einem der Systeme
\[0,1,2;\ 1,1,2;\ 1,2,2;\ 1,1,3;\ 1,2,3;\ 2,2,3;\ 1,2,4;\ 2,3,4\]
übereinstimmt, wenigstens einen von den Gitterpunkten \(0,0,1\); \(0,1,1\); \(1,1,1\); \(1,1,2\) sogar im \Sp{Inneren} des Okt \((ABG)\) gelegen und kann daher \(G\) auch nicht auf der Begrenzung von \(\mathfrak{K}\) liegen, sondern muß dafür notwendig
\[F(a,b,c)>1\]
ausfallen.

\Head{\SecKey{16-s6}\HeadMark{16-h950}{§ 6. Die benachbarten Körper in einer dichtesten Lagerung}§ 6. Die benachbarten Körper in einer dichtesten Lagerung.}
16. Nach den letzten Ausführungen ist klar, daß bei kontinuirlicher Variation der Koefficienten \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\gamma_3\) in \Go{or-eq-893-1}{(1)} d. h. des Gitters \((\mathfrak{G})\) keine einzige der Ungleichungen \Go{or-eq-940-I}{(I)} bez. der Ungleichungen \Go{or-eq-940-I}{(I)} und \Go{or-eq-940-II}{(II)} verletzt wird, so lange nur die drei Gleichungen \Go{or-eq-939-10}{(10)} und die in endlicher Anzahl vorhandenen Ungleichungen \Go{or-eq-942-11}{(11)}, \Go{or-eq-942-12}{(12)}, \Go{or-eq-943-13}{(13)} bez. \Go{or-eq-945-14}{(14)} in Kraft bleiben. \Sp{Unter beständiger Wahrung dieser Bedingungen} \Go{or-eq-939-10}{(10)}--\Go{or-eq-943-13}{(13)} bez. \Go{or-eq-939-10}{(10)}, \Go{or-eq-945-14}{(14)} \Sp{suchen wir nun weiter \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\gamma_3\) kontinuirlich derart zu variiren, daß \(\Delta\) sich verringert oder wenigstens nicht zunimmt und dabei in möglichst vielen unabhängigen von den fraglichen Ungleichungen das Gleichheitszeichen sich einstellt.}

17. Wir nehmen als ersten Fall an, daß Okt \((ABC)\) ein \Sp{Gitteroktaeder erster Art} ist und können dazu voraussetzen, \Sp{daß auch im Verlaufe der vorzunehmenden Variationen niemals drei Gitterpunkte auf \(\mathfrak{F}\) auftreten sollen, die ein Gitteroktaeder zweiter Art bestimmen.}

Zunächst möge in keiner der Ungleichungen \Go{or-eq-942-11}{(11)}, \Go{or-eq-942-12}{(12)}, \Go{or-eq-943-13}{(13)} das Gleichheitszeichen gelten. Wir projiciren den ganzen Bereich des Körpers \(\mathfrak{K}\) in Richtung \(OC\) auf irgend eine diese Richtung nicht enthaltende Ebene durch \(O\). Dadurch entsteht in dieser Ebene eine gewisse convexe Figur \(\mathfrak{P}\) mit \(O\) als Mittelpunkt; \(\mathfrak{A}\) und \(\mathfrak{B}\) seien darin die Projektionen von \(A\) und \(B\) (Fig. 2). Im Allgemeinen wird es nun möglich sein, unter Festhaltung von \(B\) und \(C\) den Punkt \(A\) auf der Begrenzung von \(\mathfrak{K}\) kontinuirlich so zu bewegen, daß währenddessen \(\mathfrak{A}\) geradlinig auf \(O\) zuwandert und \NFolio{MK19}{325}damit \(\Delta\) kleiner wird. Eine solche Variation ist nur in dem Falle zunächst nicht ausführbar, wenn \(A\) \Sp{innerhalb} einer auf der Fläche \(\mathfrak{F}\) verlaufenden, mit \(OC\) parallelen Strecke liegt, die sich dann natürlich in einen Randpunkt von \(\mathfrak{P}\) projicirt. In diesem Falle würden wir \(A\) zuvörderst nach einem Endpunkte jener Strecke hin wandern lassen, wobei \(\Delta\) sich nicht ändert, um hernach, wenn inzwischen kein neuer Gitterpunkt auf \(\mathfrak{F}\) aufgetreten ist, \(\Delta\) in der beschriebenen Weise zu verringern. Da nun \(\Delta\) nicht unter die von vorn herein gegebene Grenze \(J\), das Volumen von \(K\), sinken kann, muß der dargelegte Prozeß notwendig einmal auf einen Zustand auslaufen, wobei in einer der Ungleichungen \Go{or-eq-942-11}{(11)}, \Go{or-eq-942-12}{(12)}, \Go{or-eq-943-13}{(13)} das Zeichen \(=\) eintritt.

\Figs{\OneFig{MK19_325.2}{2}}
Wenn dabei z. B. \(F(1,1,2)=1\) würde, so fänden wir nach dem Satze aus 11. in \(-1,0,0\); \(0,-1,0\); \(1,1,2\) drei Gitterpunkte auf \(\mathfrak{F}\), die ein Gitteroktaeder zweiter Art bestimmen, was wir ausgeschlossen haben. Hiernach kommt gegenwärtig keine der Ungleichungen \Go{or-eq-943-13}{(13)} in Frage. \Sp{Wir machen nun ferner zunächst die Annahme, daß bei den vorzunehmenden Variationen auch stets die Ungleichungen}
\[F(\pm 1,\pm 1,\pm 1)>1\]
\Sp{gewahrt bleiben.} Dann kommen einstweilen nur die Ungleichungen \Go{or-eq-942-11}{(11)} für das Eintreten des Gleichheitszeichens in Betracht. Da wir die Bezeichnungen \(Y\) und \(Z\), auch \(X\) mit \(-X\) vertauschen können, so dürfen wir annehmen, daß der Gitterpunkt \(S(-1,0,1)\) auf der Fläche \(\mathfrak{F}\) erscheint, daß also
\[F(-1,0,1)=1\]
wird. Diese Gleichung gewährleistet vermöge
\[F(1,0,1)+F(-1,0,1)\geqq F(0,0,2)=2\]
die Ungleichung \(F(1,0,1)\geqq 1\), d. h. solange \(C\) und \(S\) auf \(\mathfrak{F}\) bleiben, kann \(1,0,1\) gewiß nicht ins Innere von \(\mathfrak{K}\) fallen.

Die weiteren von den Ungleichungen \Go{or-eq-942-11}{(11)} mögen noch das Zeichen \(>\) behalten haben. Wir können nun mit dem Punkte \(B\) operiren wie vorhin mit \(A\), indem wir wieder die Parallelprojektion \NFolio{MK19}{326}von \(\mathfrak{K}\) in Richtung \(OC\) verwenden und können ohne Zunahme von \(\Delta\) erzielen, daß in einer neuen der Ungleichungen \Go{or-eq-942-11}{(11)} das Zeichen \(=\) eintritt. Indem wir noch \(X\) und \(Z\) vertauschen, auch \(Y\) durch \(-Y\) ersetzen können, dürfen wir annehmen, es trete jetzt der Gitterpunkt \(R(0,1,-1)\) in \(\mathfrak{F}\) ein. Durch die Lage von \(R\) und \(C\) auf \(\mathfrak{F}\) wird zugleich gesichert, daß \(0,1,1\) nicht ins Innere von \(\mathfrak{K}\) fällt.

Nun möge noch \(F(\pm 1,\pm 1,0)>1\) geblieben sein. Die Strecken \(S'A\) und \(RB\) sind beide parallel und gleich lang mit \(OC\). Wir führen jetzt jene Parallelprojektion von \(\mathfrak{K}\) in Richtung \(OC\) auf eine Ebene, die uns für den ganzen Körper \(\mathfrak{K}\) die Figur \(\mathfrak{P}\) ergab, speciell nur für alle solchen zu \(OC\) parallelen Sehnen von \(\mathfrak{K}\) aus, welche an Länge \(\geqq OC\) sind. Dadurch erhalten wir in jener Ebene eine neue Figur \(\mathfrak{Q}\) mit \(O\) als Mittelpunkt, die ganz in der früheren Figur \(\mathfrak{P}\) enthalten ist und insbesondere die Punkte \(\mathfrak{A}\) und \(\mathfrak{B}\) aufnimmt (Fig. 2). Dieser Figur \(\mathfrak{Q}\) kommt, weil \(\mathfrak{K}\) ein konvexer Körper ist, ebenfalls die Eigenschaft zu, mit irgend zwei Punkten stets die ganze sie verbindende Strecke zu enthalten, und stellt mithin \(\mathfrak{Q}\) wieder ein konvexes Oval vor.

Liegt \(\mathfrak{B}\) auf dem \Sp{Rande} von \(\mathfrak{Q}\), so bedenken wir, daß solchen Punkten des Randes von \(\mathfrak{Q}\), welche Häufungsstellen von nicht zu \(\mathfrak{Q}\) zählenden Punkten aus \(\mathfrak{P}\) sind, mit \(OC\) parallele Sehnen in \(\mathfrak{K}\) \Sp{genau} von der Länge \(OC\) entsprechen und daß andererseits solchen Punkten des Randes von \(\mathfrak{Q}\), die auch zum Rande von \(\mathfrak{P}\) gehören, mit \(OC\) parallele Geraden entsprechen, die \Sp{nur die Begrenzung} von \(\mathfrak{K}\) treffen. Infolgedessen können wir irgend eine kontinuirliche Veränderung von \(\mathfrak{B}\) auf dem Rande von \(\mathfrak{Q}\), während \(A\) und \(C\) festbleiben sollen, immer so bewerkstelligen, daß dabei sowohl \(B\) wie der damit in bestimmter Weise verbundene Punkt \(R\) fortwährend auf der Begrenzung von \(\mathfrak{K}\) verbleiben. Wir können nun im Allgemeinen \(\mathfrak{B}\) auf dem Rande von \(\mathfrak{Q}\) kontinuirlich der Geraden \(O\mathfrak{A}\) nähern und damit \(\Delta\) verringern. Nur wenn \(\mathfrak{B}\) innerhalb einer diesem Rande angehörigen, zu \(O\mathfrak{A}\) parallelen Strecke liegt, müssen wir zuvor \(\mathfrak{B}\) nach einem Endpunkte dieser Strecke führen, eine Operation, während der \(\Delta\) sich nicht ändert. Wir bemerken, daß bei der letzteren Sachlage die Fläche \(\mathfrak{F}\) sicher eine geradlinige Strecke aufzuweisen hat, nämlich, falls \(\mathfrak{B}\) zugleich dem Rande von \(\mathfrak{P}\) angehört, die Strecke \(RB\), anderenfalls aber in einer Stützebene an \(\mathfrak{K}\) durch \(B\) die ganze Strecke, als deren Projektion hier jene erwähnte Strecke auf dem Rande von \(\mathfrak{Q}\) erscheint.

Sollte \(\mathfrak{B}\) im \Sp{Inneren} von \(\mathfrak{Q}\) liegen, so würden durch \(B\) und \(R\) jedenfalls zwei verschiedene Stützebenen an \(\mathfrak{K}\) gehen; für diese \NFolio{MK19}{327}müßten dann in gewissen Umgebungen von \(B\) und \(R\) die in Richtung \(OC\) gemessenen Abstände durchweg \(\geqq OC\) sein, also wären die Ebenen parallel, und könnten wir \(B\) in seiner Ebene so verändern, daß \(\mathfrak{B}\) geradlinig auf \(O\) zuschreitet. Freilich würde unsere Folgerung hier mit der anderen Annahme in Widerspruch kommen, wonach \(C\) auf \(\mathfrak{F}\) selbst liegen sollte.

Nach dieser Ausführung können wir nun, ohne daß \(\Delta\) wächst, zu einem Zustande fortschreiten, wobei schließlich noch in einer der Ungleichungen \(F(\pm 1,\pm 1,0)\geqq 1\) das Zeichen \(=\) eintritt. Würden wir \(F(1,1,0)=1\) erhalten, so hätten wir in \(-1,0,1\); \(0,-1,1\); \(1,1,0\) drei Gitterpunkte auf \(\mathfrak{F}\), die ein Gitteroktaeder zweiter Art bestimmen. Da wir solches vorläufig ausgeschlossen haben, so bleibt nur die Annahme übrig, daß noch der Gitterpunkt \(T(1,-1,0)\) auf \(\mathfrak{F}\) auftritt.

18. Wenn die sechs Gitterpunkte \(A\), \(B\), \(C\), \(R\), \(S\), \(T\) sämmtlich auf \(\mathfrak{F}\) liegen, so ersehen wir aus
\[\begin{aligned} &F(1,1,2)+F(-1,0,1)+F(0,-1,1)\geqq 4F(0,0,1), \\ &F(1,-1,2)+F(-1,1,0)\geqq 2F(0,0,1), \\ &F(-1,-1,2)+F(1,-1,0)\geqq 2F(0,-1,1), \\ &F(1,1,1)+F(-1,0,1)+F(0,-1,1)\geqq 3F(0,0,1) \end{aligned}\]
u. s. f., daß von den Ungleichungen \Go{or-eq-942-11}{(11)}, \Go{or-eq-942-12}{(12)}, \Go{or-eq-943-13}{(13)} nur noch die Erfüllung der folgenden
\[F(-1,1,1)\geqq 1,\quad F(1,-1,1)\geqq 1,\quad F(1,1,-1)\geqq 1\]
besonders zu fordern ist. Würde \(F(1,1,-1)=1\) sein, so hätten wir in \(0,0,1\); \(1,-1,0\); \(1,1,-1\) drei Gitterpunkte auf \(\mathfrak{F}\), die ein Gitteroktaeder zweiter Art bestimmen. Gegenwärtig haben wir danach in diesen drei Ungleichungen das Zeichen \(>\) zu verlangen.

19. Wir berücksichtigen jetzt die in 17. zunächst ausgeschaltete Möglichkeit, daß in einer der Ungleichungen \(F(\pm 1,\pm 1,\pm 1)\geqq 1\) das Gleichheitszeichen eintritt, schließen aber immer noch aus, daß auf \(\mathfrak{F}\) drei Gitterpunkte auftreten, die ein Gitteroktaeder zweiter Art bestimmen.

Nehmen wir z. B. an, daß neben \(A\), \(B\), \(C\) noch der Gitterpunkt \(D(1,1,1)\) auf \(\mathfrak{F}\) liege, so sind wegen
\[F(-1,-1,1)+F(1,1,1)\geqq 2F(0,0,1)\]
u. s. f. alle Ungleichungen \Go{or-eq-942-12}{(12)} sichergestellt. Die Strecke \(AD\) ist parallel und gleich \(B'C\). Wir verfahren unter Zuhülfenahme einer Parallelprojektion von \(\mathfrak{K}\) in dieser Richtung wesentlich nach der \NFolio{MK19}{328}in 17. dargelegten Methode zur Verringerung von \(\Delta\), und wir dürfen nun ferner in einer der Ungleichungen \Go{or-eq-942-11}{(11)} das Gleichheitszeichen als gültig annehmen. Würde dabei etwa \(F(1,-1,0)=1\) eintreten, so hätten wir in \(0,0,-1\); \(1,1,1\); \(1,-1,0\) drei Gitterpunkte auf \(\mathfrak{F}\), die ein Gitteroktaeder zweiter Art bestimmen, was nicht sein sollte. Wir nehmen nun etwa \(N(1,1,0)\) auf \(\mathfrak{F}\) gelegen an. Alsdann sind die Strecken \(ON\), \(CD\), \(A'B\) parallel und gleich lang; wir verwenden eine Parallelprojektion von \(\mathfrak{K}\) in Richtung \(ON\) und dürfen endlich noch etwa \(L(0,1,1)\) auf \(\mathfrak{F}\) gelegen annehmen. Die beistehende Figur zeigt uns, daß durch die Substitution

\Figs{\OneFig{MK19_328.3}{3}}
\noindent \[X^{*}=Z,\quad Y^{*}=X-Y,\quad Z^{*}=Y-Z\]
dieser Fall auf den schon in 17. behandelten zurückführt.

20. Wir nehmen jetzt zweitens an, daß das Okt \((ABC)\) ein \Sp{Gitteroktaeder zweiter Art} ist, und haben alsdann neben den drei Gleichungen \Go{or-eq-939-10}{(10)} die Ungleichungen \Go{or-eq-945-14}{(14)}
\[F\left(\pm\tfrac{1}{2},\pm\tfrac{1}{2},\pm\tfrac{1}{2}\right)\geqq 1\]
vorauszusetzen.

Zunächst möge in keiner dieser Ungleichungen das Zeichen \(=\) gelten. Wir verfahren wesentlich nach der in 17. entwickelten Methode. Wir verwenden eine Parallelprojektion von \(\mathfrak{K}\) in Richtung \(OC\) und können \(\alpha_1\), \(\ldots\) \(\gamma_3\) so variiren, daß \(\Delta\) abnimmt oder konstant bleibt und schließlich in einer dieser Ungleichungen das Gleichheitszeichen eintritt. Es möge etwa der Gitterpunkt \(N\) \(\left(\frac{1}{2},\frac{1}{2},-\frac{1}{2}\right)\) und sein Gegenpunkt \(N'\) auf die Fläche \(\mathfrak{F}\) fallen; in den übrigen Ungleichungen \Go{or-eq-945-14}{(14)} aber möge noch das Zeichen \(>\) bleiben. Nun ist \(CB\) parallel der Ebene durch \(O\), \(A\) und \(N\) (Fig. 4). Wir verwenden eine Parallelprojektion von \(\mathfrak{K}\) in Richtung \(CB\), halten \(A\) und die Strecke \(CB\) nach Richtung und Länge und damit auch den Punkt \(N\) fest

\Figs{\OneFig{MK19_328.4}{4}}
\noindent \NFolio{MK19}{329}und können durch Variation von \(B\) und so, daß \(\Delta\) abnimmt oder sich nicht ändert, einen Zustand erzielen, wobei eine neue der Ungleichungen \Go{or-eq-945-14}{(14)} als Gleichung erfüllt ist; es trete etwa der Gitterpunkt \(L\left(-\frac{1}{2},\frac{1}{2},\frac{1}{2}\right)\) in die Fläche \(\mathfrak{F}\) ein. --- Dieser letzte Prozeß wäre nun genau so anzuwenden gewesen, wenn die Fläche \(\mathfrak{F}\) neben \(N\) auch bereits \(M\left(\frac{1}{2},-\frac{1}{2},\frac{1}{2}\right)\) enthalten hätte, da die Strecke \(MN\) parallel und gleich \(CB\) ist. Daraus leuchtet sofort ein, daß wir überhaupt auch einen Zustand erreichen können, wobei drei von den vier Paaren von Gitterpunkten \(\pm\frac{1}{2}\), \(\pm\frac{1}{2}\), \(\pm\frac{1}{2}\), etwa die drei Paare \(L\), \(L'\), \(M\), \(M'\), \(N\), \(N'\), auf \(\mathfrak{F}\) fallen.

Vermöge der Substitution
\[X^{*}=Y+Z,\quad Y^{*}=X+Z,\quad Z^{*}=X+Y\]
erhalten nun \(A\), \(B\), \(C\), \(L\), \(M\), \(N\) und der Gitterpunkt \(\frac{1}{2}\), \(\frac{1}{2}\), \(\frac{1}{2}\) die neuen Koordinaten
\[X^{*},Y^{*},Z^{*}=0,1,1;\ 1,0,1;\ 1,1,0;\ 1,0,0;\ 0,1,0;\ 0,0,1;\ 1,1,1.\]
Das ursprüngliche Zahlengitter \((\mathfrak{G})\) wird mit dem Zahlengitter in \(X^{*}\), \(Y^{*}\), \(Z^{*}\) identisch; und damit kein Gitterpunkt außer \(O\) im Inneren von \(\mathfrak{K}\) liegt, bleibt nur noch die eine Bedingung zu erfüllen, daß der Punkt \(X^{*},\penalty300 Y^{*},\penalty300 Z^{*}=1,\penalty300 1,\penalty300 1\) nicht ins Innere von \(\mathfrak{K}\) fällt.

21. Wir sind durch diese Ueberlegungen zu folgendem Resultate gelangt:

\Sp{Um für einen gegebenen konvexen Körper \(K\) das Minimum (oder die verschiedenen existirenden Minima) von \(\Delta\) zu finden, genügt es, solche Anordnungen des Gitters \((\mathfrak{G})\) in Betracht zu ziehen, wobei von diesem Gitter}

\Sp{entweder (I) auf die Begrenzung von \(\mathfrak{K}=K+K'\) die Punkte}
\[1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,-1;\ -1,0,1;\ 1,-1,0\]
\Sp{und die Punkte \(-1,1,1\); \(1,-1,1\); \(1,1,-1\) außerhalb \(\mathfrak{K}\) fallen,}

\Sp{oder (II) auf die Begrenzung von \(\mathfrak{K}\) die Punkte}
\[1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ 1,0,1;\ 1,1,0\]
\Sp{fallen und der Punkt \(1,1,1\) außerhalb \(\mathfrak{K}\) liegt,}

\Sp{oder (III) auf die Begrenzung von \(\mathfrak{K}\) die Punkte}
\[1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ 1,0,1;\ 1,1,0 \text{ und } 1,1,1\]
\Sp{fallen.}

\NFolio{MK19}{330}Aus einer beliebigen Anordnung des Gitters \((\mathfrak{G})\) von dem hier bezeichneten Charakter, welche ein Minimum von \(\Delta\) liefert, können unter Umständen, --- jedoch nur in solchen Fällen, wo auf der Begrenzung von \(\mathfrak{K}\) geradlinige Strecken vorkommen, --- andere Anordnungen von \((\mathfrak{G})\), welche nicht jenen Charakter tragen, durch kontinuirliche Variation ohne Aenderung des Wertes von \(\Delta\) hervorgehen und diese würden dann in gleicher Weise dichteste gitterförmige Lagerungen für den Grundkörper \(K\) bestimmen.

\Figs{\OneFig{MK19_330.5}{5}}
Die in (I) aufgeführten sechs Gitterpunkte mit ihren Gegenpunkten in Bezug auf \(O\) bilden die Ecken eines Kubooktaeders, die in (III) genannten sieben Gitterpunkte mit ihren Gegenpunkten in Bezug auf \(O\) die Ecken eines Rhombendodekaeders (Fig. 5).

\Head{\SecKey{16-s7}\HeadMark{16-h979}{§ 7. Arithmetische Aequivalenz bei positiven ternären quadratischen Formen}§ 7. Arithmetische Aequivalenz bei positiven ternären quadratischen Formen.}
22. Ehe wir in der Behandlung unseres allgemeinen Problems weitergehen, wollen wir das Beispiel der dichtesten Lagerung von Kugeln näher ins Auge fassen.

Es sei \(K\) eine Kugel vom Radius \(\frac{1}{2}\), für den Körper \(\mathfrak{K}=K+K'\) also \(\varphi(\xi,\eta,\zeta)=(\xi^{2}+\eta^{2}+\zeta^{2})^{\frac{1}{2}}\), so haben wir in
\[\begin{aligned} \varphi^{2}&=(\alpha_1x+\alpha_2y+\alpha_3z)^{2}+(\beta_1x+\beta_2y+\beta_3z)^{2}+(\gamma_1x+\gamma_2y+\gamma\Sic{65} z)^{2} \\ &=e_{11}x^{2}+2e_{12}xy+2e_{13}xz+e_{22}y^{2}+2e_{23}yz+e_{33}z^{2}=h(x,y,z) \end{aligned}\]
eine \Sp{positive ternäre quadratische Form} mit einer Determinante \(D=\Delta^{2}\).

Um die dichteste gitterförmige Lagerung für Kugeln vom Radius \(\frac{1}{2}\) zu finden, haben wir nach 21. nur diese zwei Annahmen zu diskutiren:

\NFolio{MK19}{331}\LineKey{or-eq-983-II}\Go{or-eq-983-II}{(II)} Die Fläche \(h(x,y,z)=1\) enthält die sechs Gitterpunkte
\[x,y,z=1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ 1,0,1;\ 1,1,0;\]
dann müßte
\[h(x,y,z)=x^{2}-xy-xz+y^{2}-yz+z^{2}=\left(x-\tfrac{1}{2}y-\tfrac{1}{2}z\right)^{2}+\tfrac{3}{4}(y-z)^{2}\]
sein, und jene Fläche wäre eine Cylinderfläche, nicht eine Kugel.

\LineKey{or-eq-984-I}\Go{or-eq-984-I}{(I)} Die Fläche \(h(x,y,z)=1\) enthält die sechs Gitterpunkte:
\[x,y,z=1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,-1;\ -1,0,1;\ 1,-1,0;\]
dann haben wir
\[h(x,y,z)=x^{2}+xy+xz+y^{2}+yz+z^{2}\]
und wird \(D=\Delta^{2}=\frac{1}{2}\). Demnach gelangen wir zu dem Resultate:

\Sp{Im Falle der dichtesten gitterförmigen Lagerung von gleichen Kugeln verhält sich der von den Kugeln erfüllte Raum zum ganzen unendlichen Raume wie \(\frac{\pi}{6}:\frac{1}{\sqrt{2}}\). Die betreffende Lagerung ist dadurch charakterisirt, daß eine jede Kugel in den 12 Ecken eines Kubooktaeders an andere Kugeln stößt.}

Für die dichteste Lagerung von Ellipsoiden gilt offenbar genau der nämliche Satz.

Das entsprechende Problem für zwei Dimensionen hängt analog mit der Transformation von \(\xi^{2}+\eta^{2}\) in \(x^{2}+xy+y^{2}\) zusammen, und kann man in einer Ebene durch lauter gleiche Kreisflächen, die nicht in einander eindringen und deren Mittelpunkte ein parallelogrammatisches Punktsystem bilden, \Sp{im Maximum} den \(\frac{\pi}{4}:\frac{\sqrt{3}}{2}^{\text{ten}}\) Teil der ganzen unendlichen Ebene ausfüllen.

23. Ich will jetzt zeigen, daß die \Sp{Theorie der arithmetischen Aequivalenz der positiven ternären quadratischen Formen}, deren Hauptsätze von \Sp{Seeber} und \Sp{Gauß} aufgestellt sind und in der Folge manche andere Ableitung gefunden haben\Fn{\Sp{Seeber}, Untersuchungen über die Eigenschaften der p. t. qu. Formen, Freiburg i. Br. 1831. --- \Sp{Gauß}, Gött. gel. Anz. 1831 (auch Werke Bd. II, S. 188). --- \Sp{Dirichlet}, Crelles Journ. Bd. 40, S. 209 (auch Werke Bd. II, S. 27). --- \Sp{Hermite}, Crelles Journ. Bd. 40, S. 173, Bd. 79, S. 17. --- \Sp{Selling}, Crelles Journ. Bd. 77, S. 143. --- \Sp{Korkine} u. \Sp{Zolotareff}, Math. Ann. Bd. 6, S. 366.}, vollständig und durch einfache Ueberlegungen \NFolio{MK19}{332}allein aus der eben bewiesenen Tatsache über die dichteste Lagerung von Kugeln erschlossen werden kann.

Es sei
\[e_{11}x^{2}+2e_{12}xy+\cdots+e_{33}z^{2}=h(x,y,z)=(f(x,y,z))^{2}\]
eine beliebige positive ternäre quadratische Form mit der positiven Determinante \(D\). Wir setzen die Form \(h\) irgendwie in die Gestalt
\[h=(\alpha_1x+\alpha_2y+\alpha_3z)^{2}+(\beta_1x+\beta_2y+\beta_3z)^{2}+(\gamma_1x+\gamma_2y+\gamma_3z)^{2}\]
\(=\xi^{2}+\eta^{2}+\zeta^{2}\) und deuten \(\xi\), \(\eta\), \(\zeta\) als rechtwinklige Koordinaten im Raume. Der Ausdruck \(\sqrt{h}=f(x,y,z)\) stellt alsdann die Entfernung des variablen Punktes \(P\) mit den Bestimmungsstücken \(x\), \(y\), \(z\) vom Nullpunkte \(O\) dar.

24. Wir betrachten das Gitter \((\mathfrak{G})\) der Punkte mit ganzzahligen Werten \(x\), \(y\), \(z\) und bestimmen in diesem Gitter einen ersten vom Nullpunkte verschiedenen Gitterpunkt \(A\) derart, daß \Sp{die Entfernung \(OA\) so klein als möglich} ausfällt, hernach einen zweiten Gitterpunkt \(B\) außerhalb der Geraden durch \(O\) und \(A\), sodaß \Sp{die Entfernung \(OB\) so klein als möglich} wird, endlich einen dritten Gitterpunkt \(C\) außerhalb der Ebene durch \(O\), \(A\) und \(B\), sodaß \Sp{die Entfernung \(OC\) so klein als möglich} wird. Es seien \(l_1\), \(m_1\), \(n_1\); \(l_2\), \(m_2\), \(n_2\); \(l_3\), \(m_3\), \(n_3\) die \(x\), \(y\), \(z\)-Werte von \(A\), \(B\), \(C\) und \(f_1\), \(f_2\), \(f_3\) die Entfernungen dieser Punkte von \(O\).

Wir setzen
\[\EqKey{or-eq-991-15}x=l_1X+l_2Y+l_3Z,\quad y=m_1X+m_2Y+m_3Z,\quad z=n_1X+n_2Y+n_3Z, \tag{15}\]
und es sei \(d\) die Determinante dieser Ausdrücke. Die Form \(h\) gehe durch diese lineare Substitution in
\[E_{11}X^{2}+2E_{12}XY+\cdots+E_{33}Z^{2}=H(X,Y,Z)\]
über; dabei wird \(E_{11}=f_1^{2}\), \(E_{22}=f_2^{2}\), \(E_{33}=f_3^{2}\). Wir bringen \(H\) in die Gestalt
\[H=(A_1X+A_2Y+A_3Z)^{2}+(B_2Y+B_3Z)^{2}+(\Gamma_3Z)^{2},\]
sodaß \(A_1\), \(B_2\), \(\Gamma_3>0\) sind, und setzen
\[\Phi=\left(\frac{A_1X+A_2Y+A_3Z}{f_1}\right)^{2}+\left(\frac{B_2Y+B_3Z}{f_2}\right)^{2}+\left(\frac{\Gamma_3Z}{f_3}\right)^{2}.\]

25. Die Fläche \(\Phi=1\) stellt im Raume der rechtwinkligen Koordinaten \(\xi\), \(\eta\), \(\zeta\) ein Ellipsoid vor mit einer Hauptaxe in der \NFolio{MK19}{333}Linie \(OA\), einer dazu senkrechten Hauptaxe in der Ebene \(OAB\) und einer dritten auf dieser Ebene senkrechten Hauptaxe, bez. von den Längen \(f_1\), \(f_2\), \(f_3\). Für jeden von \(O\) verschiedenen Gitterpunkt in der Geraden \(OA\) \((Y=0,\ Z=0)\) ist \(H\geqq f_1^{2}\), \(\Phi\geqq 1\), für jeden Gitterpunkt außerhalb dieser Geraden in der Ebene \(OAB\) \((Z=0)\) ist \(H\geqq f_2^{2}\), \(\Phi\geqq 1\), für jeden Gitterpunkt außerhalb der Ebene \(OAB\) ist \(H\geqq f_3^{2}\), \(\Phi\geqq 1\). \Sp{Danach liegt kein Gitterpunkt \(x\), \(y\), \(z\) außer dem Nullpunkte im Inneren des Ellipsoids \(\Phi\leqq 1\).}

Konstruiren wir nun den Körper \(\Phi\leqq\frac{1}{2}\Sic{66}\) und weiter alle Körper, die aus diesem durch die Translationen vom Nullpunkte nach den einzelnen Gitterpunkten \(x\), \(y\), \(z\) entstehen, so werden diese sämmtlichen gitterförmig angeordneten Ellipsoide unter einander höchstens Punkte der Begrenzungen gemein haben, und ist daher nach 22. das Verhältniß aus dem Volumen von \(\Phi\leqq\frac{1}{2}\Sic{67}\) und dem Volumen des Grundparallelepipeds des Gitters \((\mathfrak{G})\), also \(\frac{\pi}{6}f_1f_2f_3:\sqrt{D}\) sicher \(\leqq\frac{\pi}{6}:\frac{1}{\sqrt{2}}\), d. h. wir haben
\[\EqKey{or-eq-993-16}f_1f_2f_3\leqq\sqrt{2D},\quad E_{11}E_{22}E_{33}\leqq 2D. \tag{16}\]

Andererseits berechnet sich die Determinante von \(H\) in \(x\), \(y\), \(z\) zu \(\left(\frac{A_1B_2\Gamma_3}{d}\right)^{2}\), sodaß
\[A_1B_2\Gamma_3=|d|\sqrt{D}\]
folgt. Nun ist für die Punkte \(A\), \(B\), \(C\) bez. \(H=f_1^{2}\), \(f_2^{2}\), \(f_3^{2}\), sodaß
\[A_1=f_1,\quad B_2\leqq f_2,\quad \Gamma_3\leqq f_3\]
entsteht. Demnach gilt
\[f_1f_2f_3\geqq|d|\sqrt{D}.\]
Mit Berücksichtigung von \Go{or-eq-993-16}{(16)} geht hieraus
\[\EqKey{or-eq-994-17}|d|\leqq\sqrt{2}, \tag{17}\]
mithin \(d=\pm 1\) hervor. Die Determinante der Substitution \Go{or-eq-991-15}{(15)} ist also \(\pm 1\), das Gitter in \(X\), \(Y\), \(Z\) ist identisch mit dem Gitter \((\mathfrak{G})\) in \(x\), \(y\), \(z\), die Form \(H\) \Sp{arithmetisch äquivalent} der gegebenen Form \(h\).

26. Nach der Art, wie die Punkte \(A\), \(B\), \(C\) mit ihren Entfernungen \(OA\), \(OB\), \(OC\) eingeführt wurden, bestehen für die Form \NFolio{MK19}{334}\(H\) die sämmtlichen Ungleichungen
\[\EqKey{or-eq-995-18}0<E_{11}\leqq E_{22}\leqq E_{33}, \tag{18}\]
\[\EqKey{or-eq-995-19}\begin{array}{ccc} H(X,0,0)\geqq E_{11}, & H(X,Y,0)\geqq E_{22}, & H(X,Y,Z)\geqq E_{33}, \\ (X\neq 0) & (Y\neq 0) & (Z\neq 0) \end{array} \tag{19}\]
worin \(X\), \(Y\), \(Z\) beliebige ganze Zahlen sind. Umgekehrt leuchtet ein, daß mit diesen Ungleichungen, während die Substitution \Go{or-eq-991-15}{(15)} ganzzahlige Koefficienten und eine Determinante \(\pm 1\) hat, der hier in Frage kommende Charakter der Gitterpunkte \(A\), \(B\), \(C\) vollständig erschöpft wird.

Eine ternäre quadratische Form \(H(X,Y,Z)\), welche diese sämmtlichen Ungleichungen \Go{or-eq-995-18}{(18)}, \Go{or-eq-995-19}{(19)} erfüllt, heißt \Sp{reducirt}.

Analog heißt eine binäre quadratische Form
\[H(X,Y)=E_{11}X^{2}+2E_{12}XY+E_{22}Y^{2}\]
\Sp{reducirt}, wenn sie allen Ungleichungen
\[\begin{array}{ccc} 0<E_{11}\leqq E_{22}, & H(X,0)\geqq E_{11}, & H(X,Y)\geqq E_{22} \\ & (X\neq 0) & (Y\neq 0) \end{array}\]
genügt, worin \(X\), \(Y\) beliebige ganze Zahlen sind. Es leuchtet ein, daß, wenn \(H(X,Y,Z)\) eine reducirte ternäre Form ist, die drei daraus durch Nullsetzen je einer Variable entstehenden binären Formen \(H(X,Y,0)\), \(H(X,0,Z)\), \(H(0,Y,Z)\) ihrerseits notwendig reducirt sind.

Aus der Menge der Ungleichungen \Go{or-eq-995-19}{(19)} greifen wir insbesondere die folgenden heraus:
\[\EqKey{or-eq-998-20}H(\pm 1,1,0)\geqq E_{22},\quad H(\pm 1,0,1)\geqq E_{33},\quad H(0,\pm 1,1)\geqq E_{33}, \tag{20}\]
d. i.
\[E_{11}\geqq 2|E_{12}|,\quad E_{11}\geqq 2|E_{13}|,\quad E_{22}\geqq 2|E_{23}|,\]
und ferner
\[\EqKey{or-eq-998-21}H(\pm 1,\pm 1,1)\geqq E_{33}; \tag{21}\]
diese letzteren Ungleichungen \Go{or-eq-998-21}{(21)} sind infolge der Ungleichungen \Go{or-eq-998-20}{(20)} von selbst erfüllt, wenn die Größen \(E_{12}\), \(E_{13}\), \(E_{23}\) alle drei positiv oder eine positiv und zwei negativ sind oder darunter wenigstens eine verschwindende auftritt; wenn aber diese Größen alle drei negativ oder zwei von ihnen positiv, eine negativ sind, so liefert \Go{or-eq-998-21}{(21)} die eine neue Bedingung
\[E_{11}+E_{22}\geqq 2|E_{12}|+2|E_{13}|+2|E_{23}|.\]

\NFolio{MK19}{335}Wir wollen jetzt den Nachweis erbringen, \Sp{daß die speciellen, in endlicher Anzahl vorhandenen Ungleichungen \Go{or-eq-995-18}{(18)}, \Go{or-eq-998-20}{(20)}, \Go{or-eq-998-21}{(21)} die sämmtlichen unendlich vielen Ungleichungen \Go{or-eq-995-19}{(19)} nach sich ziehen} und also den Charakter von \(H\) als reducirte Form bereits völlig bestimmen.

27. Wir betrachten zu dem Ende die Mannigfaltigkeit der sechs unabhängigen Variabeln \(E_{11}\), \(E_{12}\), \(\ldots\) \(E_{33}\) und in dieser denjenigen Bereich \((\mathfrak{H})\), der durch die sämmtlichen Ungleichungen \Go{or-eq-995-18}{(18)}, \Go{or-eq-995-19}{(19)} für diese Variabeln definirt ist, wobei wir noch die Bedingung \(E_{11}>0\) durch \(E_{11}\geqq 0\) ersetzen wollen. Jedem \Sp{Punkte} \(E_{11}\), \(E_{12}\), \(\ldots\) \(E_{33}\) in dieser \Sp{reducirten Kammer} \((\mathfrak{H})\) entspricht eine niemals negative ternäre Form \(H\). Da die Ungleichungen \Go{or-eq-995-18}{(18)}, \Go{or-eq-995-19}{(19)} linear und homogen in den Variabeln \(E_{11}\), \(E_{12}\), \(\ldots\) \(E_{33}\) sind, so besitzt \((\mathfrak{H})\) die Eigenschaft, mit irgend zwei Punkten (Formen) \(H^{(0)}\), \(H^{(1)}\) stets die ganze sie verbindende Strecke, d. h. die Koefficientensysteme der Formen \((1-t)H^{(0)}+tH^{(1)}\) für alle Parameterwerte \(t\geqq 0\) und \(\leqq 1\) zu enthalten, stellt also einen \Sp{konvexen Körper} in der Mannigfaltigkeit der \(E_{11}\), \(E_{12}\), \(\ldots\) \(E_{33}\) dar. Nach den allgemeinen Grundsätzen über die Begrenzung eines konvexen Körpers\Fn{Geometrie der Zahlen, Leipzig 1896.} genügt es nun zur Definition des Bereichs \((\mathfrak{H})\), von den Ungleichungen \Go{or-eq-995-18}{(18)}, \Go{or-eq-995-19}{(19)} nur jede solche ausdrücklich zu fordern, für welche im Bereiche \((\mathfrak{H})\) ein Punkt gefunden werden kann, der die betreffende Ungleichung mit dem Zeichen \(=\), alle davon verschiedenen der Ungleichungen \Go{or-eq-995-18}{(18)}, \Go{or-eq-995-19}{(19)} aber mit dem Zeichen \(>\) (\(<\)) erfüllt.

Jeder Punkt \(H\) in \((\mathfrak{H})\), der \Sp{nicht} einer \Sp{wesentlich} positiven Form entspricht, ist zufolge der angegebenen Eigenschaft von \((\mathfrak{H})\) gewiß \Sp{Häufungsstelle} von wesentlich positiven reducirten Formen und aus der Ungleichung \Go{or-eq-993-16}{(16)} für diese letzteren Formen geht dann die nämliche Ungleichung auch für \(H\) hervor; daher ist für \(H\) dann notwendig \(D=0\), \(E_{11}=0\). Die letztere Relation hat wegen \Go{or-eq-998-20}{(20)} noch \(E_{12}=0\), \(E_{13}=0\) zur Folge, und ist die Ungleichung \(E_{11}\geqq 0\) hiernach bei der Definition von \((\mathfrak{H})\) entbehrlich. Jeder Punkt von \((\mathfrak{H})\) aber, für welchen \(E_{11}>0\) ist, liefert gewiß eine wesentlich positive Form.

28. Greifen wir nunmehr eine in dem eben besprochenen Sinne \Sp{notwendige} der Ungleichungen \Go{or-eq-995-18}{(18)}, \Go{or-eq-995-19}{(19)} heraus; es sei dieses etwa eine Ungleichung
\[H(a,b,c)\geqq E_{33},\] \NFolio{MK19}{336}wo \(a\), \(b\), \(c\) ganze Zahlen sind und \(c\neq 0\) ist. Dann giebt es also im Bereich \((\mathfrak{H})\) irgend eine wesentlich positive Form \(H=(E_{11},E_{12},\ldots E_{33})\), deren Koefficienten diese Ungleichung mit dem Zeichen \(=\), alle davon verschiedenen der Ungleichungen \Go{or-eq-995-18}{(18)}, \Go{or-eq-995-19}{(19)} aber mit dem Zeichen \(>\) erfüllen.

Bezeichnen wir wie in 24. mit \(OABC\) das Grundparallelepiped des Gitters in \(X\), \(Y\), \(Z\), so liegt wegen \(c\neq 0\) der Gitterpunkt \(G\) \((X=a,\ Y=b,\ Z=c)\) außerhalb der Ebene \(OAB\) und bietet hier dieselbe Entfernung \(\sqrt{H}\) von \(O\) wie \(C\) dar. Wir könnten daher bei der Aufsuchung einer beliebigen mit \(H\) äquivalenten reducirten Form den Punkt \(G\) an die Stelle von \(C\) treten lassen, und nach \Go{or-eq-994-17}{(17)} muß alsdann die Determinante aus den Koordinaten von \(A\), \(B\), \(G\) notwendig \(\pm 1\) sein, d. h. wir haben \(c=\pm 1\).

Aus der am Schlusse von 22. hinzugefügten Bemerkung über die dichteste gitterförmige Lagerung von Kreisflächen in der Ebene schließen wir analog, daß zur Charakterisirung einer reducirten binären Form
\[H(X,Y)=E_{11}X^{2}+2E_{12}XY+E_{22}Y^{2}\]
jedenfalls die Ungleichungen
\[0\leqq E_{11}\leqq E_{22},\quad H(X,1)\geqq E_{22}\]
ausreichen.

Wir ersehen daraus zunächst, daß wir bei der Definition einer reducirten ternären Form von den Ungleichungen \Go{or-eq-995-19}{(19)} gewiß nur die folgenden nötig haben
\[H(X,1,0)\geqq E_{22},\quad H(X,Y,1)\geqq E_{33}.\]

Nehmen wir jetzt an, es sei \(b\neq 0\). Da in den hier aufgeführten Ungleichungen die Größe \(E_{33}\) herausfällt, so können wir in der Form \(H(X,Y,Z)\) an Stelle des Koefficienten \(E_{33}\) den Wert \(E_{33}^{*}=E_{22}\) setzen und die dadurch entstehende neue Form \(H^{*}\) wird ebenfalls reducirt sein. Für diese Form \(H^{*}\) ist nun
\[H^{*}(a,b,c)=E_{22}^{*}.\]
Da wir \(b\neq 0\) haben, so können wir bei der Aufsuchung einer beliebigen mit \(H^{*}\) äquivalenten reducirten Form den Punkt \(G\) an die Stelle von \(B\) treten lassen, während wir \(A\) und \(C\) unverändert beibehalten, und es muß nunmehr die Determinante aus den Koordinaten von \(A\), \(G\), \(C\) notwendig \(\pm 1\), also \(b=\pm 1\) sein.

Der analoge Schluß für binäre Formen zeigt, daß eine reducirte binäre Form \(H(X,\penalty300 Y)=(E_{11},\penalty300 E_{12},\penalty300 E_{22})\) völlig durch die Ungleichungen \NFolio{MK19}{337}\[0\leqq E_{11}\leqq E_{22},\quad H(\pm 1,1)\geqq E_{22}\]
charakterisirt ist.

Mit Rücksicht hierauf brauchen wir nunmehr für eine reducirte ternäre Form \(H(X,Y,Z)\) von den Ungleichungen \Go{or-eq-995-19}{(19)} nur noch die folgenden in Betracht zu ziehen:
\[H(\pm 1,1,0)\geqq E_{22},\quad H(\pm 1,0,1)\geqq E_{33},\quad H(X,\pm 1,1)\geqq E_{33}.\]

Nehmen wir nun an, es sei z. B. \(c=1\), \(b=-1\) und \(a\neq 0\). Wir ersetzen in \(H^{*}\) die Koefficienten \(E_{22}^{*}\), \(E_{23}^{*}\), \(E_{33}^{*}\) durch \(E_{22}^{*}-\varepsilon\), \(E_{23}^{*}-\frac{1}{2}\varepsilon\), \(E_{33}^{*}-\varepsilon\), wobei \(\varepsilon>0\) sei. Die neu entstehende Form \(H^{**}\) erfüllt in völlig unveränderter Weise die Beziehungen
\[E_{22}^{**}=E_{33}^{**},\quad H^{**}(a,b,c)=E_{22}^{**},\]
\[H^{**}(\pm 1,1,0)\geqq E_{22}^{**},\quad H^{**}(\pm 1,0,1)\geqq E_{33}^{**},\quad H^{**}(X,-1,1)\geqq E_{33}^{**}.\]
Wir setzen \(\varepsilon\leqq E_{22}^{*}-E_{11}^{*}\) voraus, und es bleibt auch \(E_{11}^{**}\leqq E_{22}^{**}\). Sollte nun, wenn wir \(\varepsilon\) von \(0\) an bis zu der hier genannten Grenze kontinuirlich wachsen lassen, schließlich einmal in irgend einer Ungleichung \(H^{**}(X,1,1)\geqq E_{33}^{**}\) das Gleichheitszeichen eintreten, so könnten wir für die betreffende immer noch reducirte Form \(H^{**}\) die Punkte \(1,0,0\); \(X,1,1\); \(a,-1,1\) an die Stelle von \(A\), \(B\), \(C\) treten lassen; die Determinante aus den Koordinaten dieser Punkte aber wäre \(=2\) im Widerspruch mit der Bedingung \Go{or-eq-994-17}{(17)}. Also muß \(H^{**}\) auch noch bis zu \(\varepsilon=E_{22}^{*}-E_{11}^{*}\) reducirt bleiben. Bei diesem Werte von \(\varepsilon\) haben wir nun \(E_{11}^{**}=E_{22}^{**}\). Also kann für \(H^{**}\) jetzt der Punkt \(G\) an die Stelle von \(A\) treten, während \(B\) und \(C\) ihre Rollen beibehalten, und muß endlich die Determinante aus den Koordinaten von \(G\), \(B\), \(C\), also \(a=\pm 1\) sein. Damit ist in der Tat die in 26. aufgestellte Behauptung erwiesen.

29. Die erlangten Sätze sprechen wir in folgender Weise aus:

\Sp{Zu einer beliebig gegebenen ternären positiven quadratischen Form \(h(x,y,z)\) kann man immer eine ganzzahlige lineare Substitution mit der Determinante \(\pm 1\) bestimmen, durch welche \(h(x,y,z)\) in eine Form}
\[H(X,Y,Z)=E_{11}X^{2}+2E_{12}XY+\cdots+E_{33}Z^{2}\]
\Sp{übergeht, die den Ungleichungen}
\[0<E_{11}\leqq E_{22}\leqq E_{33},\quad 2|E_{12}|\leqq E_{11},\quad 2|E_{13}|\leqq E_{11},\quad 2|E_{23}|\leqq E_{22}\] \NFolio{MK19}{338}\Sp{und zudem, wenn \(E_{12}E_{13}E_{23}<0\) ist, noch der Ungleichung}
\[2|E_{12}|+2|E_{13}|+2|E_{23}|\leqq E_{11}+E_{22}\]
\Sp{genügt.}

\Sp{Die Form \(H\) behält diesen Charakter, wenn man darin noch irgendwie \(X\) durch \(\pm X\), \(Y\) durch \(\pm Y\), \(Z\) durch \(\pm Z\) ersetzt. Abgesehen von diesen möglichen Abänderungen ist jene Substitution und diese reducirte mit \(h\) äquivalente Form \(H\) völlig bestimmt, wofern in keiner der genannten Ungleichungen das Gleicheitszeichen\Sic{68} statthat. In jedem Falle aber sind die Werte \(E_{11}\), \(E_{22}\), \(E_{33}\) eindeutig bestimmt. Dabei folgen aus den angenommenen Ungleichungen die sämmtlichen Ungleichungen:}
\[\begin{array}{ccc} H(X,Y,Z)\geqq E_{11}, & H(X,Y,Z)\geqq E_{22}, & H(X,Y,Z)\geqq E_{33} \\ (X,Y,Z\neq 0,0,0) & (Y,Z\neq 0,0) & (Z\neq 0) \end{array}\]
\Sp{für ganzzahlige \(X\), \(Y\), \(Z\).}

\Sp{Endlich gilt dabei die Beziehung} (Theorem von \Sp{Gauß}):
\[E_{11}E_{22}E_{33}\leqq 2D.\]
\Sp{In dieser Ungleichung tritt bei gegebenem \(D\) das Gleichheitszeichen nur ein, wenn}
\[\begin{aligned} H&=\sqrt[3]{2D}(X^{2}+Y^{2}+Z^{2}+XY+XZ+YZ), \text{ bez.} \\ &=\sqrt[3]{2D}(X^{2}+Y^{2}+Z^{2}-XY-YZ) \end{aligned}\]
\Sp{ist bez. daraus durch Permutation und Vorzeichenänderung der Variabeln hervorgeht, welche speciellen reducirten Formen sämmtlich unter einander äquivalent sind} (vgl. auch Fig. 3 in 19).

\Head{\SecKey{16-s8}\HeadMark{16-h1014}{§ 8. Die weiteren Bedingungen für eine dichteste Lagerung}§ 8. Die weiteren Bedingungen für eine dichteste Lagerung.}
30. Wir nehmen jetzt die Behandlung des Problems der dichtesten Lagerung für einen beliebigen konvexen Grundkörper \(K\) wieder auf. Die Größe \(\Delta\), welche wir für \(K\) unter Erfüllung gewisser Ungleichungen zu einem Minimum zu machen suchen, ist eine Funktion der neun Variabeln \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\gamma_3\), die uns zur Festlegung \NFolio{MK19}{339}eines Gitters dienen. Bei einem Minimum von \(\Delta\) können wir nach 21. gewisse 6 bez. 7 Gleichungen als erfüllt voraussetzen. Es fehlen uns daher noch 3 bez. 2 weitere Gleichungen zur Charakterisirung eines Minimums von \(\Delta\), die wir jetzt ermitteln wollen.

31. Wir verfolgen zuerst die Umstände des Falles \Go{or-eq-984-I}{(I)} in 21.:

\Sp{Es sollen die Punkte}
\[\begin{array}{cccccc} \mathfrak{L}, & \mathfrak{M}, & \mathfrak{N}, & \mathfrak{R}, & \mathfrak{S}, & \mathfrak{T} \\ 1,0,0; & 0,1,0; & 0,0,1; & 0,1,-1; & -1,0,1; & 1,-1,0 \end{array}\]
\Sp{auf der Fläche \(\mathfrak{F}\), der Begrenzung von \(\mathfrak{K}\), und die Punkte \(-1,1,1\); \(1,-1,1\); \(1,1,-1\) außerhalb \(\mathfrak{K}\) liegen.} Ferner setzen wir voraus, daß nicht auf \(\mathfrak{F}\) drei Gitterpunkte vorhanden sind, die ein Gitteroktaeder zweiter Art bestimmen.

Können nun überhaupt außer den genannten 6 Gitterpunkten und ihren 6 Gegenpunkten noch andere Gitterpunkte auf der Fläche \(\mathfrak{F}\) auftreten? Nach 15. können neben den Punkten \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) auf der Fläche \(\mathfrak{F}\) überhaupt nur solche Gitterpunkte da sein, deren Koordinaten abgesehen von der Reihenfolge und den Vorzeichen eines der folgenden Systeme ergeben:
\[\begin{aligned} &0,1,1;\ 1,1,1;\ 0,1,2;\ 1,1,2;\ 1,2,2; \\ &1,1,3;\ 1,2,3;\ 2,2,3;\ 1,2,4;\ 2,3,4. \end{aligned}\]
Nun leiten wir aus der allgemeinen Funktionalungleichung \Go{or-eq-939-8}{(8)} für einen konvexen Körper insbesondere die folgenden Ungleichungen ab:
\[\begin{aligned} &F\left(\begin{matrix} 2 \\ -2 \end{matrix},3,\pm 4\right)+F(-1,1,0)+F(-1,0,0)\geqq 4F\left(\begin{matrix} 0 \\ -1 \end{matrix},1,\pm 1\right), \\ &F\left(-1,\begin{matrix} 2 \\ -2 \end{matrix},\pm 4\right)+F(1,-1,0)+F(0,-1,0)\geqq 4F\left(0,\begin{matrix} 0 \\ -1 \end{matrix},\pm 1\right), \\ &F(a,b,c)+aF(-1,0,1)+bF(0,-1,1)\geqq(a+b+c)F(0,0,1), \\ &\quad (a,b,c=2,2,3;\ 1,2,3;\ 1,1,3;\ 1,2,2;\ 1,1,2), \\ &F\left(\begin{matrix} 2 \\ -1 \end{matrix},-2,3\right)+F(1,-1,0)\geqq 3F\left(\begin{matrix} 1 \\ 0 \end{matrix},-1,1\right), \\ &F(-2,-2,3)+F(-1,0,0)+F(0,-1,0)\geqq 3F(-1,-1,1), \\ &F(1,-2,3)+F(1,-1,0)+F(1,0,0)\geqq 3F(1,-1,1), \\ &F(-1,2,3)+2F(0,-1,1)+F(1,0,0)\geqq 5F(0,0,1), \end{aligned}\]
\NFolio{MK19}{340}\[\begin{aligned} &F(-1,1,3)+F(1,-1,0)\geqq 3F(0,0,1), \\ &F(-1,2,2)+F(-1,0,0)\geqq 2F(-1,1,1), \\ &F(1,-2,2)+F(1,0,0)\geqq 2F(1,-1,1), \\ &F(1,-1,2)+F(1,-1,0)\geqq 2F(1,-1,1), \\ &F(0,1,2)+F(0,-1,1)\geqq 3F(0,0,1); \end{aligned}\]
auf Grund dieser Ungleichungen sowie der weiteren, die daraus durch Permutation der Variabeln hervorgehen, scheiden von den genannten Systemen sofort eine Reihe als außerhalb des Körpers \(\mathfrak{K}\) gelegen aus. Es bleibt die Lage auf \(\mathfrak{F}\) nur noch für diejenigen Gitterpunkte fraglich, deren Koordinaten abgesehen von der Reihenfolge eines der Systeme
\[-1,-1,3;\ -1,-1,2;\ 0,-1,2;\ 1,1,1;\ 0,1,1\]
ergeben. Wenn aber einer dieser Gitterpunkte auf \(\mathfrak{F}\) liegt, so erlangt man nach 11. entweder durch die Systeme \(0,0,-1\); \(1,-1,0\); \(-1,-1,3\) oder \(1,0,0\); \(0,1,0\); \(-1,-1,2\) oder \(1,0,0\); \(-1,1,0\); \(0,-1,2\) oder \(-1,0,0\); \(0,-1,1\):\Sic{69} \(1,1,1\) oder \(1,-1,0\); \(1,0,-1\); \(0,1,1\) drei Gitterpunkte auf \(\mathfrak{F}\), die ein Gitteroktaeder zweiter Art bestimmen. Wir haben demnach jetzt anzunehmen, daß die Fläche \(\mathfrak{F}\) neben \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) und den Gegenpunkten keine weiteren Gitterpunkte aufweist.

Wir legen durch jeden der Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) eine Stützebene an \(\mathfrak{K}\); die Gleichungen dieser Ebenen seien:
\[\EqKey{or-eq-1019-22}\begin{aligned} L&\equiv X+\lambda_2Y+\lambda_3Z=1, \\ M&\equiv \mu_1X+Y+\mu_3Z=1, \\ N&\equiv \nu_1X+\nu_2Y+Z=1, \\ R&\equiv (\varrho_2-\varrho_1)X+\varrho_2Y-(1-\varrho_2)Z=1, \\ S&\equiv -(1-\sigma_3)X+(\sigma_3-\sigma_2)Y+\sigma_3Z=1, \\ T&\equiv \tau_1X-(1-\tau_1)Y+(\tau_1-\tau_3)Z=1. \end{aligned} \tag{22}\]
Ein jeder Ausdruck \(L\), \(M\), \(N\), \(R\), \(S\), \(T\) muß im ganzen Bereiche von \(\mathfrak{K}\) im Intervalle \(\geqq -1\) und \(\leqq 1\) liegen. Die Form \(L\) wird für jene sechs Gitterpunkte bez.
\[1,\lambda_2,\lambda_3,\lambda_2-\lambda_3,-1+\lambda_3,1-\lambda_2;\] \NFolio{MK19}{341}mithin sind \(\lambda_2\), \(\lambda_3\) beide \(\geqq 0\) und \(\leqq 1\). Die Form \(R\) wird für die sechs Punkte bez.
\[\varrho_2-\varrho_1,\varrho_2,-1+\varrho_2,1,-1+\varrho_1,-\varrho_1;\]
mithin sind \(\varrho_2\), \(\varrho_1\) beide \(\geqq 0\) und \(\leqq 1\). Das nämliche gilt von \(\mu_3\), \(\mu_1\); \(\nu_1\), \(\nu_2\); \(\sigma_3\), \(\sigma_2\); \(\tau_1\), \(\tau_3\).

Wir denken uns nun die \(X\), \(Y\), \(Z\)-Koordinaten in ihrer augenblicklichen Bedeutung festgehalten und variiren dagegen das Gitter \((\mathfrak{G})\) kontinuirlich, indem wir die Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) an die Stellen verlegen, deren \(X\), \(Y\), \(Z\)-Koordinaten
\[1+\varepsilon X_1,\varepsilon Y_1,\varepsilon Z_1;\ \varepsilon X_2,1+\varepsilon Y_2,\varepsilon Z_2;\ \varepsilon X_3,\varepsilon Y_3,1+\varepsilon Z_3\]
sind, unter \(\varepsilon\) einen positiven Parameter verstanden. Dabei sollen die Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) in den betreffenden Stützebenen oder auf deren dem Nullpunkte abgewandten Seiten bleiben, d. h. es sollen die Ungleichungen
\[L_1\geqq 0,\quad M_2\geqq 0,\quad N_3\geqq 0,\quad R_2-R_3\geqq 0,\quad -S_1+S_3\geqq 0,\quad T_1-T_2\geqq 0\]
gelten; wir bezeichnen hier die Werte der Formen \(L\), \(M\), \(\ldots\) \(T\) für das System \(X_i\), \(Y_i\), \(Z_i\) durch Anhängen des Index \(i\). Nach den vorausgeschickten Bemerkungen wird dabei jedenfalls kein Gitterpunkt ins Innere von \(\mathfrak{K}\) eintreten, so lange \(\varepsilon\) eine gewisse Grenze nicht übersteigt.

Der Wert der Determinante \(\Delta\) verändert sich bei dieser Variation von \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) aus \(\Delta(0)\) in
\[\Delta(\varepsilon)=\Delta(0)(1+\varepsilon(X_1+Y_2+Z_3)+\varepsilon^{2}(\ )+\varepsilon^{3}(\ )).\]

Wenn nun nicht \(X_1+Y_2+Z_3\geqq 0\) eine notwendige Folge der obigen sechs Ungleichungen ist, so würden wir \(\varepsilon\) als positive Größe weiter so klein wählen können, daß hierbei \(\Delta\) sich verringert. Für ein Minimum von \(\Delta\) ist danach notwendig, daß die linke Seite dieser letzten Ungleichung eine homogene lineare Kombination der linken Seiten jener früheren sechs Ungleichungen mit nicht negativen Koefficienten ist, d. h. \Sp{bei einem Minimum von \(\Delta\) müssen die drei Gleichungen}
\[\EqKey{or-eq-1022-23}\begin{aligned} X&=lL-sS+tT, \\ Y&=rR+mM-tT, \\ Z&=-rR+sS+nN \end{aligned} \tag{23}\]
\Sp{mit gewissen (und zwar durchweg nicht negativen) Faktoren \(l\), \(m\), \(n\), \(r\), \(s\), \(t\) zu erfüllen sein.}

\NFolio{MK19}{342}32. Wir betrachten jetzt die Umstände des Falles \Go{or-eq-983-II}{(II)} in 21.:

\Sp{Es sollen die Punkte}
\[\begin{array}{cccccc} \mathfrak{L}, & \mathfrak{M}, & \mathfrak{N}, & \mathfrak{R}, & \mathfrak{S}, & \mathfrak{T} \\ 1,0,0; & 0,1,0; & 0,0,1; & 0,1,1; & 1,0,1; & 1,1,0 \end{array}\]
\Sp{auf der Fläche \(\mathfrak{F}\) und der Punkt \(1,1,1\) außerhalb \(\mathfrak{K}\) liegen.}

Wir legen durch jeden der Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) eine Stützebene an \(\mathfrak{K}\); die Gleichungen dieser Ebenen seien:
\[\EqKey{or-eq-1025-24}\begin{aligned} L&\equiv X-\lambda_2Y-\lambda_3Z=1, \\ M&\equiv -\mu_1X+Y-\mu_3Z=1, \\ N&\equiv -\nu_1X-\nu_2Y+Z=1, \\ R&\equiv -\varrho_1X+\varrho_2Y+(1-\varrho_2)Z=1, \\ S&\equiv (1-\sigma_3)X-\sigma_2Y+\sigma_3Z=1, \\ T&\equiv \tau_1X+(1-\tau_1)Y-\tau_3Z=1. \end{aligned} \tag{24}\]
In \(\mathfrak{K}\) müssen die Ausdrücke \(L\), \(M\), \(N\), \(R\), \(S\), \(T\) durchweg \(\geqq -1\) und \(\leqq 1\) bleiben. Die Form \(L\) wird für jene sechs Gitterpunkte bez.
\[1,\ -\lambda_2,\ -\lambda_3,\ -\lambda_2-\lambda_3,\ 1-\lambda_3,\ 1-\lambda_2;\]
mithin ist \(0\leqq\lambda_2\leqq 1\), \(0\leqq\lambda_3\leqq 1\) und \(\lambda_2+\lambda_3\leqq 1\). Die Form \(R\) wird für die sechs Punkte bez.
\[-\varrho_1,\ \varrho_2,\ 1-\varrho_2,\ 1,\ -\varrho_1+1-\varrho_2,\ -\varrho_1+\varrho_2;\]
mithin ist \(0\leqq\varrho_2\leqq 1\) und entweder \(0\leqq\varrho_1\leqq 1\) oder \(0\leqq -\varrho_1\) und dabei zugleich \(-\varrho_1\leqq\varrho_2\) und \(-\varrho_1\leqq 1-\varrho_2\). Entsprechende Umstände gelten für \(\mu_3\), \(\mu_1\); \(\nu_1\), \(\nu_2\); \(\sigma_3\), \(\sigma_2\); \(\tau_1\), \(\tau_3\).

Wir variiren nun \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) derart, daß ihre neuen Orte in Bezug auf das alte \(X\), \(Y\), \(Z\)-Koordinatensystem werden:
\[1+\varepsilon X_1,\varepsilon Y_1,\varepsilon Z_1;\ \varepsilon X_2,1+\varepsilon Y_2,\varepsilon Z_2;\ \varepsilon X_3,\varepsilon Y_3,1+\varepsilon Z_3,\]
wobei \(\varepsilon\) ein Parameter sei. Dabei soll jeder der sechs Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) in der für ihn konstruirten Stützebene an \(\mathfrak{K}\) bleiben, d. h. es sollen die Gleichungen
\[L_1=0,\quad M_2=0,\quad N_3=0,\quad R_2+R_3=0,\quad S_1+S_3=0,\quad T_1+T_2=0\]
für die bezüglichen Systeme \(X_i\), \(Y_i\), \(Z_i\) gelten.

Falls nun auf der Fläche \(\mathfrak{F}\) außer \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) und den Gegenpunkten keine weiteren Gitterpunkte vorhanden sind, treten bei hinreichend kleinem Werte von \(|\varepsilon|\) während der hier vorzunehmenden \NFolio{MK19}{343}Variation des Gitters keine Gitterpunkte in \(\mathfrak{K}\) ein, und zeigt eine ähnliche Ueberlegung wie in 31., \Sp{daß für ein Minimum von \(\Delta\) das Bestehen der drei Gleichungen}
\[\EqKey{or-eq-1027-25}\begin{aligned} X&=lL+sS+tT, \\ Y&=rR+mM+tT, \\ Z&=rR+sS+nN \end{aligned} \tag{25}\]
\Sp{mit irgend welchen Faktoren \(l\), \(m\), \(n\), \(r\), \(s\), \(t\) erforderlich ist.}

Wofern jedoch noch weitere Gitterpunkte auf \(\mathfrak{F}\) vorhanden sind, so können wir, wie nun gezeigt werden soll, die Formen \(L\), \(M\), \(\ldots\) \(T\) jedenfalls immer derart \Sp{wählen}, daß während der fraglichen Variation bei hinreichend kleinem \(|\varepsilon|\) kein Gitterpunkt ins Innere von \(\mathfrak{K}\) eintritt, und finden wir dann wieder für ein Minimum von \(\Delta\) die Gleichungen \Go{or-eq-1027-25}{(25)} als notwendig.

In der Tat, wir berücksichtigen die Bemerkung in 15. und gebrauchen zudem die folgenden Ungleichungen sowie die entsprechenden Beziehungen bei Permutation der Variabeln:
\[\begin{gathered} F\left(\begin{matrix} 3 \\ -1 \end{matrix},\begin{matrix} 2 \\ -2 \end{matrix},\pm 4\right)+F(1,1,0)+F(0,1,0)\geqq 4F\left(\begin{matrix} 1 \\ 0 \end{matrix},\begin{matrix} 1 \\ 0 \end{matrix},\pm 1\right), \\ F\left(\begin{matrix} 2 \\ -1 \end{matrix},\begin{matrix} 2 \\ -1 \end{matrix},\pm 3\right)+F(1,1,0)\geqq 3F\left(\begin{matrix} 1 \\ 0 \end{matrix},\begin{matrix} 1 \\ 0 \end{matrix},\pm 1\right), \\ F(-a,-b,c)+aF(1,0,1)+bF(0,1,1)\geqq(a+b+c)F(0,0,1), \\ (-a,-b,c=-1,-2,3;\ -1,-2,2;\ -1,-1,2), \\ F(-2,2,3)+2F(-1,-1,0)+3F(-1,0,-1)\geqq 7F(-1,0,0), \\ F(1,2,3)+F(1,1,0)+F(1,0,0)\geqq 3F(1,1,1), \\ F(1,-1,3)+F(0,1,1)+F(-1,0,0)\geqq 4F(0,0,1), \\ F(1,2,2)+F(1,0,0)\geqq 2F(1,1,1), \\ F(-1,2,2)+\tfrac{1}{2}F(1,1,0)+\tfrac{1}{2}F(1,0,1)\geqq\tfrac{5}{2}F(0,1,1), \\ F(1,1,2)+F(1,1,0)\geqq 2F(1,1,1), \\ F(0,-1,2)+F(0,1,1)\geqq 3F(0,0,1). \end{gathered}\]
Danach können nur noch diejenigen Gitterpunkte als auf \(\mathfrak{F}\) gelegen in Frage kommen, deren Koordinaten, von der Reihenfolge abgesehen, eines der folgenden Systeme ergeben
\[-1,1,2;\ 0,1,2;\ -1,1,1;\ 0,-1,1.\]

Wenn \(F(-1,1,2)=1\) ist, so haben wir nach dem Ausdrucke von \(L\) in \Go{or-eq-1025-24}{(24)} notwendig \(L=X\), und wir können daher \(S=L\) \NFolio{MK19}{344}und \(T=L\) wählen; dann folgt oben \(X_1=0\), \(X_2=0\), \(X_3=0\). Der Körper \(\mathfrak{K}\) befindet sich ganz im Bereiche \(-1\leqq X\leqq 1\), und die in den begrenzenden Ebenen \(X=\pm 1\) gelegenen Gitterpunkte bleiben bei der vorzunehmenden Variation in diesen Ebenen. --- Gleichzeitig könnte in der Ebene \(X=0\) als ein weiterer Gitterpunkt auf \(\mathfrak{F}\) der Punkt \(0,1,2\) oder \(0,2,1\) oder \(0,-1,1\) auftreten; zu dem Ende müßte \(\varrho_2=1\) bez. \(\varrho_2=0\) bez. \(\nu_2=0\) sein, und könnten wir dann \(M=R\) bez. \(N=R\) bez. \(R=N\) wählen mit dem Erfolge, daß die anzuschließende Variation jenen Gitterpunkt nicht ins Innere von \(\mathfrak{K}\) führt.

Wenn \(F(-1,1,1)=1\) ist, so finden wir wieder \(L=X\) und treffen genau die nämlichen Bemerkungen wie soeben zu.

Wenn \(F(0,1,2)=1\) ist, so folgt mit Notwendigkeit \(N=-Y+Z\), und können wir \(S=N\) und \(T=-N\) wählen, um den Zweck, den wir im Auge haben, zu erreichen. --- Gleichzeitig könnte in der Ebene \(-Y+Z=0\) der Gitterpunkt \(-1,1,1\) auf \(\mathfrak{F}\) auftreten, in welchem Falle wir unter Vorwegnahme dieser Beziehung wie hier zuletzt verfahren.

Wenn \(F(0,-1,1)=1\) ist, so folgt \(\mu_3=0\), \(\nu_2=0\) und bildet der Schnitt von \(\mathfrak{K}\) mit der Ebene \(X=0\) das Viereck mit den Ecken \(0,\pm 1,\pm 1\); wir können dann \(R=N\) wählen, wobei mit \(0,0,1\) und \(0,1,1\) auch \(0,-1,1\) in der Ebene \(N=1\) verbleiben wird. --- Finden sich zwei Punkte wie \(1,-1,0\) und \(-1,0,1\) gleichzeitig auf \(\mathfrak{F}\), so folgt \(L=X\), und können wir wie vorhin im Falle \(F(-1,1,1)=1\) vorgehen.

33. Wir betrachten endlich den Fall III aus 21.: \Sp{Es sollen die sieben Gitterpunkte}
\[\begin{array}{ccccccc} \mathfrak{L}, & \mathfrak{M}, & \mathfrak{N}, & \mathfrak{R}, & \mathfrak{S}, & \mathfrak{T}, & \mathfrak{Q} \\ 1,0,0; & 0,1,0; & 0,0,1; & 0,1,1; & 1,0,1; & 1,1,0 & \text{ und } 1,1,1 \end{array}\]
\Sp{auf \(\mathfrak{F}\) liegen.}

Wir gebrauchen in Bezug auf die ersten 6 Punkte dieselben Bezeichnungen wie in 32., und ferner sei
\[\EqKey{or-eq-1035-26}Q\equiv\varkappa_1X+\varkappa_2Y+\varkappa_3Z=1\quad (\varkappa_1+\varkappa_2+\varkappa_3=1) \tag{26}\]
die Gleichung einer Stützebene an \(\mathfrak{K}\) durch den Punkt \(\mathfrak{Q}\). Der Ausdruck \(Q\) wird für jene 7 Gitterpunkte bez.
\[\varkappa_1,\ \varkappa_2,\ \varkappa_3,\ \varkappa_2+\varkappa_3,\ \varkappa_1+\varkappa_3,\ \varkappa_1+\varkappa_2,\ \varkappa_1+\varkappa_2+\varkappa_3=1,\]
sodaß \(\varkappa_1\), \(\varkappa_2\), \(\varkappa_3\) sämmtlich \(\geqq 0\) und \(\leqq 1\) sind. Ferner wird für den Punkt \(\mathfrak{Q}\) der Ausdruck \(R=1-\varrho_1\), sodaß jetzt notwendig \(0\leqq\varrho_1\leqq 1\) ist, und analog für \(\sigma_2\), \(\tau_3\).

\NFolio{MK19}{345}Wir variiren nun die Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) in
\[1+\varepsilon X_1,\varepsilon Y_1,\varepsilon Z_1;\ \varepsilon X_2,1+\varepsilon Y_2,\varepsilon Z_2;\ \varepsilon X_3,\varepsilon Y_3,1+\varepsilon Z_3,\]
und es sollen dabei \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{Q}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) in den bezüglichen Stützebenen an \(\mathfrak{K}\) verbleiben, also für die Systeme \(X_i\), \(Y_i\), \(Z_i\) die Relationen gelten
\[\EqKey{or-eq-1036-27}\begin{gathered} L_1=0,\quad M_2=0,\quad N_3=0,\quad Q_1+Q_2+Q_3=0, \\ R_2+R_3=0,\quad S_1+S_3=0,\quad T_1+T_2=0, \end{gathered} \tag{27}\]
Eine ähnliche Ueberlegung wie in 32. zeigt, wofern bei hinreichend kleinem Betrage von \(\varepsilon\) durch jene Variationen kein Gitterpunkt ins Innere von \(\mathfrak{K}\) eindringt, \Sp{daß für ein Minimum von \(\Delta\) das Bestehen der drei Gleichungen}
\[\EqKey{or-eq-1036-28}\begin{aligned} X&=lL+sS+tT+qQ, \\ Y&=rR+mM+tT+qQ, \\ Z&=rR+sS+nN+qQ \end{aligned} \tag{28}\]
\Sp{mit irgend welchen Konstanten \(l\), \(m\), \(n\), \(q\), \(r\), \(s\), \(t\) notwendig ist.} Die ausgesprochene Bedingung ist ohne Weiteres erfüllt, falls \(\mathfrak{F}\) überhaupt keine Gitterpunkte neben \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{Q}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) und den Gegenpunkten enthält, und anderenfalls kann ihr wenigstens immer durch geeignete Wahl der Ausdrücke \(L\), \(M\), \(N\), \(Q\), \(R\), \(S\), \(T\) genügt werden.

In der Tat, wie die in 32. entwickelten Ungleichungen dartun, könnten jetzt als Gitterpunkte auf \(\mathfrak{F}\) außer den bereits dort betrachteten Punkten noch die Punkte \(1,2,3\); \(1,2,2\); \(1,1,2\) und die daraus durch Permutation der Koordinaten entstehenden Systeme in Betracht kommen. Vermöge der Substitution
\[X^{*}=-X,\quad Y^{*}=Y-X,\quad Z^{*}=Z-X\]
nun gehen die Wertsysteme \(X\), \(Y\), \(Z\):
\[\begin{gathered} 1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ 1,0,1;\ 1,1,0;\ 1,1,1; \\ 1,2,3;\ 1,2,2;\ 1,1,2;\ -1,1,0;\ 0,-1,1 \end{gathered}\]
in die Wertsysteme \(X^{*}\), \(Y^{*}\), \(Z^{*}\):
\[\begin{gathered} -1,-1,-1;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ -1,-1,0;\ -1,0,-1;\ -1,0,0; \\ -1,1,2;\ -1,1,1;\ -1,0,1;\ 1,2,1;\ 0,-1,1 \end{gathered}\]
über, und es erledigt sich das Auftreten irgend eines der zuletzt genannten Gitterpunkte auf \(\mathfrak{F}\) wesentlich wie in 32. das Auftreten eines der Punkte \(-1,1,2\); \(-1,1,1\); \(-1,0,1\).

\NFolio{MK19}{346}Als einzige neue Möglichkeit kommt in Frage, daß zwei Punkte wie \(1,-1,0\) und \(1,1,2\) gleichzeitig sich auf \(\mathfrak{F}\) vorfinden. Dazu müssen wir \(\lambda_2=0\), \(\mu_1=0\), \(\nu_1+\nu_2=1\), \(\varkappa_3=0\) haben. Wir können jedenfalls eine Relation
\[l_0L+m_0M+n_0N=q_0Q\]
mit Koefficienten \(l_0\), \(m_0\), \(n_0\), \(q_0\), die nicht sämmtlich Null sind, herstellen. Da die Rollen der Paare \(\mathfrak{L}\), \(\mathfrak{M}\) und \(\mathfrak{N}\), \(\mathfrak{Q}'\) sowie der Elemente in jedem Paare hier vertauschbar sind, dürfen wir annehmen, es seien \(|l_0|\), \(|m_0|\), \(|n_0|\) sämmtlich \(\leqq|q_0|\). Durch Verwendung der Punkte \(1,1,1\) und \(0,0,-1\) erhalten wir aus der letzten Gleichung
\[l_0(1-\lambda_3)+m_0(1-\mu_3)=q_0,\quad l_0\lambda_3+m_0\mu_3=n_0.\]
Für \(\lambda_3=0\) würde \(L=X\) folgen, welchen Fall wir wie in 32. erledigen könnten. Wir denken uns daher \(\lambda_3>0\) und ebenso \(\mu_3>0\). Alsdann zeigen die zwei Gleichungen hier, daß \(l_0\), \(m_0\) und weiter \(n_0\) dasselbe Vorzeichen wie \(q_0\) haben, und wir richten \(l_0+m_0=n_0+q_0=1\) ein. Nun können wir
\[T=l_0L+m_0M=-n_0N+q_0Q \tag{29}\]
wählen. Dabei wird in der Tat \(T=1\) eine Stützebene an \(\mathfrak{K}\) durch den Punkt \(\mathfrak{T}\), und bei der in Rede stehenden Variation folgt durch die Gleichungen \Go{or-eq-1036-27}{(27)}:
\[l_0L_2+m_0M_1=0,\quad -n_0(N_1+N_2+N_3)-q_0Q_3=0,\]
sodaß einerseits nicht \(L_2\) und \(M_1\), andererseits nicht \(N_1+N_2+N_3\) und \(Q_3\) zwei von Null verschiedene Werte mit gleichem Vorzeichen sein können. Nun wird für den Punkt \(1,-1,0\) bei jener Variation: \(L=1-\varepsilon L_2\), \(-M=1-\varepsilon M_1\), sodaß wenigstens eine dieser zwei Größen \(\geqq 1\) bleibt, und für den variirten Punkt \(1,1,2\) wird \(N=1+\varepsilon(N_1+N_2+N_3)\), \(Q=1+\varepsilon Q_3\), sodaß wenigstens eine dieser zwei Größen \(\geqq 1\) bleibt.

\Head{\SecKey{16-s9}\HeadMark{16-h1039}{§ 9. Dichteste Lagerung von Tetraedern}§ 9. Dichteste Lagerung von Tetraedern.}
34. Wir wenden jetzt unsere Ergebnisse speciell auf die dichteste Lagerung von \Sp{Tetraedern} oder von \Sp{Oktaedern} an. Es sei
\[\varphi=-\xi+\eta+\zeta,\quad \chi=\xi-\eta+\zeta,\quad \psi=\xi+\eta-\zeta,\quad \omega=-\xi-\eta-\zeta,\]
so gilt
\NFolio{MK19}{347}\[\EqKey{or-eq-1040-30}\varphi+\chi+\psi+\omega=0. \tag{30}\]
und definiren die Ungleichungen
\[\varphi\leqq\tfrac{1}{4},\quad \chi\leqq\tfrac{1}{4},\quad \psi\leqq\tfrac{1}{4},\quad \omega\leqq\tfrac{1}{4}\]
den Bereich eines Tetraeders; in diesem Bereiche sind andererseits \(\varphi\), \(\chi\), \(\psi\), \(\omega\) stets \(\geqq -\frac{3}{4}\). Dieses Tetraeder nehmen wir jetzt für den Grundkörper \(K\), sein Volumen ist \(J=\frac{1}{24}\). Der zugehörige Körper \(\frac{1}{2}(K+K')\) mit Mittelpunkt, der in Bezug auf genau dieselben Gitter \((\mathfrak{G})\) wie \(K\) solche Anordnungen gestattet, wobei die Körper um die verschiedenen Gitterpunkte gesondert liegen, ist dann das Oktaeder
\[-\tfrac{1}{2}\leqq\varphi\leqq\tfrac{1}{2},\quad -\tfrac{1}{2}\leqq\chi\leqq\tfrac{1}{2},\quad -\tfrac{1}{2}\leqq\psi\leqq\tfrac{1}{2},\quad -\tfrac{1}{2}\leqq\omega\leqq\tfrac{1}{2};\]
diese acht Ungleichungen können in die eine Bedingung
\[|\xi|+|\eta|+|\zeta|\leqq\tfrac{1}{2}\]
zusammengefaßt werden. Das Volumen dieses Oktaeders \(\frac{1}{2}(K+K')\) ist \(\frac{1}{6}\). Wir substituiren nun
\[\xi=\alpha_1X+\alpha_2Y+\alpha_3Z,\quad \eta=\beta_1X+\beta_2Y+\beta_3Z,\quad \zeta=\gamma_1X+\gamma_2Y+\gamma_3Z,\]
wobei die Determinante der drei linearen Ausdrücke \(\neq 0\) sei, und wir fragen nach dem Minimum für den absoluten Betrag \(\Delta\) dieser Determinante, während vom ganzen Zahlengitter in \(X\), \(Y\), \(Z\) bloß der Nullpunkt ins Innere des Oktaeders \(\mathfrak{K}=K+K'\) fällt.

Wir bringen nach einander die verschiedenen Regeln des \Go{or-16-s8}{§ 8} zur Anwendung. Von dem einen in 33. am Schlusse berührten Ausnahmefalle abgesehen, der, wie sich zeigen wird, hier nicht in Betracht kommt, können wir die jedesmal einzuführenden 6 oder 7 Stützebenen an \(\mathfrak{K}\) immer als Seitenflächen dieses Oktaeders gewählt voraussetzen, wir können also annehmen, daß jede einzelne der Formen \(L\), \(M\), \(N\), \(\ldots\) mit einem von den Ausdrücken \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\) übereinstimmt.

35. Wir wollen vorweg einen speciellen Fall behandeln, wie er in 32. zur Sprache kam. Es mögen die Umstände des Falles \Go{or-eq-983-II}{(II)} dort gelten, und dabei sei \(\omega=Z\). Der Schnitt von \(\mathfrak{K}\) mit der Ebene \(Z=0\) ist alsdann ein Sechseck mit \(O\) als Mittelpunkt, bei dem die Diagonalen den Seiten parallel sind. Auf diesem Sechsecke liegen die Gitterpunkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{T}\) (\(1,0,0\); \(0,1,0\); \(1,1,0\)). Wir können annehmen, daß die Ausdrücke \(L\), \(M\), \(T\), in irgend einer Reihenfolge genommen, mit \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\) übereinstimmen, denn wenn zwei jener Punkte in einer und derselben Seite des Sechsecks liegen \NFolio{MK19}{348}sollten, so müßten die drei Punkte sämmtlich Ecken des Sechsecks werden.

Die Gleichung \Go{or-eq-1040-30}{(30)} ergiebt nun mit Rücksicht auf die Ausdrücke \Go{or-eq-1025-24}{(24)}: \(\mu_1 = 1-\tau_1\), \(\lambda_2 = \tau_1\), und die Gleichungen \Go{or-eq-1027-25}{(25)} führen dann zu \(\tau_1 = \frac{1}{2}\), sodaß die 3 Gitterpunkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{T}\) mit ihren Gegenpunkten die Mitten der Seiten des Sechsecks bilden. Durch kontinuirliche Variation von \(\mathfrak{N}(0, 0, 1)\) auf der Seitenfläche \(Z = 1\), wobei \(\Delta\) sich nicht ändert, können wir insbesondere folgende Ausdrücke erzielen:
\[\begin{gathered} L = X-\frac{1}{2}Y-\frac{1}{2}Z, M = -\frac{1}{2}X+Y-\frac{1}{2}Z, T = \frac{1}{2}X+\frac{1}{2}Y, \\ N = R = S = Z; \end{gathered}\]
dabei liegen in der Seitenfläche \(Z = 1\) von \(\mathfrak{K}\) die fünf Gitterpunkte
\[-1, -1, 1; 0, 0, 1; 1, 1, 1; 1, 0, 1; 0, 1, 1.\]
Variiren wir nun \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) in
\[1+\varepsilon, \varepsilon, \varepsilon; -\varepsilon, 1-\varepsilon, -\varepsilon; -\varepsilon, -2\varepsilon, 1,\]
während \(\varepsilon\) \Sp{positiv} sei, so tritt bei hinreichend kleinem \(\varepsilon\) kein Gitterpunkt ins Innere von \(\mathfrak{K}\) ein und \(\Delta\) geht in \(\Delta(1-\varepsilon^2)\) über Also liegt hier kein Minimum von \(\Delta\) vor.

36. Nach Beseitigung dieses speciellen Falles gehen wir zuerst auf die Umstände des Falles \Go{or-eq-984-I}{(I)} gemäß 31. ein, wobei die Punkte \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\); \(0, 1, -1\); \(-1, 0, 1\); \(1, -1, 0\) auf \(\mathfrak{F}\) und \(-1, 1, 1\); \(1, -1, 1\); \(1, 1, -1\) außerhalb \(\mathfrak{K}\) liegen sollen.

Da für die 6 Ausdrücke \(L\), \(M\), \(N\), \(R\), \(S\), \(T\) in \Go{or-eq-1019-22}{(22)} nur die vier Paare \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\) in Betracht kommen, so müssen unter diesen Ausdrücken entweder irgend drei oder zweimal je zwei anzugeben sein, die bis auf den Faktor \(\pm 1\) übereinstimmen.

Nach den Bedingungen für die Koefficienten in \Go{or-eq-1019-22}{(22)} kann nicht \(L = -M\) sein. --- Die Annahme \(L = R\) führt zu \(L = X+Y\). Der Schnitt von \(\mathfrak{K}\) mit der Ebene \(X+Y = 0\) ist dann ein Sechseck mit nur zwei Paaren von Gitterpunkten auf dem Rande, durch \(\mathfrak{N}\) und \(\mathfrak{T}\) repräsentirt, und wir können, sei es durch alleinige Variation von \(\mathfrak{N}\) oder von \(\mathfrak{T}\), den Wert von \(\Delta\) verringern.

Stellen wir uns die Figur des Tetraeders aus den Vektoren \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\); \(0, 1, -1\); \(-1, 0, 1\); \(1, -1, 0\) vor (Fig. 3 links in 19.) und beachten, wie darin die Rollen der einzelnen Vektoren vertauscht werden können, so leuchtet ein, daß wir nach den letzten Bemerkungen jetzt überhaupt die Gleichheit für irgend zwei der Ausdrücke \(\pm L\), \(\ldots\) \(\pm T\) ausschließen können, falls die zugehörigen \NFolio{MK19}{349}Systeme \(\mathfrak{L}\), \(\mathfrak{L}'\), \(\ldots\) \(\mathfrak{T}\), \(\mathfrak{T}'\) zwei solchen Vektoren in jenem Tetraeder entsprechen, die entweder sich in einer Ecke mit ihren Richtungen aneinanderschließen oder auf gegenüberliegenden Kanten Platz finden. Danach brauchen wir nur noch die folgenden Annahmen zu diskutiren:

1) \(L = M = N\). --- Daraus folgt \(L = X+Y+Z\). Es sei dieser Ausdruck etwa \(= \omega\), so ergeben sich ganz entsprechende Umstände wie in dem Falle \(\omega = Z\), der in 35. vorweggenommen wurde, und ist \(\Delta\) hier nicht ein Minimum.

2) \(L = M\), \(R = -S\). --- Hierbei folgt
\[L = X+Y+\lambda_3 Z, R = \varrho_2(X+Y)-(1-\varrho_2)Z.\]
Aus der dritten Gleichung in \Go{or-eq-1022-23}{(23)}:
\[Z = -rR+sS+nN\]
geht dann entweder \(R = -Z\) hervor, welcher Fall sich ähnlich wie in 35. erledigt, oder \(N\equiv 0 \Mod{X+Y, Z}\). In letzterem Falle wäre die Determinante von \(L\), \(R\), \(N\) Null, während wir uns diese Formen hier als drei verschiedene Ausdrücke \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\) denken müssen, um nicht auf schon erledigte Fälle zurückzukommen.

3) \(L = N\), \(R = -S\). --- Hier wird
\[N = X+\nu_2 Y+Z, R = \varrho_2(X+Y)-(1-\varrho_2)Z,\]
und die soeben erwähnte Gleichung für \(Z\) erfordert entweder \(N = X+Y+Z\), oder \(R = -Z\), welche Fälle schon Erledigung fanden.

37. Wir betrachten zweitens die Umstände des Falles \Go{or-eq-983-II}{(II)} gemäß 32., wobei die Punkte \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\); \(0, 1, 1\); \(1, 0, 1\); \(1, 1, 0\) auf \(\mathfrak{F}\) und \(1, 1, 1\) außerhalb \(\mathfrak{K}\) liegen sollen.

Nach den Bedingungen für die Koefficienten in den Ausdrücken \Go{or-eq-1025-24}{(24)} kann nicht \(L = M\) sein. --- Die Annahme \(L = -M\) führt zu \(L = X-Y\) und ist hier wesentlich wie der in 35. vorausgeschickte Specialfall zu erledigen. --- Ferner kann nicht \(L = R\), nicht \(L = -S\) und nicht \(L = -T\) sein. --- Die Annahme \(R = -S\) führt auf \(R = -X+Y\).

Mit Rücksicht auf die Vertauschbarkeit der Rollen der drei Paare \(L\), \(R\); \(M\), \(S\); \(N\), \(T\) bleiben hiernach nur die folgenden verschiedenen Fälle zu diskutiren, wobei wir bei der Behandlung jedes einzelnen Falles annehmen, daß die Umstände der vorhergegangenen Fälle ausgeschlossen sind:

\NFolio{MK19}{350}1) \(R = S = N\). --- Hier folgt \(N = Z\) und wäre dieses der Fall aus 35.

2) \(R = S = T\). --- Wir haben danach \(R = \frac{1}{2}(X+Y+Z)\). Die Relationen \Go{or-eq-1027-25}{(25)} führen zu \(\lambda_2 = \lambda_3\), \(\mu_1 = \mu_3\), \(\nu_1 = \nu_2\). Gemäß \Go{or-eq-1040-30}{(30)} muß dann \(\pm L\pm M\pm N = R\) sein, und diese Bedingung zieht notwendig die Ausdrücke
\[L = X-\frac{1}{4}Y-\frac{1}{4}Z, M = -\frac{1}{4}X+Y-\frac{1}{4}Z, N = -\frac{1}{4}X-\frac{1}{4}Y+Z\]
nach sich. Variiren wir dann die Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) in
\[1, \varepsilon, -\varepsilon; \varepsilon, 1, -\varepsilon; 0, 0, 1,\]
so tritt bei hinreichend kleinem Betrage von \(\varepsilon\) kein Gitterpunkt ins Innere von \(\mathfrak{K}\) ein, und \(\Delta\) geht in \(\Delta(1-\varepsilon^2)\) über; also ist hier kein Minimum von \(\Delta\) vorhanden.

3) \(R = -L\), \(S = -M\). --- Wir erhalten
\[L = X-\lambda_2 Y-(1-\lambda_2)Z, M = -\mu_1 X+Y-(1-\mu_1)Z.\]
Für den Punkt \(1, 1, 1\) ist \(L = 0\), \(M = 0\) und muß für ihn daher \(N\neq 0\) sein, da wir in \(L\), \(M\), \(N\) drei der Ausdrücke \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\) haben; mithin folgt \(\nu_1+\nu_2<1\) und fällt daher \(N\) auch von \(-T\) verschieden aus. Wir müssen nun \(\pm L\pm M\pm N = T\) haben. Da \(1, 1, 1\) nicht im Inneren von \(\mathfrak{K}\) liegt, folgt daraus notwendig \(\nu_1 = 0\), \(\nu_2 = 0\), also \(N = Z\).

4) \(R = -L\), \(S = N\). --- Hier folgt
\[-R = X-\lambda_2 Y-(1-\lambda_2)Z, N = -\nu_2 Y+Z,\]
und die dritte Gleichung in \Go{or-eq-1027-25}{(25)}:
\[Z = rR+sS+nN\]
erfordert \(N = Z\).

5) \(R = M\), \(S = L\). --- Wir haben dann
\[M = -\mu_1 X+Y, L = X-\lambda_2 Y,\]
und aus der ersten Gleichung in \Go{or-eq-1027-25}{(25)}: \(X = lL+sS+tT\) würde \(L = X\) oder \(T = \tau_1 X+(1-\tau_1)Y\) folgen. In letzterem Falle aber wäre die Determinante von \(L\), \(M\), \(T\) Null, während diese Formen hier drei der Ausdrücke \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\) darstellen sollen.

6) \(R = M\), \(S = N\). --- Hier wäre
\[R = -\mu_1 X+Y, N = -\nu_2 Y+Z,\] \NFolio{MK19}{351}und die im Falle 4) genannte Gleichung für \(Z\) würde \(N = Z\) oder \(R = Y\) erfordern.

7) \(R = S\), \(T = N\). --- Wir erhalten hiernach
\[N = -\nu_1 X-(1-\nu_1)Y+Z, R = \varrho_2(X+Y)+(1-\varrho_2)Z, \varrho_2\leqq\frac{1}{2}\]
und aus der Relation für \(Z\) folgt dann \(R = Z\) oder aber \(N = -\frac{1}{2}X-\frac{1}{2}Y+Z\). In letzterem Falle führen die Gleichungen \Go{or-eq-1027-25}{(25)} und die Beziehung \(\pm L\pm M\pm N = R\) weiter zu den Ausdrücken
\[\begin{gathered} L = X-\frac{1}{4}Y-\frac{1}{8}Z, M = -\frac{1}{4}X+Y-\frac{1}{8}Z, \\ R = S = \frac{1}{4}X+\frac{1}{4}Y+\frac{3}{4}Z. \end{gathered}\]
Variiren wir nun die Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) in
\[1-\frac{1}{2}\varepsilon, -\frac{3}{2}\varepsilon, -\varepsilon; -\frac{3}{2}\varepsilon, 1-\frac{1}{2}\varepsilon, -\varepsilon; \varepsilon, \varepsilon, 1+\varepsilon,\]
so tritt bei hinreichend kleinem Betrage von \(\varepsilon\) kein Gitterpunkt ins Innere von \(\mathfrak{K}\) ein, und \(\Delta\) geht in \(\Delta(1-\varepsilon^2)\) über. Also ist hier \(\Delta\) nicht ein Minimum.

8) \(R = S\), \(T = L\). --- Hier wird
\[S = \varrho_2(X+Y)+(1-\varrho_2)Z, L = X-\lambda_3 Z,\]
und aus \(X = lL+sS+tT\) folgt notwendig \(L = X\) oder \(S = Z\).

Auf diese Weise hat auch die Betrachtung des Falles \Go{or-eq-983-II}{(II)} zu keinem Falle eines Minimums von \(\Delta\) geführt.

38. Wir betrachten endlich die Umstände des Falles (III) gemäß 33, wobei auf \(\mathfrak{F}\) die sieben Punkte \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\); \(0, 1, 1\); \(1, 0, 1\); \(1, 1, 0\); \(1, 1, 1\) liegen sollen.

Die Annahme \(R = S\) würde jetzt, da hier \(\varrho_1\) und \(\sigma_2\geqq 0\) sind, \(R = Z\) zur Folge haben. --- Beachten wir noch, daß die Rollen der vier Punkte \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{Q}'\) durchaus vertauschbar sind, so können wir uns auf die Diskussion folgender Annahmen beschränken und dabei ferner \(L\), \(M\), \(N\), \(-Q\) als mit \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\) identisch voraussetzen:

1) \(L = -R\), \(M = -S\), \(N = -T\). --- Hier würde für den Punkt \(1, 1, 1\) sich \(L = 0\) herausstellen und ebenso \(M = 0\), \(N = 0\), was unmöglich ist.

2) \(L = S\), \(M = R\), \(N = -T\). --- Hier hätten wir
\[L = X-\lambda_2 Y, M = -\mu_1 X+Y, N = -\nu_1 X-(1-\nu_1)Y+Z\]
und aus \(\pm L\pm M\pm N = Q\) und nach \Go{or-eq-1035-26}{(26)} folgt notwendig \(Q = Z\).

\NFolio{MK19}{352}3) \(L = S\), \(M = T\), \(N = R\). --- In diesem Falle erhalten wir zunächst
\[L = X-\lambda_2 Y, M = Y-\mu_3 Z, N = -\nu_1 X+Z.\]
Würde \(0, 1\Sic{70}, -1\) auf \(\mathfrak{F}\) liegen, so müßte \(N = Z\) sein; der am Schlusse von 33. behandelte Ausnahmefall kommt danach hier nicht in Frage.

Aus \(\pm L\pm M\pm N = Q\) folgt \((1-\nu_1)+(1-\lambda_2)+(1-\mu_3) = 1\). Die Relationen \Go{or-eq-1036-28}{(28)} in 33. ergeben sodann \(\lambda_2 = \mu_3 = \nu_1\). Mithin kommen wir hier wesentlich zu folgenden Ausdrücken für die Formen \(\varphi\), \(\chi\), \(\psi\), \(\omega\):
\[\EqKey{or-eq-1068-31}\begin{gathered} \varphi = X-\frac{2}{3}Y, \chi = Y-\frac{2}{3}Z, \psi = -\frac{2}{3}X+Z, \\ \omega = -\frac{1}{3}X-\frac{1}{3}Y-\frac{1}{3}Z. \end{gathered}\tag{31}\]
Bei diesen Ausdrücken wird \(\Delta = \frac{1}{4}\left(1-\frac{8}{27}\right) = \frac{19}{108}\). Daß in diesem einzig übrig gebliebenen Falle \(\Delta\) in der Tat ein Minimum sein muß, versteht sich von selbst und kann leicht verificirt werden.

39. Beachten wir noch, daß in den Ausdrücken \Go{or-eq-1068-31}{(31)} für \(\varphi\), \(\chi\), \(\psi\), \(\omega\) die eine Form \(\omega\) und für die anderen die cyklische Folge \(\varphi\), \(\chi\), \(\psi\) bevorzugt erscheint, so können wir endlich das Resultat aussprechen:

\Sp{Gegebene Tetraeder (Oktaeder) in unendlicher Anzahl, die sämmtlich mit einem unter ihnen, dem Tetraeder}
\[-\xi+\eta+\zeta\leqq\frac{1}{4}, \xi-\eta+\zeta\leqq\frac{1}{4}, \xi+\eta-\zeta\leqq\frac{1}{4}, -\xi-\eta-\zeta\leqq\frac{1}{4}\]
\Sp{(dem Oktaeder}
\[|\xi|+|\eta|+|\zeta|\leqq\frac{1}{2})\]
\Sp{kongruent und parallel orientirt sind, können sich auf acht Arten in dichtester gitterförmiger Lagerung befinden. Diese Lagerungen werden erhalten, indem \(\pm\xi\), \(\pm\eta\), \(\pm\zeta\) oder \(\pm\xi\), \(\pm\zeta\), \(\pm\eta\) irgendwie mit solchen Vorzeichen, deren Produkt \(+1\) ist, gleich}
\[-\frac{2}{6}X+\frac{3}{6}Y+\frac{1}{6}Z, \frac{1}{6}X-\frac{2}{6}Y+\frac{3}{6}Z, \frac{3}{6}X+\frac{1}{6}Y-\frac{2}{6}Z\]
\Sp{gesetzt werden und das Zahlengitter in \(X\), \(Y\), \(Z\) als Ort für die Schwerpunkte der Körper genommen wird. Der von den Tetraedern (Oktaedern) erfüllte Raum verhält sich dabei zu dem von ihnen freigelassenen} \NFolio{MK19}{353}\Sp{Raume bez. zu dem ganzen unendlichen Raume wie}
\[\frac{1}{24}\left(\frac{1}{6}\right):\frac{29}{216}\left(\frac{1}{108}\right):\frac{19}{108}.\]

Die Fig. 6 zeigt für den durch die Ausdrücke \Go{or-eq-1068-31}{(31)} charakterisirten Fall der dichtesten Lagerung von Tetraedern oder Oktaedern die Lage der Gitterpunkte in dem halben, durch die Flächen \(\varphi = 1\), \(\chi = 1\), \(\psi = 1\), \(\omega = -1\) gebildeten Netze des Oktaeders \(\mathfrak{K}\).

\Figs{\OneFig{MK19_353.6}{6}}
40. Wir geben diesem Satze ferner die folgende rein arithmetische Einkleidung:

\Sp{Sind \(\xi\), \(\eta\), \(\zeta\) drei lineare Formen in den Variabeln \(x\), \(y\), \(z\) mit beliebigen reellen Koefficienten und einer von Null verschiedenen Determinante, deren Betrag \(\Delta\) ist, so kann man stets für \(x\), \(y\), \(z\) solche ganzzahlige Werte, die nicht sämmtlich Null sind, finden, daß}
\[|\xi|+|\eta|+|\zeta|,\]
\Sp{also der Betrag jedes der vier Ausdrücke}
\[-\xi+\eta+\zeta, \xi-\eta+\zeta, \xi+\eta-\zeta, -\xi-\eta-\zeta\]
\Sp{dabei \(\leqq\sqrt[3]{\frac{108}{19}\Delta}\) ausfällt.}

An Stelle des Zeichens \(\leqq\) hier genügt das Zeichen \(<\), falls \(\xi\), \(\eta\), \(\zeta\) nicht gerade so beschaffen sind, daß \(\pm\xi\), \(\pm\eta\), \(\pm\zeta\), mit irgend welchen Vorzeichen und in irgend welcher Reihenfolge, durch eine lineare ganzzahlige Substitution mit einer Determinante \(\pm 1\) in die Ausdrücke
\[-\frac{2}{6}X+\frac{3}{6}Y+\frac{1}{6}Z, \frac{1}{6}X-\frac{2}{6}Y+\frac{3}{6}Z, \frac{3}{6}X+\frac{1}{6}Y-\frac{2}{6}Z\]
transformirt werden können.

41. Es seien \(\xi\), \(\eta\), \(\zeta\) wiederum drei lineare Formen in \(x\), \(y\), \(z\) mit beliebigen reellen Koefficienten und einer von Null verschiedenen Determinante, deren Betrag \(\Delta\) ist. Setzen wir
\[\omega_1 = \xi+\zeta, \omega_2 = -\xi+\zeta, \omega_3 = \eta-\zeta, \omega_4 = -\eta-\zeta,\] \NFolio{MK19}{354}so entsteht
\[\omega_1+\omega_2+\omega_3+\omega_4 = 0.\]
Eine Anwendung des Satzes aus 40. auf diese vier Ausdrücke \(\omega_1\), \(\omega_2\), \(\omega_3\), \(\omega_4\) ergiebt, daß es stets möglich ist, für \(x\), \(y\), \(z\) ganzzahlige, von \(0, 0, 0\) verschiedene Werte zu finden, wofür
\[|\xi|+|\zeta|, |\eta|+|\zeta|\]
beide \(\leqq\sqrt[3]{\frac{54}{19}\Delta}\) ausfallen.

Mit Hülfe der Ungleichungen
\[\frac{|\xi^2\zeta|}{4}\leqq\left(\frac{2\left|\frac{\xi}{2}\right|+|\zeta|}{3}\right)^3, \frac{|\eta^2\zeta|}{4}\leqq\left(\frac{2\left|\frac{\eta}{2}\right|+|\zeta|}{3}\right)^3\]
folgt daraus weiter
\[|\xi^2\zeta|\leqq\frac{8}{19}\Delta, |\eta^2\zeta|\leqq\frac{8}{19}\Delta.\]

Wir bemerken noch, daß in dem Grenzfalle, für den allein in dem letzten Satze das Zeichen \(=\) nötig war, das betreffende System \(x\), \(y\), \(z\) hier immer derart ausgesucht werden kann, daß dafür weder \(\xi = \pm 2\zeta\) noch \(\eta = \pm 2\zeta\) gilt, und wird dadurch in diesen weiteren Ungleichungen das Zeichen \(=\) entbehrlich.

Wenden wir das Ergebniß insbesondere auf die Ausdrücke
\[\xi = x-az, \eta = y-bz, \zeta = \frac{z}{t}\]
an, wobei \(a\), \(b\) zwei beliebige reelle Größen sind und \(t\) ein positiver Parameter \(\left(>\frac{54}{19}\right)\) sei, so kommen wir zu dem Satze:

\Sp{Sind \(a\), \(b\) irgend zwei reelle Größen, so kann man stets solche ganze Zahlen \(x\), \(y\), \(z\) finden, daß \(z>0\), \(|x-az|\), \(|y-bz|\) beliebig klein und dabei}
\[\left|\frac{x}{z}-a\right|<\sqrt{\frac{8}{19}}\cdot\frac{1}{z^{\frac{3}{2}}}, \left|\frac{y}{z}-b\right|<\sqrt{\frac{8}{19}}\cdot\frac{1}{z^{\frac{3}{2}}}\]
\Sp{sind.}

Die Konstante \(\sqrt{\frac{8}{19}}\) ist \(= 0,648\ldots\)

\NFolio{MK19}{355}\Head{\SecKey{16-s10}\HeadMark{16-h1082}{§ 10. Bemerkung zu einem Aufsatze von Lord Kelvin}§ 10. Bemerkung zu einem Aufsatze von Lord Kelvin.}
42. In den Baltimore lectures, appendix H, S. 618 u. flgde behandelt \Sp{Lord Kelvin} die dichtesten gitterförmigen Lagerungen von kongruenten und parallel orientirten konvexen Körpern und geht dabei von der Annahme aus, \Sp{daß in einer dichtesten Lagerung vier sich gegenseitig berührende Körper auftreten.} Dieser Umstand ereignet sich in der Tat im Falle \Go{or-eq-984-I}{(I)} (vgl. 21., also z. B. für Kugeln) bei den Körpern, die sich um die vier Punkte \(0, 0, 0\); \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\) lagern; im Falle (III) (also z. B. für Oktaeder) bei den Körpern um die vier Punkte \(0, 0, 0\); \(1, 0, 0\); \(1, 1, 0\); \(1, 1, 1\). Die Annahme ist aber nicht zutreffend m\Sic{71} Falle \Go{or-eq-983-II}{(II)}.

Dieser Fall \Go{or-eq-983-II}{(II)} tritt z. B. ein, wenn das von den 12 Ebenen
\[\begin{aligned} X-\delta Y-\delta Z &= \pm\frac{1}{2}, \\ -\delta X+Y-\delta Z &= \pm\frac{1}{2}, \\ -\delta X-\delta Y+Z &= \pm\frac{1}{2}, \\ \varepsilon X+\frac{1}{2}Y+\frac{1}{2}Z &= \pm\frac{1}{2}, \\ \frac{1}{2}X+\varepsilon Y+\frac{1}{2}Z &= \pm\frac{1}{2}, \\ \frac{1}{2}X+\frac{1}{2}Y+\varepsilon Z &= \pm\frac{1}{2} \end{aligned}\]
begrenzte Polyeder, wobei \(0<\delta<\frac{1}{2}\) und \(0<\varepsilon<\frac{1}{2}\) sei, den Grundkörper abgiebt; bei hinreichend kleinen Werten von \(\delta\) und von \(\varepsilon\) ist leicht zu sehen, daß dieses Polyeder durch die Parallelverschiebungen vom Nullpunkte nach allen Punkten mit ganzzahligen Koordinaten \(X\), \(Y\), \(Z\) ein System von Körpern in dichtester gitterförmiger Lagerung erzeugt.

\selectlanguage{german}\frenchspacing
\UnitStart{17}{No. 17}{17. Zur Geometrie der Zahlen (1905)}
\Source{\emph{Verh.\ dritten Internat.\ Math.-Kongr.\ Heidelberg} 1904 (1905), pp.~164--173. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~32--34 and 451--452.}
\PaperTitle{\NFolio{MK20}{164}Zur Geometrie der Zahlen.}
\Center{(Mit Projektionsbildern auf einer Doppeltafel.)}
\Center{Von}
\Center{H. \Name{Minkowski} aus Göttingen.}
Im folgenden möchte ich versuchen, in kurzen Zügen einen Bericht über ein eigenartiges, zahlreicher Anwendungen fähiges Kapitel der Zahlentheorie zu geben, ein Kapitel, von dem \Sp{Charles Hermite} einmal als der „introduction des variables continues dans la théorie des nombres“ gesprochen hat. Einige hervorstechende Probleme darin betreffen die Abschätzung der kleinsten Beträge kontinuierlich veränderlicher Ausdrücke für ganzzahlige Werte der Variabeln.

Die in dieses Gebiet fallenden Tatsachen sind zumeist einer geometrischen Darstellung fähig, und dieser Umstand ist für die in letzter Zeit hier erzielten Fortschritte derart maßgebend gewesen, daß ich geradezu das ganze Gebiet als die \Sp{Geometrie der Zahlen} bezeichnet habe.

(Fig. 1.) Die erste Figur illustriert für die Ebene dasjenige Theorem, welches mit Recht als das \Sp{Fundamentaltheorem} der Geometrie der Zahlen bezeichnet werden kann, weil es fast in jede Untersuchung auf diesem Gebiete hineinspielt.

\PlateHead{1}{Zahlengitter und konvexe Kurven.}{Rekonstruktion}
\Figs{\OneFig{MK20_plate.1}{}}
\begin{gather*}
f(x, y)\colon\\
\EqKey{or-eq-900001-1}f(x, y)>0,\quad x, y\neq 0, 0;\quad f(0, 0)=0,\tag{1}\\
\EqKey{or-eq-900001-2}f(tx, ty)=tf(x, y),\quad t>0,\tag{2}\\
\EqKey{or-eq-900001-3}f(-x, -y)=f(x, y),\tag{3}\\
\EqKey{or-eq-900001-4}f(x_1, y_1)+f(x_2, y_2)\geqq f(x_1+x_2, y_1+y_2),\tag{4}\\
f(x, y)\leqq 1,\quad \iint dx\,dy=J;\tag{5}\\
f(x, y)\leqq\frac{2}{\sqrt{J}}.\tag{6}
\end{gather*}

In der Ebene denken wir uns irgendwelche Parallelkoordinaten \(x\), \(y\) eingeführt, wobei noch für jede Achse der Einheitsmaßstab beliebig gewählt sein kann. Die Punkte mit ganzzahligen Koordinaten \(x\), \(y\) bilden das \Sp{Zahlengitter} in \(x\), \(y\). Dieses Gitter kann auf mannigfaltige Weise durch ein Gerüst von kongruenten homothetischen Parallelogrammen gestützt werden, welche die Ebene lückenlos überdecken und als deren Ecken die Punkte des Gitters erscheinen. Bei einer vollständigen und einfachen Überdeckung der Ebene kommt danach sozusagen auf jeden Gitterpunkt ein homologes Gebiet von einem Flächeninhalt \(\int\int dx\,dy = 1\).

Nun denken wir uns irgend eine geschlossene konvexe Kurve, \NFolio{MK20}{165}welche im Nullpunkt einen Mittelpunkt haben soll; sie darf auch geradlinige Stücke aufweisen. Das von ihr umschlossene Gebiet dilatieren wir vom Nullpunkte aus (bezw. wir ziehen es zusammen) nach allen Richtungen in gleichem Verhältnisse zu einer solchen homothetischen, d. h. ähnlichen und ähnlich gelegenen, der grün umrandeten Figur, welche im Inneren den Nullpunkt als einzigen Gitterpunkt enthalten, ihren Rand aber durch wenigstens einen weiteren Gitterpunkt schicken soll. Ziehen wir weiter diese grüne Figur vom Nullpunkte aus im Verhältnisse \(1:2\) zusammen und konstruieren um jeden anderen Gitterpunkt das homologe Gebiet, so erhalten wir offenbar lauter solche Gebiete, die nicht ineinander eindringen. Da nun bei lückenloser Überdeckung der Ebene im Durchschnitt auf einen Gitterpunkt ein Flächeninhalt \(= 1\) kommt, so muß der Flächeninhalt eines solchen rot umgrenzten Gebiets \(<1\) bezw. \(= 1\) sein, falls diese roten Gebiete ebenfalls die Ebene lückenlos ausfüllen. Das von der grünen Kurve umschlossene Gebiet hat daher einen Inhalt \(\leqq 4\). Treiben wir es endlich zu einem homothetischen Gebiete genau vom Inhalte 4 auf, so kommen wir zu dem Fundamentaltheoreme:

\Sp{Ein konvexes Gebiet mit einem Mittelpunkt im Nullpunkt vom Flächeninhalt 4 enthält stets wenigstens einen weiteren Gitterpunkt.}

Die Formeln in der Figur geben den analytischen Ausdruck dieses Theorems. Genügt eine Funktion \(f(x, y)\) den Bedingungen \Go{or-eq-900001-1}{(1)}---\Go{or-eq-900001-4}{(4)} und ist \(J\) der Flächeninhalt des Gebiets \(f\leqq 1\), so kann man stets solche ganze Zahlen \(x\), \(y\), die nicht beide Null sind, finden, wofür die Funktion \(f\leqq 2J^{-\frac{1}{2}}\) ausfällt. \Go{or-eq-900001-1}{(1)} besagt, daß \(f\) wesentlich positiv, \Go{or-eq-900001-2}{(2)}, daß es homogen von der ersten Dimension ist, \Go{or-eq-900001-3}{(3)}, daß das Gebiet \(f\leqq 1\) einen Mittelpunkt hat, und wird die \Sp{Länge} der Verbindungsstrecke zweier Punkte mit den relativen Koordinaten \(x\), \(y\) durch \(f(x, y)\) definiert, so besagt \Go{or-eq-900001-4}{(4)}, daß in einem Dreiecke die Summe zweier Seitenlängen niemals kleiner als die Länge der dritten Seite sein soll.

(Fig. 2.) Eine ausgezeichnete Anwendung dieses Satzes erläutert die nächste Figur. Bekanntlich tragen die gewöhnlichen Kettenbruchentwickelungen für Funktionen einer Variabeln einen einfacheren Charakter als die analogen Entwickelungen für reelle Größen. Eine Funktion \(f(z)\), die für \(z = \infty\) einen Pol hat, läßt sich in einen Kettenbruch \Go{or-eq-900002-1}{(1)} entwickeln, worin \(F_0(z)\) und die Nenner \(F_1(z)\), \(F_2(z)\), \(\cdots\) ganze rationale Funktionen sind. Die Näherungsbrüche dieses Kettenbruchs lassen sich von vornherein charakterisieren, ohne daß es nötig wäre, sie erst sukzessive durch die Entwickelung ausfindig zu machen. Als Näherungsbruch tritt hier jeder solche Quotient \(P(z)/Q(z)\) zweier \NFolio{MK20}{166}teilerfremden ganzen Funktionen auf, für welchen der Ausdruck \Go{or-eq-900002-2}{(2)}, nach fallenden Potenzen von \(z\) entwickelt, mit einer Potenz von negativem Exponenten beginnt. Während eine sehr weitgehende Analogie zwischen den Eigenschaften der ganzen Funktionen und der ganzen Zahlen besteht, schien zu dem genannten Satze ein entsprechender in der Arithmetik zu fehlen. Dieses Analogon finden wir darin, daß für eine beliebige reelle Größe \(a\) die sämtlichen gekürzten Brüche \(x/y\), welche die Ungleichung \Go{or-eq-900002-3}{(3)} erfüllen, für welche also \((x-ay)y\) in den Grenzen \(-\frac{1}{2}\) und \(\frac{1}{2}\) liegt, sich als die Näherungsbrüche einer bestimmten Kettenbruchentwickelung \Go{or-eq-900002-4}{(4)} mit ganzzahligem \(g_0\) und lauter positiven ganzzahligen \(g_1\), \(g_2\), \(\cdots\) anordnen.\Fn{Wie die Aussage hier gefaßt ist, darf \(a\) nicht gerade die Hälfte einer ungeraden ganzen Zahl sein.}

\PlateHead{2}{Diagonalketten.}{Rekonstruktion}
\Figs{\OneFig{MK20_plate.2}{}}
\begin{gather*}
\begin{aligned}\EqKey{or-eq-900002-1}f(z)&=c_mz^m+\cdots+c_0+\frac{c_1}{z}+\frac{c_2}{z^2}+\cdots\\
&=F_0(z)-\cfrac{1}{F_1(z)-\cfrac{1}{F_2(z)-\cdots}};\end{aligned}\tag{1}\\
\EqKey{or-eq-900002-2}\bigl(P(z)-f(z)Q(z)\bigr)Q(z).\tag{2}\\
\EqKey{or-eq-900002-3}\left|\frac{x}{y}-a\right|<\frac{1}{2y^2},\tag{3}\\
\EqKey{or-eq-900002-4}a=g_0-\cfrac{1}{g_1-\cfrac{1}{g_2-\cdots}}\Sic{72}\tag{4}\\
\xi=\alpha x+\beta y,\quad \eta=\gamma x+\delta y,\quad \alpha\delta-\beta\gamma=1;\tag{5}\\
-\tfrac12<\xi\eta<\tfrac12.\tag{6}
\end{gather*}

Sind, um etwas allgemeinere Umstände zu betrachten, \(\xi\), \(\eta\) zwei binäre lineare Formen in \(x\), \(y\) mit beliebigen reellen Koeffizienten und einer Determinante \(= 1\) (im speziellen würden wir \(\xi = x-ay\), \(\eta = y\) annehmen), so besteht \Sp{ein sehr anschaulicher Zusammenhang zwischen den sämtlichen möglichen Auflösungen der Ungleichung \(|\xi\eta|<\frac{1}{2}\) in ganzen Zahlen \(x\), \(y\) ohne gemeinsamen Teiler.}\Fn{Wir nehmen hier an, daß \(\xi\eta\) nicht gerade mit der Form \(\frac{1}{2}(X^2-Y^2)\) arithmetisch äquivalent ist.} Wir zeichnen die Geraden \(\xi = 0\), \(\eta = 0\), etwa rechtwinklig zueinander, und die beiden Hyperbeln \(\xi\eta = \frac{1}{2}\) und \(\xi\eta = -\frac{1}{2}\). Wir legen eine beliebige Tangente an den Hyperbelast im ersten \(\xi\), \(\eta\)-Quadranten und konstruieren dazu die Spiegelbilder in den drei anderen Quadranten, so daß wir ein Tangentenparallelogramm mit den Diagonalen \(\xi = 0\), \(\eta = 0\) erhalten. Ein solches Parallelogramm enthält nun stets wenigstens eine primitive (d. h. aus ganzen relativ primen Zahlen \(x, y\neq 0, 0\) bestehende) Lösung der Ungleichung \(|\xi\eta|<\frac{1}{2}\), und es enthält höchstens zwei verschiedene solcher Lösungen, wobei dann die Determinante aus den Koordinaten \(x\), \(y\) dieser Lösungen stets \(\pm 1\) ist. Zwei entgegengesetzte Systeme \(x\), \(y\) und \(-x\), \(-y\) betrachten wir hier nicht als verschieden. Umgekehrt gibt es zu jeder primitiven Lösung \(x\), \(y\) eine solche Form jenes Tangentenparallelogramms, wobei es nur diese Lösung (und \(-x\), \(-y\)) enthält, und andererseits, wofern dafür nicht \(\xi = 0\) ist, auch eine solche Form, wobei es diese und außerdem noch eine zweite primitive Lösung mit kleinerem \(|\xi|\) enthält Deformieren wir nun das Tangentenparallelogramm kontinuierlich, indem wir die Tangenten an den bezüglichen Hyperbelästen entlang gleiten lassen, so erhalten wir abwechselnd die rot und grün gezeichneten Formen mit einer und mit zwei primitiven Lösungen, und es \NFolio{MK20}{167}tritt die Gesamtheit der primitiven Auflösungen der diophantischen Ungleichung \(|\xi\eta|<\frac{1}{2}\), geordnet nach abnehmendem \(|\xi|\) (und wachsendem \(|\eta|\)), --- \Sp{die zu den Formen \(\xi\), \(\eta\) gehörige Diagonalkette} --- hervor.

(Fig. 3.) Mit den nicht homogenen diophantischen Ungleichungen hat sich wohl zuerst \Sp{Tschebyscheff} beschäftigt und darüber ein Theorem folgender Art entwickelt: Sind \(a\), \(b\) zwei beliebige reelle Größen, so kann man stets ganze Zahlen \(x\), \(y\) finden, wofür die Ungleichung \Go{or-eq-900003-1}{(1)} gilt. Statt des Faktors \(\frac{1}{4}\) rechts hat Tschebyscheff hier eine etwas ungünstigere Konstante. Die am weitesten führenden Schlüsse in dieser Richtung knüpfen an die nun folgenden Zeichnungen an:

\PlateHead{3}{Inhomogene lineare Ausdrücke.}{Rekonstruktion}
\Figs{\OneFig{MK20_plate.3a}{}}
\Figs{\OneFig{MK20_plate.3b}{}}
\begin{gather*}
\EqKey{or-eq-900003-1}|x-ay-b|<\frac{1}{4|y|}.\tag{1}\\
\xi=\alpha x+\beta y,\quad \eta=\gamma x+\delta y,\quad \alpha\delta-\beta\gamma=1;\tag{2}\\
\EqKey{or-eq-900003-3}|(\xi-\xi_0)(\eta-\eta_0)|<\frac14.\tag{3}
\end{gather*}

\(\xi\), \(\eta\) mögen wieder zwei lineare Formen in \(x\), \(y\) mit beliebigen reellen Koeffizienten und einer Determinante \(= 1\) bedeuten. Mit Hilfe zweier aufeinander folgenden Glieder der vorhin besprochenen Diagonalkette zu \(\xi\), \(\eta\) können wir ein System homologer Parallelogramme um die einzelnen Gitterpunkte als Mittelpunkte, die roten Parallelogramme, konstruieren, deren Diagonalen parallel den Linien \(\xi = 0\), \(\eta = 0\) sind und wobei nicht zwei ineinander eindringen, wobei aber jedes an vier (bei lückenloser Überdeckung der Ebene an sechs oder acht) andere Parallelogramme angrenzt. Dabei können sich noch zwei verschiedene Möglichkeiten darbieten, die in der oberen und der unteren Zeichnung zur Darstellung gebracht sind, indem ein Parallelogramm entweder mit jeder Seite an ein benachbartes oder nur mit zwei Seiten jedesmal an je zwei benachbarte anstößt. Die roten Parallelogramme lassen nun (im allgemeinen) noch Lücken zwischen sich. Wir dilatieren sie von ihren Mittelpunkten zu homothetischen Parallelogrammen in demjenigen bestimmten Verhältnis, wobei sie jedesmal über die Hälfte anstoßender Lücken hinauswachsen, und wir erhalten dadurch die grün gezeichneten Parallelogramme, welche nun die ganze Ebene vollständig, aber zum Teil mehrfach überdecken. Dabei zeigt es sich, daß diese neuen Bereiche keine Partie der Ebene mehr als zweifach überdecken, und ist infolgedessen der Flächeninhalt \(\int\int dx\,dy\) eines grünen Parallelogramms \(\leqq 2\). Diese Tatsache führt zu folgendem Satze:

\Sp{Sind \(\xi_0\), \(\eta_0\) irgend zwei reelle Werte, so kann man stets solche ganze Zahlen \(x\), \(y\) finden, daß die Ungleichung \Go{or-eq-900003-3}{(3)} gilt.} Der vorhin formulierte Satz über den Ausdruck \(x-ay-b\) ist nur ein Spezialfall dieser allgemeineren Aussage.~---

Das arithmetische Fundamentaltheorem über konvexe Gebilde läßt sich mit Leichtigkeit auf den Raum, sowie auf Mannigfaltigkeiten beliebiger Dimension übertragen. Eine seiner wertvollsten Anwendungen \NFolio{MK20}{168}findet das Theorem zu einfachen Beweisen der \Sp{Dirichlet}schen Sätze über die Einheiten in den algebraischen Zahlkörpern.

Im Raume werden wir so für das parallelepipedische Punktgitter der ganzzahligen Systeme von 3 Variabeln \(x\), \(y\), \(z\) den Satz haben: \Sp{Ein konvexer Körper mit einem Mittelpunkt im Nullpunkt und von einem Volumen \(\int\int\int dx\,dy\,dz\leqq 8\Sic{73}\) enthält stets wenigstens einen weiteren Gitterpunkt.}

Auf diesen Satz gründen wir wirklich brauchbare \Sp{Methoden zur Ermittelung der sämtlichen Einheiten in einem gegebenen kubischen Zahlkörper.}

(Fig. 4.) Handelt es sich zunächst um einen kubischen reellen Körper mit \Sp{negativer} Diskriminante, wobei die zwei konjugierten Körper einander konjugiert komplex sind, so existiert in dem Körper eine völlig bestimmte positive Fundamentaleinheit von möglichst kleinem Betrage \(>1\). Das Verfahren zur Gewinnung dieser Einheit läßt sich an der oberen Zeichnung in Figur 4 klarmachen. Es sei \(\xi\) eine Basisform des gegebenen Körpers, \(\eta\), \(\zeta\) seien die konjugierten Formen in den konjugierten Körpern. Sind \(\lambda\), \(\mu\) positive Parameter, so geben uns die Gleichungen \(\xi = \pm\lambda\) zwei Ebenen, \(|\eta| = \mu\) eine elliptische Zylinderfläche. Wir können die zwei Parameter \(\lambda\), \(\mu\) derart bestimmen, daß der begrenzte zylindrische Raum \Go{or-eq-900004-1}{(1)} (der rote Zylinder in der Figur) sowohl auf einer Basisfläche einen Gitterpunkt \(A\) wie auf der Mantelfläche einen Gitterpunkt \(B\) (und natürlich gleichzeitig auch die in bezug auf den Nullpunkt diametral gegenüberliegenden Gitterpunkte \(A'\), \(B'\)) aufweist. Nun bedürfen wir eines neuen Gitterpunktes \(C\), um hernach aus den Koordinaten von \(A\), \(B\), \(C\) eine hier nützliche lineare Substitution zu entnehmen. Wir variieren den elliptischen Zylinder \Go{or-eq-900004-1}{(1)} als solchen, indem wir in den zwei Basisflächen diejenigen parallelen Durchmesser festhalten, deren Ebene durch \(B\), \(B'\) geht, dagegen die zu ihnen konjugierten Durchmesser dilatieren und entsprechend den ganzen zylindrischen Raum ausdehnen, bis wir einen neuen Gitterpunkt \(C\) auf seiner Mantelfläche auftreten sehen. In diesem Zustande (mit den schwarz gezeichneten Rändern) bezeichnen wir den Zylinder als einen \Sp{extremen}. Wir finden, daß die Determinante aus den Koordinaten von \(A\), \(B\), \(C\) gleich \(\pm 1\) ist, wenn sie nicht unter besonderen Umständen Null ist. Von jedem extremen Zylinder können wir nun zu einem benachbarten schmäleren extremen Zylinder fortschreiten. Wir ziehen die ursprünglichen Basisflächen homothetisch von der Achse aus zusammen, bis ihre Ränder durch \(A\), \(A'\) gehen, wodurch diese Punkte auf die Mantelfläche treten, und können dann, ohne daß Gitterpunkte ins Innere des Zylinders eintreten, den Zylinder \NFolio{MK20}{169}ausziehen, die Basisflächen parallel mit ihrer Anfangslage vom Nullpunkte entfernen, bis sie von neuem auf Gitterpunkte \(D\), \(D'\) stoßen, und von diesem weiteren Zustande aus können wir dann wie vorhin einen extremen Zylinder herstellen. Danach existiert eine bestimmte \Sp{Kette von extremen Zylindern}, und die Betrachtung der auf ihren Basisflächen auftretenden Gitterpunkte führt mit Sicherheit eben zur Auffindung der Fundamentaleinheit in dem gegebenen kubischen Zahlkörper.~---

\PlateHead{4}{Kettenalgorithmen für drei lineare Formen.}{Rekonstruktion}
\noindent\begin{minipage}[c]{.21\linewidth}\centering\OneFig{MK20_plate.4a}{}\end{minipage}\hfill\begin{minipage}[c]{.77\linewidth}
{\centering 1°\enspace Eine reelle, zwei konjugiert komplexe Formen:\par}
\begin{gather*}
\left\{\begin{gathered}\xi=\alpha x+\beta y+\gamma z,\\ \eta=(\alpha'+i\alpha'')x+(\beta'+i\beta'')y+(\gamma'+i\gamma'')z,\\ \zeta=(\alpha'-i\alpha'')x+(\beta'-i\beta'')y+(\gamma'-i\gamma'')z;\end{gathered}\right.\\
\EqKey{or-eq-900004-1}-\lambda\leqq\xi\leqq\lambda,\quad |\eta|\leqq\mu.\tag{1}
\end{gather*}
\end{minipage}\par\medskip
\Needspace{42mm}{\centering 2°\enspace Drei reelle Formen:\par}
\begin{gather*}
\begin{aligned}\xi&=\alpha x+\beta y+\gamma z,\\ \eta&=\alpha'x+\beta'y+\gamma'z,\\ \zeta&=\alpha''x+\beta''y+\gamma''z,\end{aligned}\qquad\text{Det.}\gtrless 0;\\
|\xi|,\ |\eta|,\ |\zeta|\leqq\sqrt[3]{|\text{Det.}|}.\tag{2}
\end{gather*}
\Figs{\begin{tabular}[t]{@{}c@{}}\LineKey{or-eq-900004-I}I\\[4pt]\OneFig{MK20_plate.4I}{}\\[7pt]\(A+B+C\)\\[1pt]{\small\begin{tabular}[t]{@{}c@{}}nicht im Inneren des\\Parallelepipeds;\end{tabular}}\end{tabular}\FigGap \begin{tabular}[t]{@{}c@{}}\LineKey{or-eq-900004-II}II\\[4pt]\OneFig{MK20_plate.4II}{}\\[7pt]\(A+B\) u. \(A+B-C\)\\[1pt]{\small\begin{tabular}[t]{@{}c@{}}nicht im Inneren;\end{tabular}}\end{tabular}\FigGap \begin{tabular}[t]{@{}c@{}}\LineKey{or-eq-900004-III}III\\[4pt]\OneFig{MK20_plate.4III}{}\\[7pt]\(A+B+C=0.\)\end{tabular}}

Das allgemeine Theorem über konvexe Körper, auf Parallelepipede angewandt, führt zur Folgerung: \Sp{Sind \(\xi\), \(\eta\), \(\zeta\) irgend drei lineare Formen in \(x\), \(y\), \(z\) mit beliebigen reellen Koeffizienten und einer Determinante \(\pm\Delta\), wobei \(\Delta>0\) ist, so kann man für die Variabeln \(x\), \(y\), \(z\) stets solche ganze Zahlen, die nicht sämtlich Null sind, finden, daß dadurch die Beträge aller drei Formen \(\leqq\sqrt[3]{\Delta}\) ausfallen.}

Liegt nun ein kubischer Körper mit \Sp{positiver} Diskriminante vor, dessen konjugierte Körper also sämtlich reell sind, und handelt es sich um die Ermittelung aller Einheiten im Körper, so seien \(\xi\), \(\eta\), \(\zeta\) konjugierte Basisformen in dem Körper und seinen zwei konjugierten Körpern. Wir fassen alsdann die Gesamtheit aller solchen „extremen“ Parallelepipede mit dem Nullpunkt als Mittelpunkt und mit Seitenflächen parallel den Ebenen \(\xi = 0\), \(\eta = 0\), \(\zeta = 0\) ins Auge, welche im Inneren vom ganzen Gitter nur den Nullpunkt enthalten, aber auf allen Seitenflächen mit besonderen Gitterpunkten versehen sind. Es existieren hier unendlich viele Parallelepipede von diesem Charakter, sie besitzen eine bestimmte Verkettung untereinander, und die Kenntnis dieser führt uns mit Sicherheit zur Aufstellung aller Einheiten im gegebenen Zahlkörper. Den Übergang von einem extremen Parallelepiped zu seinen benachbarten in der Kette vermittelt ein einfacher Algorithmus, der sich vor allem nach der Art richtet, wie die Gitterpunkte auf den Seitenflächen des Parallelepipeds in Hinsicht auf deren Mittellinien liegen. In dieser Beziehung bieten sich wesentlich drei Möglichkeiten dar, die in den Figuren \Go{or-eq-900004-I}{(I)}, \Go{or-eq-900004-II}{(II)}, \Go{or-eq-900004-III}{(III)} zum Ausdruck gebracht sind. In den Fällen \Go{or-eq-900004-I}{(I)} und \Go{or-eq-900004-II}{(II)} erweist sich die Determinante aus den Koordinaten von \(A\), \(B\), \(C\) gleich 1, im Falle \Go{or-eq-900004-III}{(III)} ist sie Null und fällt dabei der Schwerpunkt des Dreiecks \(ABC\) in den Nullpunkt.

(Fig. 5.) Ich hebe noch das folgende anziehende Problem hervor, welches auch in der Theorie von der Struktur der Kristalle eine Stelle findet:

\Sp{Wir denken uns einen beliebigen Grundkörper im Raume vorgelegt. Lauter mit ihm kongruente und parallel orientierte} \NFolio{MK20}{170}\Sp{Körper in unendlicher Anzahl seien so angeordnet, daß ihre Schwerpunkte ein parallelepipedisches Punktsystem bilden und daß nicht zwei der Körper ineinander eindringen. Unter welchen Umständen schließen sich die Körper so dicht als überhaupt möglich zusammen,} sind also die zwischen ihnen vorhandenen Lücken auf ein Minimum an Volumen reduziert?

Für den Fall, daß der Grundkörper ein \Sp{Oktaeder} ist, gibt Fig. 5 die Lösung des Problems an. In der fraglichen dichtesten gitterförmigen Lagerung muß jedes einzelne der Oktaeder in bestimmter Weise an vierzehn benachbarte anstoßen. Hier ist, in eine Ebene umgeklappt, das halbe Netz eines der Oktaeder dargestellt und sind in den vier Seitenflächen (durch zur Hälfte rote Berandung) die 7 Partien mit Mittelpunkt angezeigt, in welchen das Oktaeder sich an benachbarte anlegt. Das Minimum des Raumes, welches die Lücken zwischen den Oktaedern noch darbieten, verhält sich zu dem von den Oktaedern eingenommenen Raume in diesem Falle der dichtesten Lagerung wie \(1:19\Sic{74}\). Dieses Resultat gestattet folgende rein arithmetische Einkleidung:

\PlateHead{5}{Dichteste Lagerung von Oktaedern.}{Rekonstruktion}
\Figs{\OneFig{MK20_plate.5}{}}
\begin{gather*}
\begin{gathered}\varphi=-\xi+\eta+\zeta,\quad \chi=\xi-\eta+\zeta,\quad \psi=\xi+\eta-\zeta,\\ \omega=\xi+\eta+\zeta,\Sic{75}\end{gathered}\\
\varphi+\chi+\psi+\omega=0,\quad \text{Det.}(\xi, \eta, \zeta)=\Delta;\tag{1}\\
\EqKey{or-eq-900005-2}|\varphi|,\ |\chi|,\ |\psi|,\ |\omega|\leqq\sqrt[3]{\frac{108}{19}\Delta}.\tag{2}\\
\EqKey{or-eq-900005-3}\pm(x-az)\pm\frac{z}{t}=1,\quad \pm(y-bz)\pm\frac{z}{t}=1;\tag{3}\\
\EqKey{or-eq-900005-4}\left|\frac{x}{z}-a\right|,\ \left|\frac{y}{z}-b\right|<\sqrt{\frac{8}{19}}\,\frac{1}{z^{\frac32}},\quad\left(\sqrt{\frac{8}{19}}=0{,}648\ldots\right)\tag{4}
\end{gather*}

\Sp{Sind \(\varphi\), \(\chi\), \(\psi\), \(\omega\) irgend vier lineare Formen in \(x\), \(y\), \(z\) mit beliebigen reellen Koeffizienten, deren Summe identisch Null ist und wobei je drei eine Determinante \(\pm 4\Delta(\Delta>0)\) haben, so kann man stets solche ganze Zahlen \(x\), \(y\), \(z\), die nicht sämtlich Null sind, finden, daß die Ungleichungen \Go{or-eq-900005-2}{(2)} gelten.}

Von diesem Ergebnisse machen wir noch eine bemerkenswerte Anwendung. Es seien \(a\), \(b\) zwei beliebige reelle Größen, \(t\) ein positiver Parameter, so bestimmen die 8 Ebenen \Go{or-eq-900005-3}{(3)} ein Oktaeder. Indem noch \(t\) beliebig groß angenommen werden kann, entspringt hieraus diese Folgerung:

\Sp{Man kann zwei beliebige reelle Größen \(a\), \(b\) stets durch Brüche \(x/z\) und \(y/z\) mit gleichem Nenner beliebig genau und zugleich derart annähern, daß die Ungleichungen \Go{or-eq-900005-4}{(4)} statthaben.}

(Fig. 6.) Wir werfen nun die Frage auf: Wie übertragen sich die Sätze über die Approximation einer reellen Größe durch Zahlen des natürlichen Rationalitätsbereiches auf das Gebiet der komplexen Größen? Man wird hier zunächst auf Approximationen im Zahlkörper der dritten oder der vierten Einheitswurzel ausgehen. Im Körper der dritten Einheitswurzel liegen die Dinge wesentlich einfacher und werden die Sätze sehr ähnlich denen für reelle Größen. Ich will hier nur die verwickelteren Beziehungen im \Sp{Körper der vierten Einheitswurzel} berühren.

Es seien \(\xi\), \(\eta\) zwei lineare Formen mit beliebigen komplexen Koeffizienten und zwei komplexen Variabeln \(x+ix'\), \(y+iy'\) von einer Determinante \NFolio{MK20}{171}\(\Delta\neq 0\), so richten wir unser Augenmerk auf diejenigen „extremen“ Zahlenpaare \(x+ix', y+iy'\neq 0, 0\) im Zahlkörper von \(i\), zu welchen nicht ein Zahlenpaar derselben Art angebbar ist, das sowohl \(|\xi|\) wie \(|\eta|\) kleiner werden läßt. Wir können die zwei Zahlen eines Paares mit einer und derselben Einheit \(-1\), \(\pm i\) multiplizieren, das entstehende assoziierte Paar gilt uns hier als nicht verschieden von dem ursprünglichen. Alle vorhandenen extremen Paare lassen sich nun in eine Kette nach der Größe von \(|\xi|\) (und zugleich von \(|\eta|\)) ordnen. Zwei benachbarte Paare der Kette zusammen sind leicht a priori zu charakterisieren. Nämlich die zugehörige Determinante \Go{or-eq-900006-2}{(2)} ist entweder (\(A\)) eine Einheit \(\pm 1\), \(\pm i\) oder (\(B\)) gleich \((1+i)\), multipliziert in eine Einheit. Wir benutzen diese zwei Paare als Vertikalreihen der Matrix einer auf \(\xi\), \(\eta\) anzuwendenden Substitution und erhalten dadurch für \(\xi\), \(\eta\) die Ausdrücke \Go{or-eq-900006-3}{(3)}, worin \(|\varrho|\), \(|\sigma|\) beide \(\leqq 1\) sind. Indem wir das zweite Paar durch ein assoziiertes ersetzen und eventuell noch \(i\) in \(-i\) umwandeln, können wir \(\varrho\) auf den in den Zeichnungen rot markierten Oktanten des Einheitskreises (bez. \(1/\varrho\) auf den konjugierten Oktanten außerhalb dieses Kreises) bringen. Es sind nun die Fälle (\(A\)) und (\(B\)) zu unterscheiden, auf welche sich die größere bez. die kleinere Zeichnung bezieht. Im Falle (\(A\)) wird jener Oktant durch gewisse Kreise vom Radius 1 bez. \(\frac{1}{\sqrt{2}}\) in fünf Stücke zerlegt, die in der Figur fortlaufend mit I---V nummeriert sind. Wenn \(\varrho\) in ein bestimmtes derselben fällt, kann jedesmal \(\sigma\) nur in diejenigen grünbegrenzten Stücke des Einheitskreises fallen, in welche die nämliche Nummer eingetragen ist. Der kleinste Wert für den Betrag der Determinante \(|1-\varrho\sigma|\) entsteht, wenn \(\varrho\), \(\sigma\) den scharfen mit kleinen Kreuzen bezeichneten Ecken der Figur entsprechen. Im Falle (\(B\)) kann \(\varrho\) nur in das rote Gebiet (I) und \(\sigma\) dann nur in das grüne Gebiet (I) fallen. Als wichtigstes Ergebnis entnehmen wir hieraus:

\PlateHead{6}{Lineare Formen im Körper von \(\sqrt[4]{1}\).}{Rekonstruktion}
\Figs{\OneFig{MK20_plate.6A}{}\FigGap \OneFig{MK20_plate.6B}{}}
\begin{gather*}
\begin{gathered}\xi=(\alpha+i\alpha')(x+ix')+(\beta+i\beta')(y+iy'),\\ \eta=(\gamma+i\gamma')(x+ix')+(\delta+i\delta')(y+iy'),\end{gathered}\quad \text{Det.}(\xi, \eta)=\Delta;\tag{1}\\
\EqKey{or-eq-900006-2}\begin{vmatrix}x_1+ix_1' & x_2+ix_2'\\ y_1+iy_1' & y_2+iy_2'\end{vmatrix},\tag{2}\\
\EqKey{or-eq-900006-3}\begin{gathered}\xi=\lambda e^{i\varphi}\bigl(X+iX'+\varrho(Y+iY')\bigr),\\ \eta=\mu e^{i\psi}\bigl(\sigma(X+iX')+Y+iY'\bigr),\end{gathered}\tag{3}\\
\EqKey{or-eq-900006-4}|\xi|,\ |\eta|\leqq\sqrt{\frac{\sqrt3+1}{\sqrt6}|\Delta|}.\tag{4}
\end{gather*}

\Sp{Man kann in die Formen \(\xi\), \(\eta\) für \(x+ix'\), \(y+iy'\) stets solche ganze Zahlen des Körpers von \(i\), die nicht beide Null sind, setzen, daß dabei die Ungleichungen \Go{or-eq-900006-4}{(4)} gelten.}~---

Endlich möchte ich noch einige Worte über \Sp{Kriterien für algebraische Zahlen} hinzufügen.

(Fig. 7.) Durch diese Figur suche ich dem bekannten Lagrangeschen \Sp{Kriterium für eine reelle quadratische Irrationalzahl} eine neue Seite abzugewinnen. In einem Quadrat von der Seitenlänge 1 sind hier auf der linken vertikalen Seite, der \(y\)-Achse, fortgesetzt Halbierungen vorgenommen, so daß sukzessive alle Punkte erhalten werden, deren Ordinate eine rein dyadische Zahl, d. h. eine rationale Zahl mit einer Potenz von 2 als Nenner ist. Jedem auf der \(y\)-Achse auftretenden \NFolio{MK20}{172}Intervall oder Teilpunkt wird nun ein Intervall bez. ein rationaler Teilpunkt auf der \(x\)-Achse, der unteren horizontalen Seite, dadurch zugeordnet, daß zunächst den Endwerten \(y = 0\) und \(y = 1\) die Endwerte \(x = 0\) und \(x = 1\) entsprechen sollen, und weiter, so oft dort ein Intervall halbiert wird, hier zwischen die Endpunkte \(a/b\), \(a'/b'\) des zugeordneten Intervalls, \(a\) und \(b\), ferner \(a'\) und \(b'\) als relativ prim gedacht, ein neuer Teilpunkt in \(x = (a+a')/(b+b')\) eingeschaltet wird. Auf der horizontalen Seite treten so als Teilpunkte sukzessive alle Punkte mit rationaler Abszisse auf, und die Zuordnung der gleichzeitig konstruierten Abszissen und Ordinaten liefert uns das Bild einer beständig wachsenden Funktion \(y = ?(x)\), zunächst für alle rationalen \(x\), dann durch die Forderung der Stetigkeit erweitert auf beliebige reelle Argumente im Intervalle \(0\leqq x\leqq 1\), während gleichzeitig \(y\) dieses Intervall beliebig durchläuft. Wenn nun \(x\) eine quadratische Irrationalzahl ist und daher auf eine periodische Kettenbruchentwickelung führt, so entspricht dadurch dem Werte \(y = ?(x)\) eine periodische Dualentwickelung und erweist sich infolgedessen \(y\) als rational. Wir erhalten dadurch die Sätze:

\PlateHead{7}{Kriterium für die reellen quadratischen Irrationalzahlen.}{Rekonstruktion}
\Figs{\OneFig{MK20_plate.7}{}}
\[\frac{a}{b}\cdots\frac{a+a'}{b+b'}\cdots\frac{a'}{b'}.\]
{\centering\(y=\mathord{?}(x)\):\quad\begin{tabular}{@{}l@{\quad}l@{}}\(x\) quadratische Irrationalzahl, & \(y\) rational und nicht dyadisch;\\ \(x\) rational, & \(y\) dyadisch.\end{tabular}\par}

\Sp{Ist \(x\) eine quadratische Irrationalzahl, so ist \(y\) rational, aber nicht rein dyadisch. Ist \(x\) rational, so ist \(y\) rein dyadisch. Und diese Sätze sind völlig umkehrbar.}

(Fig. 8.) Die letzte Figur zeigt nun eine Verallgemeinerung dieser Sätze auf \Sp{kubische Irrationalitäten}, welche Herr \Sp{Louis Kollros} in seiner Dissertation (Zürich 1904) entwickelt hat:

Einerseits wird hier ein Quadrat, in welchem \(\xi\), \(\eta\) in den Grenzen 0 und 1 laufen, in der Weise behandelt, daß es zuerst durch die Diagonale \(\xi = \eta\) in zwei gleichschenklige rechtwinklige Dreiecke zerlegt wird und in der Folge jedes einmal entstehende gleichschenklige rechtwinklige Dreieck durch die Verbindung von der Spitze nach der Mitte der Hypotenuse in zwei gleichschenklige rechtwinklige Dreiecke aufgelöst wird. Andererseits erfährt gleichzeitig ein zweites Quadrat, in welchem \(x\), \(y\) in den Grenzen 0 und 1 laufen, eine gewisse Schritt für Schritt zugeordnete Zerfällung in Dreiecke: zunächst werden die vier Ecken des Quadrats den vier Ecken des ersten Quadrats mit gleichwertigen Koordinaten und weiter die Linie \(x = y\) der Linie \(\xi = \eta\) zugeordnet, und in der Folge wird, wo dort eine Hypotenuse halbiert und hernach eine geradlinige Verbindung eingeführt wird, hier zwischen die Endpunkte der zugeordneten Strecke, wenn deren Koordinaten \(a/c\), \(b/c\) und \(a'/c'\), \(b'/c'\) und \(a\), \(b\), \(c\) sowie \(a'\), \(b'\), \(c'\) relativ prime Zahlen sind, als ein neuer Teilpunkt der Punkt mit den Koordinaten \(x = (a+a')/(c+c')\), \(y = (b+b')/(c+c')\) eingeschaltet und hernach die entsprechende geradlinige Verbindung vorgenommen. Dadurch werden zwei eindeutig umkehrbare \NFolio{MK20}{173}Beziehungen \Go{or-eq-900008-1}{(1)} festgesetzt, zunächst für alle rationalen \(x\), \(y\) und dyadischen \(\xi\), \(\eta\) und hernach durch die Forderung der Stetigkeit überhaupt für beliebige Argumente und Funktionswerte in den Grenzen 0 und 1. Dabei findet nun \Sp{Kollros} die folgenden Sätze, welche freilich in einem wesentlichen Punkte noch nicht bewiesen sind, deren Richtigkeit aber nach einer Menge von Beispielen in hohem Grade plausibel erscheint:

\PlateHead{8}{Kriterium für die reellen kubischen Irrationalzahlen.}{Rekonstruktion}
\Figs{\OneFig{MK20_plate.8L}{}\FigGap \OneFig{MK20_plate.8R}{}}
\begin{gather*}
\frac{a}{c},\ \frac{b}{c}\cdots\frac{a+a'}{c+c'},\ \frac{b+b'}{c+c'}\cdots\frac{a'}{c'},\ \frac{b'}{c'},\\
\EqKey{or-eq-900008-1}\xi=\varphi(x, y),\quad \eta=\psi(x, y).\tag{1}
\end{gather*}
{\centering\begin{tabular}{@{}l@{}}1, \(x\), \(y\) unabhängige Zahlen in einem kubischen Körper;\\ \(\xi\), \(\eta\) rational,\\ von den Zahlen \(\xi\), \(\eta\), \(\xi-\eta\), \(\xi+\eta\) keine dyadisch.\end{tabular}\par}\addvspace{8pt}

\Sp{Sind 1, \(x\), \(y\) drei unabhängige Zahlen in einem reellen kubischen Körper, so sind \(\xi\), \(\eta\) rational und ist keine der Größen \(\xi\), \(\eta\), \(\xi+\eta\), \(\xi-\eta\) rein dyadisch. Gehören \(x\), \(y\) einem quadratischen Körper an, ohne beide rational zu sein, so sind \(\xi\), \(\eta\) rational und ist eine der Größen \(\xi\), \(\eta\), \(\xi+\eta\), \(\xi-\eta\) rein dyadisch. Sind \(x\), \(y\) beide rational, so sind \(\xi\), \(\eta\) beide rein dyadisch. Diese Sätze sind vollkommen umkehrbar.}

Nimmt man \(y = x^2\), so erlangt man hierdurch ein vollständiges Kriterium dafür, daß \(x\) eine reelle kubische Irrationalzahl ist. Besonders zu betonen ist, daß diese Sätze für alle kubischen Körper und nicht etwa bloß für solche mit negativer Diskriminante, in welchen nur \Sp{eine} Fundamentaleinheit vorhanden ist, zuzutreffen scheinen.

Diese Aufzählung von speziellen Ergebnissen aus der Geometrie der Zahlen ließe sich noch weiterführen. Aber ich habe vielleicht mein Ziel bereits erreicht und Sie mögen den Eindruck gewonnen haben, daß es sich hier um Fragen handelt, welche die Fundamente der Größenlehre berühren, welche der Auffassung leicht zugänglich sind und welche uns die Disziplinen der Algebra, Arithmetik, Geometrie in harmonischer Wechselwirkung zeigen.

\selectlanguage{german}\frenchspacing
\UnitStart{18}{No. 18}{18. Diskontinuitätsbereich (1905)}
\Source{\emph{J.\ reine angew.\ Math.} 129 (1905), pp.~220--274}
\PaperTitle{\NFolio{MK21}{220}Diskontinuitätsbereich für arithmetische Äquivalenz.}
\Center{Von Herrn \emph{Hermann Minkowski} in Göttingen.}
\Head{\HeadMark{18-h1124}{Inhalt:}Inhalt:}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{llr} & & \text{Seite} \\ & \text{Problemstellung} & 220 \\ \text{§ 1.} & \text{Charakter der positiven quadratischen Formen} & 222 \\ \text{§ 2.} & \text{Anordnung in einer \(n\)-dimensionalen Mannigfaltigkeit} & 223 \\ \text{§ 3.} & \text{Niedrigste Formen in einer Klasse} & 224 \\ \text{§ 4.} & \text{Reduzierte Formen} & 227 \\ \text{§ 5.} & \text{Die Wände des reduzierten Raumes} & 230 \\ \text{§ 6.} & \text{Die Kanten des reduzierten Raumes} & 238 \\ \text{§ 7.} & \text{Die Nachbarkammern des reduzierten Raumes} & 240 \\ \text{§ 8.} & \text{Die Determinantenfläche} & 243 \\ & & \text{Seite} \\ \text{§ 9.} & \text{Das Problem der dichtesten gitterförmigen Lagerung von Kugeln} & 245 \\ \text{§ 10.} & \text{Bestimmung der extremen Formenklassen} & 247 \\ \text{§ 11.} & \text{Die binären, ternären, quaternären Formen} & 250 \\ \text{§ 12.} & \text{Volumen des reduzierten Raumes bis zur Determinantenfläche} & 251 \\ \text{§ 13.} & \text{Verwendung \emph{Dirichlet}scher Reihen} & 254 \\ \text{§ 14.} & \text{Auswertung des Volumens} & 264 \\ \text{§ 15.} & \text{Maximale Dichte bei gitterförmiger Lagerung von Kugeln} & 268 \\ \text{§ 16.} & \text{Asymptotisches Gesetz für die Klassenanzahlen ganzzahliger Formen} & 269 \end{array}\]\par\endgroup

\ShortRule
\Head{\HeadMark{18-h1127}{Problemstellung}Problemstellung.}
Die vorliegende Arbeit benutzt mehrfach Methoden, welche von \emph{Dirichlet} ausgebildet worden sind.

Ich stellte mir folgendes Problem:

Ein System von \(n\) linearen Formen \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) mit \(n\) Variabeln \(x_1\), \(x_2\), \(\ldots\) \(x_n\), mit beliebigen reellen Koeffizienten
\[\frac{\partial\xi_h}{\partial x_k} = \alpha_{hk}\]
und von Null verschiedener Determinante heiße einem zweiten solchen Systeme \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) \emph{arithmetisch äquivalent}, wenn jedes der zwei Systeme sich in das andere durch eine homogene lineare \emph{Substitution mit lauter} \NFolio{MK21}{221}\emph{ganzzahligen Koeffizienten} transformieren läßt. Es soll nun \emph{in der Mannigfaltigkeit \(\mathsf{A}\) der \(n^2\) reellen Parameter \(\alpha_{hk}\) ein Bereich \(\mathsf{B}\)} konstruiert werden, in welchem \emph{jede} vollständige Vereinigung (\emph{Klasse}) unter einander äquivalenter Systeme \emph{durch einen Punkt}, und wenn der Punkt ins Innere des Bereichs zu liegen kommt, auch nur durch einen einzigen Punkt repräsentiert wird.

Dieses Problem läßt sich sofort auf ein entsprechendes Problem über positive quadratische Formen zurückführen. Wir bilden aus \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) die Quadratsumme
\[\xi_1^2+\xi_2^2+\cdots+\xi_n^2 = f.\]
Sie ist eine \emph{positive quadratische Form der \(n\) Variabeln \(x_1\), \(x_2\), \(\ldots\) \(x_n\)} mit den Koeffizienten
\[\frac{1}{2}\frac{\partial^2 f}{\partial x_h\partial x_k} = a_{hk} = \alpha_{1h}\alpha_{1k}+\alpha_{2h}\alpha_{2k}+\cdots+\alpha_{nh}\alpha_{nk}.\]
Wir betrachten die \(\frac{n(n+1)}{2}\)-dimensionale Mannigfaltigkeit \(A\) der \(\frac{n(n+1)}{2}\) beliebig veränderlichen reellen Parameter \(a_{hk}\). Jedem Punkte \(f = (a_{hk})\) dieser Mannigfaltigkeit \(A\), für den die Form \(f\) sich als wesentlich positiv erweist, entspricht auf Grund der eben hingeschriebenen Gleichungen noch ein \(\frac{n(n-1)}{2}\)-dimensionales Gebiet \(\mathsf{A}(f)\) von Punkten \((\alpha_{hk})\) in der Mannigfaltigkeit \(\mathsf{A}\).

Wir übertragen den Begriff der arithmetischen Äquivalenz und Klasse sinngemäß auf die positiven quadratischen Formen, und \emph{wir suchen in der Mannigfaltigkeit \(A\) einen Bereich \(B\), in dem jede Klasse positiver quadratischer Formen durch einen Punkt, und wenn der Punkt in das Innere von \(B\) fällt, auch nur durch einen einzigen Punkt repräsentiert wird.}

Alsdann bilden die Gebiete \(\mathsf{A}(f)\) zu allen in \(B\) gelegenen Punkten \(f\) den verlangten Diskontinuitätsbereich \(\mathsf{B}\) in der Mannigfaltigkeit \(\mathsf{A}\).

Ich werde nachweisen, daß \emph{der Diskontinuitätsbereich \(B\) für die arithmetische Äquivalenz der positiven quadratischen Formen} derart konstruiert werden kann, daß er \emph{in der Mannigfaltigkeit \(A\) einen von einer endlichen Anzahl von Ebenen begrenzten konvexen Kegel} mit dem durch \(f = 0\) repräsentierten Nullpunkte als Spitze vorstellt.

Durch diesen Satz wird für die positiven quadratischen Formen mit \(n\) Variabeln die Theorie der arithmetischen Äquivalenz auf dieselbe Höhe gebracht, welche sie für die ternären Formen durch die Abhandlung von \NFolio{MK21}{222}\emph{Dirichlet: Über die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen} erreichte.

Derjenige Teil des Diskontinuitätsbereichs \(B\), welcher den Formen \(f\) mit einer Determinante \(\leqq 1\) entspricht, besitzt ein endliches Volumen. Für \(n = 2\) kommt dieses Volumen wesentlich auf den nichteuklidischen Flächeninhalt des Fundamentalbereichs der elliptischen Modulfunktion \(J(\omega)\) hinaus. Die allgemeine Ermittlung jenes Volumens gelingt hier mit Hilfe derjenigen Prinzipien, auf welche \emph{Dirichlet} die Berechnung der Klassenanzahlen der ganzzahligen binären quadratischen Formen gegründet hat, \emph{und zwar kommt das analytische Element in diesen Prinzipien gerade bei der hier zu machenden Anwendung am reinsten zum Vorschein.}

Mit jenem Volumen hängen gewisse asymptotische Gesetze betreffs der Formen mit ganzzahligen Koeffizienten zusammen. Andererseits ermöglicht der Wert des Volumens einen Schluß auf die dichteste Ausfüllung des \(n\)-dimensionalen Raumes durch lauter kongruente Kugeln.

Die einschlägige Literatur zu den hier behandelten Gegenständen ist in meiner Arbeit im 107. Bande dieses Journals ausführlich genannt und verweise ich dieserhalb auf die dortigen Angaben.

\Head{\SecKey{18-s1}\HeadMark{18-h1139}{§ 1. Charakter der positiven quadratischen Formen}§ 1. Charakter der positiven quadratischen Formen.}
Es sei
\[f(x_1, x_2, \ldots x_n) = \sum a_{hk}x_h x_k \quad (h, k = 1, 2, \ldots n)\]
eine quadratische Form der \(n\) Variabeln \(x_1\), \(x_2\), \(\ldots\) \(x_n\) mit reellen Koeffizienten \(a_{hk}\). Wir setzen stets \(a_{kh} = a_{hk}\) für \(h<k\) voraus. Die aus der \(h_1\), \(h_2\), \(\ldots\) \(h_\nu\)-ten Horizontal- und der \(k_1\), \(k_2\), \(\ldots\) \(k_\nu\)-ten Vertikalreihe des quadratischen Schemas der \(a_{hk}\) hergestellte \(\nu\)-reihige Determinante bezeichnen wir mit
\[D\begin{pmatrix} h_1, h_2, \ldots h_\nu \\ k_1, k_2, \ldots k_\nu \end{pmatrix}.\]

1. Dafür, daß \(f\) eine \emph{wesentlich positive} Form sei, ist bekanntlich notwendig und hinreichend, daß die \(n\) Determinanten
\[D\begin{pmatrix} 1, 2, \ldots h \\ 1, 2, \ldots h \end{pmatrix} = D_h \text{ für } h = 1, 2, \ldots n\] \NFolio{MK21}{223}sämtlich positiv sind. Die letzte dieser Größen, \(D_n\), ist die Determinante der Form \(f\), deren Wert wir auch mit \(D(f)\) bezeichnen. Wir setzen noch \(D_0 = 1\),
\[\underset{(h = 1, 2, \ldots n)}{\frac{D_h}{D_{h-1}} = q_h;} \quad \frac{D\begin{pmatrix} 1, \ldots h-1, h \\ 1, \ldots h-1, k \end{pmatrix}}{D\begin{pmatrix} 1, \ldots h-1, h \\ 1, \ldots h-1, h \end{pmatrix}} = \gamma_{hk} \quad \begin{pmatrix} h = 1, \ldots n-1 \\ k = h+1, \ldots n \end{pmatrix}.\]
Dann sind auch alle Größen \(q_h>0\) und besteht die identische Darstellung
\[\EqKey{or-eq-1141-1}f = q_1\zeta_1^2+q_2\zeta_2^2+\cdots+q_n\zeta_n^2\tag{1.}\]
mit
\[\EqKey{or-eq-1141-2}\zeta_1 = x_1+\gamma_{12}x_2+\cdots+\gamma_{1n}x_n, \quad \zeta_2 = x_2+\cdots+\gamma_{2n}x_n, \ldots \zeta_n = x_n,\tag{2.}\]
welche den \emph{Charakter von \(f\) als positive Form in Evidenz} setzt.

2. Die Vergleichung der Koeffizienten von \(x_1^2\), \(x_2^2\), \(\ldots\) \(x_n^2\) auf beiden Seiten von \Go{or-eq-1141-1}{(1.)} ergibt
\[a_{11} = q_1, \quad a_{22}\geqq q_2, \ldots a_{nn}\geqq q_n\tag{3.}\]
und \emph{durch Multiplikation dieser Ungleichungen folgt}
\[a_{11}a_{22}\ldots a_{nn}\geqq D(f).\tag{4.}\]

3. Ist \(L\) ein gegebener positiver Wert und soll \(f\leqq L\) ausfallen, so folgt aus \Go{or-eq-1141-1}{(1.)}:
\[|\zeta_n|\leqq\sqrt{\frac{L}{q_n}}, \quad |\zeta_{n-1}|\leqq\sqrt{\frac{L}{q_{n-1}}}, \ldots |\zeta_1|\leqq\sqrt{\frac{L}{q_1}},\]
und diesen Ungleichungen können nach den Ausdrücken \Go{or-eq-1141-2}{(2.)} nur eine \emph{endliche} Anzahl verschiedener ganzzahliger Systeme \(x_n\), \(x_{n-1}\), \(\ldots\) \(x_1\) genügen. Wir haben daher den Satz:

\emph{Eine positive quadratische Form \(f\) kann nur für eine endliche Anzahl von ganzzahligen Systemen der Variabeln Werte annehmen, die eine gegebene Schranke \(L\) nicht überschreiten.}

\Head{\SecKey{18-s2}\HeadMark{18-h1145}{§ 2. Anordnung in einer n-dimensionalen Mannigfaltigkeit}§ 2. Anordnung in einer \(n\)-dimensionalen Mannigfaltigkeit.}
Sind \(a_1\), \(a_2\), \(\ldots\) \(a_n\) und \(b_1\), \(b_2\), \(\ldots\) \(b_n\) zwei verschiedene Systeme von je \(n\) Größen und hat man
\[a_1 = b_1, \ldots, a_{l-1} = b_{l-1}, a_l>b_l,\] \NFolio{MK21}{224}wo \(l\) einen der Werte \(1, 2, \ldots n\) bedeuten kann, so heiße das erste System \emph{höher}, das zweite \emph{niedriger} als das andere, und zwar \emph{an \(l\)-ter Stelle} höher bezw. niedriger.

Es sei eine unendliche Menge von Systemen \(S(a_1, a_2, \ldots a_n)\) vorgelegt mit folgender Eigenschaft: Ist \(a_1\), \(a_2\), \(\ldots\) \(a_n\) ein beliebiges System daraus und \(l\) eine beliebige der Zahlen \(1, 2, \ldots n\), so soll bei allen vorhandenen Systemen \(b_1\), \(b_2\), \(\ldots\) \(b_n\) der Menge, welche genau an \(l\)-ter Stelle niedriger als das erste System sind, für die Größe \(b_l\) jedesmal nur eine \emph{endliche} Anzahl verschiedener Werte in Betracht kommen.

\emph{Bildet man} alsdann von einem beliebigen Systeme \(S\) der Menge ausgehend, soweit als angängig, \emph{eine Reihe von Systemen \(S\), \(S^{(1)}\), \(S^{(2)}\), \(\ldots\), sodaß jedes folgende niedriger als das vorhergehende ist, so muß eine solche Reihe stets nach einer endlichen Anzahl von Schritten abbrechen.} Es muß sich also nach einer endlichen Anzahl von Schritten schließlich ein System einstellen, zu welchem es kein niedrigeres in der Menge gibt, und welches demnach das \emph{niedrigste} System in der Menge vorstellt.

Für \(n = 1\) ist die Behauptung evident. Nun sei \(n>1\). Betrachten wir zum Ausgangssysteme \(S(a_1, a_2, \ldots a_n)\) alle Systeme \(a_1\), \(b_2\), \(\ldots\) \(b_n\) der Menge, welche mit ihm in dem ersten Elemente \(a_1\) übereinstimmen, so bilden die darin auftretenden Systeme \(b_2\), \(\ldots\) \(b_n\) eine Menge von Systemen aus \(n-1\) Elementen mit ganz entsprechender Eigenschaft, wie wir sie für die gegebene Menge \(n\)-gliedriger Systeme voraussetzen. Nehmen wir nun den zu beweisenden Satz bereits als erwiesen an, wenn die Zahl \(n-1\) anstatt \(n\) steht, so kann eine Reihe \(S\), \(S^{(1)}\), \(S^{(2)}\), \(\ldots\) nur mit einer \emph{endlichen} Anzahl von Termen derart fortschreiten, daß \emph{das erste Element ungeändert} bleibt und jedesmal eine \emph{Erniedrigung an der zweiten bis \(n\)-ten Stelle} eintritt. Da außerdem eine \emph{Erniedrigung genau an erster Stelle} nach Voraussetzung ebenfalls nur eine endliche Anzahl von Malen vorkommen kann, so ist der zu beweisende Satz sofort für Systeme aus \(n\) Gliedern klar.

\Head{\SecKey{18-s3}\HeadMark{18-h1150}{§ 3. Niedrigste Formen in einer Klasse}§ 3. Niedrigste Formen in einer Klasse.}
Der Begriff der arithmetischen Äquivalenz von positiven quadratischen Formen ist schon in der Einleitung erwähnt worden. Zwei positive Formen
\[f = \sum a_{hk}x_h x_k, g = \sum b_{hk}y_h y_k \quad (h, k = 1, \ldots n)\] \NFolio{MK21}{225}sind hierbei dann und nur dann \emph{äquivalent}, wenn \(f\) in \(g\) durch eine \emph{ganzzahlige Transformation mit einer Determinante} \(\pm 1\) überzuführen ist.

1. Ist dabei
\[a_{11} = b_{11}, \quad a_{22} = b_{22}, \ldots a_{nn} = b_{nn},\tag{5.}\]
so mögen \(f\) und \(g\) \emph{gleichgestellt} heißen. Ist dagegen
\[a_{11} = b_{11}, \ldots a_{l-1, l-1} = b_{l-1, l-1}, \quad a_{ll}>b_{ll},\tag{6.}\]
wobei \(l\) einen der Werte \(1, 2, \ldots n\) haben kann, so soll \(f\) \emph{höher} als \(g\) und \(g\) \emph{niedriger} als \(f\) und zwar \emph{an \(l\)-ter Stelle} höher bezw. niedriger heißen.

Es sei
\[\EqKey{or-eq-1153-7}x_h = s_{h1}y_1+s_{h2}y_2+\cdots+s_{hn}y_n \quad (h = 1, 2, \ldots n)\tag{7.}\]
eine ganzzahlige Substitution mit einer Determinante \(\pm 1\), welche \(f\) in \(g\) überführt, so hat man
\[b_{kk} = f(s_{1k}, \ldots s_{nk}) \quad (k = 1, 2, \ldots n).\]

Ist \emph{\(g\) an \(l\)-ter Stelle niedriger als \(f\)}, so folgt daher
\[\EqKey{or-eq-1154-8}f(s_{11}, \ldots s_{n1}) = a_{11}, \ldots f(s_{1, l-1}, \ldots s_{n, l-1}) = a_{l-1, l-1}, f(s_{1l}, \ldots s_{nl})<a_{ll}.\tag{8.}\]
Ferner ist \emph{die aus den \(l\) ersten Vertikalreihen} der Substitution \Go{or-eq-1153-7}{(7.)} \emph{gebildete Matrix}
\[\EqKey{or-eq-1154-9}\left\| s_{hk}\right\| \quad (h = 1, 2, \ldots n; k = 1, 2, \ldots l)\tag{9.}\]
\emph{unimodular}, d. h. der größte gemeinsame Teiler aller aus ihr zu bildenden \(l\)-reihigen Determinanten ist gleich 1.

Hiernach ist leicht zu entscheiden, \emph{ob es in der Klasse von \(f\) eine Form \(g\) gibt, welche niedriger als \(f\) ist.} Wir nehmen für \(l\) nach einander jeden der Werte \(1, 2, \ldots n\) und fassen jedesmal das System der Bedingungen \Go{or-eq-1154-8}{(8.)} ins Auge. Nach \Go{or-18-s1}{§ 1} kann es jedesmal gewiß nur eine \emph{endliche} Anzahl von ganzen Zahlen \(s_{hk}(k\leqq l)\) geben, welche diesen Bedingungen genügen. Sowie für eines der betreffenden Lösungssysteme die \emph{Matrix} \Go{or-eq-1154-9}{(9.)} \emph{unimodular} ist, können wir bekanntlich zu dieser Matrix \(n-l\) weitere Vertikalreihen ganzzahliger Koeffizienten \(s_{hk}(k = l+1, \ldots n)\) hinzufügen, sodaß die Determinante des entstehenden quadratischen Schemas \(\pm 1\) wird, und es führt dann die zugehörige Substitution \Go{or-eq-1153-7}{(7.)} in der Tat \(f\) in eine an \(l\)-ter Stelle niedrigere Form \(g\) über. \emph{Dabei kommen jedesmal für \(b_{ll}\) nur eine endliche Anzahl verschiedener Werte in Frage.}

\NFolio{MK21}{226}2. Auf Grund des Hilfssatzes in \Go{or-18-s2}{§ 2} kann man nunmehr \emph{in jeder Klasse \(f\) eine solche Form \(g\)} ermitteln, \emph{zu welcher es keine niedrigere Form in der Klasse gibt} und welche wir daher eine \emph{niedrigste} Form der Klasse nennen. Alle äquivalenten mit ihr gleichgestellten Formen sind gleichzeitig niedrigste Formen der Klasse.

3. Soll die Form \(f\) durch die Substitution \Go{or-eq-1153-7}{(7.)} in eine \emph{gleichgestellte} Form übergehen, so müssen die \(n\) Gleichungen
\[f(s_{11}, \ldots s_{n1}) = a_{11}, \ldots f(s_{1n}, \ldots s_{nn}) = a_{nn}\]
statthaben; es genügen ihnen nur eine endliche Anzahl ganzzahliger Systeme \(s_{hk}\) und \emph{gibt es} daher gewiß auch \emph{nur eine endliche Anzahl ganzzahliger Substitutionen mit einer Determinante \(\pm 1\), durch welche eine Form in gleichgestellte übergeht.} Insbesondere zeigt sich, daß \emph{jede positive Form nur eine endliche Anzahl ganzzahliger Transformationen in sich} besitzt.

4. Jede Form \(f\) geht durch die \(2^n\) Substitutionen
\[\EqKey{or-eq-1158-10}x_1 = \pm y_1, x_2 = \pm y_2, \ldots x_n = \pm y_n,\tag{10.}\]
wobei ein jedes der \(n\) Vorzeichen unabhängig von den anderen als \(+\) oder \(-\) angenommen werden kann, in gleichgestellte Formen über.

5. Es möge für einen Moment eine Form \(f\) und die ganze zugehörige Klasse \emph{allgemein} heißen, wenn eine Gleichung
\[f(x_1, x_2, \ldots x_n) = f(y_1, y_2, \ldots y_n)\]
mit ganzzahligen Werten \(x_1\), \(x_2\), \(\ldots\) \(x_n\); \(y_1\), \(y_2\), \(\ldots\) \(y_n\) niemals anders bestehen kann, als daß das System \(y_1\), \(y_2\), \(\ldots\) \(y_n\) mit \(x_1\), \(x_2\), \(\ldots\) \(x_n\) oder mit \(-x_1\), \(-x_2\), \(\ldots\) \(-x_n\) übereinstimmt. Insbesondere wird dieser Charakter für \(f\) zutreffen, wenn zwischen den \(\frac{n(n+1)}{2}\) Koeffizienten \(a_{hk}\) von \(f\) keine homogene lineare Relation mit ganzzahligen Koeffizienten besteht. Vergleichen wir insbesondere die zwei Systeme
\[x_h = 1, x_{h+1} = 1, x_k = 0 \text{ und } y_h = 1, y_{h+1} = -1, y_k = 0 \quad (k\gtrless h, h+1)\]
mit einander, so zeigt sich, daß in einer allgemeinen Form \(f\) gewiß jeder Koeffizient \(a_{h, h+1}\) von Null verschieden ausfällt.

Ist die Klasse \(f\) eine allgemeine, so geht offenbar jede Form daraus einzig durch die \(2^n\) Substitutionen \Go{or-eq-1158-10}{(10.)} in äquivalente gleichgestellte Formen über, und gibt es in der Klasse stets \emph{eine einzige niedrigste Form \(g\), welche} \NFolio{MK21}{227}\emph{noch die Bedingungen}
\[b_{12}>0, \quad b_{23}>0, \ldots b_{n-1, n}>0\]
\emph{erfüllt.}

6. Wir bezeichnen mit \(E\) \emph{die identische Substitution}, ferner zu jeder Substitution \(S\) als \emph{entgegengesetzte} und mit \(-S\) diejenige Substitution, welche durch Änderung aller Koeffizienten \(s_{hk}\) in die entgegengesetzten Werte \(-s_{hk}\) entsteht.

\Head{\SecKey{18-s4}\HeadMark{18-h1162}{§ 4. Reduzierte Formen}§ 4. Reduzierte Formen.}
Es sind wesentlich die niedrigsten Formen einer Klasse, welche \emph{Hermite} (dieses Journal Bd. 40) als reduzierte Formen eingeführt hat mit der Absicht, in der Menge dieser Formen einen Diskontinuitätsbereich \(B\) von der in der Einleitung dargelegten Natur zu erhalten. Hier bringen wir gegenüber der \emph{Hermite}schen Definition eine Vereinfachung dadurch an, daß wir gewisse kompliziertere Charaktere, welche für niedrigste Formen zu fordern wären, die ihren Einfluß aber nur auf Teile der Begrenzung des Diskontinuitätsbereiches äußern würden, beiseite lassen.

1. Es sei \(l\) eine der Zahlen \(1, 2, \ldots n\), und wir wollen unter \(s_1^{(l)}\), \(s_2^{(l)}\), \(\ldots\) \(s_n^{(l)}\) hier \emph{allgemein ein solches System von \(n\) ganzen Zahlen} verstehen, \emph{wobei der größte gemeinsame Teiler} der letzten \(n-(l-1)\) Zahlen darunter, also \emph{von \(s_l^{(l)}\), \(s_{l+1}^{(l)}\), \(\ldots\) \(s_n^{(l)}\) gleich \(1\) ist.} Ferner bedeute \(e_1^{(l)}\), \(e_2^{(l)}\), \(\ldots\) \(e_n^{(l)}\) speziell die \(l\)-te Vertikalreihe der identischen Substitution \(E\).

\emph{Zu jedem Systeme \(s_1^{(l)}\), \(s_2^{(l)}\), \(\ldots\) \(s_n^{(l)}\)} kann man offenbar stets \emph{eine ganzzahlige Substitution \(S^{(l)}\) von einer Determinante \(\pm 1\)} herstellen, \emph{in deren quadratischem Koeffizientenschema die ersten \(l-1\) Vertikalreihen wie bei der identischen Substitution \(E\) aussehen und die \(l\)-te Reihe von eben jenem Systeme gebildet wird}, also eine Substitution
\[\begin{aligned} x_h &= y_h+s_h^{(l)}y_l+s_{h, l+1}y_{l+1}+\cdots+s_{hn}y_n \quad (h<l), \\ x_h &= s_h^{(l)}y_l+s_{h, l+1}y_{l+1}+\cdots+s_{hn}y_n \quad (h\geqq l). \end{aligned}\]

Durch eine solche Substitution \(S^{(l)}\) geht eine Form
\[f = \sum a_{hk}x_h x_k \text{ in } g = \sum b_{hk}y_h y_k\]
über, so daß
\[b_{11} = a_{11}, \ldots b_{l-1, l-1} = a_{l-1, l-1}, \quad b_{ll} = f(s_1^{(l)}, s_2^{(l)}, \ldots s_n^{(l)})\] \NFolio{MK21}{228}ist. Wenn nun \(f\) speziell eine niedrigste Form in ihrer Klasse ist, wird hierbei stets \(b_{ll}\geqq a_{ll}\) sein müssen.

2. Wir stellen nunmehr folgende Definition auf:

\emph{Eine quadratische Form}
\[f(x_1, x_2, \ldots x_n) = \sum a_{hk}x_h x_k\]
\emph{soll eine reduzierte Form heißen, wenn sie allen möglichen Ungleichungen}
\[\EqKey{or-eq-1168-I}f(s_1^{(l)}, s_2^{(l)}, \ldots s_n^{(l)})\geqq a_{ll}\tag{I.}\]
\emph{genügt für jedes \(l = 1, 2, \ldots n\) und alle ganzzahligen Systeme \(s_1^{(l)}\), \(s_2^{(l)}\), \(\ldots\) \(s_n^{(l)}\), wobei der größte gemeinsame Teiler der Zahlen \(s_l^{(l)}\), \(s_{l+1}^{(l)}\), \(\ldots\) \(s_n^{(l)}\) gleich \(1\) ist, und ferner noch den Bedingungen:}
\[\EqKey{or-eq-1168-II}a_{12}\geqq 0, \quad a_{23}\geqq 0, \ldots a_{n-1, n}\geqq 0.\tag{II.}\]

Wir schließen bei den Ungleichungen \Go{or-eq-1168-I}{(I.)} jedesmal ausdrücklich die zwei Systeme \(s_h^{(l)} = e_h^{(l)}(h = 1, \ldots n)\) und \(s_h^{(l)} = -e_h^{(l)}(h = 1, \ldots n)\) aus, wofür \Go{or-eq-1168-I}{(I.)} keine wirkliche Bedingung in den \(a_{hk}\) vorstellen würde.

Bei dieser Definition einer reduzierten Form setzen wir \emph{nicht bereits \(f\) als} eine \emph{positive Form} voraus.

3. In einer Klasse positiver Formen ist eine niedrigste Form, welche noch die Zusatzbedingungen \Go{or-eq-1168-II}{(II.)} erfüllt, stets eine reduzierte Form. Nach den Ergebnissen des \Go{or-18-s3}{§ 3} \emph{gibt es} daher \emph{in jeder Klasse positiver Formen stets wenigstens eine reduzierte Form.}

4. Die zum Index \(l\) gehörigen der Ungleichungen \Go{or-eq-1168-I}{(I.)} besagen, \emph{daß \(a_{ll}\) das Minimum unter allen Werten \(f(x_1, x_2, \ldots x_n)\) für solche ganze Zahlen \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ist, wobei \(x_l\), \(x_{l+1}\), \(\ldots\) \(x_n\) keinen gemeinsamen Teiler \(>1\) haben.}

Durch eine Substitution \(S^{(l)}\) gehen die sämtlichen ganzzahligen Systeme \(x_1\), \(x_2\), \(\ldots\) \(x_n\), wobei \(x_l\), \(x_{l+1}\), \(\ldots\) \(x_n\) keinen gemeinsamen Teiler \(>1\) haben, in die sämtlichen ganzzahligen Systeme \(y_1\), \(y_2\), \(\ldots\) \(y_n\) über, wobei \(y_l\), \(y_{l+1}\), \(\ldots\) \(y_n\) keinen gemeinsamen Teiler \(>1\) haben.

5. Genügt eine positive Form \(f\) den Bedingungen \Go{or-eq-1168-I}{(I.)} nur für \(l = 1, 2, \ldots m-1\), aber nicht für \(l = m\), so können wir aus ihr durch eine Substitution \(S^{(m)}\) eine äquivalente Form herleiten, welche den entsprechenden Bedingungen für \(l = 1, 2, \ldots m-1\) und auch noch für \(l = m\) genügt.

Man hat einfach alle ganzzahligen Systeme \(s_1^{(m)}\), \(s_2^{(m)}\), \(\ldots\) \(s_n^{(m)}\) zu bestimmen, für welche \(f(s_1^{(m)}, s_2^{(m)}, \ldots s_n^{(m)})<a_{mm}\) ist und zugleich \(s_m^{(m)}\), \(s_{m+1}^{(m)}\), \(\ldots\) \(s_n^{(m)}\) \NFolio{MK21}{229}keinen\Sic{76} Teiler \(>1\) haben. Nach Voraussetzung gibt es solche Systeme. Sie sind nur in endlicher Anzahl vorhanden. Man suche unter ihnen diejenigen heraus, welche der Form \(f\) den kleinsten Wert erteilen, und setze dann in \(S^{(m)}\) als \(m\)-te Vertikalreihe ein beliebiges dieser Systeme an, so wird das gewünschte Ziel erreicht sein.

Beachtet man, daß der Typus \(S^{(1)}\) eine \emph{beliebige} ganzzahlige Substitution mit der Determinante \(\pm 1\) vorstellt, ferner, daß \emph{bei zwei} verschiedenen \emph{Substitutionen \(S^{(l)}(l<n)\) mit genau gleicher \(l\)-ter Vertikalreihe die zweite gleich dem Produkt der ersten in eine Substitution \(S^{(l+1)}\)} ist, so enthalten diese Bemerkungen eine Methode, um zu einer gegebenen positiven Form \(f\) \emph{alle} ganzzahligen Substitutionen zu finden, durch welche sie in äquivalente reduzierte Formen übergeht.

Zugleich zeigt sich, daß \emph{die Anzahl dieser reduzierenden Substitutionen für jede gegebene positive Form \(f\) stets eine endliche} ist.

6. Aus diesen Erwägungen leuchtet ferner ein: \emph{Eine solche reduzierte Form, für welche in keiner einzigen von den Ungleichungen} \Go{or-eq-1168-I}{(I.)} \emph{und} \Go{or-eq-1168-II}{(II.)} \emph{das Gleichheitszeichen eintritt, kann nur bei Anwendung der identischen Substitution \(E\) oder der dazu entgegengesetzten \(-E\) reduziert bleiben.}

7. Wir fassen nun die Koeffizienten \(a_{hk}\) einer quadratischen Form als \emph{Koordinaten eines Punktes \(f\) in einer \(\frac{n(n+1)}{2}\)-fachen Mannigfaltigkeit \(A\)} auf. In dieser Mannigfaltigkeit bezeichnen wir mit \(B\) das Gebiet derjenigen Punkte \(f\), welche allen Ungleichungen \Go{or-eq-1168-I}{(I.)} und \Go{or-eq-1168-II}{(II.)} genügen. Wir nennen \(B\) den \emph{reduzierten Raum.} Das letzte Ergebnis besagt dann:

\emph{Eine Form \(f\) im Inneren des reduzierten Raumes \(B\)}, d. h. für welche in keiner der Ungleichungen \Go{or-eq-1168-I}{(I.)} und \Go{or-eq-1168-II}{(II.)} das Gleichheitszeichen statthat, \emph{geht durch jede von \(E\) und \(-E\) verschiedene unimodulare ganzzahlige Substitution in eine Form außerhalb \(B\) über.}

Insbesondere wird eine \emph{allgemeine} Klasse immer durch einen \emph{inneren} Punkt von \(B\) repräsentiert.

Der Bereich \(B\) geht durch jedes Paar entgegengesetzter unimodularer ganzzahliger Substitutionen \(S\), \(-S\) in eine bestimmte \emph{äquivalente Kammer} \(B_S = B_{-S}\) über, und \emph{die Kammern, die verschiedenen} solchen \emph{Paaren \(S\), \(-S\) entsprechen, stoßen unter einander höchstens in Punkten der Begrenzung zusammen.} Die sämtlichen Kammern \(B_S\) überdecken den ganzen Raum der positiven Formen.

\NFolio{MK21}{230}\Head{\SecKey{18-s5}\HeadMark{18-h1183}{§ 5. Die Wände des reduzierten Raumes}§ 5. Die Wände des reduzierten Raumes.}
Die Ungleichungen \Go{or-eq-1168-I}{(I.)} zur Definition einer reduzierten Form \(f\) sind \emph{in unendlicher Anzahl} vorhanden. Wir werden nunmehr den Satz beweisen:

\emph{Es gibt unter den Ungleichungen} \Go{or-eq-1168-I}{(I.)} \emph{eine endliche Anzahl, welche alle übrigen dieser Ungleichungen zur Folge haben.}

Beweis: 1. \emph{Es sei zunächst \(n = 2\)}, also
\[f = a_{11}x_1^2+2a_{12}x_1x_2+a_{22}x_2^2.\]
Nehmen wir in \Go{or-eq-1168-I}{(I.)}: \(s_1^{(2)} = \pm 1\), \(s_2^{(2)} = 1\), so folgt
\[\EqKey{or-eq-1186-11}a_{11}\pm 2a_{12}+a_{22}\geqq a_{22}, \mp a_{12}\leqq\frac{1}{2}a_{11}.\tag{11.}\]
Aus diesen zwei Bedingungen für die zwei Vorzeichen \(\pm\) geht noch \(a_{11}\geqq 0\) hervor. Nehmen wir \(s_1^{(1)} = 0\), \(s_2^{(1)} = 1\), so entsteht
\[\EqKey{or-eq-1186-12}a_{22}\geqq a_{11}.\tag{12.}\]

Ist \(a_{11} = 0\), so folgt aus \Go{or-eq-1186-11}{(11.)} auch \(a_{12} = 0\) und gelten wegen \(a_{22}\geqq 0\) bereits alle Ungleichungen \Go{or-eq-1168-I}{(I.)}.

Ist \(a_{11}>0\), so folgt aus \Go{or-eq-1186-11}{(11.)} und \Go{or-eq-1186-12}{(12.)}:
\[a_{12}^2\leqq\frac{1}{4}a_{11}^2\leqq\frac{1}{4}a_{11}a_{22}, \quad D_2 = a_{11}a_{22}-a_{12}^2\geqq\frac{3}{4}a_{11}a_{22}.\]
Schreiben wir
\[f = q_1(x_1+\gamma_{12}x_2)^2+q_2x_2^2,\]
so ist
\[q_1 = a_{11}, \gamma_{12} = \frac{a_{12}}{a_{11}}, \pm\gamma_{12}\leqq\frac{1}{2}, q_2 = \frac{D_2}{q_1}\geqq\frac{3}{4}a_{22}.\]
Für ganze Zahlen \(s_1\), \(s_2\) wird nun, wenn \(|s_1|>1\), \(s_2 = 1\) ist:
\[f(\pm|s_1|, 1) = a_{11}(s_1^2-|s_1|)+(a_{11}\pm 2a_{12})|s_1|+a_{22}>a_{22},\]
andererseits, wenn \(|s_2|>1\) ist:
\[f(s_1, s_2)\geqq q_2s_2^2\geqq 3a_{22}>a_{22}.\]
\emph{So leuchtet ein, daß aus} \Go{or-eq-1186-11}{(11.)} \emph{und} \Go{or-eq-1186-12}{(12.)} \emph{bereits alle Ungleichungen} \Go{or-eq-1168-I}{(I.)} \emph{folgen.}

2. \emph{Es sei jetzt \(n>2\).} Setzen wir einen Teil der Variabeln \(x_1\), \(\ldots\) \(x_n\) Null und sind die noch übrigen dieser Variabeln \(x_{h_1}\), \(x_{h_2}\), \(\ldots\) \(x_{h_m}(h_1<h_2<\cdots<h_m)\), so wird aus \(f\) eine Form \(f\{x_{h_1}, x_{h_2}, \ldots x_{h_m}\}\) dieser \(m\) Variabeln, und die zu \Go{or-eq-1168-I}{(I.)} \NFolio{MK21}{231}entsprechenden Bedingungen für diese Form sind, wie man leicht erkennt, spezielle von den Bedingungen \Go{or-eq-1168-I}{(I.)} für die Form \(f\) selbst. Jede aus einer reduzierten Form \(f\) in solcher Weise abzuleitende Form von weniger als \(n\) Variabeln trägt also, von den Zusatzforderungen \Go{or-eq-1168-II}{(II.)} abgesehen, ebenfalls den Charakter einer reduzierten Form bei ihrer Variabelnzahl.

Greifen wir nun von den Ungleichungen \Go{or-eq-1168-I}{(I.)} für \(f\) \emph{erstens} diejenigen heraus, welche gerade nach sich ziehen, daß \emph{die sämtlichen binären Formen}
\[a_{hh}x_h^2+2a_{hk}x_hx_k+a_{kk}x_k^2 \quad (h<k)\]
\emph{die Bedingungen} \Go{or-eq-1168-I}{(I.)} \emph{für reduzierte Formen} erfüllen, so handelt es sich um gewisse Ungleichungen in endlicher Anzahl und \emph{kommen diese Ungleichungen auf die folgenden}
\[\EqKey{or-eq-1190-13}\pm 2a_{hk}\leqq a_{hh} \quad (h<k)\tag{13.}\]
\emph{und}
\[\EqKey{or-eq-1190-14}0\leqq a_{11}\leqq a_{22}\leqq\cdots\leqq a_{nn}\tag{14.}\]
\emph{hinaus.}

3. Wir nehmen nun an, \emph{der zu beweisende Satz sei bereits für Formen von weniger als \(n\) Variabeln sichergestellt}, und wir können unter den Ungleichungen \Go{or-eq-1168-I}{(I.)} \emph{zweitens} eine \emph{endliche} Anzahl auswählen, welche zur Folge haben, daß \emph{die sämtlichen aus \(f\) abgeleiteten Formen \(f\{x_{m+1}, x_{m+2}, \ldots x_n\}\) für \(m = 1, 2, \ldots n-2\) reduziert} sind.

Ist nun etwa
\[0 = a_{11} = a_{22} = \cdots = a_{mm}(1\leqq m<n), 0<a_{m+1, m+1},\]
so sind infolge von \Go{or-eq-1190-13}{(13.)} überhaupt \emph{alle Koeffizienten \(a_{hk}(h\leqq k)\), bei welchen der Index \(h\) einen der Werte \(1, 2, \ldots m\) hat, Null} und wird aus \(f\) einfach \(f\{x_{m+1}, \ldots x_n\}\). Die Ungleichungen \Go{or-eq-1168-I}{(I.)} in bezug auf letztere Form haben dann \emph{bereits sämtliche Ungleichungen} \Go{or-eq-1168-I}{(I.)} \emph{für \(f\)} zur Folge.

4. \emph{Nunmehr setzen wir weiterhin \(a_{11}>0\) voraus.} Wir greifen \emph{drittens} aus den Ungleichungen \Go{or-eq-1168-I}{(I.)} diejenigen in \emph{endlicher} Anzahl vorhandenen heraus, welche zur Folge haben, daß auch \emph{die sämtlichen aus \(f\) abzuleitenden Formen \(f\{x_1, x_2, \ldots x_m\}\) für \(m = 2, 3, \ldots n-1\) reduziert} sind.

5. Jetzt werden wir (in 5.---8.) zeigen, daß wir zu den bereits gewählten der Ungleichungen \Go{or-eq-1168-I}{(I.)} \emph{viertens} eine weitere \emph{endliche} Anzahl jener Ungleichungen derart hinzufügen können, \emph{daß aus diesen für die Determinante \NFolio{MK21}{232}\(D_n\) der Form \(f\) eine Ungleichung}
\[\EqKey{or-eq-1194-15}D_n\geqq\lambda_n a_{11}a_{22}\cdots a_{nn}\tag{15.}\]
\emph{folgt, wo \(\lambda_n\) eine gewisse positive nur von \(n\)} und nicht von den Koeffizienten der speziellen Form \emph{\(f\) abhängende Konstante bedeutet.}

Nach 1. ist diese Tatsache bereits für \(n = 2\) mit dem Werte \(\lambda_2 = \frac{3}{4}\) zutreffend, und wir nehmen sie als \emph{bereits erwiesen für Formen mit weniger als \(n\) Variabeln} an.

Es sei jetzt \(m\) einer der Werte \(1, 2, \ldots n-1\), so haben wir unter Verwendung der in \Go{or-18-s1}{§ 1} eingeführten Bezeichnungen für die Determinante der Form \(f\{x_1, x_2, \ldots x_m\}\) die Ungleichung:
\[\EqKey{or-eq-1196-16}D\begin{pmatrix} 1, 2, \ldots m \\ 1, 2, \ldots m \end{pmatrix} = D_m\geqq\lambda_m a_{11}a_{22}\cdots a_{mm} \quad (m\leqq n-1)\tag{16.}\]
und für die Determinante der Form \(f\{x_{m+1}, x_{m+2}, \ldots x_n\}\):
\[\EqKey{or-eq-1196-17}D\begin{pmatrix} m+1, m+2, \ldots n \\ m+1, m+2, \ldots n \end{pmatrix} = \overline{D}_{n-m}\geqq\lambda_{n-m}a_{m+1, m+1}a_{m+2, m+2}\cdots a_{nn}.\tag{17.}\]
In den Fällen \(m = 1\) und \(m = n-1\) setzen wir \(\lambda_1 = 1\).

Entwickeln wir nun den Ausdruck der Determinante \(D_n\) von \(f\), so kommen darin \(m!(n-m)!\) Terme vor, die sich zu dem Produkte \(D_m\overline{D}_{n-m}\) zusammenfassen lassen, und weiter \(n!-m!(n-m)!\) Glieder vom Typus
\[\pm a_{1k_1}a_{2k_2}\cdots a_{mk_m}a_{m+1, k_{m+1}}\cdots a_{nk_n},\]
wobei \(k_1\), \(k_2\), \(\ldots\) \(k_m\) \emph{nicht}, abgesehen von der Reihenfolge, mit \(1, 2, \ldots m\) übereinstimmen und infolgedessen \emph{auch noch unter den Indizes \(k_{m+1}\), \(\ldots\) \(k_n\) jedesmal wenigstens eine der Zahlen} \(1, 2, \ldots m\) sich findet. Nach den Beziehungen \(a_{hk} = a_{kh}\) und den Ungleichungen \Go{or-eq-1190-13}{(13.)} erweist sich nun ein jedes solches Glied dem Betrage nach
\[\leqq\frac{1}{4}a_{11}a_{22}\cdots a_{mm}a_{mm}a_{m+2, m+2}\cdots a_{nn}.\]
Benutzen wir die Ungleichungen \Go{or-eq-1196-16}{(16.)} und \Go{or-eq-1196-17}{(17.)} und verstehen unter \(\lambda_n\) eine in der Folge noch zu fixierende positive Konstante, so entsteht jetzt
\[\begin{aligned} D\Sic{77}-\lambda_n a_{11}a_{22}\cdots a_{nn}\geqq\{&(\lambda_m\lambda_{n-m}-\lambda_n)a_{m+1, m+1} \\ &-\frac{1}{4}(n!-m!(n-m)!)a_{mm}\}a_{11}a_{22}\cdots a_{mm}a_{m+2, m+2}\cdots a_{nn}. \end{aligned}\]

\NFolio{MK21}{233}Wir können
\[1 = \lambda_1>\lambda_2>\cdots>\lambda_{n-1}\]
voraussetzen. Die positive Größe \(\lambda_n\) denken wir uns zunächst irgendwie, jedoch kleiner als jedes der Produkte \(\lambda_m\lambda_{n-m}\) für \(m = 1, 2, \ldots n-1\) gewählt und setzen zur Abkürzung
\[\frac{1}{4}\frac{(n!-m!(n-m)!)}{\lambda_m\lambda_{n-m}-\lambda_n} = \varkappa_{m+1} \quad (m = 1, 2, \ldots n-1).\]
\emph{Alsdann wird die Ungleichung} \Go{or-eq-1194-15}{(15.)} mit dem betreffenden Werte \(\lambda_n\) jedenfalls \emph{schon statthaben, wenn für wenigstens einen der Indizes \(m = 1, 2, \ldots n-1\) sich}
\[a_{m+1, m+1}\geqq\varkappa_{m+1}a_{mm}\]
\emph{herausstellt.}

6. Nunmehr haben wir uns nur noch mit der \emph{Annahme} zu beschäftigen, \emph{daß sämtliche Ungleichungen}
\[\EqKey{or-eq-1199-18}\varkappa_2a_{11}>a_{22}, \varkappa_3a_{22}>a_{33}, \ldots \varkappa_na_{n-1, n-1}>a_{nn}\tag{18.}\]
\emph{gelten.}

Aus den Ungleichungen \Go{or-eq-1196-16}{(16.)} geht unter Beachtung der Ungleichungen \Go{or-eq-1190-14}{(14.)} und von \(a_{11}>0\) hervor, daß sicherlich \emph{die Determinanten}
\[D_1, D_2, \ldots D_{n-1}\]
\emph{positiv} ausfallen \emph{und daher auch}
\[q_1 = D_1, q_2 = \frac{D_2}{D_1}, \ldots q_{n-1} = \frac{D_{n-1}}{D_{n-2}}\]
\emph{sämtlich endlich und} \(>0\) sind. Wir können daher, mag nun die Determinante \(D_n>0\) und damit auch \(f\) positiv sein oder nicht, \emph{jedenfalls bereits für \(f\) die Darstellung} aus \Go{or-18-s1}{§ 1}:
\[\EqKey{or-eq-1200-19}f = q_1\zeta_1^2+q_2\zeta_2^2+\cdots+q_n\zeta_n^2,\tag{19.}\]
\[\EqKey{or-eq-1200-20}\zeta_1 = x_1+\gamma_{12}x_2+\cdots+\gamma_{1n}x_n, \zeta_2 = x_2+\cdots+\gamma_{2n}x_n, \ldots \zeta_n = x_n\tag{20.}\]
mit
\[q_n = \frac{D_n}{D_{n-1}}, \gamma_{hk} = \frac{D\begin{pmatrix} 1, \ldots h-1, h \\ 1, \ldots h-1, k \end{pmatrix}}{D_h} \quad \begin{pmatrix} h = 1, \ldots n-1 \\ k = h+1, \ldots n \end{pmatrix}\]
ansetzen.

Die Determinante, welche den Zähler des vorstehenden Quotienten für \(\gamma_{hk}\) bildet, besteht aus \(h!\) Gliedern, von denen ein jedes mit Rücksicht \NFolio{MK21}{234}auf die Ungleichungen \Go{or-eq-1190-13}{(13.)} sich dem Betrage nach \(\leqq\frac{1}{2}a_{11}a_{22}\cdots a_{hh}\) erweist, während der Nenner dieses Quotienten nach \Go{or-eq-1196-16}{(16.)} sich \(\geqq\lambda_h a_{11}a_{22}\cdots a_{hh}\) findet. Danach hat man
\[\EqKey{or-eq-1201-21}|\gamma_{hk}|\leqq\frac{1}{2}\frac{h!}{\lambda_h} \quad \begin{pmatrix} h = 1, \ldots n-1 \\ k = h+1, \ldots n \end{pmatrix}.\tag{21.}\]

Aus \Go{or-eq-1200-19}{(19.)} und \Go{or-eq-1200-20}{(20.)} geht
\[q_1 = a_{11}, q_2\leqq a_{22}, \ldots q_{n-1}\leqq a_{n-1, n-1}\]
hervor, woraus mit Rücksicht auf \Go{or-eq-1199-18}{(18.)}
\[\EqKey{or-eq-1202-22}q_1 = a_{11}, q_2<\varkappa_2a_{11}, \ldots q_{n-1}<\varkappa_2\varkappa_3\cdots\varkappa_{n-1}a_{11}\tag{22.}\]
folgt.

7. Es kommt jetzt vor allem darauf an, zu erkennen, daß wir \emph{von den Ungleichungen} \Go{or-eq-1168-I}{(I.)} \emph{eine endliche Anzahl} herausgreifen können, \emph{infolge deren sich auch \(q_n\) als \(>0\)} und damit also \(f\) als eine wesentlich positive Form \emph{erweist.} Für diesen wichtigen Nachweis können wir uns des elementaren Prinzips bedienen, welches \emph{Dirichlet} so meisterhaft in der Theorie der algebraischen Einheiten gehandhabt hat, \emph{wonach bei Verteilung einer Anzahl von Größensystemen in eine kleinere Anzahl von Bereichen darunter irgendein Bereich da sein muß, der wenigstens zwei der Systeme auf einmal aufnimmt.}

Wir bilden zum Ausdrucke \Go{or-eq-1200-19}{(19.)} von \(f\) mit den nämlichen \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_n\) die \emph{Hilfsform}
\[F = \zeta_1^2+\varkappa_2\zeta_2^2+\cdots+\varkappa_2\varkappa_3\ldots\varkappa_{n-1}\zeta_{n-1}^2+\mu\zeta_n^2,\tag{23.}\]
wobei \(\mu\) folgende Bedeutung haben soll. Es seien \(t_1\), \(t_2\), \(\ldots\) \(t_{n-1}\) beziehlich die \emph{kleinsten ganzen} Zahlen, für welche
\[\EqKey{or-eq-1204-24}t_1^2\geqq n, t_2^2\geqq n\varkappa_2, \ldots t_{n-1}^2\geqq n\varkappa_2\varkappa_3\cdots\varkappa_{n-1}\tag{24.}\]
ausfällt, und es werde
\[\EqKey{or-eq-1204-25}\mu = \frac{1}{nt_1^2t_2^2\cdots t_{n-1}^2}\tag{25.}\]
gesetzt.

Danach ist \(\mu\) eine bestimmte positive Größe, mithin \(F\) eine \emph{positive} Form der Variabeln \(x_1\), \(x_2\), \(\ldots\) \(x_n\).

Wir zeigen, \emph{daß man für \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ganze Zahlen, unter denen \(x_n\gtrless 0\) ist, finden kann, so daß dafür \(F\leqq 1\) ausfällt.}

In der Tat, zunächst ist \(\zeta_n = x_n\). Wir setzen der Reihe nach \(x_n = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots t_1t_2\cdots t_{n-1}\) und können zu jedem dieser Werte von \(x_n\) nach \NFolio{MK21}{235}einander \(x_{n-1}\), \(x_{n-2}\), \(\ldots\) \(x_1\) als \emph{ganze} Zahlen derart bestimmen, daß
\[\EqKey{or-eq-1207-26}0\leqq\zeta_{n-1}<1, 0\leqq\zeta_{n-2}<1, \ldots 0\leqq\zeta_1<1\tag{26.}\]
wird. Wir erhalten damit \(t_1t_2\cdots t_{n-1}+1\) \emph{in \(x_n\)} durchweg \emph{verschiedene} Wertsysteme \(x_1\), \(x_2\), \(\ldots\) \(x_n\), welche sämtlich diese Bedingungen \Go{or-eq-1207-26}{(26.)} erfüllen.

Zerlegen wir nun für \(h = n-1, n-2, \ldots 1\) jedesmal das Intervall \(0\leqq\zeta_h<1\) in die \(t_h\) Intervalle
\[0\leqq\zeta_h<\frac{1}{t_h}, \frac{1}{t_h}\leqq\zeta_h<\frac{2}{t_h}, \ldots \frac{t_h-1}{t_h}\leqq\zeta_h<1,\]
so tritt eine Teilung des ganzen durch \Go{or-eq-1207-26}{(26.)} definierten Gebietes in \(t_1t_2\cdots t_{n-1}\) völlig unter einander getrennte Gebiete ein und wird man unter jenen Systemen \(x_1\), \(x_2\), \(\ldots\) \(x_n\), deren Anzahl \(>t_1t_2\cdots t_{n-1}\) ist, gewiß \emph{irgend zwei}, etwa
\[x_1', x_2', \ldots x_n'; x_1'', x_2'', \ldots x_n'' \quad (x_n''>x_n')\]
finden können, für welche \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_{n-1}\) \emph{demselben} Teilgebiete angehören.

Für das \emph{durch Subtraktion aus beiden} hervorgehende System
\[x_1 = x_1''-x_1', x_2 = x_2''-x_2', \ldots x_n = x_n''-x_n'\]
gelten dann die Ungleichungen
\[\EqKey{or-eq-1209-27}|\zeta_1|<\frac{1}{t_1}, \ldots |\zeta_{n-1}|<\frac{1}{t_{n-1}}, |\zeta_n|\leqq t_1t_2\cdots t_{n-1},\tag{27.}\]
während zugleich \(x_n>0\) ist. Aus \Go{or-eq-1209-27}{(27.)}, \Go{or-eq-1204-24}{(24.)} und \Go{or-eq-1204-25}{(25.)} ersieht man, daß infolgedessen weiter die \(n-1\) ersten Terme des Ausdrucks \(F\) ein jeder \(<\frac{1}{n}\), der \(n\)-te \(\leqq\frac{1}{n}\) werden und also für das betreffende ganzzahlige Wertsystem \(x_1\), \(x_2\), \(\ldots\) \(x_n\) mit positivem \(x_n\) der ganze Ausdruck \(F\) gewiß \(<1\) ausfällt.

Das erhaltene System \(x_1\), \(x_2\), \(\ldots\) \(x_n\) befreien wir noch von einem in den Zahlen etwa vorhandenen gemeinsamen Teiler \(>1\), wobei die Ungleichung \(F\leqq 1\) nicht verloren geht.

Andererseits können wir, \emph{allein in Berücksichtigung} der Ausdrücke \Go{or-eq-1200-20}{(20.)} für \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_n\) und \emph{der Ungleichungen} \Go{or-eq-1201-21}{(21.)} \emph{für die Koeffizienten \(\gamma_{hk}\) von vornherein eine endliche Anzahl} bestimmter \emph{ganzzahliger Systeme \(x_1\), \(x_2\), \(\ldots\) \(x_n\) mit positivem \(x_n\) und ohne gemeinsamen Teiler \(>1\)} anweisen, welche überhaupt als \emph{die einzigen derartigen Systeme} in Frage kommen, \emph{die vielleicht den Ungleichungen} \Go{or-eq-1209-27}{(27.)} \emph{genügen können.} Wir ermitteln die sämtlichen bezüglichen Systeme und wir heben nunmehr \emph{viertens} unter den Ungleichungen \Go{or-eq-1168-I}{(I.)} \NFolio{MK21}{236}diejenigen heraus, welche ausdrücken, daß \emph{für diese besonderen Systeme stets} \(f(x_1, x_2, \ldots x_n)\geqq a_{11}\) sein soll.

\emph{Alsdann muß} infolge aller bereits herausgehobenen Ungleichungen \Go{or-eq-1168-I}{(I.)} \emph{notwendig}
\[\EqKey{or-eq-1212-28}q_n\geqq\mu a_{11}\tag{28.}\]
\emph{werden.} Denn in dem Ausdrucke \Go{or-eq-1200-19}{(19.)} von \(f\) sind wegen \Go{or-eq-1202-22}{(22.)} die Koeffizienten von \(\zeta_1^2\), \(\zeta_2^2\), \(\ldots\) \(\zeta_{n-1}^2\) durchweg nicht größer als in dem Multiplum \(a_{11}F\) von \(F\). Wäre nun \(q_n<\mu a_{11}\), so würde daher bei von Null verschiedenem \(x_n\) stets \(f<a_{11}F\) sein. Wir haben aber ein solches ganzzahliges System \(x_1\), \(x_2\), \(\ldots\) \(x_n\) mit von Null verschiedenem \(x_n\), wofür \(F\leqq 1\) ist, während wir für das betreffende System hier bereits einer der Ungleichungen \Go{or-eq-1168-I}{(I.)} gemäß \(a_{11}\leqq f\) fordern, also ergäbe sich ein Widerspruch und folgt in der Tat die Ungleichung \Go{or-eq-1212-28}{(28.)}.

8. Indem wir \Go{or-eq-1212-28}{(28.)} mit allen Ungleichungen \Go{or-eq-1199-18}{(18.)} multiplizieren, geht
\[q_n>\frac{\mu}{\varkappa_2\varkappa_3\cdots\varkappa_n}a_{nn}\]
hervor, und indem wir weiter diese Ungleichung mit der Ungleichung für \(D_{n-1}\) nach \Go{or-eq-1196-16}{(16.)} multiplizieren, folgt
\[D_n>\frac{\lambda_{n-1}\mu}{\varkappa_2\varkappa_3\cdots\varkappa_n}a_{11}a_{22}\cdots a_{nn}.\]

Nach der Bedeutung von \(\mu\), die aus \Go{or-eq-1204-24}{(24.)} und \Go{or-eq-1204-25}{(25.)} ersichtlich ist, können wir nun über \(\lambda_n\) \emph{definitiv} in solcher Art verfügen, daß \emph{hieraus wieder die Ungleichung} \Go{or-eq-1194-15}{(15.)} \emph{für \(D_n\)} hervorgeht. Wir brauchen dazu nur \(\lambda_n\) kleiner als die \(n-1\) Größen \(\lambda_m\lambda_{n-m}(m<n)\) derart zu wählen, daß
\[\lambda_{n-1}\geqq\lambda_n n\varkappa_2\varkappa_3\cdots\varkappa_n([\sqrt{n}]+1)^2([\sqrt{n\varkappa_2}]+1)^2\cdots([\sqrt{n\varkappa_2\cdots\varkappa_{n-1}}]+1)^2\]
ist. Die Klammer \([\ ]\) soll hier das bekannte Zeichen für größte Ganze vorstellen. Dieser Forderung für \(\lambda_n\) aber können wir immer entsprechen, weil der Ausdruck rechts hier nach der Art, wie \(\varkappa_2\), \(\ldots\) \(\varkappa_n\) von \(\lambda_n\) abhängen, gleichzeitig mit \(\lambda_n\) abnimmt und der Null zustrebt.

Bei dieser Bestimmungsweise von \(\lambda_n\) gilt nunmehr infolge der bisher herausgehobenen Ungleichungen \Go{or-eq-1168-I}{(I.)} \emph{in allen Fällen die Ungleichung} \Go{or-eq-1194-15}{(15.)} \emph{für \(D_n\).}

9. Indem wir auf den Zähler einer Größe \(q_h = D_h:D_{h-1}\) die Ungleichung \Go{or-eq-1196-16}{(16.)} bez. \Go{or-eq-1194-15}{(15.)}, auf den Nenner die Ungleichung
\NFolio{MK21}{237}\[D_{h-1}\leqq a_{11}a_{22}\cdots a_{h-1, h-1}\]
in Anwendung bringen, entsteht allgemein
\[q_h\geqq\lambda_h a_{hh} \quad (h = 1, 2, \ldots n),\]
und nun zeigt sich in der Tat leicht, daß eine endliche Anzahl unter den Ungleichungen \Go{or-eq-1168-I}{(I.)} angewiesen werden kann, welche alle übrigen dieser Ungleichungen zur Folge haben.

\emph{Wir setzen für jeden Wert \(l = 1, 2, \ldots n\) die folgenden Ungleichungen an:}
\[\EqKey{or-eq-1217-29}\lambda_n\zeta_n^2<1, \lambda_{n-1}\zeta_{n-1}^2<1, \ldots \lambda_l\zeta_l^2<1,\tag{29.}\]
\[\EqKey{or-eq-1217-30}\lambda_{l-1}\zeta_{l-1}^2<\frac{l-1}{4}, \lambda_{l-2}\zeta_{l-2}^2<\frac{l-2}{4}, \ldots \lambda_2\zeta_2^2<\frac{2}{4}, \lambda_1\zeta_1^2\leqq\frac{1}{4}\tag{30.}\]
\emph{mit den Ausdrücken}
\[\EqKey{or-eq-1217-31}\zeta_1 = x_1+\gamma_{12}x_2+\cdots+\gamma_{1n}x_n, \zeta_2 = x_2+\cdots+\gamma_{2n}x_n, \ldots \zeta_n = x_n\tag{31.}\]
\emph{und den Einschränkungen}
\[|\gamma_{hk}|\leqq\frac{1}{2}\frac{h!}{\lambda_h}.\tag{32.}\]
Es ist einleuchtend, daß diesen Bedingungen jedesmal nur eine \emph{endliche} Anzahl ganzzahliger Systeme \(x_1\), \(x_2\), \(\ldots\) \(x_n\) entsprechen können. \emph{Unter diesen wählen wir alle Systeme \(s_1^{(l)}\), \(s_2^{(l)}\), \(\ldots\) \(s_n^{(l)}\) aus, in welchen \(s_l^{(l)}\), \(s_{l+1}^{(l)}\), \(\ldots\) \(s_n^{(l)}\) keinen gemeinsamen Teiler \(>1\) haben, und fordern jedesmal die Bedingung} \Go{or-eq-1168-I}{(I.)} \emph{für die betreffenden Systeme.}

\emph{Die in solcher Weise bisher hervorgehobenen der Ungleichungen} \Go{or-eq-1168-I}{(I.)} \emph{ziehen dann notwendig die Gesamtheit dieser unendlich vielen Ungleichungen nach sich.}

In der Tat, es sei \(x_1 = s_1^{(l)}\), \(\ldots\) \(x_n = s_n^{(l)}\) ein ganzzahliges System, welches nicht zu den eben hervorgehobenen gehört und wobei \(s_l^{(l)}\), \(\ldots\) \(s_n^{(l)}\) keinen gemeinsamen Teiler \(>1\) haben. Alsdann bestehen dafür insbesondere mit den zu \(f\) gehörigen Ausdrücken \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_n\) \emph{nicht alle} Ungleichungen \Go{or-eq-1217-29}{(29.)}, \Go{or-eq-1217-30}{(30.)}.

Wir nehmen \emph{erstens} an, es sei dafür etwa \(\lambda_h\zeta_h^2\geqq 1\) und \(h\geqq l\). Dann folgt aus
\[f = q_1\zeta_1^2+q_2\zeta_2^2+\cdots+q_n\zeta_n^2\]
mit Rücksicht auf \(q_h\geqq\lambda_h a_{hh}\) und \(a_{hh}\geqq a_{ll}\) sofort \(f\geqq a_{ll}\).

Es seien \emph{zweitens} für das bezügliche System in \(f\) sämtliche Ungleichungen \Go{or-eq-1217-29}{(29.)} erfüllt, und es sei \(h(<l)\) der \emph{größte} Index, für den statt der in \Go{or-eq-1217-30}{(30.)} genannten Ungleichung vielmehr sich die Ungleichung \NFolio{MK21}{238}\(\lambda_h\zeta_h^2\geqq\frac{1}{4}h\) bezw. \(\zeta_1^2>\frac{1}{4}\), je nachdem \(h>1\) oder \(= 1\) ist, einstellt. Dann haben wir wegen \(q_h\geqq\lambda_h a_{hh}\) für das betreffende System \(x_1\), \(\ldots\) \(x_n\) jedenfalls
\[\EqKey{or-eq-1221-33}f(x_1, \ldots x_n)\geqq\frac{1}{4}(a_{11}+a_{22}+\cdots+a_{hh})+q_{h+1}\zeta_{h+1}^2+\cdots+q_n\zeta_n^2.\tag{33.}\]
Wir denken uns nun die Zahlen \(x_{h+1}\), \(\ldots\) \(x_n\) festgehalten, statt der Zahlen \(x_h\), \(x_{h-1}\), \(\ldots\) \(x_1\) aber, was offenbar möglich ist, nach einander solche ganze Zahlen \(x_h^*\), \(x_{h-1}^*\), \(\ldots\) \(x_1^*\) gewählt, daß die neuen dazugehörigen Ausdrücke \Go{or-eq-1217-31}{(31.)} die Bedingungen
\[\EqKey{or-eq-1221-34}-\frac{1}{2}\leqq\zeta_h^*\leqq\frac{1}{2}, -\frac{1}{2}\leqq\zeta_{h-1}^*\leqq\frac{1}{2}, \ldots -\frac{1}{2}\leqq\zeta_1^*\leqq\frac{1}{2}\tag{34.}\]
erfüllen. Wir haben damit ein modifiziertes ganzzahliges System \(x_1^*\), \(\ldots\) \(x_n^*\) erhalten, in welchem \(x_l^* = x_l\), \(\ldots\) \(x_n^* = x_n\) keinen gemeinsamen Teiler \(>1\) haben, und welches nunmehr \emph{allen} Bedingungen \Go{or-eq-1217-29}{(29.)}, \Go{or-eq-1217-30}{(30.)} genügt, für das wir also bereits \(f\geqq a_{ll}\) voraussetzen. Jetzt folgt aus \Go{or-eq-1221-33}{(33.)} und \Go{or-eq-1221-34}{(34.)}, da stets \(a_{kk}\geqq q_k\) ist,
\[f(x_1, \ldots x_n)\geqq f(x_1^*, \ldots x_n^*)\geqq a_{ll}.\]

10. Wir können unser Endergebnis folgendermaßen aussprechen:

\emph{Der reduzierte Raum \(B\) ist ein konvexer Kegel mit der Spitze im Nullpunkte \(f = 0\), der von einer endlichen Anzahl durch diesen Punkt laufender Ebenen begrenzt wird.}

\Head{\SecKey{18-s6}\HeadMark{18-h1224}{§ 6. Die Kanten des reduzierten Raumes}§ 6. Die Kanten des reduzierten Raumes.}
1. Im ganzen reduzierten Raume \(B\) gilt \(a_{11}\geqq 0\); \emph{die Punkte} darin, \emph{für welche \(a_{11}>0\) ist, entsprechen positiven Formen; die Punkte} darin, \emph{für welche \(a_{11} = 0\) ist}, erfüllen zugleich die Bedingungen \(a_{12} = 0\), \(a_{13} = 0\), \(\ldots\) \(a_{1n} = 0\) und \emph{bilden eine nur \(\frac{n(n-1)}{2}\)-fache Mannigfaltigkeit auf der Begrenzung von \(B\).}

Die zur Charakterisierung des reduzierten Raumes dienenden Ungleichungen haben eine jede die Gestalt
\[\sum m_{hk}a_{hk}\geqq 0,\tag{I, II.}\]
worin die \(m_{hk}\) gewisse gegebene numerische Koeffizienten vorstellen. Daraus geht hervor:

\emph{Ist \(f\) eine reduzierte Form, so ist auch jedes Produkt \(cf\), wo \(c\) einen} \NFolio{MK21}{239}\emph{positiven Faktor vorstellt, sind \(f\) und \(g\) zwei reduzierte Formen, so ist auch jede Verbindung \((1-t)f+tg\), wo \(0<t<1\) ist, eine reduzierte Form.}

2. Die allgemeinen Prinzipien über lineare Ungleichungen, welche ich in meiner „\emph{Geometrie der Zahlen}“ § 19 dargelegt habe, ergeben folgende Aufschlüsse über die zur Definition des Raumes \(B\) \emph{wirklich notwendigen} von den sämtlichen Ungleichungen \Go{or-eq-1168-I}{(I.)} und \Go{or-eq-1168-II}{(II.)}.

Wir wollen eine nicht identisch verschwindende reduzierte Form \(\varphi\) eine \emph{Kantenform} des reduzierten Raumes nennen, \emph{wenn es nicht möglich ist, \(\varphi\) als Summe zweier reduzierten Formen darzustellen}, die weder identisch verschwinden, noch positive Vielfache von einander sind.

\emph{Eine Kantenform ist vollständig zu charakterisieren als eine reduzierte Form, für welche unter den Ungleichungen} (I, II.) \emph{irgend \(\frac{n(n+1)}{2}-1\) solche, deren linke Seiten linear unabhängige Funktionen der \(a_{hk}\) sind, mit dem Zeichen \(=\) erfüllt sind.}

Gelten uns die Formen, die Vielfache von einander sind, als \emph{nicht wesentlich verschieden}, so gibt es \emph{nur eine endliche Anzahl wesentlich verschiedener Kantenformen.} Die Strahlen vom Nullpunkte nach ihnen bilden die \emph{Kanten} des reduzierten Raumes.

\emph{Von den Ungleichungen} (I, II.) \emph{ist zur Definition des reduzierten Raumes nur jede solche wesentlich, die mit dem Zeichen \(=\) eine Ebene liefert, welche \(\frac{n(n+1)}{2}-1\) unabhängige Kanten des reduzierten Raumes aufnimmt}, d. h. solche \(\frac{n(n+1)}{2}-1\) Kanten, durch die sich nur eine einzige Ebene legen läßt. \emph{Die so charakterisierten Ungleichungen bestimmen die Wände des reduzierten Raumes. Alle übrigen Ungleichungen} (I, II.) \emph{können bei der Definition des reduzierten Raumes} als aus diesen Ungleichungen folgend \emph{fortgelassen werden.}

3. Wir greifen \emph{auf jeder Kante} des reduzierten Raumes \emph{eine Form} heraus, \emph{etwa diejenige, für welche der erste von Null verschiedene unter den Koeffizienten \(a_{11}\), \(a_{22}\), \(\ldots\) \(a_{nn}\) den Wert \(1\) hat.} Wir erhalten auf diese Weise eine endliche Anzahl völlig bestimmter Formen \(\varphi_1\), \(\varphi_2\), \(\ldots\) \(\varphi_r\). Indem der reduzierte Raum ein konvexer Kegel vom Nullpunkte aus ist, besteht alsdann der Satz:

\emph{Jede reduzierte Form \(f\) läßt sich} (auf eine oder auf unendlich viele Weisen) \emph{in die Gestalt}
\[\EqKey{or-eq-1234-35}f = c_1\varphi_1+c_2\varphi_2+\cdots+c_r\varphi_r\tag{35.}\] \NFolio{MK21}{240}\emph{mit Koeffizienten \(c_1\), \(c_2\), \(\ldots\) \(c_r\), die sämtlich \(\geqq 0\) sind, setzen, und umgekehrt ist jede Form, die sich in dieser Weise darstellen läßt, eine reduzierte.}

\Head{\SecKey{18-s7}\HeadMark{18-h1235}{§ 7. Die Nachbarkammern des reduzierten Raumes}§ 7. Die Nachbarkammern des reduzierten Raumes.}
Wir beweisen in betreff der reduzierten Formen noch den Satz:

\emph{Die ganzzahligen Substitutionen von der Determinante \(\pm 1\), welche fähig sind, positive reduzierte Formen wieder in reduzierte Formen überzuführen, existieren nur in endlicher Anzahl.}

Wir können diesen Satz auch folgendermaßen aussprechen:

\emph{Im Gebiete der positiven Formen grenzt der reduzierte Raum nur an eine endliche Anzahl von den äquivalenten Kammern an.}

1. Es sei \(S\):
\[x_h = s_{h1}y_1+s_{h2}y_2+\cdots+s_{hn}y_n \quad (h = 1, 2, \ldots n)\]
eine unimodulare ganzzahlige Substitution, welche
\[f = \sum a_{hk}x_hx_k \text{ in } g = \sum b_{hk}x_hx_k\Sic{78}\]
überführt, wobei beide Formen reduziert sind und \(a_{11}>0\) ist.

Wir haben dabei
\[\EqKey{or-eq-1241-36}f(s_{1k}, s_{2k}, \ldots s_{nk}) = b_{kk} \quad (k = 1, 2, \ldots n).\tag{36.}\]
Ist die \emph{letzte} der Zahlen \(s_{1k}\), \(s_{2k}\), \(\ldots\) \(s_{nk}\), die \emph{von Null verschieden} ist, \(s_{hk}\), so ergibt sich, da ihr absoluter Betrag mindestens 1 sein muß, bei Gebrauch der früheren Bezeichnungen \(q_h\) in bezug auf \(f\):
\[b_{kk}\geqq q_h\geqq\lambda_h a_{hh}\geqq\lambda_n a_{hh}.\]

2. Daraus schließen wir zunächst, daß \emph{für jeden Index \(l\) durchaus}
\[b_{ll}\geqq\lambda_n a_{ll} \quad (l = 1, 2, \ldots n)\]
sein muß.\Fn{Eine ähnliche Überlegung findet sich bei \emph{C. Jordan}, Journ. de l'École polyt. t. XXIX, cahier 48, p. 127.}

Denn hätte man für einen Index \(l\):
\[b_{ll}<\lambda_n a_{ll},\]
so würde daraus weiter
\NFolio{MK21}{241}\[b_{11}\leqq b_{22}\leqq\cdots\leqq b_{ll}<\lambda_n a_{ll}\leqq\lambda_n a_{l+1, l+1}\leqq\cdots\leqq\lambda_n a_{nn}\]
hervorgehen und daher könnte keine Größe
\[s_{hk}(h = l, l+1, \ldots n; k = 1, 2, \ldots l)\]
in ihrer, der \(k\)-ten Vertikalreihe die letzte von Null verschiedene Zahl sein, d. h. diese Größen müßten \emph{sämtlich Null} sein. Sie bilden aber in der Determinante der Substitution \(S\) die Elemente, die gleichzeitig in bestimmten \(l\) Vertikal- und \(n-l+1\) Horizontalreihen vorkommen, also wäre diese Determinante Null, während sie \(\pm 1\) sein sollte.

\emph{Ganz entsprechend} wird, weil auch \(g\) durch eine unimodulare ganzzahlige Substitution in \(f\) übergeht, \emph{stets}
\[\EqKey{or-eq-1244-37}a_{kk}\geqq\lambda_n b_{kk} \quad (k = 1, 2, \ldots n)\tag{37.}\]
sein.

3. Wir nehmen nun erstens an, \emph{für jeden Index \(k = 1, 2, \ldots n-1\)} fände sich \emph{stets}
\[\EqKey{or-eq-1245-38}b_{kk}\geqq\lambda_n a_{k+1, k+1},\tag{38.}\]
so folgt daraus vermöge \Go{or-eq-1244-37}{(37.)} allgemein
\[a_{kk}\geqq\lambda_n^2a_{k+1, k+1}\]
und weiter
\[a_{11}\geqq\lambda_n^{2k-2}a_{kk}\geqq\lambda_n^{2k-1}b_{kk} \quad (k = 1, 2, \ldots n).\]

Die zu den Zahlen \(x_1 = s_{1k}\), \(\ldots\) \(x_n = s_{nk}\) gehörenden Werte von \(\zeta_1\), \(\ldots\) \(\zeta_n\) erfüllen dann nach \Go{or-eq-1241-36}{(36.)} und da allgemein \(q_h\geqq\lambda_n a_{hh}\geqq\lambda_n a_{11}\) ist, die Ungleichung
\[\lambda_n^{2k}(\zeta_1^2+\zeta_2^2+\cdots+\zeta_n^2)\leqq 1,\]
und hieraus ist zu ersehen, daß für jede Vertikalreihe \(s_{1k}\), \(\ldots\) \(s_{nk}\) von \(S\) nur eine \emph{endliche} Anzahl ganzzahliger Systeme in Betracht kommen.

4. Ist die Annahme \Go{or-eq-1245-38}{(38.)} nicht immer zutreffend, so sei \emph{\(l\) der größte Index, wofür}
\[b_{l-1, l-1}<\lambda_n a_{ll} \quad (l\geqq 2)\tag{39.}\]
\emph{ist.} Wir haben dann nach einander \emph{viererlei} Umstände in Betracht zu ziehen.

\emph{Erstens} zeigt eine ähnliche Überlegung wie in 2., daß jedenfalls \emph{alle Koeffizienten}
\[s_{hk}(h = l, l+1, \ldots n; k = 1, 2, \ldots l-1)\] \NFolio{MK21}{242}\emph{Null} sind. Die Substitution \(S\) kann also geschrieben werden:
\[\begin{aligned} x_h &= s_{h1}y_1+\cdots+s_{h, l-1}y_{l-1}+s_{hl}y_l+\cdots+s_{hn}y_n \quad (h<l), \\ x_h &= s_{hl}y_l+\cdots+s_{hn}y_n \quad (h\geqq l). \end{aligned}\]

Jetzt ist
\[x_h = s_{h1}y_1+\cdots+s_{h, l-1}y_{l-1} \quad (h = 1, 2, \ldots l-1)\]
eine unimodulare ganzzahlige Substitution von \(l-1\) Variabeln, und durch sie geht die positive Form
\[f(x_1, \ldots x_{l-1}, 0, \ldots 0) \text{ in } g(y_1, \ldots y_{l-1}, 0, \ldots 0)\]
über, wobei beide Formen reduzierte von \(l-1\) Variabeln sind. Nehmen wir den zu beweisenden Satz, der für Formen von einer Variable evident ist, als bereits bewiesen für Formen mit weniger als \(n\) Variabeln an, so kommen danach \emph{zweitens für die Koeffizienten}
\[s_{hk}(h = 1, 2, \ldots l-1; k = 1, 2, \ldots l-1)\]
\emph{nur eine endliche Anzahl von Systemen} in Betracht.

Unsere Annahme über die Zahl \(l\) schließt in sich, daß, falls \(l<n\) ist, die Beziehungen
\[b_{kk}\geqq\lambda_n a_{k+1, k+1} \quad (k = l, l+1, \ldots n-1)\]
gelten, woraus wir vermöge \Go{or-eq-1244-37}{(37.)} weiter
\[a_{kk}\geqq\lambda_n^2a_{k+1, k+1} \quad (k = l, l+1, \ldots n-1)\]
und sodann
\[a_{ll}\geqq\lambda_n^{2k-2l}a_{kk}\geqq\lambda_n^{2k-2l+1}b_{kk} \quad (k = l, l+1, \ldots n-1, n)\]
entnehmen; letztere Beziehung besteht auch für \(l = n\), \(k = n\).

Die Gleichung \Go{or-eq-1241-36}{(36.)} für \(b_{kk}\) liefert daraufhin für die zu \(s_{lk}\), \(s_{l+1, k}\), \(\ldots\) \(s_{nk}\) gehörenden Werte \(\zeta_l\), \(\zeta_{l+1}\), \(\ldots\) \(\zeta_n\) die Relation
\[\lambda_n^{2k-2l+2}(\zeta_l^2+\zeta_{l+1}^2+\cdots+\zeta_n^2)\leqq 1.\]
Hieraus ist \emph{drittens} zu ersehen, daß \emph{für die Zahlen}
\[s_{hk}(h = l, l+1, \ldots n; k = l, l+1, \ldots n)\]
\emph{nur eine endliche Anzahl von Systemen} in Betracht kommen.

Endlich muß \(g\) als reduzierte Form insbesondere allen Ungleichungen
\[g(y_1, \ldots y_{l-1}, e_l^{(k)}, \ldots e_n^{(k)})\geqq b_{kk} \quad (k = l, l+1, \ldots n)\] \NFolio{MK21}{243}genügen, in welchen \(e_k^{(k)} = 1\), die anderen Zahlen \(e_h^{(k)} = 0\) und \(y_1\), \(\ldots\) \(y_{l-1}\) beliebige ganze Zahlen sind. Diese Ungleichungen kommen nach der bereits festgestellten besonderen Gestalt der Substitution \(S\) auf die sämtlichen Ungleichungen
\[f(x_1, \ldots x_{l-1}, s_{lk}, \ldots s_{nk})\geqq f(s_{1k}, \ldots s_{l-1, k}, s_{lk}, \ldots s_{nk}) \quad (k = l, l+1, \ldots n)\]
für beliebige ganze Zahlen \(x_1\), \(\ldots\) \(x_{l-1}\) hinaus.

Eine ähnliche Überlegung, wie sie am Schlusse von \Go{or-18-s5}{§ 5} zur Anwendung kam, ergibt nun, daß hiernach die zu \(s_{1k}\), \(\ldots\) \(s_{nk}(k\geqq l)\) gehörenden Verbindungen \(\zeta_{l-1}\), \(\ldots\) \(\zeta_1\) jedenfalls die Bedingungen
\[\frac{1}{4}(q_1+\cdots+q_h)\geqq q_1\zeta_1^2+\cdots+q_h\zeta_h^2 \quad (h = l-1, \ldots 1)\]
und umsomehr die Bedingungen
\[\lambda_n\zeta_{l-1}^2\leqq\frac{l-1}{4}, \ldots \lambda_n\zeta_1^2\leqq\frac{1}{4}\]
erfüllen, und hiernach kommen \emph{viertens} auch \emph{für die Zahlen}
\[s_{hk}(h = 1, 2, \ldots l-1; k = l, l+1, \ldots n)\]
\emph{nur eine endliche Anzahl von Systemen} in Betracht.

Damit ist der zu führende Nachweis in allen Punkten erbracht.

\Head{\SecKey{18-s8}\HeadMark{18-h1255}{§ 8. Die Determinantenfläche}§ 8. Die Determinantenfläche.}
Der Raum der positiven Formen wird von der \emph{Flächenschar} \(D(f) = \text{const.}\) durchzogen, deren einzelne Flächen jedesmal alle Formen \(f\) zu einem und dem nämlichen positiven Determinantenwert aufnehmen. Alle Flächen dieser Schar sind unter einander ähnlich und ähnlich gelegen vom Nullpunkte aus, sodaß es für die meisten Zwecke genügt, von ihnen etwa die eine Fläche \(D(f) = 1\) in Betracht zu ziehen.

Wir beweisen hier folgenden Satz:

\emph{Sind \(f\) und \(g\) zwei verschiedene positive Formen von der Determinante \(1\) und ist \(t\) ein beliebiger Wert \(>0\) und \(<1\), so hat die gleichfalls positive Form \((1-t)f+tg\) stets eine Determinante \(>1\).}

Wir können bekanntlich (sowie von den Formen \(f\) und \(g\) auch nur eine positiv ist) immer eine \emph{lineare Transformation} von der Determinante 1 \emph{mit} \NFolio{MK21}{244}\emph{lauter reellen Koeffizienten} finden, \emph{wodurch \(f\) und \(g\) gleichzeitig in Aggregate}
\[\alpha_1z_1^2+\alpha_2z_2^2+\cdots+\alpha_nz_n^2, \beta_1z_1^2+\beta_2z_2^2+\cdots+\beta_nz_n^2\]
\emph{übergehen}, welche nur die Quadrate der neuen Variabeln enthalten. Die Determinante der Verbindung \((1-t)f+tg\) gewinnt dann allgemein den Produktausdruck
\[\Delta(t) = (\alpha_1+t(\beta_1-\alpha_1))(\alpha_2+t(\beta_2-\alpha_2))\cdots(\alpha_n+t(\beta_n-\alpha_n)),\]
und nach Voraussetzung ist
\[\Delta(0) = \alpha_1\alpha_2\cdots\alpha_n = 1, \quad \Delta(1) = \beta_1\beta_2\cdots\beta_n = 1.\]

Nun erhalten wir
\[\frac{d^2\log\Delta(t)}{dt^2} = -\left(\frac{\beta_1-\alpha_1}{\alpha_1+t(\beta_1-\alpha_1)}\right)^2-\cdots-\left(\frac{\beta_n-\alpha_n}{\alpha_n+t(\beta_n-\alpha_n)}\right)^2.\]
Dieser Ausdruck fällt danach im ganzen Intervalle \(0\leqq t\leqq 1\) stets \(<0\) aus, d. h. \emph{die Kurve \(u = \log\Delta(t)\) in einer \(t\), \(u\)-Ebene ist im Bereich \(0\leqq t\leqq 1\) stets konvex von der \(t\)-Achse fort.} Mithin ist diese Funktion \(u\), da sie an den zwei Endpunkten des Intervalls \(= 0\) ist, im Innern desselben durchweg \(>0\), also ist hier stets \(\Delta(t)>1\), was zu zeigen war.

Setzen wir
\[c(1-t)\alpha_h = a_h, ct\beta_h = b_h \quad (h = 1, 2, \ldots n),\]
wo \(c\) ein positiver Faktor sei, so kommt die in betreff des Ausdrucks \(\Delta(t)\) bewiesene Ungleichung auf den Satz hinaus:

\emph{Sind \(a_1\), \(a_2\), \(\ldots\) \(a_n\) und \(b_1\), \(b_2\), \(\ldots\) \(b_n\) lauter positive Größen, ohne daß man gerade \(a_1:a_2:\ldots:a_n = b_1:b_2:\ldots:b_n\) hat, so gilt stets die Beziehung}
\[\sqrt[n]{(a_1+b_1)(a_2+b_2)\ldots(a_n+b_n)}>\sqrt[n]{a_1a_2\ldots a_n}+\sqrt[n]{b_1b_2\ldots b_n}.\]

Das über die Fläche \(D(f) = 1\) gefundene Resultat können wir auch folgendermaßen ausdrücken:

\emph{Konstruiert man in irgend einem Punkte der Determinantenfläche \(D(f) = 1\), welcher einer positiven Form \(f\) entspricht, die Tangentialebene an diese Fläche, so liegt im ganzen Bereiche der positiven Formen diese Fläche, abgesehen vom Berührungspunkte, vollständig auf der dem Nullpunkte abgewandten Seite der Ebene.}

Indem wir diese Lage der Tangentialebene an \(D(f) = \text{const.}\) durch einen Punkt \(f\) in bezug auf irgend einen zweiten Punkt \(g\) der Fläche in \NFolio{MK21}{245}eine Formel fassen, kommen wir auf Grund der schon oben verwandten gleichzeitigen Transformation von \(f\) und \(g\) in Aggregate von Quadraten zu
\[\EqKey{or-eq-1265-40}\frac{1}{n}\left(\frac{\beta_1}{\alpha_1}+\frac{\beta_2}{\alpha_2}+\cdots+\frac{\beta_n}{\alpha_n}\right)>\sqrt[n]{\frac{\beta_1\beta_2\cdots\beta_n}{\alpha_1\alpha_2\ldots\alpha_n}},\tag{40.}\]
d. i. einfach zu der bekannten \emph{Ungleichung zwischen dem arithmetischen und geometrischen Mittel von \(n\) positiven}, nicht lauter gleichen \emph{Größen.}

Kürzer können wir den Charakter der Fläche \(D(f) = 1\) noch dahin schildern:

\emph{Die Determinantenfläche \(D(f) = 1\) ist im Gebiete der positiven Formen überall konvex nach dem Nullpunkte zu.}

\Head{\SecKey{18-s9}\HeadMark{18-h1268}{§ 9. Das Problem der dichtesten gitterförmigen Lagerung von Kugeln}§ 9. Das Problem der dichtesten gitterförmigen Lagerung von Kugeln.}
1. Für den Koeffizienten \(a_{11}\) einer positiven reduzierten Form \(f\) haben wir stets
\[f(x_1, x_2, \ldots x_n)\geqq a_{11},\]
wenn \(x_1\), \(x_2\), \(\ldots\) \(x_n\) ganze Zahlen ohne gemeinsamen Teiler \(>1\) sind, und diese Ungleichung überträgt sich sofort auf beliebige Systeme von ganzen Zahlen \(x_1\), \(x_2\), \(\ldots\) \(x_n\), die nur nicht sämtlich Null sind. Danach ist \(a_{11}\) \emph{die kleinste durch die Form \(f\) mittels ganzer, nicht sämtlich verschwindender Zahlen darstellbare Größe.} Wir nennen diese Größe das \emph{Minimum der Form \(f\)} und schreiben sie \(M(f)\); sie ist (wie die ganze reduzierte Form) offenbar eine \emph{Invariante der Klasse \(f\).}

2. Aus den Ungleichungen \Go{or-eq-1190-14}{(14.)} und \Go{or-eq-1194-15}{(15.)} in \Go{or-18-s5}{§ 5} (nach der Größenfolge von \(a_{11}\), \(a_{22}\), \(\ldots\) \(a_{nn}\) und der oberen Begrenzung ihres Produktes mit Rücksicht auf die Determinante) entnehmen wir
\[\EqKey{or-eq-1270-41}D(f)\geqq\lambda_n(M(f))^n.\tag{41.}\]
\emph{Danach überschreitet \(\frac{M(f)}{\sqrt[n]{D(f)}}\) niemals eine gewisse nur von \(n\) abhängende Grenze.}

Es ist nun durch \emph{Hermite} die Frage nach dem \emph{präzisen Maximum} der Werte dieses Quotienten gestellt worden.

\emph{Korkine} und \emph{Zolotareff}\Fn{Mathem. Ann. Bd. 6 und Bd. 11.} definierten:

\NFolio{MK21}{246}\emph{Eine positive quadratische Form \(f\) mit \(n\) Variabeln soll eine extreme Form (ihre Klasse eine extreme Klasse) heißen, wenn bei den infinitesimalen Variationen der Form der Quotient \(M(f):\sqrt[n]{D(f)}\) niemals zunimmt.}

Da wir bei den Variationen durch bloße Multiplikation der variierten Form mit passendem Faktor den Wert des Minimums konstant erhalten können, so dürfen wir auch sagen:

\emph{Eine positive Form ist extrem, wenn bei keiner infinitesimalen Variation der Form, welche das Minimum ungeändert läßt, die Determinante abnehmen kann.}

3. Den extremen Formenklassen kommt eine \emph{bemerkenswerte geometrische Bedeutung} zu.

Bringen wir eine positive quadratische Form \(f(x_1, x_2, \ldots x_n)\) auf die Gestalt
\[f=\xi_1^2+\xi_2^2+\cdots+\xi_n^2,\]
so daß \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) \(n\) reelle lineare Formen in \(x_1\), \(x_2\), \(\ldots\) \(x_n\) sind, und deuten \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) als rechtwinklige Koordinaten in einem Raume \(\mathfrak{R}_n\) von \(n\) Dimensionen, so können wir \(f\leqq 1\) als eine \(n\)-dimensionale \emph{Kugel} vom Radius 1 in diesem Raume bezeichnen. Ihr Volumen in \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) ist
\[\gamma_n=\frac{\pi^{\frac{n}{2}}}{\Gamma\left(1+\frac{n}{2}\right)}.\]

Die Punkte \(x_1=m_1\), \(x_2=m_2\), \(\ldots\) \(x_n=m_n\), welche ganzzahligen Werten \(m_1\), \(m_2\), \(\ldots\) \(m_n\) entsprechen, bilden in dem Raume \(\mathfrak{R}_n\) ein \emph{parallelepipedisches Punktsystem (Gitter)} mit der \emph{Dichtigkeit} \(\frac{1}{\sqrt{D(f)}}\). Nämlich \emph{die einzelnen Parallelepipede}
\[m_h-\frac{1}{2}\leqq x_h\leqq m_h+\frac{1}{2} \quad (h=1, 2, \ldots n)\]
mit diesen Punkten als Mittelpunkten \emph{erfüllen} in ihrer Gesamtheit \emph{den Raum \(\mathfrak{R}_n\) lückenlos}, sind unter einander kongruent \emph{und enthalten jedesmal je einen Gitterpunkt bei einem Volumen je \(=\sqrt{D(f)}\).}

\emph{Die \(n\)-dimensionalen Kugeln vom Radius \(\frac{1}{2}\sqrt{M(f)}\) um diese einzelnen Gitterpunkte werden} nun, nach der Bedeutung von \(M(f)\), \emph{derart liegen, daß sie unter einander nur in Punkten der Begrenzung zusammenstoßen.} Infolgedessen wird insbesondere
\NFolio{MK21}{247}\[\gamma_n\left(\frac{1}{2}\sqrt{M(f)}\right)^n<\sqrt{D(f)} \tag{42.}\]
gelten, eine Ungleichung, die den Charakter der Ungleichung \Go{or-eq-1270-41}{(41.)} trägt, aber jener vorzuziehen sein wird, wie \(\lambda_n\) in \Go{or-18-s5}{§ 5} festgesetzt wurde.

Halten wir nun die Bedeutung der Koordinaten \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) in \(\mathfrak{R}_n\) fest und variieren die Koeffizienten von \(f\) derart, daß \(M(f)\) \emph{unverändert} bleibt, so bleiben diese Kugeln hier in ihrer Größe sowie in dem Charakter, nicht in einander einzudringen, erhalten, es ändert sich nur das parallelepipedische Gitter ihrer Mittelpunkte.

\emph{Die Frage nach} dem Maximum von \(M(f):\sqrt[n]{D(f)}\) oder \emph{den extremen Formenklassen ist} danach, geometrisch gefaßt, \emph{gleichbedeutend mit der Frage nach den dichtesten gitterförmigen Lagerungen von lauter gleichen Kugeln im Raume von \(n\) Dimensionen.}

\Head{\SecKey{18-s10}\HeadMark{18-h1282}{§ 10. Bestimmung der extremen Formenklassen}§ 10. Bestimmung der extremen Formenklassen.}
Eine Reihe interessanter Eigenschaften der extremen Klassen haben bereits \emph{Korkine} und \emph{Zolotareff} nachgewiesen. Auf Grund der hier entwickelten Reduktionsmethode der positiven Formen läßt sich die Theorie der extremen Formen in sehr befriedigender Weise zum Abschluß bringen.

1. Ich bezeichne eine reduzierte Form als eine \emph{extreme Form in bezug auf den reduzierten Raum}, wenn bei allen denjenigen infinitesimalen Variationen der Form, \emph{wobei die Form im reduzierten Raume verbleibt}, der Quotient \(\frac{M(f)}{\sqrt[n]{D(f)}}\) niemals zunimmt.

2. Ist \(f\) eine positive Form und legen wir an die durch \(f\) laufende Determinantenfläche \(D(f)=\text{const.}\) im Punkte \(f\) die Tangentialebene, so läßt nach dem Satze in \Go{or-18-s8}{§ 8} diese Ebene die Fläche im Gebiete der positiven Formen (und vom Punkte \(f\) selbst abgesehen) ganz auf der dem Nullpunkte abgewandten Seite liegen. \emph{Also nimmt in dieser Tangentialebene beim Fortgang vom Punkte \(f\) aus die Determinante stets ab.}

3. Wenn nun \(f\) \emph{reduziert} ist, \emph{aber nicht} gerade \emph{eine Kantenform} des reduzierten Raumes vorstellt, so können wir \(f\) als Summe zweier positiven reduzierten Formen \(\varphi\), \(\psi\) darstellen, die nicht Vielfache von einander sind. Es seien dann \(\varphi^*\), \(\psi^*\) diejenigen Vielfachen von \(\varphi\), \(\psi\), welche in die genannte Tangentialebene fallen, so liegt \(f\) \emph{innerhalb} der geradlinigen Strecke von \NFolio{MK21}{248}\(\varphi^*\) nach \(\psi^*\). Nun \emph{wächst entweder} beim Fortgang von \(f\) aus \emph{nach einer Seite dieser Strecke hin der Koeffizient \(a_{11}\), oder er ist auf dieser ganzen Strecke konstant}, also wäre es immer möglich, \(f\) so zu variieren, daß \(D(f)\) abnimmt und gleichzeitig \(M(f)\) nicht abnimmt, mithin \(M(f):\sqrt[n]{D(f)}\) wächst, und \(f\) wäre jedenfalls keine extreme Form in bezug auf den reduzierten Raum.

Wir erhalten demnach das Resultat:

\emph{Eine extreme Form in bezug auf den reduzierten Raum kann nur eine Kantenform in diesem Raume sein.}

4. Jetzt sei \(f=(a_{hk})\) eine positive Kantenform des reduzierten Raumes und extrem in bezug auf diesen Raum, und wir legen wieder die Determinantenfläche durch \(f\) und daran die Tangentialebene im Punkte \(f\). Ist \(g=(b_{hk})\) eine beliebige \emph{andere positive Kantenform} dieses Raumes und \(cg\) dasjenige Multiplum von \(g\), welches in jene Tangentialebene fällt, so darf beim Fortgang auf der geradlinigen Strecke von \(f\) nach \(cg\) hin das Minimum weder zunehmen noch konstant bleiben, d. h. während
\[c\sum\frac{\partial D(f)}{\partial a_{hk}}b_{hk}=nD(f)\]
ist, muß gleichzeitig \(cb_{11}<M(f)=a_{11}\) sein, oder also \emph{es muß}
\[\EqKey{or-eq-1289-43}\frac{1}{nD(f)}\sum\frac{\partial D(f)}{\partial a_{hk}}b_{hk}>\frac{b_{11}}{a_{11}} \tag{43.}\]
\emph{sein.}

5. \emph{Erfüllt} andererseits \emph{eine positive Kantenform \(f\) des reduzierten Raumes in bezug auf jede andere positive Kantenform \(g\) dieses Raumes die vorstehende Bedingung} \Go{or-eq-1289-43}{(43.)}, \emph{so ist in der Tat \(f\) eine extreme Form in bezug auf den reduzierten Raum.}

Denn für jede nicht wesentlich positive Kantenform \(g\) des reduzierten Raumes gilt diese Ungleichung \Go{or-eq-1289-43}{(43.)} ohne weiteres (vergl. die Ungleichung \Go{or-eq-1265-40}{(40.)}); für \(f\) selbst an Stelle von \(g\) gilt die aus \Go{or-eq-1289-43}{(43.)} durch Änderung des Zeichens \(>\) in \(=\) hervorgehende Beziehung; und nach der in \Go{or-eq-1234-35}{(35.)} gefundenen Darstellung jeder beliebigen reduzierten Form als Aggregat \(\sum cg\) aus Kantenformen würde dann diese Ungleichung \Go{or-eq-1289-43}{(43.)} überhaupt für jede beliebige reduzierte Form \(g\) hervorgehen, die nicht ein bloßes Vielfaches von \(f\) ist.

\NFolio{MK21}{249}In dieser Allgemeinheit aber besagt die Ungleichung \Go{or-eq-1289-43}{(43.)} in der Tat, daß bei jeder infinitesimalen Variation von \(f\), wobei die variierte Form im reduzierten Raume verbleibt und auch nicht bloß auf dem Strahle vom Nullpunkte aus durch \(f\) sich bewegt, die Größe \(\frac{M(f)}{\sqrt[n]{D(f)}}\) stets abnimmt.

6. \emph{Soll nun eine Klasse \(f\) eine extreme sein, so ist jedenfalls notwendig, daß jede einzelne in der Klasse vorhandene reduzierte Form eine extreme Form in bezug auf den reduzierten Raum ist.} Es gilt aber auch die Umkehrung hiervon und erlangen wir damit folgendes Charakteristikum der extremen Klassen:

\emph{Eine positive Formenklasse \(f\) ist nur dann und immer dann eine extreme Klasse, wenn jede einzelne reduzierte Form der Klasse eine extreme Form in bezug auf den reduzierten Raum ist.}

In der Tat, es sei für die Klasse einer positiven Form \(f=\sum a_{hk}x_hx_k\) die hier genannte Bedingung erfüllt. Wir bestimmen \emph{jede existierende unimodulare ganzzahlige Substitution \(S\), welche \(f\) in eine reduzierte Form überführt.} Wir bestimmen weiter jedesmal für die sich durch die Substitution \(S\) ergebende reduzierte Form \(g=\sum b_{hk}y_hy_k\) eine positive Größe \(\varepsilon_S\) folgender Art: Das Gebiet aller Formen \(g^*=\sum(b_{hk}+\varepsilon_{hk})y_hy_k\), für welche alle Beträge \(|\varepsilon_{hk}|<\varepsilon_S\) sind, soll, soweit es in den reduzierten Raum hineinfällt, dort nur solche Seitenwände dieses Raumes treffen, die auch \(g\) enthalten, und, außer auf der Kante vom Nullpunkte durch \(g\), überall kleinere Werte der Funktion \(M(f):\sqrt[n]{D(f)}\) als im Punkte \(g\) darbieten.

Wir ermitteln endlich eine positive Größe \(\delta\) derart, daß alle Formen \(\sum\delta_{hk}x_hx_k\), wobei die Beträge \(|\delta_{hk}|<\delta\) sind, durch die Substitutionen \(S\) nur in solche Formen \(\sum\varepsilon_{hk}y_hy_k\) übergehen, in denen dann die Beträge \(|\varepsilon_{hk}|<\varepsilon_S\) sind.

Alsdann kann der ganze Bereich der durch \(f^*=\sum(a_{hk}+\delta_{hk})x_hx_k\) mit den Bedingungen \(|\delta_{hk}|<\delta\) dargestellten Formen in den einzelnen, mit dem reduzierten Raume \(B\) äquivalenten Kammern \(B_{S^{-1}}\), denen \(f\) angehört, immer nur solche Wände treffen, die auch \(f\) enthalten, und kann daher nicht aus diesen Kammern \(B_{S^{-1}}\) heraustreten. Es gibt daher zu jeder solchen Form \(f^*\) wenigstens eine von den Substitutionen \(S\), welche sie gleichzeitig mit \(f\) in eine reduzierte Form überführt, und danach wird in diesem ganzen Bereiche, außer auf dem vom Nullpunkte aus durch \(f\) gehenden Strahl, die Funktion \(M(f):\sqrt[n]{D(f)}\) stets kleiner als in \(f\) sein.

\NFolio{MK21}{250}7. Diejenigen positiven Kantenformen auf der Fläche \(D(f)=1\), welche den allergrößten Wert von \(a_{11}\) haben, repräsentieren notwendig extreme Klassen und bestimmen die \emph{präzise obere Grenze aller Werte von \(M(f):\sqrt[n]{D(f)}\).}

\Head{\SecKey{18-s11}\HeadMark{18-h1299}{§ 11. Die binären, ternären, quaternären Formen}§ 11. Die binären, ternären, quaternären Formen.}
Auf Grund der Ergebnisse des \Go{or-18-s5}{§ 5} und \Go{or-18-s6}{§ 6} können wir für jeden Wert \(n\) die Seitenwände und die Kanten des reduzierten Raumes angeben und können wir nunmehr auch alle extremen Formenklassen ermitteln.

1. Man findet beispielsweise, \emph{daß in den Fällen \(n=2, 3, 4\) bereits diejenigen Ungleichungen}
\[f(s_1, s_2, \ldots s_n)\geqq a_{ll} \quad (l=1, 2 \ldots n),\]
\emph{worin \(s_l=1\) und die übrigen Zahlen \(s_h=\pm 1\) oder zum Teil \(=0\) sind, alle übrigen der Ungleichungen} \Go{or-eq-1168-I}{(I.)} \emph{nach sich ziehen.}

Nämlich aus diesen besonderen Ungleichungen läßt sich dann bereits \emph{allgemein}
\[f(m_1, m_2, \ldots m_n)\geqq a_{ll}\]
\emph{für jedes beliebige System von ganzen Zahlen \(m_1\), \(m_2\), \(\ldots\) \(m_n\), wobei \(m_l\), \(m_{l+1}\), \(\ldots\) \(m_n\) nicht sämtlich Null sind}, erschließen.

Da wir uns vorbehalten können, von den Substitutionen
\[x_1=\pm y_1, \quad x_2=\pm y_2, \ldots x_n=\pm y_n\]
Gebrauch zu machen, genügt es, die hiermit behauptete Tatsache für den Fall einzusehen, daß \(m_1\), \(m_2\), \(\ldots\) \(m_n\) sämtlich \(\geqq 0\) sind. Andererseits dürfen wir bei dem Nachweis dieser engeren Tatsache die entsprechenden Ungleichungen für die kleineren Werte des \(n\) bereits als sichergestellt annehmen, sodaß wir überhaupt nur noch Werte \(m_1\), \(m_2\), \(\ldots\) \(m_n\), die sämtlich \(>0\) sind, und dabei den Index \(l=n\) in Betracht zu ziehen brauchen.

Unter den positiven Werten \(m_1\), \(m_2\), \(\ldots\) \(m_n\) sei \(m_j\) der \emph{letzte von kleinstem Betrage.} Wir setzen \(u_h=m_j\), wenn \(h\gtrless j\) ist, und \(u_j=0\), dabei wird immer
\[m_h-u_h\geqq 0, \quad m_n-u_n>0\]
sein, und die \(n\) Argumente \(m_h-u_h\) erscheinen gegenüber den Argumenten \(m_h\) verringert bis auf eines, das unverändert geblieben ist. Nun haben wir:
\NFolio{MK21}{251}\[\begin{aligned} &f(m_1, m_2, \ldots m_n)-f(m_1-u_1, m_2-u_2, \ldots m_n-u_n) \\ &=m^2\Sic{79}(f(1, 1, \ldots 1)-a_{jj})+2\sum_{h\gtrless j}(m_h-m_j)m_j\sum_{k\gtrless j}a_{hk}, \end{aligned}\]
und die rechte Seite hier erweist sich durch \(f(1, 1, \ldots 1)\geqq a_{jj}\) und durch die Ungleichungen \(a_{hh}+2a_{hk}\geqq 0\) in Anbetracht von \(n\leqq 4\) als \(\geqq 0\), sodaß
\[f(m_1, m_2, \ldots m_n)\geqq f(m_1-u_1, m_2-u_2, \ldots m_n-u_n)\]
folgt. Damit ist hier eine Rekursionsformel gewonnen, die durch einen Induktionsschluß sofort den verlangten Beweis liefert.

2. Stellen wir eine Form \(f\) durch das quadratische Schema ihrer Koeffizienten dar, \emph{so sind in den Fällen \(n=2, 3, 4\) die positiven Kantenformen mit \(M(f)=2\):}
\[\begin{vmatrix} 2, & 1 \\ 1, & 2 \end{vmatrix}, \quad \begin{vmatrix} 2, & 1, & 1 \\ 1, & 2, & 1 \\ 1, & 1, & 2 \end{vmatrix}, \quad \begin{vmatrix} 2, & 1, & 1, & 1 \\ 1, & 2, & 1, & 1 \\ 1, & 1, & 2, & 1 \\ 1, & 1, & 1, & 2 \end{vmatrix} \text{ \emph{und} } \begin{vmatrix} 2, & 0, & 0, & 1 \\ 0, & 2, & 0, & 1 \\ 0, & 0, & 2, & 1 \\ 1, & 1, & 1, & 2 \end{vmatrix}\]
\emph{sowie die diesen äquivalenten reduzierten Formen;} die bezüglichen Determinanten sind
\[3, 4, 5 \text{ und } 4.\]

\emph{Alle diese Formen sind extreme Formen.} Im vierdimensionalen Raume existieren danach zwei wesentlich verschiedene dichteste gitterförmige Lagerungen von lauter gleichen Kugeln.

Die nicht wesentlich positiven Kantenformen erhält man bei der Schreibweise hier aus den positiven Kantenformen für die geringeren Variabelnzahlen durch Vorsetzen so vieler aus lauter Nullen bestehender Horizontal- und Vertikalreihen, daß quadratische Systeme von \(n\) Reihen resultieren.

3. Auf die Fälle \(n=5\) und \(n=6\) bin ich in einem Aufsatze dieses Journal\Sic{80} Bd. 101 eingegangen. Für \(n=5\) haben \emph{Korkine} und \emph{Zolotareff} die extremen Formenklassen in den Math. Ann. Bd. 11 bestimmt.

\Head{\SecKey{18-s12}\HeadMark{18-h1309}{§ 12. Volumen des reduzierten Raumes bis zur Determinantenfläche}§ 12. Volumen des reduzierten Raumes bis zur Determinantenfläche.}
Unter dem \emph{Volumen eines Bereichs in der Mannigfaltigkeit \(A\)} der quadratischen Formen verstehen wir den Wert des \(\frac{n(n+1)}{2}\)-fachen Integrals
\NFolio{MK21}{252}\[\int\int\ldots\int da_{11}da_{12}\ldots da_{nn},\]
erstreckt über diesen Bereich.

1. Es sei \(D\) irgend ein fester positiver Wert. Wir wollen den Satz beweisen:

\emph{Dasjenige Gebiet \(B(D)\) des reduzierten Raumes, in welchem \(D(f)\leqq D\) gilt}, welches also in bezug auf die Determinantenfläche \(D(f)=D\) auf der Seite des Nullpunkts liegt, \emph{besitzt ein bestimmtes endliches Volumen.}

Da die einzelnen Gebiete dieser Art, welche zu verschiedenen Werten \(D\) gehören, unter einander homothetisch vom Nullpunkte aus sind, so wird das fragliche Volumen einen Ausdruck \(v_nD^{\frac{n+1}{2}}\) haben, wobei \(v_n\) eine nur von \(n\) abhängende Konstante sein wird.

2. Wir bezeichnen mit \(B(D, \varepsilon)\) den Teil des reduzierten Raumes, worin
\[D(f)\leqq D, \quad a_{11}\geqq\varepsilon\]
gilt, unter \(\varepsilon\) eine positive Größe verstanden. Diese Ungleichungen in Verbindung mit den Ungleichungen
\[\EqKey{or-eq-1314-44}a_{11}\leqq a_{22}\leqq\cdots\leqq a_{nn}, \quad \pm 2a_{hk}\leqq a_{hh} \quad (h<k), \tag{44.}\]
\[\EqKey{or-eq-1314-45}\lambda_na_{11}a_{22}\cdots a_{nn}\leqq D(f) \tag{45.}\]
für eine reduzierte Form liefern \emph{obere Grenzen für die Beträge aller Koordinaten in \(B(D, \varepsilon)\)}, und kommt daher diesem Bereiche \(B(D, \varepsilon)\) ein bestimmtes endliches Volumen zu.

3. Ist nun \(\varepsilon>\varepsilon^*>0\), so umfaßt \(B(D, \varepsilon^*)\) das Gebiet \(B(D, \varepsilon)\) und in der Partie, mit welcher \(B(D, \varepsilon^*)\) über \(B(D, \varepsilon)\) hinausragt, gilt erstlich:
\[\begin{gathered} \varepsilon^*\leqq a_{11}\leqq\varepsilon, \quad |a_{1k}|\leqq\frac{1}{2}a_{11} (k=2, 3, \ldots n), \quad a_{12}\geqq 0, \\ \lambda_na_{11}\frac{\partial D(f)}{\partial a_{11}}\leqq D, \end{gathered}\]
und ist darin zudem \(\sum_{2}^{n}a_{hk}x_hx_k\) eine Form von \(n-1\) Variabeln mit der Determinante \(\frac{\partial D(f)}{\partial a_{11}}\), welche alle Bedingungen einer reduzierten solchen Form erfüllt.

Nehmen wir nun das zu beweisende Resultat als bereits sichergestellt für den Fall von \(n-1\) Variabeln an, so vergrößert sich hiernach beim Übergang von \(B(D, \varepsilon)\) zu \(B(D, \varepsilon^*)\) das Volumen dieses Bereichs gewiß um weniger, als der Wert des Integrals
\NFolio{MK21}{253}\[\frac{1}{2}\int a_{11}^{n-1}v_{n-1}\left(\frac{D}{\lambda_na_{11}}\right)^{\frac{n}{2}}da_{11}\]
über den Bereich \(0<a_{11}\leqq\varepsilon\) beträgt, d. i. um weniger als
\[\frac{v_{n-1}}{n\lambda_n^{\frac{n}{2}}}\varepsilon^{\frac{n}{2}}D^{\frac{n}{2}}.\]

Daraus folgt, \emph{daß das Volumen von \(B(D, \varepsilon)\) mit nach Null abnehmendem \(\varepsilon\) einer bestimmten endlichen Grenze zustrebt, welche eben das Volumen von \(B(D)\) definiert.}

Nachdem so die Existenz der Konstante \(v_n\) erwiesen ist, können wir hinzusetzen:

\emph{Das Volumen von \(B(D, \varepsilon)\) ist}
\[\EqKey{or-eq-1319-46}<v_nD^{\frac{n+1}{2}} \text{ \emph{und} } >v_nD^{\frac{n+1}{2}}-\tilde{v}_n\varepsilon^{\frac{n}{2}}D^{\frac{n}{2}}, \tag{46.}\]
\emph{wo \(\tilde{v}_n\) zur Abkürzung für \(\frac{1}{n}v_{n-1}\lambda_n^{-\frac{n}{2}}\) steht.}

4. Wir bemerken ferner:

Das durch
\[\EqKey{or-eq-1321-47}D\leqq D(f)\leqq D^*, \quad a_{11}\geqq\varepsilon \tag{47.}\]
definierte Gebiet des reduzierten Raumes, wobei \(0<D<D^*\) und \(\varepsilon>0\) sei, hat ein Volumen, das
\[\EqKey{or-eq-1321-48}<v_n\left(D^{*\frac{n+1}{2}}-D^{\frac{n+1}{2}}\right) \text{ und } >\left(v_n-\tilde{v}_n\frac{\varepsilon^{\frac{n}{2}}}{D^{\frac{1}{2}}}\right)\left(D^{*\frac{n+1}{2}}-D^{\frac{n+1}{2}}\right) \tag{48.}\]
ist.

Das Gebiet \Go{or-eq-1321-47}{(47.)} nämlich ist ganz enthalten in dem Teile
\[D\leqq D(f)\leqq D^*\]
des reduzierten Raumes, woraus die obere Grenze in \Go{or-eq-1321-48}{(48.)} hervorgeht.

Andererseits enthält jenes Gebiet ganz das Gebiet
\[D\leqq D(f)\leqq D^*, \quad \vartheta=\frac{\varepsilon}{\sqrt[n]{D}}\leqq\frac{a_{11}}{\sqrt[n]{D(f)}}\]
des reduzierten Raumes. Das Volumen des letzteren Gebiets ist das \NFolio{MK21}{254}\(\left(D^{*\frac{n+1}{2}}-D^{\frac{n+1}{2}}\right):D^{\frac{n+1}{2}}\)-fache des Volumens des Gebiets
\[\EqKey{or-eq-1323-49}D(f)\leqq D, \quad \vartheta\leqq\frac{a_{11}}{\sqrt[n]{D(f)}} \tag{49.}\]
vom reduzierten Raume, da die durch die letzteren Bedingungen bei festem \(\vartheta\) und verschiedenen Werten \(D\) definierten Gebiete homothetische Kegel vom Nullpunkte aus darstellen. Das durch \Go{or-eq-1323-49}{(49.)} bestimmte Gebiet des reduzierten Raumes endlich enthält ganz das Gebiet \(B(D, \varepsilon)\), woraus die untere in \Go{or-eq-1321-48}{(48.)} genannte Grenze hervorgeht.

\Head{\SecKey{18-s13}\HeadMark{18-h1324}{§ 13. Verwendung Dirichletscher Reihen}§ 13. Verwendung Dirichletscher Reihen.}
Wir werden nunmehr zur Ermittlung des Volumens \(v_n\) wesentlich diejenigen Methoden heranziehen, auf welche \emph{Dirichlet} die Bestimmung der Klassenanzahlen in der Theorie der binären Formen gegründet hat. Wir werden an Stelle des Volumenintegrals über den Bereich \(B(D)\) das Integral einer gewissen Funktion über diesen Bereich betrachten, welche in einem überwiegenden Teile dieses Bereiches angenähert gleich 1 ist, und vermöge des Ausdrucks dieser Funktion wird eine Zurückführung der Bestimmung von \(v_n\) auf diejenige von \(v_{n-1}\) gelingen.

1. Es seien \(\varepsilon\), \(G\) und \(\sigma\) positive Größen; wir werden schließlich unter Forderung eines gewissen Zusammenhanges unter ihnen \(G\) über jede Grenze wachsen, \(\varepsilon\) und \(\sigma\) nach Null abnehmen lassen. Wir setzen bereits \(\sigma<\frac{1}{2}\), \(G>\varepsilon\) und etwa \(\varepsilon\leqq 1\) voraus.

\emph{Wir haben es hier mit dem folgenden Ausdrucke zu tun:}
\[\EqKey{or-eq-1327-50}\Phi(f)=\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}\sum\frac{1}{(f(x_1, \ldots x_n))^{\frac{n}{2}+\sigma}}. \tag{50.}\]
\emph{Darin bedeute \(f(x_1, \ldots x_n)=\sum a_{hk}x_hx_k\) eine positive reduzierte quadratische Form von \(n\) Variabeln, \(D(f)\) ihre Determinante und die Summe soll über alle diejenigen Systeme von ganzen Zahlen \(x_1\), \(\ldots\) \(x_n\) erstreckt werden, welche die Ungleichungen}
\[\EqKey{or-eq-1327-51}\varepsilon\leqq f(x_1, \ldots x_n)<G \tag{51.}\]
\emph{erfüllen und wobei \(x_1\), \(\ldots\) \(x_n\) keinen gemeinsamen Teiler \(>1\) haben.}

\NFolio{MK21}{255}2. Es bedeute andererseits \(\Psi(f)\) den Wert des Ausdrucks \Go{or-eq-1327-50}{(50.)}, wenn darin die Summe ausnahmslos über \emph{alle} existierenden ganzzahligen Systeme \(x_1\), \(\ldots\) \(x_n\) erstreckt wird, welche den Bedingungen \Go{or-eq-1327-51}{(51.)} genügen. \emph{Wir lassen also bei der Definition von \(\Psi(f)\) die Bedingung fallen, daß \(x_1\), \(\ldots\) \(x_n\) relativ prim sein sollen.}

Wir erinnern noch an die in \Go{or-18-s7}{§ 7}, 1 gefundene Tatsache:

\emph{Sind \(x_1\), \(\ldots\) \(x_n\) ganze Zahlen \(\neq 0, \ldots 0\) und ist darunter \(x_h\) die letzte von Null verschiedene Zahl, so fällt dafür}
\[f(x_1, \ldots x_n)\geqq\lambda_na_{hh}\]
\emph{aus.}

3. Die Untersuchung des Ausdrucks \(\Psi(f)\) gründen wir auf folgende Tatsachen.

Deuten wir \(x_1\), \(\ldots\) \(x_n\) als Koordinaten eines Punktes in einem \(n\)-dimensionalen Raume \(\mathfrak{R}_n\), so stellt
\[\EqKey{or-eq-1332-52}f(x_1, \ldots x_n)<T, \tag{52.}\]
wenn \(T\) eine positive Konstante ist, \emph{das Innere eines \(n\)}-dimensionalen \emph{Ellipsoids} in diesem Raume vor. \emph{Das Volumen in \(x_1\), \(\ldots\) \(x_n\) hat für dieses Ellipsoid den Wert}
\[\gamma_n\frac{(\sqrt{T})^n}{\sqrt{D(f)}}, \tag{53.}\]
wobei
\[\EqKey{or-eq-1332-54}\gamma_n=\frac{\pi^{\frac{n}{2}}}{\Gamma\left(1+\frac{n}{2}\right)}=\frac{\pi^{\left[\frac{n}{2}\right]}}{\frac{n}{2}\left(\frac{n}{2}-1\right)\cdots\left(\frac{n}{2}-\left[\frac{n-1}{2}\right]\right)} \tag{54.}\]
das Volumen einer \(n\)-dimensionalen Kugel vom Radius 1 vorstellt (vgl. \Go{or-18-s9}{§ 9}).

Wir bemerken ferner, daß \emph{der Würfelbereich}
\[\EqKey{or-eq-1333-55}-\frac{1}{2}\leqq x_1\leqq\frac{1}{2}, \ldots -\frac{1}{2}\leqq x_n\leqq\frac{1}{2} \tag{55.}\]
den Ungleichungen \Go{or-eq-1314-44}{(44.)} zufolge \emph{völlig in das Ellipsoid}
\[\EqKey{or-eq-1333-56}f(x_1, \ldots x_n)\leqq\frac{n(n+1)}{8}a_{nn} \tag{56.}\]
zu liegen kommt.

\NFolio{MK21}{256}Auf Grund dieser Umstände erhalten wir eine \emph{approximative Bestimmung für die Anzahl derjenigen ganzzahligen Systeme (Gitterpunkte) \(x_1\), \(\ldots\) \(x_n\), welche die Bedingung} \Go{or-eq-1332-52}{(52.)} \emph{erfüllen.}

Wir konstruieren nämlich um jeden einzelnen der betreffenden Gitterpunkte als Mittelpunkt einen Würfel mit Seitenflächen parallel den Koordinatenebenen und von der Kantenlänge 1, d. i. jedesmal den Würfel, der durch Parallelverschiebung des Würfels \Go{or-eq-1333-55}{(55.)} vom Nullpunkte nach dem betreffenden Gitterpunkte entsteht.

Da wir jeden dieser Würfel durch ein dem Ellipsoide \Go{or-eq-1333-56}{(56.)} homologes Ellipsoid umschließen können, \emph{fällt der gesamte Bereich dieser Würfel völlig in das Gebiet des Ellipsoids}
\[f(x_1, \ldots x_n)<\left(\sqrt{T}+\sqrt{\frac{n(n+1)}{8}a_{nn}}\right)^2\]
\emph{hinein.} Alle jene Würfel dringen nicht gegenseitig in einander ein und sind je vom Volumen 1. Danach ist die Anzahl der fraglichen Gitterpunkte sicher
\[<\frac{\gamma_n}{\sqrt{D(f)}}\left(\sqrt{T}+\sqrt{\frac{n(n+1)}{8}a_{nn}}\right)^n.\]
Wir schreiben zur Abkürzung
\[\gamma_n\left\{\left(1+\sqrt{\frac{n(n+1)}{8\lambda_n}}\right)^n-1\right\}=\varkappa_n,\]
und wir können behaupten:

\emph{Die Anzahl der ganzzahligen Auflösungen von}
\[f(x_1, \ldots x_n)<T\]
\emph{ist, wenn \(T\geqq\lambda_na_{nn}\) ist, sicher}
\[\EqKey{or-eq-1337-57}<\frac{1}{\sqrt{D(f)}}\left(\gamma_nT^{\frac{n}{2}}+\varkappa_n(\lambda_na_{nn})^{\frac{1}{2}}T^{\frac{n-1}{2}}\right). \tag{57.}\]

Andererseits überzeugen wir uns davon, \emph{daß die vorhin konstruierten Würfel, falls \(T>\frac{n(n+1)}{8}a_{nn}\) ist, gewiß das Gebiet des kleineren Ellipsoids}
\[f(x_1, \ldots x_n)<\left(\sqrt{T}-\sqrt{\frac{n(n+1)}{8}a_{nn}}\right)^2\]
\emph{völlig überlagern}, und hieraus leiten wir die folgende andere Tatsache her:

\NFolio{MK21}{257}\emph{Die Anzahl der ganzzahligen Auflösungen von}
\[f(x_1, \ldots x_n)<T\]
\emph{ist, wenn \(T\geqq\lambda_na_{nn}\) ist, sicher}
\[\EqKey{or-eq-1339-58}>\frac{1}{\sqrt{D(f)}}\left(\gamma_nT^{\frac{n}{2}}-\varkappa_n(\lambda_na_{nn})^{\frac{1}{2}}T^{\frac{n-1}{2}}\right). \tag{58.}\]

Aus den beiden in \Go{or-eq-1337-57}{(57.)} und \Go{or-eq-1339-58}{(58.)} enthaltenen Grenzen entnehmen wir weiter:

\emph{Ist \(T\geqq\lambda_na_{nn}\) und \(t\) ein Wert \(>1\), so liegt die Anzahl der ganzzahligen Systeme \(x_1\), \(\ldots\) \(x_n\), welche die Ungleichungen}
\[T\leqq f(x_1, \ldots x_n)<Tt\]
\emph{befriedigen, jedenfalls innerhalb der zwei Grenzen}
\[\EqKey{or-eq-1341-59}\frac{1}{\sqrt{D(f)}}\left(\gamma_n(t^{\frac{n}{2}}-1)T^{\frac{n}{2}}\pm\varkappa_n(t^{\frac{n-1}{2}}+1)(\lambda_na_{nn})^{\frac{1}{2}}T^{\frac{n-1}{2}}\right). \tag{59.}\]

4. Wir fassen \emph{zunächst diejenigen Glieder aus \(\Psi(f)\)} zusammen, \emph{in denen \(f\geqq\lambda_na_{nn}\) und dabei} jedenfalls \emph{auch \(f\geqq\varepsilon\) ist.} Es sei \(T_n\) die größere der zwei unteren Schranken \(\varepsilon\) und \(\lambda_na_{nn}\) (bezw. ihr gemeinsamer Wert). Auf die letzte Angabe gestützt, können wir das ganze Aggregat der betreffenden Glieder aus \(\Psi(f)\) sofort in zwei Grenzen einschließen.

Es sei \(G>\lambda_na_{nn}\). Wir setzen \(G=T_nt^l\), sodaß der Exponent \(l\) eine positive ganze Zahl und der Wert \(t>1\) wird, und wir teilen das Intervall \(T_n\leqq f<G\) durch Einschalten von \(T_nt\), \(\ldots\) \(T_nt^{l-1}\) in die \(l\) Intervalle
\[T_n\leqq f<T_nt, \ldots T_nt^{l-1}\leqq f<G.\]

Wir bestimmen für die einzelnen Intervalle nach \Go{or-eq-1341-59}{(59.)} eine obere (bezw. untere) Grenze der Anzahl der ganzzahligen Systeme \(x_1\), \(\ldots\) \(x_n\), für die \(f\) in das Intervall fällt, und ersetzen in den Nennern der betreffenden Glieder aus \(\Psi(f)\) die Größe \(f(x_1, \ldots x_n)\) durch die untere (bezw. obere) Grenze des Intervalls. Dadurch erhalten wir eine obere (bezw. untere) Grenze für jenes Aggregat aus \(\Psi(f)\).

\emph{Wir finden zunächst, daß jener Anteil aus \(\Psi(f)\)}
\[\EqKey{or-eq-1345-60}<\left\{\gamma_n\frac{\sigma(t^{\frac{n}{2}}-1)}{\left(1-\frac{1}{t^{\sigma}}\right)}\left(\frac{1}{T^{\sigma}}\Sic{81}-\frac{1}{G^{\sigma}}\right)+\varkappa_n(t^{\frac{n-1}{2}}+1)\frac{\sigma}{1-\frac{1}{t^{\frac{1}{2}+\sigma}}}T_n^{\frac{1}{2}}\left(\frac{1}{T_n^{\frac{1}{2}+\sigma}}-\frac{1}{G^{\frac{1}{2}+\sigma}}\right)\right\}(D(f))^{\frac{\sigma}{n}} \tag{60.}\]
\emph{ist.}

\NFolio{MK21}{258}5. Es sei \(D\) eine feste positive Größe. Wir denken uns \emph{augenblicklich \(f\) speziell im Bereiche \(B(D, \varepsilon)\) gelegen.} Dann ist also \(a_{11}\geqq\varepsilon\) und aus \Go{or-eq-1314-44}{(44.)} und \Go{or-eq-1314-45}{(45.)} folgt
\[\lambda_n\varepsilon^n\leqq D(f)\leqq D, \quad \lambda_n\varepsilon\leqq\lambda_na_{nn}\leqq\frac{D}{\varepsilon^{n-1}}.\]

\emph{Wir verfügen bei dem beabsichtigten Grenzprozesse}
\[\lim\varepsilon=0, \quad \lim\sigma=0, \quad \lim G=\infty \tag{61.}\]
\emph{über \(\sigma\), \(\varepsilon\), \(G\) derart, daß dabei}
\[\lim\varepsilon^{\sigma}=1, \quad \lim G^{-\sigma}=0 \tag{62.}\]
\emph{wird.} Alsdann wird auch \(\lim T_n^{\sigma}=1\) sein.

Ferner können wir \(l\) als ganze Zahl abhängig von \(\varepsilon\), \(\sigma\) und \(G\) noch derart einrichten, daß hierbei
\[\frac{1}{\log t}=\frac{\sigma l}{\sigma(\log G-\log T_n)}\]
nach unendlich, aber \(\frac{\sigma}{\log t}\) nach Null konvergiert. Dann konvergiert also \(\log t\) nach Null, mithin \(t\) nach 1. Infolge dieser Umstände \emph{konvergiert der Term mit \(\varkappa_n\) in} \Go{or-eq-1345-60}{(60.)} \emph{nach Null.} In dem ersten Term mit dem Koeffizienten \(\gamma_n\) ist der Faktor
\[\frac{\sigma(t^{\frac{n}{2}}-1)}{\left(1-\frac{1}{t^{\sigma}}\right)}=\frac{n}{2}t^{\sigma}t^{*\frac{n}{2}-\sigma},\]
wo \(t^*\) einen Mittelwert zwischen 1 und \(t\) bedeutet, und \emph{konvergiert dieser erste Term in} \Go{or-eq-1345-60}{(60.)} \emph{nach \(\frac{n}{2}\gamma_n\).}

Die analog herzustellende untere Grenze des fraglichen Anteils aus \(\Psi(f)\) wird von dem Ausdrucke \Go{or-eq-1345-60}{(60.)} her dadurch gewonnen, daß der zweite Term subtraktiv statt additiv genommen und beiden Termen noch der Faktor \(t^{-\frac{n}{2}-\sigma}\) hinzugesetzt wird. Es leuchtet ein, \emph{daß unter den angegebenen Voraussetzungen diese untere Grenze ebenfalls nach dem Werte \(\frac{n}{2}\gamma_n\) konvergiert.}

6. Wir haben \emph{weiter diejenigen Terme des Ausdrucks \(\Psi(f)\)} abzuschätzen, \emph{in welchen \(f\) zwar \(\geqq\varepsilon\), aber \(<\lambda_na_{nn}\) ausfällt.} Da die Konstante \(\lambda_n<1\) und \(a_{11}\) das Minimum von \(f\) ist, wird in allen Gliedern von \(\Psi(f)\) stets \(f>\lambda_na_{11}\) sein.

Wir nehmen \emph{alle diejenigen Glieder aus \(\Psi(f)\)} zusammen, soweit solche \NFolio{MK21}{259}überhaupt vorhanden sind, \emph{in welchen}
\[\left.\begin{aligned} \lambda_na_{hh}&\leqq \\ \varepsilon&\leqq \end{aligned}\right\}f(x_1, \ldots x_n)<\lambda_na_{h+1, h+1}\]
\emph{gilt}, wobei \(h\) eine der Zahlen \(1, 2, \ldots n-1\) sein kann. Es sei \(T_h\) die größere der zwei Größen \(\lambda_na_{hh}\), \(\varepsilon\) bezw. ihr gemeinsamer Wert. \emph{Wegen \(f<\lambda_na_{h+1, h+1}\) müssen hierbei notwendig \(x_{h+1}\), \(\ldots\) \(x_n\) sämtlich Null sein}; das ganze Aggregat der in Rede stehenden Glieder ist daher sicherlich kleiner als der Wert der unendlichen Reihe
\[\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}\sum\frac{1}{(f(x_1, \ldots x_h, 0, \ldots 0))^{\frac{n}{2}+\sigma}},\]
erstreckt über \emph{alle vorhandenen} ganzzahligen Systeme \(x_1\), \(\ldots\) \(x_h\), bei welchen
\[T_h\leqq f(x_1, \ldots x_h, 0, \ldots 0)\]
ist.

Wir übertragen das in der Formel \Go{or-eq-1341-59}{(59.)} entwickelte Resultat auf den Fall von Formen mit \(h\) Variabeln, und wir finden die Anzahl derjenigen ganzzahligen Systeme \(x_1\), \(\ldots\) \(x_h\), für die eine Einschränkung
\[T_ht^j\leqq f(x_1, \ldots x_h, 0, \ldots 0)<T_ht^{j+1} \quad (j\geqq 0)\]
statthat, unter \(t\) eine fest angenommene positive Konstante (etwa 2) verstanden, kleiner als eine Größe
\[\overline{\gamma}_h\frac{(T_ht^j)^{\frac{h}{2}}}{\sqrt{a_{11}a_{22}\cdots a_{hh}}},\]
worin \(\overline{\gamma}_h\) eine gewisse nur von \(h\) abhängende positive Konstante vorstellt. Das Aggregat der in Rede stehenden Terme ist dann sicher
\[<\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}\frac{\overline{\gamma}_h}{\left(1-\frac{1}{t^{\frac{n-h}{2}+\sigma}}\right)T_h^{\frac{n-h}{2}+\sigma}\sqrt{a_{11}a_{22}\cdots a_{hh}}}.\]

Hierin machen wir im Nenner von
\[\lambda_n^{-\frac{n-h-1}{2}}T_h^{\frac{n-h}{2}+\sigma}\sqrt{a_{11}a_{22}\cdots a_{hh}}\geqq\varepsilon^{\frac{1}{2}+\sigma}a_{hh}^{\frac{n-h-1}{2}}\sqrt{a_{11}a_{22}\cdots a_{hh}}\geqq\varepsilon^{\frac{1}{2}+\sigma}a_{11}^{\frac{n-1}{2}}\]
Gebrauch, und mit Rücksicht hierauf kommen wir sogleich zu dem Ergebnisse:

\NFolio{MK21}{260}\emph{Das Aggregat aller Terme in \(\Psi(f)\), welche den Bedingungen}
\[\varepsilon\leqq f(x_1, \ldots x_n)<\lambda_na_{nn}\]
\emph{entsprechen, ist}
\[\EqKey{or-eq-1354-63}<\mu_n\frac{\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}}{\varepsilon^{\frac{1}{2}+\sigma}a_{11}^{\frac{n-1}{2}}}, \tag{63.}\]
\emph{worin \(\mu_n\) eine gewisse nur von \(n\) abhängende Konstante bedeutet.}

7. Wir setzen \emph{jetzt wieder die Form \(f\) speziell im Gebiete \(B(D, \varepsilon)\) gelegen} voraus, so daß \(D(f)\leqq D\), \(a_{11}\geqq\varepsilon\) ist. \emph{Wir verfügen über \(\sigma\)} im Zusammenhang mit \(\varepsilon\) \emph{noch so, daß für} \(\lim\varepsilon=0\) auch
\[\lim\left(\frac{\sigma}{\varepsilon^{\frac{n}{2}}}\right)=0\]
\emph{wird.} Dabei wird von selber auch
\[\log(\varepsilon^{\sigma})=(\sigma\varepsilon^{-\frac{n}{2}})(\varepsilon^{\frac{n}{2}}\log\varepsilon)\]
nach Null, also \(\varepsilon^{\sigma}\) nach 1 konvergieren. Der vorstehende Ausdruck \Go{or-eq-1354-63}{(63.)} wird nunmehr für die Form \(f\) nach Null konvergieren, und wir gelangen zu dem Resultate:

\emph{Liegt \(f\) im Gebiete \(B(D, \varepsilon)\), so läßt sich der Wert von \(\Psi(f)\) in zwei Grenzen einschließen, die unter den Voraussetzungen}
\[\EqKey{or-eq-1356-64}\lim\varepsilon=0, \quad \lim\left(\frac{\sigma}{\varepsilon^{\frac{n}{2}}}\right)=0, \quad \lim G^{-\sigma}=0 \tag{64.}\]
\emph{beide zugleich nach dem Werte \(\frac{n}{2}\gamma_n\) konvergieren.}

8. Es sei \emph{immer noch \(f\) speziell in \(B(D, \varepsilon)\) gelegen.} Um von dem Ausdrucke \(\Psi(f)\) zu dem für uns eigentlich notwendigen Ausdrucke \(\Phi(f)\) zu kommen, wollen wir \emph{mit \(\Psi_d\) den Wert des Ausdrucks} \Go{or-eq-1327-50}{(50.)} bezeichnen, \emph{wenn darin die Summe über alle solchen, den Bedingungen \(\varepsilon\leqq f<G\) entsprechenden ganzzahligen Systeme \(x_1\), \(\ldots\) \(x_n\) erstreckt wird, bei denen \(x_1\), \(\ldots\) \(x_n\) sämtlich durch eine bestimmte positive Zahl \(d\) teilbar sind.} Bei Werten \(d\), für welche \(d^2\varepsilon\geqq G\) ist, wird es Systeme \(x_1\), \(\ldots\) \(x_n\) der eben bezeichneten Art überhaupt nicht geben und ist daher \(\Psi_d=0\) zu setzen. \emph{Die vorhin behandelte Summe \(\Psi(f)\) kommt auf die Summe \(\Psi_1\) hinaus.}

\NFolio{MK21}{261}Wir gelangen nun von \(\Psi_1\) zu der von uns gesuchten Summe \(\Phi(f)\), indem wir, der Reihe der Primzahlen \(2,\penalty300  3,\penalty300  5,\penalty300  \ldots\) folgend, aus dem Aggregate \(\Psi_1\) sukzessive alle diejenigen Terme aussondern, in denen \(x_1\), \(\ldots\) \(x_n\) sämtlich durch 2, oder doch sämtlich durch 3, oder doch sämtlich durch 5, usf. aufgehen.\Fn{Vgl. hierzu \emph{Lipschitz}, Über die asymptotischen Gesetze von gewissen Gattungen zahlentheoretischer Funktionen, Monatsbericht der Berliner Akademie 1865, S. 174.}

\emph{Danach ergibt sich}
\[\EqKey{or-eq-1359-65}\Phi(f)=\Psi_1-\Psi_2-(\Psi_3-\Psi_6)-(\Psi_5-\Psi_{10}-\Psi_{15}+\Psi_{30})-\cdots. \tag{65.}\]

Die Bildung dieser Reihe ist am besten dahin zu beschreiben, daß das über alle Primzahlen \(p=2,\penalty300  3,\penalty300  5,\penalty300  \ldots\) zu erstreckende unendliche Produkt
\[\EqKey{or-eq-1360-66}\prod\left(1-\frac{1}{p^s}\right)=1-\frac{1}{2^s}-\left(\frac{1}{3^s}-\frac{1}{6^s}\right)-\left(\frac{1}{5^s}-\frac{1}{10^s}-\frac{1}{15^s}+\frac{1}{30^s}\right)-\cdots \tag{66.}\]
entwickelt und jedem in dieser Entwicklung auftretenden Gliede \(\pm\frac{1}{d^s}\) ein Glied \(\pm\Psi_d\) \emph{mit dem nämlichen Vorzeichen} \(\pm\) in der Reihe \Go{or-eq-1359-65}{(65.)} zugeordnet wird.

Es sei hier \(s=n+2\sigma\), so ist die Reihe \Go{or-eq-1360-66}{(66.)} absolut konvergent und ihr Wert das Reziproke der über alle positiven ganzen Zahlen erstreckten Summe
\[S_s=1+\frac{1}{2^s}+\frac{1}{3^s}+\frac{1}{4^s}+\cdots. \tag{67.}\]

Setzen wir in den Gliedern von \(\Psi_d\) die Variabeln \(x_h=dy_h\) an, so wird darin \(f(x_1, \ldots x_n)=d^2f(y_1, \ldots y_n)\), und da \(f\) in \(B(D, \varepsilon)\) liegen soll, das Minimum von \(f\) also nach Voraussetzung \(\geqq\varepsilon\) ist, so haben wir in \(\Psi_d\) die Summation über alle ganzzahligen Systeme \(y_1\), \(\ldots\) \(y_n\) zu erstrecken, für welche
\[\varepsilon\leqq f(y_1, \ldots y_n)<\frac{G}{d^2}\]
wird.

Wir denken uns nun \(d^*\) als ganze Zahl, abhängig von \(\sigma\), derart gewählt, daß die Summe der Beträge aller derjenigen Glieder in \Go{or-eq-1360-66}{(66.)}, welche Werten \(d>d^*\) entsprechen, beliebig nahe an Null liegt und daß andererseits unter den Voraussetzungen \Go{or-eq-1356-64}{(64.)} auch \(\lim(d^{*\sigma})=1\) wird. Alsdann haben wir nach dem Ergebnisse in 7., wenn \(d\leqq d^*\) ist, unter den Voraussetzungen \NFolio{MK21}{262}\Go{or-eq-1356-64}{(64.)} jedenfalls
\[\lim\left(\Psi_d:\frac{1}{d^{n+2\sigma}}\right)=\frac{n}{2}\gamma_n.\]
Wenn aber \(d>d^*\) ist, so gilt zum mindesten die Relation
\[0\leqq\Psi_d\leqq\frac{1}{d^{n+2\sigma}}\Psi_1.\]

Mit Rücksicht auf diese Umstände folgt offenbar unter jenen Voraussetzungen
\[\lim\Phi(f)=\frac{n}{2}\gamma_n\lim\prod\left(1-\frac{1}{p^{n+2\sigma}}\right)=\frac{n}{2}\frac{\gamma_n}{S_n}. \tag{68.}\]

Damit sind wir zu folgendem Ergebnisse gelangt:

\emph{Für alle Formen \(f\) im ganzen Bereiche \(B(D, \varepsilon)\) liegt der Wert der Funktion \(\Phi(f)\) zwischen zwei Grenzen, die unter den Voraussetzungen} \Go{or-eq-1356-64}{(64.)} \emph{beide zugleich nach dem Werte \(\frac{n}{2}\frac{\gamma_n}{S_n}\) konvergieren.}

9. Es habe \emph{jetzt das Minimum \(a_{11}\) von \(f\) einen beliebigen Wert}, so können wir \emph{für das Aggregat derjenigen Glieder in \(\Psi(f)\), bei welchen außer \(\varepsilon\leqq f\) noch \(\lambda_na_{nn}\leqq f\) gilt}, durch \Go{or-eq-1345-60}{(60.)} \emph{eine Konstante \(\nu_n\) als obere Grenze} bestimmen, und \emph{für das Aggregat der übrigen Glieder in \(\Psi(f)\)} besteht \emph{die obere Grenze} \Go{or-eq-1354-63}{(63.)}. Diese oberen Grenzen gelten um so mehr für den Wert der Summe \(\Phi(f)\), und wir finden:

\emph{Es ist stets}
\[\EqKey{or-eq-1368-69}0\leqq\Phi(f)<\mu_n\frac{\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}}{\varepsilon^{\frac{1}{2}+\sigma}a_{11}^{\frac{n-1}{2}}}+\nu_n, \tag{69.}\]
\emph{worin \(\mu_n\) und \(\nu_n\) zwei positive, nur von \(n\) abhängende Konstanten vorstellen.}

10. Es sei jetzt \(\delta\) \emph{eine positive Größe \(\leqq\varepsilon\) und wir betrachten das \(\frac{n(n+1)}{2}\)-fache Integral}
\[\EqKey{or-eq-1369-70}J(\delta)=\int\int\ldots\int\Phi(f)da_{11}da_{12}\ldots da_{nn} \tag{70.}\]
\emph{der in} \Go{or-eq-1327-50}{(50.)} \emph{definierten Funktion \(\Phi(f)\), erstreckt über den durch}
\[D(f)\leqq D, \quad a_{11}\geqq\delta\]
\emph{bestimmten Teil \(B(D, \delta)\) des reduzierten Raumes.}

\NFolio{MK21}{263}Nehmen wir zunächst \(\delta=\varepsilon\), so ergibt das Resultat aus 8. in Verbindung mit den Sätzen aus \Go{or-18-s12}{§ 12}, daß unter den Voraussetzungen \Go{or-eq-1356-64}{(64.)} jedenfalls
\[\lim J(\varepsilon)=\frac{n}{2}\frac{\gamma_n}{S_n}v_nD^{\frac{n+1}{2}}\]
ist.

Nun sei \(\delta<\varepsilon\), so benutzen wir dazu noch in dem Gebiete, mit welchem der Bereich \(B(D, \delta)\) über \(B(D, \varepsilon)\) hinausragt, für die Funktion \(\Phi(f)\) die obere Grenze \Go{or-eq-1368-69}{(69.)}. Das Volumen jenes Zusatzgebietes ist nach \Go{or-18-s12}{§ 12} sicher \(<\tilde{v}_n\varepsilon^{\frac{n}{2}}D^{\frac{n}{2}}\). Im ersten Term von \Go{or-eq-1368-69}{(69.)} ersetzen wir \((D(f))^{\frac{\sigma}{n}}\) durch die obere Grenze \(D^{\frac{\sigma}{n}}\); andererseits ermitteln wir eine obere Grenze für das \(\frac{n(n+1)}{2}\)-fache Integral
\[\int\int\cdots\int\frac{(D(f))^{\frac{1}{2}}}{a_{11}^{\frac{n-1}{2}}}da_{11}da_{12}\ldots da_{nn},\]
erstreckt über den ganzen Bereich \(B(D, \delta)\), indem wir ähnlich wie in \Go{or-18-s12}{§ 12} vorgehen. Indem wir die Integration nach \(a_{22}\), \(a_{23}\), \(\ldots\) \(a_{nn}\) und zwar zunächst über die Flächen \(\frac{\partial D(f)}{\partial a_{11}}=\text{konst.}\) ausführen, ferner nach \(a_{12}\), \(\ldots\) \(a_{1n}\) integrieren, finden wir das betreffende Integral (vgl. \Go{or-18-s12}{§ 12}, 3)
\[<\int\frac{a_{11}^{\frac{1}{2}}}{a_{11}^{\frac{n-1}{2}}}\frac{1}{2}a_{11}^{n-1}da_{11}\int C^{\frac{1}{2}}v_{n-1}d\left(C^{\frac{n}{2}}\right),\]
über den Bereich
\[0<\lambda_na_{11}^n\leqq D, \quad 0<\lambda_na_{11}C\leqq D\]
erstreckt. Das Doppelintegral hier wird
\[\frac{n}{n+1}v_{n-1}\left(\frac{D}{\lambda_n}\right)^{\frac{n+1}{2}}\int\frac{1}{2}a_{11}^{-\frac{1}{2}}da_{11}=\frac{n}{n+1}v_{n-1}\left(\frac{D}{\lambda_n}\right)^{\frac{n+1}{2}+\frac{1}{2n}}.\]

Berücksichtigen wir nun, \emph{daß im ersten Term von} \Go{or-eq-1368-69}{(69.)} \emph{noch der Faktor \(\frac{\sigma}{\varepsilon^{\frac{1}{2}+\sigma}}\) auftritt, der unter den Voraussetzungen} \Go{or-eq-1356-64}{(64.)} \emph{nach Null konvergiert}, so können wir endlich den Satz aussprechen:

\NFolio{MK21}{264}\emph{Das Integral \(J(\delta)\), über den Bereich \(B(D, \delta)\) erstreckt, wobei \(\delta\) beliebig \(\leqq\varepsilon\) ist, liegt zwischen zwei Grenzen, die unter den Voraussetzungen} \Go{or-eq-1356-64}{(64.)} \emph{beide nach dem Werte}
\[\frac{n}{2}\frac{\gamma_n}{S_n}v_nD^{\frac{n+1}{2}} \tag{71.}\]
\emph{konvergieren.}

\Head{\SecKey{18-s14}\HeadMark{18-h1374}{§ 14. Auswertung des Volumens}§ 14. Auswertung des Volumens.}
Auf Grund dieses Satzes können wir jetzt die Berechnung von \(v_n\) auf die Berechnung von \(v_{n-1}\) zurückführen.

1. Sind \(p_1\), \(p_2\), \(\ldots\) \(p_n\) \(n\) ganze Zahlen \emph{ohne gemeinsamen Teiler \(>1\)}, so kann man stets dazu ganzzahlige unimodulare Substitutionen \(P\) \emph{mit diesen Zahlen als erster Vertikalreihe} finden. Ist \(P_0\) eine erste solche Substitution, \(P\) eine beliebige Substitution dieser Art, so hat \emph{die Substitution \(P_0^{-1}P\) als erste Vertikalreihe die Zahlen} \(1, 0, \ldots 0\) wie die identische Substitution, und können wir \emph{jedesmal in bestimmter Weise \(P=P_0QR\)} setzen, so daß \(Q\) die erste Variable völlig ungeändert läßt, also \emph{in \(Q\) auch noch die erste Horizontalreihe} \(1, 0, \ldots 0\) ist und \(R\) \emph{eine Substitution von der Gestalt}
\[y_1=z_1+r_2z_2+\cdots+r_nz_n, \quad y_2=z_2, \ldots, \quad y_n=z_n\]
wird.

2. Nun mögen \(\varepsilon\), \(G\), \(\sigma\) und \(\delta\leqq\varepsilon\) wie in \Go{or-18-s13}{§ 13} vorausgesetzt sein, und \(f\) sei eine Form im Bereiche \(B(D, \delta)\). Sodann seien \(p_1\), \(p_2\), \(\ldots\) \(p_n\) solche ganzen Zahlen \emph{ohne gemeinsamen Teiler \(>1\)}, daß
\[\EqKey{or-eq-1377-72}\varepsilon\leqq f(p_1, p_2, \ldots p_n)=b_{11}<G \tag{72.}\]
wird. Wir führen \(P_0\), \(P\), \(Q\), \(R\) wie soeben ein. Die durch \(P=P_0QR\) aus \(f\) hervorgehende Form hat \(b_{11}\) \emph{als ersten Koeffizienten.} Wir schreiben diese Form
\[\EqKey{or-eq-1377-73}\varphi=\sum b_{hk}y_hy_k=b_{11}\left(y_1+\frac{b_{12}}{b_{11}}y_2+\cdots+\frac{b_{1n}}{b_{11}}y_n\right)^2+\psi, \tag{73.}\]
\[\EqKey{or-eq-1377-74}\psi=c_{22}y_2^2+2c_{23}y_2y_3+\cdots+c_{nn}y_n^2, \tag{74.}\]
wobei
\[\EqKey{or-eq-1377-75}c_{hk}=b_{hk}-\frac{b_{1h}b_{1k}}{b_{11}} \quad (h\leqq k; h, k=2, 3, \ldots n) \tag{75.}\] \NFolio{MK21}{265}gesetzt ist. Die Determinante von \(\psi\) wird dabei
\[=\frac{D(f)}{b_{11}}.\]

Wir können \emph{zunächst \(P_0\) irgendwie unimodular mit \(p_1\), \(p_2\), \(\ldots\) \(p_n\) als erster Vertikalreihe} gewählt annehmen, sodann \(Q\) derart bestimmen, daß \emph{die Form \(\psi(y_2, y_3, \ldots y_n)\) von \(n-1\) Variabeln} als solche \emph{reduziert} wird, also gewisse nach \Go{or-18-s5}{§ 5} und \Go{or-18-s6}{§ 6} in endlicher Anzahl anzuweisende lineare Ungleichungen
\[\EqKey{or-eq-1378-76}\sum' m_{hk}c_{hk}\geqq 0 \quad (h, k=2, 3, \ldots n) \tag{76.}\]
erfüllt, wobei im allgemeinen für \(Q\) die Wahl zwischen zwei entgegengesetzten Substitutionen \(Q^*\), \(-Q^*\) sein wird. Weiter können wir \(R\) so bestimmen, \emph{daß alle Ungleichungen}
\[\EqKey{or-eq-1378-77}\pm\frac{b_{12}}{b_{11}}\leqq\frac{1}{2}, \ldots \pm\frac{b_{1n}}{b_{11}}\leqq\frac{1}{2} \tag{77.}\]
\emph{eintreten}, und endlich können wir uns noch zwischen \(Q^*\) und \(-Q^*\) derart entscheiden, \emph{daß}
\[\EqKey{or-eq-1378-78}b_{12}\geqq 0 \tag{78.}\]
\emph{wird.} Durch die vorstehenden Forderungen sind dann \(Q\), \(R\) und damit auch \(P=P_0QR\) in dem Falle \emph{eindeutig} bestimmt, wo in keiner der dabei zu betrachtenden Ungleichungen \Go{or-eq-1378-76}{(76.)}, \Go{or-eq-1378-77}{(77.)}, \Go{or-eq-1378-78}{(78.)} sich das Gleichheitszeichen einstellt.

3. \emph{Jetzt sei \(\vartheta\) ein positiver Wert \(\leqq\delta\) und wir fassen für \(\varphi\) den Bereich aller derjenigen Formen ins Auge, bei welchen}
\[\EqKey{or-eq-1379-79}\varepsilon\leqq b_{11}<G, \quad D(\varphi)\leqq D, \quad \vartheta\leqq c_{22} \tag{79.}\]
\emph{ist und zudem alle Ungleichungen} \Go{or-eq-1378-76}{(76.)}, \Go{or-eq-1378-77}{(77.)}, \Go{or-eq-1378-78}{(78.)} \emph{bestehen.}

Das Minimum einer nach \Go{or-eq-1377-73}{(73.)}, \Go{or-eq-1377-74}{(74.)} dargestellten Form \(\varphi\) ist gewiß nicht größer als das Minimum der binären Form
\[b_{11}\left(y_1+\frac{b_{12}}{b_{11}}y_2\right)^2+c_{22}y_2^2\]
und letzteres Minimum ist (vgl. \Go{or-18-s5}{§ 5}, 1.) \(\leqq\sqrt{\frac{4}{3}b_{11}c_{22}}\). Soll \(\varphi\) einer Form \(f\) in \(B(D, \delta)\) äquivalent sein und \Go{or-eq-1377-72}{(72.)} gelten, so ist daher notwendig
\[\delta\leqq\sqrt{\frac{4}{3}Gc_{22}},\] \NFolio{MK21}{266}und \(\varphi\) \emph{kommt sicher in den obigen Bereich zu liegen, wofern wir \(\vartheta=\frac{3\delta^2}{4G}\) voraussetzen.}

Andererseits ist eine beliebige durch \(\varphi\) mittelst ganzer, nicht sämtlich verschwindender Zahlen \(y_1\), \(y_2\), \(\ldots\) \(y_n\) darstellbare Größe entweder \(\geqq c_{22}\geqq\vartheta\), weil \(c_{22}\) das Minimum von \(\psi\) ist, oder, wofern dabei \(y_2\), \(\ldots\) \(y_n\) sämtlich Null sind, doch \(\geqq b_{11}\geqq\varepsilon\geqq\delta\geqq\vartheta\). \emph{Danach fallen die zu den Formen \(\varphi\) des obigen Bereichs äquivalenten reduzierten Formen \(f\) sicher stets in \(B(D, \vartheta)\) hinein.}

Für die Koeffizienten \(b_{11}\), \(b_{22}\), \(\ldots\) \(b_{nn}\) in \(\varphi\) sind gewisse obere, bloß von \(\varepsilon\), \(G\), \(\vartheta\), \(D\) abhängende Grenzen angebbar, und kommen dadurch bei gegebenen Werten dieser Größen von vorn herein nur eine \emph{endliche} Anzahl unimodularer ganzzahliger Substitutionen \(P\) in Frage, durch welche eine reduzierte Form \(f\) in \(B(D, \vartheta)\) in eine den Bedingungen \Go{or-eq-1378-76}{(76.)}, \Go{or-eq-1378-77}{(77.)}, \Go{or-eq-1378-78}{(78.)}, \Go{or-eq-1379-79}{(79.)} entsprechende Form \(\varphi\) übergehen könnte.

\emph{Danach verteilt sich der obige Bereich der Formen \(\varphi\) ganz auf eine endliche Anzahl der mit dem reduzierten Raume \(B\) äquivalenten Kammern \(B_P\).} Angenommen ferner, \(\varphi\) fällt weder auf die begrenzenden Seitenwände dieser Kammern noch auf eine der durch die Gleichheitszeichen in \Go{or-eq-1378-76}{(76.)}, \Go{or-eq-1378-77}{(77.)}, \Go{or-eq-1378-78}{(78.)} angewiesenen Flächen; dann ist einerseits die zu \(\varphi\) äquivalente reduzierte Form \(f\) sowie das Paar entgegengesetzter ganzzahliger unimodularer Substitutionen \(P\), \(-P\), durch welche \(f\) in \(\varphi\) übergeht, \emph{eindeutig} bestimmt; und andererseits gibt es auch keine von \(P\) und \(-P\) verschiedene ganzzahlige unimodulare Substitution \(P^*\) mit der nämlichen ersten Vertikalreihe wie \(P\) oder \(-P\), durch welche \(f\) in eine \emph{andere}, ebenfalls allen jenen Ungleichungen \Go{or-eq-1378-76}{(76.)}, \Go{or-eq-1378-77}{(77.)}, \Go{or-eq-1378-78}{(78.)}, \Go{or-eq-1379-79}{(79.)} genügende Form \(\varphi^*\) überginge.

4. \emph{Wir bilden nun das \(\frac{n(n+1)}{2}\)-fache Integral}
\[K(\vartheta)=\int\int\cdots\int 2\sigma\frac{(D(\varphi))^{\frac{1}{2}+\frac{\sigma}{n}}}{b_{11}^{\frac{n}{2}+\sigma}}db_{11}db_{12}\ldots db_{nn}, \tag{80.}\]
\emph{erstreckt über den ganzen, durch die Ungleichungen} \Go{or-eq-1378-76}{(76.)}, \Go{or-eq-1378-77}{(77.)}, \Go{or-eq-1378-78}{(78.)}, \Go{or-eq-1379-79}{(79.)} \emph{definierten Bereich.} Aus den soeben entwickelten Tatsachen geht dann folgendes Verhältnis dieses Integrals zu dem in \Go{or-eq-1369-70}{(70.)} eingeführten Integrale \(J(\delta)\) hervor:

\emph{Wir haben, wenn \(\delta\leqq\varepsilon\) ist:}
\[\EqKey{or-eq-1385-81}J(\delta)<K\left(\frac{3\delta^2}{4G}\right)<J\left(\frac{3\delta^2}{4G}\right). \tag{81.}\]

\NFolio{MK21}{267}Um das Integral \(K(\vartheta)\) auszuwerten, führen wir zunächst \(c_{22}\), \(c_{23}\), \(\ldots\) \(c_{nn}\) anstatt \(b_{22}\), \(b_{23}\), \(\ldots\) \(b_{nn}\) gemäß \Go{or-eq-1377-75}{(75.)} ein, wobei die zugehörige Funktionaldeterminante den Wert 1 hat, sodann bewerkstelligen wir die Integration nach \(c_{22}\), \(c_{23}\), \(\ldots\) \(c_{nn}\) und zwar \emph{zunächst über Flächen konstanter Determinante von \(\psi\)} und hernach für alle in Betracht kommenden Werte \(C\) dieser Determinante, endlich leisten wir auch die Integration nach \(b_{12}\), \(\ldots\) \(b_{1n}\).

Übertragen wir das in \Go{or-18-s12}{§ 12} \Go{or-eq-1321-47}{(47.)} und \Go{or-eq-1321-48}{(48.)} dargestellte Ergebnis auf den Fall von \(n-1\) Variabeln, so erhalten wir auf diese Weise als eine \emph{obere Grenze für \(K(\vartheta)\)} den Wert
\[\int 2\sigma b_{11}^{\frac{1}{2}+\frac{\sigma}{n}}\frac{1}{2}\frac{b_{11}^{n-1}db_{11}}{b_{11}^{\frac{n}{2}+\sigma}}\int C^{\frac{1}{2}+\frac{\sigma}{n}}v_{n-1}d\left(C^{\frac{n}{2}}\right),\]
über den Bereich
\[\varepsilon\leqq b_{11}<G, \quad 0<b_{11}C\leqq D\]
erstreckt, d. i.
\[\frac{n}{n+1+\frac{2\sigma}{n}}v_{n-1}D^{\frac{n+1}{2}+\frac{\sigma}{n}}\left(\frac{1}{\varepsilon^{\sigma}}-\frac{1}{G^{\sigma}}\right). \tag{82.}\]
Sodann haben wir eine \emph{untere Grenze für das Integral \(K(\vartheta)\)}, welche \emph{aus dieser oberen Grenze durch Verminderung um}
\[\int\sigma b_{11}^{\frac{n}{2}-\frac{1}{2}-\sigma+\frac{\sigma}{n}}db_{11}\int C^{\frac{\sigma}{n}}\vartheta^{\frac{n-1}{2}}\tilde{v}_{n-1}d\left(C^{\frac{n}{2}}\right)\]
entsteht; letzterer Ausdruck ist
\[=\frac{n}{n+\frac{2\sigma}{n}}\tilde{v}_{n-1}D^{\frac{n}{2}+\frac{\sigma}{n}}\frac{\sigma}{\frac{1}{2}-\sigma}\vartheta^{\frac{n-1}{2}}\left(G^{\frac{1}{2}-\sigma}-\varepsilon^{\frac{1}{2}-\sigma}\right) \tag{83.}\]
und \emph{konvergiert für \(\vartheta\leqq\frac{3\varepsilon^2}{4G}\) und unter den Voraussetzungen} \Go{or-eq-1356-64}{(64.)} \emph{nach Null.}

Auf Grund der Ungleichungen \Go{or-eq-1385-81}{(81.)} und des in \Go{or-18-s13}{§ 13}, 10. festgestellten Satzes über das Integral \(J(\delta)\) gelangen wir nun durch Ausführung des Grenzprozesses \Go{or-eq-1356-64}{(64.)} zu folgender \emph{Rekursionsformel:}
\[\frac{n}{2}\frac{\gamma_n}{S_n}v_n=\frac{n}{n+1}v_{n-1}. \tag{84.}\]
Da \(v_1=1\) ist, erhalten wir unter Einführung des Wertes von \(\gamma_n\) (vgl. \Go{or-eq-1332-54}{(54.)}) \NFolio{MK21}{268}diese \emph{Bestimmung von \(v_n\):}
\[v_n=\frac{2}{n+1}\frac{\Gamma\left(\frac{2}{2}\right)\Gamma\left(\frac{3}{2}\right)\cdots\Gamma\left(\frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^{2+3+\cdots+n}}S_2S_3\ldots S_n. \tag{85.}\]
Darin bedeutet \(\Gamma\) das Zeichen für die Gammafunktion und \(S_k\) steht für den Wert der unendlichen Reihe
\[1+\frac{1}{2^k}+\frac{1}{3^k}+\frac{1}{4^k}+\cdots.\]

\Head{\SecKey{18-s15}\HeadMark{18-h1389}{§ 15. Maximale Dichte bei gitterförmiger Lagerung von Kugeln}§ 15. Maximale Dichte bei gitterförmiger Lagerung von Kugeln.}
Von der Bestimmung des Volumens \(v_n\) machen wir eine \emph{Anwendung auf die Frage der dichtesten Lagerung von Kugeln im \(n\)-dimensionalen Raume.}

Nehmen wir an, der größte Wert, den das Minimum \(M(f)\) bei den sämtlichen positiven Formen \(f\) von der Determinante 1 überhaupt erreicht, sei \(\varrho_n\), so enthält jede positive Formenklasse \(f\) von einer Determinante \(\leqq 1\) wenigstens eine Form
\[\varphi(y_1, y_2, \ldots y_n)=\sum b_{hk}y_hy_k=b_{11}\left(y_1+\frac{b_{12}}{b_{11}}y_2+\cdots+\frac{b_{1n}}{b_{11}}y_n\right)^2+\psi(y_2, \ldots y_n),\]
wobei
\[\begin{gathered} 0<b_{11}\leqq\varrho_n\sqrt[n]{D(f)}, \quad \pm\frac{b_{12}}{b_{11}}\leqq\frac{1}{2}, \cdots \pm\frac{b_{1n}}{b_{11}}\leqq\frac{1}{2}, \quad b_{12}\geqq 0, \\ D(f)=b_{11}\operatorname{Det.}(\psi)\leqq 1 \end{gathered}\]
und \(\psi\) eine reduzierte Form der \(n-1\) Variabeln \(y_2\), \(\ldots\) \(y_n\) ist.

Das über den hierdurch definierten Bereich von Formen \(\varphi\) erstreckte \(\frac{n(n+1)}{2}\)-fache Integral
\[\int\int\cdots\int db_{11}db_{12}\cdots db_{nn}\]
wird infolgedessen mindestens so groß, ja, wie man leicht erkennt, größer als das Volumen des reduzierten Raumes der Formen mit Determinanten \(\leqq 1\) sein. Dieses Integral hier findet sich
\[=\int_{0}^{\varrho_n}\frac{1}{2}b_{11}^{n-1}v_{n-1}\left(\left(\frac{1}{b_{11}}\right)^{\frac{n}{2}}-\left(\frac{b_{11}^{n-1}}{\varrho_n^n}\right)^{\frac{n}{2}}\right)db_{11}=\frac{v_{n-1}}{n+1}\varrho_n^{\frac{n}{2}}.\]

\NFolio{MK21}{269}Daraus folgt
\[\frac{1}{2^n}\varrho_n^{\frac{n}{2}}\gamma_n>\frac{1}{2^{n-1}}S_n. \tag{86.}\]

Wir können dieses Resultat folgendermaßen aussprechen:

\emph{Im \(n\)-dimensionalen Raume gibt es sicher solche parallelepipedische Lagerungen von lauter kongruenten Kugeln, daß der von den Kugeln erfüllte Raum mehr als das \(\frac{1}{2^{n-1}}S_n\)-fache des ganzen unendlichen Raumes beträgt.}

Dazu bemerken wir, daß bei einer „\emph{tetraedrischen}“ Schichtung von Kugeln, welche der jedenfalls \emph{extremen} Form
\[f=(x_1+x_2+\cdots+x_n)^2+x_1^2+x_2^2+\cdots+x_n^2\]
entspricht, genau der
\[\frac{1}{2^{\frac{n}{2}}\sqrt{n+1}}\gamma_n=\frac{\pi^{\frac{n}{2}}}{2^{\frac{n}{2}}\sqrt{n+1}\Gamma\left(1+\frac{n}{2}\right)}\text{-te Teil}\]
des unendlichen Raumes durch die Kugeln ausgefüllt wird, welcher Anteil \emph{bei großem \(n\) wesentlich kleiner als der vorhin genannte Teil} ist, während allerdings in der Ebene und im Raume von 3 Dimensionen diese Schichtung nach regulären Dreiecken bezw. Tetraedern überhaupt die einzige dichteste gitterförmige Lagerung von kongruenten Kreisen bezw. Kugeln vorstellt.

\Head{\SecKey{18-s16}\HeadMark{18-h1397}{§ 16. Asymptotisches Gesetz für die Klassenanzahlen ganzzahliger Formen}§ 16. Asymptotisches Gesetz für die Klassenanzahlen ganzzahliger Formen.}
Dem Volumen \(v_n\) kommt eine besondere \emph{arithmetische Bedeutung} zu. Wir betrachten speziell die positiven Formen \(f\) mit lauter \emph{ganzzahligen} Koeffizienten \(a_{hk}\). Dabei ist immer \(a_{11}\geqq 1\). Mit Rücksicht hierauf haben wir den Ungleichungen \Go{or-eq-1314-44}{(44.)}, \Go{or-eq-1314-45}{(45.)} zufolge \emph{zu einem gegebenen positiven ganzzahligen Wert \(D(f)=D\)} immer nur eine endliche Anzahl verschiedener reduzierter Formen mit ganzzahligen Koeffizienten und also auch \emph{nur eine endliche Anzahl verschiedener Klassen ganzzahliger positiver Formen.} Diese \emph{Klassenanzahl für die Determinante \(D\)} werde mit \(H(D)\) bezeichnet.

\emph{Wir werden das asymptotische Gesetz nachweisen:}
\[\EqKey{or-eq-1399-87}\lim_{D=\infty}\left(\frac{H(1)+H(2)+\cdots+H(D)}{D^{\frac{n+1}{2}}}\right)=v_n. \tag*{(87).}\]

\NFolio{MK21}{270}1. Wir fassen in der Mannigfaltigkeit \(A\) aller quadratischen Formen \(f=(a_{hk})\) diejenigen Punkte \((a_{hk}^0)\) ins Auge, bei welchen \emph{alle \(\frac{n(n+1)}{2}\) Koordinaten \(a_{hk}^0\) ganze rationale Zahlen} sind, und wir konstruieren um jeden solchen Punkt \((a_k\Sic{82})\) als Mittelpunkt den Würfelbereich
\[\EqKey{or-eq-1400-88}-\frac{1}{2}\leqq a_{hk}-a_{hk}^0\leqq\frac{1}{2} \quad (h k=1, 2, \ldots n). \tag{88.}\]

Wir erhalten ein \emph{Netz von Würfeln}, welches die ganze Mannigfaltigkeit \(A\) \emph{einfach und lückenlos} überdeckt.

Es sei nun \(D\) eine positive ganze Zahl, und wir bilden den Bereich \(B(D, 1)\), der aus dem reduzierten Raume \(B\) durch die Forderungen
\[D(f)\leqq D, \quad a_{11}\geqq 1\]
herausgeschnitten wird. Es mögen \(N\) jener Würfel vollständig in diesen Bereich \(B(D, 1)\) fallen und \(N^*\) darunter vorhanden sein, welche zwar nicht ganz in diesen Bereich fallen, aber doch in das Innere dieses Bereiches eintreten. \emph{Zufolge der Ungleichungen} \Go{or-eq-1319-46}{(46.)} \emph{wird dann}
\[\EqKey{or-eq-1402-89}N<v_nD^{\frac{n+1}{2}}, \quad N+N^*>v_nD^{\frac{n+1}{2}}-\tilde{v}_nD^{\frac{n}{2}} \tag{89.}\]
\emph{sein.}

Andererseits repräsentieren die Mittelpunkte der hier in der Anzahl \(N\) gezählten Würfel lauter \emph{verschiedene} Klassen \emph{ganzzahliger} positiver Formen, \emph{wobei die Determinante einen der Werte \(1, 2, \ldots D\) hat}, und wird \emph{jede} Klasse solcher Formen durch \emph{wenigstens einen} unter den Mittelpunkten jener \(N+N^*\) Würfel repräsentiert. \emph{Also ist}
\[\EqKey{or-eq-1403-90}N\leqq H(1)+H(2)+\cdots+H(D)\leqq N+N^*. \tag{90.}\]

Um das Resultat \Go{or-eq-1399-87}{(87.)} zu gewinnen, wird nunmehr nach \Go{or-eq-1402-89}{(89.)} und \Go{or-eq-1403-90}{(90.)} eine solche Abschätzung der Größe \(N^*\) hinreichend sein, aus welcher sich
\[\lim_{D=\infty}\left(\frac{N^*}{D^{\frac{n+1}{2}}}\right)=0\]
erschließen läßt.

2. Zu diesem Ende stellen wir zunächst einen einfach zu charakterisierenden Bereich fest, der alle jene \(N+N^*\) Würfel vollständig in sich aufnimmt.

\NFolio{MK21}{271}In einem beliebigen dieser Würfel gibt es stets solche Punkte \((a_{hk}^*)\), die in \(B(D, 1)\) hineinfallen, für welche also insbesondere
\[\EqKey{or-eq-1406-91}1\leqq a_{11}^*\leqq a_{22}^*\leqq\cdots\leqq a_{nn}^*, \quad \pm 2a_{hk}^*\leqq a_{hh}^* \quad (h<k), \tag{91.}\]
\[\EqKey{or-eq-1406-92}\lambda_na_{11}^*a_{22}^*\cdots a_{nn}^*\leqq D \tag{92.}\]
ist. Andererseits erfüllt im ganzen Bereiche des einzelnen Würfels \emph{jeder} Punkt \((a_{hk})\) in bezug auf den \emph{Mittelpunkt} \((a_{hk}^0)\) des Würfels die Bedingungen \Go{or-eq-1400-88}{(88.)}. Namentlich gelten also diese Bedingungen für die Punkte \((a_{hk})=(a_{hk}^*)\), und folgt daher
\[\frac{1}{2}\leqq a_{hh}^*-\frac{1}{2}\leqq a_{hh}^0.\]
Als \emph{ganze} Zahlen sind hiernach die Werte \(a_{hh}^0\) notwendig sämtlich \(\geqq 1\). Nunmehr haben wir im ganzen Würfel
\[\frac{1}{2}\leqq a_{hh}^0-\frac{1}{2}\leqq a_{hh}.\]
Sodann folgt, immer mit Heranziehung von \Go{or-eq-1406-91}{(91.)} und von \Go{or-eq-1400-88}{(88.)},
\[a_{hh}\leqq a_{hh}^*+1\leqq a_{h+1, h+1}^*+1\leqq a_{h+1, h+1}+2\leqq 5a_{h+1, h+1} \quad (h<n),\]
weiter
\[|a_{hk}|-1\leqq|a_{hk}^*|\leqq\frac{1}{2}a_{hh}^*\leqq\frac{1}{2}(a_{hh}+1), \quad |a_{hk}|\leqq\frac{7}{2}a_{hh} \quad (h<k).\]
Endlich haben wir
\[a_{hh}\leqq a_{hh}^*+1\leqq 2a_{hh}^*\]
und bringen diese Ungleichungen mit \Go{or-eq-1406-92}{(92.)} in Verbindung.

Wir kommen damit zu folgendem Ergebnisse:

\emph{Die oben konstruierten \(N+N^*\) Würfel fallen mit allen ihren Punkten in den durch die Bedingungen}
\[\EqKey{or-eq-1408-93}\frac{1}{2}\leqq a_{11}, \quad a_{hh}\leqq 5a_{h+1, h+1}, \quad |a_{hk}|\leqq\frac{7}{2}a_{hh} \quad (h<k), \tag{93.}\]
\[\EqKey{or-eq-1408-94}\frac{\lambda_n}{2^n}a_{11}a_{22}\cdots a_{nn}\leqq D \tag{94.}\]
\emph{definierten Bereich hinein.}

3. Der anschaulicheren Ausdrucksweise wegen wollen wir in der Mannigfaltigkeit \(A\) von der \emph{Größe einer Oberfläche} und von \emph{orthogonalen} \NFolio{MK21}{272}\emph{Projektionen auf eine Ebene} sprechen, indem wir der Definition dieser Begriffe die Formel
\[\sqrt{da_{11}^2+da_{12}^2+\cdots+da_{nn}^2}\]
als \emph{Länge eines Linienelements} zugrunde legen. Es wird sich nunmehr um die \emph{Oberfläche des durch} \Go{or-eq-1408-93}{(93.)}, \Go{or-eq-1408-94}{(94.)} \emph{definierten Körpers} handeln, und wir werden \emph{für die Größe dieser Oberfläche eine obere Grenze von der Gestalt}
\[\EqKey{or-eq-1409-95}\varpi_2D\log D \text{ \emph{für} } n=2 \text{ \emph{bezw.} } \varpi_nD^{\frac{n+1}{2}-\frac{1}{n}} \text{ \emph{für} } n>2 \tag{95.}\]
nachweisen, worin \(\varpi_n\) eine nur von \(n\) abhängende Konstante vorstellt. Im Falle \(n=2\) wollen wir uns hierbei \(D\geqq 2\) denken.

Im Volumenintegral des durch \Go{or-eq-1408-93}{(93.)}, \Go{or-eq-1408-94}{(94.)} angewiesenen Körpers entspricht einem Intervall \(a_{11}\) bis \(a_{11}+da_{11}\) des ersten Koeffizienten ein gewisser Beitrag
\[7^{n-1}a_{11}^{n-1}da_{11}\int\int\cdots\int da_{22}da_{23}\cdots da_{nn}.\]
Projizieren wir andererseits diesen Körper orthogonal auf die Ebene \(a_{11}=0\) und beachten, wie diese Projektion sukzessive anwächst, während der Parameter \(a_{11}\) von \(\frac{1}{2}\) an kontinuierlich zunimmt, so entspricht der Zunahme von \(a_{11}\) bis \(a_{11}+da_{11}\) des Parameters eine Vergrößerung jener Projektionsfläche um
\[d(7^{n-1}a_{11}^{n-1})\int\int\cdots\int da_{22}da_{23}\cdots da_{nn},\]
wobei der Integrationsbereich von \(a_{22}\), \(a_{23}\), \(\ldots\) \(a_{nn}\) der nämliche wie soeben ist. Dadurch zeigt sich, daß die durch das Gleichheitszeichen in \Go{or-eq-1408-94}{(94.)} gelieferte begrenzende Fläche dieses Körpers auf die Ebene \(a_{11}=0\) eine Projektion ergibt, deren Flächeninhalt gewiß nicht größer ist als der Wert des Integrals
\[\int\int\cdots\int(n-1)\frac{da_{11}}{a_{11}}da_{12}\cdots da_{nn},\]
über den ganzen Körper erstreckt. \emph{Hieraus resultiert zunächst für diese Projektion der Fläche} \Go{or-eq-1408-94}{(94.)} \emph{auf die Ebene \(a_{11}=0\) eine obere Grenze vom Typus} \Go{or-eq-1409-95}{(95.)}.

Nun hat in einem beliebigen Punkte \((a_{hk})\) der begrenzenden Fläche \Go{or-eq-1408-94}{(94.)} die Tangentialebene an diese Fläche in laufenden Koordinaten \((b_{hk})\) \NFolio{MK21}{273}die Gleichung
\[\frac{1}{n}\left(\frac{b_{11}}{a_{11}}+\frac{b_{22}}{a_{22}}+\cdots+\frac{b_{nn}}{a_{nn}}\right)=1;\]
wir ersehen daraus in Anbetracht der Ungleichungen \Go{or-eq-1408-93}{(93.)}, \emph{daß die Größe dieser Oberfläche ein gewisses, nur von \(n\) abhängendes Vielfaches ihrer Projektion auf die Ebene \(a_{11}=0\) nicht überschreitet.}

Projizieren wir andererseits den ganzen durch \Go{or-eq-1408-93}{(93.)}, \Go{or-eq-1408-94}{(94.)} definierten Körper auf die Ebene
\[\EqKey{or-eq-1412-96}b_{11}+b_{22}+\cdots+b_{nn}=0, \tag{96.}\]
welche einer Tangentialebene der begrenzenden Fläche \Go{or-eq-1408-94}{(94.)} parallel läuft, so wird die entstehende Projektion \emph{einmal} genau von der Projektion dieser begrenzenden Fläche \Go{or-eq-1408-94}{(94.)} geliefert und \emph{ein zweites Mal} genau von den Projektionen aller übrigen durch die Ungleichungen \Go{or-eq-1408-93}{(93.)} angewiesenen ebenen Seitenwände des Körpers überdeckt, wobei keine dieser ebenen Seitenwände orthogonal zur Ebene \Go{or-eq-1412-96}{(96.)} ist. \emph{Danach bestehen auch für die Flächeninhalte aller jener ebenen Seitenwände obere Grenzen vom Typus} \Go{or-eq-1409-95}{(95.)} und folgt endlich auch eine solche obere Grenze für die gesamte Oberfläche des in Rede stehenden Körpers.

4. Wir kommen endlich auf die oben in der Anzahl \(N^*\) gezählten Würfel zurück. \emph{Jeder dieser Würfel hat mit der Begrenzung des Bereichs \(B(D, 1)\) Punkte gemein.} Diese Begrenzung besteht \emph{erstens} aus einem Anteil der Fläche \(D(f)=D\), \emph{zweitens} aus Partieen in den ebenen Seitenwänden des reduzierten Raumes, \emph{drittens} aus einem Stück der Ebene \(a_{11}=1\).

Betrachten wir \emph{zunächst diejenigen unter jenen \(N^*\) Würfeln, welche die Fläche \(D(f)=D\) treffen.} Wir ordnen diese Würfel in \emph{Serien} nach ihren Projektionen auf die Ebene \(a_{11}=0\). Es seien darunter zwei Würfel mit gleicher Projektion auf diese Ebene da, ihre Mittelpunkte seien \(a_{11}^0\), \(a_{12}^0\), \(\ldots\) \(a_{nn}^0\) und \(a_{11}^0+d\), \(a_{12}^0\), \(\ldots\) \(a_{nn}^0\), so daß \(d\) eine positive ganze Zahl ist, und es seien \(a_{11}\), \(a_{12}\), \(\ldots\) \(a_{nn}\) und \(a_{11}+\varepsilon_{11}\), \(a_{12}+\varepsilon_{12}\), \(\ldots\) \(a_{nn}+\varepsilon_{nn}\) je ein Punkt in diesen Würfeln auf der Determinantenfläche \(D(f)=D\). Dabei ist \(d-1\leqq\varepsilon_{11}\leqq d+1\) und sind \(\varepsilon_{12}\), \(\ldots\) \(\varepsilon_{nn}\) dem Betrage nach \(\leqq 1\); für \(h\geqq 2\) folgt aus \(a_{hh}+\varepsilon_{hh}\geqq 1\) und \(\varepsilon_{hh}>-1\Sic{83}\) noch \(a_{hh}+\varepsilon_{hh}\geqq\frac{1}{2}a_{hh}\). Bilden wir nun die Differenz
\[\frac{1}{\frac{\partial\operatorname{Det.}|a_{hk}+\varepsilon_{hk}|}{\partial a_{11}}}(\operatorname{Det.}|a_{hk}+\varepsilon_{hk}|-\operatorname{Det.}|a_{hk}|)=0,\]
so hat darin \(\varepsilon_{11}\) den Koeffizienten 1; für die übrigen Glieder aber können \NFolio{MK21}{274}wir vermöge \Go{or-eq-1406-91}{(91.)} (vgl. auch \Go{or-eq-1196-17}{(17.)} für \(m=1\)) obere Grenzen angeben, die nur von \(n\) abhängen, sodaß sich aus dieser Gleichung für \(d+1\) und damit auch \emph{für die Maximalzahl der Würfel in einer jener Serien eine nur von \(n\) abhängende obere Grenze} ergibt. Das Volumen der in Rede stehenden Würfel übersteigt nun nicht das Produkt dieser Maximalzahl in die Projektion der Gesamtheit jener Würfel auf die Ebene \(a_{11}=0\), und letztere Projektion ist sicher nicht größer als die Projektion des ganzen, durch \Go{or-eq-1408-93}{(93.)}, \Go{or-eq-1408-94}{(94.)} bestimmten Körpers auf die Ebene \(a_{11}=0\).

Nehmen wir \emph{weiter diejenigen der \(N^*\) Würfel, welche eine bestimmte ebene Seitenwand}
\[\sum m_{hk}a_{hk}=0 \tag{I, II.}\]
\emph{des reduzierten Raumes treffen.} Wählen wir irgend einen solchen Koeffizienten \(a_{hk}\) aus, für den der Faktor \(m_{hk}\) hier \(\gtrless 0\) ist, so finden wir, daß die Anzahl derjenigen unter den betrachteten Würfeln, welche eine und die nämliche Projektion auf die Ebene \(a_{hk}=0\) liefern, nicht größer als eine gewisse aus den numerischen Faktoren in dieser Gleichung folgende Größe ist. Andererseits ist die gesamte Projektion aller dieser Würfel auf die Ebene \(a_{hk}=0\) nicht größer als die Projektion des ganzen Bereichs \Go{or-eq-1408-93}{(93.)}, \Go{or-eq-1408-94}{(94.)} auf diese Ebene.

\emph{Endlich} ist \emph{die Anzahl derjenigen unter den \(N^*\) Würfeln, welche die Ebene \(a_{11}=1\) durchsetzen}, nicht größer als die Seitenwand \(a_{11}=\frac{1}{2}\) des durch \Go{or-eq-1408-93}{(93.)}, \Go{or-eq-1408-94}{(94.)} bestimmten Körpers.

Aus allen diesen Umständen zusammen entnehmen wir für die Zahl \(N^*\) ebenfalls eine obere Grenze vom Typus \Go{or-eq-1409-95}{(95.)}, und wir gelangen dadurch zu folgendem Theoreme:

\emph{Die Gesamtanzahl aller verschiedenen Klassen ganzzahliger positiver quadratischer Formen mit \(n\) Variabeln und von den Determinanten \(1, 2, \ldots D\) ist zwischen zwei Grenzen}
\[v_2D^{\frac{3}{2}}\pm\omega_2D\log D \text{ für } n=2 \text{ bezw. } v_nD^{\frac{n+1}{2}}\pm\omega_nD^{\frac{n+1}{2}-\frac{1}{n}} \text{ für } n>2\]
\emph{eingeschlossen, wobei \(v_n\) das Volumen des Raumes der reduzierten Formen mit Determinanten \(\leqq 1\) und \(\omega_n\) eine gewisse andere positive, nur von \(n\) abhängende Konstante vorstellt.}

Dabei ist im Falle \(n=2\) die Zahl \(D\geqq 2\) gedacht.

\selectlanguage{german}\frenchspacing
\UnitStart{19}{No. 19}{19. Körper konstanter Breite (1905)}
\Source{\emph{Mat.\ Sbornik} 25 (3) (1905), pp.~505--508. \href{https://www.mathnet.ru/rus/sm6643}{Russian printing}. German text from \emph{Gesammelte Abhandlungen} II (1911), pp.~277--279.}
\PaperTitle{Über die Körper konstanter Breite.}
\NFolio{MK27}{277}\Center{XXVII.}
\Center{(In russischer Sprache erschienen in: Mathematische Sammlung (Matematičeskij Sbornik), Moskau, Band 25, S. 505--508.)}
\Head{\SecKey{19-s1}§ 1.}
Unter der \emph{Breite eines Körpers in einer gegebenen Richtung} soll der Abstand der zwei zu dieser Richtung normalen Stützebenen des Körpers voneinander verstanden werden. Als \emph{Stützebene} des Körpers wird hier jede Ebene bezeichnet, welche an den Körper in wenigstens einem Punkte anstößt, ihn aber nicht durchsetzt.

Ein Körper, der in allen Richtungen gleiche Breite hat, soll von \emph{konstanter Breite} heißen.

\Head{\SecKey{19-s2}§ 2.}
Es sei irgendein Körper \(K\) vorgelegt. Wir verwenden rechtwinklige Koordinaten \(x\), \(y\), \(z\) mit einem Punkte \(O\) im Inneren von \(K\) als Anfangspunkt, und führen zur Festlegung der Punkte \(\alpha\), \(\beta\), \(\gamma\) auf der Kugelfläche vom Radius \(1\) um \(O\) Polarkoordinaten \(\vartheta\), \(\psi\) ein, so daß
\[\alpha=\sin\vartheta\cos\psi,\quad\beta=\sin\vartheta\sin\psi,\quad\gamma=\cos\vartheta\quad(0\leqq\vartheta\leqq\pi,\quad 0\leqq\psi\leqq 2\pi)\]
ist.

Der Abstand derjenigen Stützebene an \(K\), welche \(\alpha\), \(\beta\), \(\gamma\) als die vom Körper abgewandte Normalenrichtung zeigt, vom Nullpunkt heiße \(H(\vartheta, \psi)\).

Der zu einer Richtung \(\alpha\), \(\beta\), \(\gamma\) \((\vartheta, \psi)\) entgegengesetzten Richtung \(-\alpha\), \(-\beta\), \(-\gamma\) entsprechen dann die Werte \(\pi-\vartheta\), \(\psi+\pi\ModB{\mon{2\pi}}\) dieser Polarkoordinaten.

Die Breite von \(K\) in der Richtung \(\alpha\), \(\beta\), \(\gamma\) wird alsdann durch
\[B(\vartheta, \psi)=H(\vartheta, \psi)+H(\pi-\vartheta, \psi+\pi)\]
dargestellt. Dieser Ausdruck bleibt ungeändert, wenn wir \(\alpha\), \(\beta\), \(\gamma\) durch die entgegengesetzte Richtung \(-\alpha\), \(-\beta\), \(-\gamma\) ersetzen.

Denken wir uns \(H(\vartheta, \psi)\) in eine Reihe nach Kugelflächenfunktionen entwickelt,
\[H(\vartheta, \psi)=Y_0+Y_1(\vartheta, \psi)+Y_2(\vartheta, \psi)+\cdots,\] \NFolio{MK27}{278}worin \(Y_0\) eine Konstante und \(Y_m(\vartheta, \psi)\) eine Kugelfunktion \(m^{\text{ter}}\) Ordnung vorstellt, so folgt
\[H(\pi-\vartheta, \psi+\pi)=Y_0-Y_1(\vartheta, \psi)+Y_2(\vartheta, \psi)+\cdots\]
und
\[B(\vartheta, \psi)=2Y_0+2Y_2(\vartheta, \psi)+2Y_4(\vartheta, \psi)+\cdots.\]

\emph{Damit \(K\) einen Körper konstanter Breite vorstellt, ist hiernach notwendig und hinreichend, daß die Terme gerader Ordnung \(Y_2(\vartheta, \psi)\), \(Y_4(\vartheta, \psi)\), \(\cdots\) in der Entwicklung von \(H(\vartheta, \psi)\) sämtlich identisch verschwinden.}

\Head{\SecKey{19-s3}§ 3.}
Unter \emph{dem Umfange} eines Körpers \emph{in bezug auf eine gegebene Richtung} wollen wir den \emph{Umfang des Querschnittes} bei demjenigen Zylinder verstehen, der von allen der betreffenden Richtung parallelen Stützebenen des Körpers umhüllt wird.

Ein Körper, der in bezug auf alle Richtungen gleichen Umfang hat, soll \emph{von konstantem Umfange} heißen.

Wir werden hier den Satz beweisen:

\emph{Die Körper konstanter Breite und die Körper konstanten Umfanges sind miteinander identisch.}

\Head{\SecKey{19-s4}§ 4.}
Der Umfang des Körpers \(K\) speziell in bezug auf die Richtung der \(z\)-Achse ist der Umfang der in der \(xy\)-Ebene von den sämtlichen Geraden
\[x\cos\psi+y\sin\psi=H\left(\frac{\pi}{2}, \psi\right)=h(\psi)\]
umhüllten geschlossenen konvexen Kurve. Für die Punkte \(x\), \(y\) dieser Kurve haben wir neben dieser ersten Gleichung noch die andere
\[-x\sin\psi+y\cos\psi=\frac{\partial h(\psi)}{\partial\psi},\]
so daß für sie
\[\begin{gathered}x=h\cos\psi-\frac{\partial h}{\partial\psi}\sin\psi,\quad y=h\sin\psi+\frac{\partial h}{\partial\psi}\cos\psi,\\ dx=-\left(h+\frac{\partial^{2}h}{\partial\psi^{2}}\right)\sin\psi d\psi,\quad dy=\left(h+\frac{\partial^{2}h}{\partial\psi^{2}}\right)\cos\psi d\psi\end{gathered}\]
gilt und also der Umfang jener Kurve durch
\[\int\limits_{0}^{2\pi}\left(h+\frac{\partial^{2}h}{\partial\psi^{2}}\right)d\psi=\int\limits_{0}^{2\pi}hd\psi\]
dargestellt wird.

Setzen wir nun
\[Y_m(\vartheta, \psi)=A_0P^{(m)}(\cos\vartheta)+\sum_{\nu=1}^{m}(A_\nu\cos\nu\psi+B_\nu\sin\nu\psi)P_\nu^{(m)}(\cos\vartheta)\] \NFolio{MK27}{279}an, wobei
\[P^{(m)}(1)=1,\quad P^{(2l-1)}(0)=0,\quad P^{(2l)}(0)=(-1)^{l}\frac{1\cdot 3\cdot 5\cdots(2l-1)}{2\cdot 4\cdot 6\cdots 2l}\]
ist,
\[P_\nu^{(m)}(1)=0\quad(\nu=1, \cdots, m),\]
so erkennen wir, daß
\[\int\limits_{0}^{2\pi}Y_m\left(\frac{\pi}{2}, \psi\right)d\psi\]
bei ungeradem \(m\) verschwindet und bei geradem \(m\) sich als das Produkt aus dem Werte der Funktion \(Y_m(\vartheta, \psi)\) für den Pol \(\vartheta=0\) in eine gewisse von \(m\) abhängige Konstante \(\varpi_m=2\pi P^{(m)}(0)\) ergibt.

Indem wir dieses in bezug auf die Richtung der \(z\)-Achse gewonnene Resultat auf eine beliebige Richtung übertragen, sehen wir, daß aus der angenommenen Entwicklung für \(H(\vartheta, \psi)\) sich für den Umfang von \(K\) in bezug auf eine beliebige Richtung \((\vartheta, \psi)\) die folgende Entwicklung
\[U(\vartheta, \psi)=2\pi Y_0+\varpi_2Y_2(\vartheta, \psi)+\varpi_4Y_4(\vartheta, \psi)+\cdots\]
herausstellt.

Damit \(K\) ein Körper konstanten Umfanges ist, finden wir hiernach notwendig und hinreichend, daß in der Entwicklung von \(H(\vartheta, \psi)\) nach Kugelfunktionen die Terme \(Y_2\), \(Y_4\), \(\cdots\) sämtlich Null sind.

Ein Vergleich dieses Resultats mit dem vorhin gewonnenen über die Körper konstanter Breite zeigt in der Tat, daß ein Körper konstanter Breite jedesmal zugleich ein Körper konstanten Umfanges ist und umgekehrt.

\selectlanguage{german}\frenchspacing
\UnitStart{20}{No. 20}{20. Theorie der konvexen Körper (1911)}
\Source{\emph{Gesammelte Abhandlungen II} (1911), pp.~131--229}
\PaperTitle{Theorie der konvexen Körper, insbesondere Begründung ihres Oberflächenbegriffs.\Fn{[Note of this edition.] This work was found among Minkowski's papers and first printed in the edition of 1911. By the account given there it is the first part of a larger work on convex bodies. He wrote only a few sections of the second part, and what they prove stands, derived by other methods, in \Go{or-15}{No.~15}, \emph{Volumen und Oberfläche}.}}
\NFolio{MK25}{131}\Center{XXV.}
\Head{\SecKey{20-s1}\HeadMark{20-h1444}{I. Kapitel. Die konvexen Körper als Punktgebilde. § 1. Definition der konvexen Körper}I. Kapitel.\NL Die konvexen Körper als Punktgebilde.\NL § 1. Definition der konvexen Körper.}
Eine Punktmenge soll ein \emph{konvexer Körper} heißen, wenn sie 1° mit einer beliebigen Geraden jedesmal sei es eine endliche Strecke, sei es einen Punkt, sei es keinen Punkt, gemein hat und 2° nicht ganz in einer Ebene gelegen ist.

Es sei \(\mathfrak{K}\) ein konvexer Körper. Nach Voraussetzung enthält \(\mathfrak{K}\) irgend vier nicht in einer Ebene gelegene Punkte \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\). Mit \(\mathfrak{a}\) und \(\mathfrak{b}\) enthält \(\mathfrak{K}\) nach Voraussetzung von der durch \(\mathfrak{a}\) und \(\mathfrak{b}\) gehenden Geraden jedenfalls die ganze Strecke \(\mathfrak{ab}\), sodann mit \(\mathfrak{c}\) jeden Punkt des Dreiecks \(\mathfrak{abc}\), weiter mit \(\mathfrak{d}\) jeden Punkt des Tetraeders \(\mathfrak{abcd}\). Es besitzt also die Punktmenge \(\mathfrak{K}\) jedenfalls auch \emph{innere} Punkte. --- Indem wir eine Parallelverschiebung (Translation) von \(\mathfrak{K}\) zulassen, können wir einen beliebig gegebenen Punkt als inneren von \(\mathfrak{K}\) annehmen.

\Head{\SecKey{20-s2}\HeadMark{20-h1447}{§ 2. Die Distanzfunktion für einen konvexen Körper, welcher den Nullpunkt im Inneren enthält}§ 2. Die Distanzfunktion für einen konvexen Körper, welcher den Nullpunkt im Inneren enthält.}
Der konvexe Körper \(\mathfrak{K}\) enthalte den Anfangspunkt \(\mathfrak{o}\) der rechtwinkligen Koordinaten \(x\), \(y\), \(z\) als einen \emph{inneren} Punkt.

Ziehen wir vom Nullpunkte \(\mathfrak{o}\) aus in einer beliebigen Richtung einen geradlinigen Strahl, so muß dieser nach 1° mit \(\mathfrak{K}\) jedesmal eine bestimmte Strecke \(\mathfrak{o}\mathfrak{p}_{0}\) gemein haben. Es seien \(x_{0}\), \(y_{0}\), \(z_{0}\) die Koordinaten des Endpunktes \(\mathfrak{p}_{0}\) dieser Strecke, so wollen wir, wenn \(x\), \(y\), \(z\) die Koordinaten \NFolio{MK25}{132}eines völlig beliebigen Punktes \(\mathfrak{p}\) jenes Strahles sind, den gemeinsamen Wert der Quotienten
\[\frac{x}{x_{0}}=\frac{y}{y_{0}}=\frac{z}{z_{0}}=f(x,y,z)\]
setzen und die so entstehende Funktion \(f(x,y,z)\) die \emph{Distanzfunktion} des Körpers \(\mathfrak{K}\) nennen.

Für die verschiedenen Punkte \(\mathfrak{p}_{0}\) ist dann \(f(x_{0},y_{0},z_{0})=1\), und für die Punkte der Menge \(\mathfrak{K}\) und nur für diese Punkte gilt \(f(x,y,z)\leqq 1\). Die hier eingeführte Funktion \(f(x,y,z)\) besitzt nun die folgenden Eigenschaften:

1. Für jedes von 0, 0, 0 verschiedene Wertsystem \(x\), \(y\), \(z\) ist \(f(x,y,z)>0\); ferner ist \(f(0,0,0)=0\);

2. Man hat immer
\[f(tx,ty,tz)=tf(x,y,z),\]
wenn \(t>0\) ist.

3. Für beliebige zwei Systeme \(x_{1}\), \(y_{1}\), \(z_{1}\); \(x_{2}\), \(y_{2}\), \(z_{2}\) gilt allgemein:
\[f(x_{1},y_{1},z_{1})+f(x_{2},y_{2},z_{2})\geqq f(x_{1}+x_{2},y_{1}+y_{2},z_{1}+z_{2}).\]

Ist eines der Systeme mit 0, 0, 0 identisch, so versteht sich diese Relation wegen \(f(0,0,0)=0\) von selbst. Wenn \(\frac{x_{2}}{x_{1}}=\frac{y_{2}}{y_{1}}=\frac{z_{2}}{z_{1}}>0\) ist, folgt sie aus 2. Nehmen wir jetzt an, es seien die Punkte \(\mathfrak{p}_{1}(x_{1},y_{1},z_{1})\) und \(\mathfrak{p}_{2}(x_{2},y_{2},z_{2})\) von \(\mathfrak{o}\) verschieden und auch die Richtungen \(\mathfrak{o}\mathfrak{p}_{1}\) und \(\mathfrak{o}\mathfrak{p}_{2}\) voneinander verschieden. Wir setzen
\[f(x_{1},y_{1},z_{1})+f(x_{2},y_{2},z_{2})=s,\ f(x_{1},y_{1},z_{1})=ts,\ f(x_{2},y_{2},z_{2})=(1-t)s;\]
dabei ist \(0<t<1\). Es sei \(\mathfrak{q}_{1}\) der Punkt mit den Koordinaten \(\frac{x_{1}}{ts}\), \(\frac{y_{1}}{ts}\), \(\frac{z_{1}}{ts}\) und \(\mathfrak{q}_{2}\) der Punkt mit den Koordinaten \(\frac{x_{2}}{(1-t)s}\), \(\frac{y_{2}}{(1-t)s}\), \(\frac{z_{2}}{(1-t)s}\); für den einen wie für den anderen Punkt wird dann nach 2.: \(f(x,y,z)=1\). Es gehören diese Punkte also zur Menge \(\mathfrak{K}\) und muß infolgedessen auch jeder Punkt der Strecke \(\mathfrak{q}_{1}\mathfrak{q}_{2}\) zu \(\mathfrak{K}\) gehören, insbesondere also der Punkt \(t\mathfrak{q}_{1}+(1-t)\mathfrak{q}_{2}\) (d. h. der Schwerpunkt von \(\mathfrak{q}_{1}\) und \(\mathfrak{q}_{2}\), wenn dem Punkte \(\mathfrak{q}_{1}\) die Masse \(t\), dem Punkte \(\mathfrak{q}_{2}\) die Masse \(1-t\) beigelegt wird). Dieser Punkt hat die Koordinaten \(\frac{x_{1}+x_{2}}{s}\), \(\frac{y_{1}+y_{2}}{s}\), \(\frac{z_{1}+z_{2}}{s}\) und folgt nunmehr für ihn \(f(x,y,z)\leqq 1\), d. i. mit Rücksicht auf 2. die Ungleichung in 3.

Die Beziehung \(f(-x,\penalty300 -y,\penalty300 -z)=f(x,\penalty300 y,\penalty300 z)\) wird dann und nur dann statthaben, wenn der Körper \(\mathfrak{K}\) den Punkt \(\mathfrak{o}\) als Mittelpunkt hat.

\Head{\SecKey{20-s3}\HeadMark{20-h1456}{§ 3. Stetigkeit der Distanzfunktion und Folgerungen}§ 3. Stetigkeit der Distanzfunktion und Folgerungen.}
Aus 3. folgt
\[f(x,y,z)\leqq f(x,y,0)+f(0,0,z)\leqq f(x,0,0)+f(0,y,0)+f(0,0,z).\]
Es werde der größte Wert unter den sechs Größen \(f(\pm 1,0,0)\), \(f(0,\pm 1,0)\), \NFolio{MK25}{133}\(f(0,0,\pm 1)\) mit \(G\) bezeichnet, so folgt hieraus mit Rücksicht auf die Regel 2. in \Go{or-20-s2}{§ 2} weiter:
\[f(x,y,z)\leqq G(|x|+|y|+|z|).\tag{1}\]
Das durch \(|x|+|y|+|z|\leqq\frac{1}{G}\) definierte \emph{Oktaeder} und um so mehr der durch
\[|x|\leqq\frac{1}{3G},\ |y|\leqq\frac{1}{3G},\ |z|\leqq\frac{1}{3G}\]
definierte \emph{Würfel} sind danach ganz im Körper \(\mathfrak{K}\) enthalten.

Nun geht aus der Regel 3. in \Go{or-20-s2}{§ 2}:
\[\EqKey{or-eq-1458-2}-f(-x_{2},-y_{2},-z_{2})\leqq f(x_{2}+x_{1},y_{2}+y_{1},z_{2}+z_{1})-f(x_{1},y_{1},z_{1})\leqq f(x_{2},y_{2},z_{2}),\tag{2}\]
also
\[\EqKey{or-eq-1458-3}\begin{aligned}|f(x_{2}+x_{1},y_{2}+y_{1},z_{2}+z_{1})-f(x_{1},y_{1},z_{1})|&\leqq G(|x_{2}|+|y_{2}|+|z_{2}|)\\&\leqq\sqrt{3}G\sqrt{x_{2}^{2}+y_{2}^{2}+z_{2}^{2}}\end{aligned}\tag{3}\]
hervor. Diese Beziehung zeigt, daß \(f(x,y,z)\) eine \emph{stetige} Funktion der Argumente \(x\), \(y\), \(z\) ist.

Wir wollen stets mit \(\mathfrak{E}\) die Kugelfläche vom Radius 1 mit dem Nullpunkt \(\mathfrak{o}\) als Mittelpunkt bezeichnen, also den Bereich derjenigen Punkte \(\alpha\), \(\beta\), \(\gamma\), für welche \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\) ist. Unter einer \emph{Richtung} \((\alpha,\beta,\gamma)\), wobei dann stets \(\alpha\), \(\beta\), \(\gamma\) die Koordinaten eines Punktes \(\mathfrak{r}\) dieser Kugelfläche \(\mathfrak{E}\) bedeuten sollen, werden wir die Richtung von \(\mathfrak{o}\) nach \(\mathfrak{r}\) verstehen.

Der Ausdruck \(f(\alpha,\beta,\gamma)\) wird als stetige Funktion seiner Argumente \(\alpha\), \(\beta\), \(\gamma\) in dem \emph{abgeschlossenen} Bereiche der Kugelfläche \(\mathfrak{E}\) ein bestimmtes \emph{Minimum} besitzen. Der Wert dieses Minimum wird wie alle Werte, welche \(f(x,y,z)\) außerhalb des Nullpunktes hat, wesentlich positiv sein. Wir bezeichnen ihn mit \(\frac{1}{R}\), wobei dann \(R\) eine bestimmte positive endliche Größe sein wird. Ferner wird \(f(\alpha,\beta,\gamma)\) auf \(\mathfrak{E}\) ein bestimmtes \emph{Maximum} haben, das wir \(=\frac{1}{r}\) setzen. Dabei gilt jedenfalls \(G\leqq\frac{1}{r}\). Wir haben nun auf \(\mathfrak{E}\) stets \(\frac{1}{r}\geqq f(\alpha,\beta,\gamma)\geqq\frac{1}{R}\). Auf einer Kugelfläche von einem Radius \(t\) mit dem Mittelpunkt \(\mathfrak{o}\) wird dann stets \(\frac{t}{r}\geqq f(x,y,z)\geqq\frac{t}{R}\) sein, d. h. es gilt allgemein
\[\EqKey{or-eq-1460-4}\frac{1}{r}\sqrt{x^{2}+y^{2}+z^{2}}\geqq f(x,y,z)\geqq\frac{1}{R}\sqrt{x^{2}+y^{2}+z^{2}}.\tag{4}\]

Ziehen wir zunächst die untere Grenze für \(f(x,y,z)\) hier in Betracht, so enthält danach die Kugel vom Radius \(R\) und um so mehr der durch
\[|x|\leqq R,\ |y|\leqq R,\ |z|\leqq R\]
definierte Würfel den Körper \(\mathfrak{K}\) ganz in sich. Insbesondere ist hiernach ein konvexer Körper stets \emph{ganz im Endlichen gelegen}, das soll heißen, es bestehen stets für die Koordinaten seiner Punkte obere und untere Grenzen.

\NFolio{MK25}{134}Wegen der Stetigkeit der Funktion \(f(x,y,z)\) ist der konvexe Körper \(\mathfrak{K}\) stets eine \emph{abgeschlossene} Punktmenge, d. h. alle \emph{Häufungsstellen} dieser Menge sind in ihr selbst enthalten, und wird die \emph{Begrenzung} dieser Menge genau von denjenigen Punkten gebildet, für welche \(f(x,y,z)=1\) ist. Die vollständige Begrenzung eines konvexen Körpers bezeichnen wir als eine \emph{konvexe Fläche}.

Derjenige Punkt \(x\), \(y\), \(z\) der Begrenzung von \(\mathfrak{K}\), welcher in einer bestimmten Richtung \((\alpha,\beta,\gamma)\) von \(\mathfrak{o}\) aus liegt, wird bestimmt durch
\[\frac{x}{\alpha}=\frac{y}{\beta}=\frac{z}{\gamma}=\frac{f(x,y,z)}{f(\alpha,\beta,\gamma)}\text{ und }f(x,y,z)=1,\]
also ist \(\frac{1}{f(\alpha,\beta,\gamma)}\) seine Entfernung vom Nullpunkte.

Die Eigenschaft 1° (\Go{or-20-s1}{§ 1}) einer Punktmenge \(\mathfrak{K}\), mit jeder Geraden eine Strecke oder einen Punkt oder keinen Punkt gemein zu haben, können wir in vielen Fällen vorteilhafter durch die Gesamtheit der folgenden drei Eigenschaften ersetzen:

1a) Mit irgend zwei Punkten der Menge gehört stets auch jeder Punkt der dieselben verbindenden Strecke zur Menge,

1b) die Menge ist ganz im Endlichen gelegen,

1c) sie ist eine abgeschlossene Punktmenge.

Daß die Eigenschaft 1° bei einer Punktmenge, die nicht ganz in einer Ebene liegt, diese Eigenschaften 1a), 1b), 1c) nach sich zieht, haben wir soeben gesehen. Indem wir zu diesem Satze für den Raum die analogen Tatsachen für die Ebene und die gerade Linie hinzunehmen, erkennen wir ganz allgemein, daß aus der Eigenschaft 1° die Eigenschaften 1a), 1b), 1c) folgen.

Setzen wir nun umgekehrt für eine Punktmenge \(\mathfrak{K}\) die drei letzteren Eigenschaften voraus. Betrachten wir irgendeine Gerade, die wenigstens zwei Punkte von \(\mathfrak{K}\) enthält, und bestimmen wir die verschiedenen Punkte auf der Geraden mittels einer Kartesischen Koordinate. Wegen 1b) haben wir\Sic{84} dann die Werte dieser Koordinate bei allen denjenigen Punkten der Geraden, welche zu \(\mathfrak{K}\) gehören, eine obere und eine untere Grenze. Wegen 1c) gehören die diesen Grenzwerten der Koordinate entsprechenden zwei Punkte der Geraden dann ebenfalls selbst zu \(\mathfrak{K}\), und wegen 1a) hat dann \(\mathfrak{K}\) mit der Geraden genau die diese zwei Grenzpunkte verbindende Strecke gemein.

Nunmehr können wir die bisher erlangten Resultate in folgender Weise umkehren:

Ist \(f(x,y,z)\) eine beliebige Funktion mit den in \Go{or-20-s2}{§ 2} bei 1., 2., 3. angegebenen Eigenschaften, so stellt der durch \(f(x,y,z)\leqq 1\) definierte Bereich \(\mathfrak{K}\) stets einen konvexen Körper mit dem Nullpunkte als inneren Punkt vor.

\NFolio{MK25}{135}Denn die betreffende Funktion \(f(x,y,z)\) ist jedesmal stetig und danach der Nullpunkt, für den \(f(0,0,0)=0\) ist, ein innerer Punkt von \(\mathfrak{K}\), die Menge \(\mathfrak{K}\) also gewiß nicht ganz in einer Ebene gelegen, ferner ist dann \(\mathfrak{K}\) ganz im Endlichen gelegen und abgeschlossen. Endlich gilt noch die Eigenschaft 1a). Denn sind \(\mathfrak{p}_{1}(x_{1},y_{1},z_{1})\) und \(\mathfrak{p}_{2}(x_{2},y_{2},z_{2})\) irgend zwei verschiedene Punkte aus \(\mathfrak{K}\), also dafür \(f(x_{1},y_{1},z_{1})\leqq 1\), \(f(x_{2},y_{2},z_{2})\Sic{85}\) und ist \(t\) ein Wert \(>0\) und \(<1\), so folgt für den Punkt \(t\mathfrak{p}_{1}+(1-t)\mathfrak{p}_{2}\) der Strecke \(\mathfrak{p}_{1}\mathfrak{p}_{2}\) aus \Go{or-20-s2}{§ 2}, 2. und 3.:
\[f(tx_{1}+(1-t)x_{2},ty_{1}+(1-t)y_{2},tz_{1}+(1-t)z_{2})\leqq t+(1-t)=1,\]
es gehört also die ganze, \(\mathfrak{p}_{1}\) und \(\mathfrak{p}_{2}\) verbindende Strecke zu \(\mathfrak{K}\).

\Head{\SecKey{20-s4}\HeadMark{20-h1473}{§ 4. Polyeder. Stützebenen}§ 4. Polyeder. Stützebenen.}
Bedeutet \(\mathfrak{p}\) einen Punkt mit den Koordinaten \(x\), \(y\), \(z\) und \(s\) eine Konstante, so soll der Punkt, dessen Koordinaten die Werte \(sx\), \(sy\), \(sz\) haben, mit \(s\mathfrak{p}\) bezeichnet werden. Sind \(\mathfrak{p}'(x',y',z')\) und \(\mathfrak{p}''(x'',y'',z'')\) zwei Punkte, so soll unter \(\mathfrak{p}'+\mathfrak{p}''\) der Punkt mit den Koordinaten \(x'+x''\), \(y'+y''\), \(z'+z''\) verstanden werden. --- Bedeutet \(\mathfrak{K}\) eine Menge von Punkten \(\mathfrak{p}\) und \(s\) eine Konstante, so soll \(s\mathfrak{K}\) die Menge der Punkte \(s\mathfrak{p}\) vorstellen.

Sind \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) eine \emph{endliche} Anzahl von Punkten, so bildet die Gesamtheit aller derjenigen Punkte \(\mathfrak{p}\), welche sich in der Form
\[\EqKey{or-eq-1475-5}\mathfrak{p}=t_{1}\mathfrak{p}_{1}+t_{2}\mathfrak{p}_{2}+\cdots+t_{n}\mathfrak{p}_{n}\tag{5}\]
darstellen, so daß dabei
\[\EqKey{or-eq-1475-6}t_{1}\geqq 0,\ t_{2}\geqq 0,\ldots,t_{n}\geqq 0,\ t_{1}+t_{2}+\cdots+t_{n}=1\tag{6}\]
ist, einen Bereich, der die Eigenschaften 1a), 1b), 1c) eines konvexen Körpers besitzt, und den wir als den \emph{konvexen Bezirk} \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) bezeichnen wollen. Der Bereich enthält die Punkte \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) und muß in jedem konvexen Körper, der diese Punkte sämtlich aufnimmt, stets vollständig enthalten sein.

Besitzt einer jener Punkte, z. B. \(\mathfrak{p}_{n}\) außer der selbstverständlichen Darstellung \(t_{1}=0\), \(\ldots\), \(t_{n-1}=0\), \(t_{n}=1\) noch eine zweite Darstellung in der Form \Go{or-eq-1475-5}{(5)} und \Go{or-eq-1475-6}{(6)}, wobei dann also \(t_{n}<1\) ist, so erweist sich dadurch \(\mathfrak{p}_{n}\) bereits als Punkt des konvexen Bezirks \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n-1})\) und ist also der konvexe Bezirk \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n-1},\penalty300 \mathfrak{p}_{n})\) in dem konvexen Bezirke \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n-1})\) enthalten und daher mit letzterem Bezirke identisch. Indem wir in solcher Weise, soweit als möglich, die Anzahl der dem konvexen Bezirk zugrunde liegenden Punkte verringern, verbleiben schließlich gewisse Punkte jener Reihe, etwa \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\) (\(m\leqq n\)) derart, daß der konvexe Bezirk \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) noch mit \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{m})\) identisch ist, daß aber jeder dieser Punkte \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\) in der Form
\[t_{1}\mathfrak{p}_{1}+t_{2}\mathfrak{p}_{2}+\cdots+t_{m}\mathfrak{p}_{m}\text{ mit }t_{1}\geqq 0,\ t_{2}\geqq 0,\ldots,t_{m}\geqq 0,\ t_{1}+t_{2}+\cdots+t_{m}=1\] \NFolio{MK25}{136}und daher auch in der ursprünglich betrachteten Form \Go{or-eq-1475-5}{(5)} und \Go{or-eq-1475-6}{(6)} nur auf eine Weise darstellbar ist.

Diejenigen Punkte \(\mathfrak{p}_{h}\) der Reihe \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\), welche in der Form \Go{or-eq-1475-5}{(5)} und \Go{or-eq-1475-6}{(6)} nur so darzustellen sind, daß \(t_{h}=1\) und die anderen Größen \(t_{g}\) (\(g\neq h\)) Null sind, heißen die \emph{Eckpunkte} des konvexen Bezirks \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\). Auf einer Geraden durch einen Eckpunkt \(\mathfrak{p}_{h}\) können niemals zu beiden Seiten von \(\mathfrak{p}_{h}\) Punkte des konvexen Bezirks liegen.

Liegen die Punkte \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) nicht sämtlich in einer Ebene, so ist der konvexe Bezirk \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) ein konvexer Körper und heißt ein (konvexes) \emph{Polyeder}. --- Wir bemerken, daß alsdann jeder Punkt \(\mathfrak{p}\), der in der Form \Go{or-eq-1475-5}{(5)} und \Go{or-eq-1475-6}{(6)} mit lauter \emph{positiven} Faktoren \(t_{1}\), \(t_{2}\), \(\ldots\), \(t_{n}\) erscheint, stets ein \emph{innerer} Punkt des Polyeders ist. Denn bedeutet \(\mathfrak{e}\) irgendeinen inneren Punkt des Polyeders, wobei nun nicht \(\mathfrak{e}=\mathfrak{p}\) sei, so erscheinen die Punkte \((1+t)\mathfrak{p}-t\mathfrak{e}\) für hinreichend kleines positives \(t\), d. s. also Punkte auf dem Strahle von \(\mathfrak{e}\) durch \(\mathfrak{p}\) über \(\mathfrak{p}\) hinaus, ebenfalls noch in der Form \Go{or-eq-1475-5}{(5)} und \Go{or-eq-1475-6}{(6)}, während diese Punkte nach \Go{or-20-s1}{§ 1} außerhalb des Polyeders liegen müßten, wenn \(\mathfrak{p}\) ein Punkt seiner Begrenzung wäre.

Liegen \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) sämtlich in einer Ebene, aber nicht sämtlich auf einer Geraden, so heißt der konvexe Bezirk \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) ein (konvexes) \emph{Polygon}. Ein jeder Punkt \(\mathfrak{p}\) der Form \Go{or-eq-1475-5}{(5)} und \Go{or-eq-1475-6}{(6)} mit lauter \emph{positiven} Koeffizienten \(t_{h}\) ist dann stets ein \emph{innerer} Punkt des Polygons in der Mannigfaltigkeit seiner Ebene, oder wie wir anstatt dessen lieber sagen wollen, da ein Polygon als eine Punktmenge im Raume überhaupt keinen inneren Punkt hat, ein \emph{inwendiger} Punkt des Polygons.

Liegen \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) sämtlich auf einer Geraden, so reduziert sich der konvexe Bereich \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) auf eine \emph{Strecke}, wofern er nicht bloß einen einzelnen \emph{Punkt} vorstellt.

Ist
\[\EqKey{or-eq-1481-7}\alpha x+\beta y+\gamma z=d,\tag{7}\]
wobei \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\) statthabe, die Gleichung einer Ebene, so bezeichnen wir diejenigen Punkte \(x\), \(y\), \(z\), für welche
\[\alpha x+\beta y+\gamma z>d\]
gilt, als auf der \emph{Seite} \((\alpha,\beta,\gamma)\) dieser Ebene gelegen.

Es sei \(\mathfrak{K}\) eine abgeschlossene Punktmenge; finden wir in \Go{or-eq-1481-7}{(7)} eine Ebene, welche wenigstens einen Punkt von \(\mathfrak{K}\) enthält, aber auf der Seite \((\alpha,\beta,\gamma)\) von sich keinen Punkt von \(\mathfrak{K}\) liegen hat, so daß also in \(\mathfrak{K}\) durchweg
\[\EqKey{or-eq-1482-8}\alpha x+\beta y+\gamma z\leqq d\tag{8}\]
gilt, so bezeichnen wir eine solche Ebene als \emph{Stützebene} an \(\mathfrak{K}\), mit der \NFolio{MK25}{137}(äußeren) \emph{Normalen} \((\alpha,\beta,\gamma)\) und mit der \emph{Bedingung} \Go{or-eq-1482-8}{(8)}. Jeder Punkt von \(\mathfrak{K}\) in der Stützebene gehört notwendig der Begrenzung von \(\mathfrak{K}\) an.

Wir beweisen jetzt den folgenden Satz:

\emph{Für ein Polyeder kann man stets eine endliche Anzahl von Stützebenen angeben, derart, daß durch die Bedingungen dieser Stützebenen der Bereich des Polyeders vollständig charakterisiert ist.}

Es sei \(\mathfrak{P}\) ein Polyeder mit den Eckpunkten \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\). Es sei \(\mathfrak{e}\) irgendein innerer Punkt von \(\mathfrak{P}\). Wir konstruieren jede Verbindungsstrecke \(\mathfrak{p}_{i}\mathfrak{p}_{j}\) von zwei der Eckpunkte und jedesmal, wenn diese Strecke nicht \(\mathfrak{e}\) enthält, die Ebene durch \(\mathfrak{e}\), \(\mathfrak{p}_{i}\), \(\mathfrak{p}_{j}\). Es sei nun \(\mathfrak{p}\) ein solcher Punkt der \emph{Begrenzung} von \(\mathfrak{P}\), der in keiner dieser Ebenen \(\mathfrak{e}\mathfrak{p}_{i}\mathfrak{p}_{j}\) und daher gewiß auch auf keiner Strecke \(\mathfrak{p}_{i}\mathfrak{p}_{j}\) liegt. Der Punkt \(\mathfrak{p}\) erscheint irgendwie in einer Form
\[\mathfrak{p}=t_{i}\mathfrak{p}_{i}+t_{j}\mathfrak{p}_{j}+\cdots+t_{l}\mathfrak{p}_{l},\]
so daß \(i\), \(j\), \(\ldots\), \(l\) Werte der Reihe \(1\), \(2\), \(\ldots\), \(m\) und \(t_{i}\), \(t_{j}\), \(\ldots\), \(t_{l}\) sämtlich \(>0\) und dabei \(t_{i}+t_{j}+\cdots+t_{l}=1\) ist. Dabei können die Punkte nicht sämtlich auf einer Geraden liegen, da ja \(\mathfrak{p}\) auf keiner Strecke \(\mathfrak{p}_{i}\mathfrak{p}_{j}\) liegt; ihre Anzahl ist also \(\geqq 3\). Andererseits aber müssen alle diese Punkte in einer Ebene liegen, denn sonst würde der konvexe Bezirk \((\mathfrak{p}_{i},\penalty300 \mathfrak{p}_{j},\penalty300 \ldots,\penalty300 \mathfrak{p}_{l})\) ein Polyeder und nach einer oben gemachten Bemerkung \(\mathfrak{p}\) ein innerer Punkt dieses Polyeders und daher um so mehr ein innerer Punkt von \(\mathfrak{P}\) selbst sein. Also bildet der konvexe Bereich \((\mathfrak{p}_{i},\penalty300 \mathfrak{p}_{j},\penalty300 \ldots,\penalty300 \mathfrak{p}_{l})\) ein \emph{Polygon}, und ist \(\mathfrak{p}\) nach einer zweiten Bemerkung oben ein \emph{inwendiger} Punkt dieses Polygons.

Jetzt muß die Ebene dieses Polygons eine Stützebene an das Polyeder \(\mathfrak{P}\) sein. Denn die Ebene enthält gewiß nicht \(\mathfrak{e}\), von den Eckpunkten \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\) befindet sich dann notwendig wenigstens einer, etwa \(\mathfrak{p}_{g}\), auf derselben Seite dieser Ebene wie \(\mathfrak{e}\). Hätte nun die Ebene auch auf der entgegengesetzten Seite einen Eckpunkt, etwa \(\mathfrak{p}_{h}\) liegen, so würden die beiden konvexen Bezirke \((\mathfrak{p}_{g},\penalty300 \mathfrak{p}_{i},\penalty300 \mathfrak{p}_{j},\penalty300 \ldots,\penalty300 \mathfrak{p}_{l})\) und \((\mathfrak{p}_{h},\penalty300 \mathfrak{p}_{i},\penalty300 \mathfrak{p}_{j},\penalty300 \ldots,\penalty300 \mathfrak{p}_{l})\) (die \emph{Pyramiden} mit jenem Polygon als Basis und \(\mathfrak{p}_{g}\) bzw. \(\mathfrak{p}_{h}\) als Spitze) durch diese Ebene getrennt sein, und \(\mathfrak{p}\) würde als inwendiger Punkt ihrer gemeinsamen Basis ein innerer Punkt in dem aus den beiden Pyramiden zusammengesetzten Bereiche und um so mehr ein innerer Punkt in \(\mathfrak{P}\) sein, was gegen die Voraussetzung wäre. Damit sind wir zunächst zu folgendem Ergebnisse gekommen:

Bestimmen wir alle Ebenen durch je drei nicht in einer Geraden gelegene der Eckpunkte \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\), so haben wir in dieser endlichen Anzahl von Ebenen gewisse Stützebenen an \(\mathfrak{P}\). Es seien
\[\EqKey{or-eq-1487-9}\alpha^{(\varkappa)}x+\beta^{(\varkappa)}y+\gamma^{(\varkappa)}z\leqq d^{(\varkappa)}\quad(\varkappa=1,2,\ldots,\nu)\tag{9}\] \NFolio{MK25}{138}die Bedingungen dieser verschiedenen Stützebenen an \(\mathfrak{P}\), so gehen diese Stützebenen jedenfalls durch jeden solchen Punkt \(\mathfrak{p}\) der Begrenzung von \(\mathfrak{P}\), der in keiner der Ebenen \(\mathfrak{e}\mathfrak{p}_{i}\mathfrak{p}_{j}\) liegt. Nun können wir aber eine Richtung \((\alpha^{*},\beta^{*},\gamma^{*})\), die in einer jener Ebenen \(\mathfrak{e}\mathfrak{p}_{i}\mathfrak{p}_{j}\) auftritt, da die Anzahl der Ebenen endlich ist, jedenfalls als eine Häufungsstelle von solchen Richtungen \((\alpha,\beta,\gamma)\) darstellen, die nicht diesen Ebenen angehören, und danach ist weiter jeder solche Punkt \(\mathfrak{p}^{*}\) der Begrenzung von \(\mathfrak{P}\), für den \(\mathfrak{e}\mathfrak{p}^{*}\) in eine der Ebenen \(\mathfrak{e}\mathfrak{p}_{i}\mathfrak{p}_{j}\) fällt, eine Häufungsstelle von solchen Punkten \(\mathfrak{p}\) der Begrenzung, für die \(\mathfrak{e}\mathfrak{p}\) nicht in diese Ebenen fällt, welche also in den Ebenen \Go{or-eq-1487-9}{(9)} liegen. Die Ebenen \Go{or-eq-1487-9}{(9)} müssen deshalb überhaupt \emph{jeden} Punkt der Begrenzung von \(\mathfrak{P}\) aufnehmen.

Es gelten im ganzen Bereiche \(\mathfrak{P}\) die Ungleichungen \Go{or-eq-1487-9}{(9)}. Ist aber \(\mathfrak{q}\) ein Punkt außerhalb \(\mathfrak{P}\), so enthält die Strecke \(\mathfrak{e}\mathfrak{q}\) einen Punkt \(\mathfrak{p}\) der Begrenzung von \(\mathfrak{P}\). Führt durch diesen Punkt \(\mathfrak{p}\) etwa die \(\varkappa^{\text{te}}\) der Stützebenen \Go{or-eq-1487-9}{(9)}, so ist der Ausdruck
\[\alpha^{(\varkappa)}x+\beta^{(\varkappa)}y+\gamma^{(\varkappa)}z\]
für \(\mathfrak{e}\) kleiner als \(d^{(\varkappa)}\), für \(\mathfrak{p}\) gleich \(d^{(\varkappa)}\), für \(\mathfrak{q}\) daher größer als \(d^{(\varkappa)}\), also erfüllt \(\mathfrak{q}\) nicht die Bedingungen \Go{or-eq-1487-9}{(9)}. Danach ist der Bereich \(\mathfrak{P}\) genau durch die Ungleichungen \Go{or-eq-1487-9}{(9)} charakterisiert.

In jeder der Ebenen \Go{or-eq-1487-9}{(9)} gehört zu \(\mathfrak{P}\) ein gewisses Polygon, das wir als \emph{Seitenfläche} von \(\mathfrak{P}\) bezeichnen.

\Head{\SecKey{20-s5}\HeadMark{20-h1490}{§ 5. Annäherung an einen konvexen Körper durch konvexe Polyeder}§ 5. Annäherung an einen konvexen Körper durch konvexe Polyeder.}
Es sei wieder \(\mathfrak{K}\) ein beliebiger konvexer Körper mit dem Nullpunkte \(\mathfrak{o}\) im Inneren; es sei \(f(x,y,z)\) seine Distanzfunktion und \(\frac{1}{R}\) das Minimum, \(\frac{1}{r}\) das Maximum von \(f(\alpha,\beta,\gamma)\) auf der Kugelfläche \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\).

Es sei \(\delta\) eine beliebige positive Größe, und konstruieren wir irgendein \emph{Netz} \(\mathfrak{N}\) von lauter kongruenten Würfeln mit der Kante \(\delta\) und Seitenflächen parallel den Koordinatenebenen, die nur in den Seitenflächen aneinanderstoßen und den ganzen Raum lückenlos überdecken. Es seien \(U\) Würfel des Netzes vorhanden, welche überhaupt wenigstens einen Punkt des Körpers \(\mathfrak{K}\) enthalten, und es sei \(\mathfrak{U}\) der Bereich dieser Würfel, \(\overline{\mathfrak{U}}\) der Bereich aller anderen Würfel des Netzes. Der ganze abgeschlossene Bereich \(\overline{\mathfrak{U}}\) enthält keinen Punkt von \(\mathfrak{K}\); die Bereiche \(\mathfrak{U}\) und \(\overline{\mathfrak{U}}\) aber haben ihre Begrenzung gemeinsam. Danach ist auf der Begrenzung von \(\mathfrak{U}\) überall \(f(x,y,z)>1\) und enthält \(\mathfrak{U}\) den Körper \(\mathfrak{K}\) ganz im Inneren.

Denken wir uns die sämtlichen Punkte \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) aufgesucht, die als Eckpunkte der Würfel in \(\mathfrak{U}\) auftreten und konstruieren wir das \NFolio{MK25}{139}kleinste, alle diese Punkte enthaltende konvexe Polyeder \(\mathfrak{P}=(\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\), so wird dieses Polyeder \(\mathfrak{P}\) gewiß alle Würfel aus \(\mathfrak{U}\), also den ganzen Bereich \(\mathfrak{U}\) enthalten, also ebenfalls den Körper \(\mathfrak{K}\) ganz im Inneren enthalten.

Andererseits gibt es in jedem Würfel, der zum Bereiche \(\mathfrak{U}\) beiträgt, wenigstens einen Punkt \(x\), \(y\), \(z\) von \(\mathfrak{K}\), also wofür \(f(x,y,z)\leqq 1\) ist, und dann gilt gemäß \Go{or-20-s3}{§ 3}, \Go{or-eq-1458-2}{(3)}\Sic{86} und \Go{or-eq-1460-4}{(4)} in dem ganzen betreffenden Würfel von der Kante \(\delta\) jedesmal \(f(x,y,z)\leqq 1+\frac{\sqrt{3}}{r}\delta\). Insbesondere gilt daher diese Relation für alle Punkte \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\), und werden alle diese Punkte und mithin auch das ganze Polyeder \(\mathfrak{P}\) vollständig in dem Körper \(\left[1+\frac{\sqrt{3}}{r}\delta\right]\mathfrak{K}\) enthalten sein, der durch Dilatation des Körpers \(\mathfrak{K}\) vom Punkte \(\mathfrak{o}\) aus im Verhältnisse \(1+\frac{\sqrt{3}}{r}\delta:1\) entsteht. Dilatieren wir dann die Körper \(\mathfrak{P}\) und \(\left[1+\frac{\sqrt{3}}{r}\delta\right]\mathfrak{K}\) vom Punkte \(\mathfrak{o}\) aus in dem umgekehrten Verhältnisse \(1:1+\frac{\sqrt{3}}{r}\delta\), so erkennen wir, daß das Polyeder
\[\mathfrak{Q}=\frac{1}{1+\frac{\sqrt{3}}{r}\delta}\mathfrak{P}\]
ganz im Körper \(\mathfrak{K}\) enthalten ist. Wir kommen damit zu dem folgenden wichtigen Satze:

\emph{Ist \(\mathfrak{K}\) ein beliebiger konvexer Körper mit dem Punkte \(\mathfrak{o}\) im Inneren, so kann man stets zwei einander in bezug auf den Punkt \(\mathfrak{o}\) homothetische} (ähnliche und ähnlich gelegene) \emph{Polyeder \(\mathfrak{P}\) und \(\mathfrak{Q}\) konstruieren, so daß \(\mathfrak{K}\) ganz in \(\mathfrak{P}\), andererseits \(\mathfrak{Q}\) ganz in \(\mathfrak{K}\) liegt und dabei das Dilatationsverhältnis zur Erzeugung von \(\mathfrak{P}\) aus \(\mathfrak{Q}\) beliebig wenig größer als 1 ist.}

\Head{\SecKey{20-s6}\HeadMark{20-h1496}{§ 6. Stützebenen eines konvexen Körpers}§ 6. Stützebenen eines konvexen Körpers.}
Wir knüpfen an das letzte Ergebnis noch eine wichtige Bemerkung. Nach der Definition einer Stützebene in \Go{or-20-s4}{§ 4} haben wir unter einer \emph{Stützebene an einen konvexen Körper} eine solche Ebene zu verstehen, welche wenigstens einen Punkt der Begrenzung des Körpers enthält, aber sein Inneres ganz auf einer Seite liegen hat. Wir können nun den Satz beweisen:

\emph{Durch jeden Punkt der Begrenzung eines konvexen Körpers geht wenigstens eine Stützebene an den Körper.}

Durch \Go{or-20-s4}{§ 4} ist dieser Satz bereits für Polyeder sichergestellt. Es sei nun \(\mathfrak{K}\) ein beliebiger konvexer Körper mit \(\mathfrak{o}\) im Inneren, und denken wir uns für ihn wie vorhin das Polyeder \(\mathfrak{P}\) konstruiert. Es sei \(\mathfrak{p}_{0}\) mit den \NFolio{MK25}{140}Koordinaten \(x_{0}\), \(y_{0}\), \(z_{0}\) ein beliebiger Punkt auf der Begrenzung von \(\mathfrak{K}\). Der Strahl von \(\mathfrak{o}\) durch \(\mathfrak{p}_{0}\) treffe die Begrenzung des Polyeders \(\mathfrak{P}\) im Punkte \(\mathfrak{p}\) und es sei
\[\EqKey{or-eq-1499-10}ux+vy+wz\leqq 1\tag{10}\]
die Bedingung einer Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{P}\), also etwa einer Seitenfläche von \(\mathfrak{P}\), welche durch den Punkt \(\mathfrak{p}\) geht.

Da \(\mathfrak{P}\) den Körper \(\mathfrak{K}\) enthält, gilt dann \Go{or-eq-1499-10}{(10)} für jeden beliebigen Punkt \(x\), \(y\), \(z\) in \(\mathfrak{K}\). Da \(\mathfrak{P}\) den Körper \(\mathfrak{K}\) und dieser die Kugel vom Radius \(r\) mit \(\mathfrak{o}\) als Mittelpunkt ganz enthält, andererseits \(\mathfrak{P}\) in
\[\left[1+\frac{\sqrt{3}}{r}\delta\right]\mathfrak{K}\]
und letzterer Körper in der Kugel vom Radius \(\left[1+\frac{\sqrt{3}}{r}\delta\right]R\) mit \(\mathfrak{o}\) als Mittelpunkt enthalten ist, wird
\[\EqKey{or-eq-1500-11}\frac{1}{r}\geqq\sqrt{u^{2}+v^{2}+w^{2}}\geqq\frac{1}{\left[1+\frac{\sqrt{3}}{r}\delta\right]R}\tag{11}\]
sein. Insbesondere gilt \Go{or-eq-1499-10}{(10)} für den Punkt \(\mathfrak{p}_{0}\); andererseits ist das Verhältnis der Längen \(\mathfrak{o}\mathfrak{p}:\mathfrak{o}\mathfrak{p}_{0}\leqq 1+\frac{\sqrt{3}}{r}\delta\) und \(\frac{\mathfrak{p}_{0}\mathfrak{p}}{\mathfrak{o}\mathfrak{p}}\leqq\frac{\sqrt{3}}{r}\delta\), danach folgt
\[\EqKey{or-eq-1500-12}0\leqq 1-(ux_{0}+vy_{0}+wz_{0})\leqq\frac{\sqrt{3}}{r}\delta.\tag{12}\]

Denken wir uns nun für \(\delta\) eine unendliche Reihe nach der Grenze Null konvergierender positiver Werte angenommen, und bestimmen jedesmal in der hier dargelegten Weise zum Punkte \(\mathfrak{p}_{0}\) ein System \(u\), \(v\), \(w\), so werden die betreffenden unendlich vielen Systeme \(u\), \(v\), \(w\) nach der ersten Ungleichung in \Go{or-eq-1500-11}{(11)} wenigstens eine Häufungsstelle \(u_{0}\), \(v_{0}\), \(w_{0}\) besitzen müssen; dabei werden wegen der zweiten Ungleichung in \Go{or-eq-1500-11}{(12)}\Sic{87} diese Werte \(u_{0}\), \(v_{0}\), \(w_{0}\neq 0\), 0, 0 sein. Dann gilt wegen \Go{or-eq-1499-10}{(10)} für jeden Punkt \(x\), \(y\), \(z\) in \(\mathfrak{K}\) die Ungleichung
\[\EqKey{or-eq-1501-13}u_{0}x+v_{0}y+w_{0}z\leqq 1,\tag{13}\]
und wegen \Go{or-eq-1500-12}{(13)}\Sic{88} wird für den Punkt \(x_{0}\), \(y_{0}\), \(z_{0}\) in dieser Ungleichung das Gleichheitszeichen gelten. Also stellt \Go{or-eq-1501-13}{(13)} in der Tat die Bedingung einer durch \(\mathfrak{p}_{0}\) gehenden Stützebene an \(\mathfrak{K}\) dar.

Bedeutet \(\mathfrak{q}\) einen Punkt außerhalb \(\mathfrak{K}\), so trifft die Strecke \(\mathfrak{o}\mathfrak{q}\) die Begrenzung von \(\mathfrak{K}\) in einem Punkte \(\mathfrak{p}_{0}\), und wir können durch \(\mathfrak{p}_{0}\) eine Stützebene an \(\mathfrak{K}\) legen. Eine parallele Ebene dazu durch einen, von \(\mathfrak{p}_{0}\) und \(\mathfrak{q}\) verschiedenen Punkt der Strecke \(\mathfrak{p}_{0}\mathfrak{q}\) hat dann \(\mathfrak{q}\) auf einer Seite, den Körper \(\mathfrak{K}\) ganz auf der anderen Seite von sich liegen.

Wir geben für die hier entwickelten Sätze noch einen anderen Beweis.

\NFolio{MK25}{141}Es sei \(\mathfrak{q}\) ein Punkt außerhalb \(\mathfrak{K}\). Betrachten wir die Entfernung des Punktes \(\mathfrak{q}\) von einem in \(\mathfrak{K}\) beliebig variablen Punkte \(x\), \(y\), \(z\), so besitzt diese stetige Funktion von \(x\), \(y\), \(z\), da \(\mathfrak{K}\) eine abgeschlossene Punktmenge vorstellt, in \(\mathfrak{K}\) ein bestimmtes Minimum. Es sei dann \(\mathfrak{r}\) ein Punkt aus \(\mathfrak{K}\), für den dieses Minimum eintritt, so kann die Ebene durch \(\mathfrak{r}\) senkrecht zur Strecke \(\mathfrak{q}\mathfrak{r}\) keinen Punkt von \(\mathfrak{K}\) auf derselben Seite wie \(\mathfrak{q}\) liegen haben. Denn wäre \(\mathfrak{s}\) ein Punkt von \(\mathfrak{K}\) auf derselben Seite dieser Ebene wie \(\mathfrak{q}\), so würde mit \(\mathfrak{r}\) und \(\mathfrak{s}\) die ganze Strecke \(\mathfrak{r}\mathfrak{s}\) zu \(\mathfrak{K}\) gehören; auf dieser Strecke aber befänden sich jedenfalls Punkte, deren Entfernung von \(\mathfrak{q}\) kleiner als die des Punktes \(\mathfrak{r}\) von \(\mathfrak{q}\) wären. Die Ebene durch \(\mathfrak{q}\) senkrecht auf \(\mathfrak{q}\mathfrak{r}\) enthält nunmehr keinen Punkt von \(\mathfrak{K}\).

Jetzt sei \(\mathfrak{p}_{0}\) ein Punkt der Begrenzung von \(\mathfrak{K}\). Wir nehmen wieder an, daß \(\mathfrak{K}\) den Nullpunkt \(\mathfrak{o}\) im Inneren enthalte. Wenn \(t\) ein Wert \(>0\) und \(<1\) ist, liegt dann der Körper \(t\mathfrak{K}\) ganz im Inneren von \(\mathfrak{K}\) und also \(\mathfrak{p}_{0}\) stets außerhalb \(t\mathfrak{K}\). Nach dem soeben Ausgeführten läßt sich infolgedessen eine Ebene durch \(\mathfrak{p}_{0}\) legen, welche den Körper \(t\mathfrak{K}\) ganz auf einer Seite läßt. Wir benutzen nun eine unendliche Reihe von wachsenden, nach der Grenze 1 konvergierenden Werten \(t\), und stellen jedesmal in der angegebenen Weise dazu eine Ebene \(ux+vy+wz=1\) durch \(\mathfrak{p}_{0}\) her; alsdann können wir ähnlich wie oben einsehen, daß die Wertsysteme \(u\), \(v\), \(w\) in den Gleichungen dieser Ebenen eine vom Systeme 0, 0, 0 verschiedene Häufungsstelle \(u_{0}\), \(v_{0}\), \(w_{0}\) besitzen, die uns eine Stützebene durch \(\mathfrak{p}_{0}\) an \(\mathfrak{K}\) bestimmt.

Die letzten Betrachtungen führen uns noch zu folgendem Satze:

\emph{Sind \(\mathfrak{K}\) und \(\mathfrak{K}^{*}\) zwei verschiedene konvexe Körper, die keinen inneren Punkt miteinander gemein haben, so kann stets eine Ebene konstruiert werden, welche das Innere von \(\mathfrak{K}\) ganz auf einer Seite, das Innere von \(\mathfrak{K}^{*}\) ganz auf der anderen Seite liegen hat.}

Nehmen wir zuerst den Fall an, daß \(\mathfrak{K}\) und \(\mathfrak{K}^{*}\) überhaupt keinen Punkt gemein haben. In der Mannigfaltigkeit aller möglichen Wertsysteme von sechs reellen Variablen \(x\), \(y\), \(z\), \(x^{*}\), \(y^{*}\), \(z^{*}\) bilden diejenigen dieser Systeme, bei denen \(x\), \(y\), \(z\) einen Punkt aus \(\mathfrak{K}\) und \(x^{*}\), \(y^{*}\), \(z^{*}\) einen Punkt aus \(\mathfrak{K}^{*}\) bedeuten, offenbar eine abgeschlossene Menge, weil \(\mathfrak{K}\) sowohl wie \(\mathfrak{K}^{*}\) für sich abgeschlossene Punktmengen sind. Infolgedessen gibt es unter den sämtlichen Entfernungen von je einem Punkte aus \(\mathfrak{K}\) nach je einem Punkte aus \(\mathfrak{K}^{*}\) ein bestimmtes Minimum und es seien z. B. \(\mathfrak{r}\) in \(\mathfrak{K}\) und \(\mathfrak{r}^{*}\) in \(\mathfrak{K}^{*}\) zwei Punkte, welche dieses Minimum der Entfernung zwischen \(\mathfrak{K}\) und \(\mathfrak{K}^{*}\) darbieten. Alsdann zeigt sich, daß die zur Strecke \(\mathfrak{r}\mathfrak{r}^{*}\) senkrechten Ebenen durch die Punkte dieser Strecke einen Parallelstreifen bilden, der das Innere von \(\mathfrak{K}\) ganz auf einer Seite, das Innere von \(\mathfrak{K}^{*}\) ganz auf der anderen Seite von sich liegen hat.

\NFolio{MK25}{142}Haben jedoch \(\mathfrak{K}\) und \(\mathfrak{K}^{*}\) wenigstens einen Punkt ihrer Begrenzungen gemein, so wollen wir uns den Nullpunkt \(\mathfrak{o}\) im Inneren von \(\mathfrak{K}\) gelegen denken, ersetzen \(\mathfrak{K}\) durch \(t\mathfrak{K}\), wobei \(t>0\) und \(<1\) ist, und gelangen zum Beweise unseres Satzes, indem wir eine Reihe nach der Grenze 1 wachsender Werte \(t\) heranziehen.

\Head{\SecKey{20-s7}\HeadMark{20-h1510}{§ 7. Volumen eines konvexen Körpers. Schwerpunkt}§ 7. Volumen eines konvexen Körpers. Schwerpunkt.}
Für die Begründung des Volumenbegriffs ist folgende Bemerkung wichtig: Ein Bereich sei so beschaffen, daß er sich in eine endliche Anzahl von rechtwinkligen Parallelepipeda mit Seitenflächen parallel den Koordinatenebenen, also Bereichen von der Art
\[x_{0}\leqq x\leqq x_{0}+a,\quad y_{0}\leqq y\leqq y_{0}+b,\quad z_{0}\leqq z\leqq z_{0}+c\]
zerschneiden läßt, und enthalte einen zweiten in derselben Art zu zerlegenden Bereich. Indem man alle Ebenen, in welchen Seitenflächen der beiden Reihen von Parallelepipeda liegen, ganz durch die beiden Bereiche hindurchführt, erkennt man leicht, daß die Summe \(\sum abc\) über alle Produkte \(abc\) für die Parallelepipeda des ersteren Bereichs stets größer ist als die entsprechende Summe in bezug auf den zweiten Bereich.

Es sei jetzt \(\mathfrak{K}\) ein beliebiger konvexer Körper. Indem wir eine Parallelverschiebung der Koordinatenachsen zulassen, denken wir uns den Anfangspunkt \(\mathfrak{o}\) als inneren Punkt von \(\mathfrak{K}\) und führen für \(\mathfrak{K}\) die Funktion \(f(x,y,z)\) und die Radien \(r\) und \(R\) wie in \Go{or-20-s2}{§ 2} und \Go{or-20-s3}{§ 3} ein. Es sei \(\varepsilon\) irgendeine positive Größe \(<1\), und betrachten wir irgendein den Raum erfüllendes Netz \(\mathfrak{N}\) von Würfeln mit einer Kante \(\delta\) und gleichzeitig ein zweites solches Netz \(\mathfrak{N}'\) von Würfeln mit einer Kante \(\delta'\), wobei \(\delta\) wie \(\delta'\) beide \(<\frac{r}{\sqrt{3}}\varepsilon\) seien. Es bedeute \(U\) die Anzahl aller der Würfel des Netzes \(\mathfrak{N}\), welche überhaupt wenigstens einen Punkt von \(\mathfrak{K}\) enthalten, und \(A\) die Anzahl aller solchen Würfel aus \(\mathfrak{N}\), welche mit allen ihren Punkten ganz ins Innere von \(\mathfrak{K}\) fallen, ferner bedeute \(\mathfrak{U}\) den Bereich jener \(U\) Würfel und falls \(A>0\) ist, \(\mathfrak{A}\) den Bereich dieser \(A\) Würfel. Endlich mögen \(U'\), \(A'\), \(\mathfrak{U}'\), \(\mathfrak{A}'\) die entsprechenden Anzahlen und Bereiche in bezug auf das zweite Netz \(\mathfrak{N}'\) vorstellen wie \(U\), \(A\), \(\mathfrak{U}\), \(\mathfrak{A}\) in bezug auf \(\mathfrak{N}\).

Weil \(\mathfrak{K}\) und daher auch \(\mathfrak{A}\) ganz in dem Würfel \(|x|\leqq R\), \(|y|\leqq R\), \(|z|\leqq R\) liegt, hat man nach der am Eingange dieses Paragraphen gemachten Bemerkung
\[\EqKey{or-eq-1513-14}A\delta^{3}\leqq 8R^{3}.\tag{14}\]

\NFolio{MK25}{143}Weil \(\mathfrak{K}\) und daher auch \(\mathfrak{U}'\) den Würfel \(|x|\leqq\frac{1}{\sqrt{3}}r\), \(|y|\leqq\frac{1}{\sqrt{3}}r\), \(|z|\leqq\frac{1}{\sqrt{3}}r\) ganz enthält, so gilt andererseits
\[\EqKey{or-eq-1514-15}U'\delta'^{3}\geqq\frac{8}{\sqrt{27}}r^{3}.\tag{15}\]

Da \(\mathfrak{U}'\) den Körper \(\mathfrak{K}\) und \(\mathfrak{K}\) den Bereich \(\mathfrak{A}\) ganz enthält, gilt
\[\EqKey{or-eq-1515-16}U'\delta'^{3}-A\delta^{3}\geqq 0.\tag{16}\]

Ist \(\mathfrak{p}(x,y,z)\) ein Punkt im Körper \((1-\varepsilon)\mathfrak{K}\), so gilt dafür \(f(x,y,z)\leqq 1-\varepsilon<1-\frac{\sqrt{3}}{r}\delta\); alsdann folgt für jeden solchen Punkt, welcher mit \(\mathfrak{p}\) sich in einem und dem nämlichen Würfel von \(\mathfrak{N}\) befindet, wenigstens (s. \Go{or-20-s5}{§ 6}\Sic{89}) \(f(x,y,z)<1\). Danach muß jedenfalls der Körper \((1-\varepsilon)\mathfrak{K}\) mit allen seinen Punkten in den Bereich \(\mathfrak{A}\) aufgenommen werden, und ist gewiß \(A>0\).

Jeder Würfel von \(\mathfrak{U}'\) andererseits enthält wenigstens einen Punkt, wofür \(f(x,y,z)\leqq 1\) ist, und gilt dann in dem ganzen Würfel für alle Punkte \(f(x,y,z)\leqq 1+\frac{\sqrt{3}}{r}\delta\Sic{90}<1+\varepsilon\). Also liegt \(\mathfrak{U}'\) ganz im Körper \((1+\varepsilon)\mathfrak{K}\).

Dilatiert man nun den Bereich \(\mathfrak{A}\), welcher \((1-\varepsilon)\mathfrak{K}\) enthält, vom Nullpunkte \(\mathfrak{o}\) aus in allen Richtungen im Verhältnisse \(1+\varepsilon:1-\varepsilon\), so entsteht ein Bereich, der den Körper \((1+\varepsilon)\mathfrak{K}\) und daher auch den Bereich \(\mathfrak{U}'\) ganz in sich enthält. Danach ist auf Grund der am Anfange gemachten Bemerkung
\[\left(\frac{1+\varepsilon}{1-\varepsilon}\right)^{3}A\delta^{3}\geqq U'\delta'^{3}.\]
Hieraus und aus \Go{or-eq-1515-16}{(16)} und \Go{or-eq-1513-14}{(14)} entnehmen wir nunmehr
\[\EqKey{or-eq-1518-17}0\leqq U'\delta'^{3}-A\delta^{3}\leqq 8R^{3}\left(\left(\frac{1+\varepsilon}{1-\varepsilon}\right)^{3}-1\right).\tag{17}\]
In dieser Relation können wir noch \(U'\delta'^{3}\) mit \(U\delta^{3}\) und andererseits \(A\delta^{3}\) mit \(A'\delta'^{3}\) vertauschen.

Diese Beziehung \Go{or-eq-1518-17}{(17)} zeigt uns, daß mit abnehmender Kante \(\delta\) eines Würfelnetzes \(\mathfrak{N}\) die daraus in bezug auf den Körper \(\mathfrak{K}\) abgeleiteten Größen \(A\delta^{3}\) und \(U\delta^{3}\) nach einem bestimmten und beide nach dem nämlichen Grenzwerte \(V\) konvergieren; die Ungleichung \Go{or-eq-1514-15}{(15)} läßt noch erkennen, daß dieser Grenzwert \(V\) stets \(>0\) ist. Dieser Grenzwert heißt das \emph{Volumen} des Körpers \(\mathfrak{K}\).

Wir stellen sogleich noch die Existenz des \emph{Schwerpunktes} eines konvexen Körpers fest. Bilden wir das Raumintegral
\[\iiint xdxdydz,\] \NFolio{MK25}{144}zunächst erstreckt über die Bereiche \(\mathfrak{U}'\) und \(\mathfrak{A}\), so finden wir bestimmte Werte, die wir gleich
\[\EqKey{or-eq-1520-18}U'\delta'^{3}x_{\mathfrak{U}'}\text{ bzw. }A\delta^{3}x_{\mathfrak{A}}\tag{18}\]
setzen. Nun enthält der Integrationsbereich \(\mathfrak{U}'\) ganz den Bereich \(\mathfrak{A}\), in \(\mathfrak{U}'\) gilt überdies stets \(|x|\leqq(1+\varepsilon)R\). Danach ist der Betrag der Differenz dieser zwei Werte
\[|U'\delta'^{3}x_{\mathfrak{U}'}-A\delta^{3}x_{\mathfrak{A}}|\leqq(1+\varepsilon)R(U'\delta'^{3}-A\delta^{3}).\]
Mit Rücksicht auf \Go{or-eq-1518-17}{(17)} geht daraus hervor, daß mit abnehmender Kante der Würfelnetze die Größen in \Go{or-eq-1520-18}{(18)} nach einer bestimmten Grenze konvergieren, die wir als das Raumintegral \(\iiint xdxdydz\) über \(\mathfrak{K}\) bezeichnen und \(=Vx_{\mathfrak{K}}\) schreiben, worin \(V\) das Volumen von \(\mathfrak{K}\) bedeute. Durch analoge Behandlung der \(y\)- und \(z\)-Koordinaten in \(\mathfrak{K}\) gelangen wir zu zwei entsprechenden Grenzwerten \(y_{\mathfrak{K}}\) und \(z_{\mathfrak{K}}\). Der Punkt, dessen Koordinaten \(x_{\mathfrak{K}}\), \(y_{\mathfrak{K}}\), \(z_{\mathfrak{K}}\) sind, erweist sich sodann als unveränderlich bei Einführung anderer Parallelkoordinaten an Stelle von \(x\), \(y\), \(z\); dieser Punkt heißt der \emph{Schwerpunkt} des Körpers \(\mathfrak{K}\).

\emph{Der Schwerpunkt eines konvexen Körpers ist stets ein innerer Punkt des Körpers.}

Denn ist \(\mathfrak{p}\) irgendein Punkt außerhalb oder auf der Begrenzung von \(\mathfrak{K}\), so können wir nach \Go{or-20-s6}{§ 6} eine Ebene durch \(\mathfrak{p}\) legen, welche auf einer Seite keinen Punkt von \(\mathfrak{K}\) liegen hat. Ist \(Z=0\) die Gleichung dieser Ebene und haben wir in \(\mathfrak{K}\) stets \(Z\geqq 0\), so gilt in \(\mathfrak{A}\) stets \(Z>0\) und ist das Integral \(\iiint Zdxdydz\) über \(\mathfrak{A}\) positiv und gewiß nicht größer als das entsprechende Integral über \(\mathfrak{K}\). Dadurch stellt sich der Wert \(Z\) für den Schwerpunkt von \(\mathfrak{K}\) als \(>0\) heraus, es kann mithin dieser Punkt niemals mit \(\mathfrak{p}\) identisch sein.

\Head{\SecKey{20-s8}\HeadMark{20-h1523}{II. Kapitel. Die konvexen Körper als Ebenengebilde. § 8. Die Stützebenenfunktion eines konvexen Körpers mit dem Nullpunkte im Inneren}II. Kapitel.\NL Die konvexen Körper als Ebenengebilde.\NL § 8. Die Stützebenenfunktion eines konvexen Körpers mit dem Nullpunkte im Inneren.}
Es sei zunächst \(\mathfrak{K}\) wieder ein solcher konvexer Körper, welcher den Nullpunkt \(\mathfrak{o}\) als inneren Punkt enthält. Sind \(u\), \(v\), \(w\) irgendwelche feste Werte, die nicht sämtlich Null sind, und denkt man sich \(x\), \(y\), \(z\) als Koordinaten eines Punktes in \(\mathfrak{K}\) variabel, so besitzt der Ausdruck
\[\EqKey{or-eq-1524-19}ux+vy+wz,\tag{19}\]
da \(\mathfrak{K}\) eine abgeschlossene und ganz im Endlichen gelegene Punktmenge \NFolio{MK25}{145}vorstellt, in \(\mathfrak{K}\) einen bestimmten größten Wert. Wir bezeichnen dieses \emph{Maximum} von \Go{or-eq-1524-19}{(19)} in \(\mathfrak{K}\) mit \(H(u,v,w)\). Alsdann gilt für alle Punkte \(x\), \(y\), \(z\) in \(\mathfrak{K}\) stets
\[\EqKey{or-eq-1524-20}ux+vy+wz\leqq H(u,v,w),\tag{20}\]
und zugleich gibt es stets wenigstens einen solchen Punkt in \(\mathfrak{K}\), für den in dieser Ungleichung das Gleichheitszeichen statthat, so daß \Go{or-eq-1524-20}{(20)} die Bedingung einer Stützebene an \(\mathfrak{K}\) vorstellt. Da der Nullpunkt \(\mathfrak{o}\) als innerer Punkt von \(\mathfrak{K}\) nicht in dieser Ebene liegen kann, ist dann jedesmal \(H(u,v,w)>0\). --- Für das System \(u\), \(v\), \(w=0\), 0, 0 verschwindet der Ausdruck \Go{or-eq-1524-19}{(19)} identisch und setzen wir demgemäß \(H(0,0,0)=0\).

Die hiermit definierte Funktion \(H(u,v,w)\) nennen wir die \emph{Stützebenenfunktion} des Körpers \(\mathfrak{K}\). Diese Funktion ergibt in einfacher Weise die sämtlichen Stützebenen an den Körper \(\mathfrak{K}\). Wir wollen eine nicht durch den Nullpunkt gehende Ebene, deren Gleichung
\[ux+vy+wz=1\]
mit irgendwelchen Konstanten \(u\), \(v\), \(w\neq 0\), 0, 0 lautet, kurz als die Ebene \((u,v,w)\) bezeichnen. Zufolge \Go{or-eq-1524-20}{(20)} wird nun eine solche Ebene \((u,v,w)\) den Körper \(\mathfrak{K}\) nicht treffen und ihn ganz auf der Seite des Nullpunktes liegen haben, oder aber eine Stützebene an \(\mathfrak{K}\) sein oder auch einen Teil von \(\mathfrak{K}\) auf der dem Nullpunkte entgegengesetzten Seite liegen haben, je nachdem
\[H(u,v,w)<1\text{ oder }=1\text{ oder }>1\]
ist. Die Gesamtheit aller Ebenen \((u,v,w)\), welche den Körper \(\mathfrak{K}\) nicht zerschneiden, wird danach durch die Bedingung \(H(u,v,w)\leqq 1\) und die Gesamtheit aller Stützebenen an \(\mathfrak{K}\) wird durch die Bedingung \(H(u,v,w)=1\) definiert.

\emph{Der Körper \(\mathfrak{K}\) ist genau der Bereich aller derjenigen Punkte \(x\), \(y\), \(z\), für welche bei jedem beliebigen Systeme \(u\), \(v\), \(w\) stets}
\[\EqKey{or-eq-1526-20}ux+vy+wz\leqq H(u,v,w)\tag{20}\]
\emph{gilt.}

Denn für jeden Punkt \(x\), \(y\), \(z\) aus \(\mathfrak{K}\) bestehen diese sämtlichen Ungleichungen. Ist aber \(\mathfrak{p}(x,y,z)\) ein Punkt außerhalb \(\mathfrak{K}\), so gibt es auf der Strecke vom Nullpunkte \(\mathfrak{o}\) nach \(\mathfrak{p}\) einen Punkt \(\mathfrak{p}_{0}\) der Begrenzung von \(\mathfrak{K}\). Ist sodann \((u_{0},v_{0},w_{0})\) eine Stützebene durch \(\mathfrak{p}_{0}\) an \(\mathfrak{K}\), so gilt dabei \(H(u_{0},v_{0},w_{0})=1\) und wird für \(\mathfrak{p}\):
\[\EqKey{or-eq-1527-21}u_{0}x+v_{0}y+w_{0}z>1=H(u_{0},v_{0},w_{0});\tag{21}\]
es bestehen also für \(\mathfrak{p}\) nicht sämtliche Ungleichungen \Go{or-eq-1526-20}{(20)}.

\emph{Danach ist ein konvexer Körper \(\mathfrak{K}\)} mit dem Nullpunkte im Inneren \emph{durch Angabe seiner Stützebenenfunktion \(H(u,v,w)\) jedesmal völlig bestimmt.}

\NFolio{MK25}{146}Die Funktion \(H(u,v,w)\) besitzt die folgenden Eigenschaften:

1. Wenn \(u\), \(v\), \(w\neq 0\), 0, 0 ist, gilt stets \(H(u,v,w)>0\). Ferner ist \(H(0,0,0)=0\).

2. Aus der Definition dieser Funktion ergibt sich unmittelbar:
\[H(tu,tv,tw)=tH(u,v,w),\text{ wenn }t>0\text{ ist.}\tag{22}\]

3. Für beliebige zwei Systeme \(u_{1}\), \(v_{1}\), \(w_{1}\); \(u_{2}\), \(v_{2}\), \(w_{2}\) gilt allgemein
\[\EqKey{or-eq-1532-23}H(u_{1},v_{1},w_{1})+H(u_{2},v_{2},w_{2})\geqq H(u_{1}+u_{2},v_{1}+v_{2},w_{1}+w_{2}).\tag{23}\]
Denn nach \Go{or-eq-1526-20}{(20)} gilt für jeden Punkt \(x\), \(y\), \(z\) in \(\mathfrak{K}\)
\[u_{1}x+v_{1}y+w_{1}z\leqq H(u_{1},v_{1},w_{1}),\quad u_{2}x+v_{2}y+w_{2}z\leqq H(u_{2},v_{2},w_{2}),\]
also auch
\[(u_{1}+u_{2})x+(v_{1}+v_{2})y+(w_{1}+w_{2})z\leqq H(u_{1},v_{1},w_{1})+H(u_{2},v_{2},w_{2}).\]
Es gibt aber andererseits wenigstens einen solchen Punkt \(x\), \(y\), \(z\) in \(\mathfrak{K}\), für den die linke Seite der vorstehenden Ungleichung genau
\[=H(u_{1}+u_{2},v_{1}+v_{2},w_{1}+w_{2})\]
ausfällt, und dadurch folgt alsdann die Ungleichung \Go{or-eq-1532-23}{(23)}.

Denken wir uns jetzt zu jeder Ebene \((u,v,w)\), welche den Körper \(\mathfrak{K}\) nicht zerschneidet, den Punkt mit den Koordinaten \(u\), \(v\), \(w\), also den \emph{Pol} der Ebene in bezug auf die Kugelfläche \(\mathfrak{E}\):
\[x^{2}+y^{2}+z^{2}=1\]
konstruiert. Aus den Sätzen in \Go{or-20-s3}{§ 3} erkennen wir alsdann nach diesen Eigenschaften von \(H(u,v,w)\), daß die Gesamtheit aller dieser Pole \(u\), \(v\), \(w\), unter Hinzunahme noch des Nullpunktes, also aller Punkte \(u\), \(v\), \(w\) mit der Bedingung \(H(u,v,w)\leqq 1\) einen gewissen konvexen Körper \(\mathfrak{H}\) mit dem Nullpunkt im Inneren erfüllt. Dieser Körper \(\mathfrak{H}\) möge der \emph{polare} Körper zu \(\mathfrak{K}\) heißen.

Für einen beliebigen Punkt \(x\), \(y\), \(z\) aus \(\mathfrak{K}\) und einen beliebigen Punkt \(u\), \(v\), \(w\) aus \(\mathfrak{H}\) gilt nach \Go{or-eq-1526-20}{(20)} stets
\[\EqKey{or-eq-1534-24}ux+vy+wz\leqq 1.\tag{24}\]

Der Körper \(\mathfrak{H}\) ist dem Obigen zufolge genau der Bereich aller derjenigen einzelnen Systeme \(u\), \(v\), \(w\), für welche bei \emph{jedem} Punkte \(x\), \(y\), \(z\) aus \(\mathfrak{K}\) stets diese Ungleichung \Go{or-eq-1534-24}{(24)} gilt, und wird eben durch diese Eigenschaft aus \(\mathfrak{K}\) abgeleitet.

Andererseits ist nun \(\mathfrak{K}\) genau der Bereich aller einzelnen Punkte \(x\), \(y\), \(z\), für welche bei \emph{jedem} Systeme \(u\), \(v\), \(w\) aus \(\mathfrak{H}\) die Ungleichung \Go{or-eq-1534-24}{(24)} besteht. Denn, wie wir bei \Go{or-eq-1527-21}{(21)} sahen, gibt es, wenn \(x\), \(y\), \(z\) ein Punkt \emph{außerhalb} \(\mathfrak{K}\) ist, stets ein solches System \(u\), \(v\), \(w\), wofür \(H(u,v,w)=1\) ist und \Go{or-eq-1534-24}{(24)} \emph{nicht} gilt. Danach erkennen wir, daß die Beziehung der beiden konvexen Körper \(\mathfrak{K}\) und \(\mathfrak{H}\) hier eine reziproke ist. \emph{Der Körper \(\mathfrak{K}\)} \NFolio{MK25}{147}\emph{ist wieder der polare Körper zu \(\mathfrak{H}\).} Zugleich leuchtet jetzt aus den Sätzen in \Go{or-20-s3}{§ 3} ein, daß eine jede Funktion \(H(u,v,w)\), welche die Bedingungen 1., 2., 3. erfüllt, stets die Stützebenenfunktion eines bestimmten konvexen Körpers \(\mathfrak{K}\) mit dem Nullpunkte im Inneren ist.

Wir fügen noch folgende Bemerkungen über diesen Begriff des polaren Körpers hinzu. Bezeichnet \(\mathfrak{H}\) den polaren Körper zu \(\mathfrak{K}\) und ist \(t\) ein positiver Wert, so ist der polare Körper zu \(t\mathfrak{K}\) der Körper \(\frac{1}{t}\mathfrak{H}\). Enthält \(\mathfrak{K}\) einen anderen konvexen Körper \(\mathfrak{K}^{*}\) mit \(\mathfrak{o}\) im Inneren, so enthält umgekehrt der polare Körper \(\mathfrak{H}^{*}\) zu \(\mathfrak{K}^{*}\) den polaren Körper \(\mathfrak{H}\) zu \(\mathfrak{K}\). Endlich zeigen wir, \emph{daß der polare Körper zu einem Polyeder mit \(\mathfrak{o}\) im Inneren stets wieder ein Polyeder ist.}

Bedeutet \(\mathfrak{K}\) ein Polyeder, so läßt sich nach dem Satze in \Go{or-20-s4}{§ 4} der Bereich der Punkte \(x\), \(y\), \(z\) in \(\mathfrak{K}\) bereits vollständig durch eine endliche Anzahl von Ungleichungen
\[\EqKey{or-eq-1538-25}u^{(\varkappa)}x+v^{(\varkappa)}y+w^{(\varkappa)}z\leqq 1\quad(\varkappa=1,2,\ldots,\nu)\tag{25}\]
charakterisieren. Sowie eine Ungleichung \(\alpha u+\beta v+\gamma w\leqq d\), wobei \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\) und \(d>0\) ist, für \emph{alle} \(\nu\) Systeme \(u\), \(v\), \(w=u^{(\varkappa)}\), \(v^{(\varkappa)}\), \(w^{(\varkappa)}\) gilt, ist jedesmal \(\frac{\alpha}{d}\), \(\frac{\beta}{d}\), \(\frac{\gamma}{d}\) ein Punkt in \(\mathfrak{K}\). Es bedeute \(\mathfrak{h}^{(\varkappa)}\) den Punkt mit den Koordinaten \(u^{(\varkappa)}\), \(v^{(\varkappa)}\), \(w^{(\varkappa)}\) für \(\varkappa=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu\). Zudem ist noch \(\mathfrak{K}\) als Polyeder ganz im Endlichen gelegen, d. h. in einer gewissen Kugel \(x^{2}+y^{2}+z^{2}\leqq R^{2}\) enthalten. Danach kann es nun keine Ebene mit einer Distanz \(<\frac{1}{R}\) von \(\mathfrak{o}\) geben, welche alle die \(\nu\) Punkte \(\mathfrak{h}^{(\varkappa)}\) ganz auf einer Seite von sich liegen hat, d. h. der kleinste, alle diese Punkte enthaltende konvexe Bezirk \(\mathfrak{H}^{*}=(\mathfrak{h}^{(1)},\penalty300 \mathfrak{h}^{(2)},\penalty300 \ldots,\penalty300 \mathfrak{h}^{(\nu)})\) enthält notwendig den Nullpunkt im Inneren und ist also ein Polyeder. Bedeutet jetzt \(\mathfrak{H}\) den polaren Körper zu \(\mathfrak{K}\), so enthält \(\mathfrak{H}\) jeden der Punkte \(\mathfrak{h}^{(\varkappa)}\) und also das ganze Polyeder \(\mathfrak{H}^{*}\). Ist dann \(\mathfrak{K}^{*}\) der zu \(\mathfrak{H}^{*}\) polare Körper, so erfüllt jeder Punkt \(x\), \(y\), \(z\) dieses Körpers alle \(\nu\) Ungleichungen \Go{or-eq-1538-25}{(25)}, also ist \(\mathfrak{K}^{*}\) ganz in \(\mathfrak{K}\) enthalten und enthält daher umgekehrt \(\mathfrak{H}^{*}\) den Körper \(\mathfrak{H}\). Danach ist der polare Körper zu \(\mathfrak{K}\) identisch mit dem Polyeder \((\mathfrak{h}^{(1)},\penalty300 \mathfrak{h}^{(2)},\penalty300 \ldots,\penalty300 \mathfrak{h}^{(\nu)})\).

\Head{\SecKey{20-s9}\HeadMark{20-h1539}{§ 9. Kugeln, die in einem konvexen Körper enthalten sind. Homothetische Körper}§ 9. Kugeln, die in einem konvexen Körper enthalten sind. Homothetische Körper.}
Zu jeder Richtung \((\alpha,\beta,\gamma)\) haben wir in
\[\EqKey{or-eq-1540-26}\alpha x+\beta y+\gamma z\leqq H(\alpha,\beta,\gamma)\tag{26}\]
eine Stützebene an \(\mathfrak{K}\) mit dieser Richtung als (äußerer) Normale, so daß also auf der Seite dieser Ebene, nach der jene Richtung weist, kein Punkt von \(\mathfrak{K}\) liegt. Der senkrechte Abstand dieser Stützebene vom Nullpunkte ist \(H(\alpha,\beta,\gamma)\).

\NFolio{MK25}{148}Bilden wir gemäß \Go{or-20-s2}{§ 2} die Distanzfunktion \(f(x,y,z)\) des Körpers \(\mathfrak{K}\) und wenden die Ungleichung \Go{or-eq-1540-26}{(26)} auf den Punkt der Begrenzung von \(\mathfrak{K}\) an, der in der Richtung \((\alpha,\beta,\gamma)\) von \(\mathfrak{o}\) aus liegt, so folgt
\[\frac{1}{f(\alpha,\beta,\gamma)}\leqq H(\alpha,\beta,\gamma).\]

Es sei \(\mathfrak{K}^{*}\) ein zweiter konvexer Körper mit \(\mathfrak{o}\) im Inneren und \(H^{*}(u,v,w)\) die Stützebenenfunktion von \(\mathfrak{K}^{*}\). \emph{Ist der Körper \(\mathfrak{K}^{*}\) ganz in \(\mathfrak{K}\) enthalten, so gilt für jede Richtung \((\alpha,\beta,\gamma)\)} stets
\[\EqKey{or-eq-1542-27}H^{*}(\alpha,\beta,\gamma)\leqq H(\alpha,\beta,\gamma),\tag{27}\]
und wegen der Regel 2. in \Go{or-20-s8}{§ 8} dann überhaupt allgemein \(H^{*}(u,\penalty300 v,\penalty300 w)\leqq H(u,\penalty300 v,\penalty300 w)\). \emph{Umgekehrt, wenn} allgemein \emph{die Ungleichungen} \Go{or-eq-1542-27}{(27)} \emph{statthaben, so ist} nach \Go{or-eq-1526-20}{(20)} \emph{der Körper \(\mathfrak{K}^{*}\) ganz im Körper \(\mathfrak{K}\) enthalten.}

Ist insbesondere \(\mathfrak{K}\) ein Polyeder und gilt die Ungleichung \Go{or-eq-1542-27}{(27)} für diejenigen Richtungen \((\alpha,\beta,\gamma)\), welche die äußeren Normalen der Seitenflächen von \(\mathfrak{K}\) abgeben, so ist nach \Go{or-20-s4}{§ 4} bereits \(\mathfrak{K}^{*}\) in \(\mathfrak{K}\) enthalten und gilt also jene Ungleichung bereits für jede mögliche Richtung.

Für die Kugel \(x^{2}+y^{2}+z^{2}\leqq t^{2}\) (\(t>0\)) ist \(H^{*}(\alpha,\beta,\gamma)\) konstant gleich dem Radius \(t\). Es sei wie in \Go{or-20-s3}{§ 3} \(r\) das Minimum, \(R\) das Maximum von \(\frac{1}{f(\alpha,\beta,\gamma)}\) auf der Kugelfläche \(\mathfrak{E}\), also \(r\) der Radius der größten in \(\mathfrak{K}\) enthaltenen, \(R\) der Radius der kleinsten, \(\mathfrak{K}\) enthaltenden Kugel mit dem Nullpunkte als Mittelpunkt. Alsdann gilt nach \Go{or-eq-1542-27}{(27)} für \(\mathfrak{K}\) stets \(r\leqq H(\alpha,\beta,\gamma)\) und \(H(\alpha,\beta,\gamma)\leqq R\), aber, wenn \(t\) ein Wert \(>r\) und \(<R\) ist, weder stets \(t\leqq H(\alpha,\beta,\gamma)\) noch stets \(H(\alpha,\beta,\gamma)\leqq t\). Also bedeuten zugleich \(r\) das Minimum und \(R\) das Maximum von \(H(\alpha,\beta,\gamma)\) auf der ganzen Kugelfläche \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\).

Sind \(a\), \(b\), \(c\) irgendwelche feste Werte, so stellt der Ausdruck
\[\EqKey{or-eq-1545-28}H(\alpha,\beta,\gamma)-a\alpha-b\beta-c\gamma\tag{28}\]
den Abstand des Punktes \(a\), \(b\), \(c\) von der Stützebene an \(\mathfrak{K}\) mit der Normale \(\alpha\), \(\beta\), \(\gamma\) vor, und zwar, falls die Stützebene den Körper und den Punkt voneinander trennt, diesen Abstand noch mit negativem Vorzeichen versehen. Der Ausdruck \Go{or-eq-1545-28}{(28)} besitzt auf der Kugelfläche \(\mathfrak{E}\) ein bestimmtes \emph{Minimum}, das wir mit \(r(a,b,c)\) bezeichnen. Dieses Minimum ist immer dann und nur dann noch positiv, wenn \(a\), \(b\), \(c\) ein \emph{innerer} Punkt von \(\mathfrak{K}\) ist, und in solchem Falle bedeutet \(r(a,b,c)\) den Radius der größten Kugel mit \(a\), \(b\), \(c\) als Mittelpunkt, welche noch ganz im Körper \(\mathfrak{K}\) enthalten ist. Weiter stellt der Wert \(r(a,b,c)\) offenbar eine stetige Funktion der Argumente \(a\), \(b\), \(c\) vor und besitzt deshalb in dem abgeschlossenen Bereiche der Punkte des Körpers \(\mathfrak{K}\) ein bestimmtes Maximum, das \(r_{\max}\) heiße und alsdann zugleich das Maximum unter den Radien \NFolio{MK25}{149}aller ganz in \(\mathfrak{K}\) enthaltenen Kugeln bedeutet. Insbesondere ist daher \(r(0,0,0)\leqq r_{\max}\). --- Wir werden in der Folge (\Go{or-20-s23}{§ 23}) beweisen, daß, wenn \(a\), \(b\), \(c\) speziell die Koordinaten des \emph{Schwerpunktes} des Körpers \(\mathfrak{K}\) bedeuten, jedenfalls \(r(a,b,c)\geqq\frac{1}{2}r_{\max}\) ist.

Die zu einer Richtung \((\alpha,\beta,\gamma)\) entgegengesetzte Richtung hat als Kosinus ihrer Neigungswinkel gegen die Achsen \(-\alpha\), \(-\beta\), \(-\gamma\). Die Stützebene an \(\mathfrak{K}\) mit dieser Richtung \((-\alpha,-\beta,-\gamma)\) als (äußerer) Normale hat vom Nullpunkte den Abstand \(H(-\alpha,-\beta,-\gamma)\) und \(\mathfrak{K}\) befindet sich sodann ganz in dem von diesen zwei parallelen Stützebenen begrenzten Streifen
\[-H(-\alpha,-\beta,-\gamma)\leqq\alpha x+\beta y+\gamma z\leqq H(\alpha,\beta,\gamma).\tag{29}\]
Der gegenseitige Abstand dieser zwei parallelen Stützebenen ist \(H(\alpha,\penalty300 \beta,\penalty300 \gamma)+H(-\alpha,\penalty300 -\beta,\penalty300 -\gamma)\). Diese Größe heiße die \emph{Breite} des Körpers \(\mathfrak{K}\) in der Richtung \(\alpha\), \(\beta\), \(\gamma\) (oder \(-\alpha\), \(-\beta\), \(-\gamma\)); sie ist jedenfalls stets \(\geqq 2r_{\max}\).

Wir entwickeln hier noch ein in der Folge nützliches Kriterium zur Entscheidung, ob zwei gegebene konvexe Körper \(\mathfrak{K}\) und \(\mathfrak{K}'\) \emph{homothetisch} sind (auseinander durch \emph{Translation} und \emph{Dilatation} hervorgehen) oder nicht. Wir können jeden der Körper durch eine bestimmte Translation so verschieben, daß sein Schwerpunkt in den Nullpunkt zu liegen kommt. Denken wir uns der Einfachheit wegen, daß solches für beide Körper von vornherein der Fall ist; sind die Körper homothetisch, so muß dann der eine Körper aus dem anderen durch eine Dilatation von dem gemeinsamen Schwerpunkte abzuleiten sein. Es seien nun \(H(u,v,w)\) und \(H'(u,v,w)\) die Stützebenenfunktionen, ferner \(V\) und \(V'\) die Volumina von \(\mathfrak{K}\) und \(\mathfrak{K}'\). Der Körper \(\mathfrak{K}^{*}=\sqrt[3]{\frac{V}{V'}}\mathfrak{K}'\) hat dann dasselbe Volumen \(V\) wie \(\mathfrak{K}\) und muß daher, wenn \(\mathfrak{K}\) und \(\mathfrak{K}'\) homothetisch sind, sich mit \(\mathfrak{K}\) decken. Fallen jedoch \(\mathfrak{K}^{*}\) und \(\mathfrak{K}\) nicht zusammen, so kann auch nicht \(\mathfrak{K}^{*}\) ganz in \(\mathfrak{K}\) enthalten sein, da \(\mathfrak{K}^{*}\) sonst ein kleineres Volumen wie \(\mathfrak{K}\) besäße. Also muß es dann nach \Go{or-eq-1542-27}{(27)} wenigstens eine Richtung \((\alpha,\beta,\gamma)\) geben, wofür \(\sqrt[3]{\frac{V}{V'}}H'(\alpha,\penalty300 \beta,\penalty300 \gamma)>H(\alpha,\penalty300 \beta,\penalty300 \gamma)\) ist.

Betrachten wir nun die Funktion
\[\EqKey{or-eq-1548-30}\sqrt[3]{\frac{V}{V'}}\frac{H'(\alpha,\beta,\gamma)}{H(\alpha,\beta,\gamma)},\tag{30}\]
deren Nenner niemals verschwindet, so hat diese Funktion auf der Kugelfläche \(\mathfrak{E}\) ein bestimmtes \emph{Maximum}, das \(Q\) heiße. Alsdann gilt \(Q=1\) oder \(Q>1\), je nachdem \(\mathfrak{K}\) und \(\mathfrak{K}'\) homothetisch sind oder nicht.

Die Größe \(Q\) bedeutet zugleich den kleinsten Wert, wofür noch alle Ungleichungen
\[\sqrt[3]{\frac{V}{V'}}H'(\alpha,\beta,\gamma)\leqq QH(\alpha,\beta,\gamma)\] \NFolio{MK25}{150}bestehen und also der Körper \(\mathfrak{K}^{*}\) noch im Körper \(Q\mathfrak{K}\) enthalten ist. Für den Fall, daß \(\mathfrak{K}\) ein Polyeder vorstellt, gilt nach einer oben gemachten Bemerkung diese Ungleichung für jede Richtung \((\alpha,\beta,\gamma)\), sowie sie für die (äußeren) Normalen der Seitenflächen von \(\mathfrak{K}\) erfüllt ist, und wird daher der Maximumwert \(Q\) von \Go{or-eq-1548-30}{(30)} bereits bei einer dieser letzteren Richtungen, die in endlicher Anzahl vorhanden sind, zum Vorschein kommen.

Andererseits besitzt die Funktion \Go{or-eq-1548-30}{(30)} auf der Kugeloberfläche \(\mathfrak{E}\) ein bestimmtes, noch positives \emph{Minimum}, das \(q\) heiße, und wird dann \(q=1\) oder \(q<1\) sein, je nachdem \(\mathfrak{K}\) und \(\mathfrak{K}'\) homothetisch sind oder nicht. Die Größen \(Q-1\) und \(1-q\) sind also beide gleichzeitig \(=0\) oder \(>0\).

\Head{\SecKey{20-s10}\HeadMark{20-h1551}{§ 10. Konvexe Körper in beliebiger Lage zum Nullpunkte}§ 10. Konvexe Körper in beliebiger Lage zum Nullpunkte.}
Wir definieren jetzt die Stützebenenfunktion für einen konvexen Körper ohne Rücksicht auf dessen Lage zum Nullpunkte. Es sei \(\mathfrak{K}\) ein beliebiger konvexer Körper und \(\mathfrak{e}\) mit den Koordinaten \(x=a\), \(y=b\), \(z=c\) ein beliebig angenommener Punkt im Inneren von \(\mathfrak{K}\). Durch die Translation des Körpers \(\mathfrak{K}\) vom Punkte \(a\), \(b\), \(c\) nach dem Nullpunkte \(\mathfrak{o}\) erhalten wir einen konvexen Körper \(\mathfrak{K}^{*}\) mit \(\mathfrak{o}\) im Inneren; dieser besteht in der Menge der Punkte \(x-a\), \(y-b\), \(z-c\), während \(x\), \(y\), \(z\) sich in \(\mathfrak{K}\) bewegt. Es sei \(H^{*}(u,v,w)\) die Stützebenenfunktion von \(\mathfrak{K}^{*}\), so bedeutet \(H^{*}(u,v,w)\) das Maximum von
\[u(x-a)+v(y-b)+w(z-c)\]
für die Punkte \(x\), \(y\), \(z\) in \(\mathfrak{K}\). Das Maximum von \(ux+vy+wz\) in \(\mathfrak{K}\) wird dann durch den Ausdruck
\[\EqKey{or-eq-1552-31}H(u,v,w)=H^{*}(u,v,w)+au+bv+cw\tag{31}\]
dargestellt sein; dieses Maximum \(H(u,v,w)\) bezeichnen wir wieder als die \emph{Stützebenenfunktion} von \(\mathfrak{K}\). Dabei erweist sich wieder \(\mathfrak{K}\) genau als der Bereich derjenigen Punkte \(x\), \(y\), \(z\), welche sämtlichen Ungleichungen
\[\EqKey{or-eq-1552-32}ux+vy+wz\leqq H(u,v,w)\tag{32}\]
für alle möglichen Werte \(u\), \(v\), \(w\) genügen, so daß die Stützebenenfunktion jedenfalls wieder den konvexen Körper \(\mathfrak{K}\) vollständig bestimmt.

Nach der Regel 1. in \Go{or-20-s8}{§ 8} war stets \(H^{*}(u,v,w)>0\), wenn \(u\), \(v\), \(w\neq 0\), 0, 0 ist. Diese Ungleichung braucht nun nicht mehr stets für \(H(u,v,w)\) zu gelten; wir finden jedoch aus \Go{or-eq-1552-31}{(31)}:
\[H(u,v,w)+H(-u,-v,-w)=H^{*}(u,v,w)+H^{*}(-u,-v,-w)\]
und können danach folgende Eigenschaften behaupten:

\NFolio{MK25}{151}1. Für die Funktion \(H(u,v,w)\) gilt stets
\[\EqKey{or-eq-1554-33}H(u,v,w)+H(-u,-v,-w)>0,\text{ wenn }u,v,w\neq 0,0,0\tag{33}\]
ist. Außerdem ist \(H(0,0,0)=0\).

Aus den Regeln 2. und 3. für \(H^{*}(u,v,w)\) gemäß \Go{or-20-s8}{§ 8}, finden wir genau wie früher:

2. \(H(tu,\penalty300 tv,\penalty300 tw)=tH(u,\penalty300 v,\penalty300 w)\), wenn \(t>0\) ist.

3. \(H(u_{1},\penalty300 v_{1},\penalty300 w_{1})+H(u_{2},\penalty300 v_{2},\penalty300 w_{2})\geqq H(u_{1}+u_{2},\penalty300 v_{1}+v_{2},\penalty300 w_{1}+w_{2})\).

\noindent Wir beweisen jetzt umgekehrt den folgenden Satz:

Genügt eine Funktion \(H(u,v,w)\) den vorstehenden Bedingungen 1., 2., 3., so ist sie jedesmal die Stützebenenfunktion eines bestimmten konvexen Körpers.

Wir haben zunächst festzustellen, daß unter der gemachten Voraussetzung stets drei Konstanten \(a\), \(b\), \(c\) auf solche Weise bestimmt werden können, daß die Funktion
\[H(u,v,w)-(au+bv+cw)=H^{*}(u,v,w)\]
für alle von 0, 0, 0 verschiedenen Systeme \(u\), \(v\), \(w\) stets \(>0\) ausfällt. Alsdann wird nach den Resultaten in \Go{or-20-s8}{§ 8} diese Funktion \(H^{*}(u,v,w)\) die Stützebenenfunktion eines gewissen konvexen Körpers \(\mathfrak{K}^{*}\) mit dem Nullpunkte im Inneren bilden, und \(H(u,v,w)\) wird die Stützebenenfunktion desjenigen konvexen Körpers \(\mathfrak{K}\) sein, der aus \(\mathfrak{K}^{*}\) durch die Translation vom Nullpunkte nach dem Punkte \(a\), \(b\), \(c\) entsteht, dabei also den letzteren Punkt als inneren aufweist.

Gilt stets \(H(u,v,w)>0\), wenn \(u\), \(v\), \(w\neq 0\), 0, 0 sind, so brauchen wir nur \(a=0\), \(b=0\), \(c=0\) zu nehmen.

Wir setzen jetzt voraus, es sei nicht für jedes System \(u\), \(v\), \(w\neq 0\), 0, 0 stets \(H(u,v,w)>0\), wir nehmen aber zunächst an, daß wenigstens stets \(H(u,v,0)>0\) gelte, so oft \(u\), \(v\neq 0\), 0 sind. Um den Gang des alsdann zu führenden Beweises vorauszusehen, bedenken wir, daß, wenn tatsächlich der durch die Ungleichungen \Go{or-eq-1552-32}{(32)} definierte Bereich ein konvexer Körper ist, die letzte Annahme darauf hinauskommen wird, daß die orthogonale Projektion dieses Körpers auf die \(xy\)-Ebene den Nullpunkt \(x=0\), \(y=0\) als inwendigen Punkt enthält. Alsdann steht zu erwarten, daß die \(z\)-Achse den Körper in einer Strecke \(\mathfrak{c}'\mathfrak{c}''\) durchsetzt und jeder von den Endpunkten verschiedene Punkt dieser Strecke ein innerer Punkt des Körpers wird. Wir haben nun allein aus den Bedingungen 1., 2., 3. für die Funktion \(H(u,v,w)\) abzuleiten, daß auf der \(z\)-Achse innere Punkte des Bereichs \Go{or-eq-1552-32}{(32)} vorhanden sind.

Wir setzen hiernach \(a=0\), \(b=0\) und haben alsdann eine Konstante \(c\) derart zu suchen, daß stets \(H(u,v,w)-cw>0\) ist, wenn \(w\neq 0\) ist. Ersetzen \NFolio{MK25}{152}wir, wenn \(w\neq 0\) ist, \(u\), \(v\) durch \(uw\), \(vw\) und beachten die Regel 1.\Sic{91}, so sollen also nach Voraussetzung \emph{nicht} alle Ungleichungen \(H(u,v,1)>0\), \(H(-u,-v,-1)>0\) gelten, es existiere etwa ein System \(-u^{(0)}\), \(-v^{(0)}\), \(-1\), wofür \(H(-u^{(0)},-v^{(0)},-1)=-c^{(0)}\leqq 0\) ist. Verlangt wird, die Konstante \(c\) derart zu bestimmen, daß stets
\[H(u,v,1)-c>0,\quad H(-u,-v,-1)+c>0\tag{34}\]
ist.

Für die Funktion \(H(u,v,0)\) der zwei Argumente \(u\), \(v\) haben wir \(H(u,v,0)>0\), wenn \(u\), \(v\neq 0\), 0 sind, \(H(0,0,0)=0\), ferner entnehmen wir aus 2. und 3.:
\[\begin{gathered}H(tu,tv,0)=tH(u,v,0),\text{ wenn }t>0\text{ ist,}\\H(u_{1},v_{1},0)+H(u_{2},v_{2},0)\geqq H(u_{1}+u_{2},v_{1}+v_{2},0).\end{gathered}\]

Durch entsprechende Überlegungen, wie sie in \Go{or-20-s3}{§ 3} für die Funktion \(f(x,y,z)\) angestellt wurden, erkennen wir hieraus, daß \(H(u,v,0)\) eine stetige Funktion von \(u\), \(v\) ist, und schließen wir auf die Existenz zweier positiver Größen \(s\) und \(S\) derart, daß stets
\[\EqKey{or-eq-1565-35}\frac{1}{s}\sqrt{u^{2}+v^{2}}\geqq H(u,v,0)\geqq\frac{1}{S}\sqrt{u^{2}+v^{2}}\tag{35}\]
ist. Die Beziehungen
\[-H(-u_{2},-v_{2},0)\leqq H(u_{1}+u_{2},v_{1}+v_{2},1)-H(u_{1},v_{1},1)\leqq H(u_{2},v_{2},0)\]
und die erste Ungleichung in \Go{or-eq-1565-35}{(35)} zeigen uns, daß \(H(u,v,1)\) eine stetige Funktion der Argumente \(u\), \(v\) ist, und analog erkennen wir \(H(-u,-v,-1)\) als stetige Funktion von \(u\), \(v\).

Aus
\[\EqKey{or-eq-1566-36}H(u,v,1)+H(-u^{(0)},-v^{(0)},-1)\geqq H(u-u^{(0)},v-v^{(0)},0)\tag{36}\]
folgt, wenn \(u\), \(v\neq u^{(0)}\), \(v^{(0)}\) ist, \(H(u,v,1)>c^{(0)}\). Für das System \(u=u^{(0)}\), \(v=v^{(0)}\) geht aus \(H(u^{(0)},\penalty300 v^{(0)},\penalty300 1)+H(-u^{(0)},\penalty300 -v^{(0)},\penalty300 -1)>0\) nach Regel 1. die entsprechende Ungleichung hervor, so daß allgemein für jedes mögliche System \(u\), \(v\) stets
\[\EqKey{or-eq-1566-37}H(u,v,1)>c^{(0)}\tag{37}\]
gilt. Aus \Go{or-eq-1566-36}{(36)} unter Berücksichtigung der zweiten Ungleichung in \Go{or-eq-1565-35}{(35)} ergibt sich ferner, daß gewiß nur dann, wenn
\[\EqKey{or-eq-1566-38}\sqrt{(u-u^{(0)})^{2}+(v-v^{(0)})^{2}}\leqq S(H(u^{(0)},v^{(0)},1)+H(-u^{(0)},-v^{(0)},-1))\tag{38}\]
gilt, der Wert \(H(u,v,1)\) sich \(\leqq H(u^{(0)},v^{(0)},1)\) erweisen kann. In dem durch diese Ungleichung \Go{or-eq-1566-38}{(38)} definierten abgeschlossenen Bereiche nun besitzt \(H(u,v,1)\) ein bestimmtes Minimum, dessen Wert \(c''\) sei und das etwa für \(u=u''\), \(v=v''\) eintrete. Für jedes beliebige System \(u\), \(v\) gilt dann
\[\EqKey{or-eq-1566-39}H(u,v,1)\geqq c''.\tag{39}\]
Aus \Go{or-eq-1566-37}{(37)} folgt für \(u=u''\), \(v=v''\) insbesondere \(c''>c^{(0)}\).

\NFolio{MK25}{153}Betrachten wir ferner die Funktion \(H(-u, -v, -1)\); diese besitzt unter anderem den Wert \(-c^{(0)}\), der \(\leqq 0\) ist. Wegen
\[H(-u, -v, -1) + H(u^{(0)}, v^{(0)}, 1) \geqq H(-u + u^{(0)}, -v + v^{(0)}, 0)\]
kann sie Werte, die \(\leqq H(-u^{(0)}, -v^{(0)}, -1)\) sind, jedenfalls nur wieder in dem durch \Go{or-eq-1566-38}{(38)} definierten Bereiche von Systemen \(u\), \(v\) annehmen. In diesem abgeschlossenen Bereiche wird sie ein bestimmtes Minimum \(-c'\) besitzen, wobei \(c' \geqq c^{(0)} \geqq 0\) ist, und es sei \(u = u'\), \(v = v'\) ein solches System, für das \(H(-u', -v', -1) = -c'\) ist. Für jedes mögliche System \(u\), \(v\) gilt dann
\[\EqKey{or-eq-1567-40}H(-u, -v, -1) \geqq -c'. \tag{40}\]

Wir könnten nun an Stelle des Systems \(u^{(0)}\), \(v^{(0)}\) oben auch das System \(u'\), \(v'\) verwenden, und genau wie \(c'' > c^{(0)}\) vorhin finden wir dann \(c'' > c'\). Ist jetzt \(c\) irgendeine Konstante \(> c'\) und \(< c''\), so haben wir nach \Go{or-eq-1566-39}{(39)} und \Go{or-eq-1567-40}{(40)}
\[H(u, v, 1) > c \text{ und } H(-u, -v, -1) > -c\]
und diese Konstante \(c\) entspricht daher den oben gestellten Anforderungen.~---

Wir nehmen jetzt zweitens an, daß auch nicht durchweg \(H(u, v, 0) > 0\) sei, wenn \(u, v \neq 0, 0\) sind, daß aber wenigstens stets \(H(u, 0, 0) > 0\) für ein \(u \neq 0\) gelte, d. h. also daß \(H(1, 0, 0)\) und \(H(-1, 0, 0)\) beide \(> 0\) seien. Alsdann können wir \(a = 0\) setzen und durch eine entsprechende Überlegung für die Funktion \(H(u, v, 0)\) von zwei Argumenten, wie wir sie soeben in bezug auf \(H(u, v, w)\) anstellten, ermitteln wir eine Konstante \(b\) derart, daß \(H(u, v, 0) - bv\) stets \(> 0\) ist, wenn \(v \neq 0\) ist. Damit bekommt die letztere Differenz den Charakter, den wir vorhin für \(H(u, v, w)\) voraussetzten und wir können weiter \(c\) so wählen, daß noch
\[(H(u, v, w) - bv) - cw\]
stets \(> 0\) ist, wenn \(w \neq 0\) ist.

Sind endlich auch nicht \(H(1, 0, 0)\) und \(H(-1, 0, 0)\) beide positiv, so können wir \(a\) so wählen, daß \(a < H(1, 0, 0)\) und \(> -H(-1, 0, 0)\) ist. Damit wird \(H(u, 0, 0) - au > 0\) für jedes \(u \neq 0\), und wir können darauf wie soeben \(b\) und \(c\) nacheinander so bestimmen, daß
\[H(u, v, 0) - au - bv > 0\]
ist, sowie \(v \neq 0\) ist, und endlich \(H(u, v, w) - au - bv - cw > 0\), sowie \(w \neq 0\) ist.

\Head{\SecKey{20-s11}\HeadMark{20-h1571}{§ 11. Ovale. Konvexe Bezirke}§ 11. Ovale. Konvexe Bezirke.}
Eine Punktmenge, welche ganz in einer Ebene gelegen ist und welche dabei 1° mit einer beliebigen Geraden der Ebene sei es eine Strecke, sei \NFolio{MK25}{154}es einen Punkt, sei es keinen Punkt gemein hat, 2° wenigstens drei nicht in einer Geraden gelegene Punkte aufweist, soll ein \emph{Oval} heißen.\Fn{Diese Bezeichnung ist dem Aufsatze von Herrn \Sp{Brunn} „Über Ovale und Eiflächen“ (Inaugural-Dissertation, München, 1887) entnommen.}

Wir können die Betrachtungen in \Go{or-20-s1}{§§ 1}--\Go{or-20-s10}{10} über gewisse räumliche Gebilde sinngemäß auf die ebenen Ovale übertragen. Insbesondere zeigt sich (s. \Go{or-20-s3}{§ 3}), daß ein Oval stets ganz im Endlichen liegt, d. h. für die Koordinaten der sämtlichen Punkte in ihm obere und untere Grenzen existieren, stets abgeschlossen ist, ferner daß in der Ebene des Ovals durch jeden Punkt seiner \emph{Berandung} (Begrenzung in der Mannigfaltigkeit der Ebene) wenigstens eine Gerade geht, welche nicht zu beiden Seiten von sich Punkte des Ovals liegen hat und die wir danach als eine \emph{Stützgerade} an das Oval bezeichnen (s. \Go{or-20-s6}{§ 6}).

Eine Punktmenge, von welcher allein die Eigenschaft 1° der konvexen Körper feststeht, daß sie mit einer jeden Geraden sei es eine Strecke, sei es einen Punkt, sei es keinen Punkt gemein hat, bezeichnen wir schlechthin als einen konvexen \emph{Bezirk}. Ein beliebiger konvexer Bezirk bedeutet entweder einen konvexen Körper oder ein Oval in einer Ebene oder eine geradlinige Strecke oder einen einzelnen Punkt. Jene Grundeigenschaft 1° der konvexen Bezirke ist nach \Go{or-20-s3}{§ 3} gleichbedeutend mit dem Inbegriff der drei Eigenschaften:

1a) die Menge enthält mit irgend zwei Punkten stets auch die ganze dieselben verbindende Strecke;

1b) die Menge ist ganz im Endlichen gelegen;

1c) die Menge ist abgeschlossen.

Wir können jedem konvexen Bezirke \(\mathfrak{K}\) eine \emph{Stützebenenfunktion} \(H(u, v, w)\) zuweisen; dabei definieren wir \(H(u, v, w)\) bei beliebigen Argumenten \(u\), \(v\), \(w\) als das Maximum des Ausdrucks \(ux + vy + wz\) in der Menge der Punkte \(x\), \(y\), \(z\) des Bezirks \(\mathfrak{K}\). Dieser Bezirk \(\mathfrak{K}\) ist sodann jedesmal durch die sämtlichen Ungleichungen
\[\EqKey{or-eq-1578-41}ux + vy + wz \leqq H(u, v, w) \tag{41}\]
völlig charakterisiert. Bei einem beliebigen konvexen Bereich \(\mathfrak{K}\) haben wir für die Stützebenenfunktion \(H(u, v, w)\) im allgemeinen die Regeln 1., 2., 3. wie in \Go{or-20-s10}{§ 10} für einen konvexen Körper, nur müssen wir in der unter \Go{or-eq-1554-33}{(33)} aufgeführten Ungleichung noch das Zeichen \(=\) zulassen, wir können also nur die Bedingung
\[\EqKey{or-eq-1578-42}H(u, v, w) + H(-u, -v, -w) \geqq 0, \tag{42}\]
auch wenn \(u,\penalty300  v,\penalty300  w \neq 0,\penalty300  0,\penalty300  0\) sind, behaupten. Diese Ungleichung \Go{or-eq-1578-42}{(42)} geht daraus hervor, daß das Minimum von \(ux + vy + wz\) in \(\mathfrak{K}\) gleich \(-H(-u, -v, -w)\) ist. Andererseits gilt nun der Satz:

\NFolio{MK25}{155}Eine beliebige Funktion \(H(u, v, w)\), welche allgemein die Bedingungen

1. \(H(u,\penalty300  v,\penalty300  w) + H(-u,\penalty300  -v,\penalty300  -w) \geqq 0\), \(H(0, 0, 0) = 0\),

2. \(H(tu,\penalty300  tv,\penalty300  tw) = tH(u,\penalty300  v,\penalty300  w)\), wenn \(t > 0\) ist,

3. \(H(u_1,\penalty300  v_1,\penalty300  w_1) + H(u_2,\penalty300  v_2,\penalty300  w_2) \geqq H(u_1 + u_2,\penalty300  v_1 + v_2,\penalty300  w_1 + w_2)\)

\noindent erfüllt, ist jedesmal die Stützebenenfunktion eines bestimmten konvexen Bezirks.

In der Tat, gilt dabei in \Go{or-eq-1578-42}{(42)} stets das Zeichen \(>\), wenn \(u,\penalty300  v,\penalty300  w \neq 0,\penalty300  0,\penalty300  0\) sind, so ist nach \Go{or-20-s10}{§ 10} dann \(H(u, v, w)\) die Stützebenenfunktion eines bestimmten konvexen Körpers. Finden wir jedoch irgendein von \(0, 0, 0\) verschiedenes System \(u^{*}\), \(v^{*}\), \(w^{*}\), wofür die Gleichung
\[H(u^{*}, v^{*}, w^{*}) + H(-u^{*}, -v^{*}, -w^{*}) = 0\]
besteht, so zeigen die unter den Ungleichungen \Go{or-eq-1578-41}{(41)} enthaltenen zwei Bedingungen
\[-H(-u^{*}, -v^{*}, -w^{*}) \leqq u^{*}x + v^{*}y + w^{*}z \leqq H(u^{*}, v^{*}, w^{*}),\]
daß der durch diese Ungleichungen \Go{or-eq-1578-41}{(41)} definierte Bereich jedenfalls ganz in der Ebene
\[u^{*}x + v^{*}y + w^{*}z = H(u^{*}, v^{*}, w^{*})\]
liegen muß. Wir denken uns nun eine solche Transformation der orthogonalen Koordinaten vorgenommen, daß in den neuen Koordinaten, für die wir wieder die alten Zeichen verwenden, diese Ebene die \(xy\)-Ebene wird, oder also, wir setzen \(H(0,\penalty300  0,\penalty300  1) = -H(0,\penalty300  0,\penalty300  -1) = 0\) voraus. Alsdann haben wir
\[0 = -H(0, 0, -w) \leqq H(u, v, w) - H(u, v, 0) \leqq H(0, 0, w) = 0,\]
mithin wird allgemein \(H(u,\penalty300  v,\penalty300  w) = H(u,\penalty300  v,\penalty300  0)\) und das System der Ungleichungen \Go{or-eq-1578-41}{(41)} kommt auf das System der Bedingungen
\[\EqKey{or-eq-1584-43}z = 0, \quad ux + vy \leqq H(u, v, 0) \tag{43}\]
hinaus. Ist sodann stets \(H(u,\penalty300  v,\penalty300  0) + H(-u,\penalty300  -v,\penalty300  0) > 0\), wenn \(u, v \neq 0, 0\) sind, so zeigen entsprechende Überlegungen wie in \Go{or-20-s10}{§ 10}, daß der hierdurch definierte Bereich ein Oval in der Ebene \(z = 0\) mit der Stützebenenfunktion \(H(u,\penalty300  v,\penalty300  w) = H(u,\penalty300  v,\penalty300  0)\) ist.

Finden wir weiter noch ein System \(u, v \neq 0, 0\), wofür die eben erwähnte Summe \(= 0\) ist, so erkennen wir dagegen, daß der Bereich \Go{or-eq-1584-43}{(43)} ganz in einer Geraden der \(xy\)-Ebene liegt. Unter Zulassung einer Koordinatentransformation in der \(xy\)-Ebene nehmen wir an, es sei
\[H(0, 1, 0) = -H(0, -1, 0) = 0.\]
Dann folgt allgemein \(H(u,\penalty300  v,\penalty300  0) = H(u,\penalty300  0,\penalty300  0)\) und muß der durch \Go{or-eq-1584-43}{(43)} definierte Bereich in die \(x\)-Achse fallen. Er stellt eine Strecke auf der \NFolio{MK25}{156}\(x\)-Achse vor, wenn \(H(1,\penalty300  0,\penalty300  0) + H(-1,\penalty300  0,\penalty300  0) > 0\) ist. Wenn endlich auch die letztere Summe \(= 0\) ist, gilt durchgehends \(H(u,\penalty300  v,\penalty300  w) + H(-u,\penalty300  -v,\penalty300  -w) = 0\) und reduziert sich der Bereich \Go{or-eq-1584-43}{(43)} auf einen einzigen Punkt.

Aus der Bedeutung der Stützebenenfunktion eines konvexen Bezirks entnehmen wir sofort die Tatsache:

\emph{Sind \(\mathfrak{K}\) und \(\mathfrak{K}^{*}\) zwei konvexe Bezirke mit den Stützebenenfunktionen \(H\) und \(H^{*}\), so ist dann und nur dann \(\mathfrak{K}\) in \(\mathfrak{K}^{*}\) enthalten, wenn für jedes Wertsystem \(u\), \(v\), \(w\) stets}
\[\EqKey{or-eq-1587-44}H(u, v, w) \leqq H^{*}(u, v, w) \tag{44}\]
\emph{gilt.}

Wir erwähnen hier noch eine Methode, die dazu dient, mittels mehrerer konvexer Bezirke einen bestimmten weiteren solchen Bezirk zu definieren.

Sind \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) eine endliche Reihe von konvexen Bezirken mit den Stützebenenfunktionen \(H_1\), \(H_2\), \(\ldots\), \(H_m\) und bedeutet \(H(u, v, w)\) bei beliebigen Argumenten \(u\), \(v\), \(w\) jedesmal das Maximum unter den Werten
\[H_1(u, v, w), \quad H_2(u, v, w), \quad \ldots, \quad H_m(u, v, w), \tag{45}\]
so bildet \(H(u, v, w)\) stets wieder die Stützebenenfunktion eines gewissen konvexen Bezirks. Dieser neue Bezirk, den wir mit \((\mathfrak{K}_1,\penalty300  \mathfrak{K}_2,\penalty300  \ldots,\penalty300  \mathfrak{K}_m)\) bezeichnen wollen, enthält jeden der Bezirke \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) ganz in sich und ist selbst stets in jedem anderen konvexen Bezirke enthalten, der \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) sämtlich in sich aufnimmt.

In der Tat, aus den Regeln 1. und 2. für die \(m\) einzelnen Funktionen \(H_1\), \(H_2\), \(\ldots\), \(H_m\) gehen die entsprechenden Regeln für die Funktion \(H(u, v, w)\) hervor. Bedeuten ferner \(u_1\), \(v_1\), \(w_1\) und \(u_2\), \(v_2\), \(w_2\) zwei beliebige Wertsysteme und ist \(j\) dann ein solcher Index aus der Reihe \(1,\penalty300  2,\penalty300  \ldots,\penalty300  m\), wobei \(H_j(u_1 + u_2, v_1 + v_2, w_1 + w_2)\) möglichst groß ausfällt, so haben wir
\[\begin{aligned} H(u_1 + u_2, v_1 + v_2, w_1 + w_2) &= H_j(u_1 + u_2, v_1 + v_2, w_1 + w_2) \\ &\leqq H_j(u_1, v_1, w_1) + H_j(u_2, v_2, w_2) \leqq H(u_1, v_1, w_1) + H(u_2, v_2, w_2), \end{aligned}\]
also gilt auch die Regel 3. für \(H(u, v, w)\) und diese Funktion ist die Stützebenenfunktion eines bestimmten konvexen Bezirks \(\mathfrak{K}\). Da nun für \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) stets \(H(u,\penalty300  v,\penalty300  w) \geqq H_i(u,\penalty300  v,\penalty300  w)\) ist, so enthält dieser Bezirk \(\mathfrak{K}\) jeden der Bezirke \(\mathfrak{K}_i\). Ist andererseits \(\mathfrak{K}^{*}\) ein beliebiger konvexer Bezirk, der alle \(m\) Bezirke \(\mathfrak{K}_i\) enthält, und \(H^{*}\) die Stützebenenfunktion von \(\mathfrak{K}^{*}\), so muß bei jedem System \(u\), \(v\), \(w\) stets \(H^{*}(u,\penalty300  v,\penalty300  w) \geqq H_i(u,\penalty300  v,\penalty300  w)\) für alle Indizes \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) und also \(H^{*}(u,\penalty300  v,\penalty300  w) \geqq H(u,\penalty300  v,\penalty300  w)\) gelten. Danach enthält dann \(\mathfrak{K}^{*}\) jedesmal den Bezirk \(\mathfrak{K} = (\mathfrak{K}_1,\penalty300  \mathfrak{K}_2,\penalty300  \ldots,\penalty300  \mathfrak{K}_m)\).

Ein duales Analogon zu der eben dargelegten Tatsache haben wir in folgendem Satze:

\NFolio{MK25}{157}Sind \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) eine Reihe von konvexen Körpern, von denen ein jeder den Nullpunkt im Inneren enthält, mit den Distanzfunktionen \(f_1\), \(f_2\), \(\ldots\), \(f_m\) und bedeutet \(f(x, y, z)\) für ein beliebiges System \(x\), \(y\), \(z\) jedesmal das Maximum unter den \(m\) Werten
\[f_1(x, y, z), \quad f_2(x, y, z), \quad \ldots, \quad f_m(x, y, z),\]
so ist \(f(x, y, z)\) wieder die Distanzfunktion eines bestimmten konvexen Körpers mit dem Nullpunkte im Inneren, und dieser neue konvexe Körper besteht genau aus allen denjenigen Punkten, die allen \(m\) Körpern \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) gemeinsam sind.

\Head{\SecKey{20-s12}\HeadMark{20-h1593}{§ 12. Die extremen Punkte eines konvexen Bezirks}§ 12. Die extremen Punkte eines konvexen Bezirks.}
Es sei \(\mathfrak{K}\) mit der Stützebenenfunktion \(H\) ein beliebiger konvexer Bezirk (also ein konvexer Körper oder ein Oval oder eine Strecke oder ein Punkt). Wir bezeichnen einen Punkt \(\mathfrak{p}\) in \(\mathfrak{K}\) als einen \emph{extremen Punkt} von \(\mathfrak{K}\), wenn \(\mathfrak{p}\) auf keine Weise als inwendiger Punkt einer ganz in \(\mathfrak{K}\) enthaltenen Strecke erscheint, d. h. also wenn man nicht in \(\mathfrak{K}\) zwei verschiedene Punkte \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) und dazu einen Wert \(t > 0\) und \(< 1\) finden kann, so daß \(\mathfrak{p} = (1 - t)\mathfrak{p}_1 + t\mathfrak{p}_2\) gilt.

Wir erkennen sofort: Ein innerer Punkt eines konvexen Körpers, ein inwendiger Punkt eines Ovals in der Ebene des Ovals, weiter ein Punkt einer Strecke, der von ihren Endpunkten verschieden ist, bildet niemals einen extremen Punkt des betreffenden konvexen Bezirks.

Denken wir uns nun \(\mathfrak{p}\) als einen extremen Punkt von \(\mathfrak{K}\). Besitzt \(\mathfrak{K}\) innere Punkte, d. h. ist \(\mathfrak{K}\) ein konvexer Körper, so ist \(\mathfrak{p}\) jedenfalls kein innerer Punkt von \(\mathfrak{K}\). Von welcher Art also auch der konvexe Bezirk \(\mathfrak{K}\) sein mag, so gehört \(\mathfrak{p}\) jedenfalls der Begrenzung von \(\mathfrak{K}\) an und können wir daher wenigstens eine Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) konstruieren. Wir bezeichnen diese Stützebene mit \(\{\mathfrak{F}\}\) und es sei \((\alpha, \beta, \gamma)\) ihre (äußere) Normale.

Sodann bedeute \(\mathfrak{F}\) die gesamte Menge von Punkten, welche \(\mathfrak{K}\) in dieser Ebene \(\{\mathfrak{F}\}\) liegen hat und wozu insbesondere der Punkt \(\mathfrak{p}\) gehört. Die Eigenschaft eines konvexen Bezirks überträgt sich von \(\mathfrak{K}\) auf diesen ebenen Bezirk \(\mathfrak{F}\), und wird \(\mathfrak{F}\) entweder ein Oval oder eine Strecke oder einen einzelnen Punkt in der Ebene \(\{\mathfrak{F}\}\) bedeuten.

Ist \(\mathfrak{F}\) ein Oval, so kann \(\mathfrak{p}\) kein inwendiger Punkt dieses Ovals sein, sondern muß notwendig seiner Berandung angehören. Von welcher Art nun auch der Bereich \(\mathfrak{F}\) ist, so können wir daher in jedem Falle in der Ebene \(\{\mathfrak{F}\}\) wenigstens eine Stützgerade durch \(\mathfrak{p}\) an \(\mathfrak{F}\) konstruieren. Wir bezeichnen diese Stützgerade mit \(\{\mathfrak{L}\}\) und es sei \((\alpha', \beta', \gamma')\) ihre (äußere) Normale in der Ebene \(\{\mathfrak{F}\}\).

\NFolio{MK25}{158}Weiter bedeute \(\mathfrak{L}\) die Menge der Punkte, welche \(\mathfrak{F}\) in dieser Geraden \(\{\mathfrak{L}\}\) liegen hat und wozu insbesondere der Punkt \(\mathfrak{p}\) gehört. Die Eigenschaft eines konvexen Bezirks überträgt sich von \(\mathfrak{F}\) weiter auf \(\mathfrak{L}\) und wird daher \(\mathfrak{L}\) entweder eine Strecke oder ein Punkt sein. Im ersteren Falle muß \(\mathfrak{p}\) ein Endpunkt jener Strecke sein, im letzteren \(\mathfrak{L}\) sich auf \(\mathfrak{p}\) reduzieren. Es sei endlich \((\alpha'', \beta'', \gamma'')\) von den beiden Richtungen in der Geraden \(\{\mathfrak{L}\}\) im ersteren Falle diejenige, welche vom Punkte \(\mathfrak{p}\) aus von der Strecke \(\{\mathfrak{L}\}\Sic{92}\) fortführt, im zweiten Falle eine beliebige dieser zwei Richtungen. Die drei Richtungen \((\alpha, \beta, \gamma)\), \((\alpha', \beta', \gamma')\), \((\alpha'', \beta'', \gamma'')\) stehen aufeinander senkrecht, so daß zu jedem extremen Punkte von \(\mathfrak{K}\) in der hier dargelegten Weise wenigstens eine orthogonale Substitution gehört.

Andererseits leuchtet ein, daß zu einer jeden beliebigen linearen Substitution, insbesondere zu einer orthogonalen Substitution
\[\xi = \alpha''x + \beta''y + \gamma''z, \quad \eta = \alpha'x + \beta'y + \gamma'z, \quad \zeta = \alpha x + \beta y + \gamma z \tag{S}\]
stets ein bestimmter Punkt in \(\mathfrak{K}\) gehört, der unter allen Punkten von \(\mathfrak{K}\) zunächst einen möglichst großen Wert von \(\zeta\), nächstdem einen möglichst großen Wert von \(\eta\) und nächstdem einen möglichst großen Wert von \(\xi\) besitzt. Dieser Punkt \(\mathfrak{p}\) ist dann jedesmal ein extremer Punkt von \(\mathfrak{K}\). Denn gehörte \(\mathfrak{p}\) einer Strecke \(\mathfrak{p}_1\mathfrak{p}_2\) an, wobei \(\mathfrak{p}_1\) und \(\mathfrak{p}_2\) zwei von \(\mathfrak{p}\) verschiedene Punkte aus \(\mathfrak{K}\) wären, so kann zunächst \(\zeta\) weder für \(\mathfrak{p}_1\), noch für \(\mathfrak{p}_2\) größer wie für \(\mathfrak{p}\) sein und müßte daher für beide Punkte denselben Wert wie für \(\mathfrak{p}\) haben, weiter müßte \(\eta\) und endlich auch \(\xi\) für \(\mathfrak{p}_1\) und \(\mathfrak{p}_2\) denselben Wert wie für \(\mathfrak{p}\) haben, was unmöglich ist. Wir bezeichnen den in Frage kommenden Punkt \(\mathfrak{p}\) als den zur Substitution (S) gehörenden extremen Punkt von \(\mathfrak{K}\). Sehen wir nun zu, wie dieser zu (S) gehörende extreme Punkt von \(\mathfrak{K}\) sich mittels der Stützebenenfunktion \(H(u, v, w)\) des Bezirks \(\mathfrak{K}\) charakterisieren läßt.

Indem wir uns von vornherein die orthogonale Koordinatentransformation (S) vorgenommen denken, können wir der Einfachheit wegen annehmen, es handle sich speziell um den extremen Punkt, der zu den ursprünglichen Koordinaten, d. h. der Substitution
\[\EqKey{or-eq-1601-46}\xi = x, \quad \eta = y, \quad \zeta = z \tag{46}\]
gehört. Alsdann ist zunächst für \((\alpha, \beta, \gamma)\) die Richtung der positiven \(z\)-Achse einzuführen und also unter \(\{\mathfrak{F}\}\) die Stützebene \(z = H(0, 0, 1)\) an \(\mathfrak{K}\) zu verstehen. Ermitteln wir nun den Bereich \(\mathfrak{F}\) der Punkte von \(\mathfrak{K}\) in dieser Ebene.

Nach den Ausführungen in \Go{or-20-s8}{§ 8} und \Go{or-20-s11}{§ 11} werden in dieser Ebene zu \(\mathfrak{K}\) alle diejenigen Punkte \(x\), \(y\), \(z\) gehören, für deren Koordinaten \(x\), \(y\) bei beliebigen Werten \(u\), \(v\), \(w\) stets
\[ux + vy \leqq H(u, v, w) - wH(0, 0, 1)\] \NFolio{MK25}{159}gilt. Wir setzen zur Abkürzung
\[H(u, v, w) - wH(0, 0, 1) = H'(u, v, w); \tag{47}\]
diese Funktion \(H'\) genügt dann ebenso wie \(H\) den Bedingungen 1., 2., 3. in \Go{or-20-s11}{§ 11}. Dabei wird \(H'(0, 0, 1) = 0\), \(H'(0, 0, -1) \geqq 0\), also allgemein
\[H'(0, 0, t) = 0, \quad H'(0, 0, -t) \geqq 0,\]
wenn \(t > 0\) ist. Aus
\[H'(u, v, w_0) + H'(0, 0, w - w_0) \geqq H'(u, v, w)\]
geht nunmehr, wenn \(w > w_0\) ist, stets \(H'(u,\penalty300  v,\penalty300  w_0) \geqq H'(u,\penalty300  v,\penalty300  w)\) hervor. Danach nimmt die Funktion \(H'(u, v, w)\) mit wachsendem \(w\) bei festen \(u\), \(v\) niemals zu. Andererseits ist stets
\[\begin{gathered} H'(u, v, w) + H'(-u, -v, 0) \geqq H'(0, 0, w) \geqq 0, \\ H'(u, v, w) \geqq -H'(-u, -v, 0), \end{gathered}\]
so daß \(H'(u, v, w)\) bei festen Werten \(u\), \(v\) nicht unter eine bestimmte Grenze sinken kann. Mithin wird die Funktion \(H'(u, v, w)\) bei festen Werten \(u\), \(v\) für ein unbegrenzt wachsendes \(w\), ohne jemals zuzunehmen, nach einer endlichen unteren Grenze konvergieren (die sie auch schon von einem endlichen Werte \(w\) an erreichen kann); diese Grenze \(H'(u, v, +\infty)\) wollen wir schlechthin mit \(H'(u, v)\) bezeichnen. Aus den Eigenschaften der Funktion \(H'(u, v, w)\) gehen folgende Umstände für die Funktion \(H'(u, v)\) hervor:
\[H'(u, v) + H'(-u, -v) \geqq 0, \quad H'(0, 0) = 0; \tag*{1.}\]
\[\EqKey{or-eq-1602-2}H'(tu, tv) = tH'(u, v), \text{ wenn } t > 0 \text{ ist}; \tag*{2.}\]
\[H'(u_1, v_1) + H'(u_2, v_2) \geqq H'(u_1 + u_2, v_1 + v_2). \tag*{3.}\]
Die Punkte \(x\), \(y\), \(z\) des Bezirks \(\mathfrak{F}\) sind nun völlig charakterisiert durch \(z = H(0, 0, 1)\) und die Ungleichungen
\[ux + vy \leqq H'(u, v) \tag{48}\]
für alle möglichen Wertsysteme \(u\), \(v\).

Weiter ist für \((\alpha', \beta', \gamma')\) die Richtung der positiven \(y\)-Achse einzuführen und unter \(\{\mathfrak{L}\}\) die Stützgerade \(y = H'(0, 1)\) an \(\mathfrak{F}\) in der Ebene \(\{\mathfrak{F}\}\) zu verstehen. Durch analoge Betrachtungen, wie sie soeben angestellt wurden, erkennen wir, daß die Funktion
\[H'(u, v) - vH'(0, 1) = H''(u, v) \tag{49}\]
bei festem Werte \(u\) für ein unbegrenzt wachsendes \(v\), ohne jemals zuzunehmen, nach einer endlichen unteren Grenze \(H''(u, +\infty)\) konvergiert, die wir einfach mit \(H''(u)\) bezeichnen. Alsdann gilt
\[H''(0) = 0; \quad H''(tu) = tH''(u), \text{ wenn } t > 0 \text{ ist}; \quad H''(1) + H''(-1) \geqq 0;\] \NFolio{MK25}{160}und finden wir den Bereich \(\mathfrak{L}\) der Punkte von \(\mathfrak{F}\) in der Geraden \(\{\mathfrak{L}\}\) durch
\[z = H(0, 0, 1), \quad y = H'(0, 1), \quad -H''(-1) \leqq x \leqq H''(1) \tag{50}\]
bestimmt.

Endlich soll noch \((\alpha'', \beta'', \gamma'')\) die Richtung der positiven \(x\)-Achse bedeuten und ist der zur Substitution \Go{or-eq-1601-46}{(46)} gehörende extreme Punkt \(\mathfrak{p}\) von \(\mathfrak{K}\) völlig charakterisiert durch die Koordinatenwerte
\[z = H(0, 0, 1), \quad y = H'(0, 1), \quad x = H''(1). \tag{51}\]

Zu jedem konvexen Bezirk \(\mathfrak{K}\) gehören in der hier dargelegten Weise gewisse Bezirke \(\mathfrak{F}\) und \(\mathfrak{L}\) in Ebenen und Geraden und gewisse extreme Punkte \(\mathfrak{p}\). Der Bezirk \(\mathfrak{K}\) besteht alsdann 1) aus seinen inneren Punkten, falls \(\mathfrak{K}\) ein konvexer Körper ist, 2) aus den inwendigen Punkten der Bezirke \(\mathfrak{F}\), soweit diese Ovale sind, 3) aus den inwendigen Punkten der Bezirke \(\mathfrak{L}\), soweit diese Strecken sind, endlich 4) aus den extremen Punkten \(\mathfrak{p}\).

Ist \(\mathfrak{K}\) ein konvexer Körper, \(\mathfrak{p}\) ein beliebiger extremer Punkt von \(\mathfrak{K}\), so finden wir die inneren Punkte von \(\mathfrak{K}\) auf den Strecken von \(\mathfrak{p}\) nach den anderen Punkten der Begrenzung von \(\mathfrak{K}\) gelegen. Ist \(\mathfrak{F}\) ein Oval, \(\mathfrak{p}\) ein beliebiger extremer Punkt von \(\mathfrak{F}\), so liegen die inwendigen Punkte von \(\mathfrak{F}\) auf den Strecken von \(\mathfrak{p}\) nach den anderen Punkten der Berandung von \(\mathfrak{F}\). Ist \(\mathfrak{L}\) eine Strecke, so sind die Endpunkte ihre extremen Punkte.

Überblicken wir diese Tatsachen, so erkennen wir, daß in einem konvexen Bezirk \(\mathfrak{K}\) ein beliebiger Punkt stets entweder selbst ein extremer Punkt von \(\mathfrak{K}\) ist oder einer Strecke oder einem Dreieck oder einem Tetraeder angehört, deren zwei, drei, vier Eckpunkte lauter extreme Punkte von \(\mathfrak{K}\) sind.

Ein konvexer Bezirk \(\mathfrak{K}\) ist auf diese Weise durch die Gesamtheit seiner extremen Punkte völlig bestimmt als der kleinste konvexe Bezirk, der alle diese Punkte aufnimmt. \emph{Ein konvexer Bezirk mit einer endlichen Anzahl von extremen Punkten} stellt danach gemäß den Definitionen in \Go{or-20-s4}{§ 4} stets entweder ein Polyeder oder ein Polygon oder eine Strecke oder einen Punkt vor. Umgekehrt sind bei den eben genannten Bereichen nach einer Bemerkung in \Go{or-20-s4}{§ 4} allein die Eckpunkte extreme Punkte und also die extremen Punkte in der Tat jedesmal nur in endlicher Anzahl vorhanden.

Wir beweisen noch den folgenden Satz:

Ist \(\mathfrak{K}\) ein konvexer Körper mit dem Nullpunkte \(\mathfrak{o}\) im Inneren und \(\varepsilon\) eine beliebige positive Größe, so können wir stets ein Polyeder \(\mathfrak{Q}\) bestimmen, dessen Ecken sämtlich extreme Punkte von \(\mathfrak{K}\) sind, welches daher ganz in \(\mathfrak{K}\) enthalten ist, und so daß andererseits das Polyeder \((1 + \varepsilon)\mathfrak{Q}\) den Körper \(\mathfrak{K}\) ganz enthält.

\NFolio{MK25}{161}In der Tat, wir bestimmen zunächst nach \Go{or-20-s5}{§ 5} ein Polyeder \(\mathfrak{Q}^{*}\) irgendwie so, daß \(\mathfrak{Q}^{*}\) in \(\mathfrak{K}\) und \(\mathfrak{K}\) in \((1 + \varepsilon)\mathfrak{Q}^{*}\) enthalten ist. Jeden einzelnen Eckpunkt \(\mathfrak{q}^{*}\) von \(\mathfrak{Q}^{*}\) können wir, wenn er nicht selbst ein extremer Punkt ist, als Punkt einer Strecke oder eines Dreiecks oder eines Tetraeders darstellen, deren zwei, drei, vier Eckpunkte extreme Punkte von \(\mathfrak{K}\) sind. Es bedeute sodann \(\mathfrak{Q}\) den kleinsten konvexen Bezirk, welcher sämtliche verschiedenen hierbei herangezogenen extremen Punkte von \(\mathfrak{K}\) in sich aufnimmt, so stellt dieser Bezirk \(\mathfrak{Q}\), der natürlich nicht ganz in eine Ebene fällt, ein Polyeder mit diesen extremen Punkten von \(\mathfrak{K}\) als Eckpunkten vor. Dabei enthält nun \(\mathfrak{Q}\) jeden Eckpunkt von \(\mathfrak{Q}^{*}\) und also das ganze Polyeder \(\mathfrak{Q}^{*}\) und wird daher \((1 + \varepsilon)\mathfrak{Q}\) das Polyeder \((1 + \varepsilon)\mathfrak{Q}^{*}\) und somit den Körper \(\mathfrak{K}\) enthalten. Das Polyeder \(\mathfrak{Q}\) entspricht danach allen in dem obigen Satze gestellten Anforderungen.

\Head{\SecKey{20-s13}\HeadMark{20-h1612}{§ 13. Projektionsraum eines konvexen Körpers von einem Punkte seiner Begrenzung. Extreme Stützebenen}§ 13. Projektionsraum eines konvexen Körpers von einem Punkte seiner Begrenzung. Extreme Stützebenen.}
Wir haben jetzt einige Bemerkungen über das Verhalten eines konvexen Körpers in der Umgebung eines Punktes seiner Begrenzung anzuschließen. Es sei \(\mathfrak{K}\) ein konvexer Körper mit der Stützebenenfunktion \(H(u, v, w)\) und \(\mathfrak{p}\) mit den Koordinaten \(x_0\), \(y_0\), \(z_0\) ein beliebiger Punkt seiner Begrenzung. Wir denken uns jeden Strahl von \(\mathfrak{p}\) aus konstruiert, der durch innere Punkte von \(\mathfrak{K}\) geht. Die gesamte Menge der Punkte auf allen diesen Strahlen, mit Ausschluß des Punktes \(\mathfrak{p}\) selbst, werde mit \(\mathfrak{R}'\) bezeichnet. Da um jeden inneren Punkt von \(\mathfrak{K}\) eine Kugel, aus lauter inneren Punkten von \(\mathfrak{K}\) bestehend, konstruiert werden kann, besitzt die Menge \(\mathfrak{R}'\) offenbar nur innere Punkte und enthält also keinen Punkt ihrer Begrenzung. Es sei sodann \(\mathfrak{R}\) diejenige abgeschlossene Menge, welche aus \(\mathfrak{R}'\) und der ganzen Begrenzung von \(\mathfrak{R}'\) besteht; diese Menge \(\mathfrak{R}\) nennen wir den \emph{Projektionsraum} des Körpers \(\mathfrak{K}\) von \(\mathfrak{p}\) aus. Wir denken uns ferner um \(\mathfrak{p}\) als Mittelpunkt eine Kugel vom Radius 1 konstruiert, und das Gebiet \(\mathrm{P}\), welches \(\mathfrak{R}\) mit dieser Kugel gemein hat, heiße der \emph{Projektionssektor} des Körpers \(\mathfrak{K}\) von \(\mathfrak{p}\) aus.

Sind \(\mathfrak{r}_1'\) und \(\mathfrak{r}_2'\) zwei Punkte aus \(\mathfrak{R}'\) auf zwei verschiedenen Strahlen von \(\mathfrak{p}\) aus, so können wir auf diesen Strahlen irgend zwei innere Punkte \(\mathfrak{q}_1\) und \(\mathfrak{q}_2\) von \(\mathfrak{K}\) angeben. Jeder Punkt der Strecke \(\mathfrak{q}_1\mathfrak{q}_2\) ist dann ebenfalls ein innerer Punkt von \(\mathfrak{K}\) und gehört dadurch jeder Punkt der Strecke \(\mathfrak{r}_1'\mathfrak{r}_2'\) wieder zu \(\mathfrak{R}'\). Die Menge \(\mathfrak{R}'\) besitzt also die Eigenschaft 1a) eines konvexen Bezirks.

Zu jedem Punkte \(\mathfrak{r}\) von \(\mathfrak{R}\) gibt es, wenn er nicht zu \(\mathfrak{R}'\) gehört, in beliebig kleiner Entfernung von ihm Punkte \(\mathfrak{r}'\) aus \(\mathfrak{R}'\). Sind \(\mathfrak{r}_1\), \(\mathfrak{r}_2\) zwei \NFolio{MK25}{162}Punkte aus \(\mathfrak{R}\), so wird man daher zwei Punkte \(\mathfrak{r}_1'\), \(\mathfrak{r}_2'\) aus \(\mathfrak{R}'\) angeben können, so daß die Entfernungen \(\mathfrak{r}_1\mathfrak{r}_1'\), \(\mathfrak{r}_2\mathfrak{r}_2'\) unterhalb einer beliebig kleinen Größe liegen, und da die Strecke \(\mathfrak{r}_1'\mathfrak{r}_2'\) ganz zu \(\mathfrak{R}'\) gehört, existiert also auch zu jedem Punkte der Strecke \(\mathfrak{r}_1\mathfrak{r}_2\) in beliebiger Umgebung ein Punkt von \(\mathfrak{R}'\), ist also jeder Punkt dieser Strecke ein Punkt von \(\mathfrak{R}'\) oder doch eine Häufungsstelle von \(\mathfrak{R}'\), mithin stets in \(\mathfrak{R}\) enthalten. Es besitzt also auch die Menge \(\mathfrak{R}\) die Eigenschaft 1a) eines konvexen Bezirks; dabei besteht \(\mathfrak{R}\) aus lauter Strahlen von \(\mathfrak{p}\) aus. Der Raum \(\mathfrak{R}\) besitzt weiter die Eigenschaft 1c) eines konvexen Bezirks, abgeschlossen zu sein, und enthält den ganzen Körper \(\mathfrak{K}\), da jeder Punkt der Begrenzung von \(\mathfrak{K}\) eine Häufungsstelle von inneren Punkten von \(\mathfrak{K}\) ist.

Die Menge \(\mathfrak{R}'\) besteht nun genau aus allen inneren Punkten von \(\mathfrak{R}\). Denn ist \(\mathfrak{r}\) irgendein innerer Punkt von \(\mathfrak{R}\), so können wir vier nicht in einer Ebene gelegene Punkte \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\), \(\mathfrak{r}_4\) aus \(\mathfrak{R}\) so wählen, daß \(\mathfrak{r}\) im Inneren des Tetraeders \((\mathfrak{r}_1,\penalty300  \mathfrak{r}_2,\penalty300  \mathfrak{r}_3,\penalty300  \mathfrak{r}_4)\) liegt. Weiter können wir in beliebiger Nähe von jedem dieser Punkte einen Punkt aus \(\mathfrak{R}'\) finden und daher auch vier Punkte \(\mathfrak{r}_1'\), \(\mathfrak{r}_2'\), \(\mathfrak{r}_3'\), \(\mathfrak{r}_4'\) aus \(\mathfrak{R}'\) wählen, so daß \(\mathfrak{r}\) dem Bezirke \((\mathfrak{r}_1',\penalty300  \mathfrak{r}_2',\penalty300  \mathfrak{r}_3',\penalty300  \mathfrak{r}_4')\) angehört; alsdann aber gehört nach dem vorhin Auseinandergesetzten \(\mathfrak{r}\) selbst zu \(\mathfrak{R}'\). Andererseits kann \(\mathfrak{R}'\), wie wir bereits gesehen haben, keinen Punkt der Begrenzung von \(\mathfrak{R}\) enthalten.

Die Eigenschaften 1a), 1c), \Go{or-eq-1602-2}{2)} eines konvexen Körpers übertragen sich von dem Projektionsraume \(\mathfrak{R}\) sofort auf den Projektionssektor \(\mathrm{P}\); dieser besitzt schließlich noch die Eigenschaft 1b) eines konvexen Bezirks, ganz im Endlichen zu liegen, und stellt somit in der Tat einen konvexen Körper vor. Nach \Go{or-20-s8}{§ 8} ist nun ein konvexer Körper völlig bestimmt durch die Bedingungen seiner Stützebenen, und zwar geht aus den Ausführungen bei \Go{or-eq-1527-21}{(21)} dort hervor, daß zur Charakterisierung des Körpers nicht durchaus seine sämtlichen Stützebenen erforderlich sind, sondern daß dazu bereits die Bedingungen jeder solchen Menge unter den Stützebenen völlig hinreichen, welche für sich schon die Eigenschaft hat, jeden einzelnen Punkt der Begrenzung von \(\mathfrak{K}\) aufzunehmen. Nun baut sich der Projektionssektor \(\mathrm{P}\) aus lauter Radien der Kugel
\[\EqKey{or-eq-1617-52}(x - x_0)^2 + (y - y_0)^2 + (z - z_0)^2 \leqq 1 \tag{52}\]
auf. Durch jeden Endpunkt eines solchen Radius geht eine Tangentialebene dieser Kugel, welche zugleich eine Stützebene an \(\mathrm{P}\) bildet. Ist aber \(\mathfrak{r}\) ein Zwischenpunkt eines solchen Radius und gehört der Begrenzung von \(\mathrm{P}\) an, so kann eine Stützebene durch \(\mathfrak{r}\) an \(\mathrm{P}\) nicht Punkte dieses Radius trennen und muß also durch \(\mathfrak{p}\) gehen, ist somit eine Stützebene durch \(\mathfrak{p}\) an \(\mathrm{P}\) und dann weiter auch an \(\mathfrak{R}\) und endlich an \(\mathfrak{K}\) selbst. Andererseits hat jede Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) den Raum \(\mathfrak{R}'\) ganz auf \NFolio{MK25}{163}einer Seite liegen und ist daher zugleich auch Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{R}\) und an \(\mathrm{P}\).

Hiernach wird nun der Projektionssektor \(\mathrm{P}\) bereits völlig charakterisiert sein durch die Ungleichung \Go{or-eq-1617-52}{(52)}, welche die Bedingungen aller Stützebenen an diese Kugel zusammenfaßt, und zudem durch die Bedingungen aller Stützebenen
\[\EqKey{or-eq-1618-53}\alpha x + \beta y + \gamma z \leqq H(\alpha, \beta, \gamma) \tag{53}\]
an \(\mathfrak{K}\), welche durch \(\mathfrak{p}\) gehen, also die Beziehung
\[\EqKey{or-eq-1618-54}\alpha x_0 + \beta y_0 + \gamma z_0 = H(\alpha, \beta, \gamma) \tag{54}\]
erfüllen. Nach der Art, wie der Projektionsraum \(\mathfrak{R}\) und der Projektionssektor \(\mathrm{P}\) sich gegenseitig bestimmen, wird dann der Projektionsraum \(\mathfrak{R}\) schon allein durch die letzteren Bedingungen \Go{or-eq-1618-53}{(53)}, \Go{or-eq-1618-54}{(54)}, also durch die Bedingungen der sämtlichen vorhandenen Stützebenen durch \(\mathfrak{p}\) an \(\mathfrak{K}\) charakterisiert sein. Die Menge \(\mathfrak{R}'\) endlich bildet, wie wir sahen, das ganze Innere des Raumes \(\mathfrak{R}\).~---

Wir nennen zwei Richtungen unabhängig, wenn sie weder identisch noch einander entgegengesetzt sind, drei Richtungen unabhängig, wenn sie nicht sämtlich einer einzigen Ebene angehören. Wir bezeichnen einen Punkt \(\mathfrak{p}\) der Begrenzung von \(\mathfrak{K}\) als einen \emph{Flächenpunkt} von \(\mathfrak{K}\), wenn durch \(\mathfrak{p}\) nur eine einzige Stützebene an \(\mathfrak{K}\) geht, als einen \emph{Kantenpunkt} von \(\mathfrak{K}\), wenn durch \(\mathfrak{p}\) mehrere Stützebenen an \(\mathfrak{K}\) gehen, aber deren Normalenrichtungen sämtlich einer Ebene angehören, als einen \emph{Eckpunkt} von \(\mathfrak{K}\), wenn durch \(\mathfrak{p}\) sich drei solche Stützebenen an \(\mathfrak{K}\) legen lassen, deren Normalen nicht sämtlich einer einzigen Ebene angehören.

Gilt in \(\mathfrak{K}\) durchweg \(\varphi \leqq 0\), wobei \(\varphi = 0\) die Gleichung einer Ebene, aber nicht durchaus einer Stützebene an \(\mathfrak{K}\) vorstellt, so wollen wir den durch \(\varphi \leqq 0\) bestimmten Bereich als einen \emph{Halbraum um} \(\mathfrak{K}\) bezeichnen. Sind in diesem Sinne \(\varphi_1 \leqq 0\), \(\varphi_2 \leqq 0\) zwei Halbräume um \(\mathfrak{K}\) und sind \(c_1\), \(c_2\) zwei positive Konstante, so gilt in \(\mathfrak{K}\) auch stets \(\varphi = c_1\varphi_1 + c_2\varphi_2 \leqq 0\) und stellt also diese Bedingung \(\varphi \leqq 0\) jedesmal wieder einen Halbraum um \(\mathfrak{K}\) dar. Wir bezeichnen nun einen Halbraum \(\varphi \leqq 0\) um \(\mathfrak{K}\) als einen \emph{extremen} Halbraum um \(\mathfrak{K}\), wenn es nicht möglich ist, zwei \emph{verschiedene} Halbräume \(\varphi_1 \leqq 0\), \(\varphi_2 \leqq 0\) um \(\mathfrak{K}\) und zwei positive Konstanten \(c_1\), \(c_2\) so zu wählen, daß \(\varphi = c_1\varphi_1 + c_2\varphi_2\) ist.

Wir denken uns jetzt der Einfachheit wegen den Anfangspunkt \(\mathfrak{o}\) der Koordinaten im Inneren von \(\mathfrak{K}\) gelegen, um gemäß \Go{or-20-s8}{§ 8} den polaren Körper \(\mathfrak{H}\) von \(\mathfrak{K}\) einzuführen. Es gilt dann stets \(H(u, v, w) > 0\), wenn \(u,\penalty300  v,\penalty300  w \neq 0,\penalty300  0,\penalty300  0\) sind. Die Bedingung eines jeden den Nullpunkt im Inneren einschließenden Halbraumes können wir in die Form
\[\psi = ux + x\Sic{93}y + wz - 1 \leqq 0 \tag{55}\] \NFolio{MK25}{164}setzen, und ein solcher „Halbraum \((u, v, w)\)“ enthält den ganzen Körper \(\mathfrak{K}\), jedesmal dann, wenn \(H(u, v, w) \leqq 1\) ist. Andererseits besteht der polare Körper \(\mathfrak{H}\) aus allen Punkten mit Koordinaten \(u\), \(v\), \(w\), wobei \(H(u, v, w) \leqq 1\) ist, und entsprechen jetzt die extremen Halbräume \((u, v, w)\) um \(\mathfrak{K}\) offenbar genau den extremen Punkten \((u, v, w)\) des Körpers \(\mathfrak{H}\). Da letztere Punkte notwendig der Begrenzung von \(\mathfrak{H}\) angehören, also für sie stets \(H(u, v, w) = 1\) ist, sehen wir zunächst, daß die Bedingung eines extremen Halbraumes um \(\mathfrak{K}\) jedenfalls zugleich die Bedingung einer \emph{Stützebene} an \(\mathfrak{K}\) vorstellt; die bezüglichen Stützebenen bezeichnen wir als \emph{extreme} Stützebenen an \(\mathfrak{K}\).

Dem Punkte \(\mathfrak{p}(x_0, y_0, z_0)\) auf der Begrenzung von \(\mathfrak{K}\) entspricht dualistisch die Stützebene
\[x_0u + y_0v + z_0w - 1 \leqq 0 \tag{56}\]
an \(\mathfrak{H}\). Die Menge der Punkte von \(\mathfrak{H}\) in dieser Ebene wollen wir mit \(\mathfrak{D}(\mathfrak{p})\) bezeichnen; jeder Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) mit einer Bedingung \(u_0x + v_0y + w_0z - 1 \leqq 0\) entspricht in \(\mathfrak{D}(\mathfrak{p})\) ein Punkt \((u_0, v_0, w_0)\). Je nachdem nun \(\mathfrak{p}\) ein Flächen-, Kanten-, Eckpunkt von \(\mathfrak{K}\) ist, wird \(\mathfrak{D}(\mathfrak{p})\) einen einzelnen Punkt oder eine Strecke oder ein Oval vorstellen. Auf Grund der oben abgeleiteten Resultate erkennen wir nun die folgenden Umstände.

Ist zunächst \(\mathfrak{p}\) ein \emph{Flächenpunkt} von \(\mathfrak{K}\) und \(\psi \leqq 0\) die Bedingung der einzigen alsdann vorhandenen Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\), so wird der Projektionsraum \(\mathfrak{R}\) des Körpers \(\mathfrak{K}\) von \(\mathfrak{p}\) aus der ganze \emph{Halbraum} \(\psi \leqq 0\).

Ist zweitens \(\mathfrak{p}\) ein \emph{Kantenpunkt} von \(\mathfrak{K}\), so gibt es zwei extreme Stützebenen durch \(\mathfrak{p}\) an \(\mathfrak{K}\), deren Bedingungen \(\psi_1 \leqq 0\), \(\psi_2 \leqq 0\) seien, und diese haben dann die Bedingung jeder anderen durch \(\mathfrak{p}\) an \(\mathfrak{K}\) vorhandenen Stützebene in einer Form \((1 - t)\psi_1 + t\psi_2 \leqq 0\), \(0 < t < 1\) zur Folge. Der Projektionsraum \(\mathfrak{R}\) des Körpers \(\mathfrak{K}\) von \(\mathfrak{p}\) aus wird hier der durch die beiden Ungleichungen \(\psi_1 \leqq 0\), \(\psi_2 \leqq 0\) dargestellte \emph{Keil}.

Wir schalten jetzt eine Bemerkung in bezug auf die ebenen Figuren ein. Wir können die hier für den Raum und konvexe Körper eingeführten Begriffe sinngemäß auf die Ebene und Ovale übertragen. Ist \(\mathfrak{S}\) ein ebenes Oval, \(\mathfrak{s}\) ein Punkt seiner Berandung, so nennen wir \(\mathfrak{s}\) einen \emph{Linienpunkt} oder einen \emph{Eckpunkt} von \(\mathfrak{S}\), je nachdem in der Ebene von \(\mathfrak{S}\) durch \(\mathfrak{s}\) nur eine oder mehrere Stützgeraden an \(\mathfrak{S}\) gehen. Wir bilden sodann in der gehörigen Weise die Begriffe der extremen Halbebene um \(\mathfrak{S}\) und der extremen Stützgeraden an \(\mathfrak{S}\) und erkennen: Im Falle eines Linienpunktes \(\mathfrak{s}\) ist die einzige Stützgerade durch \(\mathfrak{s}\) an \(\mathfrak{S}\) eine extreme Stützgerade an \(\mathfrak{S}\), im Falle eines Eckpunktes \(\mathfrak{s}\) gibt es zwei verschiedene extreme Stützgeraden durch \(\mathfrak{s}\) an \(\mathfrak{S}\), aus welchen dann die Bedingungen aller übrigen Stützgeraden der „Eckstützgeraden“ durch \(\mathfrak{s}\) an \(\mathfrak{S}\) folgen.

\NFolio{MK25}{165}Jetzt nehmen wir drittens \(\mathfrak{p}\) als einen \emph{Eckpunkt} von \(\mathfrak{K}\) an, wobei dann \(\mathfrak{D}(\mathfrak{p})\) ein Oval vorstellt. Diejenigen Stützebenen durch \(\mathfrak{p}\) an \(\mathfrak{K}\), welche den \emph{inwendigen} Punkten dieses Ovals entsprechen, bezeichnen wir als \emph{Eckstützebenen} durch \(\mathfrak{p}\) an \(\mathfrak{K}\). Zu jedem inwendigen Punkte \(\mathfrak{d}\) von \(\mathfrak{D}(\mathfrak{p})\) können wir drei nicht in gerader Linie gelegene Punkte \(\mathfrak{d}_1\), \(\mathfrak{d}_2\), \(\mathfrak{d}_3\) in \(\mathfrak{D}(\mathfrak{p})\) derart annehmen, daß \(\mathfrak{d}\) im Inneren des Dreiecks \((\mathfrak{d}_1, \mathfrak{d}_2, \mathfrak{d}_3)\) liegt. Die charakteristische Eigenschaft einer Eckstützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) ist danach die, daß man ihre Bedingung in eine Form
\[\EqKey{or-eq-1626-57}\varphi = c_1\varphi_1 + c_2\varphi_2 + c_3\varphi_3 \leqq 0 \tag{57}\]
setzen kann, so daß \(\varphi_1 \leqq 0\), \(\varphi_2 \leqq 0\), \(\varphi_3 \leqq 0\) die Bedingungen dreier Stützebenen durch \(\mathfrak{p}\) an \(\mathfrak{K}\) mit \emph{unabhängigen} Normalenrichtungen und \(c_1\), \(c_2\), \(c_3\) positive Konstanten sind.

Es bedeute in dieser Weise \Go{or-eq-1626-57}{(57)} eine Eckstützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\). Alsdann sind \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) drei unabhängige homogene lineare Ausdrücke in \(x - x_0\), \(y - y_0\), \(z - z_0\), so daß umgekehrt letztere Differenzen durch \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) ausgedrückt werden können. Im Projektionsraume \(\mathfrak{R}\) des Körpers \(\mathfrak{K}\) von \(\mathfrak{p}\) aus gilt jedenfalls
\[\EqKey{or-eq-1627-58}\varphi_1 \leqq 0, \quad \varphi_2 \leqq 0, \quad \varphi_3 \leqq 0. \tag{58}\]

Fordern wir gleichzeitig \(\varphi = 0\), so muß wegen \Go{or-eq-1626-57}{(57)} notwendig \(\varphi_1 = 0\), \(\varphi_2 = 0\), \(\varphi_3 = 0\) gelten. Die Ebene \(\varphi = 0\) enthält also vom Raume \(\mathfrak{R}\) allein den Punkt \(\mathfrak{p}\), während im übrigen in \(\mathfrak{R}\) stets \(\varphi < 0\) ist. Bezeichnen wir den Schnitt von \(\mathfrak{R}\) mit der Ebene \(\varphi = -1\) mit \(\mathfrak{S}\), so gilt wegen \Go{or-eq-1626-57}{(57)} und \Go{or-eq-1627-58}{(58)} in \(\mathfrak{S}\):
\[-\frac{1}{c_1} \leqq \varphi_1 \leqq 0, \quad -\frac{1}{c_2} \leqq \varphi_2 \leqq 0, \quad -\frac{1}{c_3} \leqq \varphi_3 \leqq 0, \tag{59}\]
und danach bestehen auch für die Beträge von \(x - x_0\), \(y - y_0\), \(z - z_0\) bei den Punkten in \(\mathfrak{S}\) obere Grenzen. Der Bereich \(\mathfrak{S}\) ist also ganz im Endlichen gelegen; der Raum \(\mathfrak{R}\) ist dann der Kegel aller Strahlen von \(\mathfrak{p}\) durch die Punkte von \(\mathfrak{S}\), und enthält gewiß drei nicht in gerader Linie gelegene Punkte. Von \(\mathfrak{R}\) übernimmt \(\mathfrak{S}\) ferner die Eigenschaften 1a) und 1c) eines konvexen Bezirks und stellt nun \(\mathfrak{S}\) ein \emph{Oval} in der Ebene \(\varphi = -1\) vor.

Als Stützebenen durch \(\mathfrak{p}\) an \(\mathfrak{R}\) oder an \(\mathfrak{K}\) haben wir dann außer der Ebene \(\varphi = 0\) jede Ebene durch \(\mathfrak{p}\), welche die Ebene \(\varphi = -1\) in einer solchen Geraden schneidet, die das Oval \(\mathfrak{S}\) überhaupt nicht trifft oder eine Stützgerade an \(\mathfrak{S}\) ist. Aus den entsprechenden Tatsachen über die Stützgeraden eines Ovals entnehmen wir, daß eine Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) dann und nur dann eine \emph{extreme} Stützebene an \(\mathfrak{K}\) ist, wenn sie durch eine extreme Stützgerade an \(\mathfrak{S}\) in \(\varphi = -1\) führt. Ferner erkennen wir als die Eckstützebenen durch \(\mathfrak{p}\) an \(\mathfrak{K}\) diejenigen Ebenen durch \(\mathfrak{p}\), welche \(\mathfrak{S}\) überhaupt nicht treffen. Ist \(\mathfrak{q}\) ein von \(\mathfrak{p}\) verschiedener Punkt, der \NFolio{MK25}{166}weder in \(\mathfrak{R}\) noch in dem zu \(\mathfrak{R}\) in bezug auf \(\mathfrak{p}\) symmetrischen Kegel liegt, so gehen durch die Gerade \(\mathfrak{p}\mathfrak{q}\) offenbar noch unendlich viele dieser Eckstützebenen.

Der Projektionssektor \(\mathrm{P}\) wird nun im Falle eines Flächenpunktes eine Halbkugel, im Falle eines Kantenpunktes ein Keilsektor, im Falle eines Eckpunktes ein Kegelsektor.

Nach dem am Schlusse von \Go{or-20-s12}{§ 12} bewiesenen Satze können wir, wenn \(\varepsilon\) eine beliebige positive Größe bedeutet, stets zum Körper \(\mathfrak{H}\) ein Polyeder \(\mathfrak{P}\) bestimmen, dessen Ecken lauter extreme Punkte von \(\mathfrak{H}\) sind und so daß \((1 + \varepsilon)\mathfrak{P}\) den Körper \(\mathfrak{H}\) ganz enthält. Dabei ist der Nullpunkt \(\mathfrak{o}\) ein innerer Punkt von \((1 + \varepsilon)\mathfrak{P}\) und also auch von \(\mathfrak{P}\). Es bedeute \(\mathfrak{Q}\) den zu \(\mathfrak{P}\) polaren Körper, so ist nunmehr \(\mathfrak{Q}\) ein Polyeder, bei welchem die Ebenen der einzelnen Seitenflächen lauter extreme Stützebenen an \(\mathfrak{K}\) sind, und enthält \(\mathfrak{Q}\) den Körper \(\mathfrak{K}\). Andererseits wird der zu \((1 + \varepsilon)\mathfrak{P}\) polare Körper das Polyeder \(\frac{1}{1 + \varepsilon}\mathfrak{Q}\) sein und ganz in \(\mathfrak{K}\) enthalten sein. Wir gelangen damit zu folgendem Satze:

\emph{Ist \(\mathfrak{K}\) ein konvexer Körper mit dem Nullpunkte im Inneren und \(\varepsilon\) eine beliebige positive Größe, so können wir stets ein Polyeder \(\mathfrak{Q}\) bestimmen, bei welchem die Ebenen der Seitenflächen lauter extreme Stützebenen an \(\mathfrak{K}\) sind und so daß andererseits \(\mathfrak{Q}\) ganz in \((1 + \varepsilon)\mathfrak{K}\) enthalten ist.}

\Head{\SecKey{20-s14}\HeadMark{20-h1633}{§ 14. Tangentialebenen}§ 14. Tangentialebenen.}
Es sei \(\mathfrak{K}\) ein konvexer Körper und
\[\EqKey{or-eq-1634-60}\psi = \alpha x + \beta y + \gamma z - H(\alpha, \beta, \gamma) \leqq 0 \tag{60}\]
die Bedingung der Stützebene an \(\mathfrak{K}\) mit der beliebigen Richtung \((\alpha, \beta, \gamma)\) als (äußerer) Normale. So lange \(d\) positiv ist und eine gewisse Größe \((H(\alpha,\penalty300  \beta,\penalty300  \gamma) + H(-\alpha,\penalty300  -\beta,\penalty300  -\gamma))\) nicht erreicht, trifft die parallele Ebene \(\psi = -d\) den Körper \(\mathfrak{K}\), ohne an ihn Stützebene zu sein, geht also durch innere Punkte von \(\mathfrak{K}\) und hat mit \(\mathfrak{K}\) einen ebenen Bereich gemein, der von \(\mathfrak{K}\) die Eigenschaft eines konvexen Bezirks übernimmt und gewiß drei nicht in gerader Linie gelegene Punkte aufweist, also ein Oval vorstellt. Es sei \(\varrho(d)\) das Maximum unter den Radien der ganz in diesem Oval enthaltenen Kreise. Wir bezeichnen die Stützebene \(\psi \leqq 0\) an \(\mathfrak{K}\) als eine \emph{Tangentialebene} an \(\mathfrak{K}\), wenn der Quotient \(\frac{\varrho(d)}{d}\) für ein nach Null abnehmendes \(d\) über jede Grenze hinauswächst. Wir können nun die folgende Tatsache beweisen:

\emph{Die extremen Stützebenen an \(\mathfrak{K}\) und allein diese Stützebenen sind Tangentialebenen an \(\mathfrak{K}\).}

Fassen wir einen beliebigen Punkt \(\mathfrak{p}\) der Begrenzung von \(\mathfrak{K}\) ins Auge. \NFolio{MK25}{167}Ist zunächst \(\mathfrak{p}\) ein \emph{Flächenpunkt} von \(\mathfrak{K}\), so ist die alsdann vorhandene einzige Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) nach \Go{or-20-s13}{§ 13} eine extreme Stützebene an \(\mathfrak{K}\), und wie wir jetzt zeigen wollen, zugleich Tangentialebene an \(\mathfrak{K}\) in dem eben festgelegten Sinne. Bedeutet \Go{or-eq-1634-60}{(60)} die Bedingung dieser Stützebene, so ist der Projektionsraum \(\mathfrak{R}\) des Körpers \(\mathfrak{K}\) von \(\mathfrak{p}\) aus hier der ganze Halbraum \(\psi \leqq 0\). Die Parallelebene \(\psi = -1\) fällt daher vollständig ins \emph{Innere} dieses Raumes \(\mathfrak{R}\) und können wir drei innere Punkte \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) von \(\mathfrak{R}\) in dieser Ebene \(\psi = -1\) so annehmen, daß das Dreieck \((\mathfrak{r}_1, \mathfrak{r}_2, \mathfrak{r}_3)\) einen Kreis von beliebig großem Radius \(\varrho_0\) enthält. Alsdann können wir auf den Strecken \(\mathfrak{p}\mathfrak{r}_1\), \(\mathfrak{p}\mathfrak{r}_2\), \(\mathfrak{p}\mathfrak{r}_3\) irgendwelche inneren Punkte \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\mathfrak{q}_3\) von \(\mathfrak{K}\) finden; ist für diese Punkte \(\psi = -d_1\), \(-d_2\), \(-d_3\), so gehören bei jedem positiven Werte \(d\), der \(\leqq d_1\), \(\leqq d_2\), \(\leqq d_3\) ist, alle drei Punkte
\[(1 - d)\mathfrak{p} + d\mathfrak{r}_1, \quad (1 - d)\mathfrak{p} + d\mathfrak{r}_2, \quad (1 - d)\mathfrak{p} + d\mathfrak{r}_3\]
in der Ebene \(\psi = -d\) und daher auch das ganze Dreieck mit letzteren Punkten als Eckpunkten dem Inneren von \(\mathfrak{K}\) an. Dieses dem Dreieck \((\mathfrak{r}_1, \mathfrak{r}_2, \mathfrak{r}_3)\) in bezug auf \(\mathfrak{p}\) homothetische Dreieck enthält einen Kreis vom Radius \(d\varrho_0\) und ist also dabei \(\frac{\varrho(d)}{d} \geqq \varrho_0\). Danach muß in der Tat der Quotient \(\frac{\varrho(d)}{d}\) für ein nach Null abnehmendes \(d\) über jede Grenze hinauswachsen.

Ist zweitens \(\mathfrak{p}\) ein \emph{Kantenpunkt} von \(\mathfrak{K}\), so ist der Projektionsraum \(\mathfrak{R}\) des Körpers \(\mathfrak{K}\) von \(\mathfrak{p}\) aus nach \Go{or-20-s13}{§ 13} ein von zwei extremen Stützebenen \(\psi_1 \leqq 0\), \(\psi_2 \leqq 0\) an \(\mathfrak{K}\) gebildeter Keil. Alsdann sind diese beiden extremen Stützebenen Tangentialebenen an \(\mathfrak{K}\). Denn betrachten wir eine dieser Ebenen, \(\psi_1 = 0\). Der Keil \(\mathfrak{R}\) schneidet aus der zu ihr parallelen Ebene \(\psi_1 = -1\) eine Halbebene heraus. Wir können drei innere Punkte \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) von \(\mathfrak{R}\) in dieser Halbebene so annehmen, daß das Dreieck \((\mathfrak{r}_1, \mathfrak{r}_2, \mathfrak{r}_3)\) einen Kreis von beliebig großem Radius enthält, und die weiteren Schlüsse genau wie vorhin einrichten, um für \(\psi_1 = 0\) den Charakter einer Tangentialebene an \(\mathfrak{K}\) einzusehen. --- Daß die übrigen Stützebenen durch \(\mathfrak{p}\) an \(\mathfrak{K}\), welche mit dem Keile \(\mathfrak{R}\) nur die Kante \(\psi_1 = 0\), \(\psi_2 = 0\) gemein haben, \emph{nicht} Tangentialebenen an \(\mathfrak{K}\) vorstellen, leuchtet ebenso einfach ein.

Analoge Bemerkungen wie hier zu den Flächen- und Kantenpunkten eines konvexen Körpers können wir zu den Linien- und Eckpunkten eines ebenen Ovals machen, und wir kommen dadurch zu folgendem Satze: Es sei \(\mathfrak{S}\) ein ebenes Oval, \(\mathfrak{s}\) ein Punkt seiner Berandung, \(\mathfrak{s}\mathfrak{t}\) eine Stützgerade an \(\mathfrak{S}\) und bezeichnen wir die Länge der zu \(\mathfrak{s}\mathfrak{t}\) parallelen Sehne von \(\mathfrak{S}\) in einem senkrechten Abstande \(d'\) von \(\mathfrak{s}\mathfrak{t}\) mit \(\varrho'(d')\), so wächst für ein nach Null abnehmendes \(d'\) der Quotient \(\frac{\varrho'(d')}{d'}\) über jede Grenze oder konvergiert \NFolio{MK25}{168}nach einer endlichen Grenze, je nachdem die Stützgerade \(\mathfrak{s}\mathfrak{t}\) an \(\mathfrak{S}\) eine extreme ist oder nicht.

Es sei endlich \(\mathfrak{p}\) ein \emph{Eckpunkt} von \(\mathfrak{K}\). Wir bezeichnen wieder mit \(\mathfrak{R}\) den Projektionsraum des Körpers \(\mathfrak{K}\) von \(\mathfrak{p}\) aus, sodann sei \(\varphi \leqq 0\) die Bedingung irgendeiner Eckstützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) und \(\mathfrak{S}\) (Fig. 1) das Oval, welches \(\mathfrak{R}\) aus der Ebene \(\varphi = -1\) ausschneidet, \(\mathfrak{s}\) ein beliebiger Punkt der Berandung von \(\mathfrak{S}\), endlich \(\mathfrak{s}\mathfrak{t}\) in \(\varphi = -1\) eine extreme Stützgerade durch \(\mathfrak{s}\) an \(\mathfrak{S}\). Die Ebene durch \(\mathfrak{p}\) und \(\mathfrak{s}\mathfrak{t}\) ist dann eine extreme Stützebene und, wie wir nun zeigen, eine Tangentialebene an \(\mathfrak{K}\). Es sei \(\psi \leqq 0\) die Bedingung dieser Stützebene in der Form \Go{or-eq-1634-60}{(60)}. Bezeichnen wir die Länge einer zu \(\mathfrak{s}\mathfrak{t}\) parallelen Sehne von \(\mathfrak{S}\) in einem senkrechten Abstande \(d'\) von \(\mathfrak{s}\mathfrak{t}\) (so lange es eine solche Sehne von \(\mathfrak{S}\) gibt), mit \(\varrho'(d')\), so wächst \(\frac{\varrho'(d')}{d'}\) mit nach Null abnehmendem \(d'\) über jede Grenze. Jene Sehne besitzt von der Ebene \(\psi = 0\) den senkrechten Abstand \(sd'\), wenn \(s\) den Sinus des Neigungswinkels der beiden Ebenen \(\varphi = 0\) und \(\psi = 0\) bedeutet, und wird sie daher von \(\mathfrak{p}\) aus auf die Ebene \(\psi = -1\) im Abstande 1 von \(\psi = 0\) in eine Strecke von der Länge \(\frac{\varrho'(d')}{sd'}\) projiziert. Der vom Kegel \(\mathfrak{R}\) aus \(\psi = -1\) herausgeschnittene Bereich enthält danach zu \(\mathfrak{s}\mathfrak{t}\) parallele Strecken von beliebig großer Länge. Zweitens aber hat dieser Bereich die Eigenschaft, wenn \(\mathfrak{r}\) ein beliebiger Punkt darin ist, den ganzen unendlichen, von \(\mathfrak{r}\) parallel zur Richtung von \(\mathfrak{p}\) nach \(\mathfrak{s}\) verlaufenden Strahl zu enthalten, und infolge dieser beiden Umstände wird es offenbar möglich sein, in diesem Bereiche drei innere Punkte \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) von \(\mathfrak{R}\) so zu wählen, daß das Dreieck \((\mathfrak{r}_1, \mathfrak{r}_2, \mathfrak{r}_3)\) einen Kreis von beliebig großem Radius enthält. Daraus geht dann wie oben hervor, daß \(\psi = 0\) eine Tangentialebene an \(\mathfrak{K}\) ist. --- Daß jede Eckstützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\), sowie jede Ebene durch \(\mathfrak{p}\), welche durch einen Eckpunkt \(\mathfrak{s}\) von \(\mathfrak{S}\) und eine Eckstützgerade \(\mathfrak{s}\mathfrak{t}\) an \(\mathfrak{S}\) läuft, niemals eine Tangentialebene an \(\mathfrak{K}\) ist, erkennen wir durch ähnliche Überlegungen.

\Figs{\OneFig{MK25_168.1}{1}}
\Head{\SecKey{20-s15}\HeadMark{20-h1641}{§ 15. Normalensektor zu einem Eckpunkte}§ 15. Normalensektor zu einem Eckpunkte.}
Wir wollen die Kugel \(x^2 + y^2 + z^2 \leqq 1\) mit \(\mathfrak{o}\) als Mittelpunkt vom Radius 1 stets mit \(\mathfrak{G}\), ihre begrenzende Fläche mit \(\mathfrak{E}\) bezeichnen.

Es sei jetzt \(\mathfrak{K}\) ein beliebiger konvexer Bezirk und es sei \(\mathfrak{p}\) mit den Koordinaten \(x_0\), \(y_0\), \(z_0\) ein \emph{Eckpunkt} von \(\mathfrak{K}\). Wir haben den Begriff des Eckpunktes in \Go{or-20-s13}{§ 14}\Sic{94} für konvexe Körper und für Ovale festgelegt; bei einer Strecke bezeichnen wir die Endpunkte der Strecke auch als ihre \NFolio{MK25}{169}Eckpunkte und, handelt es sich um einen Bezirk, der einen einzelnen Punkt bedeutet, diesen Punkt auch als Eckpunkt des Bezirks. In allen Fällen ist dann ein Eckpunkt \(\mathfrak{p}\) eines konvexen Bezirks \(\mathfrak{K}\) dadurch charakterisiert, daß durch ihn drei Stützebenen an \(\mathfrak{K}\) mit unabhängigen Normalenrichtungen gehen. Als \emph{Eckstützebenen} durch \(\mathfrak{p}\) an \(\mathfrak{K}\) bezeichnen wir jede solche Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\), deren Bedingung sich auf irgendeine Weise in eine Form \(c_1\varphi_1 + c_2\varphi_2 + c_3\varphi_3 \leqq 0\) bringen läßt, so daß \(\varphi_1 \leqq 0\), \(\varphi_2 \leqq 0\), \(\varphi_3 \leqq 0\) die Bedingungen dreier Stützebenen an \(\mathfrak{K}\) mit unabhängigen Normalenrichtungen und \(c_1\), \(c_2\), \(c_3\) positive Konstanten sind. Für diese Eckstützebenen ist dann auch folgende Eigenschaft charakteristisch: Ist \((\alpha_0, \beta_0, \gamma_0)\) Normale einer Eckstützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\), so ist eine jede Richtung \((\alpha, \beta, \gamma)\), wobei die Beträge \(|\alpha - \alpha_0|\), \(|\beta - \beta_0|\), \(|\gamma - \gamma_0|\) unter einer gewissen positiven Größe bleiben, ebenfalls stets Normale einer Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\).

Wir denken uns zu jeder Bedingung
\[u(x - x_0) + v(y - y_0) + w(z - z_0) \leqq 0\]
einer Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) den Punkt mit den Koordinaten \(u\), \(v\), \(w\) bestimmt und nehmen dazu noch den Nullpunkt \(u = 0\), \(v = 0\), \(w = 0\) hinzu. Die dadurch hervorgehende, aus lauter Strahlen von \(\mathfrak{o}\) aus bestehende Punktmenge ist dann abgeschlossen, hat die Eigenschaft 1a) eines konvexen Bezirks und enthält den Nullpunkt \(\mathfrak{o}\) sowie drei nicht mit ihm in einer Ebene gelegene Punkte. Diese Eigenschaften 1c), 1a), \Go{or-eq-1602-2}{2)} eines konvexen Körpers übertragen sich auch auf denjenigen Bereich, welchen diese Punktmenge mit der Kugel \(\mathfrak{G}\) gemein hat und den wir mit \(\mathrm{N}(\mathfrak{p})\) bezeichnen. Dieser Bereich \(\mathrm{N}(\mathfrak{p})\) ist zudem ganz im Endlichen gelegen und wird nun tatsächlich einen konvexen Körper vorstellen. Dieser Körper \(\mathrm{N}(\mathfrak{p})\) besteht aus allen Radien der Kugel \(\mathfrak{G}\) von \(\mathfrak{o}\) nach \emph{den} Punkten \((\alpha, \beta, \gamma)\) auf \(\mathfrak{E}\), welche zugleich äußere Normalen von Stützebenen durch \(\mathfrak{p}\) an \(\mathfrak{K}\) bedeuten, und wir wollen deshalb \(\mathrm{N}(\mathfrak{p})\) den \emph{Normalensektor} zum Eckpunkte \(\mathfrak{p}\) von \(\mathfrak{K}\) nennen.

Enthält \(\mathrm{N}(\mathfrak{p})\) den Punkt \(\mathfrak{o}\) als inneren Punkt, so muß \(\mathrm{N}(\mathfrak{p})\) mit der ganzen Kugel \(\mathfrak{G}\) zusammenfallen und also jede Stützebene an \(\mathfrak{K}\) durch \(\mathfrak{p}\) laufen. Dieser Fall tritt nur ein, wenn der Bezirk \(\mathfrak{K}\) den einen Punkt \(\mathfrak{p}\) bedeutet. In jedem anderen Falle ist \(\mathfrak{o}\) notwendig ein Punkt der Begrenzung von \(\mathrm{N}(\mathfrak{p})\) und der Körper \(\mathrm{N}(\mathfrak{p})\) zugleich sein eigener Projektionssektor von \(\mathfrak{o}\) aus.

Ist \(\mathfrak{K}\) ein konvexer Körper und \((\alpha, \beta, \gamma)\) (äußere) Normale einer Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\), so geht die Stützebene an \(\mathfrak{K}\) mit der (äußeren) Normale \((-\alpha, -\beta, -\gamma)\) jedenfalls nicht durch \(\mathfrak{p}\). Der Sektor \(\mathrm{N}(\mathfrak{p})\) kann also hier nicht zwei Radien von \(\mathfrak{o}\) aus in entgegengesetzten Richtungen \NFolio{MK25}{170}enthalten. Der Punkt \(\mathfrak{o}\) ist daher in diesem Falle ein Eckpunkt in \(\mathrm{N}(\mathfrak{p})\) und \(\mathrm{N}(\mathfrak{p})\) ein Kegelsektor. Bedeutet alsdann \((-\alpha^{*}, -\beta^{*}, -\gamma^{*})\) die Normale einer Eckstützebene durch \(\mathfrak{o}\) an \(\mathrm{N}(\mathfrak{p})\), so gilt für jede Normale \((\alpha, \beta, \gamma)\) einer Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) stets die Beziehung
\[\alpha\alpha^{*} + \beta\beta^{*} + \gamma\gamma^{*} > 0. \tag{61}\]

Ist \(\mathfrak{K}\) ein Oval, so ist die Ebene des Ovals und nur diese eine Ebene Stützebene an \(\mathfrak{K}\) zugleich mit zwei einander entgegengesetzten (äußeren) Normalen. Alsdann enthält \(\mathrm{N}(\mathfrak{p})\) einen einzigen Durchmesser der Kugel \(\mathfrak{G}\), der Punkt \(\mathfrak{o}\) ist ein Kantenpunkt von \(\mathrm{N}(\mathfrak{p})\) und \(\mathrm{N}(\mathfrak{p})\) ein Keilsektor der Kugel \(\mathfrak{G}\).

Wenn endlich \(\mathfrak{K}\) eine Strecke bedeutet, so enthält \(\mathrm{N}(\mathfrak{p})\) gewiß zwei verschiedene Durchmesser von \(\mathfrak{G}\), und ist \(\mathfrak{o}\) ein Flächenpunkt von \(\mathrm{N}(\mathfrak{p})\) und daher \(\mathrm{N}(\mathfrak{p})\) eine Halbkugel von \(\mathfrak{G}\).

Die \emph{inneren} Radien von \(\mathrm{N}(\mathfrak{p})\), d. h. diejenigen, welche von \(\mathfrak{o}\) aus ins Innere von \(\mathrm{N}(\mathfrak{p})\) eintreten, entsprechen den Normalen \((\alpha, \beta, \gamma)\) der \emph{Eckstützebenen} durch \(\mathfrak{p}\) an \(\mathfrak{K}\). Da eine solche Eckstützebene von \(\mathfrak{K}\) überhaupt nur den einen Punkt \(\mathfrak{p}\) enthält, kann sie niemals durch einen zweiten Eckpunkt von \(\mathfrak{K}\) gehen. Besitzt der konvexe Bezirk \(\mathfrak{K}\) verschiedene Eckpunkte, so müssen danach die Normalensektoren zu diesen Eckpunkten untereinander in ihren inneren Punkten durchweg verschieden sein. Nun sind sie sämtlich Teile der Kugel \(\mathfrak{G}\), deren Volumen endlich \(= \frac{4\pi}{3}\) ist. Auch in dem Falle, daß die Zahl der Eckpunkte von \(\mathfrak{K}\) eine unendliche ist, kann es daher unter diesen Eckpunkten jedesmal nur eine endliche Anzahl geben, bei welchen das Volumen des zugehörigen Normalensektors eine beliebig angenommene positive Größe übersteigt. Wir sind danach stets imstande, die sämtlichen Eckpunkte eines konvexen Bezirks nach dem Volumen ihrer Normalensektoren in eine abzählbare Reihe zu ordnen.

Ist \(\mathfrak{K}\) ein konvexer Bezirk mit einer endlichen Anzahl von extremen Punkten, also ein Polyeder, Polygon, eine Strecke oder ein Punkt, so sind alle extremen Punkte von \(\mathfrak{K}\) zugleich Eckpunkte von \(\mathfrak{K}\). Es geht daher jede Stützebene an \(\mathfrak{K}\) durch wenigstens einen Eckpunkt von \(\mathfrak{K}\), und gehört infolgedessen jeder Radius von \(\mathfrak{G}\) dem Normalensektor zu wenigstens einem Eckpunkte von \(\mathfrak{K}\) an. Die Normalensektoren der sämtlichen Eckpunkte von \(\mathfrak{K}\) erfüllen dann also die ganze Kugel \(\mathfrak{G}\) und die Summe ihrer Volumina ist genau \(= \frac{4\pi}{3}\).

\NFolio{MK25}{171}\Head{\SecKey{20-s16}\HeadMark{20-h1651}{§ 16. Normalensektor zu einem äußeren Punkte eines konvexen Körpers. Kappenkörper}§ 16. Normalensektor zu einem äußeren Punkte eines konvexen Körpers. Kappenkörper.}
Es sei jetzt \(\mathfrak{K}\) ein konvexer Körper und \(\mathfrak{p}\) mit den Koordinaten \(x_0\), \(y_0\), \(z_0\) ein beliebiger Punkt außerhalb \(\mathfrak{K}\). Es bedeute \(H(u, v, w)\) die Stützebenenfunktion von \(\mathfrak{K}\), diejenige des Punktes \(\mathfrak{p}\) ist
\[H_0(u, v, w) = ux_0 + vy_0 + wz_0. \tag{62}\]
Bezeichnen wir das Maximum unter den zwei Werten \(H(u, v, w)\) und \(H_0(u, v, w)\) jedesmal mit \(H^{*}(u, v, w)\), so ist \(H^{*}(u, v, w)\) nach \Go{or-20-s11}{§ 11} die Stützebenenfunktion des kleinsten, den Körper \(\mathfrak{K}\) und den Punkt \(\mathfrak{p}\) zusammen enthaltenden konvexen Körpers \((\mathfrak{p}, \mathfrak{K})\). Die Menge aller derjenigen Punkte, welche dieser Körper \((\mathfrak{p}, \mathfrak{K})\) außer den Punkten von \(\mathfrak{K}\) enthält, möge die \emph{Kappe} von \(\mathfrak{p}\) an \(\mathfrak{K}\) heißen.

Wir wollen die Punktmenge aller Strecken \(\mathfrak{p}\mathfrak{k}\) von \(\mathfrak{p}\) nach den verschiedenen Punkten \(\mathfrak{k}\) des Körpers \(\mathfrak{K}\) mit \(\mathfrak{K}^{*}\) bezeichnen. Wir stellen nun vor allem fest, daß der Körper \((\mathfrak{p}, \mathfrak{K})\) sich genau mit dieser Punktmenge \(\mathfrak{K}^{*}\) deckt. In der Tat, zunächst enthält \((\mathfrak{p}, \mathfrak{K})\) als konvexer Bezirk jede von jenen Strecken \(\mathfrak{p}\mathfrak{k}\) und also die ganze Menge \(\mathfrak{K}^{*}\).

Diese Menge \(\mathfrak{K}^{*}\) aber bildet bereits für sich einen konvexen Bezirk. Sie besitzt offenbar die Eigenschaft 1a) eines konvexen Bezirks deshalb, weil diese Eigenschaft dem Körper \(\mathfrak{K}\) zukommt; zweitens ist sie wie \(\mathfrak{K}\) und \(\mathfrak{p}\) ganz im Endlichen gelegen. Drittens ist sie nun auch eine abgeschlossene Punktmenge. Denn erscheint irgendein Punkt \(\mathfrak{r}\) im Raume als Häufungsstelle von unendlich vielen Punkten der Form \((1 - t)\mathfrak{p} + t\mathfrak{k}\), wobei jedesmal \(\mathfrak{k}\) einen Punkt von \(\mathfrak{K}\) und \(t\) einen Wert \(\geqq 0\) und \(\leqq 1\) bedeutet, so können wir aus diesen Punkten eine unendliche Reihe solcher herausnehmen, die nach dem Punkte \(\mathfrak{r}\) konvergieren, d. h. deren Abstände von \(\mathfrak{r}\) nach Null abnehmen. Da \(\mathfrak{K}\) ganz in einer Kugel von endlichem Radius liegt, unendlich viele Punkte \(\mathfrak{k}\) aus \(\mathfrak{K}\) also stets wenigstens eine Häufungsstelle besitzen müssen, können wir dann weiter aus jener ersten Reihe von Punkten eine zweite unendliche Reihe
\[(1 - t_1)\mathfrak{p} + t_1\mathfrak{k}_1, \quad (1 - t_2)\mathfrak{p} + t_2\mathfrak{k}_2, \ldots\]
aussondern, für die auch noch die darin vorkommende Punktreihe \(\mathfrak{k}_1\), \(\mathfrak{k}_2\), \(\ldots\) nach einem Grenzpunkte konvergiert. Da \(\mathfrak{K}\) eine abgeschlossene Punktmenge vorstellt, ist dieser Grenzpunkt wieder irgendein Punkt \(\mathfrak{k}\) aus \(\mathfrak{K}\), und gleichzeitig muß auch die Reihe der Werte \(t_1\), \(t_2\), \(\ldots\) nach einem Grenzwerte \(t \geqq 0\) und \(\leqq 1\) konvergieren, mit dem dann \(\mathfrak{r} = (1 - t)\mathfrak{p} + t\mathfrak{k}\) gilt. Danach liegt die Häufungsstelle \(\mathfrak{r}\) der Menge \(\mathfrak{K}^{*}\) selbst auf einer Strecke von \(\mathfrak{p}\) nach einem Punkte von \(\mathfrak{K}\), gehört somit selbst zu \(\mathfrak{K}^{*}\), d. h. eben \(\mathfrak{K}^{*}\) ist eine abgeschlossene Punktmenge; \(\mathfrak{K}^{*}\) besitzt also in der Tat \NFolio{MK25}{172}alle Eigenschaften eines konvexen Bezirks. Da nun der Körper \((\mathfrak{p}, \mathfrak{K})\) in jedem, \(\mathfrak{p}\) und \(\mathfrak{K}\) enthaltenden konvexen Bezirk enthalten ist, muß danach umgekehrt \((\mathfrak{p}, \mathfrak{K})\) in \(\mathfrak{K}^{*}\) enthalten sein und deckt sich also genau mit der Menge \(\mathfrak{K}^{*}\).

Betrachten wir weiter alle Punkte der Form \(\mathfrak{p} + t(\mathfrak{k} - \mathfrak{p})\), wobei \(\mathfrak{k}\) einen Punkt von \(\mathfrak{K}\) und \(t\) jetzt einen beliebigen Wert \(\geqq 0\) bedeute, so ist die Menge \(\mathfrak{R}\) dieser Punkte ebenso wie \(\mathfrak{K}\) abgeschlossen und stellt den Projektionsraum des Körpers \((\mathfrak{p}, \mathfrak{K})\) von \(\mathfrak{p}\) aus vor. Durch \(\mathfrak{p}\) können wir jedenfalls eine solche Ebene legen, welche \(\mathfrak{K}\) nicht trifft, und diese enthält dann vom Raume \(\mathfrak{R}\) einzig den Punkt \(\mathfrak{p}\), danach ist \(\mathfrak{p}\) ein \emph{Eckpunkt} im Körper \((\mathfrak{p}, \mathfrak{K})\).

Als (äußere) Normalen der Stützebenen durch \(\mathfrak{p}\) an \((\mathfrak{p}, \mathfrak{K})\) haben wir diejenigen Richtungen \((\alpha, \beta, \gamma)\), bei welchen
\[H^{*}(\alpha, \beta, \gamma) = \alpha x_0 + \beta y_0 + \gamma z_0 = H_0(\alpha, \beta, \gamma) \tag{63}\]
oder also, was damit gleichbedeutend ist,
\[H(\alpha, \beta, \gamma) \leqq \alpha x_0 + \beta y_0 + \gamma z_0 \tag{64}\]
gilt. Die Radien der Kugel \(\mathfrak{G}\), die von \(\mathfrak{o}\) aus in diesen Richtungen führen, bilden den Normalensektor zur Ecke \(\mathfrak{p}\) im Körper \((\mathfrak{p}, \mathfrak{K})\), den wir jetzt den \emph{Normalensektor zum äußeren Punkte \(\mathfrak{p}\) von} \(\mathfrak{K}\) nennen und wieder mit \(\mathrm{N}(\mathfrak{p})\) bezeichnen. Die \emph{inneren} Radien von \(\mathrm{N}(\mathfrak{p})\) bestimmen uns die Normalen \((\alpha, \beta, \gamma)\) der \emph{Eckstützebenen} durch \(\mathfrak{p}\) an \((\mathfrak{p}, \mathfrak{K})\); für diese Richtungen gilt
\[H(\alpha, \beta, \gamma) < \alpha x_0 + \beta y_0 + \gamma z_0, \tag{65}\]
sie bedeuten also gleichzeitig die Normalen derjenigen Stützebenen an \(\mathfrak{K}\), welche \(\mathfrak{p}\) von \(\mathfrak{K}\) trennen, d. h. \(\mathfrak{p}\) auf entgegengesetzter Seite wie das Innere von \(\mathfrak{K}\) liegen haben.

Es sei sodann \(\overline{\mathrm{N}}(\mathfrak{p})\) der zu \(\mathrm{N}(\mathfrak{p})\) komplementäre abgeschlossene Sektor in der Kugel, d. h. die Punktmenge aller Radien von \(\mathfrak{o}\) nach solchen Punkten \((\alpha, \beta, \gamma)\) auf \(\mathfrak{E}\), für welche
\[\EqKey{or-eq-1657-66}H(\alpha, \beta, \gamma) \geqq \alpha x_0 + \beta y_0 + \gamma z_0 \tag{66}\]
oder also
\[\EqKey{or-eq-1657-67}H^{*}(\alpha, \beta, \gamma) = H(\alpha, \beta, \gamma) \tag{67}\]
ist. Die beiden Sektoren \(\mathrm{N}(\mathfrak{p})\) und \(\overline{\mathrm{N}}(\mathfrak{p})\) bestimmen einander gegenseitig, indem sie zusammen die ganze Kugel \(\mathfrak{G}\) ausfüllen, in ihren inneren Punkten durchweg verschieden sind, ihre begrenzenden Radien dagegen völlig gemeinsam haben.

Entsprechend seiner Stützebenenfunktion \(H^{*}(u, v, w)\) hat der Körper \(\mathfrak{K}^{*} = (\mathfrak{p}, \mathfrak{K})\) jede solche Stützebene, deren Normale der Bedingung \Go{or-eq-1657-67}{(67)}, also einem Radius von \(\overline{\mathrm{N}}(\mathfrak{p})\) entspricht, mit dem Körper \(\mathfrak{K}\) gemein; es \NFolio{MK25}{173}erfüllt also \((\mathfrak{p}, \mathfrak{K})\) die Bedingungen
\[\EqKey{or-eq-1658-68}\alpha x + \beta y + \gamma z \leqq H(\alpha, \beta, \gamma) \tag{68}\]
für alle Richtungen \((\alpha, \beta, \gamma)\), die den Radien von \(\overline{\mathrm{N}}(\mathfrak{p})\) entsprechen. Von den bezüglichen Stützebenen \Go{or-eq-1658-68}{(68)} gehen diejenigen, welche den begrenzenden Radien von \(\overline{\mathrm{N}}(\mathfrak{p})\) entsprechen, durch den Punkt \(\mathfrak{p}\). Da \(\overline{\mathrm{N}}(\mathfrak{p})\) und die inneren Radien von \(\mathrm{N}(\mathfrak{p})\) die ganze Kugel \(\mathfrak{G}\) zusammensetzen, besitzt der Körper \((\mathfrak{p}, \mathfrak{K})\) an weiteren Stützebenen nur die Eckstützebenen durch \(\mathfrak{p}\), welche von diesem Körper einzig den Punkt \(\mathfrak{p}\) enthalten. Hiernach nehmen bereits die zuerst genannten Stützebenen die ganze Begrenzung von \((\mathfrak{p}, \mathfrak{K})\) in sich auf, und ist daher der Körper \((\mathfrak{p}, \mathfrak{K})\) durch die Gesamtheit der Bedingungen \Go{or-eq-1658-68}{(68)}, \Go{or-eq-1657-66}{(66)} schon vollkommen charakterisiert. Auf diese Weise ist durch \(\mathfrak{K}\) und den in der Kugel \(\mathfrak{G}\) konstruierten Sektor \(\overline{\mathrm{N}}(\mathfrak{p})\) bzw. den Sektor \(\mathrm{N}(\mathfrak{p})\) der Körper \((\mathfrak{p}, \mathfrak{K})\) und sodann der Punkt \(\mathfrak{p}\) als der einzige, nicht zu \(\mathfrak{K}\) gehörende Eckpunkt von \((\mathfrak{p}, \mathfrak{K})\) genau bestimmt.

Es seien jetzt \(\mathfrak{p}\) und \(\mathfrak{q}\) zwei verschiedene Punkte außerhalb \(\mathfrak{K}\), so können wir das Verhalten der durch \(\mathfrak{p}\) und \(\mathfrak{q}\) gelegten Geraden zum Körper \(\mathfrak{K}\) mit Hilfe der zu \(\mathfrak{p}\) und \(\mathfrak{q}\) gehörigen Normalensektoren \(\mathrm{N}(\mathfrak{p})\) und \(\mathrm{N}(\mathfrak{q})\) in einfacher Weise beurteilen. Wir haben folgende Möglichkeiten zu erwägen:

1. Die Gerade \(\mathfrak{p}\mathfrak{q}\) treffe den Körper \(\mathfrak{K}\) nicht auf der Strecke \(\mathfrak{p}\mathfrak{q}\), aber auf deren Verlängerung über \(\mathfrak{q}\) hinaus. Alsdann ist \(\mathfrak{q}\) ein Punkt der Kappe von \(\mathfrak{p}\) an \(\mathfrak{K}\) und daher der Körper \((\mathfrak{q}, \mathfrak{K})\) ganz in \((\mathfrak{p}, \mathfrak{K})\) und weiter die Kappe von \(\mathfrak{q}\) an \(\mathfrak{K}\) ganz in der Kappe von \(\mathfrak{p}\) an \(\mathfrak{K}\) enthalten. Andererseits sind dann diejenigen Stützebenen an \(\mathfrak{K}\), welche gleichzeitig Stützebenen an \((\mathfrak{p}, \mathfrak{K})\) vorstellen, notwendig auch Stützebenen an \((\mathfrak{q}, \mathfrak{K})\) und ist daher der Sektor \(\overline{\mathrm{N}}(\mathfrak{p})\) ganz in dem Sektor \(\overline{\mathrm{N}}(\mathfrak{q})\) enthalten, also enthält endlich der komplementäre Sektor \(\mathrm{N}(\mathfrak{p})\) ganz den komplementären Sektor \(\mathrm{N}(\mathfrak{q})\).

Umgekehrt erkennen wir, daß, wenn der Sektor \(\mathrm{N}(\mathfrak{p})\) den Sektor \(\mathrm{N}(\mathfrak{q})\) enthält, notwendig für die Gerade \(\mathfrak{p}\mathfrak{q}\) der hier angenommene Fall vorliegt. Denn es ist dann andererseits der komplementäre Sektor \(\overline{\mathrm{N}}(\mathfrak{p})\) ganz in dem komplementären Sektor \(\overline{\mathrm{N}}(\mathfrak{q})\) enthalten, und genügt daher der Körper \((\mathfrak{q}, \mathfrak{K})\) allen den Ungleichungen \Go{or-eq-1658-68}{(68)}, welche in ihrer Gesamtheit genau den Bereich des Körpers \((\mathfrak{p}, \mathfrak{K})\) charakterisieren. Mithin ist \(\mathfrak{q}\) selbst in \((\mathfrak{p}, \mathfrak{K})\) enthalten, also ein Punkt der Kappe von \(\mathfrak{p}\) an \(\mathfrak{K}\).

2. Die Gerade \(\mathfrak{p}\mathfrak{q}\) treffe den Körper \(\mathfrak{K}\) nicht auf der Strecke \(\mathfrak{p}\mathfrak{q}\), aber auf deren Verlängerung über \(\mathfrak{p}\) hinaus. Für diesen Fall ist charakteristisch, daß der Sektor \(\mathrm{N}(\mathfrak{p})\) ganz in dem Sektor \(\mathrm{N}(\mathfrak{q})\) enthalten ist.

3. Die Gerade \(\mathfrak{p}\mathfrak{q}\) treffe den Körper \(\mathfrak{K}\) überhaupt nicht. Der Punkt \(\mathfrak{q}\) gehört dann weder dem Projektionsraume \(\mathfrak{R}\) des Körpers \((\mathfrak{p}, \mathfrak{K})\) von \(\mathfrak{p}\) \NFolio{MK25}{174}aus noch dem dazu in bezug auf \(\mathfrak{p}\) symmetrischen Kegelraume an, und gibt es daher nach \Go{or-20-s13}{§ 14}\Sic{95} Ebenen durch \(\mathfrak{p}\mathfrak{q}\), welche mit \(\mathfrak{R}\) nur den Punkt \(\mathfrak{p}\) gemein haben, also keinen Punkt von \(\mathfrak{K}\) enthalten, mithin gleichzeitig Eckstützebenen durch \(\mathfrak{p}\) an \((\mathfrak{p}, \mathfrak{K})\) und durch \(\mathfrak{q}\) an \((\mathfrak{q}, \mathfrak{K})\) sind. In diesem Falle haben daher die Normalensektoren \(\mathrm{N}(\mathfrak{p})\) und \(\mathrm{N}(\mathfrak{q})\) innere Punkte gemein, es ist aber nach dem bei 1. und 2. Ausgeführten keiner dieser Sektoren vollständig in dem anderen enthalten.

4. Endlich enthalte die Strecke \(\mathfrak{p}\mathfrak{q}\) selbst wenigstens einen Punkt \(\mathfrak{k}\) von \(\mathfrak{K}\). Alsdann gibt es keine Stützebene an \(\mathfrak{K}\), welche \(\mathfrak{p}\) und \(\mathfrak{q}\) beide auf der entgegengesetzten Seite wie das Innere von \(\mathfrak{K}\) liegen hat. In diesem Falle haben daher die Normalensektoren \(\mathrm{N}(\mathfrak{p})\) und \(\mathrm{N}(\mathfrak{q})\) keinen inneren Punkt gemein, und umgekehrt erkennen wir letzteren Umstand als charakteristisch für die hier angenommene Lage der Punkte \(\mathfrak{p}\) und \(\mathfrak{q}\) zu \(\mathfrak{K}\), wenn wir damit die Ergebnisse in den zuerst untersuchten Fällen vergleichen. Ist dann \(\mathfrak{p}^{*}\) ein Punkt der Kappe von \(\mathfrak{p}\) an \(\mathfrak{K}\), \(\mathfrak{q}^{*}\) ein Punkt der Kappe von \(\mathfrak{q}\) an \(\mathfrak{K}\), so ist der Normalensektor \(\mathrm{N}(\mathfrak{p}^{*})\) im Sektor \(\mathrm{N}(\mathfrak{p})\) und der Normalensektor \(\mathrm{N}(\mathfrak{q}^{*})\) im Sektor \(\mathrm{N}(\mathfrak{q})\) enthalten und haben daher auch \(\mathrm{N}(\mathfrak{p}^{*})\) und \(\mathrm{N}(\mathfrak{q}^{*})\) keinen inneren Punkt gemein. Somit kann niemals \(\mathfrak{p}^{*}\) mit \(\mathfrak{q}^{*}\) identisch sein, und zudem enthält die Strecke \(\mathfrak{p}^{*}\mathfrak{q}^{*}\) stets wenigstens einen Punkt \(\mathfrak{k}^{*}\) von \(\mathfrak{K}\) und läßt sich dann in zwei Strecken \(\mathfrak{p}^{*}\mathfrak{k}^{*}\) und \(\mathfrak{k}^{*}\mathfrak{q}^{*}\) zerlegen, von denen die eine ganz dem Körper \((\mathfrak{p}, \mathfrak{K})\), die andere ganz dem Körper \((\mathfrak{q}, \mathfrak{K})\) angehört.

Auf Grund der letzten Bemerkung leiten wir noch folgenden Satz her:

Es sei \(\mathfrak{K}\) ein konvexer Körper und es seien \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) eine endliche oder unendliche Reihe von Punkten außerhalb \(\mathfrak{K}\) derart, daß von ihren Normalensektoren \(\mathrm{N}(\mathfrak{p}_1)\), \(\mathrm{N}(\mathfrak{p}_2)\), \(\ldots\) in bezug auf \(\mathfrak{K}\) keine zwei untereinander einen inneren Punkt gemein haben. Alsdann bildet die Vereinigung der sämtlichen Körper \((\mathfrak{p}_1, \mathfrak{K})\), \((\mathfrak{p}_2, \mathfrak{K})\), \(\ldots\) (d. i. also der Körper \(\mathfrak{K}\) unter Hinzunahme der Kappen von allen einzelnen Punkten \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) an \(\mathfrak{K}\)) stets wieder einen konvexen Körper.

Wir bezeichnen den in dieser Art gebildeten Bereich mit
\[\mathfrak{K}^{*} = (\mathfrak{p}_1, \mathfrak{p}_2, \ldots, \mathfrak{K}).\]
Aus der zuletzt gemachten Bemerkung erhellt, daß dieser Bereich jedenfalls die Eigenschaft 1a) eines konvexen Bezirks hat, mit irgend zwei Punkten \(\mathfrak{p}^{*}\), \(\mathfrak{q}^{*}\) stets die ganze Strecke \(\mathfrak{p}^{*}\mathfrak{q}^{*}\) zu enthalten. Ist die vorausgesetzte Punktreihe \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) eine endliche, so versteht sich ferner, daß ebenso wie jeder einzelne der Körper \((\mathfrak{p}_1, \mathfrak{K})\), \((\mathfrak{p}_2, \mathfrak{K})\), \(\ldots\) auch dieser ganze Bereich eine abgeschlossene Punktmenge und ganz im Endlichen gelegen ist. In diesem Falle bedeutet dann \(\mathfrak{K}^{*}\) einfach den kleinsten, \(\mathfrak{K}\) und die sämtlichen Punkte \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) aufnehmenden konvexen Bezirk.

\NFolio{MK25}{175}Stellt \(\mathfrak{K}\) ein Polyeder vor, so ist der soeben angenommene Fall, daß die Reihe \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) eine endliche ist, überhaupt allein möglich. Denn ist dann \(\mathfrak{p}\) ein Punkt außerhalb \(\mathfrak{K}\), so muß es unter den Ebenen der Seitenflächen des Polyeders \(\mathfrak{K}\) wenigstens eine geben, welche \(\mathfrak{p}\) auf entgegengesetzter Seite liegen hat wie das Innere von \(\mathfrak{K}\). Der Radius der Kugel \(\mathfrak{G}\) in Richtung der Normale \((\alpha, \beta, \gamma)\) dieser Seitenfläche tritt dann als ein innerer Radius in dem zu \(\mathfrak{p}\) gehörenden Normalensektor \(\mathrm{N}(\mathfrak{p})\) auf. Danach kann die vorausgesetzte Reihe von Punkten \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) außerhalb \(\mathfrak{K}\) mit Normalensektoren \(\mathrm{N}(\mathfrak{p}_1)\), \(\mathrm{N}(\mathfrak{p}_2)\), \(\ldots\), die im Inneren durchweg verschieden sind, gewiß nicht mehr Punkte aufweisen, als das Polyeder \(\mathfrak{K}\) Seitenflächen besitzt.

Es sei jetzt der konvexe Körper \(\mathfrak{K}\) kein Polyeder und die vorausgesetzte Reihe der Punkte \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) eine unendliche. Wir wollen uns der Einfachheit wegen den Nullpunkt \(\mathfrak{o}\) im Inneren von \(\mathfrak{K}\) gelegen denken. Ist \(\varepsilon\) eine beliebige positive Größe, so können wir dann nach \Go{or-20-s5}{§ 5} zu \(\mathfrak{K}\) stets ein Polyeder \(\mathfrak{Q}\) bestimmen, welches den Körper \(\mathfrak{K}\) enthält und selbst in \((1 + \varepsilon)\mathfrak{K}\) enthalten ist. Ist \(\mathfrak{p}\) ein Punkt außerhalb \(\mathfrak{Q}\), so ist jede Stützebene durch \(\mathfrak{p}\) an den Körper \((\mathfrak{p}, \mathfrak{Q})\) zugleich eine Stützebene durch \(\mathfrak{p}\) an \((\mathfrak{p}, \mathfrak{K})\) und ist daher der Normalensektor zum Eckpunkte \(\mathfrak{p}\) von \((\mathfrak{p}, \mathfrak{Q})\) ganz im Normalensektor \(\mathrm{N}(\mathfrak{p})\) zum Eckpunkte \(\mathfrak{p}\) von \((\mathfrak{p}, \mathfrak{K})\) enthalten. Haben wir verschiedene Punkte \(\mathfrak{p}\) außerhalb \(\mathfrak{Q}\), deren Normalensektoren in bezug auf \(\mathfrak{K}\) in ihren inneren Punkten verschieden sind, so werden daher auch gewiß deren Normalensektoren in bezug auf \(\mathfrak{Q}\) in ihren inneren Punkten verschieden sein. Da \(\mathfrak{Q}\) ein Polyeder ist, kann es nach dem vorhin Bemerkten infolgedessen in der Reihe \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) jedesmal nur eine endliche Anzahl von Punkten geben, die außerhalb \(\mathfrak{Q}\), und um so mehr nur eine endliche Anzahl geben, die außerhalb \((1 + \varepsilon)\mathfrak{K}\) liegen. Daraus entnehmen wir weiter, daß jede irgend vorhandene Häufungsstelle der Reihe \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) notwendig ein Punkt auf der Begrenzung von \(\mathfrak{K}\) ist, und daß auch in diesem Falle, wo es sich um unendlich viele Punkte \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) handelt, die Körper \((\mathfrak{p}_1, \mathfrak{K})\), \((\mathfrak{p}_2, \mathfrak{K})\), \(\ldots\) zusammen in einer Kugel von endlichem Radius enthalten sind und ihre Vereinigung \(\mathfrak{K}^{*}\) eine abgeschlossene Punktmenge vorstellt, somit in der Tat \(\mathfrak{K}^{*}\) wieder alle Eigenschaften eines konvexen Körpers besitzt.

Der Körper \(\mathfrak{K}^{*}\) ist in jedem Falle vollständig charakterisiert als der kleinste konvexe Körper, der \(\mathfrak{K}\) und die sämtlichen Punkte \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) aufnimmt; wir bezeichnen deshalb \(\mathfrak{K}^{*}\) auch mit \((\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \ldots,\penalty300  \mathfrak{K})\) und wir wollen jeden in dieser Art aus \(\mathfrak{K}\) abgeleiteten konvexen Körper einen \emph{Kappenkörper} von \(\mathfrak{K}\) nennen. Die Punkte \(\mathfrak{p}_h\) sind sämtlich Eckpunkte in \(\mathfrak{K}^{*}\), da \(\mathfrak{K}^{*}\) ganz im Projektionsraume des Körpers \((\mathfrak{p}_h, \mathfrak{K})\) von \(\mathfrak{p}_h\) aus liegt. Jede Stützebene an \(\mathfrak{K}^{*}\) ist notwendig Stützebene an wenigstens \NFolio{MK25}{176}einen der Körper \((\mathfrak{p}_h, \mathfrak{K})\), also entweder Stützebene an \(\mathfrak{K}\) oder Eckstützebene an \(\mathfrak{K}^{*}\) durch einen Eckpunkt \(\mathfrak{p}_h\). Umgekehrt gilt folgende Tatsache:

Sind für einen konvexen Körper \(\mathfrak{K}^{*}\) alle Stützebenen mit Ausnahme der Eckstützebenen durch gewisse Eckpunkte \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) zugleich Stützebenen an den konvexen Körper \(\mathfrak{K}\), so ist \(\mathfrak{K}^{*}\) ein Kappenkörper von \(\mathfrak{K}\).

Denn da in einem Eckpunkte \(\mathfrak{p}_h\) von \(\mathfrak{K}^{*}\) die Bedingungen der Eckstützebenen aus den Bedingungen der anderen Stützebenen durch \(\mathfrak{p}_h\) an \(\mathfrak{K}^{*}\) folgen, so erfüllt \(\mathfrak{K}\) jedenfalls die Bedingungen aller Stützebenen an \(\mathfrak{K}^{*}\), es ist also \(\mathfrak{K}\) in \(\mathfrak{K}^{*}\) enthalten und liegen \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) außerhalb \(\mathfrak{K}\). Sodann sind die Normalensektoren zu den Eckpunkten \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) von \(\mathfrak{K}^{*}\) untereinander im Inneren verschieden, und gilt daher das Nämliche von den Normalensektoren zu \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) in bezug auf \(\mathfrak{K}\), so daß wir den Kappenkörper \((\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \ldots,\penalty300  \mathfrak{K})\) von \(\mathfrak{K}\) herstellen können. Jede Stützebene an \(\mathfrak{K}^{*}\) ist dann zugleich Stützebene an diesen Kappenkörper und ist daher \(\mathfrak{K}^{*}\) mit letzterem Körper identisch.

Nehmen wir für den Körper \(\mathfrak{K}\) speziell die Kugel \(\mathfrak{G}\) mit \(\mathfrak{o}\) als Mittelpunkt vom Radius 1 und ist \(\mathfrak{p}\) ein Punkt außerhalb \(\mathfrak{G}\), so ergänzen die Kappe von \(\mathfrak{p}\) an \(\mathfrak{G}\) und der Normalensektor \(\mathrm{N}(\mathfrak{p})\) dieser Kappe sich genau zu dem Doppelkegel, der durch Rotation eines Dreiecks \(\mathfrak{o}\mathfrak{t}\mathfrak{p}\), wobei die Länge \(\mathfrak{o}\mathfrak{t} = 1\) und der Winkel \(\mathfrak{o}\mathfrak{t}\mathfrak{p}\) ein rechter ist, um \(\mathfrak{o}\mathfrak{p}\) entsteht. Der allgemeinste Kappenkörper der Kugel \(\mathfrak{G}\) wird sodann erhalten, indem man auf der Oberfläche dieser Kugel eine endliche oder unendliche Reihe von Kalotten bezeichnet, von denen eine jede kleiner als eine Halbkugel ist und die untereinander in ihren inwendigen Punkten durchweg verschieden sind, und auf jede Kalotte den Rotationskegel aufsetzt, der die Kalotte als Basis hat und dessen Spitze in solcher Distanz von \(\mathfrak{o}\) liegt, daß die Strecken auf dem Mantel die Kugel berühren.

\Head{\SecKey{20-s17}\HeadMark{20-h1674}{III. Kapitel. Scharen konvexer Körper. § 17. Schar konvexer Bezirke}III. Kapitel.\NL Scharen konvexer Körper.\NL § 17. Schar konvexer Bezirke.}
Bedeuten \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_m\) irgendwelche Punkte und sind \(x_i\), \(y_i\), \(z_i\) die Werte der Koordinaten \(x\), \(y\), \(z\) von \(\mathfrak{p}_i\) (für \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\)), sind ferner \(s_1\), \(s_2\), \(\ldots\), \(s_m\) irgend \(m\) Konstanten, so soll nach einer in \Go{or-20-s4}{§ 4} getroffenen Festsetzung unter
\[\mathfrak{p} = s_1\mathfrak{p}_1 + s_2\mathfrak{p}_2 + \cdots + s_m\mathfrak{p}_m \tag{69}\]
derjenige Punkt verstanden werden, dessen Koordinaten durch
\[\EqKey{or-eq-1675-70}x = \sum s_ix_i, \quad y = \sum s_iy_i, \quad z = \sum s_iz_i \quad (i = 1, 2, \ldots, m) \tag{70}\] \NFolio{MK25}{177}bestimmt sind. Die Bedeutung dieses Punktes \(\mathfrak{p}\) ist stets dann völlig unabhängig von dem zugrunde gelegten Systeme von Parallelkoordinaten \(x\), \(y\), \(z\), wenn \(s_1 + s_2 + \cdots + s_m = 1\) ist, dagegen, wenn nicht die letztere Beziehung statthat, noch wesentlich abhängig von dem als Anfangspunkt der Koordinaten angenommenen Punkte \(\mathfrak{o}\), wie die Darstellung desselben Punktes in der Form
\[\mathfrak{p} = s_1\mathfrak{p}_1 + s_2\mathfrak{p}_2 + \cdots + s_m\mathfrak{p}_m + (1 - s_1 - s_2 - \cdots - s_m)\mathfrak{o} \tag{71}\]
zum Ausdrucke bringt.

Es seien \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) eine endliche Reihe von konvexen Bezirken, von denen also ein jeder einen konvexen Körper oder ein ebenes Oval oder eine Strecke oder einen Punkt bedeuten kann, und
\[H_1(u, v, w), \quad H_2(u, v, w), \ldots, \quad H_m(u, v, w) \tag{72}\]
ihre Stützebenenfunktionen. Jede dieser Funktionen genügt den Bedingungen 1., 2., 3. in \Go{or-20-s11}{§ 11}. Sind nun \(s_1\), \(s_2\), \(\ldots\), \(s_m\) beliebige solche konstante Werte, die sämtlich \(\geqq 0\) sind, so können wir aus jenen Bedingungen für diese einzelnen Funktionen sofort die entsprechenden Beziehungen für die Funktion
\[\EqKey{or-eq-1676-73}H(u, v, w) = s_1H_1(u, v, w) + s_2H_2(u, v, w) + \cdots + s_mH_m(u, v, w) \tag{73}\]
herleiten, und wird daher nach einem Satze in \Go{or-20-s11}{§ 11} diese lineare Verbindung \(H = \sum s_iH_i\) jedesmal wieder die Stützebenenfunktion eines gewissen konvexen Bezirks \(\mathfrak{K}\) vorstellen. Für diesen Bezirk \(\mathfrak{K}\) können wir sodann die folgende zweite Entstehungsweise aus den Bezirken \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) feststellen:

\emph{Der konvexe Bezirk \(\mathfrak{K}\) mit der Stützebenenfunktion}
\[H = \sum s_iH_i \quad (i = 1, 2, \ldots, m)\]
\emph{ist identisch mit der Menge aller derjenigen Punkte \(\mathfrak{p}\), welche sich auf irgendeine Weise in die Form}
\[\mathfrak{p} = \sum s_i\mathfrak{p}_i \quad (i = 1, 2, \ldots, m)\]
\emph{setzen lassen, so daß dabei jedesmal \(\mathfrak{p}_i\) ein Punkt aus dem konvexen Bezirke \(\mathfrak{K}_i\) ist.}

In der Tat, bezeichnen wir vorläufig die Menge aller Punkte \(\mathfrak{p}\), welche irgendwie in der eben erwähnten Form \(\sum s_i\mathfrak{p}_i\) darzustellen sind, mit \(\mathfrak{K}^{*}\), so leuchtet zunächst ein, daß der konvexe Bezirk \(\mathfrak{K}\) mit der Stützebenenfunktion \(H = \sum s_iH_i\) jedenfalls diese Punktmenge \(\mathfrak{K}^{*}\) ganz enthält. Denn sind \(u\), \(v\), \(w\) irgendwelche Werte, so gilt für einen Punkt \(\mathfrak{p}_i\) mit den Koordinaten \(x_i\), \(y_i\), \(z_i\) aus \(\mathfrak{K}_i\) jedesmal
\[ux_i + vy_i + wz_i \leqq H_i(u, v, w), \tag{74}\] \NFolio{MK25}{178}und infolgedessen für die Koordinaten \(x\), \(y\), \(z\) des Punktes \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\) zufolge \Go{or-eq-1675-70}{(70)} und \Go{or-eq-1676-73}{(73)} dann
\[ux + vy + wz \leqq H(u, v, w), \tag{75}\]
so daß ein beliebiger derartiger Punkt \(\mathfrak{p}\) aus \(\mathfrak{K}^{*}\) notwendig stets zum Bezirke \(\mathfrak{K}\) mit der Stützebenenfunktion \(H = \sum s_iH_i\) gehört.

Ferner können wir zeigen, daß die Punktmenge \(\mathfrak{K}^{*}\) für sich bereits einen konvexen Bezirk vorstellt. Haben wir für zwei verschiedene Punkte \(\mathfrak{p}'\) und \(\mathfrak{p}''\) aus \(\mathfrak{K}^{*}\) Darstellungen
\[\EqKey{or-eq-1679-76}\mathfrak{p}' = \sum s_i\mathfrak{p}_i', \quad \mathfrak{p}'' = \sum s_i\mathfrak{p}_i'' \quad (i = 1, 2, \ldots, m), \tag{76}\]
wo \(\mathfrak{p}_i'\) und \(\mathfrak{p}_i''\) Punkte aus \(\mathfrak{K}_i\) sind, und ist \(t\) ein Wert \(> 0\) und \(< 1\), so folgt
\[\EqKey{or-eq-1679-77}(1 - t)\mathfrak{p}' + t\mathfrak{p}'' = \sum s_i((1 - t)\mathfrak{p}_i' + t\mathfrak{p}_i''), \tag{77}\]
und ist daraus nach der Eigenschaft 1a) für die Bezirke \(\mathfrak{K}_i\) sofort ersichtlich, daß auch jeder Punkt der Strecke \(\mathfrak{p}'\mathfrak{p}''\) als Punkt der Menge \(\mathfrak{K}^{*}\) auftritt, somit dieser Menge \(\mathfrak{K}^{*}\) ebenfalls die Eigenschaft 1a) eines konvexen Bezirks zukommt. Weiter bestehen für die Koordinaten der Punkte \(\mathfrak{p}_i\) in \(\mathfrak{K}_i\) untere und obere Grenzen und erschließen wir daraus mit Rücksicht auf \Go{or-eq-1675-70}{(70)} sogleich eine untere und obere Grenze für die Koordinaten der Punkte in \(\mathfrak{K}^{*}\), so daß \(\mathfrak{K}^{*}\) die Eigenschaft 1b) eines konvexen Bezirks hat. Endlich ist \(\mathfrak{K}^{*}\) auch eine abgeschlossene Punktmenge. Denn ist irgendein Punkt \(\mathfrak{q}\) eine Häufungsstelle von \(\mathfrak{K}^{*}\), so können wir in \(\mathfrak{K}^{*}\) eine unendliche Reihe von Punkten
\[\EqKey{or-eq-1679-78}\mathfrak{p}^{(1)}, \mathfrak{p}^{(2)}, \mathfrak{p}^{(3)}, \ldots \tag{78}\]
angeben, welche nach \(\mathfrak{q}\) konvergieren, d. h. deren Abstände von \(\mathfrak{q}\) mit wachsendem Index nach Null abnehmen. Jeden dieser Punkte \(\mathfrak{p}^{(\varkappa)}\) können wir auf irgendeine Art in die Form
\[\mathfrak{p}^{(\varkappa)} = s_1\mathfrak{p}_1^{(\varkappa)} + s_2\mathfrak{p}_2^{(\varkappa)} + \cdots + s_m\mathfrak{p}_m^{(\varkappa)} \tag{79}\]
setzen, so daß dabei \(\mathfrak{p}_i^{(\varkappa)}\) ein Punkt aus \(\mathfrak{K}_i\) ist. Nun können wir, da \(\mathfrak{K}_1\) ganz im Endlichen liegt, zunächst aus der Reihe \(\mathfrak{p}_1^{(1)}\), \(\mathfrak{p}_1^{(2)}\), \(\mathfrak{p}_1^{(3)}\), \(\ldots\) eine solche unendliche Reihe \(\mathfrak{p}_1^{(\varkappa_1')}\), \(\mathfrak{p}_1^{(\varkappa_2')}\), \(\mathfrak{p}_1^{(\varkappa_3')}\), \(\ldots\) aussondern, die nach einem bestimmten Grenzpunkte konvergiert, der \(\mathfrak{p}_1\) heiße, sodann können wir, da \(\mathfrak{K}_2\) ganz im Endlichen liegt, aus der Reihe \(\mathfrak{p}_2^{(\varkappa_1')}\), \(\mathfrak{p}_2^{(\varkappa_2')}\), \(\mathfrak{p}_2^{(\varkappa_3')}\), \(\ldots\) eine solche unendliche Reihe \(\mathfrak{p}_2^{(\varkappa_1'')}\), \(\mathfrak{p}_2^{(\varkappa_2'')}\), \(\mathfrak{p}_2^{(\varkappa_3'')}\), \(\ldots\) aussondern, die nach einem bestimmten Grenzpunkte \(\mathfrak{p}_2\) konvergiert, usw. Zuletzt kommen wir dann zu einer unendlichen Reihe von Indizes \(\varkappa_1^{(m)}\), \(\varkappa_2^{(m)}\), \(\varkappa_3^{(m)}\), \(\ldots\) aus der Reihe 1, 2, 3, \(\ldots\) derart, daß zu gleicher Zeit für jeden Index \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) die Reihe
\[\mathfrak{p}_i^{(\varkappa_1^{(m)})}, \mathfrak{p}_i^{(\varkappa_2^{(m)})}, \mathfrak{p}_i^{(\varkappa_3^{(m)})}, \ldots \tag{80}\] \NFolio{MK25}{179}je nach einem bestimmten Grenzpunkte \(\mathfrak{p}_i\) konvergiert. Dabei entspringt für \(\mathfrak{q}\) als Grenzpunkt der Reihe \Go{or-eq-1679-78}{(78)} notwendig die Darstellung
\[\mathfrak{q} = s_1\mathfrak{p}_1 + s_2\mathfrak{p}_2 + \cdots + s_m\mathfrak{p}_m. \tag{81}\]
Nun gehört jedesmal der Grenzpunkt \(\mathfrak{p}_i\) zu \(\mathfrak{K}_i\) selbst, da diese Menge abgeschlossen ist. Durch den letzten Ausdruck erscheint daher die Häufungsstelle \(\mathfrak{q}\) von \(\mathfrak{K}^{*}\) selbst stets als ein Punkt dieser Menge \(\mathfrak{K}^{*}\). Hiernach besitzt \(\mathfrak{K}^{*}\) auch die dritte, für einen konvexen Bezirk zu fordernde Eigenschaft, abgeschlossen zu sein.

Es sei jetzt \(H^{*}(u, v, w)\) die Stützebenenfunktion von \(\mathfrak{K}^{*}\), so gilt einerseits stets \(H^{*}(u,\penalty300  v,\penalty300  w) \leqq H(u,\penalty300  v,\penalty300  w)\), weil \(\mathfrak{K}^{*}\) in \(\mathfrak{K}\) enthalten ist. Wir können aber, wenn \(u\), \(v\), \(w\) feste Werte sind, dazu für \(\mathfrak{p}_i\) jedesmal einen solchen Punkt \(x_i\), \(y_i\), \(z_i\) aus \(\mathfrak{K}_i\) wählen, daß für ihn genau
\[ux_i + vy_i + wz_i = H_i(u, v, w)\]
ist, und dann wird für die Koordinaten \(x\), \(y\), \(z\) von \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\) genau
\[ux + vy + wz = H(u, v, w)\]
sein. Also ist das Maximum von \(ux + vy + wz\) im Bezirke \(\mathfrak{K}^{*}\), nämlich \(H^{*}(u, v, w)\), andererseits \(\geqq H(u, v, w)\); es folgt danach allgemein \(H^{*}(u,\penalty300  v,\penalty300  w) = H(u,\penalty300  v,\penalty300  w)\), \(\mathfrak{K}^{*} = \mathfrak{K}\), was zu beweisen war.

Im Hinblick auf den eben bewiesenen Satz bezeichnen wir den konvexen Bezirk mit der Stützebenenfunktion \(H = \sum s_iH_i\) auch schlechthin durch \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\). Die Gesamtheit der konvexen Bezirke \(\sum s_i\mathfrak{K}_i\) für alle möglichen Parameterwerte \(s_1\), \(s_2\), \(\ldots\), \(s_m\), die sämtlich \(\geqq 0\) sind, nennen wir die \emph{Schar konvexer Bezirke mit den Grundbezirken} \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\). Diejenigen Bezirke der Schar, welche mit lauter Parameterwerten \(s_1\), \(s_2\), \(\ldots\), \(s_m\), die \(> 0\) sind, konstruiert werden, sollen \emph{inwendige} Bezirke der Schar, die anderen Bezirke, für welche ein Teil der Parameter \(s_1\), \(s_2\), \(\ldots\), \(s_m\) oder diese sämtlich \(= 0\) sind, \emph{Randbezirke} der Schar heißen. Es ist dabei nicht ausgeschlossen, daß ein und derselbe konvexe Bezirk in der Schar mittels verschiedener Wertsysteme der Parameter und insbesondere sowohl als ein inwendiger wie als ein Randbezirk auftritt.

Sind \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) speziell \(m\) ebene Bezirke (Ovale, Strecken, Punkte) in \(m\) parallelen Ebenen, welche die Richtung \((\alpha, \beta, \gamma)\) als gemeinsame Normale haben, so gilt bei jedem Index \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) stets \(H_i(\alpha,\penalty300  \beta,\penalty300  \gamma) + H_i(-\alpha,\penalty300  -\beta,\penalty300  -\gamma) = 0\) und daher auch für jeden Bezirk \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) stets \(H(\alpha,\penalty300  \beta,\penalty300  \gamma) + H(-\alpha,\penalty300  -\beta,\penalty300  -\gamma) = 0\). Es ist dann also jeder einzelne Bezirk der betreffenden, aus \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) entspringenden Schar ganz in einer Ebene mit der Normale \((\alpha, \beta, \gamma)\) gelegen.

Gibt es keine Richtung \((\alpha, \beta, \gamma)\), wofür alle \(m\) Gleichungen
\[H_i(\alpha, \beta, \gamma) + H_i(-\alpha, -\beta, -\gamma) = 0 \quad (i = 1, 2, \ldots, m) \tag{82}\] \NFolio{MK25}{180}auf einmal gelten, sind also \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) nicht \(m\) ebene Bezirke in \(m\) parallelen Ebenen, so wird für einen inwendigen Bezirk \(\mathfrak{K}\) der aus ihnen entspringenden Schar notwendig bei jeder beliebigen Richtung \((\alpha, \beta, \gamma)\) immer
\[H(\alpha, \beta, \gamma) + H(-\alpha, -\beta, -\gamma) > 0 \tag{83}\]
sein. In diesem Falle sind daher die \emph{inwendigen} Bezirke der Schar durchweg konvexe Körper und soll die Schar als \emph{Schar konvexer Körper} bezeichnet werden; dabei wird zugelassen, daß als Randbezirke der Schar auch Ovale, Strecken, Punkte auftreten.

\Head{\SecKey{20-s18}\HeadMark{20-h1684}{§ 18. Die Begrenzungen in den Bezirken einer Schar}§ 18. Die Begrenzungen in den Bezirken einer Schar.}
Für die soeben festgestellte Bildungsweise der Bezirke in einer Schar aus den Grundbezirken geben wir jetzt noch eine zweite Ableitung, durch welche wir zugleich wichtige Aufschlüsse über die Begrenzung eines beliebigen Bezirks der Schar erhalten.

Es seien \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) irgend \(m\) konvexe Bezirke mit den Stützebenenfunktionen \(H_1\), \(H_2\), \(\ldots\), \(H_m\) und \(\mathfrak{K}\) der Bezirk mit der Stützebenenfunktion \(H = \sum s_iH_i\) \((i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m)\), wobei wir jetzt die Werte \(s_1\), \(s_2\), \(\ldots\), \(s_m\) sämtlich \(> 0\) voraussetzen.

Betrachten wir einen beliebigen extremen Punkt \(\mathfrak{p}\) von \(\mathfrak{K}\); es sei \(S\):
\[\xi = \alpha''x + \beta''y + \gamma''z, \quad \eta = \alpha'x + \beta'y + \gamma'z, \quad \zeta = \alpha x + \beta y + \gamma z\]
eine orthogonale Substitution, zu der dieser extreme Punkt von \(\mathfrak{K}\) gehört. Wir bezeichnen wie in \Go{or-20-s12}{§ 12} mit \(\{\mathfrak{F}\}\) die Stützebene an \(\mathfrak{K}\) mit der Normale \((\alpha, \beta, \gamma)\), mit \(\mathfrak{F}\) die Menge der Punkte von \(\mathfrak{K}\) in dieser Ebene, weiter in der Ebene \(\{\mathfrak{F}\}\) mit \(\{\mathfrak{L}\}\) die Stützgerade an \(\mathfrak{F}\) mit der Normale \((\alpha', \beta', \gamma')\), mit \(\mathfrak{L}\) die Menge der Punkte von \(\mathfrak{F}\) in dieser Geraden. Der Punkt \(\mathfrak{p}\) ist dann endlich derjenige Punkt von \(\mathfrak{L}\), von dem aus in der Richtung \((\alpha'', \beta'', \gamma'')\) kein weiterer Punkt von \(\mathfrak{L}\) liegt.

In analoger Weise wie die Bereiche \(\{\mathfrak{F}\}\), \(\mathfrak{F}\), \(\{\mathfrak{L}\}\), \(\mathfrak{L}\), \(\mathfrak{p}\) für \(\mathfrak{K}\) mögen in bezug auf genau dieselbe orthogonale Substitution \(S\) für jeden Bezirk \(\mathfrak{K}_i\) \((i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m)\) die Bereiche \(\{\mathfrak{F}_i\}\), \(\mathfrak{F}_i\), \(\{\mathfrak{L}_i\}\), \(\mathfrak{L}_i\), \(\mathfrak{p}_i\) definiert sein, so daß also insbesondere \(\mathfrak{p}_i\) der zu \(S\) gehörende extreme Punkt von \(\mathfrak{K}_i\) wird.

Fragen wir nun, wie für den Punkt \(\mathfrak{p}\) eine Darstellung
\[\EqKey{or-eq-1689-84}\mathfrak{p} = s_1\mathfrak{q}_1 + s_2\mathfrak{q}_2 + \cdots + s_m\mathfrak{q}_m \tag{84}\]
möglich ist, wobei \(\mathfrak{q}_i\) jedesmal ein Punkt aus \(\mathfrak{K}_i\) sein soll.

Indem wir eine orthogonale Koordinatentransformation zulassen, können wir ohne Beeinträchtigung der Allgemeinheit annehmen, die Richtungen \((\alpha'', \beta'', \gamma'')\), \((\alpha', \beta', \gamma')\), \((\alpha, \beta, \gamma)\) seien die der positiven \(x\), \(y\), \(z\)-Achse. Die Ebene \(\{\mathfrak{F}\}\), welche \(\mathfrak{p}\) enthält, ist dann durch \(z = H(0, 0, 1)\) \NFolio{MK25}{181}bestimmt; für einen Punkt \(\mathfrak{q}_i(x_i, y_i, z_i)\) aus \(\mathfrak{K}_i\) gilt jedenfalls \(z_i \leqq H_i(0, 0, 1)\). Nun haben wir insbesondere
\[\EqKey{or-eq-1690-85}H(0, 0, 1) = s_1H_1(0, 0, 1) + s_2H_2(0, 0, 1) + \cdots + s_mH_m(0, 0, 1). \tag{85}\]
Eine Relation, wie wir sie in \Go{or-eq-1689-84}{(84)} fordern, kann danach gewiß nur in der Weise statthaben, daß dabei für jeden Punkt \(\mathfrak{q}_i\) stets \(z_i = H_i(0, 0, 1)\) ist, d. h. daß \(\mathfrak{q}_i\) in der Ebene \(\{\mathfrak{F}_i\}\), als Punkt von \(\mathfrak{K}_i\) also in \(\mathfrak{F}_i\) liegt.

Nach \Go{or-20-s12}{§ 12} besitzt die Funktion \(H(u,\penalty300  v,\penalty300  w) - wH(0,\penalty300  0,\penalty300  1)\) und entsprechend besitzen die Ausdrücke \(H_i(u,\penalty300  v,\penalty300  w) - wH_i(0,\penalty300  0,\penalty300  1)\) bei festgehaltenen Werten \(u\), \(v\) für ein unbegrenzt wachsendes \(w\) jedesmal einen bestimmten Grenzwert; wir bezeichnen diese Grenzwerte mit \(H'(u, v)\), \(H_i'(u, v)\). Aus \(H(u,\penalty300  v,\penalty300  w) = \sum s_iH_i(u,\penalty300  v,\penalty300  w)\) und der daraus entnommenen speziellen Gleichung \Go{or-eq-1690-85}{(85)} folgt dann \(H'(u, v) = \sum s_iH_i'(u, v)\).

Die Gerade \(\{\mathfrak{L}\}\) der Ebene \(\{\mathfrak{F}\}\) wird durch \(y = H'(0, 1)\) bestimmt und hat daher für \(\mathfrak{p}\) weiter dieser Wert von \(y\) statt. Für einen Punkt \(\mathfrak{q}_i\) aus \(\mathfrak{F}_i\) gilt jedenfalls \(y_i \leqq H_i'(0, 1)\). Nun ist insbesondere
\[\EqKey{or-eq-1692-86}H'(0, 1) = s_1H'(0, 1) + s_2H'\Sic{96}(0, 1) + \cdots + s_mH_m'(0, 1). \tag{86}\]
Danach kann eine Relation, wie wir sie in \Go{or-eq-1689-84}{(84)} fordern, jedenfalls nur so statthaben, daß dabei für \(\mathfrak{q}_i\) jedesmal \(y_i = H_i'(0, 1)\) ist, d. h. daß \(\mathfrak{q}_i\) auf der Geraden \(\{\mathfrak{L}_i\}\), also als Punkt von \(\mathfrak{F}_i\) notwendig in \(\mathfrak{L}_i\) liegt.

Weiter besitzen nach \Go{or-20-s12}{§ 12} die Ausdrücke \(H'(u, v) - vH'(0, 1)\), \(H_i'(u, v) - vH_i'(0, 1)\) bei festem \(u\) für ein unbegrenzt wachsendes \(v\) bestimmte Grenzwerte, die wir \(H''(u)\), \(H_i''(u)\) nennen wollen. Aus \(H'(u, v) = \sum s_iH_i'(u, v)\) und der daraus abgeleiteten speziellen Gleichung \Go{or-eq-1692-86}{(86)} folgt dann \(H''(u) = \sum s_iH_i''(u)\).

Für den Punkt \(\mathfrak{p}\) in \(\mathfrak{L}\) ist nun endlich \(x = H''(1)\). Für einen Punkt \(\mathfrak{q}_i\) aus \(\mathfrak{L}_i\) gilt jedenfalls \(x_i \leqq H_i''(1)\). Nun haben wir insbesondere
\[\EqKey{or-eq-1694-87}H''(1) = s_1H_1''(1) + s_2H_2''(1) + \cdots + s_mH_m''(1). \tag{87}\]
Danach kann endlich die Relation \Go{or-eq-1689-84}{(84)} nur noch so statthaben, daß dabei für \(\mathfrak{q}_i\) jedesmal \(x_i = H_i''(1)\) ist, d. h. daß \(\mathfrak{q}_i\) mit dem zur Substitution \(S\) gehörenden extremen Punkte \(\mathfrak{p}_i\) von \(\mathfrak{K}_i\) identisch wird. Mit den Punkten \(\mathfrak{q}_i = \mathfrak{p}_i\) aber besteht nach den Gleichungen \Go{or-eq-1690-85}{(85)}, \Go{or-eq-1692-86}{(86)}, \Go{or-eq-1694-87}{(87)} in der Tat die Formel \Go{or-eq-1689-84}{(84)}.

Auf diese Weise sind wir zu dem folgenden Resultate gekommen:

Ein beliebiger extremer Punkt \(\mathfrak{p}\) des Bezirks \(\mathfrak{K}\) mit der Stützebenenfunktion \(H = \sum s_iH_i\), wobei die Werte \(s_i\) sämtlich \(> 0\) sind, läßt sich stets auf eine und nur eine Weise in die Form \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\) setzen, so daß dabei jedesmal \(\mathfrak{p}_i\) ein Punkt von \(\mathfrak{K}_i\) ist. Gehört \(\mathfrak{p}\) als extremer Punkt von \(\mathfrak{K}\) insbesondere zu einer orthogonalen Substitution \(S\), so muß dabei \(\mathfrak{p}_i\) der zu derselben Substitution \(S\) gehörende extreme Punkt von \(\mathfrak{K}_i\) werden.

Wir sahen bereits in \Go{or-20-s17}{§ 17} (\Go{or-eq-1679-76}{(76)} und \Go{or-eq-1679-77}{(77)}), daß, wenn für zwei Punkte \NFolio{MK25}{182}\(\mathfrak{p}\) und \(\mathfrak{p}^{*}\) Darstellungen der hier verlangten Form \Go{or-eq-1689-84}{(84)} bestehen, daraus sogleich entsprechende Darstellungen für jeden Punkt der \(\mathfrak{p}\) und \(\mathfrak{p}^{*}\) verbindenden Strecke folgen. Von dem soeben abgeleiteten Satze aus gelangen wir, auf diese Bemerkung gestützt, nacheinander zu den weiteren Beziehungen:
\[\EqKey{or-eq-1697-88}\mathfrak{L} = \sum s_i\mathfrak{L}_i, \quad \mathfrak{F} = \sum s_i\mathfrak{F}_i, \quad \mathfrak{K} = \sum s_i\mathfrak{K}_i \quad (i = 1, 2, \ldots, m), \tag{88}\]
deren Sinn sein soll, daß für jeden beliebigen Punkt \(\mathfrak{q}\) aus \(\mathfrak{L}\), bzw. aus \(\mathfrak{F}\), bzw. aus \(\mathfrak{K}\) stets eine Darstellung \(\mathfrak{q} = \sum s_i\mathfrak{q}_i\) möglich ist, so daß dabei \(\mathfrak{q}_i\) jedesmal einen Punkt aus \(\mathfrak{L}_i\), bzw. aus \(\mathfrak{F}_i\), bzw. aus \(\mathfrak{K}_i\) bedeutet.

Sind die Grundbezirke \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) speziell \(m\) Punkte, oder sind sie ganz in \(m\) parallelen Geraden oder sind sie ganz in \(m\) parallelen Ebenen gelegen, so ist jeder Bezirk \(\mathfrak{K}\) der aus ihnen entspringenden Schar ein Punkt, oder in einer zu den \(m\) Geraden parallelen Geraden oder in einer zu den \(m\) Ebenen parallelen Ebene gelegen.

\Head{\SecKey{20-s19}\HeadMark{20-h1699}{§ 19. Polyederscharen}§ 19. Polyederscharen.}
Wir wollen jetzt die Annahme verfolgen, daß \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) speziell lauter konvexe Bezirke je mit einer \emph{endlichen} Anzahl von extremen Punkten, also Polyeder, Polygone, Strecken, Punkte seien. Alsdann gilt der Satz:

Jeder beliebige Bezirk \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) der Schar mit den Grundbezirken \(\mathfrak{K}_i\) weist notwendig nur eine endliche Anzahl von extremen Punkten auf, kann also gleichfalls nur ein Polyeder, Polygon, eine Strecke oder ein Punkt sein.

Dieser Satz ist unmittelbar daraus einleuchtend, daß jeder extreme Punkt von \(\mathfrak{K}\) nach \Go{or-20-s18}{§ 18} in der Form \(\sum s_i\mathfrak{p}_i\) auftreten muß, wobei \(\mathfrak{p}_i\) jedesmal einen extremen Punkt von \(\mathfrak{K}_i\) vorstellt. Wir können weiter feststellen:

Alle inwendigen Bezirke der Schar besitzen untereinander die gleiche Anzahl von Ecken mit den gleichen zugehörigen Normalensektoren in der Kugel \(\mathfrak{G}\) \((x^2 + y^2 + z^2 \leqq 1)\).

In der Tat, setzen wir jetzt in \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) die sämtlichen \(m\) Parameter \(s_i > 0\) voraus. Es sei \(\mathfrak{p}\) eine beliebige Ecke, also ein extremer Punkt von \(\mathfrak{K}\), so ist die Relation \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\) mit Punkten \(\mathfrak{p}_i\) aus den Bezirken \(\mathfrak{K}_i\) nach \Go{or-20-s18}{§ 18} auf eine einzige Weise herzustellen, wobei dann jedesmal \(\mathfrak{p}_i\) wieder einen extremen Punkt, also unter den gegenwärtigen Umständen eine gewisse Ecke von \(\mathfrak{K}_i\) bedeutet. Ist dann \((\alpha, \beta, \gamma)\) Normale einer Stützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\), so muß die Stützebene an \(\mathfrak{K}_i\) mit dieser Normale \((\alpha, \beta, \gamma)\) jedesmal durch den Punkt \(\mathfrak{p}_i\) gehen. Bezeichnen wir mit \(\mathrm{N}(\mathfrak{p})\) den (in der Kugel \(\mathfrak{G}\) konstruierten) Normalensektor der \NFolio{MK25}{183}Ecke \(\mathfrak{p}\) von \(\mathfrak{K}\), mit \(\mathrm{N}_i(\mathfrak{p}_i)\) den Normalensektor der Ecke \(\mathfrak{p}_i\) von \(\mathfrak{K}_i\), so muß danach der ganze Sektor \(\mathrm{N}(\mathfrak{p})\) stets in jedem einzelnen Sektor \(\mathrm{N}_i(\mathfrak{p}_i)\) enthalten sein, es müssen somit die hier miteinander in Verbindung tretenden Ecken \(\mathfrak{p}_1\) von \(\mathfrak{K}_1\), \(\mathfrak{p}_2\) von \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{p}_m\) von \(\mathfrak{K}_m\) jedenfalls derart beschaffen sein, daß ihre zugehörigen Normalensektoren \(\mathrm{N}_1(\mathfrak{p}_1)\), \(\mathrm{N}_2(\mathfrak{p}_2)\), \(\ldots\), \(\mathrm{N}_m(\mathfrak{p}_m)\) gewisse innere Punkte alle gemeinsam haben.

Umgekehrt bedeute \(\mathfrak{p}_i\) für \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) jedesmal eine Ecke von \(\mathfrak{K}_i\) und es mögen dabei die \(m\) zugehörigen Normalensektoren \(\mathrm{N}_i(\mathfrak{p}_i)\) sämtlich gewisse innere Punkte gemeinsam haben. Alsdann ist das ihnen allen gemeinsame Gebiet (s. den Schluß von \Go{or-20-s11}{§ 11}) wieder ein gewisser konvexer Körper \(\mathrm{N}\), der ebenfalls aus lauter Radien der Kugel \(\mathfrak{G}\) von \(\mathfrak{o}\) aus bestehen wird. Ist \((\alpha, \beta, \gamma)\) die Richtung irgendeines solchen Radius von \(\mathrm{N}\), der von \(\mathfrak{o}\) aus ins Innere von \(\mathrm{N}\) und also damit zugleich ins Innere eines jeden der Sektoren \(\mathrm{N}_i(\mathfrak{p}_i)\) eintritt, so ist die Stützebene an \(\mathfrak{K}_i\) mit der Normale \((\alpha, \beta, \gamma)\) jedesmal eine Eckstützebene durch \(\mathfrak{p}_i\) an \(\mathfrak{K}_i\), enthält also von \(\mathfrak{K}_i\) allein den Punkt \(\mathfrak{p}_i\). Die Stützebene mit der Normale \((\alpha, \beta, \gamma)\) an \(\mathfrak{K}\) kann alsdann von \(\mathfrak{K}\) allein den Punkt \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\) enthalten; also ist dieser Punkt \(\mathfrak{p}\) notwendig ein extremer Punkt, somit eine Ecke von \(\mathfrak{K}\) und \(\mathrm{N}\) stellt den Normalensektor dieser Ecke \(\mathfrak{p}\) von \(\mathfrak{K}\) vor.

Wir bemerken nun noch, daß nach dem Satze am Schlusse von \Go{or-20-s15}{§ 15} die Normalensektoren zu den sämtlichen Ecken des Bezirks \(\mathfrak{K}\) oder eines der Bezirke \(\mathfrak{K}_i\) jedesmal die Kugel \(\mathfrak{G}\) vollständig erfüllen müssen, und können alsdann die Normalensektoren der sämtlichen Ecken von \(\mathfrak{K}\) offenbar in folgender Weise aus den Grundbezirken \(\mathfrak{K}_i\) ermitteln. Es möge \(\mathfrak{p}_i\) nacheinander die sämtlichen Ecken von \(\mathfrak{K}_i\) durchlaufen. Die zugehörigen Normalensektoren \(\mathrm{N}_i(\mathfrak{p}_i)\) erfüllen jedesmal zusammengenommen die ganze Kugel \(\mathfrak{G}\), und erscheint danach die Kugel \(\mathfrak{G}\), den Werten \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) entsprechend, auf \(m\) Weisen in Sektoren zerlegt. Jeder solche Radius von \(\mathfrak{G}\), welcher bei keiner einzigen dieser \(m\) Zerlegungen als begrenzender Radius eines Sektors \(\mathrm{N}_i(\mathfrak{p}_i)\) auftritt, ist dann ein innerer Radius eines ganz bestimmten Sektors \(\mathrm{N}_1(\mathfrak{p}_1)\), eines ganz bestimmten Sektors \(\mathrm{N}_2(\mathfrak{p}_2)\), \(\ldots\), eines ganz bestimmten Sektors \(\mathrm{N}_m(\mathfrak{p}_m)\), so daß die betreffenden \(m\) Sektoren dann notwendig gewisse innere Punkte gemein haben. Danach erhalten wir genau die Zerschneidung der Kugel \(\mathfrak{G}\) in die gesuchten Normalensektoren \(\mathrm{N}(\mathfrak{p})\) der sämtlichen Ecken \(\mathfrak{p}\) des Bezirks \(\mathfrak{K}\), indem wir alle Begrenzungen, welche bei jenen \(m\) einzelnen Zerlegungen von \(\mathfrak{G}\) auftreten, gleichzeitig zu einer einzigen Zerlegung der Kugel \(\mathfrak{G}\) verwenden. Diese Sektoren \(\mathrm{N}(\mathfrak{p})\) fallen auf diese Weise in der Tat identisch aus für alle inwendigen Bezirke \(\mathfrak{K}\) der Schar.

Wenn \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) nicht \(m\) ebene Bezirke (Polygone, Strecken, \NFolio{MK25}{184}Punkte) in \(m\) parallelen Ebenen sind, ist jeder inwendige Bezirk \(\mathfrak{K}\) der aus ihnen entspringenden Schar ein Polyeder und wollen wir von der Schar als einer \emph{Polyederschar} sprechen. Die Randbezirke der Schar, speziell die Grundbezirke selbst, können dabei auch Polygone, Strecken, Punkte sein; sie lassen sich dann in der Regel als Grenzfälle der inwendigen Bezirke auffassen.

Wir setzen jetzt die Schar der Bezirke \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) \((s_i \geqq 0,\penalty300  i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m)\) als Polyederschar voraus. Aus dem zuletzt bewiesenen Satze können wir dann weiter ableiten, daß die inwendigen Polyeder der Schar auch in bezug auf die Normalen und Anordnungen der Seitenflächen und Kanten sämtlich übereinstimmen.

In der Tat, betrachten wir einen beliebigen inwendigen Bezirk \(\mathfrak{K}\) der Schar. Es sei \(\mathfrak{K}\) ein Polyeder mit \(\nu\) Seitenflächen, die wir in irgendeiner Weise numeriert \(\mathfrak{F}^{(1)}\), \(\mathfrak{F}^{(2)}\), \(\ldots\), \(\mathfrak{F}^{(\nu)}\) nennen. Es sei \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\) die Normale von \(\mathfrak{F}^{(\tau)}\) für \(\tau = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \nu\). Sodann sei \(\mathfrak{F}^{(\tau)}\) ein Polygon mit \(\mu_{\tau}\) Seiten, die wir in irgendeiner Weise numeriert mit \(\mathfrak{L}^{(\tau 1)}\), \(\mathfrak{L}^{(\tau 2)}\), \(\ldots\), \(\mathfrak{L}^{(\tau\mu_{\tau})}\) bezeichnen. Es sei \((\alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)})\) die Normale der Seite \(\mathfrak{L}^{(\tau\sigma)}\) in \(\mathfrak{F}^{(\tau)}\) für \(\sigma = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \mu_{\tau}\). Endlich bezeichnen wir die Endpunkte der Strecke \(\mathfrak{L}^{(\tau\sigma)}\) mit \(\mathfrak{p}^{(\tau\sigma 1)}\) und \(\mathfrak{p}^{(\tau\sigma 2)}\), und es sei \((\alpha^{(\tau\sigma\varrho)}, \beta^{(\tau\sigma\varrho)}, \gamma^{(\tau\sigma\varrho)})\) für \(\varrho = 1, 2\) diejenige Richtung in dieser Strecke, welche von \(\mathfrak{p}^{(\tau\sigma\varrho)}\) aus ihr herausführt. Wir setzen ferner jedesmal
\[\EqKey{or-eq-1709-89}\begin{aligned} \xi^{(\tau\sigma\varrho)} &= \alpha^{(\tau\sigma\varrho)}x + \beta^{(\tau\sigma\varrho)}y + \gamma^{(\tau\sigma\varrho)}z, \\ \eta^{(\tau\sigma)} &= \alpha^{(\tau\sigma)}x + \beta^{(\tau\sigma)}y + \gamma^{(\tau\sigma)}z, \\ \zeta^{(\tau)} &= \alpha^{(\tau)}x + \beta^{(\tau)}y + \gamma^{(\tau)}z, \end{aligned} \tag{89}\]
und bezeichnen die durch diese drei Gleichungen bestimmte orthogonale Substitution mit \(S^{(\tau\sigma\varrho)}\).

Die Punkte \(\mathfrak{p}^{(\tau\sigma\varrho)}\) werden die Ecken von \(\mathfrak{K}\). Eine jede Ecke \(\mathfrak{p}^{(\tau\sigma\varrho)}\) gehört in \(\mathfrak{F}^{(\tau)}\) außer der Kante \(\mathfrak{L}^{(\tau\sigma)}\) stets noch einer zweiten Kante \(\mathfrak{L}^{(\tau\sigma')}\) zu und gibt es also unter jenen Indexsystemen zu dem Systeme \(\tau\), \(\sigma\), \(\varrho\) stets ein bestimmtes zweites System \(\tau\), \(\sigma'\), \(\varrho'\) \((\sigma' \neq \sigma)\), wobei die Ecke \(\mathfrak{p}^{(\tau\sigma'\varrho')} = \mathfrak{p}^{(\tau\sigma\varrho)}\) ist. Die Beziehung der zwei Systeme \(\tau\), \(\sigma\), \(\varrho\) und \(\tau\), \(\sigma'\), \(\varrho'\) zueinander ist offenbar eine gegenseitige. Die zugehörigen orthogonalen Substitutionen \(S^{(\tau\sigma\varrho)}\) und \(S^{(\tau\sigma'\varrho')}\) stimmen in ihrer Form \(\zeta^{(\tau)}\) überein, während in der Ebene \(\zeta^{(\tau)} = 0\) das System der \(\xi^{(\tau\sigma\varrho)}\)- und der \(\eta^{(\tau\sigma)}\)-Achse einerseits und das System der \(\xi^{(\tau\sigma'\varrho')}\)- und der \(\eta^{(\tau\sigma')}\)-Achse andererseits nicht kongruent sind, so daß die Determinanten dieser zwei Substitutionen stets entgegengesetzt gleich sind.

\Figs{\OneFig{MK25_184.2}{2}}
\NFolio{MK25}{185}Ferner wird eine jede Kante \(\mathfrak{L}^{(\tau\sigma)}\) von \(\mathfrak{F}^{(\tau)}\) aus der Ebene von \(\mathfrak{F}^{(\tau)}\) stets durch die Ebene einer bestimmten anderen Seitenfläche \(\mathfrak{F}^{(\tau'')}\) von \(\mathfrak{K}\) herausgeschnitten und gehört dann auch dieser Seitenfläche als Kante zu; danach gibt es unter jenen Indexsystemen zu jedem Systeme \(\tau\), \(\sigma\), \(\varrho\) ein bestimmtes anderes System \(\tau''\), \(\sigma''\), \(\varrho''\) \((\tau'' \neq \tau)\), wobei \(\mathfrak{L}^{(\tau''\sigma'')} = \mathfrak{L}^{(\tau\sigma)}\), \(\mathfrak{p}^{(\tau''\sigma''\varrho'')} = \mathfrak{p}^{(\tau\sigma\varrho)}\) und daher auch \(\xi^{(\tau''\sigma''\varrho'')} = \xi^{(\tau\sigma\varrho)}\) ist. Die Beziehung solcher zwei Systeme \(\tau\), \(\sigma\), \(\varrho\) und \(\tau''\), \(\sigma''\), \(\varrho''\) zueinander ist eine gegenseitige. Die zugehörigen Substitutionen \(S^{(\tau\sigma\varrho)}\) und \(S^{(\tau''\sigma''\varrho'')}\) stimmen in ihrer \(\xi\)-Form überein, dagegen sind in der gemeinsamen Ebene \(\xi^{(\tau\sigma\varrho)} = \xi^{(\tau''\sigma''\varrho'')} = 0\) das System der \(\eta^{(\tau\sigma)}\)- und der \(\zeta^{(\tau)}\)-Achse einerseits und das System der \(\eta^{(\tau''\sigma'')}\)- und der \(\zeta^{(\tau'')}\)-Achse andererseits nicht kongruent, so daß die Determinanten dieser zwei Substitutionen stets entgegengesetzt gleich sind.

Nehmen wir jetzt ein beliebiges anderes inwendiges Polyeder \(\mathfrak{K}^{*}\) der Schar, so muß es in \(\mathfrak{K}^{*}\) nach dem vorhin bewiesenen Satze eine Ecke \(\mathfrak{p}^{*}\) geben mit dem gleichen Normalensektor in der Kugel \(\mathfrak{G}\) wie die Ecke \(\mathfrak{p}^{(\tau\sigma\varrho)}\) von \(\mathfrak{K}\). Alsdann muß der Projektionsraum des Polyeders \(\mathfrak{K}\) von \(\mathfrak{p}^{(\tau\sigma\varrho)}\) aus durch die Translation von \(\mathfrak{p}^{(\tau\sigma\varrho)}\) nach \(\mathfrak{p}^{*}\) unmittelbar in den Projektionsraum des Polyeders \(\mathfrak{K}^{*}\) von \(\mathfrak{p}^{*}\) aus übergehen. Danach muß \(\mathfrak{K}^{*}\) eine Seitenfläche \(\mathfrak{F}^{*}\) mit der Normale \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\) und in dieser eine Kante \(\mathfrak{L}^{*}\) mit der Normale \((\alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)})\) und dabei endlich \(\mathfrak{p}^{*}\) als einen solchen Endpunkt von \(\mathfrak{L}^{*}\) besitzen, daß in der Richtung \((\alpha^{(\tau\sigma\varrho)}, \beta^{(\tau\sigma\varrho)}, \gamma^{(\tau\sigma\varrho)})\) von \(\mathfrak{p}^{*}\) kein weiterer Punkt von \(\mathfrak{L}^{*}\) liegt; ferner muß in \(\mathfrak{p}^{*}\) eine zweite Kante von \(\mathfrak{F}^{*}\) mit der Normale \((\alpha^{(\tau\sigma')}, \beta^{(\tau\sigma')}, \gamma^{(\tau\sigma')})\) enden und muß \(\mathfrak{L}^{*}\) einer zweiten Seitenfläche von \(\mathfrak{K}^{*}\) mit der Normale \((\alpha^{(\tau'')}, \beta^{(\tau'')}, \gamma^{(\tau'')})\) zugehören. Da in derselben Weise die bei \(\mathfrak{K}^{*}\) vorkommenden Normalen der Seitenflächen und Kanten sich auch sämtlich bei \(\mathfrak{K}\) vorfinden müssen, erkennen wir, daß die mit Hilfe irgendeines inwendigen Polyeders \(\mathfrak{K}\) der Schar eingeführten Zahlen \(\nu\), \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_{\nu}\), Richtungen
\[\begin{gathered} \alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)}; \quad \alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)}; \quad \alpha^{(\tau\sigma\varrho)}, \beta^{(\tau\sigma\varrho)}, \gamma^{(\tau\sigma\varrho)} \\ (\tau = 1, 2, \ldots, \nu; \sigma = 1, 2, \ldots, \mu_{\tau}; \varrho = 1, 2) \end{gathered}\]
und Zuordnungen \(\tau\), \(\sigma\), \(\varrho\); \(\tau\), \(\sigma'\), \(\varrho'\); \(\tau''\), \(\sigma''\), \(\varrho''\) eine unveränderliche Bedeutung für alle inwendigen Polyeder der Schar besitzen.

Wir wollen noch zusehen, wie die hier genannten Größen aus den Grundbezirken \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) selbst hergeleitet werden können. Wir verstehen für jeden Bezirk \(\mathfrak{K}_i\) \((i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m)\) unter \(\{\mathfrak{F}_i^{(\tau)}\}\) die Stützebene an \(\mathfrak{K}_i\) mit der Normale \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\), unter \(\mathfrak{F}_i^{(\tau)}\) die Menge der Punkte von \(\mathfrak{K}_i\) in \(\{\mathfrak{F}_i^{(\tau)}\}\), sodann in dieser Ebene \(\{\mathfrak{F}_i^{(\tau)}\}\) unter \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\) die Stützgerade an \(\mathfrak{F}_i^{(\tau)}\) mit der Normale \((\alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)})\), unter \(\mathfrak{L}_i^{(\tau\sigma)}\) die Menge der Punkte von \(\mathfrak{F}_i^{(\tau)}\) in \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\), endlich unter \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\) denjenigen Punkt in \(\mathfrak{L}_i^{(\tau\sigma)}\), von dem aus in der Richtung \((\alpha^{(\tau\sigma\varrho)}, \beta^{(\tau\sigma\varrho)}, \gamma^{(\tau\sigma\varrho)})\) kein weiterer \NFolio{MK25}{186}Punkt von \(\mathfrak{L}_i^{(\tau\sigma)}\) liegt. Alsdann gelten für einen beliebigen inwendigen Bezirk \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) der Schar nach \Go{or-20-s18}{§ 18} stets die Beziehungen:
\[\EqKey{or-eq-1714-90}\mathfrak{F}^{(\tau)} = \sum s_i\mathfrak{F}_i^{(\tau)}, \quad \mathfrak{L}^{(\tau\sigma)} = \sum s_i\mathfrak{L}^{(\tau\sigma)}\Sic{97}, \quad \mathfrak{p}^{(\tau\sigma\varrho)} = \sum s_i\mathfrak{p}_i^{(\tau\sigma\varrho)}. \tag{90}\]

Nun soll für \(\mathfrak{K}\) jeder Bereich \(\mathfrak{F}^{(\tau)}\) \((\tau = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \nu)\) wirklich ein Polygon sein und können nach der ersten Relation hier daher nicht \(\mathfrak{F}_1^{(\tau)}\), \(\mathfrak{F}_2^{(\tau)}\), \(\ldots\), \(\mathfrak{F}_m^{(\tau)}\) lauter Strecken oder Punkte in \(m\) parallelen Geraden vorstellen, wir müssen also unter diesen \(m\) Bereichen entweder wenigstens ein Polygon oder wenigstens zwei einander nicht parallele Strecken vorfinden. Die sämtlichen Richtungen \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\), die als äußere Normalen von Seitenflächen in \(\mathfrak{K}\) auftreten, entstehen danach auf zweierlei Arten: \emph{Erstens} haben wir darunter jede Richtung, welche bei irgendeinem der Grundbezirke \(\mathfrak{K}_i\) als äußere Normale einer Seitenfläche vorkommt. So oft wir \emph{zweitens} bei irgend zweien der Grundbezirke \(\mathfrak{K}_i\), \(\mathfrak{K}_j\) \((i \neq j)\) zwei nicht parallele Kanten \(\mathfrak{L}_i\), \(\mathfrak{L}_j\) vorfinden, derart, daß die Ebene durch \(\mathfrak{L}_i\) parallel zu \(\mathfrak{L}_j\) Stützebene an \(\mathfrak{K}_i\) und die Ebene durch \(\mathfrak{L}_j\) parallel zu \(\mathfrak{L}_i\) Stützebene an \(\mathfrak{K}_j\) ist, und zwar diese beiden Stützebenen als solche mit gleicher (nicht mit entgegengesetzter) Normale auftreten, kommt die betreffende Normale stets ebenfalls unter den Richtungen \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\) vor.

Hierbei haben wir in bezug auf diejenigen Bezirke \(\mathfrak{K}_i\), welche Polygone oder Strecken bedeuten, noch folgendes zu beachten. Bei einem Polygon ist die Ebene des Polygons gleichzeitig Stützebene an dasselbe mit zwei einander entgegengesetzten Normalen und haben wir den Bereich des Polygons wie zwei Seitenflächen für das Polygon mit den betreffenden zwei Normalen aufzufassen, ferner die Seiten des Polygons als Kanten dieser Seitenflächen in Betracht zu ziehen. Bei einem Bezirk, der eine Strecke bedeutet, haben wir eine Kante eben in der Strecke selbst in Betracht zu ziehen.

Jeder Bereich \(\mathfrak{L}^{(\tau\sigma)}\) für das Polyeder \(\mathfrak{K}\) soll wirklich eine Strecke sein, und muß wegen der zweiten Gleichung in \Go{or-eq-1714-90}{(90)} dann unter den \(m\) Bereichen \(\mathfrak{L}_1^{(\tau\sigma)}\), \(\mathfrak{L}_2^{(\tau\sigma)}\), \(\ldots\), \(\mathfrak{L}_m^{(\tau\sigma)}\) jedesmal wenigstens eine Strecke vorhanden sein. Danach haben wir unter den Richtungen \((\alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)})\) zu einem bestimmten Index \(\tau\) eine jede solche, in \(\zeta^{(\tau)} = 0\) vorkommende Richtung, welche als äußere Normale einer Kante bei einem Bereiche \(\mathfrak{F}_i^{(\tau)}\) in einer Ebene \(\{\mathfrak{F}_i^{(\tau)}\}\) auftritt, und nur diese Richtungen.

\Head{\SecKey{20-s20}\HeadMark{20-h1718}{§ 20. Volumen und Schwerpunkt in einer Polyederschar}§ 20. Volumen und Schwerpunkt in einer Polyederschar.}
Betrachten wir wieder eine Polyederschar mit \(m\) Grundbezirken \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\). Wir suchen jetzt das Volumen und ferner die Koordinaten des Schwerpunkts für einen beliebigen Bezirk \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) der Schar als Funktion der Parameter \(s_i\) darzustellen. Zu dem Ende werden wir \NFolio{MK25}{187}zunächst zeigen, wie ein solcher Bereich \(\mathfrak{K}\) sich in gewisser Weise aus lauter Tetraedern aufbaut.

Wir halten an allen im vorigen Paragraphen eingeführten Bezeichnungen fest, und wir wollen uns zunächst die \(s_i\) sämtlich \(> 0\), also \(\mathfrak{K}\) als inwendigen Bezirk der Schar denken. Wir nehmen einen Punkt \(\mathfrak{k}\) im Raume beliebig an, es seien \(a\), \(b\), \(c\) die Koordinaten von \(\mathfrak{k}\) und wir fällen von \(\mathfrak{k}\) Lote auf die Ebenen \(\{\mathfrak{F}^{(\tau)}\}\) der einzelnen Seitenflächen \(\mathfrak{F}^{(\tau)}\) von \(\mathfrak{K}\) (für \(\tau = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \nu\)). Wir bezeichnen mit \(C^{(\tau)}\) die Länge des Lotes von \(\mathfrak{k}\) auf die Ebene \(\{\mathfrak{F}^{(\tau)}\}\) und zwar noch mit negativem Vorzeichen versehen, falls diese Ebene den Punkt \(\mathfrak{k}\) und das Innere von \(\mathfrak{K}\) auf verschiedenen Seiten von sich liegen hat, so daß also in jedem Falle \(C^{(\tau)}\) das Maximum von \(\alpha^{(\tau)}(x - a) + \beta^{(\tau)}(y - b) + \gamma^{(\tau)}(z - c)\) für die Punkte \(x\), \(y\), \(z\) in \(\mathfrak{K}\) bedeutet. Wir wollen bei einer beliebigen reellen Größe \(C\) unter \(\operatorname{sgn} C\) das Vorzeichen \(\pm 1\) von \(C\) verstehen, wenn \(C \neq 0\) ist, oder den Wert Null, wenn \(C = 0\) ist. Das ganze Polyeder \(\mathfrak{K}\) setzt sich nun in gewisser Weise mit Hilfe der einzelnen Pyramiden \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) zusammen, welche \(\mathfrak{k}\) als Spitze und die einzelnen Flächen \(\mathfrak{F}^{(\tau)}\) als Grundflächen haben. Liegt \(\mathfrak{k}\) im Inneren von \(\mathfrak{K}\), so sind alle Größen \(C^{(\tau)} > 0\) und überdecken jene Pyramiden zusammen genau den Bereich von \(\mathfrak{K}\), wobei sie untereinander nur in den Begrenzungen gemeinsame Punkte haben. Entsprechendes gilt, wenn \(\mathfrak{k}\) auf der Begrenzung von \(\mathfrak{K}\) liegt, nur daß alsdann eine oder mehrere Größen \(C^{(\tau)}\) gleich Null sind. Liegt \(\mathfrak{k}\) außerhalb \(\mathfrak{K}\), so überdecken diejenigen jener Pyramiden \(\mathfrak{k}\mathfrak{F}^{(\tau)}\), welche Werten \(C^{(\tau)} > 0\) entsprechen, das kleinste, \(\mathfrak{k}\) und \(\mathfrak{K}\) zugleich enthaltende Polyeder \((\mathfrak{k}, \mathfrak{K})\) (s. \Go{or-20-s16}{§ 16}), während sie untereinander nur in den Begrenzungen gemeinsame Punkte haben, und andererseits bilden diejenigen Pyramiden \(\mathfrak{k}\mathfrak{F}^{(\tau)}\), welche Werten \(C^{(\tau)} < 0\) entsprechen, (wenn wir die Punkte aus den Flächen \(\mathfrak{F}^{(\tau)}\) selbst fortlassen), genau die \emph{Kappe} von \(\mathfrak{k}\) an \(\mathfrak{K}\), wobei diese Pyramiden ebenfalls nur in den Begrenzungen zusammenstoßen. So oft endlich eine Größe \(C^{(\tau)} = 0\) ist, reduziert sich die betreffende Pyramide \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) auf eine Polygonfläche, erlangt also ein Volumen \(= 0\).

Wir können hiernach in jedem Falle für den Bereich des Polyeders \(\mathfrak{K}\) eine Relation
\[\EqKey{or-eq-1721-91}[\mathfrak{K}] = \sum \operatorname{sgn} C^{(\tau)} \cdot [\mathfrak{k}\mathfrak{F}^{(\tau)}] \quad (\tau = 1, 2, \ldots, \nu) \tag{91}\]
in folgendem Sinne behaupten: Bringen wir jeden Punkt des Raumes, der irgendwie in die Bereiche \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) zu liegen kommt, bei jedem Bereich \(\mathfrak{k}\mathfrak{F}^{(\tau)}\), dem er angehört, mit dem Gewicht \(\operatorname{sgn} C^{(\tau)}\) in Rechnung, so resultiert hieraus (von den Punkten in einer endlichen Anzahl von Polygonflächen abgesehen) für jeden Punkt in \(\mathfrak{K}\) ein Gesamtgewicht \(= 1\), für jeden Punkt außerhalb \(\mathfrak{K}\) ein Gesamtgewicht \(= 0\). Betrachten wir nun irgendeine Funktion \(\Phi\) der Koordinaten \(x\), \(y\), \(z\) und bezeichnen den Wert des Raumintegrals \NFolio{MK25}{188}\(\iiint \Phi dx dy dz\) über einen Raum \(\mathfrak{R}\), (wenn diesem Integrale eine Bedeutung zukommt), mit \(J(\mathfrak{R})\), so besteht alsdann zwischen den Werten \(J(\mathfrak{K})\) und \(J(\mathfrak{k}\mathfrak{F}^{(\tau)})\) für das Polyeder \(\mathfrak{K}\) und für die einzelnen Pyramiden \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) notwendig der folgende Zusammenhang:
\[\EqKey{or-eq-1721-92}J(\mathfrak{K}) = \sum \operatorname{sgn} C^{(\tau)} \cdot J(\mathfrak{k}\mathfrak{F}^{(\tau)}) \quad (\tau = 1, 2, \ldots, \nu). \tag{92}\]

Wir nehmen weiter in einer jeden Ebene \(\{\mathfrak{F}^{(\tau)}\}\) einen Punkt \(\mathfrak{f}^{(\tau)}\) beliebig an und fällen von ihm die Lote auf alle Geraden \(\{\mathfrak{L}^{(\tau\sigma)}\}\) der Kanten \(\mathfrak{L}^{(\tau\sigma)}\) von \(\mathfrak{F}^{(\tau)}\) (für \(\sigma = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \mu_{\tau}\)). Es sei \(B^{(\tau\sigma)}\) die Länge des Lotes von \(\mathfrak{f}^{(\tau)}\) auf \(\{\mathfrak{L}^{(\tau\sigma)}\}\) und zwar noch mit negativem Vorzeichen versehen, wenn diese Gerade den Punkt \(\mathfrak{f}^{(\tau)}\) und das Inwendige von \(\mathfrak{F}^{(\tau)}\) auf verschiedenen Seiten von sich liegen hat. Alsdann setzt sich das Polygon \(\mathfrak{F}^{(\tau)}\) aus den einzelnen Dreiecken \(\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}\) mit \(\mathfrak{f}^{(\tau)}\) als Spitze und den Kanten \(\mathfrak{L}^{(\tau\sigma)}\) als Grundlinien dergestalt additiv und subtraktiv zusammen, daß wir für die Bereiche dieser ebenen Flächen die Relation
\[\EqKey{or-eq-1722-93}[\mathfrak{F}^{(\tau)}] = \sum \operatorname{sgn} B^{(\tau\sigma)} \cdot [\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}] \quad (\sigma = 1, 2, \ldots, \mu_{\tau}) \tag{93}\]
in einem ganz entsprechenden Sinne hinschreiben können, wie vorhin die Formel \Go{or-eq-1721-91}{(91)} aufgestellt wurde. Dieser Zusammensetzung des Polygons \(\mathfrak{F}^{(\tau)}\) entspricht dann ein gewisser Aufbau der Pyramide \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) aus den einzelnen Tetraedern \(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}\) mit \(\mathfrak{k}\) als Spitze und den Dreiecken \(\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}\) als Grundflächen, und können wir dadurch die Formel \Go{or-eq-1721-92}{(92)} weiter zu der Gleichung
\[J(\mathfrak{K}) = \sum \operatorname{sgn}(B^{(\tau\sigma)}C^{(\tau)}) \cdot J(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}) \quad \left(\begin{aligned} \tau &= 1, 2, \ldots, \nu \\ \sigma &= 1, 2, \ldots, \mu_{\tau} \end{aligned}\right) \tag{94}\]
entwickeln.

Endlich nehmen wir noch in jeder Geraden \(\{\mathfrak{L}^{(\tau\sigma)}\}\) einen Punkt \(\mathfrak{l}^{(\tau\sigma)}\) beliebig an; dabei treffen wir die Bestimmung, daß bei je zwei Indexsystemen \(\tau\sigma\) und \(\tau''\sigma''\), wofür gemäß \Go{or-20-s19}{§ 19} sich \(\mathfrak{L}^{(\tau''\sigma'')} = \mathfrak{L}^{(\tau\sigma)}\) erweist, stets auch \(\mathfrak{l}^{(\tau''\sigma'')}\) mit \(\mathfrak{l}^{(\tau\sigma)}\) identisch gewählt werde. Es sei sodann \(A^{(\tau\sigma\varrho)}\) die Länge der Entfernung von \(\mathfrak{l}^{(\tau\sigma)}\) nach der Ecke \(\mathfrak{p}^{(\tau\sigma\varrho)}\) von \(\mathfrak{L}^{(\tau\sigma)}\) (für \(\varrho = 1, 2\)) und zwar noch mit negativem Vorzeichen versehen, wenn \(\mathfrak{l}^{(\tau\sigma)}\) auf entgegengesetzter Seite der Ecke \(\mathfrak{p}^{(\tau\sigma\varrho)}\) liegt als der zweite Endpunkt der Strecke \(\mathfrak{L}^{(\tau\sigma)}\). Die Strecke \(\mathfrak{L}^{(\tau\sigma)}\) setzt sich aus den zwei Stücken \(\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) \((\varrho = 1, 2)\) dergestalt zusammen, daß wir für diese in der Geraden \(\{\mathfrak{L}^{\tau\sigma}\Sic{98}\}\) gelegenen Bereiche die Relation
\[\EqKey{or-eq-1723-95}[\mathfrak{L}^{(\tau\sigma)}] = \sum \operatorname{sgn} A^{(\tau\sigma\varrho)} \cdot [\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}] \quad (\varrho = 1, 2) \tag{95}\]
in einem entsprechenden Sinne haben, wie die Formel \Go{or-eq-1722-93}{(93)} einen Zusammenhang zwischen ebenen Bereichen darstellte. Aus dieser Zerlegung \Go{or-eq-1723-95}{(95)} folgt eine entsprechende Zerlegung des Dreiecks \(\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}\) in zwei Dreiecke \(\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\), und resultiert daraus weiter ein Aufbau von \(\mathfrak{F}^{(\tau)}\) aus den Dreiecken \(\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\):
\NFolio{MK25}{189}\[\EqKey{or-eq-1723-96}[\mathfrak{F}^{(\tau)}] = \sum \operatorname{sgn}(A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}) \cdot [\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}] \quad \left(\begin{gathered} \sigma = 1, 2, \ldots, \mu_{\tau} \\ \varrho = 1, 2 \end{gathered}\right), \tag{96}\]
und schließlich folgt ein Aufbau des Polyeders \(\mathfrak{K}\) aus den Tetraedern \(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\):
\[[\mathfrak{K}] = \sum \operatorname{sgn}(A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}C^{(\tau)}) \cdot [\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}] \quad \left(\begin{gathered} \tau = 1, 2, \ldots, \nu \\ \sigma = 1, 2, \ldots, \mu_{\tau} \\ \varrho = 1, 2 \end{gathered}\right). \tag{97}\]
Diese letzte Zerlegung von \(\mathfrak{K}\) liefert uns endlich für das Integral \(J(\mathfrak{K})\) die Beziehung
\[\EqKey{or-eq-1723-98}J(\mathfrak{K}) = \sum \operatorname{sgn}(A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}C^{(\tau)}) \cdot J(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}). \tag{98}\]

Wir wollen das Volumen von \(\mathfrak{K}\) mit \(V\), den Flächeninhalt von \(\mathfrak{F}^{(\tau)}\) mit \(F^{(\tau)}\), die Länge von \(\mathfrak{L}^{(\tau\sigma)}\) mit \(L^{(\tau\sigma)}\) bezeichnen. Die Länge der Strecke \(\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) ist der Betrag von \(A^{(\tau\sigma\varrho)}\), der Flächeninhalt des Dreiecks \(\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) das Produkt dieser Länge in den Betrag von \(\frac{1}{2}B^{(\tau\sigma)}\), das Volumen des Tetraeders \(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) das Produkt dieses Flächeninhalts in den Betrag von \(\frac{1}{3}C^{(\tau)}\). Danach entsteht aus \Go{or-eq-1723-98}{(98)}, wenn wir \(\Phi = 1\) nehmen, insbesondere
\[\EqKey{or-eq-1724-99}V = \frac{1}{6}\sum_{\tau, \sigma, \varrho} A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}C^{(\tau)} \quad \left(\begin{gathered} \tau = 1, 2, \ldots, \nu \\ \sigma = 1, 2, \ldots, \mu_{\tau} \\ \varrho = 1, 2 \end{gathered}\right), \tag{99}\]
während wir aus \Go{or-eq-1723-96}{(96)} und \Go{or-eq-1723-95}{(95)} analog erhalten:
\[\EqKey{or-eq-1724-100}F^{(\tau)} = \frac{1}{2}\sum_{\sigma, \varrho} A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}, \quad L^{(\tau\sigma)} = A^{(\tau\sigma 1)} + A^{(\tau\sigma 2)}. \tag{100}\]

Wir nehmen zweitens \(\Phi = x\) an und wir wollen das Integral \(\iiint x dx dy dz\) über das Polyeder \(\mathfrak{K}\) durch \(\mathfrak{X}\) bezeichnen. Nennen wir die \(x\)-Koordinate für \(\mathfrak{k}\), \(\mathfrak{f}^{(\tau)}\), \(\mathfrak{l}^{(\tau\sigma)}\), \(\mathfrak{p}^{(\tau\sigma\varrho)}\) bzw. \(a\), \(a^{(\tau)}\), \(a^{(\tau\sigma)}\), \(a^{(\tau\sigma\varrho)}\), so ist der Wert des entsprechenden Raumintegrals über den Bereich des Tetraeders \(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) gleich dem Produkt aus dem Volumen dieses Tetraeders in
\[\frac{1}{4}(a + a^{(\tau)} + a^{(\tau\sigma)} + a^{(\tau\sigma\varrho)}),\]
und geht daher aus \Go{or-eq-1723-98}{(98)} für \(\Phi = x\) die Relation
\[\EqKey{or-eq-1725-101}\mathfrak{X} = \frac{1}{24}\sum_{\tau, \sigma, \varrho} (a + a^{(\tau)} + a^{(\tau\sigma)} + a^{(\tau\sigma\varrho)})A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}C^{(\tau)} \tag{101}\]
hervor.

Über die Hilfspunkte \(\mathfrak{k}\), \(\mathfrak{f}^{(\tau)}\), \(\mathfrak{l}^{(\tau\sigma)}\) treffen wir nun die folgende Verfügung. Wir nehmen zunächst für jeden Index \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) und alle in Betracht kommenden \(\tau\), \(\sigma\) einen Punkt \(\mathfrak{k}_i\) beliebig an, weiter einen Punkt \(\mathfrak{f}_i^{(\tau)}\) beliebig in der Stützebene \(\{\mathfrak{F}_i^{(\tau)}\}\) an \(\mathfrak{K}_i\), einen Punkt \(\mathfrak{l}_i^{(\tau\sigma)}\) beliebig in der Stützgeraden \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\) an \(\mathfrak{F}_i^{(\tau)}\); für je zwei gemäß \Go{or-20-s19}{§ 19} zugeordnete Systeme \NFolio{MK25}{190}\(\tau\), \(\sigma\) und \(\tau''\), \(\sigma''\), wobei \(\{\mathfrak{L}_i^{(\tau''\sigma'')}\} = \{\mathfrak{L}_i^{(\tau\sigma)}\}\) ist, wählen wir aber stets \(\mathfrak{l}_i^{(\tau''\sigma'')} = \mathfrak{l}_i^{(\tau\sigma)}\). Hernach führen wir für jeden beliebigen Bezirk \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) der Schar die Punkte \(\mathfrak{k}\), \(\mathfrak{f}^{(\tau)}\), \(\mathfrak{l}^{(\tau\sigma)}\) durch die Formeln
\[\EqKey{or-eq-1726-102}\mathfrak{k} = \sum s_i\mathfrak{k}_i, \quad \mathfrak{f}^{(\tau)} = \sum s_i\mathfrak{f}_i^{(\tau)}, \quad \mathfrak{l}^{(\tau\sigma)} = \sum s_i\mathfrak{l}_i^{(\tau\sigma)} \quad (i = 1, 2, \ldots, m) \tag{102}\]
ein. Nach \Go{or-20-s18}{§ 18} wird dann in der Tat, wie wir es fordern, jedesmal \(\mathfrak{f}^{(\tau)}\) in der Stützebene \(\{\mathfrak{F}^{(\tau)}\}\) an \(\mathfrak{K}\) und \(\mathfrak{l}^{(\tau\sigma)}\) in der Stützgeraden \(\{\mathfrak{L}^{(\tau\sigma)}\}\) an \(\mathfrak{F}^{(\tau)}\) liegen. Wir merken noch an, daß für die Ecken \(\mathfrak{p}^{(\tau\sigma\varrho)}\) von \(\mathfrak{K}\) die Formeln gelten:
\[\EqKey{or-eq-1726-103}\mathfrak{p}^{(\tau\sigma\varrho)} = \sum s_i\mathfrak{p}_i^{(\tau\sigma\varrho)} \quad (i = 1, 2, \ldots, m). \tag{103}\]

Führen wir die Substitution \(S^{(\tau\sigma\varrho)}\) gemäß \Go{or-eq-1709-89}{(89)} ein, so bedeutet \(C^{(\tau)}\) die Differenz der Werte von \(\zeta^{(\tau)}\) für \(\mathfrak{f}^{(\tau)}\) und \(\mathfrak{k}\), sodann \(B^{(\tau\sigma)}\) die Differenz der Werte von \(\eta^{(\tau\sigma)}\) für \(\mathfrak{l}^{(\tau\sigma)}\) und \(\mathfrak{f}^{(\tau)}\), endlich \(A^{(\tau\sigma\varrho)}\) die Differenz der Werte von \(\xi^{(\tau\sigma\varrho)}\) für \(\mathfrak{p}^{(\tau\sigma\varrho)}\) und \(\mathfrak{l}^{(\tau\sigma)}\). Bezeichnen wir für \(\mathfrak{K}_i\) die Differenz der \(\zeta^{(\tau)}\)-Werte von \(\mathfrak{f}_i^{(\tau)}\) und \(\mathfrak{k}_i\) mit \(C_i^{(\tau)}\), der \(\eta^{(\tau\sigma)}\)-Werte von \(\mathfrak{l}_i^{(\tau\sigma)}\) und \(\mathfrak{f}_i^{(\tau)}\) mit \(B_i^{(\tau\sigma)}\), der \(\xi^{(\tau\sigma\varrho)}\)-Werte von \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\) und \(\mathfrak{l}_i^{(\tau\sigma)}\) mit \(A_i^{(\tau\sigma\varrho)}\), so gelten zufolge \Go{or-eq-1726-102}{(102)} und \Go{or-eq-1726-103}{(103)} die Beziehungen:
\[\EqKey{or-eq-1727-104}C^{(\tau)} = \sum s_iC_i^{(\tau)}, \quad B^{(\tau\sigma)} = \sum s_iB_i^{(\tau\sigma)}, \quad A^{(\tau\sigma\varrho)} = \sum s_iA_i^{(\tau\sigma\varrho)}. \tag{104}\]
Auf Grund dieser Gleichungen erhalten wir aus \Go{or-eq-1724-100}{(100)}:
\[\EqKey{or-eq-1727-105}L^{(\tau\sigma)} = \sum L_g^{(\tau\sigma)}s_g, \quad F^{(\tau)} = \sum F_{gh}^{(\tau)}s_gs_h \quad (g, h = 1, 2, \ldots, m), \tag{105}\]
wenn
\[L_g^{(\tau\sigma)} = A_g^{(\tau\sigma 1)} + A_g^{(\tau\sigma 2)}, \quad F_{gh}^{(\tau)} = \frac{1}{2}\sum_{\sigma, \varrho} A_g^{(\tau\sigma\varrho)}B_h^{(\tau\sigma)} \tag{106}\]
gesetzt wird. Aus \Go{or-eq-1724-99}{(99)} erhalten wir
\[\EqKey{or-eq-1727-107}V = \sum V_{ghj}s_gs_hs_j \quad (g, h, j = 1, 2, \ldots, m), \tag{107}\]
wenn wir
\[\EqKey{or-eq-1727-108}V_{ghj} = \frac{1}{6}\sum_{\tau, \sigma, \varrho} A_g^{(\tau\sigma\varrho)}B_h^{(\tau\sigma)}C_j^{(\tau)} \tag{108}\]
einführen. Das Volumen \(V\) des Polyeders \(\mathfrak{K}\) stellt sich danach als eine homogene Funktion dritten Grades der Parameter \(s_1\), \(s_2\), \(\ldots\), \(s_m\) dar.

Im speziellen können wir, wovon bisweilen Gebrauch zu machen sein wird, jeden Punkt \(\mathfrak{k}_i\) im Bezirke \(\mathfrak{K}_i\) selbst, jeden Punkt \(\mathfrak{f}_i^{(\tau)}\) im Bezirke \(\mathfrak{F}_i^{(\tau)}\) selbst, jeden Punkt \(\mathfrak{l}_i^{(\tau\sigma)}\) im Bezirke \(\mathfrak{L}_i^{(\tau\sigma)}\) selbst wählen. Bei Verwendung der Formeln \Go{or-eq-1726-102}{(102)} wird dann, wie aus den Relationen \Go{or-eq-1697-88}{(88)} in \Go{or-20-s18}{§ 18} zu ersehen ist, bei beliebigen Werten \(s_i \geqq 0\) stets \(\mathfrak{k}\) in \(\mathfrak{K}\) selbst, \(\mathfrak{f}^{(\tau)}\) in \(\mathfrak{F}^{(\tau)}\) selbst, \(\mathfrak{l}^{(\tau\sigma)}\) in \(\mathfrak{L}^{(\tau\sigma)}\) selbst zu liegen kommen und werden infolgedessen die Größen \(A^{(\tau\sigma\varrho)}\), \(B^{(\tau\sigma)}\), \(C^{(\tau)}\) stets sämtlich \(\geqq 0\) ausfallen.

Bezeichnen wir weiter die \(x\)-Koordinate von \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\), \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\) mit \(a_i\), \(a_i^{(\tau)}\), \(a_i^{(\tau\sigma)}\), \(a_i^{(\tau\sigma\varrho)}\), so folgen aus \Go{or-eq-1726-103}{(103)} und \Go{or-eq-1726-102}{(102)} die Gleichungen:
\[\EqKey{or-eq-1729-109}a = \sum s_ia_i, \quad a^{(\tau)} = \sum s_ia_i^{(\tau)}, \quad a^{(\tau\sigma)} = \sum s_ia_i^{(\tau\sigma)}, \quad a^{(\tau\sigma\varrho)} = \sum s_ia_i^{(\tau\sigma\varrho)}, \tag{109}\] \NFolio{MK25}{191}und ersehen wir aus \Go{or-eq-1725-101}{(101)}, daß das Integral \(\mathfrak{X}\) für \(\mathfrak{K}\) eine homogene Funktion vierten Grades in \(s_1\), \(s_2\), \(\ldots\), \(s_m\) wird.

Die hier zugrunde gelegte Zerlegung eines Bezirks \(\mathfrak{K}\) läßt sich offenbar auch auf die Randbezirke der Schar übertragen und bleiben dadurch alle hier entwickelten Formeln auch noch für solche Parameterwerte \(s_i\) gültig, die zum Teil oder sämtlich gleich Null sind.

Wir werden jetzt die hier aufgestellten Entwicklungen von Polyedern auf beliebige konvexe Körper auszudehnen suchen. Zu dem Ende müssen wir vor allem die Bildungen \(F_{gh}^{(\tau)}\) und \(V_{ghj}\) einer eingehenderen Untersuchung unterwerfen.

\Head{\SecKey{20-s21}\HeadMark{20-h1732}{§ 21. Das gemischte Volumen dreier Polyeder}§ 21. Das gemischte Volumen dreier Polyeder.}
Die \(m\) vorausgesetzten Grundbezirke \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) brauchen nicht verschieden zu sein; wir können in dieser Reihe auch einen und denselben Bezirk mehrfach aufnehmen, wodurch nur die Bedeutung der Parameter \(s_1\), \(s_2\), \(\ldots\), \(s_m\) etwas modifiziert wird, ohne daß die Schar \(\sum s_i\mathfrak{K}_i\) in ihrer Gesamtheit sich verändert. Es wird deshalb genügen, die Bildungen \(F_{12}^{(\tau)}\), \(V_{123}\) mit verschiedenen Indizes zu betrachten, wobei wir uns bei dem ersten Ausdrucke \(m \geqq 2\), bei dem zweiten \(m \geqq 3\) denken. Wir werden nun vor allem den Satz beweisen:

\emph{Der Wert des Ausdrucks \(F_{12}^{(\tau)}\) ändert sich nicht, wenn man darin die Indizes \(1\) und \(2\) vertauscht; der Ausdruck \(V_{123}\) behält bei jeder Permutation der Indizes \(1, 2, 3\) seinen Wert bei.}

Danach wird dann der Koeffizient von \(s_1s_2\) im Ausdrucke \Go{or-eq-1727-105}{(105)} von \(F^{(\tau)}\) genau \(= 2F_{12}^{(\tau)}\), der Koeffizient von \(s_1s_2s_3\) im Ausdrucke \Go{or-eq-1727-107}{(107)} von \(V\) genau \(= 6V_{123}\) und werden infolgedessen die Werte von \(F_{12}^{(\tau)}\) und \(V_{123}\) ganz unabhängig von der Wahl der Hilfspunkte \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) sein.

Um jenen Satz zu beweisen, bemerken wir zunächst die Möglichkeit, diese Hilfspunkte so einzurichten, daß die folgenden Umstände zutreffen:

I. Während über \(\mathfrak{k}_i\) irgendwie verfügt sei, soll \(\mathfrak{f}_i^{(\tau)}\) speziell den Fußpunkt des von \(\mathfrak{k}_i\) auf die Ebene \(\{\mathfrak{F}_i^{(\tau)}\}\) gefällten Lotes, ferner \(\mathfrak{l}_i^{(\tau\sigma)}\) den Fußpunkt des von \(\mathfrak{k}_i\) auf die Gerade \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\) gefällten Lotes (d. i. also zugleich den Fußpunkt des von \(\mathfrak{f}_i^{(\tau)}\) auf \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\) gefällten Lotes) vorstellen. Bei dieser Festsetzung werden \(A_i^{(\tau\sigma\varrho)}\), \(B_i^{(\tau\sigma)}\), \(C_i^{(\tau)}\) einfach die Differenzen der Koordinaten \(\xi^{(\tau\sigma\varrho)}\), \(\eta^{(\tau\sigma)}\), \(\zeta^{(\tau)}\) für \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\) und \(\mathfrak{k}_i\), und kommen bei Anwendung der Formeln \Go{or-eq-1726-102}{(102)} allgemein \(\mathfrak{k}\) mit \(\mathfrak{f}^{(\tau)}\), \(\mathfrak{f}^{(\tau)}\) mit \(\mathfrak{l}^{(\tau\sigma)}\), \(\mathfrak{l}^{(\tau\sigma)}\) mit \(\mathfrak{p}^{(\tau\sigma\varrho)}\) in drei Gerade zu liegen, die beziehlich parallel der \(\zeta^{(\tau)}\), \(\eta^{(\tau\sigma)}\), \(\xi^{(\tau\sigma\varrho)}\)-Achse der Substitution \(S^{(\tau\sigma\varrho)}\) sind, so daß z. B. für die \(x\)-Koordinaten der betreffenden \NFolio{MK25}{192}Punkte die Gleichungen
\[\EqKey{or-eq-1737-110}a^{(\tau)} - a = \alpha^{(\tau)}C^{(\tau)}, \quad a^{(\tau\sigma)} - a^{(\tau)} = \alpha^{(\tau\sigma)}B^{(\tau\sigma)}, \quad a^{(\tau\sigma\varrho)} - a^{(\tau\sigma)} = \alpha^{(\tau\sigma\varrho)}A^{(\tau\sigma\varrho)} \tag{110}\]
gelten werden.

II. Ferner sollen \(\mathfrak{k}_1\), \(\mathfrak{k}_2\), \(\ldots\), \(\mathfrak{k}_m\) sämtlich in einen und denselben Punkt \(\mathfrak{k}_0\) des Raumes fallen, dessen Koordinaten \(a_0\), \(b_0\), \(c_0\) seien. Für den Punkt \(\mathfrak{k}\) in bezug auf einen beliebigen Bezirk \(\mathfrak{K}\) gilt dann \(\mathfrak{k} = (s_1 + s_2 + \cdots + s_m)\mathfrak{k}_0\).

Bei diesen beschränkenden Festsetzungen I. und II. würden schließlich allein die Koordinaten des Punktes \(\mathfrak{k}_0\) willkürlich bleiben. Durch geeignete Verfügung über \(\mathfrak{k}_0\) aber würden wir noch imstande sein, einem einzelnen Punkte \(\mathfrak{l}_1^{(\tau\sigma)}\) eine beliebige Lage auf \(\{\mathfrak{L}_1^{(\tau\sigma)}\}\) oder einem einzelnen Punkte \(\mathfrak{f}_2^{(\tau)}\) eine beliebige Lage auf \(\{\mathfrak{F}_2^{(\tau)}\}\) zu verschaffen oder \(\mathfrak{k}\) beliebig anzunehmen.

Wir denken uns nun zunächst die Hilfspunkte \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) noch in der ganzen Allgemeinheit wie in \Go{or-20-s20}{§ 20}. Die Größe
\[L_1^{(\tau\sigma)} = A_1^{(\tau\sigma 1)} + A_1^{(\tau\sigma 2)} \tag{111}\]
bedeutet die Länge der Kante \(\mathfrak{L}_1^{(\tau\sigma)}\), ist also völlig unabhängig von der Lage von \(\mathfrak{l}_1^{(\tau\sigma)}\), eine Tatsache, die auf den Gleichungen
\[\alpha^{(\tau\sigma 1)} + \alpha^{(\tau\sigma 2)} = 0, \quad \beta^{(\tau\sigma 1)} + \beta^{(\tau\sigma 2)} = 0, \quad \gamma^{(\tau\sigma 1)} + \gamma^{(\tau\sigma 2)} = 0 \tag{112}\]
beruht. Wir können alsdann
\[\EqKey{or-eq-1740-113}F_{12}^{(\tau)} = \frac{1}{2}\sum_{\sigma, \varrho} A_1^{(\tau\sigma\varrho)}B_2^{(\tau\sigma)} = \frac{1}{2}\sum_{\sigma} L_1^{(\tau\sigma)}B_2^{(\tau\sigma)} \quad \left(\begin{gathered} \sigma = 1, 2, \ldots, \mu_{\tau} \\ \varrho = 1, 2 \end{gathered}\right) \tag{113}\]
schreiben; dadurch erweist sich der Ausdruck \(F_{12}^{(\tau)}\) als völlig unabhängig von der Wahl der Punkte \(\mathfrak{l}_1^{(\tau\sigma)}\) und könnte daher nur noch mit der Lage von \(\mathfrak{f}_2^{(\tau)}\) variieren.

Nun können wir bei beliebiger Wahl von \(\mathfrak{f}_2^{(\tau)}\) in der Ebene \(\{\mathfrak{F}_2^{(\tau)}\}\) die Punkte \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) doch den sämtlichen Forderungen I. und II. gemäß einrichten. Alsdann sind zufolge I. die Werte \(\xi^{(\tau\sigma\varrho)}\), \(\eta^{(\tau\sigma)}\) für \(\mathfrak{p}_1^{(\tau\sigma\varrho)} - \mathfrak{k}_1\) gleich \(A_1^{(\tau\sigma\varrho)}\), \(B_1^{(\tau\sigma)}\), für \(\mathfrak{p}_2^{(\tau\sigma\varrho)} - \mathfrak{k}_2\) gleich \(A_2^{(\tau\sigma\varrho)}\), \(B_2^{(\tau\sigma)}\) und zufolge II. soll \(\mathfrak{k}_1 = \mathfrak{k}_2 = \mathfrak{k}_0\) sein. Danach ergeben die senkrechten Projektionen der drei Punkte \(\mathfrak{k}_0\mathfrak{p}_1^{(\tau\sigma\varrho)}\mathfrak{p}_2^{(\tau\sigma\varrho)}\) auf die Ebene \(\zeta^{(\tau)} = 0\) in dieser ein Dreieck, bei welchem der Flächeninhalt gleich dem Betrage von
\[\EqKey{or-eq-1741-114}\frac{1}{2}(A_1^{(\tau\sigma\varrho)}B_2^{(\tau\sigma)} - A_2^{(\tau\sigma\varrho)}B_1^{(\tau\sigma)}) \tag{114}\]
sein wird, während das Vorzeichen dieser Determinante nur dann das negative sein wird, wenn die hier angewiesene Folge der Ecken für dieses Dreieck einen entgegengesetzten Umlaufssinn bedeutet, als er sich bei einem Dreiecke in derselben Ebene \(\zeta^{(\tau)} = 0\) einfindet, dessen drei Ecken nacheinander im Nullpunkte, auf der positiven \(\xi^{(\tau\sigma\varrho)}\)-, auf der positiven \(\eta^{(\tau\sigma)}\)-Achse angenommen werden.

\NFolio{MK25}{193}Jetzt gehört zu jedem Indexsysteme \(\tau\), \(\sigma\), \(\varrho\) nach den Ausführungen in \Go{or-20-s19}{§ 19} ein bestimmtes zweites System \(\tau\), \(\sigma'\), \(\varrho'\) \((\sigma'\neq\sigma)\), wobei stets \(\mathfrak{p}_1^{(\tau\sigma\varrho)}=\mathfrak{p}_1^{(\tau\sigma'\varrho')}\), \(\mathfrak{p}_2^{(\tau\sigma\varrho)}=\mathfrak{p}_2^{(\tau\sigma'\varrho')}\) ist, während für die beiden orthogonalen Substitutionen \(S^{(\tau\sigma\varrho)}\) und \(S^{(\tau\sigma'\varrho')}\) in ihrer gemeinsamen Koordinatenebene \(\zeta^{(\tau)}=0\) das System der \(\xi^{(\tau\sigma\varrho)}\)- und \(\eta^{(\tau\sigma)}\)-Achse einerseits und das System der \(\xi^{(\tau\sigma'\varrho')}\)- und \(\eta^{(\tau\sigma')}\)-Achse entgegengesetzt orientiert erscheinen. Zufolge dieser Umstände muß der Ausdruck \Go{or-eq-1741-114}{(114)} nach seiner eben dargelegten Bedeutung bei Vertauschung von \(\tau\), \(\sigma\), \(\varrho\) mit \(\tau\), \(\sigma'\), \(\varrho'\) einfach in den entgegengesetzten Wert übergehen, wir haben also stets
\[\EqKey{or-eq-1742-115}A_1^{(\tau\sigma\varrho)}B_2^{(\tau\sigma)}+A_1^{(\tau\sigma'\varrho')}B_2^{(\tau\sigma')}=A_2^{(\tau\sigma\varrho)}B_1^{(\tau\sigma)}+A_2^{(\tau\sigma'\varrho')}B_1^{(\tau\sigma')}. \tag{115}\]
Ordnen wir nun in dem Ausdrucke von \(\mathfrak{F}_{12}^{(\tau)}\Sic{99}\) die Glieder paarweise, indem wir mit jedem Gliede zu einem Indexsysteme \(\tau\), \(\sigma\), \(\varrho\) das Glied zu dem korrespondierenden Indexsysteme \(\tau\), \(\sigma'\), \(\varrho'\) verbinden, so zeigt sich, daß
\[\EqKey{or-eq-1742-116}F_{12}^{(\tau)}=\frac{1}{2}\sum_{\sigma,\varrho}A_2^{(\tau\sigma\varrho)}B_1^{(\tau\sigma)}=F_{21}^{(\tau)}=\frac{1}{2}\sum_{\sigma}L_2^{(\tau\sigma)}B_1^{(\tau\sigma)} \tag{116}\]
ist.

Denken wir uns jetzt den Bezirk \(\mathfrak{K}_2\) einer Translation parallel der Ebene \(\{\mathfrak{F}_2^{(\tau)}\}\) unterworfen, wodurch \(\mathfrak{F}_2^{(\tau)}\) dieselbe Translation in dieser Ebene erfährt, und halten wir dabei den Punkt \(\mathfrak{k}_1=\mathfrak{k}_2\) und die Beschränkungen I. und II. fest; alsdann bleiben alle Längen \(L_2^{(\tau\sigma)}\) und die Werte \(B_1^{(\tau\sigma)}\), \(A_1^{(\tau\sigma\varrho)}\) ungeändert; es ändert sich also auch nicht \(F_{21}^{(\tau)}\). Zugleich bleibt aber auch die Relation \Go{or-eq-1742-116}{(116)} und somit auch der Wert des Ausdrucks \(F_{12}^{(\tau)}\) bestehen. Eine Translation von \(\mathfrak{F}_2^{(\tau)}\) in der Ebene \(\{\mathfrak{F}_2^{(\tau)}\}\) bei festem \(\mathfrak{f}_2^{(\tau)}\) kommt nun für die Bildung des Ausdrucks \Go{or-eq-1740-113}{(113)} von \(F_{12}^{(\tau)}\) auf das Gleiche hinaus wie die entgegengesetzte Translation des Punktes \(\mathfrak{f}_2^{(\tau)}\) bei festgehaltenem Bereiche \(\mathfrak{F}_2^{(\tau)}\). Danach ist endlich der Wert \(F_{12}^{(\tau)}\) auch von der Lage von \(\mathfrak{f}_2^{(\tau)}\) unabhängig. Zugleich ersehen wir, daß allgemein \(F_{12}^{(\tau)}=F_{21}^{(\tau)}\) gilt und daß \(F_{12}^{(\tau)}\) bei einer beliebigen Translation von \(\mathfrak{F}_1^{(\tau)}\) oder von \(\mathfrak{F}_2^{(\tau)}\) stets seinen Wert beibehält.

Die Größe \(B_2^{(\tau\sigma)}\) ist die Differenz der \(\eta^{(\tau\sigma)}\)-Werte für \(\mathfrak{p}_2^{(\tau\sigma\varrho)}\) und für \(\mathfrak{k}_2\), der zweite dieser Werte ist \(=a_2\alpha^{(\tau\sigma)}+b_2\beta^{(\tau\sigma)}+c_2\gamma^{(\tau\sigma)}\). Da nun der Wert \(F_{12}^{(\tau)}\) nicht von der Lage von \(\mathfrak{k}_2\) abhängt, so entnehmen wir aus \Go{or-eq-1740-113}{(113)} die drei Gleichungen:
\[\sum_{\sigma}\alpha^{(\tau\sigma)}L_1^{(\tau\sigma)}=0,\quad \sum_{\sigma}\beta^{(\tau\sigma)}L_1^{(\tau\sigma)}=0,\quad \sum_{\sigma}\gamma^{(\tau\sigma)}L_1^{(\tau\sigma)}=0\,(\sigma=1,2,\ldots,\mu_{\tau}). \tag{117}\]

Nehmen wir jetzt speziell für \(\mathfrak{f}_2^{(\tau)}\), wenn \(\mathfrak{F}_2^{(\tau)}\) ein Polygon ist, einen inneren Punkt dieses Polygons in seiner Ebene, wenn \(\mathfrak{F}_2^{(\tau)}\) eine Strecke ist, einen von den Endpunkten verschiedenen Punkt dieser Strecke, wenn \(\mathfrak{F}_2^{(\tau)}\) ein Punkt ist, eben diesen Punkt, so sind im ersten Falle alle Größen \(B_2^{(\tau\sigma)}>0\), im zweiten alle \(>0\) mit Ausnahme der beiden, die den zwei \NFolio{MK25}{194}Normalen der Strecke in der Ebene \(\{\mathfrak{F}_2^{(\tau)}\}\) entsprechen und die \(=0\) sind, im dritten Falle alle \(B_2^{(\tau\sigma)}=0\). Wir entnehmen dann aus dem zweiten Ausdrucke in \Go{or-eq-1740-113}{(113)}, daß \(F_{12}^{(\tau)}\) stets \(\geqq 0\) ausfällt und nur dann \(=0\) ist, wenn von den Bereichen \(\mathfrak{F}_1^{(\tau)}\) und \(\mathfrak{F}_2^{(\tau)}\) wenigstens einer ein Punkt ist oder diese beiden in zwei parallelen Geraden liegen. Wenn nicht dieser zweite Ausnahmefall statthat, ist überdies durch \(\mathfrak{F}_1^{(\tau)}\) und \(\mathfrak{F}_2^{(\tau)}\) die Ebene \(\zeta^{(\tau)}=0\) völlig bestimmt, und da in \Go{or-eq-1740-113}{(113)} gewiß nur solchen Indizes \(\sigma\) ein von Null verschiedener Term entspricht, wobei \(L_1^{(\tau\sigma)}>0\) ist, die also wirklichen Kanten von \(\mathfrak{F}_1^{(\tau)}\) entsprechen, so erkennen wir, daß der Wert von \(F_{12}^{(\tau)}\) jedenfalls ganz allein von den zwei Bereichen \(\mathfrak{F}_1^{(\tau)}\), \(\mathfrak{F}_2^{(\tau)}\) und in keiner Weise von den sonst in Betracht kommenden Bereichen \(\mathfrak{F}_3^{(\tau)}\), \(\ldots\), \(\mathfrak{F}_m^{(\tau)}\) abhängt. Der Ausdruck \(F_{11}^{(\tau)}\), in den \(F_{12}^{(\tau)}\) übergeht, wenn \(\mathfrak{F}_2^{(\tau)}\) mit \(\mathfrak{F}_1^{(\tau)}\) identisch wird, bedeutet den Flächeninhalt von \(\mathfrak{F}_1^{(\tau)}\). Wir wollen den Wert von \(F_{12}^{(\tau)}\) als den \emph{gemischten Flächeninhalt} von \(\mathfrak{F}_1^{(\tau)}\) und \(\mathfrak{F}_2^{(\tau)}\) bezeichnen.

Nun gilt
\[\EqKey{or-eq-1746-118}V_{123}=\frac{1}{6}\sum_{\tau,\sigma,\varrho}A_1^{(\tau\sigma\varrho)}B_2^{(\tau\sigma)}C_3^{(\tau)}=\frac{1}{3}\sum_{\tau}F_{12}^{(\tau)}C_3^{(\tau)}, \tag{118}\]
und entsprechend können wir \(V_{213}\) darstellen; wegen \Go{or-eq-1742-116}{(116)} haben wir daher \(V_{123}=V_{213}\).

Wir betrachten ferner die Transposition von 2 mit 3 im Ausdrucke \(V_{123}\). Nach der Gleichung \Go{or-eq-1746-118}{(118)} und den letzten Resultaten in betreff der Größen \(F_{12}^{(\tau)}\) könnte \(V_{123}\) jetzt nur noch von der Lage des Punktes \(\mathfrak{k}_3\) abhängen. Wir können bei beliebiger Verfügung über \(\mathfrak{k}_3\) doch die beschränkenden Annahmen I. und II. einführen. Alsdann sind die Koordinaten \(\eta^{(\tau\sigma)}\), \(\zeta^{(\tau)}\) für \(\mathfrak{p}_2^{(\tau\sigma\varrho)}-\mathfrak{k}_2\) gleich \(B_2^{(\tau\sigma)}\), \(C_2^{(\tau)}\), für \(\mathfrak{p}_3^{(\tau\sigma\varrho)}-\mathfrak{k}_3\) gleich \(B_3^{(\tau\sigma)}\), \(C_3^{(\tau)}\). Zugleich soll \(\mathfrak{k}_2=\mathfrak{k}_3=\mathfrak{k}_0\) sein, und besitzt daher das Dreieck, das durch senkrechte Projektion von \(\mathfrak{k}_0\mathfrak{p}_2^{(\tau\sigma\varrho)}\mathfrak{p}_3^{(\tau\sigma\varrho)}\) auf die Ebene \(\xi^{(\tau\sigma\varrho)}=0\) entsteht, einen Flächeninhalt gleich dem Betrage von
\[\EqKey{or-eq-1747-119}\frac{1}{2}(B_2^{(\tau\sigma)}C_3^{(\tau)}-B_3^{(\tau\sigma)}C_2^{(\tau)}), \tag{119}\]
während das Vorzeichen dieser Determinante dann das negative ist, wenn die hier angewiesene Folge der Ecken für dieses Dreieck einen entgegengesetzten Umlaufssinn bedeutet, als er sich für ein Dreieck in derselben Ebene \(\xi^{(\tau\sigma\varrho)}=0\) herausstellt, bei dem die Ecken nacheinander im Nullpunkte, auf der positiven \(\eta^{(\tau\sigma)}\)-, auf der positiven \(\zeta^{(\tau)}\)-Achse angenommen sind.

Zu jedem Indexsysteme \(\tau\), \(\sigma\), \(\varrho\) gehört nun nach \Go{or-20-s19}{§ 19} ein bestimmtes zweites Indexsystem \(\tau''\), \(\sigma''\), \(\varrho''\) \((\tau''\neq\tau)\), wobei immer \(\mathfrak{p}_2^{(\tau\sigma\varrho)}=\mathfrak{p}_2^{(\tau''\sigma''\varrho'')}\), \(\mathfrak{p}_3^{(\tau\sigma\varrho)}=\mathfrak{p}_3^{(\tau''\sigma''\varrho'')}\) und ferner \(\xi^{(\tau\sigma\varrho)}=\xi^{(\tau''\sigma''\varrho'')}\) gilt. Die beiden Substitutionen \(S^{(\tau\sigma\varrho)}\) und \(S^{(\tau''\sigma''\varrho'')}\) haben dabei also die \(\xi\)-Achse gemein, dagegen sind in ihrer gemeinsamen Ebene \(\xi^{(\tau\sigma\varrho)}=\xi^{(\tau''\sigma''\varrho'')}=0\) das System der \(\eta^{(\tau\sigma)}\)- und \NFolio{MK25}{195}\(\zeta^{(\tau)}\)-Achse einerseits und das System der \(\eta^{(\tau''\sigma'')}\)- und \(\zeta^{(\tau'')}\)-Achse andererseits entgegengesetzt orientiert. Nach der eben angegebenen Bedeutung des Ausdrucks \Go{or-eq-1747-119}{(119)} entnehmen wir hieraus, daß dieser Ausdruck bei Ersetzung von \(\tau\), \(\sigma\), \(\varrho\) durch \(\tau''\), \(\sigma''\), \(\varrho''\) in den entgegengesetzten Wert übergeht, wir haben also stets
\[\EqKey{or-eq-1748-120}B_2^{(\tau\sigma)}C_3^{(\tau)}+B_2^{(\tau''\sigma'')}C_3^{(\tau'')}=B_3^{(\tau\sigma)}C_2^{(\tau)}+B_3^{(\tau''\sigma'')}C_2^{(\tau'')}, \tag{120}\]
und zudem gilt
\[\EqKey{or-eq-1748-121}A_1^{(\tau\sigma\varrho)}=A_1^{(\tau''\sigma''\varrho'')}. \tag{121}\]
Ordnen wir jetzt die Glieder in \(V_{123}\) paarweise, indem wir mit jedem Gliede zu einem Indexsysteme \(\tau\), \(\sigma\), \(\varrho\) das Glied zu dem zugehörigen Systeme \(\tau''\), \(\sigma''\), \(\varrho''\) verbinden, so zeigt sich durch \Go{or-eq-1748-120}{(120)} und \Go{or-eq-1748-121}{(121)} unmittelbar, daß \(V_{123}=V_{132}\) wird.

Unterwerfen wir nunmehr \(\mathfrak{K}_3\) einer beliebigen Translation, während wir \(\mathfrak{k}_3\) und die Annahmen I. und II. festhalten, so bleiben alle Größen im Ausdrucke
\[V_{132}=\frac{1}{3}\sum F_{13}^{(\tau)}C_2^{(\tau)}\]
und auch die letzte Relation bestehen und kann daher auch \(V_{123}\) sich nicht ändern. Eine Translation von \(\mathfrak{K}_3\) bei festgehaltenem \(\mathfrak{k}_3\) ist aber für die Bildung des Ausdrucks \(V_{123}\) in \Go{or-eq-1746-118}{(118)} gleichbedeutend mit der entgegengesetzten Translation von \(\mathfrak{k}_3\) bei festem \(\mathfrak{K}_3\), also hängt der Wert von \(V_{123}\) auch nicht von der Lage von \(\mathfrak{k}_3\) ab. Zugleich ersehen wir, daß ganz allgemein \(V_{123}=V_{132}\) gilt. Bezeichnet \(H_3(u,v,w)\) die Stützebenenfunktion von \(\mathfrak{K}_3\), so haben wir offenbar
\[H_3(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})=a_3\alpha^{(\tau)}+b_3\beta^{(\tau)}+c_3\gamma^{(\tau)}+C_3^{(\tau)}\quad(\tau=1,2,\ldots,\nu). \tag{122}\]
Da nun der Ausdruck \Go{or-eq-1746-118}{(118)} gar nicht von den Koordinaten \(a_3\), \(b_3\), \(c_3\) abhängt, müssen danach stets die drei Beziehungen
\[\EqKey{or-eq-1749-123}\sum_{\tau}\alpha^{(\tau)}F_{12}^{(\tau)}=0,\quad \sum_{\tau}\beta^{(\tau)}F_{12}^{(\tau)}=0,\quad \sum_{\tau}\gamma^{(\tau)}F_{12}^{(\tau)}=0\quad(\tau=1,2,\ldots,\nu) \tag{123}\]
bestehen, und insbesondere erhalten wir
\[\EqKey{or-eq-1749-124}V_{123}=\frac{1}{3}\sum_{\tau}F_{12}^{(\tau)}H_3(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)}). \tag{124}\]

Die beiden Relationen \(V_{123}=V_{213}\) und \(V_{123}=V_{132}\) zusammen bedeuten nun bereits die Tatsache, daß \(V_{123}\) bei beliebigen Permutationen der Indizes seinen Wert nicht verändert. Zugleich erkennen wir, daß \(V_{123}\) auch bei beliebigen Translationen der einzelnen drei Bezirke \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) stets ungeändert bleibt.

Wir denken uns jetzt \(\mathfrak{k}_3\) speziell als einen \emph{inwendigen} Punkt von \(\mathfrak{K}_3\) angenommen, d. h. wenn \(\mathfrak{K}_3\) ein Polyeder ist, soll \(\mathfrak{k}_3\) ein innerer Punkt von \(\mathfrak{K}_3\) sein, wenn \(\mathfrak{K}_3\) ein Polygon oder eine Strecke ist, ein innerer \NFolio{MK25}{196}Punkt des Polygons in seiner Ebene bzw. der Strecke in ihrer Geraden, wenn \(\mathfrak{K}_3\) ein Punkt ist, mit diesem Punkte identisch sein. Alsdann fallen die Größen \(C_3^{(\tau)}\) sämtlich \(\geqq 0\) aus und, soweit es dieser ihnen gemeinsame Charakter zuläßt, auch \(>0\) aus. Wir erkennen dann aus \Go{or-eq-1746-118}{(118)}, daß \(V_{123}\) stets \(\geqq 0\) ausfällt und insbesondere unter folgenden Umständen stets \(=0\) ist: 1. wenn unter den Bezirken \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) wenigstens ein Punkt oder 2. darunter wenigstens zwei Bezirke in parallelen Geraden vorhanden sind oder 3. diese Bezirke in drei parallelen Ebenen liegen. Einen von Null verschiedenen Term \(F_{12}^{(\tau)}C_3^{(\tau)}\) haben wir in \Go{or-eq-1746-118}{(118)} nur, sowie für eine Richtung \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\) einerseits \(F_{12}^{(\tau)}\), andererseits \(C_3^{(\tau)}>0\) ist; alsdann sind \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) schon für sich jedenfalls Grundbezirke einer Polyederschar und kommt die Richtung bereits als Normale einer Seitenfläche dieser Schar vor. Danach hängt der Wert von \(V_{123}\) jedenfalls allein von \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) und in keiner Weise von den weiteren etwa betrachteten Bezirken \(\mathfrak{K}_4\), \(\ldots\), \(\mathfrak{K}_m\) ab. Die Größe \(V_{111}\), in die \(V_{123}\) übergeht, wenn wir \(\mathfrak{K}_2\) und \(\mathfrak{K}_3\) mit \(\mathfrak{K}_1\) identisch annehmen, bedeutet das Volumen von \(\mathfrak{K}_1\). Wir wollen \(V_{123}\) das \emph{gemischte Volumen} von \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) nennen und, wo es auf die deutlichere Bezeichnung der betreffenden Bezirke ankommt, auch \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) schreiben.

Nehmen wir für \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) beispielsweise drei nicht in einer Ebene gelegene Strecken \(\mathfrak{o}\mathfrak{p}_1\), \(\mathfrak{o}\mathfrak{p}_2\), \(\mathfrak{o}\mathfrak{p}_3\) mit \(\mathfrak{o}\) als Anfangspunkt, so können wir diese als drei Kanten für ein gewisses Parallelepipedum \(\mathfrak{P}\) mit einer Ecke in \(\mathfrak{o}\) auffassen. Alsdann bedeutet \(s_1\mathfrak{K}_1+s_2\mathfrak{K}_2+s_3\mathfrak{K}_3\) für positive \(s_1\), \(s_2\), \(s_3\) den Bereich desjenigen Parallelepipedum mit einer Ecke in \(\mathfrak{o}\), bei dem die drei von \(\mathfrak{o}\) auslaufenden Kanten in den Punkten \(s_1\mathfrak{p}_1\), \(s_2\mathfrak{p}_2\), \(s_3\mathfrak{p}_3\) enden. Das Volumen dieses letzteren Parallelepipedum ist das \(s_1s_2s_3\)-fache des Volumens von \(\mathfrak{P}\), danach ist unter diesen Umständen \(6V_{123}\) gleich dem Volumen von \(\mathfrak{P}\), mithin sicher \(V_{123}>0\).

Der Ausdruck \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) besitzt die folgende wichtige Eigenschaft:

Ist der konvexe Bezirk \(\mathfrak{K}_3\) ganz enthalten in einem anderen konvexen Bezirk \(\mathfrak{K}_3^{*}\) (ebenfalls mit einer endlichen Anzahl von extremen Punkten), so gilt stets
\[\EqKey{or-eq-1754-125}V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\leqq V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3^{*}). \tag{125}\]

Denn bedeuten \(H_3\) und \(H_3^{*}\) die Stützebenenfunktionen von \(\mathfrak{K}_3\) und \(\mathfrak{K}_3^{*}\), so gilt dann nach \Go{or-eq-1587-44}{(44)} allgemein \(H_3(u,\penalty300 v,\penalty300 w)\leqq H_3^{*}(u,\penalty300 v,\penalty300 w)\). Konstruieren wir nun eine Polyederschar, welche unter ihren Grundbezirken \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) und \(\mathfrak{K}_3^{*}\) enthält, so bestehen gemäß \Go{or-eq-1749-124}{(124)} für \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) und \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3^{*})\) gewisse Ausdrücke
\[\frac{1}{3}\sum_{\tau}F_{12}^{(\tau)}H_3(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)}),\quad \frac{1}{3}\sum_{\tau}F_{12}^{(\tau)}H_3^{*}(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)}),\] \NFolio{MK25}{197}und da hierin alle Faktoren \(F_{12}^{(\tau)}\geqq 0\) sind, geht in der Tat die Ungleichung \Go{or-eq-1754-125}{(125)} hervor.

Sind die drei konvexen Bezirke \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) derart beschaffen, daß darunter weder ein Punkt, noch zwei parallele Strecken vorhanden sind, noch diese drei Bezirke in drei parallelen Ebenen liegen, so können wir stets drei Strecken \(\mathfrak{L}_1\), \(\mathfrak{L}_2\), \(\mathfrak{L}_3\) bestimmen, die nicht sämtlich einer Ebene parallel sind und so daß \(\mathfrak{L}_1\) in \(\mathfrak{K}_1\), \(\mathfrak{L}_2\) in \(\mathfrak{K}_2\), \(\mathfrak{L}_3\) in \(\mathfrak{K}_3\) liegt. Nach einer vorhin gemachten Bemerkung ist alsdann \(V(\mathfrak{L}_1,\mathfrak{L}_2,\mathfrak{L}_3)>0\), während dem letzten Satze zufolge sicher \(V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3)\geqq V(\mathfrak{L}_1,\penalty300 \mathfrak{L}_2,\penalty300 \mathfrak{L}_3)\) wird. Also muß unter den angegebenen Umständen stets \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)>0\) ausfallen.

Aus \Go{or-eq-1749-124}{(124)} entnehmen wir ferner die Regeln:

Ist \(t\) ein positiver Parameter, so gilt
\[\EqKey{or-eq-1758-126}V(\mathfrak{K}_1,\mathfrak{K}_2,t\mathfrak{K}_3)=tV(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3). \tag{126}\]
Es besteht allgemein die Beziehung
\[\EqKey{or-eq-1758-127}V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3+\mathfrak{K}_4)=V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)+V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_4). \tag{127}\]

\Head{\SecKey{20-s22}\HeadMark{20-h1759}{§ 22. Volumen in einer Schar konvexer Körper}§ 22. Volumen in einer Schar konvexer Körper.}
Es seien jetzt \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) \(m\) beliebige konvexe Bezirke, von denen ein jeder eine endliche oder unendliche Anzahl von extremen Punkten aufweisen kann. In jedem Bezirke \(\mathfrak{K}_i\) \((i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m)\) denken wir uns einen inwendigen Punkt \(\mathfrak{e}_i\) beliebig gewählt. Ferner bedeute \(\varepsilon\) irgendeine positive Größe. Nach dem Satze in \Go{or-20-s5}{§ 5} und dem entsprechenden Satze für die Ebene können wir, wenn \(\mathfrak{K}_i\) einen konvexen Körper oder ein ebenes Oval vorstellt, dazu ein Polyeder bzw. ein Polygon \(\mathfrak{P}_i\) derart bestimmen, daß \(\mathfrak{K}_i\) ganz in \(\mathfrak{P}_i\) enthalten ist und andererseits selbst den Bereich \(\frac{1}{1+\varepsilon}\mathfrak{P}_i+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}_i=\mathfrak{Q}_i\), der durch Dilatation des Bereichs \(\mathfrak{P}_i\) von \(\mathfrak{e}_i\) aus im Verhältnis \(\frac{1}{1+\varepsilon}:1\) entsteht, ganz enthält. Bedeutet \(\mathfrak{K}_i\) eine Strecke oder einen Punkt, so nehmen wir \(\mathfrak{P}_i=\mathfrak{K}_i\) und haben noch eben diese Beziehungen zwischen \(\mathfrak{K}_i\), \(\mathfrak{P}_i\), \(\mathfrak{e}_i\), \(\varepsilon\). Die in solcher Art bestimmten Bereiche \(\mathfrak{P}_i\) sind dann lauter konvexe Bezirke je mit einer endlichen Anzahl von extremen Punkten.

Bedeuten nun \(s_1\), \(s_2\), \(\ldots\), \(s_m\) irgendwelche \(m\) Werte \(\geqq 0\), so wird jedesmal der Bezirk \(\mathfrak{K}=\sum s_i\mathfrak{K}_i\) ganz im Bezirke \(\mathfrak{P}=\sum s_i\mathfrak{P}_i\) enthalten sein, ferner den Punkt \(\mathfrak{e}=\sum s_i\mathfrak{e}_i\) als inwendigen Punkt besitzen und den Bezirk \(\frac{1}{1+\varepsilon}\mathfrak{P}+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}\) ganz in sich aufnehmen; dieser letztere Bezirk geht durch eine gewisse Translation aus \(\frac{1}{1+\varepsilon}\mathfrak{P}\) hervor. Schreiben wir \NFolio{MK25}{198}\(V(\mathfrak{P}_g,\mathfrak{P}_h,\mathfrak{P}_j)=W_{ghj}\), so finden wir dadurch für das Volumen \(V\) von \(\mathfrak{K}\) die Ungleichungen
\[\EqKey{or-eq-1761-128}\sum W_{ghj}s_gs_hs_j\geqq V\geqq\frac{1}{(1+\varepsilon)^3}\sum W_{ghj}s_gs_hs_j\quad(g,h,j=1,2,\ldots,m). \tag{128}\]

Wir bestimmen ferner eine positive Größe \(R\) so groß, daß der Würfel
\[|x|\leqq R,\quad |y|\leqq R,\quad |z|\leqq R\]
alle Bereiche \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) völlig in sich aufnimmt. Alsdann enthält dieser Würfel auch jeden Bezirk \(\mathfrak{Q}_i\), und mit Rücksicht auf den Satz bei \Go{or-eq-1754-125}{(125)} haben wir daher stets die Abschätzung:
\[\EqKey{or-eq-1762-129}\frac{1}{(1+\varepsilon)^3}W_{ghj}\leqq 8R^3. \tag{129}\]

Jetzt denken wir uns noch auf irgendeine zweite Weise für jeden Bezirk \(\mathfrak{K}_i\) einen inwendigen Punkt \(\mathfrak{e}_i^{*}\) ausgesucht und in bezug auf die nämliche Größe \(\varepsilon\) jedesmal einen konvexen Bezirk \(\mathfrak{P}_i^{*}\) mit einer endlichen Anzahl von extremen Punkten irgendwie derart bestimmt, daß \(\mathfrak{K}_i\) in \(\mathfrak{P}_i^{*}\) enthalten ist und seinerseits den Bezirk \(\frac{1}{1+\varepsilon}\mathfrak{P}_i^{*}+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}_i^{*}=\mathfrak{Q}_i^{*}\) enthält. Alsdann ist jedenfalls \(\mathfrak{Q}_i^{*}\) in \(\mathfrak{P}_i\) enthalten und haben wir, wenn \(V(\mathfrak{P}_g^{*},\mathfrak{P}_h^{*},\mathfrak{P}_j^{*})=W_{ghj}^{*}\) geschrieben wird, nach \Go{or-eq-1754-125}{(125)} stets
\[\frac{1}{(1+\varepsilon)^3}W_{ghj}^{*}\leqq W_{ghj}. \tag{130}\]
Mit Benutzung von \Go{or-eq-1762-129}{(129)} erhalten wir daraus
\[W_{ghj}^{*}-W_{ghj}\leqq((1+\varepsilon)^3-1)(1+\varepsilon)^3 8R^3, \tag{131}\]
und hierin können wir noch \(W_{ghj}\) und \(W_{ghj}^{*}\) miteinander vertauschen, so daß die rechts stehende obere Grenze überhaupt für den Betrag der Differenz \(W_{ghj}^{*}-W_{ghj}\) gilt. Daraus entnehmen wir, daß für ein nach Null abnehmendes \(\varepsilon\) jeder Ausdruck \(V(\mathfrak{P}_g,\mathfrak{P}_h,\mathfrak{P}_j)\) nach einer bestimmten Grenze konvergiert, die wir mit \(V(\mathfrak{K}_g,\mathfrak{K}_h,\mathfrak{K}_j)\) bezeichnen und \emph{das gemischte Volumen} der konvexen Bezirke \(\mathfrak{K}_g\), \(\mathfrak{K}_h\), \(\mathfrak{K}_j\) nennen. Aus den Ungleichungen \Go{or-eq-1761-128}{(128)} gewinnen wir alsdann, indem wir \(\varepsilon\) nach Null abnehmen lassen, für das Volumen \(V\) von \(\mathfrak{K}\) allgemein die Entwicklung:
\[V=\sum V(\mathfrak{K}_g,\mathfrak{K}_h,\mathfrak{K}_j)s_gs_hs_j\quad(g,h,j=1,2,\ldots,m). \tag{132}\]

Wir stellen jetzt die sämtlichen Eigenschaften des Ausdrucks \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) in bezug auf drei beliebige konvexe Bezirke \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) zusammen, die aus den entsprechenden Sätzen in \Go{or-20-s21}{§ 21} unmittelbar folgen:

Der Wert von \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) ist unabhängig von der Reihenfolge der drei Bezirke; er ändert sich nicht bei beliebigen Translationen dieser einzelnen Bezirke.

\NFolio{MK25}{199}Ist der Bezirk \(\mathfrak{K}_3\) völlig enthalten in einem anderen konvexen Bezirk \(\mathfrak{K}_3^{*}\), so gilt stets
\[\EqKey{or-eq-1766-133}V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\leqq V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3^{*}). \tag{133}\]

In der Tat, wir können nach den oben gemachten Ausführungen stets vier konvexe Bezirke \(\mathfrak{Q}_1\), \(\mathfrak{Q}_2\), \(\mathfrak{Q}_3\), \(\mathfrak{P}_3^{*}\), einen jeden nur mit einer endlichen Anzahl von extremen Punkten, konstruieren, welche gewisse Annäherungen an \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), \(\mathfrak{K}_3^{*}\) vorstellen und zwar so, daß \(\mathfrak{Q}_1\) in \(\mathfrak{K}_1\), \(\mathfrak{Q}_2\) in \(\mathfrak{K}_2\), \(\mathfrak{Q}_3\) in \(\mathfrak{K}_3\) und andererseits \(\mathfrak{K}_3^{*}\) in \(\mathfrak{P}_3^{*}\) enthalten ist und daß dabei die Differenzen \(V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3)-V(\mathfrak{Q}_1,\penalty300 \mathfrak{Q}_2,\penalty300 \mathfrak{Q}_3)\) und \(V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3^{*})-V(\mathfrak{Q}_1,\penalty300 \mathfrak{Q}_2,\penalty300 \mathfrak{P}_3^{*})\) dem Betrage nach eine beliebig kleine positive Größe nicht übersteigen. Da nun auch \(\mathfrak{Q}_3\) in \(\mathfrak{P}_3^{*}\) enthalten ist und daher nach \Go{or-eq-1754-125}{(125)} sich
\[V(\mathfrak{Q}_1,\mathfrak{Q}_2,\mathfrak{P}_3^{*})-V(\mathfrak{Q}_1,\mathfrak{Q}_2,\mathfrak{Q}_3)\geqq 0\]
erweist, liegt dann \(V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3^{*})-V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3)\) über einer negativen Größe, deren Betrag wir beliebig klein einrichten können, d. h. diese letztere Differenz ist gleichfalls \(\geqq 0\).

Wir erkennen nun leicht, daß \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) stets \(\geqq 0\) und nur in den Fällen \(=0\) ist, wenn 1. unter diesen drei Bezirken sich wenigstens ein Punkt oder 2. wenigstens zwei parallele Strecken finden oder 3. alle diese drei Bezirke ganz in drei parallelen Ebenen liegen.

Weiter übertragen sich die Regeln \Go{or-eq-1758-126}{(126)} und \Go{or-eq-1758-127}{(127)} sofort auf beliebige konvexe Bezirke.~---

Für eine Schar mit nur zwei Grundbezirken \(\mathfrak{K}\), \(\mathfrak{K}'\) haben wir speziell die folgende Tatsache:

Sind \(\mathfrak{K}\) und \(\mathfrak{K}'\) irgend zwei konvexe Bezirke, so ist das Volumen eines Bezirks \(s\mathfrak{K}+s'\mathfrak{K}'\), wobei \(s\geqq 0\), \(s'\geqq 0\) sind, durch einen kubischen Ausdruck
\[\EqKey{or-eq-1771-134}V_0s^3+3V_1s^2s'+3V_2ss'^2+V_3s'^3 \tag{134}\]
dargestellt. Darin bedeutet \(V_0\) das Volumen von \(\mathfrak{K}\), \(V_3\) das Volumen von \(\mathfrak{K}'\). Wir werden uns nun weiterhin eingehend mit den Eigenschaften des Koeffizienten \(3V_1=3V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')\) beschäftigen; bei Vertauschung der Rollen von \(\mathfrak{K}\) und von \(\mathfrak{K}'\) entsteht aus diesem Koeffizienten der Koeffizient \(3V_2\) von \(ss'^2\).

In bezug auf \(3V_1\) bemerken wir die folgende wichtige Darstellung:

Es bedeute \(\mathfrak{P}\) ein konvexes Polyeder (oder Polygon) mit \(\nu\geqq 3\) (oder \(\nu=2\)) Seitenflächen \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\ldots\), \(\mathfrak{F}_{\nu}\). Es sei \((\alpha_{\tau},\beta_{\tau},\gamma_{\tau})\) die äußere Normale und \(F_{\tau}\) der Flächenhalt\Sic{100} von \(\mathfrak{F}_{\tau}\) für \(\tau=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu\). Ferner sei \(\mathfrak{K}'\) ein beliebiger konvexer Bezirk mit der Stützebenenfunktion \(H'(u,v,w)\). Alsdann gilt die Darstellung:
\[\EqKey{or-eq-1773-135}3V(\mathfrak{P},\mathfrak{P},\mathfrak{K}')=\sum_{\tau}F_{\tau}H'(\alpha_{\tau},\beta_{\tau},\gamma_{\tau})\quad(\tau=1,2,\ldots,\nu). \tag{135}\]

\NFolio{MK25}{200}In der Tat, wir erhalten diese Beziehung sofort aus der Gleichung \Go{or-eq-1749-124}{(124)}, wenn \(\mathfrak{K}'\) eine endliche Anzahl von extremen Punkten besitzt. Insbesondere finden wir dadurch, indem wir für \(\mathfrak{K}'\) einen beliebigen einzelnen Punkt \(a'\), \(b'\), \(c'\) nehmen, den Gleichungen \Go{or-eq-1749-123}{(123)} entsprechend, die drei Bedingungen:
\[\EqKey{or-eq-1774-136}\sum_{\tau}\alpha_{\tau}F_{\tau}=0,\quad \sum_{\tau}\beta_{\tau}F_{\tau}=0,\quad \sum_{\tau}\gamma_{\tau}F_{\tau}=0\quad(\tau=1,2,\ldots,\nu). \tag{136}\]
Ist jedoch die Anzahl der extremen Punkte für \(\mathfrak{K}'\) unendlich, so sei \(\mathfrak{e}'\) mit den Koordinaten \(a'\), \(b'\), \(c'\) irgendein inwendiger Punkt in \(\mathfrak{K}'\). Alsdann können wir, wenn eine positive Größe \(\varepsilon\) irgendwie angenommen wird, stets einen konvexen Bezirk \(\mathfrak{P}'\) nur mit einer endlichen Anzahl von extremen Punkten derart bestimmen, daß \(\mathfrak{K}'\) in \(\mathfrak{P}'\) enthalten ist und selbst \(\frac{1}{1+\varepsilon}\mathfrak{P}'+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}'\) enthält. Infolgedessen ist die Stützebenenfunktion von \(\mathfrak{P}'\) für beliebige Argumente \(u\), \(v\), \(w\)
\[\geqq H'(u,v,w)\text{ und }\leqq(1+\varepsilon)H'(u,v,w)-\varepsilon(a'u+b'v+c'w).\]
Nun können wir zur Berechnung von \(3V(\mathfrak{P},\mathfrak{P},\mathfrak{P}')\) bereits die in \Go{or-eq-1773-135}{(135)} angewiesene Regel verwenden, und durch diese letzten Ungleichungen sowie unter Verwendung der Relationen \Go{or-eq-1774-136}{(136)} erhalten wir, da alle Faktoren \(F_{\tau}>0\) sind,
\[3V(\mathfrak{P},\mathfrak{P},\mathfrak{P}')\geqq\sum_{\tau}F_{\tau}H'(\alpha_{\tau},\beta_{\tau},\gamma_{\tau})\geqq\frac{1}{1+\varepsilon}3V(\mathfrak{P},\mathfrak{P},\mathfrak{P}').\]
In denselben zwei Grenzen wie die Summe hier, befindet sich aber, nach \Go{or-eq-1766-133}{(133)} auch die Größe \(3V(\mathfrak{P},\mathfrak{P},\mathfrak{K}')\). Da nun diese Grenzen für ein nach Null abnehmendes \(\varepsilon\) einander beliebig nahe kommen, ist danach offenbar für \(3V(\mathfrak{P},\mathfrak{P},\mathfrak{K}')\) genau die Formel \Go{or-eq-1773-135}{(135)} zutreffend.

Diese Gleichung \Go{or-eq-1773-135}{(135)} benutzen wir noch zu einer weiteren Folgerung:

Es bedeute \(\mathfrak{K}\) einen konvexen Körper und es sei \(c_0\) der kleinste, \(c_1\) der größte Wert von \(z\) in \(\mathfrak{K}\), ferner \(\zeta\) ein beliebiger Wert \(>c_0\) und \(<c_1\). Die Ebene \(z=\zeta\) schneidet aus \(\mathfrak{K}\) ein ebenes Oval heraus, das \(\mathfrak{F}(\zeta)\) und dessen Flächeninhalt \(F(\zeta)\) heiße; endlich bedeute \(\mathfrak{K}_0\) denjenigen Teil des Körpers, in welchem \(z\leqq\zeta\), und \(\mathfrak{K}_1\) denjenigen Teil von \(\mathfrak{K}\), in dem \(z\geqq\zeta\) gilt; dabei sind \(\mathfrak{K}_0\) und \(\mathfrak{K}_1\) wieder zwei konvexe Körper. Ist nun \(\mathfrak{K}'\) ein beliebiger konvexer Bezirk und \(c_0'(=-H'(0,0,-1))\) der kleinste, \(c_1'(=H'(0,0,1))\) der größte Wert von \(z\) in \(\mathfrak{K}'\), so haben wir stets die Gleichung:
\[\EqKey{or-eq-1776-137}V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}')+V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}')=V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')+\frac{1}{3}(c_1'-c_0')F(\zeta). \tag{137}\]

In der Tat, ist zunächst \(\mathfrak{K}\) ein Polyeder, so sind auch \(\mathfrak{K}_0\) und \(\mathfrak{K}_1\) Polyeder und ist \(\mathfrak{F}(\zeta)\) ein Polygon. Dabei besitzt \(\mathfrak{K}_0\) dieses Polygon als Seitenfläche mit der Normale \((0,0,1)\) und \(\mathfrak{K}_1\) dieses Polygon als Seitenfläche \NFolio{MK25}{201}mit der Normale \((0,0,-1)\), während alle übrigen Seitenflächen von \(\mathfrak{K}_0\) und \(\mathfrak{K}_1\) zusammengenommen genau die vollständigen Seitenflächen von \(\mathfrak{K}\) herstellen. Danach kommen wir nun sogleich zur Formel \Go{or-eq-1776-137}{(137)}, wenn wir die drei darin genannten gemischten Volumina der Regel \Go{or-eq-1773-135}{(135)} gemäß ausdrücken. --- Ist sodann \(\mathfrak{K}\) ein konvexer Körper, so brauchen wir nur einen inneren Punkt \(\mathfrak{e}\) des Ovals \(\mathfrak{F}(\zeta)\) in seiner Ebene \(z=\zeta\) einzuführen, der dann zugleich ein innerer Punkt von \(\mathfrak{K}\) wird, und, wenn \(\varepsilon\) eine beliebige positive Größe ist, ein Polyeder \(\mathfrak{P}\) so zu bestimmen, daß \(\mathfrak{K}\) in \(\mathfrak{P}\) enthalten ist und selbst \(\frac{1}{1+\varepsilon}\mathfrak{P}+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}\) enthält. Bilden wir dann die zu \Go{or-eq-1776-137}{(137)} entsprechende Gleichung ebenfalls in bezug auf die Schnittebene \(z=\zeta\) für ein solches Polyeder \(\mathfrak{P}\), so folgt aus dieser durch Übergang zur Grenze \(\operatorname{Lim}\varepsilon=0\) sofort die Relation \Go{or-eq-1776-137}{(137)} für \(\mathfrak{K}\).

Zu den Sätzen dieses Abschnitts können wir vollkommen analoge Aussagen in der Geometrie der Ebene aufstellen. Zu je zwei konvexen Bezirken \(\mathfrak{F}\), \(\mathfrak{F}'\) in einer Ebene gehört stets ein bestimmter gemischter Flächeninhalt. Derselbe ist stets \(\geqq 0\) und nur dann \(=0\), wenn wenigstens einer der Bezirke ein Punkt oder beide parallele Strecken sind; er hängt von der Reihenfolge der Bezirke nicht ab; er bleibt bei beliebigen Translationen der einzelnen Bezirke ungeändert; endlich wird er niemals verkleinert, wenn man einen der Bezirke durch einen umfassenderen konvexen Bezirk in der Ebene ersetzt. Sind \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\ldots\), \(\mathfrak{F}_m\) \(m\) beliebige konvexe Bezirke in einer Ebene, so ist der Flächeninhalt eines Bezirks \(\mathfrak{F}=\sum s_i\mathfrak{F}_i\) mit lauter Parametern \(s_i\geqq 0\) durch
\[F=\sum F_{gh}s_gs_h\quad(g,h=1,2,\ldots,m) \tag{138}\]
dargestellt, wo \(F_{gh}\) den gemischten Flächeninhalt von \(\mathfrak{F}_g\) und \(\mathfrak{F}_h\) bedeutet.

\Head{\SecKey{20-s23}\HeadMark{20-h1779}{§ 23. Der Schwerpunkt in einer Schar konvexer Körper}§ 23. Der Schwerpunkt in einer Schar konvexer Körper.}
Wir betrachten jetzt den Schwerpunkt eines Körpers in einer Schar konvexer Körper \(\mathfrak{K}=\sum s_i\mathfrak{K}_i\) \((i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m;\ s_i\geqq 0)\).

Es handle sich zunächst um eine Polyederschar. Wir bezeichnen den Wert des Raumintegrals \(\int\int\int x\,dx\,dy\,dz\) über den Bezirk \(\mathfrak{K}\) mit \(\mathfrak{X}\). Wie am Schlusse von \Go{or-20-s20}{§ 20} ausgeführt ist, läßt sich \(\mathfrak{X}\) als eine homogene Funktion vierten Grades der \(m\) Parameter \(s_i\) darstellen. Wir schreiben
\[\mathfrak{X}=\sum\mathfrak{X}_{ghjk}s_gs_hs_js_k\quad(g,h,j,k=1,2,\ldots,m), \tag{139}\]
wobei wir die Koeffizienten mit nicht lauter gleichen Indizes derart definieren, daß sie bei beliebigen Permutationen der vier Indizes sich nicht ändern sollen. Um zu zeigen, wie diese Entwicklung des Integrals \(\mathfrak{X}\) \NFolio{MK25}{202}sich auf Scharen mit völlig beliebigen Grundbezirken überträgt, haben wir mehrere Eigenschaften der Koeffizienten \(\mathfrak{X}_{ghjk}\) abzuleiten.

Es wird genügen, die Bildungsweise eines Koeffizienten mit lauter verschiedenen Indizes ins Auge zu fassen, (wozu wir uns \(m\geqq 4\) eingerichtet denken). Die Größe \(\mathfrak{X}_{1234}\) wird sich, nach den Gleichungen \Go{or-eq-1725-101}{(101)}, \Go{or-eq-1727-104}{(104)} und \Go{or-eq-1729-109}{(109)}, folgendermaßen entwickeln:
\[\EqKey{or-eq-1782-140}\mathfrak{X}_{1234}=\frac{1}{24\cdot 24}\sum\sum_{\tau,\sigma,\varrho}(a_g^{(\tau\sigma\varrho)}+a_g^{(\tau\sigma)}+a_g^{(\tau)}+a_g)A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_k^{(\tau)}, \tag{140}\]
worin für \(g\), \(h\), \(j\), \(k\) nacheinander alle 24 verschiedenen Permutationen von 1, 2, 3, 4, einzusetzen sind und die Summation nach \(\tau\), \(\sigma\), \(\varrho\) in der in \Go{or-20-s20}{§ 20} erörterten Weise zu geschehen hat. Der Wert dieses Ausdrucks \(\mathfrak{X}_{1234}\) ist nach seiner Bedeutung als Entwicklungskoeffizient in \(\mathfrak{X}\) völlig unabhängig von den benutzten Hilfspunkten \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) und hängt auch nur von den vier Bezirken \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), \(\mathfrak{K}_4\) allein ab, falls die Zahl \(m>4\) ist; wir bezeichnen diese Größe auch in ausführlicherer Schreibweise mit \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\).

Die Stützebenenfunktion von \(\mathfrak{K}_i\) heiße \(H_i(u,v,w)\). Um eine gewisse Ungleichung abzuleiten, verfügen wir zunächst über die Hilfspunkte \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) \((i=1,\penalty300 2,\penalty300 3,\penalty300 4)\) in folgender besonderen Weise. Wir wählen jedesmal \(\mathfrak{k}_i\) in \(\mathfrak{K}_i\) selbst und zwar noch speziell in der Stützebene \(x=H_i(1,0,0)\) an \(\mathfrak{K}_i\), wo \(x\) den größten Wert in \(\mathfrak{K}_i\) besitzt, ferner nehmen wir stets \(\mathfrak{f}_i^{(\tau)}\) in \(\mathfrak{F}_i^{(\tau)}\) selbst und \(\mathfrak{l}_i^{(\tau\sigma)}\) in \(\mathfrak{L}_i^{(\tau\sigma)}\) selbst an. Dann fallen alle Größen \(A_i^{(\tau\sigma\varrho)}\), \(B_i^{(\tau\sigma)}\), \(C_i^{(\tau)}\geqq 0\) aus, ferner wird das arithmetische Mittel von je drei Punkten \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\), \(\mathfrak{f}_i^{(\tau)}\) stets ebenfalls noch ein Punkt in \(\mathfrak{K}_i\) sein und für die \(x\)-Koordinate dieses Punktes dadurch sich jedesmal
\[-H_i(-1,0,0)\leqq\frac{1}{3}(a_i^{(\tau\sigma\varrho)}+a_i^{(\tau\sigma)}+a_i^{(\tau)})\leqq H_i(1,0,0)\]
herausstellen, und endlich haben wir noch \(a_i=H_i(1,0,0)\). Mit Rücksicht auf diese Umstände gewinnen wir aus \Go{or-eq-1782-140}{(140)} die Ungleichungen:
\[\EqKey{or-eq-1783-141}\begin{aligned}&\frac{1}{4}\sum_{g=1}^{4}H_g(1,0,0)V_{hjk}\geqq\mathfrak{X}_{1234}\geqq\\ &\geqq\frac{1}{16}\sum_{g=1}^{4}(-3H_g(-1,0,0)+H_g(1,0,0))V_{hjk},\end{aligned} \tag{141}\]
wobei für \(g\) nacheinander 1, 2, 3, 4 zu nehmen ist, für \(h\), \(j\), \(k\) jedesmal die drei von \(g\) verschiedenen der Indizes 1, 2, 3, 4 nach der Größe geordnet zu setzen sind und \(V_{hjk}\) das gemischte Volumen von \(\mathfrak{K}_h\), \(\mathfrak{K}_j\), \(\mathfrak{K}_k\) gemäß der Formel \Go{or-eq-1727-108}{(108)} bedeutet.

Nehmen wir die Bezirke \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), \(\mathfrak{K}_4\) als identisch mit \(\mathfrak{K}_1\) an, so geht daraus spezieller
\NFolio{MK25}{203}\[H_1(1,0,0)V_{111}\geqq\mathfrak{X}_{1111}\geqq\frac{1}{4}(-3H_1(-1,0,0)+H_1(1,0,0))V_{111} \tag{142}\]
hervor; darin bedeutet dann \(V_{111}\) das Volumen von \(\mathfrak{K}_1\). Ist nun \(V_{111}>0\), also \(\mathfrak{K}_1\) ein konvexer Körper und denken wir uns den Nullpunkt der Koordinaten mit dem Schwerpunkte dieses Körpers zusammenfallend, so haben wir \(\mathfrak{X}_{1111}=0\) und finden \(3H_1(-1,\penalty300 0,\penalty300 0)\geqq H_1(1,\penalty300 0,\penalty300 0)\). Da wir für die Richtung der \(x\)-Achse eine ganz beliebige Richtung einführen können, so gilt, wenn der Schwerpunkt von \(\mathfrak{K}_1\) im Nullpunkte liegt, überhaupt allgemein für jedes Paar entgegengesetzter Richtungen \((-\alpha,-\beta,-\gamma)\) und \((\alpha,\beta,\gamma)\):
\[\EqKey{or-eq-1784-143}2H_1(\alpha,\beta,\gamma)\geqq\frac{1}{2}(H_1(\alpha,\beta,\gamma)+H_1(-\alpha,-\beta,-\gamma)). \tag{143}\]
Die hier rechts stehende Größe bedeutet den halben gegenseitigen Abstand der zwei Stützebenen an \(\mathfrak{K}_1\) mit den Normalen \((\alpha,\beta,\gamma)\) und \((-\alpha,-\beta,-\gamma)\) und ist niemals kleiner als der Radius der größten überhaupt in \(\mathfrak{K}_1\) enthaltenen Kugel, während das Minimum von \(H_1(\alpha,\beta,\gamma)\) gleich dem Radius der größten in \(\mathfrak{K}_1\) enthaltenen Kugel mit dem Schwerpunkte von \(\mathfrak{K}_1\) als Mittelpunkt ist. Danach ist der letztere Radius mindestens halb so groß wie der an erster Stelle genannte Radius, eine bereits in \Go{or-20-s9}{§ 9} ohne Beweis angeführte Tatsache.

Wir wollen jetzt die Abhängigkeit des Ausdrucks \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\) von einem einzelnen der betreffenden vier Bezirke, etwa von \(\mathfrak{K}_4\), ins Auge fassen. Wir werden zeigen, daß wir aus dem Ausdrucke \Go{or-eq-1782-140}{(140)} die auf \(\mathfrak{K}_4\) bezüglichen Größen \(A_4^{(\tau\sigma\varrho)}\) und \(B_4^{(\tau\sigma)}\) eliminieren können, so daß wir darin nur noch die Größen \(C_4^{(\tau)}\) behalten, für welche wir
\[C_4^{(\tau)}=-a_4\alpha^{(\tau)}-b_4\beta^{(\tau)}-c_4\gamma^{(\tau)}+H_4(a^{(\tau)}\Sic{101},\beta^{(\tau)},\gamma^{(\tau)}) \tag{144}\]
haben, wenn \(a_4\), \(b_4\), \(c_4\) die Koordinaten des Punktes \(\mathfrak{k}_4\) sind.

Zum Zwecke dieser Umformung von \Go{or-eq-1782-140}{(140)} unterwerfen wir die Hilfspunkte \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) \((i=1,\penalty300 2,\penalty300 3,\penalty300 4)\) zunächst wieder den beschränkenden Annahmen I. und II. aus \Go{or-20-s21}{§ 21}. Es sei also jedesmal \(\mathfrak{f}_i^{(\tau)}\) der Fußpunkt des von \(\mathfrak{k}_i\) auf die Ebene \(\{\mathfrak{F}_i^{(\tau)}\}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) der Fußpunkt des von \(\mathfrak{k}_i\) auf die Gerade \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\) gefällten Lotes, und ferner sei \(\mathfrak{k}_1=\mathfrak{k}_2=\mathfrak{k}_3=\mathfrak{k}_4\) angenommen, während die Koordinaten des einen Punktes \(\mathfrak{k}_4\) noch völlig beliebig bleiben. Nach \Go{or-eq-1737-110}{(110)} haben wir
\[a_g^{(\tau\sigma\varrho)}+a_g^{(\tau\sigma)}+a_g^{(\tau)}+a_g=\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+2\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+3\alpha^{(\tau)}C_g^{(\tau)}+4a_g.\]
Indem wir diesen Ausdruck in \Go{or-eq-1782-140}{(140)} einführen und den Index 4 besonders hervorheben, können wir die Differenz \(\mathfrak{X}_{1234}-\frac{1}{4}V_{123}a_4\) zunächst in folgender Weise darstellen:
\NFolio{MK25}{204}\[\EqKey{or-eq-1786-145}\begin{aligned}&\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(2\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+2\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+3\alpha^{(\tau)}C_g^{(\tau)}+4a_g)A_4^{(\tau\sigma\varrho)}B_h^{(\tau\sigma)}C_j^{(\tau)}\\ &+\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+4\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+3\alpha^{(\tau)}C_g^{(\tau)}+4a_g)A_h^{(\tau\sigma\varrho)}B_4^{(\tau\sigma)}C_j^{(\tau)}\\ &+\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+2\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+6\alpha^{(\tau)}C_g^{(\tau)}+4a_g)A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_4^{(\tau)},\end{aligned} \tag{145}\]
wobei dann \(g\), \(h\), \(j\) alle 6 Permutationen von 1, 2, 3 zu durchlaufen haben und die Summation über \(\tau\), \(\sigma\), \(\varrho\) in der bisherigen Weise zu nehmen ist. Der in der ersten Reihe eingeklammerte Ausdruck ist \(=2a_g^{(\tau\sigma\varrho)}+a_g^{(\tau)}+a_g\). Nach den Ausführungen in \Go{or-20-s21}{§ 21} gehört mit jedem Indexsysteme \(\tau\), \(\sigma\), \(\varrho\) ein bestimmtes zweites System \(\tau\), \(\sigma'\), \(\varrho'\) \((\sigma'\neq\sigma)\) zusammen, derart, daß dabei stets (s. \Go{or-eq-1742-115}{(115)})
\[A_4^{(\tau\sigma\varrho)}B_h^{(\tau\sigma)}+A_4^{(\tau\sigma'\varrho')}B_h^{(\tau\sigma')}=A_h^{(\tau\sigma\varrho)}B_4^{(\tau\sigma)}+A_h^{(\tau\sigma'\varrho')}B_4^{(\tau\sigma')}\]
und zugleich \(a_g^{(\tau\sigma\varrho)}=a_g^{(\tau\sigma'\varrho')}\) gilt. Indem wir die Glieder bei der ersten Summation \(\sum\limits_{\tau,\sigma,\varrho}\) in \Go{or-eq-1786-145}{(145)} dementsprechend paarweise zusammenfassen, erkennen wir hieraus, daß wir in jenem ersten Aggregat, ohne seinen Wert zu ändern, die Indizes 4 und \(h\) miteinander vertauschen dürfen. Der Ausdruck \Go{or-eq-1786-145}{(145)} verwandelt sich dadurch in
\[\EqKey{or-eq-1786-146}\begin{aligned}&\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(3\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+6\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+6\alpha^{(\tau)}C_g^{(\tau)}+8a_g)A_h^{(\tau\sigma\varrho)}B_4^{(\tau\sigma)}C_j^{(\tau)}\\ &+\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+2\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+6\alpha^{(\tau)}C_g^{(\tau)}+4a_g)A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_4^{(\tau)}.\end{aligned} \tag{146}\]
Hier ist der Faktor in der ersten Klammer \(=3a_g^{(\tau\sigma\varrho)}+3a_g^{(\tau\sigma)}+2a_g\). Weiter gehört nach \Go{or-20-s21}{§ 21} mit jedem Systeme \(\tau\), \(\sigma\), \(\varrho\) ein bestimmtes zweites System \(\tau''\), \(\sigma''\), \(\varrho''\), \((\tau''\neq\tau)\) zusammen, derart, daß dabei stets (s. \Go{or-eq-1748-120}{(120)})
\[B_4^{(\tau\sigma)}C_j^{(\tau)}+B_4^{(\tau''\sigma'')}C_j^{(\tau'')}=B_j^{(\tau\sigma)}C_4^{(\tau)}+B_j^{(\tau''\sigma'')}C_4^{(\tau'')}\]
und zugleich \(a_g^{(\tau\sigma\varrho)}=a_g^{(\tau''\sigma''\varrho'')}\), \(a_g^{(\tau\sigma)}=a_g^{(\tau''\sigma'')}\), \(A_h^{(\tau\sigma\varrho)}=A_h^{(\tau''\sigma''\varrho'')}\) gilt. Danach können wir weiter in dem ersten Aggregate in \Go{or-eq-1786-146}{(146)}, ohne seinen Wert zu ändern, die Indizes 4 und \(j\) miteinander vertauschen; der ganze Ausdruck \Go{or-eq-1786-146}{(146)} geht dadurch in
\[\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(4\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+8\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+12\alpha^{(\tau)}C_g^{(\tau)}+12a_g)A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_4^{(\tau)} \tag{147}\]
über, und erlangen wir damit endlich die Formel
\[\EqKey{or-eq-1786-148}\mathfrak{X}_{1234}=\frac{1}{4}V_{123}a_4+\frac{1}{24\cdot 6}\sum\sum_{\tau,\sigma,\varrho}(a_g^{(\tau\sigma\varrho)}+a_g^{(\tau\sigma)}+a_g^{(\tau)})A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_4^{(\tau)}, \tag{148}\]
wo wieder \(g\), \(h\), \(j\) alle 6 Permutationen von 1, 2, 3 zu durchlaufen haben

\NFolio{MK25}{205}Wir können nun den hier rechts stehenden Ausdruck auch bilden, ohne über die Hilfspunkte die beschränkenden Voraussetzungen I. und II. zu machen, und wir finden alsdann diesen Ausdruck stets von demselben Wert. In der Tat, denken wir uns jetzt die Hilfspunkte \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) wieder in der vollen Allgemeinheit wie früher angenommen. Führen wir anstatt \(x\), \(y\), \(z\) neue orthogonale Koordinaten \(\xi\), \(\eta\), \(\zeta\) auf irgendeine Weise derart ein, daß die positive \(\zeta\)-Achse die Richtung \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\) hat, so können wir das Flächenintegral \(\mathfrak{X}^{(\tau)}=\int\int x\,d\xi\,d\eta\) über das Gebiet \(\mathfrak{F}^{(\tau)}\) in der Stützebene \(\{\mathfrak{F}^{(\tau)}\}\) des Bezirks \(\mathfrak{K}\), (ähnlich wie wir für \(\mathfrak{X}\) den Ausdruck \Go{or-eq-1725-101}{(101)} herstellten), in der Formel
\[\mathfrak{X}^{(\tau)}=\frac{1}{6}\sum_{\sigma,\varrho}(a^{(\tau\sigma\varrho)}+a^{(\tau\sigma)}+a^{(\tau)})A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}\quad\left(\begin{aligned}\sigma&=1,2,\ldots,\mu_{\tau};\\ \varrho&=1,2\end{aligned}\right) \tag{149}\]
entwickeln. Vermöge der Gleichungen in \Go{or-eq-1727-104}{(104)} und \Go{or-eq-1729-109}{(109)} erweist sich dann dieser Wert \(\mathfrak{X}^{(\tau)}\) als eine kubische Form in \(s_1\), \(s_2\), \(\ldots\), \(s_m\). Wir schreiben dieselbe
\[\EqKey{or-eq-1787-150}\mathfrak{X}^{(\tau)}=\sum\mathfrak{X}_{ghj}^{(\tau)}s_gs_hs_j\quad(g,h,j=1,2,\ldots,m), \tag{150}\]
so daß \(\mathfrak{X}_{ghj}^{(\tau)}\) bei einer Permutation der Indizes \(g\), \(h\), \(j\) sich nicht verändert. Alsdann haben wir insbesondere
\[\EqKey{or-eq-1787-151}\mathfrak{X}_{123}^{(\tau)}=\frac{1}{6^2}\sum\sum_{\sigma,\varrho}(a_g^{(\tau\sigma\varrho)}+a_g^{(\tau\sigma)}+a_g^{(\tau)})A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}\quad\left(\begin{aligned}\sigma&=1,2,\ldots,\mu_{\tau};\\ \varrho&=1,2\end{aligned}\right), \tag{151}\]
und kommt danach die Formel \Go{or-eq-1786-148}{(148)} auf die Entwicklung
\[\EqKey{or-eq-1787-152}\mathfrak{X}_{1234}=\frac{1}{4}V_{123}a_4+\frac{1}{4}\sum_{\tau}\mathfrak{X}_{123}^{(\tau)}C_4^{(\tau)}\quad(\tau=1,2,\ldots,\nu) \tag{152}\]
hinaus.

Jede Größe \(\mathfrak{X}_{123}^{(\tau)}\) hier ist nach ihrer Bedeutung als Entwicklungskoeffizient im Ausdrucke \Go{or-eq-1787-150}{(150)} von \(\mathfrak{X}^{(\tau)}\) durchaus unabhängig von den benutzten Hilfspunkten. Nehmen wir jetzt insbesondere für \(i=1,2,3\) immer \(\mathfrak{f}_i^{(\tau)}\) in \(\mathfrak{F}_i^{(\tau)}\) selbst, \(\mathfrak{l}_i^{(\tau\sigma)}\) in \(\mathfrak{L}_i^{(\tau\sigma)}\) selbst, so sind in \Go{or-eq-1787-151}{(151)} die Größen \(A_i^{(\tau\sigma\varrho)}\), \(B_i^{(\tau\sigma)}\) sämtlich \(\geqq 0\). Wir denken uns ferner eine positive Größe \(R\) derart bestimmt, daß \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), \(\mathfrak{K}_4\) ganz im Würfel
\[|x|\leqq R,\quad |y|\leqq R,\quad |z|\leqq R\]
enthalten sind; alsdann ist weiter jede Größe \(a_i^{(\tau\sigma\varrho)}\), \(a_i^{(\tau\sigma)}\), \(a_i^{(\tau)}\) in \Go{or-eq-1787-151}{(151)} dem Betrage nach \(\leqq R\) und finden wir daher
\[\EqKey{or-eq-1788-153}|\mathfrak{X}_{123}^{(\tau)}|\leqq\frac{1}{3}R(F_{12}^{(\tau)}+F_{13}^{(\tau)}+F_{23}^{(\tau)}),\quad V_{123}\leqq 8R^3. \tag{153}\]

Die Relation \Go{or-eq-1787-152}{(152)} benutzen wir, um die Veränderung abzuschätzen, welche der Wert \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\) bei einer Veränderung der Grundbezirke \(\mathfrak{K}_i\) erfährt. Wir nehmen in jedem Bezirke \(\mathfrak{K}_i\) \((i=1,\penalty300 2,\penalty300 3,\penalty300 4)\) einen inwendigen \NFolio{MK25}{206}Punkt \(\mathfrak{e}_i\) beliebig an, ferner sei \(\varepsilon\) eine beliebige positive Größe und sodann \(\mathfrak{K}_i^{*}\) jedesmal ein solcher konvexer Bezirk ebenfalls mit einer endlichen Anzahl von extremen Punkten, der ganz in \(\mathfrak{K}_i\) enthalten ist und seinerseits ganz den Bereich \(\frac{1}{1+\varepsilon}\mathfrak{K}_i+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}_i\) enthält. Wir denken uns nun eine Polyederschar gebildet, welche sämtliche Bezirke \(\mathfrak{K}_i\), \(\mathfrak{K}_i^{*}\) \((i=1,\penalty300 2,\penalty300 3,\penalty300 4)\) unter ihren Grundbezirken enthält, und können dann zur Berechnung von \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\) und andererseits von \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4^{*})\) die Regel \Go{or-eq-1787-152}{(152)} mit Bezug auf diese Schar verwenden, so daß also darin die Summation über alle solchen Richtungen \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\) auszudehnen ist, welche als Normalen der Seitenflächen bei dieser weiteren Polyederschar auftreten. Legen wir nun den Punkt \(\mathfrak{k}_4\) sowie den entsprechenden Hilfspunkt \(\mathfrak{k}_4^{*}\) für \(\mathfrak{K}_4^{*}\) in den Punkt \(\mathfrak{e}_4\), so ist jede Größe \(C_4^{(\tau)}\geqq 0\) und die zu \(C_4^{(\tau)}\) entsprechende Größe \(C_4^{*(\tau)}\) für \(\mathfrak{K}_4^{*}\) jedesmal \(\leqq C_4^{(\tau)}\) und \(\geqq\frac{1}{1+\varepsilon}C_4^{(\tau)}\), und finden wir sodann mit Rücksicht auf \Go{or-eq-1787-152}{(152)} und \Go{or-eq-1788-153}{(153)}:
\[\begin{aligned}|\mathfrak{X}(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3,\mathfrak{K}_4)-\mathfrak{X}(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3,\mathfrak{K}_4^{*})|\leqq&\\ \frac{1}{4}\frac{\varepsilon}{1+\varepsilon}R(V_{124}+V_{134}+V_{234})\leqq&\frac{6\varepsilon}{1+\varepsilon}R^4.\end{aligned} \tag{154}\]
Von dieser Ungleichung aus kommen wir sogleich weiter zu der Beziehung:
\[\EqKey{or-eq-1789-155}|\mathfrak{X}(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3,\mathfrak{K}_4)-\mathfrak{X}(\mathfrak{K}_1^{*},\mathfrak{K}_2^{*},\mathfrak{K}_3^{*},\mathfrak{K}_4^{*})|\leqq\frac{24\varepsilon}{1+\varepsilon}R^4. \tag{155}\]

Auf diese Abschätzung fußend können wir, ähnlich wie wir in \Go{or-20-s22}{§ 22} den Begriff des gemischten Volumens erweiterten, jetzt auch den Begriff der Bildung \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\) auf beliebige konvexe Bezirke ausdehnen, die nicht bloß eine endliche Anzahl von extremen Punkten besitzen, und dabei übertragen sich dann die Ungleichungen \Go{or-eq-1783-141}{(141)} und \Go{or-eq-1789-155}{(155)} sofort auch auf beliebige konvexe Bezirke. Wir erhalten das Resultat, daß für jede beliebige Schar konvexer Bezirke \(\mathfrak{K}=\sum s_i\mathfrak{K}_i\) \((i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m;\ s_i\geqq 0)\) das Raumintegral \(\mathfrak{X}=\int\int\int x\,dx\,dy\,dz\) über \(\mathfrak{K}\) sich immer in der Form
\[\mathfrak{X}=\sum\mathfrak{X}(\mathfrak{K}_g,\mathfrak{K}_h,\mathfrak{K}_j,\mathfrak{K}_k)s_gs_hs_js_k\quad(g,h,j,k=1,2,\ldots,m) \tag{156}\]
entwickeln läßt.

\Head{\SecKey{20-s24}\HeadMark{20-h1791}{IV. Kapitel. Zweigliedrige Scharen. § 24. Definition der Oberfläche eines konvexen Körpers}IV. Kapitel.\NL Zweigliedrige Scharen.\NL § 24. Definition der Oberfläche eines konvexen Körpers.}
Bei einem konvexen \emph{Polyeder} erklären wir als die \emph{Oberfläche} des Polyeders die Summe der Flächeninhalte seiner einzelnen Seitenflächen.

Wir bezeichnen wie schon früher mit \(\mathfrak{G}\) die Kugel vom Radius 1 mit dem Nullpunkte \(\mathfrak{o}\) als Mittelpunkt. Die Stützebenenfunktion dieser \NFolio{MK25}{207}Kugel \(\mathfrak{G}\) ist für solche Argumente \(\alpha\), \(\beta\), \(\gamma\), welche der Bedingung \(\alpha^2+\beta^2+\gamma^2=1\) genügen, konstant \(=1\). Vermöge der Formel \Go{or-eq-1773-135}{(135)} erkennen wir daher:

\emph{Die Oberfläche eines konvexen Polyeders \(\mathfrak{P}\) ist stets gleich dem Dreifachen des gemischten Volumens von \(\mathfrak{P}\), \(\mathfrak{P}\), \(\mathfrak{G}\).}

Jetzt definieren wir allgemein die Oberfläche eines beliebigen konvexen Körpers \(\mathfrak{K}\) als das Dreifache des gemischten Volumens von \(\mathfrak{K}\), \(\mathfrak{K}\), \(\mathfrak{G}\), also ihre Größe \(\mathfrak{O}\) durch die Gleichung
\[\mathfrak{O}=3V(\mathfrak{K},\mathfrak{K},\mathfrak{G}). \tag{157}\]

Aus dem Satze in \Go{or-eq-1766-133}{(133)} entnehmen wir dann insbesondere die Folgerung:

Ist ein konvexer Körper \(\mathfrak{K}\) ganz in einem anderen konvexen Körper \(\mathfrak{K}^{*}\) enthalten, so ist die Oberfläche \(\mathfrak{O}\) von \(\mathfrak{K}\) gewiß niemals kleiner\Sic{102} als die Oberfläche \(\mathfrak{O}^{*}\) von \(\mathfrak{K}^{*}\). Wir werden sogleich (in \Go{or-20-s26}{§ 26} und \Go{or-20-s27}{§ 27}) sehen, daß dabei sogar immer \(\mathfrak{O}<\mathfrak{O}^{*}\) gilt, also niemals \(\mathfrak{O}\) gleich \(\mathfrak{O}^{*}\) sein kann.

Analog wie wir hier für jeden konvexen Körper eine bestimmte „Oberfläche“ einführen, definieren wir für jedes ebene Oval \(\mathfrak{F}\) einen bestimmten \emph{„Umfang“} von \(\mathfrak{F}\) als \emph{das Doppelte des gemischten Flächeninhalts von \(\mathfrak{F}\) und einem Kreise mit dem Radius \(1\) in der Ebene von \(\mathfrak{F}\).}

Bedeutet \(\mathfrak{K}\) einen bestimmten konvexen Körper, \(t\) einen beliebigen positiven Parameter, so ist das Volumen des konvexen Körpers \(\mathfrak{K}+t\mathfrak{G}\) gemäß \Go{or-eq-1771-134}{(134)} durch einen Ausdruck
\[\EqKey{or-eq-1799-158}V_0+3V_1t+3V_2t^2+V_3t^3 \tag{158}\]
darzustellen; darin bezeichnet nun \(V_0\) das Volumen, \(3V_1\) die Oberfläche von \(\mathfrak{K}\), weiter \(V_2\) das gemischte Volumen \(V(\mathfrak{K},\mathfrak{G},\mathfrak{G})\) und endlich \(V_3\) das Volumen von \(\mathfrak{G}\), also die Konstante \(\frac{4\pi}{3}\). Fassen wir die Begrenzung von \(\mathfrak{K}+t\mathfrak{G}\) näher ins Auge. Nach dem allgemeinen Satze in \Go{or-20-s18}{§ 18} läßt jeder Punkt \(\mathfrak{q}\) der Begrenzung des Körpers \(\mathfrak{K}+t\mathfrak{G}\) eine Darstellung \(\mathfrak{q}=\mathfrak{p}+t\mathfrak{g}\) zu, so daß \(\mathfrak{p}\) ein Punkt von \(\mathfrak{K}\) und \(\mathfrak{g}\) ein Punkt von \(\mathfrak{G}\) ist, und zwar muß dann notwendig \(\mathfrak{p}\) der Begrenzung von \(\mathfrak{K}\) und \(\mathfrak{g}\) der Begrenzung von \(\mathfrak{G}\) angehören und müssen zudem zwei Stützebenen mit der nämlichen äußeren Normalen durch \(\mathfrak{p}\) an \(\mathfrak{K}\) und durch \(\mathfrak{g}\) an \(\mathfrak{G}\) gehen. Da nun durch jeden Punkt \(\mathfrak{g}\) der Begrenzung der Kugel \(\mathfrak{G}\) stets nur eine einzige Stützebene an \(\mathfrak{G}\), nämlich die Tangentialebene durch \(\mathfrak{g}\) an \(\mathfrak{G}\) existiert, so stellt danach die Begrenzung von \(\mathfrak{K}+t\mathfrak{G}\) offenbar nichts anderes vor als die zur Begrenzung von \(\mathfrak{K}\) im konstanten Normalabstande \(t\) nach dem Äußeren von \(\mathfrak{K}\) hin konstruierte \emph{Parallelfläche}.

Auf diese Bemerkung gestützt können wir das Zustandekommen der Formel \Go{or-eq-1799-158}{(158)} auf einem direkten Wege einsehen im Falle, daß \(\mathfrak{K}\) speziell \NFolio{MK25}{208}eine endliche Anzahl von extremen Punkten aufweist. Alsdann können wir nämlich den ganzen Körper \(\mathfrak{K}+t\mathfrak{G}\) aus dem Polyeder \(\mathfrak{K}\) als Kern unter Hinzufügung einer endlichen Anzahl einfach konstruierter und untereinander völlig getrennt liegender Zusatzstücke aufbauen.

Wir wollen die Seitenflächen, Kanten, Ecken des Polyeders \(\mathfrak{K}\) wie in \Go{or-20-s19}{§ 19} bezeichnen. Um das Polyeder \(\mathfrak{K}\) zum Körper \(\mathfrak{K}+t\mathfrak{G}\) auszugestalten, haben wir \emph{erstens} auf jede Seitenfläche \(\mathfrak{F}^{(\tau)}\) von \(\mathfrak{K}\) als Grundfläche nach dem Äußeren von \(\mathfrak{K}\) hin ein senkrechtes \emph{Prisma} mit einer Höhe von der Länge \(t\) aufzubauen, also vom Volumen \(tF^{(\tau)}\), unter \(F^{(\tau)}\) den Flächeninhalt von \(\mathfrak{F}^{(\tau)}\) verstanden. Das Prisma über \(\mathfrak{F}^{(\tau)}\) besitzt über jeder Kante \(\mathfrak{L}^{(\tau\sigma)}\) von \(\mathfrak{F}^{(\tau)}\) eine Seitenfläche in Form eines Rechtecks mit der Basis \(\mathfrak{L}^{(\tau\sigma)}\) und einer Höhe \(=t\).

An einer beliebigen Kante \(\mathfrak{L}^{(\tau\sigma)}\) von \(\mathfrak{K}\) stoßen nunmehr immer zwei derartige, einander kongruente rechteckige Seitenflächen von zwei jener Prismen zusammen, des über \(\mathfrak{F}^{(\tau)}\) und des über \(\mathfrak{F}^{(\tau'')}\), wenn \(\mathfrak{L}^{(\tau\sigma)}=\mathfrak{L}^{(\tau''\sigma'')}\) wie in \Go{or-20-s19}{§ 19} gedacht ist. Alsdann haben wir \emph{zweitens} jedesmal an der Kante \(\mathfrak{L}^{(\tau\sigma)}\) als Achse denjenigen \emph{Zylinderausschnitt} zu konstruieren, der durch eine im Äußeren von \(\mathfrak{K}\) erfolgende Rotation des einen Rechtecks um die gemeinsame Grundlinie \(\mathfrak{L}^{(\tau\sigma)}\) bis zum Zusammenfallen mit dem anderen Rechteck entsteht. Ist \(L^{(\tau\sigma)}\) die Länge von \(\mathfrak{L}^{(\tau\sigma)}\) und \(\chi^{(\tau\sigma)}\) der Winkel, den die äußeren Normalen der beiden Seitenflächen \(\mathfrak{F}^{(\tau)}\) und \(\mathfrak{F}^{(\tau'')}\) miteinander bilden, so ist \(\frac{1}{2}t^2\chi^{(\tau\sigma)}L^{(\tau\sigma)}\) das Volumen des auf solche Weise beschriebenen Körpers. Dieser Zylinderausschnitt an \(\mathfrak{L}^{(\tau\sigma)}\) besitzt an jeder Ecke \(\mathfrak{p}^{(\tau\sigma\varrho)}\) von \(\mathfrak{L}^{(\tau\sigma)}\) eine Grundfläche in Form eines Sektors aus einer Kreisfläche vom Radius \(t\).

An einer beliebigen Ecke \(\mathfrak{p}^{(\tau\sigma\varrho)}\) von \(\mathfrak{K}\) stoßen nunmehr immer genau so viele derartige Kreissektoren zusammen, als Kanten von ihr auslaufen. Alsdann haben wir \emph{drittens} jedesmal an der Ecke \(\mathfrak{p}^{(\tau\sigma\varrho)}\) von \(\mathfrak{K}\) denjenigen \emph{Sektor} der Kugel mit \(\mathfrak{p}^{(\tau\sigma\varrho)}\) als Mittelpunkt vom Radius \(t\) zu konstruieren, welcher mit dem Normalensektor dieser Ecke von \(\mathfrak{K}\) homothetisch ist; dieser Kugelsektor erhält jene Kreissektoren als begrenzende Seitenflächen. Das Volumen dieses Kugelsektors ist \(\frac{1}{3}t^3\chi^{(\tau\sigma\varrho)}\), wenn wir mit \(\frac{1}{3}\chi^{(\tau\sigma\varrho)}\) das Volumen des Normalensektors der Ecke \(\mathfrak{p}^{(\tau\sigma\varrho)}\) von \(\mathfrak{K}\) bezeichnen.

Das Polyeder \(\mathfrak{K}\) nun, die hier errichteten Prismen auf den Seitenflächen \(\mathfrak{F}^{(\tau)}\), die Zylinderausschnitte an den Kanten \(\mathfrak{L}^{(\tau\sigma)}\), die Kugelsektoren an den Ecken \(\mathfrak{p}^{(\tau\sigma\varrho)}\) von \(\mathfrak{K}\) stellen lauter solche Bereiche vor, die untereinander in ihren inneren Punkten durchweg verschieden sind, und durch ihre Vereinigung ergeben sie genau den ganzen Körper \(\mathfrak{K}+t\mathfrak{G}\). Das Volumen von \(\mathfrak{K}+t\mathfrak{G}\) erhält danach den Ausdruck
\NFolio{MK25}{209}\[V_0+t\sum F^{(\tau)}+\frac{1}{2}t^2\sum\chi^{(\tau\sigma)}L^{(\tau\sigma)}+\frac{1}{3}t^3\sum\chi^{(\tau\sigma\varrho)}, \tag{159}\]
wo die drei Summen beziehungsweise über alle \emph{verschiedenen} Flächen, Kanten, Ecken des Polyeders \(\mathfrak{K}\) zu erstrecken sind. Durch Vergleichung mit \Go{or-eq-1799-158}{(158)} entsteht danach wieder \(3V_1=\sum F^{(\tau)}\); weiter gewinnen wir, indem wir noch dem Umstande Rechnung tragen, daß jede Kante \(\mathfrak{L}^{(\tau\sigma)}\) zwei Seitenflächen \(\mathfrak{F}^{(\tau)}\) angehört, für \(3V_2\) die Darstellung
\[3V_2=\frac{1}{4}\sum_{\tau}\sum_{\sigma}\chi^{(\tau\sigma)}L^{(\tau\sigma)}\quad(\tau=1,2,\ldots,\nu;\ \sigma=1,2,\ldots,\mu_{\tau}). \tag{160}\]

Den hier entwickelten Ausdruck für das Volumen des Raumes zwischen einer polyedrischen Fläche und einer Parallelfläche zu ihr hat \Sp{Steiner}\Fn{\Sp{Steiner}, Über parallele Flächen, Monatsberichte der Berliner Akademie, 1840, S. 114--118. (Werke, Bd. II, S. 173--176.)} aufgestellt. Nach der Benennung von \Sp{Steiner} würde \(6V_2\) als die „Summe der Kantenkrümmung“ von \(\mathfrak{K}\) anzusprechen sein. Wir können passender, wie an einer späteren Stelle ausgeführt werden soll, den Wert \(\frac{3V_2}{4\pi}\) als den \emph{mittleren Krümmungsradius} von \(\mathfrak{K}\) oder, wie wir sogleich näher erklären werden, als den \emph{mittleren Stützebenenabstand} von \(\mathfrak{K}\) bezeichnen.

\Head{\SecKey{20-s25}\HeadMark{20-h1806}{§ 25. Der mittlere Stützebenenabstand eines konvexen Körpers}§ 25. Der mittlere Stützebenenabstand eines konvexen Körpers.}
Wir wollen uns jetzt zunächst mit der Bildung \(V_2=V(\mathfrak{K},\mathfrak{G},\mathfrak{G})\) in bezug auf einen beliebigen konvexen Bezirk \(\mathfrak{K}\) beschäftigen und den Wert dieser Größe durch die Stützebenenfunktion von \(\mathfrak{K}\) darzustellen suchen.

Zu dem Zwecke haben wir einige Bemerkungen über die Annäherung der Kugel \(\mathfrak{G}\) \((x^2+y^2+z^2\leqq 1)\) durch Polyeder vorauszuschicken. Es bedeute \(\mathfrak{E}\) die Begrenzung von \(\mathfrak{G}\), also die Kugelfläche \(x^2+y^2+z^2=1\). Unter der \emph{Winkeldistanz} zweier Punkte \(\mathfrak{t}\) und \(\mathfrak{t}^{*}\) auf \(\mathfrak{E}\) wollen wir den Winkel (\(\geqq 0\) und \(\leqq\pi\)) der zwei Richtungen von \(\mathfrak{o}\) nach \(\mathfrak{t}\) und von \(\mathfrak{o}\) nach \(\mathfrak{t}^{*}\) verstehen. Ist \(\mathfrak{t}\) ein fester Punkt auf \(\mathfrak{E}\) und \(\vartheta\) irgendein Wert \(>0\) und \(<\pi\), so bildet der Bereich aller Punkte auf \(\mathfrak{E}\), die eine Winkeldistanz \(\leqq\vartheta\) von \(\mathfrak{t}\) haben, eine \emph{Kalotte} von \(\mathfrak{E}\), die wir mit \(\mathfrak{E}(\mathfrak{t},\vartheta)\) bezeichnen, und die sämtlichen Radien von \(\mathfrak{o}\) nach den Punkten dieser Kalotte bilden einen Sektor, den wir \(\mathfrak{G}(\mathfrak{t},\vartheta)\) nennen. Das Volumen dieses Sektors ist \(\frac{2\pi}{3}(1-\cos\vartheta)\). Für einen Wert \(\vartheta<\frac{\pi}{2}\) ist dieser Sektor stets ein konvexer Körper mit \(\mathfrak{o}\) als Eckpunkt, für \(\vartheta=\frac{\pi}{2}\) eine Halbkugel von \(\mathfrak{G}\).

\NFolio{MK25}{210}Bedeutet \(2\vartheta\) einen beliebigen positiven Wert, den wir \(<\frac{\pi}{2}\) annehmen, so können wir auf \(\mathfrak{E}\) eine endliche Anzahl von Punkten \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) derart bestimmen, daß alsdann jeder beliebige Punkt \(\mathfrak{t}\) der Fläche \(\mathfrak{E}\) stets von wenigstens einem dieser \(\nu\) Punkte eine Winkeldistanz \(\leqq 2\vartheta\) besitzt oder, wie wir dafür kurz sagen wollen, daß ganz \(\mathfrak{E}\) von \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) Winkeldistanzen \(\leqq 2\vartheta\) hat. Diese Forderung ist offenbar gleichbedeutend damit, daß die Kalotten \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\), \(\mathfrak{E}(\mathfrak{t}_2,2\vartheta)\), \(\ldots\), \(\mathfrak{E}(\mathfrak{t}_{\nu},2\vartheta)\) zusammen die ganze Fläche \(\mathfrak{E}\) überdecken sollen.

Eine spezielle Methode zur Ermittlung einer solchen Punktreihe \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) auf \(\mathfrak{E}\) ist die folgende. Wir wählen den ersten Punkt \(\mathfrak{t}_1\) beliebig auf \(\mathfrak{E}\), dann den zweiten Punkt \(\mathfrak{t}_2\) auf \(\mathfrak{E}\) außerhalb der Kalotte \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\), dann \(\mathfrak{t}_3\) auf \(\mathfrak{E}\) außerhalb der Kalotten \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\) und \(\mathfrak{E}(\mathfrak{t}_2,2\vartheta)\) usf. Haben wir in solcher Art bereits gewisse Punkte \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\varkappa-1}\) auf \(\mathfrak{E}\) angenommen, so wählen wir, wenn die \(\varkappa-1\) Kalotten \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\), \(\mathfrak{E}(\mathfrak{t}_2,2\vartheta)\), \(\ldots\), \(\mathfrak{E}(\mathfrak{t}_{\varkappa-1},2\vartheta)\) noch nicht die ganze Fläche \(\mathfrak{E}\) überdecken, weiter \(\mathfrak{t}_{\varkappa}\) als einen beliebigen Punkt auf \(\mathfrak{E}\) außerhalb jeder dieser \(\varkappa-1\) Kalotten, also derart, daß alle Winkel
\[\mathfrak{t}_1\mathfrak{o}\mathfrak{t}_{\varkappa},\ \mathfrak{t}_2\mathfrak{o}\mathfrak{t}_{\varkappa},\ \ldots,\ \mathfrak{t}_{\varkappa-1}\mathfrak{o}\mathfrak{t}_{\varkappa}>2\vartheta\]
sind. Die Reihe der Punkte \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\) läßt sich diesen Forderungen gemäß jedenfalls nicht unbegrenzt fortsetzen. Denn sind wir auf dem angegebenen Wege noch zu \(\mathfrak{t}_{\varkappa}\) gelangt und betrachten wir nun die Kalotten \(\mathfrak{E}(\mathfrak{t}_1,\vartheta)\), \(\mathfrak{E}(\mathfrak{t}_2,\vartheta)\), \(\ldots\), \(\mathfrak{E}(\mathfrak{t}_{\varkappa},\vartheta)\) zu der halb so großen Winkeldistanz \(\vartheta\), so haben offenbar irgend zwei dieser letzteren Kalotten niemals einen Punkt miteinander gemein und stoßen daher die dazugehörigen Sektoren \(\mathfrak{G}(\mathfrak{t}_1,\vartheta)\), \(\mathfrak{G}(\mathfrak{t}_2,\vartheta)\), \(\ldots\), \(\mathfrak{G}(\mathfrak{t}_{\varkappa},\vartheta)\) untereinander nur in dem Punkte \(\mathfrak{o}\) zusammen. Diese Sektoren stellen also lauter getrennte Teile der Kugel \(\mathfrak{G}\) vor und muß daher die Summe ihrer Volumina kleiner als das Volumen der ganzen Kugel \(\mathfrak{G}\) sein, d. h. wir haben
\[\EqKey{or-eq-1810-161}\frac{2\pi}{3}\varkappa(1-\cos\vartheta)<\frac{4\pi}{3} \tag{161}\]
und besteht mithin eine obere Grenze für die Zahl \(\varkappa\).

Nach dem angegebenen Prinzipe fortschreitend, müssen wir daher schließlich eine Reihe von Punkten \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) auf \(\mathfrak{E}\) erlangen derart, daß alle Winkel
\[\mathfrak{t}_{\iota}\mathfrak{o}\mathfrak{t}_{\varkappa}>2\vartheta\quad(\iota<\varkappa;\ \iota,\varkappa=1,2,\ldots,\nu)\]
sind, daß aber nunmehr für jeden beliebigen Punkt \(\mathfrak{t}\) auf \(\mathfrak{E}\) stets wenigstens einer von den \(\nu\) Winkeln \(\mathfrak{t}\mathfrak{o}\mathfrak{t}_1\), \(\mathfrak{t}\mathfrak{o}\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}\mathfrak{o}\mathfrak{t}_{\nu}\) sich \(\leqq 2\vartheta\) erweist, oder also, daß in der Tat die Kalotten \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\), \(\mathfrak{E}(\mathfrak{t}_2,2\vartheta)\), \(\ldots\), \(\mathfrak{E}(\mathfrak{t}_{\nu},2\vartheta)\) die ganze Kugelfläche \(\mathfrak{E}\) überdecken. Dabei wird noch \Go{or-eq-1810-161}{(161)} mit \(\varkappa=\nu\) gelten, andererseits aber erfüllen nun die Sektoren \(\mathfrak{G}(\mathfrak{t}_1,2\vartheta)\), \(\mathfrak{G}(\mathfrak{t}_2,2\vartheta)\), \(\ldots\), \NFolio{MK25}{211}\(\mathfrak{G}(\mathfrak{t}_{\nu},2\vartheta)\) die ganze Kugel \(\mathfrak{G}\) und wird daher gleichzeitig
\[\frac{2\pi}{3}\nu(1-\cos 2\vartheta)\geqq\frac{4\pi}{3} \tag{162}\]
statthaben. Da wir \(2\vartheta<\frac{\pi}{2}\) angenommen haben, können dabei \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) nicht sämtlich in einer Ebene durch \(\mathfrak{o}\) gelegen sein.

Denken wir uns jetzt eine endliche Reihe von Punkten \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) auf \(\mathfrak{E}\) irgendwie derart gewählt, daß ganz \(\mathfrak{E}\) von ihr Winkeldistanzen \(\leqq 2\vartheta\) hat. Es seien \(\alpha_{\varkappa}\), \(\beta_{\varkappa}\), \(\gamma_{\varkappa}\) die Koordinaten von \(\mathfrak{t}_{\varkappa}\) \((\varkappa=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu)\). Wir bezeichnen mit \(\{\mathfrak{T}_{\varkappa}\}\) die Tangentialebene an \(\mathfrak{G}\) durch \(\mathfrak{t}_{\varkappa}\), d. i. die Stützebene an \(\mathfrak{G}\) mit der Bedingung
\[\alpha_{\varkappa}x+\beta_{\varkappa}y+\gamma_{\varkappa}z\leqq 1;\]
es sei sodann \(\mathfrak{S}\) der Bereich, der alle diese \(\nu\) Ungleichungen für \(\varkappa=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu\) erfüllt. Dieser Bereich \(\mathfrak{S}\) enthält die Kugel \(\mathfrak{G}\) ganz in sich. Andererseits ist für jeden beliebigen von \(\mathfrak{o}\) verschiedenen Punkt \(\mathfrak{p}(x,y,z)\) stets wenigstens einer der \(\nu\) Winkel \(\mathfrak{p}\mathfrak{o}\mathfrak{t}_{\varkappa}\leqq 2\vartheta\), somit die zugehörige Größe
\[\alpha_{\varkappa}x+\beta_{\varkappa}y+\gamma_{\varkappa}z\geqq\cos 2\vartheta\sqrt{x^2+y^2+z^2},\]
und befindet sich danach \(\mathfrak{S}\) ganz in der Kugel \(\frac{1}{\cos 2\vartheta}\mathfrak{G}\) mit \(\mathfrak{o}\) als Mittelpunkt vom Radius \(\frac{1}{\cos 2\vartheta}\), ist also ganz im Endlichen gelegen und stellt demnach ein konvexes Polyeder mit den \(\nu\) extremen Stützebenen \(\{\mathfrak{T}_{\varkappa}\}\) vor. Wir bezeichnen mit \(\mathfrak{T}_{\varkappa}\) die Seitenfläche von \(\mathfrak{S}\) in der Ebene \(\{\mathfrak{T}_{\varkappa}\}\), mit \(T_{\varkappa}\) den Flächeninhalt dieser Seitenfläche. Die Pyramide \(\mathfrak{o}\mathfrak{T}_{\varkappa}\) mit \(\mathfrak{o}\) als Spitze und \(\mathfrak{T}_{\varkappa}\) als Basis hat mit der Kugelfläche \(\mathfrak{E}\) eine gewisse Partie \(\mathfrak{E}_{\varkappa}\) gemein, die aus allen den Punkten \(\alpha\), \(\beta\), \(\gamma\) auf \(\mathfrak{E}\) besteht, für welche \(\alpha_{\varkappa}\alpha+\beta_{\varkappa}\beta+\gamma_{\varkappa}\gamma\) dem Betrage nach\Sic{103} nicht kleiner ist als irgendeiner der \(\nu-1\) anderen Ausdrücke \(\alpha_{\iota}\alpha+\beta_{\iota}\beta+\gamma_{\iota}\gamma\) \((\iota\neq\varkappa)\), für welche also die Winkeldistanz von \(\mathfrak{t}_{\varkappa}\) nicht größer ist als die Winkeldistanz von irgendeinem der \(\nu-1\) anderen Punkte \(\mathfrak{t}_{\iota}\) \((\iota\neq\varkappa)\). Mit \(\mathfrak{G}\) hat sodann \(\mathfrak{o}\mathfrak{T}_{\varkappa}\) ein Gebiet \(\mathfrak{G}_{\varkappa}\) gemein, das aus allen Radien von \(\mathfrak{o}\) nach den Punkten von \(\mathfrak{E}_{\varkappa}\) besteht. Das Volumen dieser Kugelpyramide \(\mathfrak{G}_{\varkappa}\), die einen konvexen Körper vorstellt, setzen wir \(=\frac{1}{3}\mathfrak{O}_{\varkappa}\) und nennen alsdann \(\mathfrak{O}_{\varkappa}\) die Oberfläche von \(\mathfrak{E}_{\varkappa}\). Da \(\mathfrak{G}_{\varkappa}\) jedenfalls ganz in dem Sektor \(\mathfrak{G}(\mathfrak{t}_{\varkappa},2\vartheta)\) enthalten ist, wird
\[\frac{1}{3}\mathfrak{O}_{\varkappa}\leqq\frac{2\pi}{3}(1-\cos 2\vartheta)\]
sein.

Die \(\nu\) Pyramiden \(\mathfrak{o}\mathfrak{T}_{\varkappa}\) \((\varkappa=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu)\) setzen das ganze Polyeder \(\mathfrak{S}\) und dementsprechend die \(\nu\) Kugelpyramiden \(\mathfrak{G}_{\varkappa}\) die ganze Kugel \(\mathfrak{G}\) zusammen; danach gilt
\NFolio{MK25}{212}\[\EqKey{or-eq-1813-163}\frac{1}{3}(\mathfrak{O}_1+\mathfrak{O}_2+\cdots+\mathfrak{O}_{\nu})=\frac{4\pi}{3}. \tag{163}\]
Da \(\mathfrak{o}\mathfrak{T}_{\varkappa}\) den Bereich \(\mathfrak{G}_{\varkappa}\) enthält und selbst ganz in \(\frac{1}{\cos 2\vartheta}\mathfrak{G}_{\varkappa}\) enthalten ist, haben wir
\[\EqKey{or-eq-1813-164}\frac{1}{3}\mathfrak{O}_{\varkappa}\leqq\frac{1}{3}T_{\varkappa}\leqq\frac{1}{3\cos^3 2\vartheta}\mathfrak{O}_{\varkappa}. \tag{164}\]

Jetzt bedeute \(H(\alpha,\beta,\gamma)\) irgendeine Funktion, welche für alle Punkte \(\alpha\), \(\beta\), \(\gamma\) auf \(\mathfrak{E}\) definiert und auf \(\mathfrak{E}\) stetig ist. Zu einer beliebig angenommenen positiven Größe \(\varepsilon\) können wir dann stets einen Winkel \(2\vartheta\left(<\frac{\pi}{2}\right)\) derart bestimmen, daß für je zwei Punkte \(\alpha\), \(\beta\), \(\gamma\) und \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) auf \(\mathfrak{E}\), deren Winkeldistanz \(\leqq 2\vartheta\) ist, immer
\[\EqKey{or-eq-1814-165}|H(\alpha^{*},\beta^{*},\gamma^{*})-H(\alpha,\beta,\gamma)|\leqq\varepsilon \tag{165}\]
wird. Wir ermitteln hierauf irgendeine Punktreihe \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) auf \(\mathfrak{E}\), von der ganz \(\mathfrak{E}\) Winkeldistanzen \(\leqq 2\vartheta\) hat, und stellen für sie den Ausdruck
\[\EqKey{or-eq-1814-166}H_{\mathfrak{S}}=\frac{1}{4\pi}\sum H(\alpha_{\varkappa},\beta_{\varkappa},\gamma_{\varkappa})\mathfrak{O}_{\varkappa}\quad(\varkappa=1,2,\ldots,\nu) \tag{166}\]
her, indem wir dabei die Zeichen \(\alpha_{\varkappa}\), \(\beta_{\varkappa}\), \(\gamma_{\varkappa}\), \(\mathfrak{O}_{\varkappa}\), wie oben erklärt, verwenden. Ist nun \(\mathfrak{t}_1^{*}\), \(\mathfrak{t}_2^{*}\), \(\ldots\), \(\mathfrak{t}_{\nu^{*}}^{*}\) irgendeine zweite Punktreihe auf \(\mathfrak{E}\), von der ebenfalls ganz \(\mathfrak{E}\) Winkeldistanzen \(\leqq 2\vartheta\) hat, so entsteht durch Vereinigung sämtlicher verschiedener Punkte aus den beiden Reihen stets wieder eine Punktreihe auf \(\mathfrak{E}\) von demselben Charakter. Daraus entnehmen wir leicht mit Rücksicht auf \Go{or-eq-1814-165}{(165)} und \Go{or-eq-1813-163}{(163)}, daß der zu \Go{or-eq-1814-166}{(166)} entsprechende Ausdruck für die zweite Punktreihe von dem Ausdrucke \Go{or-eq-1814-166}{(166)} selbst subtrahiert eine Differenz ergibt, deren Betrag jedenfalls \(\leqq 2\varepsilon\) ist. Danach konvergiert der Ausdruck \(H_{\mathfrak{S}}\), wenn wir den Winkel \(\vartheta\) nach Null abnehmen lassen, nach einer bestimmten Grenze, die wir \(H_{\mathfrak{G}}\) schreiben. Diese Grenze nennen wir das \emph{Oberflächenintegral \(\frac{1}{4\pi}\int H(\alpha,\penalty300 \beta,\penalty300 \gamma)\,d\omega\) über die Kugelfläche \(\mathfrak{E}\)} oder auch den \emph{Mittelwert der Funktion \(H(\alpha,\beta,\gamma)\) für alle möglichen Richtungen \(\alpha\), \(\beta\), \(\gamma\)}, wobei wir in Betracht ziehen, daß für \(H(\alpha,\beta,\gamma)=1\) auch \(H_{\mathfrak{S}}\) konstant \(=1\) ist. Von dem Faktor \(d\omega\) sprechen wir als dem \emph{Flächenelement} von \(\mathfrak{E}\) an der Stelle \(\alpha\), \(\beta\), \(\gamma\).

Es bedeute jetzt \(\mathfrak{K}\) einen beliebigen konvexen Bezirk und \(H(u,v,w)\) dessen Stützebenenfunktion; ferner sei \(R\) das Maximum von \(H(\alpha,\beta,\gamma)\) für die Punkte \(\alpha\), \(\beta\), \(\gamma\) auf \(\mathfrak{E}\). Für je zwei Punkte \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) und \(\alpha\), \(\beta\), \(\gamma\) auf \(\mathfrak{E}\) mit einer Winkeldistanz \(\leqq 2\vartheta\) ist die geradlinige Distanz \(\leqq 2\sin\vartheta\) und folgt daher (vgl. die Formel \Go{or-eq-1458-2}{(2)} in \Go{or-20-s3}{§ 3}) stets
\[|H(\alpha^{*},\beta^{*},\gamma^{*})-H(\alpha,\beta,\gamma)|\leqq 2R\sin\vartheta. \tag{167}\] \NFolio{MK25}{213}Die Funktion \(H(\alpha,\beta,\gamma)\) ist also auf \(\mathfrak{E}\) stetig. Den Mittelwert \(H_{\mathfrak{G}}\) von \(H(\alpha,\beta,\gamma)\) für alle möglichen Richtungen \(\alpha\), \(\beta\), \(\gamma\) bezeichnen wir als den \emph{mittleren Stützebenenabstand} des konvexen Bezirks \(\mathfrak{K}\).

Denken wir uns jetzt zu einem Winkel \(2\vartheta<\frac{\pi}{2}\) irgendwie eine Punktreihe \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) auf \(\mathfrak{E}\) konstruiert, von der ganz \(\mathfrak{E}\) Winkeldistanzen \(\leqq 2\vartheta\) hat und dazu wie oben das Polyeder \(\mathfrak{S}\) gebildet; dabei enthält \(\mathfrak{S}\) die Kugel \(\mathfrak{G}\) und ist selbst ganz in \(\frac{1}{\cos 2\vartheta}\mathfrak{G}\) enthalten. Nach dem Satze in \Go{or-eq-1766-133}{(133)} haben wir demzufolge
\[\EqKey{or-eq-1816-168}V(\mathfrak{K},\mathfrak{G},\mathfrak{G})\leqq V(\mathfrak{K},\mathfrak{S},\mathfrak{S})\leqq\frac{1}{\cos^2 2\vartheta}V(\mathfrak{K},\mathfrak{G},\mathfrak{G}). \tag{168}\]
Stellen wir nun \(V(\mathfrak{S},\mathfrak{S},\mathfrak{K})\) gemäß der Formel \Go{or-eq-1773-135}{(135)} dar und ziehen die Ungleichungen \Go{or-eq-1813-164}{(164)} heran, so erhalten wir unter Verwendung der Abkürzung \Go{or-eq-1814-166}{(166)}:
\[\EqKey{or-eq-1816-169}\frac{4\pi}{3}H_{\mathfrak{S}}\leqq V(\mathfrak{S},\mathfrak{S},\mathfrak{K})\leqq\frac{4\pi}{3\cos^3 2\vartheta}H_{\mathfrak{S}}. \tag{169}\]
Die beiden Formeln \Go{or-eq-1816-168}{(168)} und \Go{or-eq-1816-169}{(169)} zusammen führen dazu, daß für den Betrag der Differenz \(V(\mathfrak{K},\mathfrak{G},\mathfrak{G})-\frac{4\pi}{3}H_{\mathfrak{G}}\) eine obere Grenze besteht, deren Größe nach Null konvergiert, wenn wir \(\vartheta\) nach Null abnehmen lassen. Da nun diese Differenz von \(\vartheta\) gar nicht abhängt, kommen wir damit zu dem Satze:

Für einen konvexen Bezirk \(\mathfrak{K}\) ist \(V_2=V(\mathfrak{K},\mathfrak{G},\mathfrak{G})\) gleich dem \(\frac{4\pi}{3}\)-fachen des mittleren Stützebenenabstands von \(\mathfrak{K}\), also
\[\EqKey{or-eq-1817-170}\frac{3}{4\pi}V_2=\frac{1}{4\pi}\int H(\alpha,\beta,\gamma)\,d\omega. \tag{170}\]

Vermöge dieser Darstellung erkennen wir insbesondere, daß, wenn ein konvexer Bezirk \(\mathfrak{K}\) ganz in einem anderen konvexen Bezirk \(\mathfrak{K}^{*}\) enthalten ist, stets
\[\EqKey{or-eq-1818-171}V(\mathfrak{K},\mathfrak{G},\mathfrak{G})<V(\mathfrak{K}^{*},\mathfrak{G},\mathfrak{G}) \tag{171}\]
gilt.

Nehmen wir für \(\mathfrak{K}\) in \Go{or-eq-1817-170}{(170)} beispielsweise eine Strecke \(\mathfrak{D}_0\) von der Länge 1, die einen Durchmesser von \(\frac{1}{2}\mathfrak{G}\) bildet, also zwei Punkte \(-\frac{1}{2}\alpha_0\), \(-\frac{1}{2}\beta_0\), \(-\frac{1}{2}\gamma_0\) und \(\frac{1}{2}\alpha_0\), \(\frac{1}{2}\beta_0\), \(\frac{1}{2}\gamma_0\) auf \(\frac{1}{2}\mathfrak{E}\) verbindet, so besteht der Körper \(\mathfrak{D}_0+t\mathfrak{G}\) aus dem geraden Kreiszylinder, dessen Achse \(\mathfrak{D}_0\) ist und dessen Grundflächen Kreisflächen vom Radius \(t\) sind und zwei auf diesen Grundflächen aufgesetzten Halbkugeln. Das Volumen dieses Körpers ist \(\pi t^2+\frac{4\pi}{3}t^3\), also für ihn \(3V_2=\pi\), andererseits haben wir hier \(H(\alpha,\beta,\gamma)=\frac{1}{2}|\alpha\alpha_0+\beta\beta_0+\gamma\gamma_0|\) und entsteht demnach
\[\EqKey{or-eq-1819-172}\frac{1}{2}=\frac{1}{4\pi}\int|\alpha\alpha_0+\beta\beta_0+\gamma\gamma_0|\,d\omega. \tag{172}\]

\NFolio{MK25}{214}Da \(\mathfrak{G}\) den Nullpunkt als Mittelpunkt hat, besitzt derjenige konvexe Bezirk \(\mathfrak{K}^{(-)}\), der zu einem gegebenen konvexen Bezirk \(\mathfrak{K}\) in bezug auf den Nullpunkt symmetrisch ist, die gleiche Invariante \(V_2\) wie \(\mathfrak{K}\). Verwandeln wir in \Go{or-eq-1817-170}{(170)} \(\alpha\), \(\beta\), \(\gamma\) und\Sic{104} \(-\alpha\), \(-\beta\), \(-\gamma\) und addieren die entstehende Formel zu \Go{or-eq-1817-170}{(170)}, so erhalten wir
\[\EqKey{or-eq-1820-173}\frac{3}{4\pi}V_2=\frac{1}{8\pi}\int(H(\alpha,\beta,\gamma)+H(-\alpha,-\beta,-\gamma))\,d\omega. \tag{173}\]

Die Summe \(H(\alpha,\penalty300 \beta,\penalty300 \gamma)+H(-\alpha,\penalty300 -\beta,\penalty300 -\gamma)\) hierin bedeutet den gegenseitigen Abstand der zwei parallelen Stützebenen an \(\mathfrak{K}\) mit den äußeren Normalen \(\alpha\), \(\beta\), \(\gamma\) und \(-\alpha\), \(-\beta\), \(-\gamma\), die \emph{Breite} von \(\mathfrak{K}\) in der Richtung \((\alpha,\beta,\gamma)\). Denken wir uns jetzt den Bezirk \(\mathfrak{K}\) als Körper, also alle seine Breiten \(>0\). Sind \(\mathfrak{p}\) und \(\mathfrak{q}\) zwei Punkte von \(\mathfrak{K}\) in den Stützebenen an \(\mathfrak{K}\) mit den Normalen \(\alpha\), \(\beta\), \(\gamma\) und \(-\alpha\), \(-\beta\), \(-\gamma\), so ist die Länge der sie verbindenden Strecke \(\mathfrak{p}\mathfrak{q}\) mindestens so groß wie die Breite von \(\mathfrak{K}\) in der Richtung und gilt daher mit Rücksicht auf das Resultat bei \Go{or-eq-1819-172}{(172)} und auf \Go{or-eq-1758-126}{(126)}:
\[\frac{3}{4\pi}V(\mathfrak{p}\mathfrak{q},\mathfrak{G},\mathfrak{G})\geqq\frac{1}{4}(H(\alpha,\beta,\gamma)+H(-\alpha,-\beta,-\gamma)).\]
Andererseits ist diese Strecke \(\mathfrak{p}\mathfrak{q}\) ganz in \(\mathfrak{K}\) enthalten und haben wir daher gemäß \Go{or-eq-1818-171}{(171)}
\[\frac{3}{4\pi}V(\mathfrak{K},\mathfrak{G},\mathfrak{G})>\frac{3}{4\pi}V(\mathfrak{p}\mathfrak{q},\mathfrak{G},\mathfrak{G}),\]
so daß stets
\[\frac{3}{4\pi}V_2>\frac{1}{4}(H(\alpha,\beta,\gamma)+H(-\alpha,-\beta,-\gamma)) \tag{174}\]
sein wird. Denken wir uns den Nullpunkt der Koordinaten mit dem Schwerpunkte von \(\mathfrak{K}\) zusammenfallend, so gilt nach \Go{or-eq-1784-143}{(143)} immer
\[H(-\alpha,-\beta,-\gamma)\geqq\frac{1}{3}H(\alpha,\beta,\gamma)\]
und daher
\[\frac{3}{4\pi}V_2>\frac{1}{3}H(\alpha,\beta,\gamma). \tag{175}\]
Insbesondere wird danach das Maximum von \(H(\alpha,\beta,\gamma)\), d. i. der Radius \(R\) der kleinsten, den Körper \(\mathfrak{K}\) ganz enthaltenden Kugel mit dem Schwerpunkte von \(\mathfrak{K}\) als Mittelpunkt stets \(<\frac{9}{4\pi}V_2\) sein. Ist \(\mathfrak{K}\) speziell ein Körper mit dem Nullpunkt als Mittelpunkt, so besteht allgemein
\[H(-\alpha,-\beta,-\gamma)=H(\alpha,\beta,\gamma)\]
und ist daher
\[R<\frac{3}{2\pi}V_2.\]

Andererseits ist aus \Go{or-eq-1820-173}{(173)} unmittelbar ersichtlich, daß die größte vorhandene Breite von \(\mathfrak{K}\) sicher \(\geqq\frac{3}{2\pi}V_2\) ist und hier nur das Gleichheitszeichen \NFolio{MK25}{215}statthat, wenn alle Breiten von \(\mathfrak{K}\) untereinander gleich sind, und aus \Go{or-eq-1817-170}{(170)} folgt, daß gewiß \(R\geqq\frac{3}{4\pi}V_2\) ist und hier das Gleichheitszeichen nur gilt, wenn \(\mathfrak{K}\) eine Kugel vorstellt.

\Head{\SecKey{20-s26}\HeadMark{20-h1823}{§ 26. Die Oberfläche eines konvexen Körpers als das Vierfache des arithmetischen Mittels seiner Projektionen}§ 26. Die Oberfläche eines konvexen Körpers als das Vierfache des arithmetischen Mittels seiner Projektionen.}
Es sei \(\mathfrak{K}\) ein konvexer Körper mit der Stützebenenfunktion \(H(u,v,w)\). Für jeden Punkt \(x\), \(y\), \(z\) aus \(\mathfrak{K}\) genügen die Werte \(x\), \(y\) den Bedingungen
\[\EqKey{or-eq-1824-176}ux+vy\leqq H(u,v,0) \tag{176}\]
für alle möglichen Wertsysteme \(u\), \(v\). Umgekehrt, ist \(a\), \(b\) ein spezielles System, wofür stets \(H(u,v,0)-au-bv\geqq 0\) ausfällt, so läßt sich nach den Ausführungen in \Go{or-20-s10}{§ 10} immer eine Konstante \(c\) derart bestimmen, daß auch \(H(u,v,w)-au-bv-cw\geqq 0\) für beliebige Werte \(u\), \(v\), \(w\) gilt, und alsdann ist der Punkt mit den Koordinaten \(a\), \(b\), \(c\) ein Punkt aus \(\mathfrak{K}\). Den durch die sämtlichen Ungleichungen \Go{or-eq-1824-176}{(176)} definierten Bereich \(\mathfrak{F}\) in der \(xy\)-Ebene, ein gewisses Oval in dieser Ebene, bezeichnen wir danach als die (orthogonale) \emph{Projektion} des Körpers \(\mathfrak{K}\) auf die \(xy\)-Ebene. Wir wollen jetzt den Flächeninhalt \(F\) dieses Ovals \(\mathfrak{F}\) als ein gemischtes Volumen darstellen.

Es bedeute \(\mathfrak{C}\) die Strecke von der Länge 1, die vom Punkte \(0\), \(0\), \(-\frac{1}{2}\) nach dem Punkte \(0\), \(0\), \(\frac{1}{2}\) führt und betrachten wir den Körper \(\mathfrak{K}+t\mathfrak{C}\), wobei wir uns den Parameter \(t>H(0,\penalty300 0,\penalty300 1)+H(0,\penalty300 0,\penalty300 -1)=t_0\) denken. Für jeden Punkt \(a\), \(b\), \(c\) in \(\mathfrak{K}\) ist \(-H(0,\penalty300 0,\penalty300 -1)\leqq c\leqq H(0,\penalty300 0,\penalty300 1)\). Während \(a\), \(b\), \(c\) den Körper \(\mathfrak{K}\) beschreibt, wird der Körper \(\mathfrak{K}+t\mathfrak{C}\) von der Gesamtheit aller daraus abzuleitenden Punkte \(a\), \(b\), \(z\) erzeugt, für welche \(-\frac{t}{2}\leqq z-c\leqq\frac{t}{2}\) gilt. Dabei verbleibt nun bei jedem beliebigen Systeme \(a\), \(b\) aus \(\mathfrak{F}\) die Koordinate \(z\) stets in den Grenzen
\[-\frac{t}{2}-H(0,0,-1)\leqq z\leqq\frac{t}{2}+H(0,0,1),\]
und andererseits wird, zufolge unserer Voraussetzung über \(t\), dabei \(z\) jedesmal zum mindesten alle Werte des Intervalls
\[-\frac{t}{2}+H(0,0,1)\leqq z\leqq\frac{t}{2}-H(0,0,-1)\]
annehmen. Damit haben wir hier zwei gerade Zylinder mit \(\mathfrak{F}\) als Querschnitt und Höhen \(=t\pm t_0\) erlangt, von denen der erste den Körper \(\mathfrak{K}+t\mathfrak{C}\) enthält, der zweite ganz in diesem Körper enthalten ist und finden wir danach das Volumen von \(\mathfrak{K}+t\mathfrak{C}\) einerseits \(\leqq(t+t_0)F\), andererseits \(\geqq(t-t_0)F\). Stellen wir dieses Resultat mit dem Ausdrucke zusammen, der für dieses Volumen gemäß \Go{or-eq-1771-134}{(134)} besteht, und lassen wir \(t\) über jede \NFolio{MK25}{216}Grenze hinauswachsen, so erkennen wir, daß \(V(\mathfrak{C},\mathfrak{C},\mathfrak{C})=0\), \(3V(\mathfrak{K},\mathfrak{C},\mathfrak{C})=0\), \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{C})=F\) ist.

In ganz analoger Weise können wir die (orthogonale) Projektion des Körpers \(\mathfrak{K}\) auf eine Ebene \(\alpha x+\beta y+\gamma z=0\) mit einer beliebigen Richtung \((\alpha,\beta,\gamma)\) als Normale definieren. Wir brauchen nur eine orthogonale Koordinatentransformation heranzuziehen, wobei die neue dritte Achse in jene Richtung \((\alpha,\beta,\gamma)\) fällt. Die betreffende Projektion, die ein Oval in jener Ebene wird, nennen wir \(\mathfrak{F}(\alpha,\beta,\gamma)\) und ihren Flächeninhalt \(F(\alpha,\beta,\gamma)\); wir finden alsdann, wenn \(\mathfrak{r}\) den Punkt mit den Koordinaten \(\alpha\), \(\beta\), \(\gamma\) und \((\mathfrak{o}\mathfrak{r})\) die Strecke von \(\mathfrak{o}\) nach \(\mathfrak{r}\) bedeutet, jedesmal
\[3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{r}))=F(\alpha,\beta,\gamma). \tag{177}\]

Wir definieren nun eine Funktion \(F(u,v,w)\) für alle möglichen reellen Werte von \(u\), \(v\), \(w\), indem wir, wenn \(t>0\) ist, allgemein
\[F(t\alpha,t\beta,t\gamma)=tF(\alpha,\beta,\gamma) \tag{178}\]
festsetzen und zudem noch \(F(0,0,0)=0\) nehmen. Bedeutet \(\mathfrak{s}\) den Punkt mit den Koordinaten \(u\), \(v\), \(w\) und \((\mathfrak{o}\mathfrak{s})\) die Strecke von \(\mathfrak{o}\) nach \(\mathfrak{s}\), bzw. wenn \(\mathfrak{s}\) mit \(\mathfrak{o}\) identisch ist, diesen Punkt allein, so haben wir alsdann stets
\[\EqKey{or-eq-1827-179}3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s}))=F(u,v,w). \tag{179}\]

Auf Grund dieser Formel können wir jetzt allgemein die Ungleichung
\[\EqKey{or-eq-1828-180}F(u_1,v_1,w_1)+F(u_2,v_2,w_2)\geqq F(u_1+u_2,v_1+v_2,w_1+w_2) \tag{180}\]
erweisen. In der Tat, es seien \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}\) die Punkte mit den Koordinaten \(u_1\), \(v_1\), \(w_1\); \(u_2\), \(v_2\), \(w_2\) und \(u_1+u_2\), \(v_1+v_2\), \(w_1+w_2\). Der im Sinne von \Go{or-20-s17}{§ 17} aus \((\mathfrak{o}\mathfrak{s}_1)\) und \((\mathfrak{o}\mathfrak{s}_2)\) durch Addition hervorgehende Bereich bedeutet dann das Parallelogramm mit den Ecken \(\mathfrak{o}\), \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}\) und enthält daher jedenfalls den Bereich \((\mathfrak{o}\mathfrak{s})\) ganz in sich; nach \Go{or-eq-1766-133}{(133)} ist deshalb
\[3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s}_1)+(\mathfrak{o}\mathfrak{s}_2))\geqq 3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s})),\]
während die linke Seite hier sich nach \Go{or-eq-1758-127}{(127)}
\[=3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s}_1))+3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s}_2))\]
ergibt. Diese Umstände in Verbindung mit \Go{or-eq-1827-179}{(179)} führen sofort zur Ungleichung \Go{or-eq-1828-180}{(180)}.

Ferner gilt, da allgemein je zwei Projektionen \(\mathfrak{F}(-\alpha,-\beta,-\gamma)\) und \(\mathfrak{F}(\alpha,\beta,\gamma)\) identisch sind, immer \(F(-u,\penalty300 -v,\penalty300 -w)=F(u,\penalty300 v,\penalty300 w)\).

Nach ihren hier entwickelten Eigenschaften stellt nun \(F(u,v,w)\) die Stützebenenfunktion eines gewissen konvexen Körpers \(\mathfrak{L}\) mit dem Nullpunkte als Mittelpunkt dar, den wir den \emph{Körper der Projektionen} von \(\mathfrak{K}\) nennen wollen. Ersetzen wir \(\mathfrak{K}\) durch \(t\mathfrak{K}\), wobei \(t>0\) ist, so geht \(\mathfrak{L}\) in \(t^2\mathfrak{L}\) über; unterwerfen wir \(\mathfrak{K}\) einer Translation, so bleibt \(\mathfrak{L}\) unverändert. Wir werden jetzt zeigen, daß die Oberfläche des Körpers \(\mathfrak{K}\) gleich dem Vierfachen des mittleren Stützebenenabstandes von \(\mathfrak{L}\) ist.

\NFolio{MK25}{217}Betrachten wir zunächst den Fall, daß \(\mathfrak{K}\) ein Polyeder ist; es besitze \(\mathfrak{K}\) dabei \(\nu\) Seitenflächen \(\mathfrak{F}_{\tau}\) \((\tau=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu)\) und es sei \((\alpha_{\tau},\beta_{\tau},\gamma_{\tau})\) die äußere Normale und \(F_{\tau}\) der Flächeninhalt von \(\mathfrak{F}_{\tau}\). Die Oberfläche von \(\mathfrak{K}\) wird definiert durch
\[\mathfrak{O}=3V(\mathfrak{K},\mathfrak{K},\mathfrak{G})=F_1+F_2+\cdots+F_{\nu}. \tag{181}\]
Fassen wir die orthogonale Projektion von \(\mathfrak{K}\) auf irgendeine Ebene \(\alpha x+\beta y+\gamma z=0\) ins Auge, so trifft eine auf dieser Ebene senkrechte Gerade durch einen beliebigen inwendigen Punkt dieser Projektion \(\mathfrak{F}(\alpha,\beta,\gamma)\) die Begrenzung von \(\mathfrak{K}\) in zwei Punkten, einmal in einem Punkte einer solchen Seitenfläche \(\mathfrak{F}_{\tau}\), für die \(\alpha\alpha_{\tau}+\beta\beta_{\tau}+\gamma\gamma_{\tau}>0\) ausfällt, und dann in einem Punkte einer solchen Seitenfläche \(\mathfrak{F}_{\tau}\), für die der entsprechende Ausdruck \(<0\) ausfällt, und infolgedessen ergibt sich der doppelte Flächeninhalt jener Projektion
\[2F(\alpha,\beta,\gamma)=\sum_{\tau}|\alpha\alpha_{\tau}+\beta\beta_{\tau}+\gamma\gamma_{\tau}|F_{\tau}\quad(\tau=1,2,\ldots,\nu). \tag{182}\]
Mit Benutzung von \Go{or-eq-1819-172}{(172)} finden wir daraus den mittleren Stützebenenabstand des Körpers \(\mathfrak{L}\):
\[\frac{1}{4\pi}\int F(\alpha,\beta,\gamma)\,d\omega=\frac{1}{4}\sum_{\tau}F_{\tau}=\frac{1}{4}\mathfrak{O},\]
also die Relation
\[\EqKey{or-eq-1831-183}\frac{3}{4\pi}V(\mathfrak{L},\mathfrak{G},\mathfrak{G})=\frac{3}{4}V(\mathfrak{K},\mathfrak{K},\mathfrak{G}). \tag{183}\]

Diese Beziehung können wir jetzt leicht auf einen beliebigen konvexen Körper \(\mathfrak{K}\) ausdehnen, indem wir folgende Bemerkung verwenden: Es seien \(\mathfrak{K}\), \(\mathfrak{K}^{*}\) zwei konvexe Körper, \(\mathfrak{L}\), \(\mathfrak{L}^{*}\) die Körper der Projektionen von \(\mathfrak{K}\), bzw. von \(\mathfrak{K}^{*}\) und \(H\), \(H^{*}\), \(F\), \(F^{*}\) die Stützebenenfunktionen von \(\mathfrak{K}\), \(\mathfrak{K}^{*}\), \(\mathfrak{L}\), \(\mathfrak{L}^{*}\). Ist der Körper \(\mathfrak{K}\) ganz im Körper \(\mathfrak{K}^{*}\) enthalten, so leuchtet ein, daß auch die Projektion von \(\mathfrak{K}\) auf irgendeine Ebene \(\alpha x+\beta y+\gamma z=0\) stets ganz in der Projektion von \(\mathfrak{K}^{*}\) auf diese Ebene enthalten sein und infolgedessen stets \(F(\alpha,\penalty300 \beta,\penalty300 \gamma)\leqq F^{*}(\alpha,\penalty300 \beta,\penalty300 \gamma)\) und mithin auch \(\mathfrak{L}\) in \(\mathfrak{L}^{*}\) enthalten sein wird. Wir können noch hinzufügen, daß, wenn dabei \(\mathfrak{K}\) und \(\mathfrak{K}^{*}\) verschieden sind, auch \(\mathfrak{L}\) und \(\mathfrak{L}^{*}\) nicht identisch sein können. Denn es läßt sich dann gewiß eine solche Richtung \((\alpha_0,\beta_0,\gamma_0)\) angeben, für die \(H(\alpha_0,\penalty300 \beta_0,\penalty300 \gamma_0)<H^{*}(\alpha_0,\penalty300 \beta_0,\penalty300 \gamma_0)\) ist. Wählen wir nun für \((\alpha,\beta,\gamma)\) irgendeine zu \((\alpha_0,\beta_0,\gamma_0)\) orthogonale Richtung, so erweisen sich die orthogonalen Projektionen von \(\mathfrak{K}\) und von \(\mathfrak{K}^{*}\) auf die Ebene \(\alpha x+\beta y+\gamma z=0\) in dieser als zwei Ovale mit verschiedenen Stützgeradenfunktionen und muß deshalb \(F(\alpha,\penalty300 \beta,\penalty300 \gamma)<F^{*}(\alpha,\penalty300 \beta,\penalty300 \gamma)\) sein.

Ist jetzt \(\mathfrak{K}\) ein beliebiger konvexer Körper und kein Polyeder, so greifen wir einen inneren Punkt \(\mathfrak{k}\) von \(\mathfrak{K}\) beliebig heraus und können dann zu jeder positiven Größe \(\varepsilon\) ein Polyeder \(\mathfrak{K}^{*}\) derart bestimmen, daß \(\mathfrak{K}\) \NFolio{MK25}{218}ganz in \(\mathfrak{K}^{*}\) enthalten ist und andererseits das Polyeder \(\frac{1}{1+\varepsilon}\mathfrak{K}^{*}+\frac{\varepsilon}{1+\varepsilon}\mathfrak{k}\) ganz enthält. Bezeichnen wir mit \(\mathfrak{L}^{*}\) den Körper der Projektionen von \(\mathfrak{K}^{*}\), so ist dann jedesmal \(\mathfrak{L}\) in \(\mathfrak{L}^{*}\) enthalten und enthält andererseits den Körper \(\frac{1}{(1+\varepsilon)^2}\mathfrak{L}^{*}\). Wir haben mithin
\[\frac{3}{4\pi}V(\mathfrak{L}^{*},\mathfrak{G},\mathfrak{G})\geqq\frac{3}{4\pi}V(\mathfrak{L},\mathfrak{G},\mathfrak{G})\geqq\frac{3}{4(1+\varepsilon)^2\pi}V(\mathfrak{L}^{*},\mathfrak{G},\mathfrak{G}),\]
während zugleich
\[\frac{3}{4}V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{G})\geqq\frac{3}{4}V(\mathfrak{K},\mathfrak{K},\mathfrak{G})\geqq\frac{3}{4(1+\varepsilon)^2}V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{G})\]
sein wird. Nun wissen wir bereits, da \(\mathfrak{K}^{*}\) ein Polyeder ist, daß in diesen beiden Reihen bzw. die an erster und die an dritter Stelle aufgeführten Glieder miteinander übereinstimmen. Indem wir die Größe \(\varepsilon\) nach Null abnehmen lassen, erhalten wir alsdann die Formel \Go{or-eq-1831-183}{(183)} auch für den Körper \(\mathfrak{K}\). Die damit allgemein festgestellte Formel
\[\EqKey{or-eq-1833-184}\frac{1}{4}\mathfrak{O}=\frac{1}{4\pi}\int F(\alpha,\beta,\gamma)\,d\omega \tag{184}\]
sprechen wir kurz in folgender Weise aus:

Die Oberfläche eines konvexen Körpers ist gleich dem Vierfachen des arithmetischen Mittels der Querschnitte aller dem Körper umbeschriebenen Zylinder.

Aus dieser Darstellung der Oberfläche eines konvexen Körpers ersehen wir mit Rücksicht auf die bei \Go{or-eq-1818-171}{(171)} gemachte Bemerkung insbesondere sofort, daß, wenn ein konvexer Körper \(\mathfrak{K}\) in einem anderen konvexen Körper \(\mathfrak{K}^{*}\) enthalten ist, stets die Oberfläche von \(\mathfrak{K}\) wirklich kleiner als die Oberfläche von \(\mathfrak{K}^{*}\) ist.

Bringen wir die am Schlusse von \Go{or-20-s25}{§ 25} für Körper mit Mittelpunkt gefundenen Ungleichungen \(\frac{3}{2\pi}V_2>R\geqq\frac{3}{4\pi}V_2\) auf den oben betrachteten Körper \(\mathfrak{L}\) in Anwendung, so ergibt sich, daß das Maximum von \(F(\alpha,\beta,\gamma)\) noch \(<\frac{1}{2}\mathfrak{O}\) und andererseits \(\geqq\frac{1}{4}\mathfrak{O}\) ist. Für einen konvexen Körper \(\mathfrak{K}\) mit der Oberfläche \(\mathfrak{O}\) besitzt danach jede Projektion einen Flächeninhalt \(<\frac{1}{2}\mathfrak{O}\) und gibt es stets solche Projektionen, bei welchen der Flächeninhalt \(\geqq\frac{1}{4}\mathfrak{O}\) ist.

Durch die Relation \Go{or-eq-1819-172}{(172)} finden wir überhaupt für eine beliebige ebene Fläche \(\mathfrak{F}\) von einem Flächeninhalt \(F\) das (wie in \Go{or-eq-1833-184}{(184)} hergestellte) arithmetische Mittel ihrer Projektionen auf die sämtlichen Ebenen durch den Nullpunkt jedesmal \(=\frac{1}{2}F\). Infolgedessen können wir auch bei beliebigen Flächen im Raume, die weder konvex noch geschlossen zu sein \NFolio{MK25}{219}brauchen, unter sehr allgemeinen Bedingungen die Oberfläche gleich dem Doppelten des arithmetischen Mittels aller orthogonaler Projektionen der Fläche setzen, wobei wir aber bei jeder Projektion die mehrfach überdeckten Partien nach der Zahl der Überdeckungen in Rechnung zu bringen haben.

\Head{\SecKey{20-s27}\HeadMark{20-h1838}{§ 27. Verallgemeinerung des Oberflächenbegriffs}§ 27. Verallgemeinerung des Oberflächenbegriffs.}
Während die letzten Betrachtungen ausschließlich auf den speziellen Eigenschaften der Kugel beruhten, entwickeln wir jetzt noch eine bemerkenswerte Verallgemeinerung des Begriffs der Oberfläche, wobei die Rolle, welche die Kugel \(\mathfrak{G}\) in der Formel \(\mathfrak{O}=3V(\mathfrak{K},\mathfrak{K},\mathfrak{G})\) des \Go{or-20-s24}{§ 24} spielt, durch einen beliebigen konvexen Bezirk übernommen wird.

Wir denken uns zu jeder Richtung \((\alpha,\beta,\gamma)\), also für jeden Punkt der Kugelfläche \(\alpha^2+\beta^2+\gamma^2=1\), einen Wert \(M(\alpha,\beta,\gamma)\) vorläufig in völlig beliebiger Weise angenommen; dieser Wert kann positiv, Null oder negativ sein. Bedeutet dann \(\mathfrak{F}\) ein Polygon in einer Ebene \(\alpha x+\beta y+\gamma z=d\) mit der Normale \((\alpha,\beta,\gamma)\) und ist \(F\) der Flächeninhalt dieses Polygons im gewöhnlichen Sinne, so wollen wir als \emph{den verallgemeinerten} (kurz geschrieben: \emph{v.}) \emph{Flächeninhalt von \(\mathfrak{F}\) auf der \((\alpha,\beta,\gamma)\)-Seite jener Ebene} das Produkt \(M(\alpha,\beta,\gamma)F\) definieren. Dabei werden, wenn die Faktoren \(M(\alpha,\beta,\gamma)\) und \(M(-\alpha,-\beta,-\gamma)\) verschieden gewählt sind, dem Polygone \(\mathfrak{F}\) verschiedene v. Flächeninhalte auf den zwei Seiten seiner Ebene zugeschrieben. Bei einem Polyeder \(\mathfrak{P}\) bezeichnen wir als die \emph{äußeren} v. Flächeninhalte der Seitenflächen deren v. Flächeninhalte auf denjenigen Seiten ihrer Ebenen, welche die äußeren Normalen dieser Ebenen in bezug auf \(\mathfrak{P}\) vorstellen.

Wir definieren nun als verallgemeinerte (v.) Oberfläche eines Polyeders die Summe der äußeren v. Flächeninhalte seiner sämtlichen Seitenflächen.

Nunmehr stellen wir die Frage, welche Bedingungen der Funktion \(M(\alpha,\beta,\gamma)\) für die Gesamtheit aller Richtungen \((\alpha,\beta,\gamma)\) aufzuerlegen sind, damit auch jedem beliebigen konvexen Körper eine bestimmte Größe der v. Oberfläche zugewiesen werden kann und dabei dann allgemein der folgenden Forderung Genüge geschieht:

\LineKey{or-eq-1843-I}\Go{or-eq-1843-I}{(I.)} \emph{Wenn ein konvexer Körper \(\mathfrak{K}\) in einem anderen konvexen Körper \(\mathfrak{K}^{*}\) enthalten ist, soll die v. Oberfläche von \(\mathfrak{K}\) niemals größer als die v. Oberfläche von \(\mathfrak{K}^{*}\) sein.}

Um die angeregte Frage zu erledigen, fassen wir zunächst einige einfache konvexe Körper ins Auge. Es bedeute \((\alpha,\beta,\gamma)\) irgendeine Richtung, \((\mathfrak{o}\mathfrak{r})\) die Strecke vom Nullpunkte \(\mathfrak{o}\) nach dem Punkte \(\mathfrak{r}\) mit den Koordinaten \(\alpha\), \(\beta\), \(\gamma\), und \(\mathfrak{F}\) ein Dreieck in der Ebene \(\alpha x+\beta y+\gamma z=0\) \NFolio{MK25}{220}vom Flächeninhalte \(F=1\) und noch mit dem Nullpunkte \(\mathfrak{o}\) im Inneren. Der Bereich \(s\mathfrak{F}+(\mathfrak{o}\mathfrak{r})\) bei positivem \(s\) bedeutet dann das dreiseitige Prisma mit \(s\mathfrak{F}\) als Basis und \((\mathfrak{o}\mathfrak{r})\) als Höhe, und dieser konvexe Körper wird um so umfassender, je größer wir \(s\) wählen. Die v. Oberfläche dieses Prismas besitzt offenbar einen Ausdruck
\[(M(\alpha,\beta,\gamma)+M(-\alpha,-\beta,-\gamma))s^2+Ns,\]
worin \(N\) einen von \(s\) unabhängigen Wert vorstellt, und dieser Ausdruck darf nun nach unserer Forderung mit wachsendem \(s\) niemals abnehmen. Daraus geht hervor, daß bei jeder beliebigen Richtung \((\alpha,\beta,\gamma)\) notwendig immer
\[\EqKey{or-eq-1844-185}M(\alpha,\beta,\gamma)+M(-\alpha,-\beta,-\gamma)\geqq 0 \tag{185}\]
sein muß.

Wir definieren jetzt eine Funktion \(M(u,v,w)\) für beliebige Werte \(u\), \(v\), \(w\), indem wir festsetzen, daß, wenn \(t>0\) ist, stets
\[\EqKey{or-eq-1845-186}M(t\alpha,t\beta,t\gamma)=tM(\alpha,\beta,\gamma) \tag{186}\]
sei, und noch \(M(0,0,0)=0\) annehmen.

Es seien jetzt \(\alpha_1\), \(\beta_1\), \(\gamma_1\); \(\alpha_2\), \(\beta_2\), \(\gamma_2\) irgend zwei Richtungen, die verschieden und auch nicht einander entgegengesetzt sind, \(t_1\), \(t_2\) Werte \(>0\) und wir setzen
\[t_1\alpha_1=u_1,\quad t_1\beta_1=v_1,\quad t_1\gamma_1=w_1;\quad t_2\alpha_2=u_2,\quad t_2\beta_2=v_2,\quad t_2\gamma_2=w_2.\]
Sodann bedeute \(\alpha_3\), \(\beta_3\), \(\gamma_3\) eine der zwei auf jenen beiden senkrechten Richtungen, \(\mathfrak{r}_3\) den Punkt mit den Koordinaten \(\alpha_3\), \(\beta_3\), \(\gamma_3\), und schreiben wir \(\psi_i=\alpha_ix+\beta_iy+\gamma_iz\) \((i=1,2,3)\). In der Ebene \(\psi_3=0\) bestimmen wir einen Punkt \(\mathfrak{p}_1\) auf der Geraden \(\psi_1=0\), so daß für ihn \(\psi_2<0\) und die Länge \(\mathfrak{o}\mathfrak{p}_1=t_1\) ist, und einen Punkt \(\mathfrak{p}_2\) auf der Geraden \(\psi_2=0\), so daß für ihn \(\psi_1<0\) und die Länge \(\mathfrak{o}\mathfrak{p}_2=t_2\) ist. Im Dreieck \(\mathfrak{p}_1\mathfrak{o}\mathfrak{p}_2\) haben dann die Seiten \(\mathfrak{o}\mathfrak{p}_1\) und \(\mathfrak{o}\mathfrak{p}_2\) die Längen \(t_1\) und \(t_2\) und die äußeren Normalen \((\alpha_1,\beta_1,\gamma_1)\) und \((\alpha_2,\beta_2,\gamma_2)\); es sei sodann \(t\) die Länge der Seite \(\mathfrak{p}_1\mathfrak{p}_2\) und \((-\alpha,-\beta,-\gamma)\) deren äußere Normale in bezug auf das Dreieck, und setzen wir \(t\alpha=u\), \(t\beta=v\), \(t\gamma=w\). Bringen wir die drei Relationen \Go{or-eq-1774-136}{(136)} auf das dreiseitige Prisma mit \(\mathfrak{p}_1\mathfrak{o}\mathfrak{p}_2\) als der einen Grundfläche und \(\mathfrak{o}\mathfrak{r}_3\) als Höhe in Anwendung, so kommen wir, da die zwei Grundflächen des Prismas gleichen Flächeninhalt und entgegengesetzt gerichtete Normalen haben, zu den Gleichungen:
\[u_1+u_2-u=0,\quad v_1+v_2-v=0,\quad w_1+w_2-w=0.\]

Jetzt sei \(\mathfrak{q}\) irgendein Punkt in \(\psi_3=0\) im Winkelraume \(\psi_1<0\), \(\psi_2<0\) und noch außerhalb des Dreiecks \(\mathfrak{p}_1\mathfrak{o}\mathfrak{p}_2\) gelegen. Vergleichen wir die v. Oberflächen für zwei gerade Prismen miteinander, von denen das eine das Viereck \(\mathfrak{o}\mathfrak{p}_1\mathfrak{q}\mathfrak{p}_2\), das andere das Dreieck \(\mathfrak{p}_1\mathfrak{q}\mathfrak{p}_2\) als Basis hat, während die Höhe für beide dieselbe und an Länge \(=s\) sein soll, so enthält \NFolio{MK25}{221}das erste dieser Prismen das zweite in sich und muß deshalb auf Grund unserer Forderung die Differenz dieser zwei v. Oberflächen \(\geqq 0\) sein. Diese Differenz erhält den Ausdruck
\[\begin{aligned}s(t_1M(\alpha_1,\beta_1,\gamma_1)&+t_2M(\alpha_2,\beta_2,\gamma_2)-tM(\alpha,\beta,\gamma))\\ &+F(M(\alpha_3,\beta_3,\gamma_3)+M(-\alpha_3,-\beta_3,-\gamma_3)),\end{aligned}\]
wo \(F\) den Flächeninhalt des Dreiecks \(\mathfrak{p}_1\mathfrak{o}\mathfrak{p}_2\) bedeutet. Indem nun diese Differenz bei beliebigem positivem Werte \(s\) stets \(\geqq 0\) sein soll, muß der Koeffizient von \(s\) darin \(\geqq 0\), also
\[\EqKey{or-eq-1847-187}M(u_1,v_1,w_1)+M(u_2,v_2,w_2)\geqq M(u_1+u_2,v_1+v_2,w_1+w_2) \tag{187}\]
sein. --- Für solche Argumente \(u_1\), \(v_1\), \(w_1\); \(u_2\), \(v_2\), \(w_2\), wobei \(\frac{u_2}{u_1}=\frac{v_2}{v_1}=\frac{w_2}{w_1}\) und dieser Wert \(>0\) bzw. \(<0\) ist, erhalten wir die nämliche Relation aus \Go{or-eq-1845-186}{(186)} allein, bzw. aus \Go{or-eq-1845-186}{(186)} unter Berücksichtigung von \Go{or-eq-1844-185}{(185)}.

Für das Bestehen der Forderung \Go{or-eq-1843-I}{(I)} muß demnach die Funktion \(M(u,v,w)\) den Bedingungen \Go{or-eq-1844-185}{(185)}, \Go{or-eq-1845-186}{(186)}, \Go{or-eq-1847-187}{(187)} Genüge leisten; sie erweist sich damit nach \Go{or-20-s11}{§ 11} als die Stützebenenfunktion irgendeines konvexen Bezirks \(\mathfrak{M}\), der einen konvexen Körper, aber auch ein Oval oder eine Strecke oder einen Punkt vorstellen kann. Gemäß der Formel \Go{or-eq-1773-135}{(135)} bedeutet dann für ein Polyeder \(\mathfrak{P}\) die v. Oberfläche einfach den Wert des Ausdrucks \(3V(\mathfrak{P},\mathfrak{P},\mathfrak{M})\), und durch den Satz bei \Go{or-eq-1766-133}{(133)} erkennen wir, daß alsdann für einen beliebigen konvexen Körper \(\mathfrak{K}\) die v. Oberfläche nur mit \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})\) zusammenfallen kann, wenn \Go{or-eq-1843-I}{(I)} gelten soll. Definieren wir aber allgemein für einen konvexen Körper \(\mathfrak{K}\) die v. Oberfläche durch \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})\), so leuchtet in der Tat ein, daß alle an diesen Begriff hier gestellten Forderungen erfüllt sind. Den gerade verwandten Bezirk \(\mathfrak{M}\) bezeichnen wir als den \emph{Eichbezirk} der v. Oberflächen.

Nehmen wir z. B. für \(\mathfrak{M}\) die Strecke von \(\mathfrak{o}\) nach dem Punkte \(\mathfrak{c}\) mit den Koordinaten 0, 0, 1, so bedeutet nach \Go{or-20-s26}{§ 26} die v. Oberfläche \(3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{c}))\) den Flächeninhalt der Projektion von \(\mathfrak{K}\) auf die \(xy\)-Ebene.

Nehmen wir ferner für \(\mathfrak{M}\) den Würfel \(\mathfrak{W}\), der durch
\[0\leqq x\leqq 1,\quad 0\leqq y\leqq 1,\quad 0\leqq z\leqq 1 \tag{188}\]
bestimmt wird. Bedeuten \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) die Punkte mit den Koordinaten 1, 0, 0; 0, 1, 0; 0, 0, 1, so ist \(\mathfrak{W}\) identisch mit der Summe der drei Strecken \((\mathfrak{o}\mathfrak{a})+(\mathfrak{o}\mathfrak{b})+(\mathfrak{o}\mathfrak{c})\) und auf Grund der Regel \Go{or-eq-1758-127}{(127)} finden wir daher die v. Oberfläche \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{W})\) gleich der Summe der Flächeninhalte der drei Projektionen des Körpers \(\mathfrak{K}\) auf die drei Koordinatenebenen.

Nehmen wir endlich für \(\mathfrak{M}\) das Oktaeder, welches durch
\[|x|+|y|+|z|\leqq 1 \tag{189}\]
definiert ist, so bedeutet \(M(\alpha,\beta,\gamma)\), das Maximum von \(\alpha x+\beta y+\gamma z\) in diesem Oktaeder, den größten Wert unter den drei Beträgen \(|\alpha|\), \(|\beta|\), \(|\gamma|\). \NFolio{MK25}{222}Im Hinblick auf die Formel \Go{or-eq-1773-135}{(135)} können wir dann \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})\) als die maximale Projektion von \(\mathfrak{K}\) auf die Gesamtheit der drei Koordinatenebenen bezeichnen.

Wir untersuchen jetzt noch, welche besondere Eigentümlichkeit dem Eichbezirk \(\mathfrak{M}\) der verallgemeinerten Oberflächen zukommen muß, damit an Stelle von \Go{or-eq-1843-I}{(I)} die schärfere Aussage treten kann: Wenn ein konvexer Körper \(\mathfrak{K}\) in einem anderen konvexen Körper \(\mathfrak{K}^{*}\) enthalten ist, so erweist sich \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})<\) (nicht bloß \(\leqq\)) \(3V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{M})\). Wir werden für diesen weiteren Umstand als notwendig und hinreichend erkennen, daß der Bezirk \(\mathfrak{M}\) keinen Eckpunkt (s. \Go{or-20-s13}{§ 13}) besitze.

In der Tat, nehmen wir zunächst an, daß \(\mathfrak{M}\) irgendeinen Eckpunkt \(\mathfrak{p}\) aufweise. Es sei \((\alpha,\beta,\gamma)\) die Normale einer Eckstützebene durch \(\mathfrak{p}\) an \(\mathfrak{M}\), so können wir jedenfalls drei Stützebenen durch \(\mathfrak{p}\) an \(\mathfrak{M}\) mit drei unabhängigen Normalenrichtungen \((\alpha_i,\beta_i,\gamma_i)\) \((i=1,2,3)\), wobei also die Determinante dieser drei Reihen \(\alpha_i\), \(\beta_i\), \(\gamma_i\) von Null verschieden ausfällt, derart finden, daß
\[\EqKey{or-eq-1853-190}\alpha=t_1\alpha_1+t_2\alpha_2+t_3\alpha_3,\quad \beta=t_1\beta_1+t_2\beta_2+t_3\beta_3,\quad \gamma=t_1\gamma_1+t_2\gamma_2+t_3\gamma_3 \tag{190}\]
mit drei \emph{positiven} Faktoren \(t_1\), \(t_2\), \(t_3\) gilt. Indem \(t_1\), \(t_2\), \(t_3\) positiv sind, besteht nach \Go{or-eq-1847-187}{(187)} und \Go{or-eq-1845-186}{(186)} jedenfalls die Ungleichung
\[\EqKey{or-eq-1853-191}M(\alpha,\beta,\gamma)\leqq t_1M(\alpha_1,\beta_1,\gamma_1)+t_2M(\alpha_2,\beta_2,\gamma_2)+t_3M(\alpha_3,\beta_3,\gamma_3) \tag{191}\]
und da alle jene vier Stützebenen durch den Punkt \(\mathfrak{p}\) gehen, so wird hierin notwendig das Zeichen \(=\) gelten.

Setzen wir nun
\[\psi_i=\alpha_ix+\beta_iy+\gamma_iz,\quad \psi=t_1\psi_1+t_2\psi_2+t_3\psi_3\quad(i=1,2,3)\]
und es seien \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}_3\) die drei Punkte in der Ebene \(\psi=-1\), für welche \(\psi_2=0\), \(\psi_3=0\) bzw. \(\psi_1=0\), \(\psi_3=0\) bzw. \(\psi_1=0\), \(\psi_2=0\) gilt. Die vier Punkte \(\mathfrak{o}\), \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}_3\) sind dann die Eckpunkte eines Tetraeders \(\mathfrak{T}\), dessen vier Seitenflächen in die Ebenen \(\psi=-1\), \(\psi_1=0\), \(\psi_2=0\), \(\psi_3=0\) fallen und die äußeren Normalen \((-\alpha,-\beta,-\gamma)\), \((\alpha_1,\beta_1,\gamma_1)\), \((\alpha_2,\beta_2,\gamma_2)\), \((\alpha_3,\beta_3,\gamma_3)\) haben. Bezeichnen wir die Flächeninhalte dieser Seitenflächen mit \(F\), \(F_1\), \(F_2\), \(F_3\), so bestehen nach \Go{or-eq-1774-136}{(136)} die Gleichungen
\[\begin{gathered}F\alpha=F_1\alpha_1+F_2\alpha_2+F_3\alpha_3,\quad F\beta=F_1\beta_1+F_2\beta_2+F_3\beta_3,\\ F\gamma=F_1\gamma_1+F_2\gamma_2+F_3\gamma_3;\end{gathered}\]
da die Determinante der rechts stehenden Ausdrücke in \(F_1\), \(F_2\), \(F_3\) von Null verschieden ist, führt der Vergleich mit \Go{or-eq-1853-190}{(190)} zu:
\[\EqKey{or-eq-1854-192}F_1=t_1F,\quad F_2=t_2F,\quad F_3=t_3F. \tag{192}\]

Ist jetzt \(\mathfrak{s}^{*}\) irgendein Punkt, für den \(\psi_1<0\), \(\psi_2<0\), \(\psi_3<0\), \(\psi<-1\) ist, so setzen die zwei Tetraeder \(\mathfrak{o}\mathfrak{s}_1\mathfrak{s}_2\mathfrak{s}_3\) und \(\mathfrak{s}^{*}\mathfrak{s}_1\mathfrak{s}_2\mathfrak{s}_3\) sich wieder zu einem konvexen Körper \(\mathfrak{T}^{*}\) zusammen und haben wir für
\NFolio{MK25}{223}\[3V(\mathfrak{T}^{*},\mathfrak{T}^{*},\mathfrak{M})-3V(\mathfrak{T},\mathfrak{T},\mathfrak{M})\]
den Ausdruck
\[\EqKey{or-eq-1855-193}\begin{aligned}F_1M(\alpha_1,\beta_1,\gamma_1)&+F_2M(\alpha_2,\beta_2,\gamma_2)\\ &+F_3M(\alpha_3,\beta_3,\gamma_3)-FM(\alpha,\beta,\gamma),\end{aligned} \tag{193}\]
welcher vermöge \Go{or-eq-1854-192}{(192)} und, da in \Go{or-eq-1853-191}{(191)} das Zeichen \(=\) gilt, sich \(=0\) erweist. Danach würden hier also in \(\mathfrak{T}\) und \(\mathfrak{T}^{*}\) zwei verschiedene konvexe Körper vorliegen, von denen der erste ganz im zweiten enthalten ist und welche doch die gleiche v. Oberfläche besitzen.

Jetzt nehmen wir andererseits an, daß der Bezirk \(\mathfrak{M}\) keinen Eckpunkt besitze. Betrachten wir dann irgendein Tetraeder \(\mathfrak{T}\), bei welchem die vier Seitenflächen die Flächeninhalte \(F\), \(F_1\), \(F_2\), \(F_3\) und die äußeren Normalen \((-\alpha,-\beta,-\gamma)\), \((\alpha_1,\beta_1,\gamma_1)\), \((\alpha_2,\beta_2,\gamma_2)\), \((\alpha_3,\beta_3,\gamma_3)\) haben mögen, so muß der mit diesen Größen gebildete Ausdruck \Go{or-eq-1855-193}{(193)} jedesmal notwendig \(>0\) sein. Denn es gelten dann die Gleichungen \Go{or-eq-1853-190}{(190)} mit \Go{or-eq-1854-192}{(192)} und besteht daher \Go{or-eq-1853-191}{(191)}, ist also der Ausdruck \Go{or-eq-1855-193}{(193)} sicher \(\geqq 0\). Würde nun dieser Ausdruck \(=0\) ausfallen, so würde die Gleichung
\[M(\alpha,\beta,\gamma)-\alpha x-\beta y-\gamma z=0\]
in \(\mathfrak{M}\), da hier durchweg
\[M(\alpha_i,\beta_i,\gamma_i)-\alpha_ix-\beta_iy-\gamma_iz\geqq 0\quad(i=1,2,3)\]
ist, nur so eintreten können, daß zugleich in diesen drei letzten Ungleichungen immer das Zeichen \(=\) statthat; d. h. der Schnittpunkt der drei Stützebenen an \(\mathfrak{M}\) mit den Normalen \((\alpha_i,\beta_i,\gamma_i)\) müßte notwendig ein Punkt von \(\mathfrak{M}\) sein und dieser Punkt wäre dann ein Eckpunkt von \(\mathfrak{M}\).

Jetzt seien \(\mathfrak{K}\) und \(\mathfrak{K}^{*}\) irgend zwei verschiedene konvexe Körper und es sei \(\mathfrak{K}\) ganz in \(\mathfrak{K}^{*}\) enthalten. Wir können alsdann jedenfalls eine solche Ebene \(\{\mathfrak{F}\}\) konstruieren, welche innere Punkte von \(\mathfrak{K}^{*}\) enthält, aber \(\mathfrak{K}\) gar nicht trifft, und es sei \((\alpha,\beta,\gamma)\) die Normale dieser Ebene nach der Seite, auf der \(\mathfrak{K}\) nicht liegt. Wir nehmen in \(\{\mathfrak{F}\}\) drei nicht in gerader Linie gelegene Punkte \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\mathfrak{q}_3\) aus \(\mathfrak{K}^{*}\) an und können hernach einen vierten Punkt \(\mathfrak{q}\) aus \(\mathfrak{K}^{*}\) so nahe an der Ebene \(\{\mathfrak{F}\}\) auf ihrer \((\alpha,\beta,\gamma)\)-Seite wählen, daß in dem Tetraeder \(\mathfrak{T}=(\mathfrak{q},\penalty300 \mathfrak{q}_1,\penalty300 \mathfrak{q}_2,\penalty300 \mathfrak{q}_3)\) die äußeren Normalen der drei, \(\mathfrak{q}\) enthaltenden Seitenflächen \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\mathfrak{F}_3\) beliebig wenig von \((\alpha,\beta,\gamma)\) abweichen und die Ebenen \(\{\mathfrak{F}_1\}\), \(\{\mathfrak{F}_2\}\), \(\{\mathfrak{F}_3\}\) dieser Seitenflächen \(\mathfrak{K}\) ebenfalls nicht treffen und auf derselben Seite wie jedesmal die vierte Ecke von \(\mathfrak{T}\) liegen lassen. Es sei nun \(\mathfrak{J}^{*}\) derjenige Teil von \(\mathfrak{K}^{*}\), welcher zugleich die Bedingungen der drei Stützebenen \(\{\mathfrak{F}_1\}\), \(\{\mathfrak{F}_2\}\), \(\{\mathfrak{F}_3\}\) an \(\mathfrak{T}\) erfüllt, und \(\mathfrak{J}\) der Teil von \(\mathfrak{J}^{*}\), der nicht auf der \((\alpha,\beta,\gamma)\)-Seite von \(\{\mathfrak{F}\}\) liegt. Alsdann ist \(\mathfrak{J}^{*}\) in \(\mathfrak{K}^{*}\) und \(\mathfrak{K}\) in \(\mathfrak{J}\) enthalten und \(\mathfrak{J}^{*}\) setzt sich aus \(\mathfrak{J}\) und \(\mathfrak{T}\) zusammen, wobei diese Körper in der Fläche \(\mathfrak{F}\) \NFolio{MK25}{224}aneinanderstoßen. Wir haben daher
\[3V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{M})\geqq 3V(\mathfrak{J}^{*},\mathfrak{J}^{*},\mathfrak{M}),\quad 3V(\mathfrak{J},\mathfrak{J},\mathfrak{M})\geqq 3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})\]
und die Differenz \(3V(\mathfrak{J}^{*},\penalty300 \mathfrak{J}^{*},\penalty300 \mathfrak{M})-3V(\mathfrak{J},\penalty300 \mathfrak{J},\penalty300 \mathfrak{M})\) erweist sich nach \Go{or-eq-1776-137}{(137)} gleich dem Ausdrucke \Go{or-eq-1855-193}{(193)} in bezug auf das Tetraeder \(\mathfrak{T}\), also \(>0\), mithin gilt auch stets
\[3V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{M})>3V(\mathfrak{K},\mathfrak{K},\mathfrak{M}). \tag{194}\]

Insbesondere erhalten wir auf diese Weise für die Oberflächen im gewöhnlichen Sinne, deren Eichkörper die Kugel vom Radius 1 mit dem Nullpunkt als Mittelpunkt ist, von neuem die Tatsache:

Wenn ein konvexer Körper \(\mathfrak{K}\) ganz in einem anderen konvexen Körper \(\mathfrak{K}^{*}\) enthalten ist, so besitzt \(\mathfrak{K}\) stets eine kleinere Oberfläche als \(\mathfrak{K}^{*}\).

\Head{\SecKey{20-s28}\HeadMark{20-h1860}{§ 28. Tangentialkörper und Kappenkörper}§ 28. Tangentialkörper und Kappenkörper.}
Wir besprechen hier für eine spätere Anwendung noch einen weiteren Grenzfall der Ungleichung \Go{or-eq-1766-133}{(133)}. Es seien \(\mathfrak{K}\) und \(\mathfrak{K}'\) zwei konvexe Körper mit den Stützebenenfunktionen \(H\) und \(H'\) und es sei \(\mathfrak{K}'\) ganz in \(\mathfrak{K}\) enthalten. Für die vier Größen
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K}),\quad V(\mathfrak{K},\mathfrak{K},\mathfrak{K}'),\quad V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}'),\quad V(\mathfrak{K}',\mathfrak{K}',\mathfrak{K}'),\]
die wir mit \(V_0\), \(V_1\), \(V_2\), \(V_3\) bezeichnen, bestehen dann nach \Go{or-eq-1766-133}{(133)} jedenfalls die Ungleichungen
\[V_0\geqq V_1\geqq V_2\geqq V_3. \tag{195}\]

Ist \(\mathfrak{K}'\) nicht identisch mit \(\mathfrak{K}\), so gibt es innere Punkte von \(\mathfrak{K}\), die nicht zu \(\mathfrak{K}'\) gehören und ist infolgedessen gewiß \(V_0>V_3\). Wir fragen jetzt, unter welchen Umständen \(V_0>V_1\) und \(V_0>V_2\) gilt.

Wir wollen einen konvexen Körper \(\mathfrak{K}\) als einen \emph{Tangentialkörper} eines konvexen Körpers \(\mathfrak{K}'\) bezeichnen, wenn jede Tangentialebene (extreme Stützebene) an \(\mathfrak{K}\) stets auch eine Stützebene an \(\mathfrak{K}'\) ist. Dabei versteht es sich nach \Go{or-20-s14}{§ 14} und \Go{or-20-s13}{§ 13} ohne weiteres, daß der Körper \(\mathfrak{K}\) den Körper \(\mathfrak{K}'\) ganz in sich enthält. Wir werden jetzt den Satz beweisen:

\emph{Ist \(\mathfrak{K}'\) in \(\mathfrak{K}\) enthalten, so besteht dann und nur dann die Gleichung}
\[\EqKey{or-eq-1864-196}V(\mathfrak{K},\mathfrak{K},\mathfrak{K})=V(\mathfrak{K},\mathfrak{K},\mathfrak{K}'), \tag{196}\]
\emph{wenn \(\mathfrak{K}\) ein Tangentialkörper von \(\mathfrak{K}'\) ist.}

In der Tat, nehmen wir zunächst an, während \(\mathfrak{K}'\) in \(\mathfrak{K}\) enthalten ist, gäbe es irgendeine solche Tangentialebene an \(\mathfrak{K}\), die \emph{nicht} zugleich Stützebene an \(\mathfrak{K}'\) ist. Der Einfachheit wegen denken wir uns den Nullpunkt ins Innere von \(\mathfrak{K}'\) und die positive \(z\)-Achse in die Richtung der äußeren Normale jener Tangentialebene gelegt. Es sei \(c_0'\) der kleinste, \(c_1'\) der größte Wert von \(z\) in \(\mathfrak{K}'\) und \(c_0\) der kleinste, \(c_1\) der größte Wert von \(z\) \NFolio{MK25}{225}in \(\mathfrak{K}\). Nach Voraussetzung ist dann \(c_0'<0<c_1'<c_1\). Bedeutet \(\delta\) eine positive Größe \(<c_1-c_1'\) und bezeichnen wir den Teil von \(\mathfrak{K}\), wo \(z\leqq c_1-\delta\) ist, mit \(\mathfrak{K}_0\), den Teil von \(\mathfrak{K}\), wo \(z\geqq c_1-\delta\) ist, mit \(\mathfrak{K}_1\), so ist \(\mathfrak{K}'\) ganz in \(\mathfrak{K}_0\) enthalten. Die Ebene \(z=c_1-\delta\) hat mit \(\mathfrak{K}\) ein gewisses Oval \(\mathfrak{F}(\delta)\) gemein; wir bezeichnen mit \(F(\delta)\) den Flächeninhalt, mit \(U(\delta)\) den Umfang von \(\mathfrak{F}(\delta)\), mit \(r(\delta)\) das Maximum unter den Radien aller ganz im Oval \(\mathfrak{F}(\delta)\) enthaltenen Kreisflächen. Daß die Stützebene \(z=c_1\) an \(\mathfrak{K}\) eine Tangentialebene an \(\mathfrak{K}\) ist, bedeutet nach \Go{or-20-s14}{§ 14} soviel, wie daß der Quotient \(\frac{r(\delta)}{\delta}\) für ein nach Null abnehmendes \(\delta\) über jede Grenze hinauswächst. Indem das Oval \(\mathfrak{F}(\delta)\) eine Kreisfläche vom Radius \(r(\delta)\) enthält, ist der gemischte Flächeninhalt von \(\mathfrak{F}(\delta)\) und dieser Kreisfläche gewiß nicht größer als der Flächeninhalt von \(\mathfrak{F}(\delta)\), d. h. hat man
\[\frac{1}{2}r(\delta)U(\delta)\leqq F(\delta)\]
und wird mithin \(\frac{F(\delta)}{\delta U(\delta)}\) mit nach Null abnehmendem \(\delta\) gleichfalls über jede Grenze hinauswachsen.

Der Beziehung \Go{or-eq-1776-137}{(137)} gemäß gilt
\[\EqKey{or-eq-1866-197}V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}')+V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}')=V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')+\frac{1}{3}(c_1'-c_0')F(\delta). \tag{197}\]

Ist \(\mathfrak{K}\) und damit auch \(\mathfrak{K}_0\) ein Polyeder und stellen wir \(V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K})\) und \(V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}')\) gemäß \Go{or-eq-1773-135}{(135)} dar, so erkennen wir die Differenz der ersten und der zweiten Größe als Aggregat von lauter Termen \(\geqq 0\), unter denen ein Term \(=\frac{1}{3}F(\delta)(c_1-c_1')\) ist, und wir erhalten demnach
\[V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K})\geqq V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}')+\frac{1}{3}(c_1-c_1')F(\delta). \tag{198}\]
Diese Formel überträgt sich dann genau wie die Beziehung \Go{or-eq-1776-137}{(137)} von dem Falle eines Polyeders auf den Fall eines beliebigen konvexen Körpers \(\mathfrak{K}\).

Nach \Go{or-eq-1766-133}{(133)} haben wir ferner, da \(\mathfrak{K}_0\) in \(\mathfrak{K}\) enthalten ist
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K})\geqq V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}). \tag{199}\]

Endlich brauchen wir eine gewisse obere Grenze für \(V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}')\). Es sei \(\mathfrak{p}\) ein Punkt aus \(\mathfrak{K}\) in der Stützebene \(z=c_1\), \(\mathfrak{q}\) der Schnittpunkt von \(\mathfrak{o}\mathfrak{p}\) mit \(z=c_1-\delta\), und \(s\) der Sinus des Neigungswinkels von \(\mathfrak{o}\mathfrak{p}\) gegen diese Ebene, also \(\frac{\delta}{s}\) die Länge von \(\mathfrak{p}\mathfrak{q}\). Wir bilden durch Projektion des Ovals \(\mathfrak{F}(\delta)\) vom Punkte \(\mathfrak{o}\) aus auf die Ebene \(z=c_1\) in dieser das Oval \(\frac{c_1}{c_1-\delta}\mathfrak{F}(\delta)\); konstruieren wir sodann den Zylinder \(\mathfrak{C}_1\) mit letzterem Oval als einer Grundfläche und mit Erzeugenden des Mantels, die parallel und gleich \(\mathfrak{p}\mathfrak{q}\) sind, so daß die andere Grundfläche durch Dilatation des Ovals \(\mathfrak{F}(\delta)\) von \(\mathfrak{q}\) aus im Verhältnisse \(c_1:c_1-\delta\) entsteht, \NFolio{MK25}{226}so enthält dieser Zylinder \(\mathfrak{C}_1\) offenbar den Körper \(\mathfrak{K}_1\) ganz in sich und gilt daher
\[V(\mathfrak{C}_1,\mathfrak{C}_1,\mathfrak{K}')\geqq V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}'). \tag{200}\]

Denken wir uns nun zunächst \(\mathfrak{K}\) als Polyeder, so werden auch \(\mathfrak{K}_1\) und \(\mathfrak{C}_1\) Polyeder und hat der Mantel von \(\mathfrak{C}_1\) einen Flächeninhalt
\[\leqq\frac{\delta}{s}\frac{c_1}{c_1-\delta}U(\delta),\]
wo \(U(\delta)\) den Umfang von \(\mathfrak{F}(\delta)\) bedeutet. Bringen wir nun zur Berechnung von \(V(\mathfrak{C}_1,\mathfrak{C}_1,\mathfrak{K}')\) die Formel \Go{or-eq-1773-135}{(135)} in Anwendung und bezeichnen das Maximum der Stützebenenabstände \(H'(\alpha,\beta,\gamma)\) für \(\mathfrak{K}'\) mit \(R'\), so gelangen wir zur Ungleichung
\[\EqKey{or-eq-1870-201}\frac{1}{3}\left(\frac{c_1}{c_1-\delta}\right)^2F(\delta)(c_1'-c_0')+\frac{1}{3}\frac{\delta}{s}\frac{c_1}{c_1-\delta}U(\delta)R'\geqq V(\mathfrak{C}_1,\mathfrak{C}_1,\mathfrak{K}'). \tag{201}\]
Diese Formel läßt sich dann ebenso wie \Go{or-eq-1776-137}{(137)} sofort auf den Fall eines beliebigen konvexen Körpers \(\mathfrak{K}\) ausdehnen.

Durch Summation der Beziehungen \Go{or-eq-1866-197}{(197)}--\Go{or-eq-1870-201}{(201)} entsteht nun
\[\EqKey{or-eq-1871-202}\begin{aligned}V(\mathfrak{K},\mathfrak{K},\mathfrak{K})-V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')\geqq&\frac{1}{3}F(\delta)\left[c_1-c_1'-\frac{\delta(2c_1-\delta)}{(c_1-\delta)^2}(c_1'-c_0')\right]\\ &-\frac{1}{3}\delta U(\delta)\frac{c_1R'}{s(c_1-\delta)}.\end{aligned} \tag{202}\]
Hierin ist \(c_1-c_1'>0\) und, wie oben bemerkt, konvergiert \(\frac{\delta U(\delta)}{F(\delta)}\) mit \(\delta\) zugleich nach Null. Danach fällt der in \Go{or-eq-1871-202}{(202)} rechts vom Zeichen \(\geqq\) befindliche Ausdruck sicher \(>0\) aus, wenn \(\delta\) unter eine gewisse positive Größe gesunken ist, und ergibt sich somit bei der gegenwärtigen Voraussetzung:
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K})>V(\mathfrak{K},\mathfrak{K},\mathfrak{K}'). \tag{203}\]

Hiernach ist für die Gleichheit der Werte \(V(\mathfrak{K},\mathfrak{K},\mathfrak{K})\) und \(V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')\), wenn \(\mathfrak{K}'\) in \(\mathfrak{K}\) enthalten ist, jedenfalls eine notwendige Bedingung, daß eine jede Tangentialebene von \(\mathfrak{K}\) stets zugleich eine Stützebene an \(\mathfrak{K}'\) sei.

Nehmen wir jetzt andererseits diese Bedingung als erfüllt, somit \(\mathfrak{K}\) als Tangentialkörper von \(\mathfrak{K}'\) an. Stellt \(\mathfrak{K}\) zunächst ein Polyeder vor, so gilt für die Richtungen \((\alpha,\beta,\gamma)\), welche die äußeren Normalen der Seitenflächen von \(\mathfrak{K}\) abgeben, immer \(H(\alpha,\penalty300 \beta,\penalty300 \gamma)=H'(\alpha,\penalty300 \beta,\penalty300 \gamma)\), und im Hinblick auf \Go{or-eq-1773-135}{(135)} erhalten wir daher in der Tat \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})=V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K}')\). Wenn aber \(\mathfrak{K}\) einen beliebigen konvexen Körper bedeutet und wie wir annahmen, \(\mathfrak{o}\) ein innerer Punkt von \(\mathfrak{K}\) ist, können wir nach dem am Schlusse von \Go{or-20-s13}{§ 13} bewiesenen Satze in bezug auf jede vorgegebene Größe \(\varepsilon\) stets ein solches Polyeder \(\mathfrak{P}\) konstruieren, dessen Seitenflächen lauter Tangentialebenen an \(\mathfrak{K}\) sind und welches dabei ganz in \((1+\varepsilon)\mathfrak{K}\) liegt. Da alsdann \(\mathfrak{P}\) gleichfalls einen Tangentialkörper von \(\mathfrak{K}'\) vorstellt, gilt nach dem soeben \NFolio{MK25}{227}Bemerkten gewiß \(V(\mathfrak{P},\penalty300 \mathfrak{P},\penalty300 \mathfrak{P})=V(\mathfrak{P},\penalty300 \mathfrak{P},\penalty300 \mathfrak{K}')\). Nun sinken die Differenzen \(V(\mathfrak{P},\penalty300 \mathfrak{P},\penalty300 \mathfrak{P})-V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})\) und \(V(\mathfrak{P},\penalty300 \mathfrak{P},\penalty300 \mathfrak{K}')-V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K}')\), die jedenfalls \(\geqq 0\) sind, mit nach Null abnehmendem \(\varepsilon\) unter jede positive Größe, und danach finden wir auch \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})-V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K}')\) beliebig klein, d. h. gleich Null.~---

Wir bezeichnen einen konvexen Körper \(\mathfrak{K}\) als einen \emph{Kappenkörper} eines konvexen Körpers \(\mathfrak{K}'\), wenn, von den Eckstützebenen an \(\mathfrak{K}\) abgesehen, alle übrigen Stützebenen an \(\mathfrak{K}\) zugleich auch Stützebenen an \(\mathfrak{K}'\) sind (s. \Go{or-20-s16}{§ 16}). Dabei ist \(\mathfrak{K}\) jedenfalls auch ein Tangentialkörper von \(\mathfrak{K}'\) und enthält \(\mathfrak{K}'\) ganz in sich. Wir werden jetzt den ferneren Satz beweisen:

\emph{Ist \(\mathfrak{K}'\) in \(\mathfrak{K}\) enthalten, so besteht dann und nur dann die Gleichung}
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K})=V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}'), \tag{204}\]
\emph{wenn \(\mathfrak{K}\) ein Kappenkörper von \(\mathfrak{K}'\) ist.}

In der Tat, nehmen wir an, es sei \(\mathfrak{K}'\) nicht identisch mit \(\mathfrak{K}\), und betrachten wir beliebige zwei Stützebenen an \(\mathfrak{K}\) und \(\mathfrak{K}'\) mit derselben äußeren Normale, welche nicht zusammenfallen. Der Einfachheit wegen denken wir uns \(\mathfrak{o}\) ins Innere von \(\mathfrak{K}'\) und die positive \(z\)-Achse in die Richtung jener Normale gelegt, und wir wollen in bezug auf \(\mathfrak{K}\) und \(\mathfrak{K}'\) und diese Richtung die Zeichen \(c_0'\), \(c_1'\), \(c_0\), \(c_1\), \(\delta\), \(\mathfrak{K}_0\), \(\mathfrak{K}_1\), \(\mathfrak{F}(\delta)\), \(F(\delta)\) genau wie vorhin verwenden. Indem wir die positive Größe \(\delta<c_1-c_1'\) einrichten, wird \(\mathfrak{K}'\) ganz in \(\mathfrak{K}_0\) enthalten sein und daher jedenfalls
\[\EqKey{or-eq-1876-205}V(\mathfrak{K},\mathfrak{K},\mathfrak{K})\geqq V(\mathfrak{K},\mathfrak{K}_0,\mathfrak{K}_0)\geqq V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}') \tag{205}\]
statthaben. Ferner besteht gemäß \Go{or-eq-1866-197}{(197)} die Gleichung
\[\EqKey{or-eq-1876-206}V(\mathfrak{K},\mathfrak{K}_0,\mathfrak{K}_0)+V(\mathfrak{K},\mathfrak{K}_1,\mathfrak{K}_1)=V(\mathfrak{K},\mathfrak{K},\mathfrak{K})+\frac{1}{3}(c_1-c_0)F(\delta). \tag{206}\]

Denken wir uns zunächst \(\mathfrak{K}\) und damit auch \(\mathfrak{K}_1\) als Polyeder, so stimmt die Stützebenenfunktion von \(\mathfrak{K}_1\) für jede Richtung \((\alpha,\beta,\gamma)\), welche (äußere) Normale einer Seitenfläche von \(\mathfrak{K}_1\) vorstellt, mit Ausnahme der Normale \((0,0,-1)\) von \(\mathfrak{F}(\delta)\), genau mit dem Werte \(H(\alpha,\beta,\gamma)\) für \(\mathfrak{K}\) überein, während für die eine Richtung \((0,0,-1)\) die erstere Funktion \(=-(c_1-\delta)\), dagegen \(H(0,0,-1)=-c_0\) ist. Bilden wir nun \(V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K})\) und \(V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_1)\) gemäß der Formel \Go{or-eq-1773-135}{(135)}, so entsteht daher die Beziehung
\[\EqKey{or-eq-1877-207}\frac{1}{3}(c_1-\delta-c_0)F(\delta)=V(\mathfrak{K},\mathfrak{K}_1,\mathfrak{K}_1)-V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_1). \tag{207}\]
Diese Gleichung läßt sich dann ebenso wie \Go{or-eq-1776-137}{(137)} auf den Fall eines beliebigen konvexen Körpers \(\mathfrak{K}\) ausdehnen.

Soll nun \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})=V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K}')\), mithin gemäß \Go{or-eq-1876-205}{(205)} auch \(=V(\mathfrak{K},\mathfrak{K}_0,\mathfrak{K}_0)\) sein, so folgt aus \Go{or-eq-1876-206}{(206)} und \Go{or-eq-1877-207}{(207)}, daß
\NFolio{MK25}{228}\[\EqKey{or-eq-1878-208}V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_1)=\frac{1}{3}\delta F(\delta) \tag{208}\]
statthaben muß. Ist nun \(\mathfrak{p}\) irgendein Punkt aus \(\mathfrak{K}\) in seiner Stützebene \(z=c_1\), so bedeutet \(\frac{1}{3}\delta F(\delta)\) das Volumen des Kegels mit \(\mathfrak{F}(\delta)\) als Grundfläche und \(\mathfrak{p}\) als Spitze. Dieser Kegel ist jedenfalls ganz in \(\mathfrak{K}_1\) enthalten. Die Relation \Go{or-eq-1878-208}{(208)} kann danach nur bestehen, wenn \(\mathfrak{K}_1\) mit diesem Kegel identisch wird; alsdann stellt \(\mathfrak{p}\) einen Eckpunkt von \(\mathfrak{K}\) und \(z=c_1\) eine Eckstützebene durch \(\mathfrak{p}\) an \(\mathfrak{K}\) vor.

Auf diese Weise erkennen wir in der Tat als eine notwendige Bedingung für das Eintreten der Gleichung \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})=V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K}')\), während \(\mathfrak{K}'\) in \(\mathfrak{K}\) enthalten ist, daß jede solche Stützebene an \(\mathfrak{K}\), welche nicht Eckstützebene an \(\mathfrak{K}\) ist, immer zugleich eine Stützebene an \(\mathfrak{K}'\) sein muß, d. h. daß \(\mathfrak{K}\) ein Kappenkörper von \(\mathfrak{K}'\) ist.

Setzen wir andererseits jetzt \(\mathfrak{K}\) als Kappenkörper von \(\mathfrak{K}'\) voraus. Stellt \(\mathfrak{K}'\) ein Polyeder vor, so ist alsdann, wie in \Go{or-20-s16}{§ 16} gezeigt wurde, \(\mathfrak{K}\) notwendig ebenfalls ein Polyeder und kommt der vorausgesetzte Charakter von \(\mathfrak{K}\) darauf hinaus, daß nicht nur eine jede Seitenfläche von \(\mathfrak{K}\), sondern auch bereits eine jede Kante von \(\mathfrak{K}\) stets wenigstens einen Punkt von \(\mathfrak{K}'\) enthält. Berechnen wir nun \(V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}')\) gemäß \Go{or-eq-1749-124}{(124)}, indem wir an die Stelle der Polyeder \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) dort jetzt \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\mathfrak{K}'\) treten lassen, so wird darin ein von Null verschiedener Faktor \(F_{12}^{(\tau)}\) jedenfalls nur solchen Richtungen \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\) entsprechen, wobei die Stützebenen an \(\mathfrak{K}\) mit diesen Normalen sei es eine Seitenfläche, sei es eine Kante von \(\mathfrak{K}\) enthalten. Für diese Richtungen stimmen nun gewiß die Funktionen \(H\) von \(\mathfrak{K}\) und \(H'\) von \(\mathfrak{K}'\) stets überein, und daher folgt \(V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K}')=V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K})\) und da \(\mathfrak{K}\) zugleich ein Tangentialkörper von \(\mathfrak{K}'\) ist, nach \Go{or-eq-1864-196}{(196)} dann weiter \(=V(\mathfrak{K},\mathfrak{K},\mathfrak{K})\). Ist \(\mathfrak{K}'\) ein beliebiger konvexer Körper und denken wir uns \(\mathfrak{o}\) im Inneren von \(\mathfrak{K}'\) gelegen, so können wir in bezug auf jede positive Größe \(\varepsilon\) zu \(\mathfrak{K}'\) stets ein Polyeder \(\mathfrak{P}'\) konstruieren, welches \(\mathfrak{K}'\) enthält und selbst in \((1+\varepsilon)\mathfrak{K}'\) enthalten ist. Es sei \(\mathfrak{K}\) nicht identisch mit \(\mathfrak{K}'\), so liegt bei hinreichend kleinem \(\varepsilon\) gewiß irgendein Eckpunkt von \(\mathfrak{K}\) außerhalb \(\mathfrak{P}'\). Bezeichnet \(\mathfrak{p}\) einen Eckpunkt von \(\mathfrak{K}\) außerhalb \(\mathfrak{P}'\), so ist der Normalensektor des Eckpunktes \(\mathfrak{p}\) von \((\mathfrak{p},\mathfrak{P}')\) ganz enthalten im Normalensektor des Eckpunktes \(\mathfrak{p}\) von \((\mathfrak{p},\mathfrak{K}')\). Es seien nun \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) die sämtlichen Eckpunkte von \(\mathfrak{K}\) außerhalb \(\mathfrak{P}'\), so werden hiernach, da \(\mathfrak{K}\) ein Kappenkörper von \(\mathfrak{K}'\) ist, auch die Normalensektoren dieser Punkte in bezug auf \(\mathfrak{P}'\) untereinander in den inneren Punkten durchweg verschieden ausfallen und wird daher der gemäß \Go{or-20-s16}{§ 16} zu bildende konvexe Körper \(\mathfrak{P}=(\mathfrak{p}_1,\penalty300 \mathfrak{p}_2,\penalty300 \ldots,\penalty300 \mathfrak{P}')\) einen Kappenkörper von \(\mathfrak{P}'\) vorstellen; dabei erweist sich die Zahl der Eckpunkte \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) jedenfalls als eine endliche und \NFolio{MK25}{229}wird \(\mathfrak{P}\) wieder ein Polyeder sein. Dieses Polyeder \(\mathfrak{P}\) enthält den Körper \(\mathfrak{K}\) und ist seinerseits ganz in \((1+\varepsilon)\mathfrak{K}\) enthalten. Nach dem vorhin Bewiesenen finden wir bereits
\[V(\mathfrak{P},\mathfrak{P},\mathfrak{P})-V(\mathfrak{P},\mathfrak{P}',\mathfrak{P}')=0,\]
und von der Differenz hier links weicht \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})-V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K}')\) um eine Größe ab, für welche eine, zugleich mit \(\varepsilon\) nach Null konvergierende obere Grenze besteht. Danach muß nun in jedem Falle
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K})=V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}')\]
gelten, wenn \(\mathfrak{K}\) ein Kappenkörper von \(\mathfrak{K}'\) ist.

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Minkowski-en-1,level=0]{English AI translation}
\DefFig{MK15_094.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair] (17.10,58.92)--(25.93,0.00);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (0.00,29.92)--(43.57,29.60);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (8.70,29.86)--(18.32,50.80);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (18.32,50.80)--(34.81,29.66);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (8.70,29.86)--(24.62,8.76);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (34.81,29.66)--(24.62,8.76);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (11.22,35.34)--(30.54,35.13);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (13.01,24.15)--(32.02,23.94);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (11.22,35.34)--(13.01,24.15);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (30.54,35.13)--(32.02,23.94);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (13.01,24.15)--(30.54,35.13);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (11.22,35.34)--(24.17,43.31);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (32.02,23.94)--(19.38,15.71);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (3.55,36.45)--(8.70,29.86);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (3.55,36.45)--(20.96,47.42);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (13.29,39.85)--(22.48,45.46);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (40.11,22.89)--(34.81,29.66);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (40.11,22.89)--(22.74,11.25);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (5.57,37.73) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (13.24,42.63) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (37.81,21.51) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (29.56,15.85) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (30.54,35.13) circle (.45);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (13.01,24.15) circle (.45);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (21.69,29.77) circle (.45);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (20.87,56.06) {$\xi{=}0$};
\node at (16.41,51.22) {$S$};
\node at (23.13,48.72) {$K$};
\node at (14.88,45.99) {$J$};
\node at (26.01,43.83) {$G$};
\node at (2.06,36.82) {$H$};
\node at (9.93,36.25) {$F$};
\node at (32.53,36.25) {$A$};
\node at (19.53,31.59) {$O$};
\node at (35.94,31.74) {$R$};
\node at (41.94,31.47) {$\eta{=}0$};
\node at (7.29,27.66) {$R_0$};
\node at (10.84,22.86) {$A_0$};
\node at (33.94,23.09) {$F_0$};
\node at (42.28,23.34) {$H_0$};
\node at (17.56,14.60) {$G_0$};
\node at (20.73,10.28) {$K_0$};
\node at (28.36,12.73) {$J_0$};
\node at (26.83,8.51) {$S_0$};}
\DefFig{MK15_096.2}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair] (0.29,29.00)--(25.05,29.52);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (0.10,21.99)--(25.34,22.61);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (0.19,14.62)--(25.53,15.18);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (0.00,7.47)--(25.44,8.13);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (0.10,0.44)--(25.73,1.09);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (18.66,29.39)--(7.16,0.62);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (5.55,14.70)--(17.67,26.93);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (17.67,26.93)--(20.14,15.02);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (20.14,15.02)--(8.00,2.85);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (8.00,2.85)--(5.55,14.70);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (5.41,29.09) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (12.47,29.24) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (19.93,29.38) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (5.41,21.98) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (12.86,22.12) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (20.22,22.51) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (13.06,14.91) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (20.08,15.01) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (5.75,7.60) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (12.96,7.80) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (20.51,7.89) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (5.94,0.58) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (13.45,0.78) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (20.71,0.93) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (5.75,14.72) circle (.45);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (1.89,31.14) {$Y{=}2$};
\node at (2.14,24.46) {$Y{=}1$};
\node at (16.18,27.39) {$S$};
\node at (13.01,24.27) {$J$};
\node at (16.90,20.76) {$K$};
\node at (11.60,16.57) {$O$};
\node at (21.88,17.20) {$A$};
\node at (3.61,11.99) {$A_0$};
\node at (13.50,5.40) {$J_0$};
\node at (10.54,2.63) {$S_0$};}
\DefFig{MK15_098.3}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair] (16.66,73.67)--(32.47,0.00);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (30.70,73.67)--(46.48,0.56);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (44.77,74.42)--(60.54,1.24);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (6.01,35.26)--(71.08,35.31);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (9.75,37.39)--(63.09,61.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (12.19,7.01)--(67.94,32.25);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (1.82,18.43)--(52.02,41.11);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (23.68,40.95)--(52.02,41.11);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (26.16,29.42)--(54.46,29.46);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (1.82,18.43)--(35.21,52.82);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (33.37,61.31)--(52.02,41.11);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (35.21,52.82)--(60.38,35.30);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (60.38,35.30)--(42.83,17.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (42.83,17.47)--(18.17,35.27);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (17.84,40.93) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (28.61,45.68) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (41.99,52.08) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (36.66,18.14) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (48.97,23.57) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (38.79,35.21) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (52.17,41.02) circle (0.58);\endgroup
\begingroup\color[HTML]{0B1C2A}\fill (26.09,29.39) circle (.45);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (23.38,68.18) {$\xi{=}{-}\varepsilon\lambda$};
\node at (35.39,67.85) {$\xi{=}0$};
\node at (50.48,68.33) {$\xi{=}\varepsilon\lambda$};
\node at (31.13,61.10) {$N$};
\node at (56.29,61.73) {$Y{=}1$};
\node at (32.44,53.97) {$M$};
\node at (42.52,54.26) {$C$};
\node at (51.54,54.16) {$K$};
\node at (27.35,48.05) {$B$};
\node at (37.92,48.10) {$J$};
\node at (20.46,45.10) {$H$};
\node at (15.52,42.77) {$D$};
\node at (54.40,42.28) {$A$};
\node at (25.70,39.52) {$F$};
\node at (36.75,37.39) {$O$};
\node at (67.20,37.16) {$\eta{=}0$};
\node at (24.73,26.81) {$A_0$};
\node at (58.12,30.18) {$F_0$};
\node at (51.20,22.31) {$B_0$};
\node at (36.90,15.28) {$C_0$};
\node at (41.26,15.96) {$S_0$};
\node at (0.34,18.19) {$G$};
\node at (15.61,11.99) {$Y{=}{-}1$};}
\DefFig{MK15_103.4}{%
\begingroup\color[HTML]{0B1C2A}\draw[hair] (1.71,32.44)--(7.75,1.46);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (9.56,32.43)--(15.56,1.44);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (16.14,33.70)--(21.81,1.42);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (7.75,1.46)--(42.30,1.36);\endgroup
\begingroup\color[HTML]{00586F}\draw[hair] (4.15,19.91)--(28.90,1.40);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (6.03,10.26)--(34.54,1.38);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (15.59,7.70)--(16.96,6.33);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (15.59,6.33)--(16.96,7.70);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (-0.95,26.75) {$\xi{=}0$};
\node at (9.90,27.61) {$\xi{=}\lambda'$};
\node at (18.77,26.40) {$\xi{=}\lambda$};
\node at (2.29,19.69) {$S$};
\node at (15.59,14.81) {$E'$};
\node at (22.71,8.77) {$E$};
\node at (3.70,10.18) {$S^*$};
\node at (17.74,4.57) {$E^*$};
\node at (6.48,-0.10) {$O$};
\node at (15.01,-0.19) {$L'$};
\node at (21.64,-0.19) {$L$};
\node at (28.26,-0.19) {$R$};
\node at (35.33,-0.24) {$R^*$};}
\DefFig{MK15_110.5}{%
\begingroup\definecolor{InkGap}{HTML}{B1DDD5}\fill[area,fill=InkGap] (70.59,53.17)--(78.92,42.39)--(84.11,46.31)--(75.49,57.38)--cycle;\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (15.57,70.16)--(27.79,54.96);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (27.79,54.96)--(12.14,42.48);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (12.14,42.48)--(0.00,57.66);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (0.00,57.66)--(15.57,70.16);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (39.41,71.23)--(51.47,56.19);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (51.47,56.19)--(36.28,44.04);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (36.28,44.04)--(24.36,59.16);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (24.36,59.16)--(39.41,71.23);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (63.37,72.57)--(75.34,57.40);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (75.34,57.40)--(60.24,45.25);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (60.24,45.25)--(48.12,60.38);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (48.12,60.38)--(63.37,72.57);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (86.72,74.09)--(99.04,58.90);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (99.04,58.90)--(83.85,46.48);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (83.85,46.48)--(71.72,61.98);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (71.72,61.98)--(86.72,74.09);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (111.07,75.14)--(123.24,59.93);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (123.24,59.93)--(108.18,47.49);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (108.18,47.49)--(95.89,62.73);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (95.89,62.73)--(111.07,75.14);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (22.26,50.54)--(34.06,35.73);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (34.06,35.73)--(18.74,23.47);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (18.74,23.47)--(6.88,38.24);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (6.88,38.24)--(22.26,50.54);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (46.22,51.97)--(58.11,36.77);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (58.11,36.77)--(42.85,24.53);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (42.85,24.53)--(30.80,39.70);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (30.80,39.70)--(46.22,51.97);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (70.16,53.18)--(82.09,37.85);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (82.09,37.85)--(66.79,25.58);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (66.79,25.58)--(54.84,40.98);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (54.84,40.98)--(70.16,53.18);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (93.84,54.60)--(106.11,39.36);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (106.11,39.36)--(90.55,26.99);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (90.55,26.99)--(78.68,42.22);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (78.68,42.22)--(93.84,54.60);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (118.23,55.78)--(130.33,40.84);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (130.33,40.84)--(114.87,28.39);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (114.87,28.39)--(102.91,43.19);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (102.91,43.19)--(118.23,55.78);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (28.14,30.97)--(40.36,15.72);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (40.36,15.72)--(24.82,3.23);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (24.82,3.23)--(12.59,18.57);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (12.59,18.57)--(28.14,30.97);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (52.74,32.45)--(64.60,17.16);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (64.60,17.16)--(49.23,4.81);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (49.23,4.81)--(37.09,19.90);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (37.09,19.90)--(52.74,32.45);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (76.45,33.40)--(88.54,17.98);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (88.54,17.98)--(73.40,6.07);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (73.40,6.07)--(61.43,21.16);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (61.43,21.16)--(76.45,33.40);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (100.47,34.82)--(112.72,19.69);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (112.72,19.69)--(97.05,7.42);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (97.05,7.42)--(85.00,22.43);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (85.00,22.43)--(100.47,34.82);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (124.35,36.10)--(136.42,21.21);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (136.42,21.21)--(121.36,8.95);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (121.36,8.95)--(109.30,23.85);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (109.30,23.85)--(124.35,36.10);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (39.72,76.09)--(55.83,55.85);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (55.83,55.85)--(35.76,39.42);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (35.76,39.42)--(19.44,59.88);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (19.44,59.88)--(39.72,76.09);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (63.66,76.94)--(80.30,57.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (80.30,57.03)--(59.78,40.51);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (59.78,40.51)--(43.47,60.85);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (43.47,60.85)--(63.66,76.94);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (87.19,78.71)--(103.54,58.86);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (103.54,58.86)--(83.20,42.05);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (83.20,42.05)--(67.18,62.48);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (67.18,62.48)--(87.19,78.71);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (46.96,56.46)--(62.84,36.72);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (62.84,36.72)--(41.79,19.73);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (41.79,19.73)--(26.00,39.69);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (26.00,39.69)--(46.96,56.46);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (70.61,58.17)--(86.53,37.68);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (86.53,37.68)--(65.88,20.92);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (65.88,20.92)--(49.77,41.54);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (49.77,41.54)--(70.61,58.17);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (94.22,59.51)--(111.01,38.95);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (111.01,38.95)--(89.66,22.19);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (89.66,22.19)--(73.69,42.74);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (73.69,42.74)--(94.22,59.51);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (53.10,37.26)--(69.14,16.80);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (69.14,16.80)--(48.38,0.00);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (48.38,0.00)--(32.24,20.48);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (32.24,20.48)--(53.10,37.26);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (76.88,38.59)--(93.16,17.76);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (93.16,17.76)--(72.75,1.47);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (72.75,1.47)--(56.43,22.21);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (56.43,22.21)--(76.88,38.59);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (100.91,39.79)--(117.72,19.19);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (117.72,19.19)--(96.53,2.27);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (96.53,2.27)--(80.18,23.24);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (80.18,23.24)--(100.91,39.79);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (72.07,67.54)--(95.72,36.89);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (95.72,36.89)--(63.75,10.87);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (63.75,10.87)--(40.84,41.65);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (40.84,41.65)--(72.07,67.54);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (14.07,56.60) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (37.78,57.48) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (61.97,59.14) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (85.09,60.61) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (109.58,61.49) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (20.54,37.10) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (44.34,37.89) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (68.24,39.45) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (92.53,41.02) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (116.53,42.10) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (26.56,17.07) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (51.20,18.79) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (75.10,20.16) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (99.29,21.33) circle (0.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (123.00,22.70) circle (0.69);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (13.05,54.15) {${-2},1$};
\node at (35.87,55.07) {${-1},1$};
\node at (62.88,56.39) {$0,1$};
\node at (84.84,58.21) {$1,1$};
\node at (109.38,58.90) {$2,1$};
\node at (20.00,34.70) {${-2},0$};
\node at (43.85,35.48) {${-1},0$};
\node at (68.05,37.10) {$O$};
\node at (91.19,38.12) {$1,0$};
\node at (116.39,39.75) {$2,0$};
\node at (25.24,14.67) {${-2},{-1}$};
\node at (50.61,16.29) {${-1},{-1}$};
\node at (75.94,16.17) {$0,{-1}$};
\node at (99.19,18.98) {$1,{-1}$};
\node at (123.39,20.21) {$2,{-1}$};
\node at (72.70,69.62) {$S$};
\node at (61.58,61.45) {$A'$};
\node at (77.36,58.65) {$K$};
\node at (58.89,53.85) {$M'$};
\node at (84.80,55.04) {$M$};
\node at (69.42,50.57) {$G$};
\node at (79.02,50.28) {$L$};
\node at (85.09,45.38) {$J$};
\node at (76.27,41.65) {$H$};
\node at (92.85,43.68) {$A$};
\node at (96.73,38.92) {$R$};
\node at (40.72,42.22) {$R_0$};
\node at (45.69,40.68) {$A_0$};
\node at (55.59,25.31) {$M_0$};
\node at (78.08,26.33) {$M_0'$};
\node at (74.80,22.61) {$A_0'$};
\node at (63.34,8.40) {$S_0$};}
\DefFig{MK15_113.6}{%
\begingroup\color[HTML]{00586F}\draw[heavy] (28.90,71.65)--(40.48,56.92);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (40.48,56.92)--(25.67,45.23);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (25.67,45.23)--(14.18,59.95);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (14.18,59.95)--(28.90,71.65);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (52.07,72.43)--(63.67,57.65);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (63.67,57.65)--(48.97,46.04);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (48.97,46.04)--(37.42,60.84);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (37.42,60.84)--(52.07,72.43);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (74.95,73.34)--(86.50,58.51);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (86.50,58.51)--(72.00,47.04);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (72.00,47.04)--(60.45,61.67);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (60.45,61.67)--(74.95,73.34);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (98.01,74.19)--(109.57,59.22);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (109.57,59.22)--(95.08,47.67);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (95.08,47.67)--(83.34,62.52);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (83.34,62.52)--(98.01,74.19);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (120.70,75.13)--(132.67,59.77);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (132.67,59.77)--(118.19,48.16);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (118.19,48.16)--(106.28,63.46);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (106.28,63.46)--(120.70,75.13);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (21.61,50.50)--(33.34,35.48);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (33.34,35.48)--(18.82,24.02);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (18.82,24.02)--(7.10,38.94);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (7.10,38.94)--(21.61,50.50);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (44.87,51.34)--(56.48,36.46);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (56.48,36.46)--(41.72,24.84);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (41.72,24.84)--(30.06,39.66);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (30.06,39.66)--(44.87,51.34);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (68.18,51.88)--(79.57,37.48);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (79.57,37.48)--(64.88,25.88);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (64.88,25.88)--(53.49,40.26);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (53.49,40.26)--(68.18,51.88);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (90.95,52.91)--(102.53,38.26);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (102.53,38.26)--(87.99,26.77);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (87.99,26.77)--(76.44,41.46);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (76.44,41.46)--(90.95,52.91);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (114.12,53.45)--(125.68,38.81);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (125.68,38.81)--(111.05,27.32);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (111.05,27.32)--(99.67,41.90);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (99.67,41.90)--(114.12,53.45);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (14.22,30.00)--(25.85,15.08);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (25.85,15.08)--(11.65,3.98);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (11.65,3.98)--(0.00,18.74);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (0.00,18.74)--(14.22,30.00);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (37.62,30.04)--(49.03,15.62);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (49.03,15.62)--(34.39,4.08);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (34.39,4.08)--(23.14,18.56);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (23.14,18.56)--(37.62,30.04);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (60.75,31.06)--(72.03,16.88);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (72.03,16.88)--(57.18,5.31);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (57.18,5.31)--(46.04,19.39);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (46.04,19.39)--(60.75,31.06);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (83.82,32.04)--(95.20,17.86);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (95.20,17.86)--(80.46,6.19);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (80.46,6.19)--(69.15,20.52);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (69.15,20.52)--(83.82,32.04);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (106.98,32.69)--(118.59,17.95);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (118.59,17.95)--(104.22,6.39);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (104.22,6.39)--(92.43,21.30);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (92.43,21.30)--(106.98,32.69);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (29.34,76.34)--(45.25,56.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (45.25,56.03)--(25.13,40.08);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (25.13,40.08)--(9.38,60.37);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (9.38,60.37)--(29.34,76.34);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (52.51,77.23)--(68.48,56.93);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (68.48,56.93)--(48.42,41.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (48.42,41.03)--(32.54,61.36);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (32.54,61.36)--(52.51,77.23);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (75.49,78.12)--(91.31,57.96);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (91.31,57.96)--(71.22,42.16);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (71.22,42.16)--(55.60,62.12);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (55.60,62.12)--(75.49,78.12);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (45.25,56.03)--(61.23,35.67);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (61.23,35.67)--(41.13,19.75);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (41.13,19.75)--(25.13,40.08);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (45.25,56.03)--(25.13,40.08);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (68.48,56.93)--(84.28,36.85);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (84.28,36.85)--(64.25,21.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (64.25,21.03)--(48.42,41.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (68.48,56.93)--(48.42,41.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (91.31,57.96)--(107.44,37.50);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (107.44,37.50)--(87.39,21.66);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (87.39,21.66)--(71.22,42.16);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (91.31,57.96)--(71.22,42.16);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (61.23,35.67)--(76.95,15.86);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (76.95,15.86)--(56.86,0.00);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (56.86,0.00)--(41.13,19.75);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (61.23,35.67)--(41.13,19.75);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (84.28,36.85)--(100.44,16.62);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (100.44,16.62)--(80.53,0.53);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (80.53,0.53)--(64.25,21.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (84.28,36.85)--(64.25,21.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (107.44,37.50)--(123.52,17.19);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (123.52,17.19)--(103.63,1.13);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (103.63,1.13)--(87.39,21.66);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (107.44,37.50)--(87.39,21.66);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (27.24,58.25) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (50.76,59.22) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (73.60,60.00) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (96.68,61.06) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (119.56,61.74) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (20.07,37.11) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (43.34,38.08) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (66.81,39.05) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (89.31,39.73) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (112.58,40.31) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (12.89,16.84) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (36.12,17.04) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (59.15,18.39) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (82.23,19.27) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (105.55,19.56) circle (0.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (91.73,36.63)--(92.89,35.46);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (91.73,35.46)--(92.89,36.63);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (68.65,65.04)--(69.81,63.87);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (68.65,63.87)--(69.81,65.04);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (80.58,50.69)--(81.74,49.52);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (80.59,49.54)--(81.74,50.69);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (39.56,42.93)--(40.72,41.76);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (39.56,41.76)--(40.72,42.93);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (63.32,14.22)--(64.48,13.06);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (63.32,13.06)--(64.48,14.22);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (26.66,55.83) {${-2},1$};
\node at (50.42,56.60) {${-1},1$};
\node at (73.11,57.56) {$0,1$};
\node at (96.39,58.68) {$1,1$};
\node at (119.22,59.36) {$2,1$};
\node at (19.78,39.25) {${-2},0$};
\node at (43.56,39.97) {${-1},0$};
\node at (66.32,36.77) {$O$};
\node at (88.92,41.83) {$1,0$};
\node at (112.53,42.60) {$2,0$};
\node at (13.58,19.23) {${-2},{-1}$};
\node at (35.38,19.23) {${-1},{-1}$};
\node at (59.58,20.49) {$0,{-1}$};
\node at (82.42,21.31) {$1,{-1}$};
\node at (105.84,21.65) {$2,{-1}$};
\node at (71.61,65.47) {$S$};
\node at (76.60,61.06) {$A'$};
\node at (88.55,59.60) {$K$};
\node at (92.46,53.80) {$J$};
\node at (83.35,49.76) {$L$};
\node at (70.16,46.01) {$G$};
\node at (73.72,41.44) {$H$};
\node at (88.39,37.45) {$A$};
\node at (94.01,35.99) {$R$};
\node at (37.42,41.94) {$R_0$};
\node at (43.20,34.98) {$A_0$};
\node at (56.63,16.16) {$A_0'$};
\node at (60.51,12.24) {$S_0$};}
\DefFig{MK19_315.1}{%
\begingroup\color[HTML]{00586F}\draw[heavy] (8.13,4.16)--(16.93,4.07);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (17.87,4.06)--(26.77,3.89);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (27.71,3.88)--(37.36,3.97);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (38.30,3.96)--(47.38,3.79);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (8.07,4.39)--(17.75,9.98);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (18.57,10.45)--(29.00,16.59);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (29.82,17.06)--(39.12,22.28);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (7.74,4.62)--(10.04,18.08);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (10.19,19.01)--(12.22,33.01);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (7.46,4.59)--(2.66,14.89);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (7.94,4.54)--(11.73,9.64);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (12.48,10.03)--(17.69,10.20);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (18.63,10.23)--(21.28,10.38);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (17.67,4.46)--(21.48,10.01);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (2.93,15.33)--(11.82,15.50);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (7.28,21.37)--(16.27,21.37);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (2.73,15.70)--(6.54,20.99);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (12.57,15.88)--(16.46,21.00);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (17.21,4.50)--(12.48,15.08);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (11.81,10.45)--(7.01,20.94);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (21.55,10.83)--(16.94,20.94);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (7.66,4.16) circle (0.47);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (17.40,4.07) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (27.24,3.88) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (37.83,3.97) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (47.85,3.78) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (18.16,10.21) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (29.41,16.83) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (39.53,22.51) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (10.12,18.54) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (12.29,33.48) circle (0.47);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (2.46,15.32) circle (0.47);\endgroup
\begingroup\color[HTML]{B25813}\draw[hair] (12.01,10.02) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (21.75,10.40) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (12.29,15.51) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (6.81,21.37) circle (0.47);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (16.74,21.37) circle (0.47);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (5.39,2.93) {$O$};
\node at (14.66,2.50) {$A$};
\node at (0.09,15.46) {$C$};
\node at (10.01,9.66) {$B$};
\node at (15.32,32.63) {$\mathfrak{C}$};
\node at (40.90,19.72) {$\mathfrak{B}$};
\node at (48.18,0.00) {$\mathfrak{A}$};}
\DefFig{MK19_325.2}{%
\begingroup\color[HTML]{00586F}\draw[heavy] (26.36,35.02) .. controls (28.22,35.03) and (30.40,34.85) .. (32.42,34.61) .. controls (33.41,34.49) and (34.40,34.26) .. (35.39,33.97) .. controls (35.98,33.80) and (36.56,33.57) .. (37.16,33.34) .. controls (37.76,33.11) and (38.35,32.85) .. (38.95,32.57) .. controls (40.14,32.01) and (41.28,31.66) .. (42.52,30.82) .. controls (43.76,29.98) and (45.35,28.67) .. (46.38,27.38) .. controls (47.41,26.09) and (48.12,24.58) .. (48.68,23.08) .. controls (49.24,21.57) and (49.70,19.84) .. (49.73,18.35) .. controls (49.77,16.86) and (49.31,15.44) .. (48.91,14.15) .. controls (48.50,12.86) and (48.18,11.93) .. (47.31,10.62) .. controls (46.44,9.31) and (45.33,7.63) .. (43.70,6.28) .. controls (42.08,4.93) and (39.46,3.42) .. (37.57,2.52) .. controls (35.69,1.63) and (34.03,1.32) .. (32.39,0.93) .. controls (30.75,0.54) and (29.29,0.34) .. (27.74,0.19) .. controls (26.20,0.03) and (24.57,-0.03) .. (23.10,0.00) .. controls (21.63,0.03) and (20.31,0.19) .. (18.91,0.43) .. controls (17.51,0.67) and (16.08,1.05) .. (14.72,1.49) .. controls (13.36,1.93) and (11.52,2.51) .. (10.15,3.33) .. controls (8.78,4.15) and (7.45,5.07) .. (6.43,6.15) .. controls (5.41,7.23) and (4.70,8.29) .. (4.03,9.81) .. controls (3.36,11.33) and (2.61,13.58) .. (2.42,15.27) .. controls (2.23,16.95) and (2.53,18.44) .. (2.88,19.91) .. controls (3.24,21.38) and (3.73,22.69) .. (4.55,24.07) .. controls (5.37,25.46) and (6.58,27.00) .. (7.83,28.21) .. controls (9.08,29.43) and (10.57,30.50) .. (12.04,31.37) .. controls (13.51,32.24) and (15.10,32.91) .. (16.64,33.44) .. controls (18.17,33.98) and (19.64,34.29) .. (21.26,34.55) .. controls (22.88,34.82) and (24.50,35.00) .. (26.36,35.02) -- cycle;\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (30.55,34.18) .. controls (32.10,34.26) and (33.03,34.13) .. (34.27,33.98) .. controls (34.67,33.93) and (35.08,33.91) .. (35.48,33.83) .. controls (36.04,33.72) and (36.56,33.57) .. (37.16,33.34) .. controls (37.76,33.11) and (38.37,32.75) .. (38.98,32.36) .. controls (39.55,31.99) and (39.89,31.99) .. (40.70,31.28) .. controls (41.51,30.57) and (43.01,29.28) .. (43.83,28.14) .. controls (44.66,27.01) and (45.23,25.68) .. (45.65,24.47) .. controls (46.08,23.26) and (46.35,22.23) .. (46.38,20.87) .. controls (46.41,19.50) and (45.90,17.87) .. (45.45,16.39) .. controls (45.00,14.91) and (44.59,13.33) .. (43.67,11.96) .. controls (42.74,10.60) and (41.43,9.18) .. (40.33,8.10) .. controls (39.23,7.02) and (38.23,6.32) .. (37.07,5.49) .. controls (35.90,4.67) and (34.75,3.87) .. (33.34,3.17) .. controls (31.93,2.46) and (30.25,1.76) .. (28.62,1.25) .. controls (26.99,0.73) and (25.18,0.34) .. (23.56,0.21) .. controls (21.94,0.08) and (20.46,0.42) .. (18.91,0.61) .. controls (17.51,0.78) and (16.08,1.05) .. (14.72,1.49) .. controls (13.36,1.93) and (12.14,2.79) .. (11.08,3.74) .. controls (10.02,4.69) and (8.96,5.76) .. (8.23,6.92) .. controls (7.50,8.07) and (7.05,9.43) .. (6.70,10.67) .. controls (6.35,11.90) and (6.10,13.12) .. (6.15,14.34) .. controls (6.19,15.56) and (6.32,16.74) .. (6.71,18.07) .. controls (7.10,19.41) and (7.77,21.04) .. (8.50,22.36) .. controls (9.23,23.68) and (10.18,24.72) .. (11.36,25.90) .. controls (12.53,27.07) and (14.06,28.39) .. (15.54,29.40) .. controls (17.02,30.40) and (18.66,31.26) .. (20.23,31.93) .. controls (21.80,32.60) and (23.24,33.06) .. (24.96,33.43) .. controls (26.68,33.81) and (29.00,34.10) .. (30.55,34.18) -- cycle;\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,fill=white] (37.16,33.34) circle (0.56);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,fill=white] (14.72,1.49) circle (0.56);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,fill=white] (45.45,16.39) circle (0.56);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair,fill=white] (6.71,18.07) circle (0.56);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (25.89,16.86) circle (0.56);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (25.38,14.72) {$O$};
\node at (36.93,29.71) {$\mathfrak{B}$};
\node at (43.03,16.67) {$\mathfrak{A}$};
\node at (-0.09,11.32) {$\mathfrak{P}$};
\node at (10.01,10.71) {$\mathfrak{Q}$};}
\DefFig{MK19_328.3}{%
\begingroup\color[HTML]{B25813}\draw[heavy] (15.88,29.41)--(0.00,2.94);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (15.88,29.41)--(31.51,2.83);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (0.00,2.94)--(31.51,2.83);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (15.88,29.41)--(18.25,15.61);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (18.25,15.61)--(0.00,2.94);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (18.25,15.61)--(31.51,2.83);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (55.47,28.35)--(40.42,2.15);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (55.47,28.35)--(70.99,2.33);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (40.42,2.15)--(70.99,2.33);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (55.47,28.35)--(57.26,15.21);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (57.26,15.21)--(40.42,2.15);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (57.26,15.21)--(70.99,2.33);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (11.15,19.26)--(8.84,15.29);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (16.11,24.57)--(17.05,18.99);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (21.02,18.78)--(23.97,13.83);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (12.79,10.41)--(8.99,7.73);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (25.10,7.69)--(21.58,10.87);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (14.18,3.88)--(19.38,4.05);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (50.62,17.72)--(48.29,13.59);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (55.18,24.02)--(55.92,19.39);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (60.13,18.22)--(63.12,13.45);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (52.86,10.28)--(48.46,7.00);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (60.58,11.04)--(64.54,7.13);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (58.91,3.44)--(53.05,3.53);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (6.76,17.91) {$\rotatebox{60}{$1,0,0$}$};
\node at (14.81,19.97) {$\rotatebox{100}{$0,1,0$}$};
\node at (25.24,17.68) {$\rotatebox{-55}{$0,0,1$}$};
\node at (9.48,12.01) {$\rotatebox{38}{$1,{-1},0$}$};
\node at (21.46,7.47) {$\rotatebox{-42}{$0,1,{-1}$}$};
\node at (46.29,16.64) {$\rotatebox{60}{$1,1,1$}$};
\node at (54.18,18.40) {$\rotatebox{100}{$1,0,0$}$};
\node at (63.97,18.63) {$\rotatebox{-55}{$1,1,0$}$};
\node at (49.38,11.39) {$\rotatebox{38}{$0,1,1$}$};
\node at (61.29,7.25) {$\rotatebox{-42}{$0,1,0$}$};
\node at (16.87,0.00) {${-1},0,1$};
\node at (57.49,-0.19) {$0,0,1$};}
\DefFig{MK19_328.4}{%
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (14.66,24.50)--(43.41,24.77);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (3.88,17.50)--(30.92,17.31);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (9.19,4.45)--(19.84,10.59);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (20.82,11.16)--(31.00,17.03);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (31.98,17.60)--(43.49,24.49);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (14.33,23.97)--(20.09,11.40);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (3.52,16.97)--(8.49,4.69);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (19.01,6.82)--(45.30,7.46);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (14.09,24.49) circle (0.57);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (43.98,24.78) circle (0.57);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (3.31,17.50) circle (0.57);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (31.49,17.31) circle (0.57);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (8.70,4.16) circle (0.57);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (20.33,10.88) circle (0.57);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (18.44,6.81) circle (0.57);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[hair] (45.87,7.47) circle (0.57);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (11.58,23.97) {$A$};
\node at (15.13,26.70) {$1,0,0$};
\node at (49.94,24.09) {$1,1,{-1}$};
\node at (0.05,17.16) {$M$};
\node at (0.47,21.14) {$\tfrac{1}{2},\tfrac{-1}{2},\tfrac{1}{2}$};
\node at (34.19,16.50) {$N$};
\node at (22.74,9.93) {$O$};
\node at (5.46,4.95) {$N'$};
\node at (19.36,4.78) {$C$};
\node at (19.72,1.28) {$0,0,1$};
\node at (46.81,5.06) {$B$};
\node at (47.52,2.13) {$0,1,0$};
\node at (7.05,0.28) {$\tfrac{-1}{2},\tfrac{-1}{2},\tfrac{1}{2}$};}
\DefFig{MK19_330.5}{%
\begingroup\color[HTML]{00586F}\draw[heavy] (14.73,32.11)--(27.22,33.45);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (27.22,33.45)--(34.41,31.49);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (34.41,31.49)--(20.80,29.96);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (20.80,29.96)--(14.73,32.11);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (14.73,32.11)--(10.48,20.79);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (20.80,29.96)--(10.48,20.79);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (20.80,29.96)--(30.34,19.87);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (34.41,31.49)--(30.34,19.87);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (34.41,31.49)--(37.36,22.83);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (37.36,22.83)--(33.28,10.88);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (30.34,19.87)--(20.08,10.23);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (30.34,19.87)--(33.28,10.88);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (10.48,20.79)--(20.08,10.23);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (10.48,20.79)--(13.41,11.89);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (13.41,11.89)--(20.08,10.23);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (20.08,10.23)--(33.28,10.88);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (25.26,41.45)--(14.73,32.11);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (14.73,32.11)--(3.84,22.45);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (25.26,41.45)--(34.41,31.49);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (34.41,31.49)--(43.97,20.60);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (25.26,41.45)--(20.80,29.96);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (20.80,29.96)--(16.79,19.27);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (3.84,22.45)--(10.48,20.79);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (10.48,20.79)--(16.79,19.27);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (3.84,22.45)--(13.41,11.89);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (13.41,11.89)--(22.82,1.72);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (16.79,19.27)--(30.34,19.87);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (30.34,19.87)--(43.97,20.60);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (16.79,19.27)--(20.08,10.23);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (20.08,10.23)--(22.82,1.72);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (43.97,20.60)--(33.28,10.88);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (33.28,10.88)--(22.82,1.72);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (25.26,41.45)--(27.22,33.45);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (3.84,22.45)--(11.89,24.56);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (22.82,1.72)--(26.66,10.56);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (86.83,42.06)--(73.43,31.67);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (86.83,42.06)--(98.94,33.87);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (86.83,42.06)--(92.59,29.80);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (98.94,33.87)--(104.87,21.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (92.59,29.80)--(104.87,21.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (92.59,29.80)--(79.28,19.69);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (73.43,31.67)--(79.28,19.69);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (73.43,31.67)--(66.43,24.17);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (66.43,24.17)--(72.12,11.83);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (79.28,19.69)--(72.12,11.83);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (79.28,19.69)--(91.76,10.83);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (91.76,10.83)--(104.87,21.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (91.76,10.83)--(84.41,2.58);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (72.12,11.83)--(84.41,2.58);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (97.06,12.35)--(104.87,21.03);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy] (97.06,12.35)--(84.41,2.58);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (10.78,33.60) {$\scriptstyle {-1},0,1$};
\node at (26.58,35.00) {$\scriptstyle {-1},1,0$};
\node at (38.92,31.70) {$\scriptstyle 0,1,0$};
\node at (20.72,26.08) {$\scriptstyle 0,0,1$};
\node at (8.10,18.05) {$\scriptstyle 0,{-1},1$};
\node at (35.12,18.40) {$\scriptstyle 1,0,0$};
\node at (36.50,24.30) {$\scriptstyle 0,1,{-1}$};
\node at (10.23,10.11) {$\scriptstyle 0,{-1},0$};
\node at (21.55,8.52) {$\scriptstyle 1,{-1},0$};
\node at (36.36,9.21) {$\scriptstyle 1,0,{-1}$};
\node at (25.60,43.20) {$\scriptstyle {-1},1,1$};
\node at (-0.15,20.62) {$\scriptstyle {-1},{-1},1$};
\node at (48.51,20.52) {$\scriptstyle 1,1,{-1}$};
\node at (21.38,17.61) {$\scriptstyle 1,{-1},1$};
\node at (24.30,0.00) {$\scriptstyle 1,{-1},{-1}$};
\node at (87.40,43.85) {$\scriptstyle 1,1,0$};
\node at (103.18,34.41) {$\scriptstyle 0,1,0$};
\node at (108.41,20.68) {$\scriptstyle 0,1,1$};
\node at (94.48,24.97) {$\scriptstyle 1,1,1$};
\node at (70.07,33.02) {$\scriptstyle 1,0,0$};
\node at (63.67,23.13) {$\scriptstyle 0,{-1},{-1}$};
\node at (80.01,16.06) {$\scriptstyle 1,0,1$};
\node at (67.43,10.82) {$\scriptstyle 0,{-1},0$};
\node at (87.43,10.45) {$\scriptstyle 0,0,1$};
\node at (102.37,11.73) {$\scriptstyle {-1},0,0$};
\node at (86.15,0.80) {$\scriptstyle {-1},{-1},0$};}
\DefFig{MK19_353.6}{%
\draw[heavy] (23.19,40.89)--(0.00,0.00);
\draw[heavy] (23.19,40.89)--(47.25,0.65);
\draw[heavy] (0.00,0.00)--(47.25,0.65);
\draw[heavy] (11.57,20.33)--(35.29,20.52);
\draw[heavy] (11.57,20.33)--(23.68,0.23);
\draw[heavy] (35.29,20.52)--(23.68,0.23);
\draw[dashes] (19.20,33.85)--(27.39,33.86);
\draw[dashes] (27.39,33.86)--(19.57,20.40);
\draw[dashes] (23.73,27.56)--(31.18,27.54);
\draw[dashes] (23.73,27.56)--(27.97,20.46);
\draw[dashes] (7.97,14.06)--(12.05,7.16);
\draw[dashes] (15.70,13.48)--(12.05,7.16);
\draw[dashes] (4.02,7.09)--(19.48,7.20);
\draw[dashes] (4.02,7.09)--(8.27,0.11);
\draw[dashes] (31.62,14.11)--(39.46,0.54);
\draw[dashes] (27.73,7.31)--(35.45,7.48);
\draw[dashes] (35.45,7.48)--(31.51,0.43);
\draw[dashes] (39.46,0.54)--(43.42,7.07);
\fill (23.30,14.28) circle (.45);
\fill (11.48,14.00) circle (.45);
\fill (13.85,4.07) circle (.45);
\fill (29.55,4.25) circle (.45);
\fill (37.49,10.87) circle (.45);
\draw[hair] (19.43,27.71) circle (.37);
\draw[hair] (29.26,24.49) circle (.37);
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (19.03,25.87) {$\scriptstyle 0,0,1$};
\node at (30.00,22.72) {$\scriptstyle 0,1,1$};
\node at (12.17,12.22) {$\scriptstyle 1,0,1$};
\node at (23.54,12.46) {$\scriptstyle 1,1,1$};
\node at (14.04,2.19) {$\scriptstyle 1,0,0$};
\node at (29.25,2.38) {$\scriptstyle 1,1,0$};
\node at (38.01,9.06) {$\scriptstyle 0,1,0$};}
\DefFig{MK25_168.1}{%
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (16.85,35.07)--(16.70,3.25);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy] (0.00,12.33)--(38.03,1.20);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (16.72,7.44)--(9.53,14.27);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (9.53,14.27)--(8.25,20.17);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (8.25,20.17) .. controls (8.90,20.59) and (11.06,22.03) .. (12.12,22.66) .. controls (13.17,23.30) and (13.77,23.62) .. (14.56,23.99) .. controls (15.36,24.36) and (16.13,24.66) .. (16.88,24.89) .. controls (17.63,25.12) and (18.22,25.18) .. (19.08,25.39) .. controls (19.94,25.60) and (20.98,25.95) .. (22.03,26.18) .. controls (23.08,26.41) and (24.82,26.67) .. (25.38,26.77);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (25.38,26.77)--(33.84,25.39);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (33.84,25.39) .. controls (34.05,25.00) and (34.72,23.92) .. (35.12,23.03) .. controls (35.51,22.14) and (35.86,21.08) .. (36.21,20.04) .. controls (36.55,19.01) and (36.89,17.91) .. (37.19,16.80) .. controls (37.48,15.69) and (37.81,14.71) .. (37.97,13.38) .. controls (38.14,12.06) and (38.14,9.61) .. (38.17,8.85);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (38.17,8.85) .. controls (37.57,8.81) and (35.59,8.19) .. (34.29,7.87) .. controls (32.98,7.55) and (31.69,7.30) .. (30.38,7.08) .. controls (29.08,6.87) and (27.69,6.66) .. (26.46,6.59) .. controls (25.23,6.53) and (24.16,6.61) .. (23.01,6.69) .. controls (21.87,6.77) and (20.60,6.94) .. (19.57,7.09) .. controls (18.54,7.23) and (17.27,7.50) .. (16.72,7.44);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (27.44,22.63)--(36.27,19.86);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (27.44,22.63)--(18.91,25.35);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (16.85,35.07)--(30.35,21.72);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (16.85,35.07)--(26.79,4.49);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes,arr] (30.35,21.72)--(26.79,4.49);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[dashes] (30.35,21.72)--(22.31,18.28);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (16.22,35.77) {$\mathfrak{p}$};
\node at (10.27,19.39) {$\mathfrak{S}$};
\node at (15.53,5.71) {$\mathfrak{s}$};
\node at (36.69,0.05) {$\mathfrak{t}$};
\node at (24.90,21.26) {$\varrho'$};
\node at (25.47,17.87) {$sd'$};
\node at (30.79,14.96) {$d'$};
\node at (21.29,3.99) {$\rotatebox{-15}{$\psi=0$}$};
\node at (32.85,10.64) {$\rotatebox{15}{$\varphi{=}{-}1$}$};}
\DefFig{MK25_184.2}{%
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (13.26,41.80)--(35.72,41.80);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (35.72,41.80)--(47.49,24.06);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (47.49,24.06)--(39.47,5.85);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (39.47,5.85)--(18.98,0.00);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (18.98,0.00)--(7.49,2.72);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (7.49,2.72)--(0.00,20.86);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (0.00,20.86)--(4.85,32.68);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (4.85,32.68)--(13.26,41.80);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (4.85,32.68)--(17.95,17.49);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (17.95,17.49)--(47.49,24.06);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (7.49,2.72)--(17.95,17.49);\endgroup
\begingroup\color[HTML]{0B1C2A}\draw[heavy] (17.95,17.49)--(18.98,0.00);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes] (27.52,34.49)--(9.82,26.92);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes] (27.52,34.49)--(38.17,21.84);\endgroup
\begingroup\color[HTML]{00586F}\draw[dashes] (27.52,34.49)--(27.46,12.34);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (27.46,12.34)--(35.87,10.50);\endgroup
\begingroup\color[HTML]{B25813}\draw[dashes] (35.87,10.50)--(38.17,21.84);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (16.06,31.13)--(12.73,29.85);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (33.20,29.76)--(34.96,27.31);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (15.08,22.51)--(16.94,20.25);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (28.30,25.25)--(28.30,27.89);\endgroup
\begingroup\color[HTML]{00586F}\draw[heavy,arr] (28.11,20.84)--(25.07,20.25);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (28.30,18.49)--(25.27,17.90);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (30.95,10.07)--(33.98,9.48);\endgroup
\begingroup\color[HTML]{B25813}\draw[heavy,arr] (38.78,16.43)--(39.27,19.47);\endgroup
\tikzset{every node/.append style={execute at begin node={\setbox0\hbox\bgroup},execute at end node={\egroup\rlap{\pdfliteral page{/Span << /ActualText () >> BDC 1 1 1 RG 0.78 w 1 J 1 j 1 Tr}\copy0\pdfliteral page{0 Tr 0 G EMC}}\box0}}}
\node at (29.62,37.45) {$\mathfrak{f}^{(\tau)}$};
\node at (18.70,32.94) {$\rotatebox{22}{$\tau\sigma'$}$};
\node at (32.61,31.42) {$\rotatebox{-45}{$\tau\sigma$}$};
\node at (15.54,25.11) {$\rotatebox{-48}{$\tau\sigma'\varrho'$}$};
\node at (21.00,21.40) {$\mathfrak{p}^{(\tau\sigma\varrho)}$};
\node at (28.84,23.93) {$\tau$};
\node at (32.36,22.78) {$\tau\sigma\varrho$};
\node at (32.67,16.98) {$\tau''\!\sigma''\!\varrho''$};
\node at (40.64,25.54) {$\mathfrak{l}^{(\tau\sigma)}$};
\node at (38.89,13.02) {$\rotatebox{82}{$\tau''\!\sigma''$}$};
\node at (26.26,10.73) {$\mathfrak{k}$};
\node at (29.00,9.34) {$\tau''$};}

\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{No. 1}{1. Positive quadratic forms (1891)}
\Source{\emph{J.\ reine angew.\ Math.} 107 (1891), pp.~278--297. English in part, with additions: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~296--322.}
\PaperTitle{\NFolio{MK08}{278}On Positive Quadratic Forms and on Algorithms Resembling Continued Fractions.}
\Center{(By Mr. \emph{Hermann Minkowski} in Bonn.)}
Essentially positive quadratic forms deserve and admit special treatment because they are the simplest forms whose value also bounds the values of all their variables. For this reason they are a natural tool for investigating sequences of discrete quantities, and in this spirit Mr. \emph{Hermite} in particular has used them time and again with considerable success.

Even when their coefficients are allowed to take arbitrary real values, not necessarily rational ones, they are still suitable forms for numbers; that is, it makes sense to restrict their variables to the integers. Viewed in this way, the forms may in particular serve as the analytic expression of certain simple geometric figures, regular point systems arranged in parallelepipeds, and any two forms that can be derived from one another by linear substitutions with integer coefficients and determinant \(\pm 1\) must be considered equivalent.

The problem then is to characterize a collection of equivalent forms, a class, completely by invariants. Only for binary forms, through the investigations of Mr. \emph{Kronecker}, has this problem been completely solved in the following sense: sufficiently many invariant expressions have been found as explicit functions of an arbitrary member of the class, in a form that makes their invariance immediately apparent. Similar insights \NFolio{MK08}{279}into forms with more variables may be expected from this investigator's most recent work.

Yet the problem just stated can be solved in another sense as well. If we succeed in singling out just one of the infinitely many forms in a class by definite conditions, then such a so-called reduced form in a sense also represents a complete system of invariants for the class, except that, starting from any given form in the class, we must first derive the expression for this system by a particular procedure (which in turn must require only finitely many arithmetic operations).

It was in this way that \emph{Lagrange}\Fn{\emph{Recherches d'Arithmétique.}\Qm{1} Mém. de l'Acad. de Berlin. 1773. p. 265. (Oeuvres de L.\Qm{2} T. III. p. 695.)}\Qt{1}{``Investigations in Arithmetic''}\Qt{2}{``Works of Lagrange''} took up the theory of binary quadratic forms and brought it to a brilliant conclusion. His results on definite forms were given a formulation by \emph{Legendre}\Fn{\emph{Théorie des Nombres,}\Qm{3} \(3^{\text{me}}\) éd. T. I. § VIII.}\Qt{3}{``Theory of Numbers''} that might well suggest the possibility of generalizing them.

From the fifth section of the ``Disquisitiones arithmeticae,''\Qm{4}\Qt{4}{``Arithmetical Investigations''} \emph{Seeber}\Fn{\emph{Untersuchungen über die Eigenschaften der positiven ternären quadratischen Formen.} Freiburg im Breisgau. 1831.} took his cue to study the analogous questions for ternary definite forms. His exceedingly laborious and not unsuccessful work received its due in a most remarkable review by \emph{Gauss}\Fn{Göttingische gelehrte Anzeigen for 1831, 2, p. 1065 (also in this Journal, vol. 20, p. 312, and in Werke, vol. II, p. 188).}. Two things in particular distinguish this review: first, it points to the geometric equivalent of a class of positive quadratic forms that we have already mentioned; second, it gives a curious identity that brings out directly an important bound on the coefficients of his reduced forms that \emph{Seeber} had found only by induction.

The laborious method and intricate proofs of \emph{Seeber} prompted \emph{Dirichlet}\Fn{\emph{Ueber die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen,} this Journal, vol. 40, 1850, p. 209.}, for whom anything that was not simple was invariably only a sign of imperfection, to treat the matter afresh from the ground up. In particular, the geometric dress that \emph{Gauss} had only \NFolio{MK08}{280}sketched in outline helped him achieve extraordinary clarity. \emph{Dirichlet}'s great advance was to work not with the cumbersome algebraic expression of the inequalities by which \emph{Seeber} had defined reduced forms, but with the inner meaning he had recognized in them: it came down to making the reduced form depend on certain shortest distances occurring in the corresponding point system.

Mr. \emph{Hermite}\Fn{This Journal, vol. 40, 1850, pp. 261-315.} followed the same principle, as simple as it was well suited to the problem, but in a purely arithmetical formulation, in his number-theoretical letters to \emph{Jacobi,} which are printed in the same volume of this Journal as \emph{Dirichlet}'s fuller account, published after an extract had already appeared in the Academy's monthly report (1848). Mr. \emph{Hermite}'s investigations deal with forms in any number of variables. They begin by establishing the fundamental theorem of reduction: the least nonzero quantity that a positive quadratic form in \(n\) variables can represent with integers, taken in its dimensionless ratio to the \(n\)th root of the determinant of the form, never exceeds a certain amount that depends only on the number \(n\). As they proceed, the investigations bear uninterrupted witness to the fruitfulness of this theorem in almost every branch of the theory of numbers; let us single out only the applications to continued fractions, complex units, and the approximate solution of equations.

In particular, this theorem readily yields, and in more than one way, the finiteness of the class number when we restrict the coefficients to integer values and the determinant to a fixed integer value. For this particular consequence, it was obviously enough to have a procedure that singles out only finitely many forms from each class, not necessarily just one. Mr. \emph{Camille Jordan}\Fn{\emph{Mémoire sur l'équivalence des formes.}\Qm{5} Journ. de l'École Polyt. T. XXIX. Cah. 48. 1880. p. 111.}\Qt{5}{``Memoir on the Equivalence of Forms''} therefore supplied a valuable addition by showing that, under certain conventions, there is at least a bound depending only on the number of variables for the greatest number of forms singled out from a class: the substitutions \NFolio{MK08}{281}that could take the selected forms into one another when they are equivalent, or into themselves, are determined in advance by the number of variables, and there are only finitely many of them.

\emph{Korkin} and \emph{Zolotarev}\Fn{Math. Annalen, vol. 6, 1873, p. 366, and vol. 11, 1877, p. 242.} opened up new points of view by taking up, and determining completely up to five variables, those special forms for which the ratio named in \emph{Hermite}'s fundamental theorem (the ratio of the minimum attainable with integers to the \(n\)th root of the determinant) is a maximum.

In this paper I am chiefly trying to fill certain gaps that are still felt in the theory of positive quadratic forms. Thus the reduced forms introduced so far for larger numbers of variables lose a feature of \emph{Lagrange}'s original reduced binary forms: they are no longer defined by a series of linear inequalities in their coefficients. It seems to me, however, a fact of quite exceptional theoretical importance that one can start with the \(\frac{1}{2}n(n+1)\)-dimensional manifold in which every quadratic form in \(n\) variables is represented by a point, with its coefficient values as coordinates, and use a finite number of \((\frac{1}{2}n(n+1)-1)\)-dimensional manifolds, all of them flat, to cut out a connected domain. In that domain---only parts of the boundary are to be included---each point represents one class of positive forms, and each such class is represented once and only once.

The \((\frac{1}{2}n(n+1)-1)\)-dimensional manifold of all forms with a fixed positive but otherwise arbitrary determinant divides such a domain into two parts, of which the one next to the origin has finite volume. The general expression for this volume is given here. This volume is connected with some interesting mean values in the theory of numbers.

It must be possible to turn any given form into a reduced form using only a finite number of operations that can be specified a priori, and in each case only the order and repetition of the operations may \NFolio{MK08}{282}depend on the starting form; this legitimate requirement will be met here.

By extending the geometric language to forms in more than three variables as well, we can not only make \emph{Hermite}'s fundamental theorem on the minimum of a positive quadratic form obvious in a certain sense, but also make the bounds needed in this theorem and in its extensions considerably tighter than those given up to now. This in turn makes possible new and far-reaching applications of the theorem.~---

\Head{\SecKey{1-s1}\HeadMark{1-h15}{1. The Fundamental Property of Essentially Positive Quadratic Forms}1.\NL The Fundamental Property of Essentially Positive Quadratic Forms.}
\emph{An essentially positive quadratic form can take values not exceeding a given quantity for only finitely many systems of integer values of its variables.}

For, as is well known, such a form \(f\) in \(n\) variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\) can always be written as the sum of the squares of \(n\) independent real linear forms in its variables:
\[\begin{gathered} f=\xi_1^2+\xi_2^2+\cdots+\xi_n^2, \\ \xi_a=\pi_{a1}x_1+\pi_{a2}x_2+\cdots+\pi_{an}x_n,\quad |\pi_{ab}|\gtrless 0\quad (a,b=1,2,\ldots n). \end{gathered}\tag{\(1^{a}\).}\]
Now an inequality \(f\leqq G\) with positive \(G\) implies \(\text{abs. }\xi_a\leqq\sqrt{G}\) for each of the linear forms. If solving these forms for their variables gives
\[x_b=\varphi_{1b}\xi_1+\varphi_{2b}\xi_2+\cdots+\varphi_{nb}\xi_n\quad (b=1,2,\ldots n),\tag{\(1^{b}\).}\]
then we must have
\[\text{abs. }x_b\leqq\sqrt{G}(\text{abs. }\varphi_{1b}+\text{abs. }\varphi_{2b}+\cdots+\text{abs. }\varphi_{nb})\quad (b=1,2,\ldots n).\]
But this system of inequalities can be satisfied by only a finite number of systems of integers \(x_1\), \(x_2\), \(\ldots\) \(x_n\). Of course, not all of these systems need satisfy \(f(x_1,x_2,\ldots x_n)\leqq G\).

\Head{\SecKey{1-s2}\HeadMark{1-h18}{2. The Geometric Interpretation of Essentially Positive Quadratic Forms}2.\NL The Geometric Interpretation of Essentially Positive Quadratic Forms.}
In a flat \(n\)-dimensional manifold, let the values of the linear forms \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) serve as coordinates for a variable \NFolio{MK08}{283}point \(P\) in such a way that the square of the line element issuing from \(P\) is expressed by the sum of the squares of the differentials \(d\xi_1\), \(d\xi_2\), \(\ldots\) \(d\xi_n\). Let \(O\) be the origin of the rectangular coordinates thus assumed. By (\(1^{a}\).) each system of values of the variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\) corresponds to a system of values \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\), and now has a point \(P\) associated with it; the form \(f(x_1,x_2,\ldots x_n)\) obviously represents the square of the distance of this point \(P\) from the fixed origin \(O\).

Which points, then, belong to the integer systems \(x_1\), \(x_2\), \(\ldots\) \(x_n\)? To find them, we first have to mark the \(n\) points \(P_1\), \(P_2\), \(\ldots\) \(P_n\) at each of which one of the \(n\) quantities \(x_1\), \(x_2\), \(\ldots\) \(x_n\) has the value 1 and the other \(n-1\) have the value zero. If the segments from the origin \(O\) to these \(n\) points are \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\), respectively, then we find the point belonging to an arbitrarily chosen system \(x_1\), \(x_2\), \(\ldots\) \(x_n\) by constructing from the origin the segment
\[\mathfrak{p}_1x_1+\mathfrak{p}_2x_2+\cdots+\mathfrak{p}_nx_n,\]
where the additions are to be understood geometrically.

We could thus reach all the points with integer parameters \(x_1\), \(x_2\), \(\ldots\) \(x_n\) as follows: In the corner with \(n\) edges formed at the point \(O\) by the \(n\) segments \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\) issuing from it---the independence of equations (\(1^{a}\).) ensures that we have a genuine corner---place an \(n\)-dimensional parallelepiped constructed with these \(n\) segments as edges. Of the \(2n\) \((n-1)\)-dimensional plane faces bounding this parallelepiped, let us regard the \(n\) that do not pass through \(O\), in their entirety, that is, with all their boundaries of various dimensions and hence in particular with all the other vertices, as no longer belonging to the \emph{region} of the parallelepiped; let us adopt a similar convention hereafter for the region of any parallelepiped we encounter. Against each of the \(2n\) bounding faces of this fundamental parallelepiped place an exact copy with the same orientation, against the still exposed faces of these parallelepipeds place another such copy, and imagine this process continued without limit. The points we seek are then found at the respective principal vertices of the parallelepipeds constructed one after another.

The full system of these points with integer parameters \NFolio{MK08}{284}\(x_1\), \(x_2\), \(\ldots\) \(x_n\) has the same arrangement about each one of its points. We therefore call it a \emph{regular point system.} We will sometimes denote such a system simply by the letter \(\mathfrak{P}\), with nothing added, or by \(\mathfrak{P}^{(n)}\) when we want to indicate its dimension. After any translation a system \(\mathfrak{P}\) either occupies entirely new points or returns exactly to the original positions of all its points.

Since the parallelepipeds to be constructed will fill the entire \(n\)-dimensional space we have assumed without gaps, and since, moreover, they can be counted by the points of the system, that is, they correspond to them one to one---by our conventions about the region of these parallelepipeds, every point of space belongs to one and only one of them---then in a region extending uniformly to infinity in every direction (think, for example, of an \(n\)-dimensional cube with an infinitely long edge) there will on average be one point of the system for every portion of space equal to the volume of the fundamental parallelepiped. From this we recognize the measure of this volume as a constant characteristic of the point system itself and entirely independent of the choice of framework by which we have joined the points; and we may aptly call the reciprocal of this measure the \emph{mean density of the point system}.

For every point system there is obviously a geometrically similar point system with mean density 1.

\Head{\SecKey{1-s3}\HeadMark{1-h25}{3. Another Proof of the Fundamental Property}3.\NL Another Proof of the Fundamental Property.}
The fundamental property of essentially positive quadratic forms proved in \Go{en-1-s1}{Section 1} can now also be seen easily by geometry.

All the bounding faces of the parallelepipeds we just imagined constructing lie in \(n\) different families, each made up of parallel, equally spaced \((n-1)\)-dimensional planes, whose intersections give precisely the points of our system. The spacings in the individual families are given by the \(n\) heights of the fundamental parallelepiped; let the lengths of these heights be \(h_1\), \(h_2\), \(\ldots\) \(h_n\).

The members of each family are to be numbered by one particular one of the \(n\) numbers \(x_1\), \(x_2\), \(\ldots\) \(x_n\). At the origin \(O\) \NFolio{MK08}{285}the zero members of all the families intersect; at a point \(P\) with integer parameters \(x_1\), \(x_2\), \(\ldots\) \(x_n\) meet the \(x_1\)th member of the first family, the \(x_2\)th of the second, \(\ldots\) the \(x_n\)th of the \(n\)th. Now the distance \(OP\) cannot be less than the perpendicular distance between two parallel \((n-1)\)-dimensional planes passing through \(O\) and \(P\). So if the distance \(OP\) is not to exceed a given length \(\sqrt{G}\), that is, if we are to have
\[f(x_1,x_2,\ldots x_n)\leqq G,\]
then the following inequalities must certainly hold:
\[\EqKey{en-eq-28-3}h_a\text{ abs. }x_a\leqq\sqrt{G}\quad (a=1,2,\ldots n).\tag{3.}\]
And again they can be satisfied by only a finite number of integers.

\Head{\SecKey{1-s4}\HeadMark{1-h29}{4. Positive Quadratic Form and Parallelepiped}4.\NL Positive Quadratic Form and Parallelepiped.}
Except in the case \(n=1\), there is always some freedom in writing a positive quadratic form \(f\) as a sum of \(n\) squares of linear forms. Geometrically it affects only the inclination of the elementary parallelepipeds to the rectangular coordinate axes that give the linear forms their interpretation: the projections of the segments \(\mathfrak{p}_b\) onto the axes of \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) are exactly the coefficients \(\pi_{1b}\), \(\pi_{2b}\), \(\ldots\) \(\pi_{nb}\) of the corresponding variable \(x_b\) in the linear forms \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\).

The shape of the elementary parallelepiped, irrespective of its position in the assumed \(n\)-dimensional space but with its initial vertex and the order of the edges there marked, uniquely determines the expression for the form \(f\) in terms of its coefficients. If this expression is to be
\[\EqKey{en-eq-31-4}f=\sum q_{ab}x_ax_b\quad \left(\begin{gathered} a,b=1,2,\ldots n \\ q_{ab}=q_{ba},\ a\gtrless b \end{gathered}\right),\tag{4.}\]
a coefficient \(q_{aa}\) with equal indices always means the square of the length of the segment \(\mathfrak{p}_a\), and a coefficient \(q_{ab}\) with different indices means the product of the lengths of the segments \(\mathfrak{p}_a\) and \(\mathfrak{p}_b\) and the cosine of the angle between them. Further, 1) the determinant of the form, \(|q_{ab}|=\Delta\), means the square of the volume of the parallelepiped, and 2) the principal minors \(\frac{\partial\Delta}{\partial q_{aa}}\) mean the squares of the volumes of its \NFolio{MK08}{286}bounding faces, which are equal in pairs. Thus the \(n\) heights of the parallelepiped are given by
\[h_a=\sqrt{\frac{\Delta}{\frac{\partial\Delta}{\partial q_{aa}}}}\quad (a=1,2,\ldots n).\]
All these relations are easiest to see by going back to the rectangular coordinate system of \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\); in any case, they will come out even more clearly in a moment.

Conversely, to a given essentially positive form \(f\) \Go{en-eq-31-4}{(4.)} there always correspond, in the same space of \(n\) dimensions, two different kinds of bounded corners with \(n\) edges, and corresponding parallelepipeds. One kind, at any rate, we have already found in \Go{en-1-s2}{Section 2}, by starting from some representation of \(f\) as the sum of the squares of \(n\) linear forms. To describe the procedure without going back over the meaning of the \(\xi\)-coordinates, let us mark on the positive sides of the rectangular coordinate axes of \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) the \(n\) points \(E_1\), \(E_2\), \(\ldots\) \(E_n\) at unit distance from \(O\), and denote the geometric segments to these points by \(\mathfrak{e}_1\), \(\mathfrak{e}_2\), \(\ldots\) \(\mathfrak{e}_n\). Then the first corner \(O(P_1P_2\ldots P_n)\) belonging to the form \(f\), the one from \Go{en-1-s2}{Section 2}, is formed simply by attaching at \(O\) the segments
\[\mathfrak{p}_b=\pi_{1b}\mathfrak{e}_1+\pi_{2b}\mathfrak{e}_2+\cdots+\pi_{nb}\mathfrak{e}_n\quad (b=1,2,\ldots n).\tag{\(4^{a}\).}\]
The success of this operation is easiest to see with a notation introduced by \emph{Grassmann}: the product of the lengths of two segments \(\mathfrak{l}\) and \(\mathfrak{m}\) and the cosine of the angle between them is to be called the \emph{inner product} of the segments and written \(\mathfrak{l}|\mathfrak{m}\). For this kind of multiplication the distributive law obviously holds in addition to the rules \(\mathfrak{e}_a|\mathfrak{e}_a=1\), \(\mathfrak{e}_a|\mathfrak{e}_b=0\) \((a\gtrless b)\), and from this it follows at once that \(\mathfrak{p}_a|\mathfrak{p}_b=q_{ab}\). On the other hand, the relations \(\mathfrak{p}_a|\mathfrak{p}_b=q_{ab}\) alone, once we use the coefficients from (\(1^{b}\).) to form the \(n\) segments
\[\mathfrak{e}_a=\varphi_{a1}\mathfrak{p}_1+\varphi_{a2}\mathfrak{p}_2+\cdots+\varphi_{an}\mathfrak{p}_n\quad (a=1,2,\ldots n),\tag{\(4^{b}\).}\]
necessarily give \(\mathfrak{e}_a|\mathfrak{e}_a=1\), \(\mathfrak{e}_a|\mathfrak{e}_b=0(a\gtrless b)\), and hence in every case a right-angled corner with \(n\) edges of unit length.

\NFolio{MK08}{287}Now in a space of \(n\) dimensions there are always two kinds of these right-angled corners (just as in the special case \(n=3\)); corners of different kinds cannot be brought into coincidence within that space along all their corresponding edges at once. We may take one kind as defined by the corner \(O(E_1E_2\ldots E_n)\) of the coordinate axes. The second kind then comes from reflecting this corner in any \((n-1)\)-dimensional plane, and the very same reflection must give a second corner belonging to \(f\) from the corner \(O(P_1P_2\ldots P_n)\) that we found first. Reflection in a plane
\[\varphi_1\xi_1+\varphi_2\xi_2+\cdots+\varphi_n\xi_n=0\]
corresponds to replacing the coefficients \(\pi_{ab}\) by
\[\pi_{ab}-2\left(\frac{\pi_{1b}\varphi_1+\pi_{2b}\varphi_2+\cdots+\pi_{nb}\varphi_n}{\varphi_1^2+\varphi_2^2+\cdots+\varphi_n^2}\right)\varphi_a\quad (a,b=1,2,\ldots n).\]
It is easy to see that in this process the sum of the squares of the linear forms \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) keeps the expression \(f\) unchanged, whereas the determinant \(|\pi_{ab}|\) changes to the opposite value, which is precisely the sign that we have indeed found a corner of a new kind.

In fact, in \(n\) dimensions we can distinguish two kinds of genuine corners with \(n\) edges in the following sense: two corners of the same kind, each with \(n\) edges, can be brought into coincidence along all their corresponding edges by continuous changes without ceasing to be genuine corners; for two corners with \(n\) edges that are of different kinds this is impossible. To say that \(n\) segments \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\) form a \emph{genuine} corner is to say that they give a parallelepiped of nonzero \(n\)-dimensional volume. We can think of this volume as a kind of product and write it \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n\). We are then dealing with what is called the \emph{exterior multiplication} of segments (the term again comes from \emph{Grassmann}). Besides the distributive and associative laws, this multiplication obviously has the rule that the product of a segment with itself is zero. Thus for two segments \(\mathfrak{l}\) and \(\mathfrak{m}\) we can see by considering \((\mathfrak{l}+\mathfrak{m})(\mathfrak{l}+\mathfrak{m})\) that \(\mathfrak{l}\mathfrak{m}=-\mathfrak{m}\mathfrak{l}\); and with the help of these rules, (\(4^{a}\).) gives \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n=|\pi_{ab}|\mathfrak{e}_1\mathfrak{e}_2\ldots\mathfrak{e}_n\). A genuine corner is thus characterized by the determinant \(|\pi_{ab}|\) not vanishing, and, as is easy to see, the kind of corner is determined by the sign of this determinant.

\NFolio{MK08}{288}In the parallelepiped that comes from a corner \((\mathfrak{p}_1,\mathfrak{p}_2,\ldots\mathfrak{p}_n)\) there is a diametrically opposite corner with the edges \(-\mathfrak{p}_1\), \(-\mathfrak{p}_2\), \(\ldots\) \(-\mathfrak{p}_n\); this second corner obviously belongs to the same quadratic form but gives the opposite product of the edges when \(n\) is odd. Thus for odd \(n\) the parallelepipeds that arise from two corresponding corners of different kinds are essentially identical: they are merely viewed differently. For even \(n\), however, two such parallelepipeds can as a rule be brought into coincidence only in a space of higher dimension.~---

Since, as we see, the quadratic form \(f\) leaves an ambiguity when it expresses a regular point system arranged in parallelepipeds in a given space, it may be more appropriate to use the \emph{linear} form for this purpose:
\[\mathfrak{p}_1x_1+\mathfrak{p}_2x_2+\cdots+\mathfrak{p}_nx_n=\mathfrak{p}.\]
The coefficients in it, to be sure, are not pure numbers but segments, specified in direction and length; yet by considering these segments alone we can find no numerical quantities other than the coefficients of \(f\) themselves. We always assume that the volume \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n\) is nonzero. In the language explained above, \(f\) would be called the inner product of this linear form \(\mathfrak{p}\) with itself, its inner square.

\Head{\SecKey{1-s5}\HeadMark{1-h37}{5. A Geometric Interpretation of the Concept of Equivalence}5.\NL A Geometric Interpretation of the Concept of Equivalence.}
Can a regular point system \(\mathfrak{P}^{(n)}\) given in one parallelepipedal arrangement admit any other such arrangements?

In any such arrangement each point of the system would have to be the starting point of a corner ending at \(n\) other points of the system and belonging to a parallelepiped that is the same in every case. No further point of the system could fall in its region, provided that the bounding faces not incident with the starting point are always excluded in their entirety. Let us first, then, join an arbitrary point \(O\) of the system to \(n\) arbitrary other points of the system, provided only that they do not all already lie together with \(O\) \NFolio{MK08}{289}in one \((n-1)\)-dimensional plane. Let the segments from \(O\) to these \(n\) points be \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\ldots\) \(\mathfrak{q}_n\). Since these segments all join points of the system, they must be related to the segments \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\) characteristic of the given arrangement by some relations
\[\mathfrak{q}_b=s_{1b}\mathfrak{p}_1+s_{2b}\mathfrak{p}_2+\cdots+s_{nb}\mathfrak{p}_n\quad (b=1,2,\ldots n),\]
with coefficients \(s_{ab}\) that are all integers and need only give a nonzero volume \(\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_n\) (that is, a nonzero determinant \(|s_{ab}|\)). Consequently any arbitrary segment \(\mathfrak{q}_1y_1+\mathfrak{q}_2y_2+\cdots+\mathfrak{q}_ny_n=\mathfrak{q}\) constructed from \(O\) with integer parameters \(y_1\), \(y_2\), \(\ldots\) \(y_n\) must in turn end at a point of the system.

Thus a point system \(\mathfrak{Q}\) built up from \(O\) in a parallelepipedal arrangement according to the linear form \(\mathfrak{q}\) just named will be entirely contained in the given point system \(\mathfrak{P}\). This system \(\mathfrak{Q}\) will coincide with \(\mathfrak{P}\) and so give a new parallelepipedal arrangement of \(\mathfrak{P}\) if the regions of the parallelepipeds of \(\mathfrak{Q}\)---taken in the sense fixed earlier---contain no points of \(\mathfrak{P}\) apart from their respective principal vertices. Now each of these parallelepipeds certainly contains the same number of points from \(\mathfrak{P}\), say \(s\), and at corresponding positions throughout, since the translations that bring \(\mathfrak{Q}\) into coincidence with itself are after all only some of the motions that bring \(\mathfrak{P}\) into coincidence with itself. In \Go{en-1-s2}{Section 2} we saw that inside an infinitely large \(n\)-dimensional cube there is on average one point of the point system \(\mathfrak{P}\) for every portion of space equal to the volume \(\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n\), and now there are evidently to be \(s\) such points on average for every portion of space equal to the volume \(\mathfrak{q}_1\mathfrak{q}_2\ldots\mathfrak{q}_n=|s_{ab}|\mathfrak{p}_1\mathfrak{p}_2\ldots\mathfrak{p}_n\). Thus the number \(s\) can only be the absolute value of the determinant \(|s_{ab}|\), and the condition for a new parallelepipedal arrangement of the point system \(\mathfrak{P}\) is \(|s_{ab}|=\pm 1\). It is geometrically obvious that when this condition holds, the segments \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) \(\mathfrak{p}_n\), conversely, must also have integer coefficients throughout when expressed as linear functions of \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\ldots\) \(\mathfrak{q}_n\).

The form \(\mathfrak{q}\) is derived from the form \(\mathfrak{p}=\mathfrak{p}_1x_1+\mathfrak{p}_2x_2+\cdots+\mathfrak{p}_nx_n\) by the substitution
\[x_a=s_{a1}y_1+s_{a2}y_2+\cdots+s_{an}y_n\quad (a=1,2,\ldots n),\]
and it is clear that under the same substitution the quadratic \NFolio{MK08}{290}form \(\mathfrak{p}|\mathfrak{p}=f\) becomes a quadratic form \(g\) that appears as the inner square of \(\mathfrak{q}\). The properties of the corresponding point systems make it clear why a form \(g\) derived from a form \(f\) by such a linear substitution with integer coefficients is said to be \emph{contained} in the form \(f\), and likewise why it is called \emph{equivalent} to the form \(f\) when the determinant \(|s_{ab}|=\pm 1\). We speak of proper or improper equivalence according as \(|s_{ab}|=1\) or \(=-1\), that is, according as the coincident point systems for \(f\) and \(g\) are to be derived from corners of the same or different kinds. Since for odd \(n\) the substitution \(x_1=-y_1\), \(x_2=-y_2\), \(\ldots\) \(x_n=-y_n\) makes every form improperly equivalent to itself as well, this last distinction matters only for even \(n\); of course, even then forms may under certain circumstances be both properly and improperly equivalent to each other.

A \emph{class} of equivalent forms thus corresponds to the totality of all possible parallelepipedal arrangements of a point system \(\mathfrak{P}\).

\Head{\SecKey{1-s6}\HeadMark{1-h43}{6. The Minimum of an Essentially Positive Quadratic Form}6.\NL The Minimum of an Essentially Positive Quadratic Form.}
In a regular point system \(\mathfrak{P}^{(n)}\) arranged in parallelepipeds, let us imagine two \(n\)-dimensional balls constructed about an arbitrary point \(O\) of the system as center. Let the radius of one be the least of the heights of the elementary parallelepiped, and the radius of the other the least of the lengths of its edges. By \Go{en-eq-28-3}{(3.)} no point of the system other than \(O\) can fall in the interior of the first ball; in contrast, two such points certainly lie at the ends of a particular diameter of the second ball, which in any event is no smaller. By \Go{en-1-s1}{Section 1} or \Go{en-1-s3}{3} we can determine all the points in the shell between the two balls, including the boundaries; by the theorems there, their number is finite. Among these points there will be one or perhaps several pairs nearest to the point \(O\). We denote the distance of these nearest points from \(O\) by \(\sqrt{M}\); by the regularity of the point system, this is also the least distance between any two points in the whole system. At the same time, \(M\) is the least nonzero quantity that the quadratic form \(f\) belonging to the given arrangement of the system can represent with integers; \NFolio{MK08}{291}we call \(M\) the \emph{minimum} of this form \(f\). The following important property is now almost obvious:

\emph{The least distance between two points in a regular point system cannot exceed a certain amount determined by the mean density of the system.}

For imagine marking out an \(n\)-dimensional cube with edge \(\frac{1}{\sqrt{n}}\sqrt{M}\) around each point of the system, taking the point each time as the center of the cube---we may, for instance, imagine all these cubes with the same orientation. The points of such a cube farthest from its center are its vertices, and their distance from the center is \(\frac{1}{2}\sqrt{n}\) times the edge, hence here \(\frac{1}{2}\sqrt{M}\). Given the meaning of the length \(\sqrt{M}\), these cubes can therefore never penetrate one another. At most they may sometimes meet at their vertices, but otherwise they must leave some free space between them beyond their faces. If we take this free space into account, then in a space extending uniformly to infinity in every direction there is on average less than one point of the system for every portion of space equal to the volume of one of the cubes. By the considerations in \Go{en-1-s2}{Section 2}, this volume must therefore be smaller than the volume of the elementary parallelepiped; that is, we have
\[\left(\frac{1}{\sqrt{n}}\sqrt{M}\right)^{n}<\sqrt{\Delta},\]
or
\[M<n\sqrt[n]{\Delta},\tag{\(6^{a}\).}\]
which proves our assertion. In the very simple case \(n=1\), which we have passed over in silence here, the equality sign would obviously have to replace \(<\) in these formulas.

In this way we have put Mr. \emph{Hermite}'s fruitful theorem on the minimum of a positive quadratic form in its proper light, and at the same time found in \(n\sqrt[n]{\Delta}\) a much tighter bound on this minimum than any previously known, except for the smallest values of \(n\) (see Section 10 below). But we can immediately tighten this bound still further. For if we construct around each point of the system as center \NFolio{MK08}{292}an \(n\)-dimensional ball of radius \(\frac{1}{2}\sqrt{M}\), then these balls, circumscribed about the cubes constructed before, must likewise be completely disjoint and still leave some free space between them. So the volume of such a ball must also be smaller than the volume of the elementary parallelepiped. Now the volume of an \(n\)-dimensional ball of radius 1 is known to be
\[\frac{\{\Gamma(\frac{1}{2})\}^{n}}{\Gamma\left(1+\frac{n}{2}\right)},\]
that is, according as \(n\) is even or odd,
\[\frac{\pi^{\frac{n}{2}}}{1\cdot 2\cdot 3\cdots\frac{n}{2}}\text{ or }\frac{2^{\frac{n+1}{2}}\pi^{\frac{n-1}{2}}}{1\cdot 3\cdot 5\ldots n};\]
so we find
\[\frac{\{\Gamma(\frac{1}{2})\}^{n}}{\Gamma\left(1+\frac{n}{2}\right)}(\frac{1}{2}\sqrt{M})^{n}<\sqrt{\Delta}.\tag{\(6^{b}\).}\]
Using the asymptotic expression for the \(\Gamma\)-function, we readily get
\[M<\frac{2n}{\pi e}\sqrt[n]{n\pi e^{\frac{1}{3n}}}\sqrt[n]{\Delta},\]
so that for large values of \(n\) this second bound on the minimum is about \(\frac{2}{\pi e}=0{.}234\ldots\) times the earlier one. Later we will see still tighter bounds for the minimum.

\Head{\SecKey{1-s7}\HeadMark{1-h48}{7. Application to the Theory of Algebraic Numbers}7.\NL Application to the Theory of Algebraic Numbers.}
One of the first applications Mr. \emph{Hermite} made of the existence of a bound on the minimum of positive quadratic forms concerned the theory of algebraic numbers. The great advances made in this area since then, along with the more natural bound on the minimum found above, allow us to go substantially deeper into this application and at the same time present it in a more satisfactory form.

\NFolio{MK08}{293}Let \(\theta\) be a root of an irreducible equation with integer coefficients of degree \(n\) greater than one, and let \(\mathfrak{o}\) denote the system of all algebraic integers that can be expressed as rational functions of \(\theta\) with integer coefficients. Further, let \(\omega_1\), \(\omega_2\), \(\ldots\) \(\omega_n\) be any sequence of \(n\) numbers from \(\mathfrak{o}\) for which the square of the determinant
\[|\omega_k^{(h)}|\quad (h,k=1,2,\ldots n)\]
formed from the \(n\) conjugate rows is nonzero and also as small as possible in absolute value, and let \(D\) be the resulting value of this square, the so-called \emph{discriminant} of \(\mathfrak{o}\). The system \(\mathfrak{o}\) then consists exactly of the values of the form
\[\omega_1x_1+\omega_2x_2+\cdots+\omega_nx_n=\omega\]
for all possible integers \(x_1\), \(x_2\), \(\ldots\) \(x_n\), and these values are all distinct from one another\Fn{\emph{Kronecker,} Grundzüge einer arithmetischen Theorie der algebraischen Grössen. Commemorative publication for the anniversary of Mr. \emph{Kummer}'s doctorate. This Journal, vol. 92, p. 99. --- \emph{Dedekind,} Allgemeine Zahlentheorie (Suppl. XI to Vorlesungen über Zahlentheorie by \emph{Dirichlet,} 3rd ed.). --- For our particular purpose, \emph{Dedekind}'s definitions are especially well suited; in what follows, the references marked with the letter \emph{D.} are to the work just named.}. If we use the same symbols \(x_1\), \(x_2\), \(\ldots\) \(x_n\) for the variables of any essentially positive form \(f\) with the corresponding number \(n\) of variables, then a regular point system \(\mathfrak{O}\) built up in parallelepipeds according to this form \(f\) can in a sense serve as a carrier for the whole system of numbers \(\mathfrak{o}\); we need only decide which point is to correspond to the number \(\omega=0\).

Following Mr. \emph{Dedekind}, we understand by an \emph{ideal} of the domain \(\mathfrak{o}\) any system of numbers \(\mathfrak{a}\) contained in \(\mathfrak{o}\) and not consisting of the number zero alone, to which no new numbers can be added either by taking sums and differences of its numbers or by multiplying its numbers by numbers from \(\mathfrak{o}\) (\emph{D.} § 168). The carrier of an ideal \(\mathfrak{a}\) is a regular \(n\)-dimensional point system \(\mathfrak{A}\), contained in the point system \(\mathfrak{O}\) in the sense of \Go{en-1-s5}{Section 5} and itself admitting parallelepipedal arrangements. The quotient of the mean density of the point system \(\mathfrak{O}\) by the mean density of this point system \(\mathfrak{A}\) contained in it is called the \emph{norm} of the ideal \(\mathfrak{a}\), written \(\operatorname{Nm}(\mathfrak{a})\). There are always only finitely many ideals with the same \NFolio{MK08}{294}norm. The system \(\mathfrak{o}\), itself an ideal, is obviously the only one of norm 1. The totality of all numbers in \(\mathfrak{o}\) divisible by a specified nonzero number \(\eta\) from \(\mathfrak{o}\) constitutes a so-called \emph{principal ideal} \(\mathfrak{o}\eta\); the norm of such an ideal is the absolute value of the norm of \(\eta\), that is, of the product of the \(n\) conjugate numbers \(\eta'\), \(\eta''\), \(\ldots\) \(\eta^{(n)}\) that stand in the same relation to the individual \(n\) roots of the original irreducible equation as the number \(\eta\) does to the root \(\theta\) of that equation.

By the \emph{product} \(\mathfrak{a}\mathfrak{b}\) of two ideals \(\mathfrak{a}\) and \(\mathfrak{b}\) we understand the totality of all numbers that can be written as a product of a number in \(\mathfrak{a}\) and a number in \(\mathfrak{b}\), or as a sum of several such products. The product \(\mathfrak{a}\mathfrak{b}\) is again an ideal, and its norm is the product of the norms of \(\mathfrak{a}\) and \(\mathfrak{b}\) (\emph{D.} § 170). Relations between products of ideals allow us to draw conclusions just like those we draw from relations between products of rational integers; the ideal \(\mathfrak{o}\) plays the role of the number 1.

For every nonzero number \(\mu\) in an ideal \(\mathfrak{a}\) there is a definite ideal \(\mathfrak{m}\) that satisfies the equation \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{m}\) and is thus capable, when introduced as a factor, of turning the ideal \(\mathfrak{a}\) into a principal ideal (\emph{D.} § 175). Ideals are classified by the multipliers capable of turning them into principal ideals, and it is about these multipliers that we will now derive an important theorem. To that end, however, we start with a quadratic form \(f\) of a special kind, namely, we set
\[f=\sum_{h}\lambda_h(\text{abs. }\omega_1^{(h)}x_1+\omega_2^{(h)}x_2+\cdots+\omega_n^{(h)}x_n)^{2}\quad (h=1,2,\ldots n);\]
the linear forms in this expression are to be the \(n\) forms conjugate to the form \(\omega\); by \((\text{abs.})^{2}\) we mean the square of the absolute value of such a form, with the variables taken to be real quantities; and the \(\lambda_h\) are to be arbitrary positive constants. Such an \(f\) is an essentially positive quadratic form, and the determinant of this form is given by \(\prod\limits_{h}\lambda_h\text{ abs. }D\), with \(\text{abs. }D\) understood as the absolute value of the discriminant \(D\). Thus the mean density in the point system \(\mathfrak{A}\) belonging to an ideal \(\mathfrak{a}\) will be
\[1:\operatorname{Nm}(\mathfrak{a})\sqrt{\prod_{h}\lambda_h\text{ abs. }D}.\]
\NFolio{MK08}{295}Let us now fix our attention on a point in the point system \(\mathfrak{A}\) that lies as close as possible to the origin and use the bound given in (\(6^{a}\).) for the least distance between two points in a regular point system. From the position of this point we can then find \(n\) numbers \(x_1\), \(x_2\), \(\ldots\) \(x_n\) for which
\[\omega_1x_1+\omega_2x_2+\cdots+\omega_nx_n=\mu\]
is a number in \(\mathfrak{a}\), and at the same time we find that these numbers give
\[\sum_{h}\lambda_h(\text{abs. }\mu^{(h)})^{2}<n\sqrt[n]{\prod_{h}\lambda_h(\operatorname{Nm}\mathfrak{a})^{2}\text{ abs. }D}\quad (h=1,2,\ldots n).\]
For a reason that will soon be clear, we should lay particular stress on the fact that the sign here is \(<\) and not, say, \(\leqq\). Now a sum of \(n\) positive quantities is never less than \(n\) times the \(n\)th root of the product of the \(n\) quantities. Using this and writing \((\operatorname{Nm}\mu)^{2}\) for \(\prod\limits_{h}(\text{abs. }\mu^{(h)})^{2}\), we can deduce from the preceding inequality the further inequality
\[n\sqrt[n]{\prod_{h}\lambda_h(\operatorname{Nm}\mu)^{2}}<n\sqrt[n]{\prod_{h}\lambda_h(\operatorname{Nm}\mathfrak{a})^{2}\text{ abs. }D}\quad (h=1,2,\ldots n).\]
If \(\mathfrak{m}\) is the ideal that satisfies the equation \(\mathfrak{o}\mu=\mathfrak{a}\mathfrak{m}\), then we have \(\operatorname{Nm}(\mathfrak{a})\operatorname{Nm}(\mathfrak{m})=\pm\operatorname{Nm}(\mu)\), and thus we find
\[\operatorname{Nm}(\mathfrak{m})<\sqrt{\text{abs. }D}.\]
\emph{For every ideal there is at least one multiplier that makes it a principal ideal and whose norm is less than the square root of the absolute value of the discriminant.}

A particular consequence is the familiar theorem that a finite number of multipliers is enough to turn all ideals into principal ideals\Fn{This theorem goes back to Mr. \emph{Kronecker}. Cf. the remarks on p. 64 of the commemorative publication for the anniversary of Mr. \emph{Kummer}'s doctorate, this Journal, vol. 92.}. Another, very noteworthy consequence is this: since the norm of an ideal is an integer at least equal to one, the last inequality gives \(1<\sqrt{\text{abs. }D}\), so \(D\) must differ from \(\pm 1\); that is:

\emph{Every discriminant contains prime numbers as factors.}

This property, which touches the very nature of algebraic numbers, is stated by Mr. \NFolio{MK08}{296}\emph{Kronecker} on page 21 of the commemorative publication cited below; but no proof of this property has yet been published.

More generally, the smallest numbers, positive or negative, up to certain bounds depending on the order \(n\) in question, do not occur as values of discriminants.

For if we use the second bound found in \Go{en-1-s6}{Section 6} for the minimum of a positive quadratic form and otherwise follow exactly the same procedure as for the first bound, we find a sharper inequality, namely
\[\operatorname{Nm}(\mathfrak{m})<\frac{\Gamma\left(1+\frac{n}{2}\right)}{\{\Gamma(\frac{1}{2})\}^{n}}\frac{2^{n}}{n^{\frac{n}{2}}}\sqrt{\text{abs. }D}.\tag{\(7^{b}\).}\]
We can again combine this with the inequality \(1\leqq\operatorname{Nm}(\mathfrak{m})\); we see, then, that the absolute value of a discriminant of order \(n\) certainly always exceeds the quantity \(\frac{\left(\frac{\pi e}{2}\right)^{n}}{n\pi e^{\frac{1}{3n}}}\).

Let us also apply the last bound found for the norm of a multiplier to an example. Mr. \emph{Wolfskehl}\Fn{This Journal, vol. 99, p. 173.} recently showed that the second factor of the class number for the numbers formed from the 13th roots of unity is equal to one. Apart from using \emph{Reuschle}'s tables, his proof required quite involved calculations. We can reach the same theorem more simply here and can add that the same thing happens for the 17th and 19th roots of unity. Indeed, later on we will be able to extend this result still further by similar means.

If \(\lambda\) is an odd prime number, the second factor of the class number for the numbers formed from the \(\lambda\)th roots of unity---we are using \emph{Kummer}'s terminology for the moment---is the same as the class number for the numbers formed from the \(\frac{\lambda-1}{2}\) two-term periods of these roots of unity. The discriminant of the system of these latter numbers has the expression \(\lambda^{\frac{1}{2}(\lambda-3)}\); if we substitute \NFolio{MK08}{297}this quantity for \(D\) in inequality (\(7^{b}\).) and at the same time put \(\frac{\lambda-1}{2}\) for \(n\), the right-hand side takes the following values:
\[\begin{array}{rllllll} \text{for }\lambda= & 5, & 7, & 11, & 13, & 17, & 19, \\ & 1,\ldots & 2,\ldots & 13,\ldots & 34,\ldots & 311,\ldots & 1027,\ldots \end{array}.\]
We would thus have to look at most up to these bounds for the norms of multipliers that produce actual numbers, and if all the numbers up to these bounds can be decomposed into actual factors, then in the cases under consideration there are no ideal multipliers and accordingly no ideal numbers at all. Now we learn from \emph{Reuschle}'s tables that for the values of \(\lambda\) just listed all numbers below 1000 can be decomposed into actual factors. For \(\lambda=19\), then, it remains only to establish that the primes between 1000 and 1027, namely 1009, 1013, 1019, 1021, can likewise be decomposed in this way within the domain determined by the corresponding two-term periods. Now for the prime number 19, the numbers 1009 and 1021 belong to the exponent 18, and the number 1013 belongs to the exponent 9; so these numbers are themselves still prime numbers in the domain of numbers of the two-term periods in question. Finally, the number 1019 belongs modulo 19 to the exponent 6, so its prime factors will depend on the three six-term periods of the 19th roots of unity. These are the roots of the equation \(\eta^{3}+\eta^{2}-6\eta-7=0\), whose discriminant has the value \(D=19^{2}\). Now according to \emph{Reuschle}'s tables, in the domain determined by these roots the numbers up to \(\sqrt{D}=19\) can be decomposed into actual factors. Thus there can be no ideal divisors in this domain, and 1019 must therefore also be capable of decomposition into three actual factors.

\Center{(To be continued in one of the next issues.)}
\selectlanguage{english}\frenchspacing
\UnitStart{2}{No. 2}{2. Arithmetical theorems (1891)}
\Source{\emph{C.\ R.\ Acad.\ Sci.\ Paris} 112 (1891), pp.~209--212. English, somewhat shortened: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~322--324.}
\PaperTitle{Arithmetic Theorems.}
\NFolio{MK09}{261}\Center{IX.}
\Center{Excerpt from a Letter from Mr. H. \Sp{Minkowski} to M. \Sp{Hermite}.}
\Center{(Comptes rendus de l'Académie des Sciences, vol. 112, pp. 209--212.)}
``The geometric method of my paper\Fn{\emph{Über die positiven quadratischen Formen und über kettenbruchähnliche Algorithmen}\Qm{6} (Crelle's Journal, vol. 107, p. 278). These Collected Papers, vol. I, pp. 243--260.}\Qt{6}{``On Positive Definite Quadratic Forms and on Algorithms Resembling Continued Fractions''}, translated into purely analytic language, leads to the following theorem, which has a very wide range of applications:

``\emph{Let \(n\) be a number greater than \(1\), and let \(\xi\), \(\eta\), \(\zeta\), \(\ldots\) be \(n\) independent linear forms in \(n\) variables \(x\), \(y\), \(z\), \(\ldots\). Among these forms let there be \(\beta\) pairs of complex conjugates, with the remaining \(n-2\beta=\alpha\) forms real. Either of the numbers \(\alpha\) and \(\beta\) may also be zero. Let \(\Delta\) be the determinant of the forms \(\xi\), \(\eta\), \(\zeta\), \(\ldots\). Finally, let \(p\) be any quantity \(\geqq 1\). One can always assign integer values to \(x\), \(y\), \(z\), \(\ldots\) so that the sum}
\[(\operatorname{abs.}\xi)^{p}+(\operatorname{abs.}\eta)^{p}+(\operatorname{abs.}\zeta)^{p}+\cdots\]
\emph{is nonzero and at the same time less than the quantity}
\[\left\{\left(\frac{2}{\pi}\right)^{\beta}\frac{\Gamma\left(1+\frac{n}{p}\right)}{\left[\Gamma\left(1+\frac{1}{p}\right)\right]^{\alpha}2^{-\frac{2\beta}{p}}\left[\Gamma\left(1+\frac{2}{p}\right)\right]^{\beta}}\operatorname{abs.}\Delta\right\}^{\frac{p}{n}},\]
\emph{which is itself less than}
\[n(\operatorname{abs.}\Delta)^{\frac{p}{n}}.\]
Here abs. means `absolute value of' and \(\Gamma\) denotes the gamma function.

``Following a path you pointed out in your admirable letters to Jacobi, I will draw several fundamental conclusions about algebraic numbers from the theorem I have just stated.

\NFolio{MK09}{262}``Take any irreducible algebraic field of order \(n\), and let \(\xi\) be a linear form that, as its \(n\) variables \(x\), \(y\), \(z\), \(\ldots\) range over all integer values, represents all the algebraic integers of this field. Further, let \(\eta\), \(\zeta\), \(\ldots\) be the \(n-1\) forms conjugate to \(\xi\). The discriminant of the field is given by the square of the determinant \(\Delta\), and this square is a rational integer \(D\) with sign \((-1)^{\beta}\). Using the inequality
\[(\operatorname{abs.}\xi\eta\zeta\ldots)^{p}\leqq\left[\frac{(\operatorname{abs.}\xi)^{p}+(\operatorname{abs.}\eta)^{p}+(\operatorname{abs.}\zeta)^{p}+\cdots}{n}\right]^{n}\]
and noting that \(\operatorname{abs.}\xi\eta\zeta\ldots\) is an integer \(\geqq 1\) provided that \(x\), \(y\), \(z\), \(\ldots\) are integers and are not all zero, we find that the inequalities of the theorem just stated imply the following:
\[1<\left\{\left(\frac{2}{\pi}\right)^{\beta}\frac{n^{-\frac{n}{p}}\Gamma\left(1+\frac{n}{p}\right)}{\left[\Gamma\left(1+\frac{1}{p}\right)\right]^{\alpha}2^{-\frac{2\beta}{p}}\left[\Gamma\left(1+\frac{2}{p}\right)\right]^{\beta}}\right\}^{2}\operatorname{abs.}D<\operatorname{abs.}D.\]

``Leaving the middle term aside for now, we have thus proved the profound postulate of Mr. \Sp{Kronecker}\Fn{Crelle's Journal, vol. 92 (Werke, vol. II, p. 269).}, that every discriminant is different from \(\pm 1\), that is, that \emph{every discriminant has prime numbers as factors.} That is a detail that deserves close attention. Every irrational algebraic number thus has its critical primes, just as every irrational algebraic function has its branch points.

``The term we left aside gives us more informative lower bounds for the absolute value of a discriminant. Since these further bounds, which still involve the number \(\beta\), grow indefinitely with the order \(n\), it is clear that \emph{any given number can be a discriminant for only finitely many orders \(n\).}

``How should we best choose the quantity \(p\), which so far has been subject only to the condition that it be at least one? It is easy to see that the bounds we have just discussed must increase as the value of \(p\) decreases. It is not, then, when \(p\) is equal to \(2\), the value that corresponds to quadratic forms, but when \(p=1\) that these bounds reach their highest values. This gives us, finally, the following theorem:

``\emph{The absolute value of the discriminant of an algebraic field that is one of \(n\) conjugate fields, of which \(2\beta\) are complex and \(n-2\beta\) are real, is always greater than}
\[\left[\left(\frac{\pi}{4}\right)^{\beta}\frac{n^{n}}{2\cdot 3\ldots n}\right]^{2}.\]

\NFolio{MK09}{263}``For example, a discriminant of the second order must be either \(>4\) or \(<-2\).\(\ldots\). The smallest values, \(5\) and \(-3\), occur in the equations \(\omega^{2}+\omega-1=0\) and \(\omega^{2}+\omega+1=0\).

``A discriminant of the third order must be either \(>20\).\(\ldots\) or \(<-12\).\(\ldots\). From the sharp bound on the minimum of positive definite ternary quadratic forms, we would have derived the inequalities \(D\geqq 13{.}5\) or \(\leqq -13{.}5\) by proceeding in much the same way. The bound we found above is admittedly not sharp, then, but even so it already gives us results that quadratic forms have yet to yield.''

\selectlanguage{english}\frenchspacing
\UnitStart{3}{No. 3}{3. On the geometry of numbers (1891)}
\Source{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 1 (1891), pp.~64--65. English: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~324--325.}
\PaperTitle{\NFolio{MK10}{64}On the Geometry of Numbers.}
\Center{By}
\Center{\textbf{H. Minkowski} (Bonn).}
When rectangular coordinates are introduced in space, systems of three \Sp{integers} correspond to discrete points scattered through space in such a way that there is one within a certain distance of any given point in space. The speaker calls the totality of all these points with integer coordinates the three-dimensional \Sp{number lattice}. Under the title ``\Sp{Geometry of Numbers}'' he includes geometric studies of the three-dimensional number lattice and of the corresponding figure in the plane, and in a broader sense also the extension of the results of such studies to manifolds of arbitrary dimension. Of course every statement about number lattices has a purely arithmetical core. But the word ``geometry'' is entirely in place in view of the questions that geometric intuition helps us ask and the methods of investigation that take their direction throughout from geometric concepts.

The speaker has asked himself chiefly two questions about number lattices. They complement each other in a certain respect and have the following in common: speaking specifically of space, in each case we are dealing with a very general category of bodies constructed so as to enclose a specified point of the number lattice---say the origin---in a certain way, and in each case a certain property of these bodies in relation to the number lattice is to follow from the size of their volume alone.

The first category consists of all bodies that have the origin as a center and whose boundary is nowhere concave on the outside; the property in question for this category is as follows: If the volume of a body of this category is \(\geqq 2^{3}\), then the body necessarily contains other points of the number lattice besides the origin.

The second category of bodies is broader still; it consists of all bodies that contain the origin and whose surface, viewed from the origin, presents just one point in each direction. The property in question for this second category is as follows: If the volume of a body of this category is \NFolio{MK10}{65}\[\leqq 1+\frac{1}{2^{3}}+\frac{1}{3^{3}}+\frac{1}{4^{3}}+\cdots,\]
then we can always specify deformations of the body that leave its volume unchanged, keep the origin fixed, and leave straight lines straight, and after which every point of the number lattice except the origin lies outside the body.

The speaker points out the extraordinary reach of these theorems, which in all their generality sound as simple as they do plausible.

\selectlanguage{english}\frenchspacing
\UnitStart{4}{No. 4}{4. Letter to Hermite (1893)}
\Source{\emph{Bull.\ Sci.\ Math.} (2) 17 (1893), pp.~24--29. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~325--327.}
\PaperTitle{Excerpt from a Letter Addressed to M. Hermite.}
\NFolio{MK11}{266}\Center{XI.}
\Center{(Bulletin des Sciences mathématiques, 2nd series, vol. XVII, pp. 24--29.)}
Please allow me, sir, to give you a quick summary of my book.\Fn{[Note of this edition.] The book is \emph{Geometrie der Zahlen}\Qm{7}, whose first part appeared in 1896. The edition of 1911 names it here.}\Qt{7}{``Geometry of Numbers''} Most of the book deals with functions \(\varphi\) of \(n\) variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\) that, like the square root of a positive definite quadratic form, satisfy the conditions
\[\EqKey{en-eq-84-A}\left\{\begin{gathered}\varphi(x_1, x_2, \ldots, x_n)>0,\quad\text{if it is not the case that}\quad x_1=0,\quad x_2=0,\quad\ldots,\quad x_n=0,\\ \varphi(0, 0, \ldots, 0)=0,\\ \varphi(tx_1, tx_2, \ldots, tx_n)=t\varphi(x_1, x_2, \ldots, x_n),\quad\text{if}\quad t>0,\end{gathered}\right.\tag{A}\]
\[\EqKey{en-eq-84-B}\varphi(x_1+y_1, x_2+y_2, \ldots, x_n+y_n)\leqq\varphi(x_1, x_2, \ldots, x_n)+\varphi(y_1, y_2, \ldots, y_n),\tag{B}\]
and
\[\EqKey{en-eq-84-C}\varphi(-x_1, -x_2, \ldots, -x_n)=\varphi(x_1, x_2, \ldots, x_n).\tag{C}\]

Let \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_\nu\) be a finite number of linear forms with real coefficients in the variables \(x_1\), \(x_2\), \(\ldots\), \(x_n\), and suppose that \(n\) of these forms have a nonzero determinant. Let
\[\Phi(x_1, x_2, \ldots, x_n)\]
be the maximum of the absolute values of \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_\nu\). Such a function \(\Phi\) will obviously satisfy the conditions for a function \(\varphi\).

I first establish this theorem:

If \(\varphi\) is any solution of \Go{en-eq-84-A}{(A)}, \Go{en-eq-84-B}{(B)}, \Go{en-eq-84-C}{(C)} and \(\delta\) is a positive quantity chosen at will, we can always find functions \(\Phi\) of the kind I have just described such that, for all possible values of \(x_1\), \(x_2\), \(\ldots\), \(x_n\), we have
\[1\leqq\frac{\varphi}{\Phi}<1+\delta.\]

It follows that the integral \(\int\int\ldots\int dx_1dx_2\ldots dx_n\) over the domain \(\varphi(x_1,\penalty300  x_2,\penalty300  \ldots,\penalty300  x_n)\leqq 1\) always has a definite value. Let \(J\) be this value. I then prove that \emph{one can always find integers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) for which}
\[\EqKey{en-eq-88-I}0<\varphi(x_1, x_2, \ldots, x_n)\leqq\frac{2}{\sqrt[n]{J}}.\tag{I}\]

\NFolio{MK11}{267}I add the following supplementary theorem:

It can happen that there are no integers \(x_1\), \(x_2\), \(\ldots\), \(x_n\) for which
\[0<\varphi(x_1, x_2, \ldots, x_n)<\frac{2}{\sqrt[n]{J}},\]
but only for functions \(\Phi\) formed from a number \(\nu\) of linear forms that is \(\leqq 2^{n}-1\).

The simplest application of theorem \Go{en-eq-88-I}{(I)} is the following:

If \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\) are \(n\) linear forms with arbitrary real coefficients and determinant equal to \(\pm 1\), we can always give \(x_1\), \(x_2\), \(\ldots\), \(x_n\) integer values, not all zero, so that the absolute values of \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\) are all \(\leqq 1\).

The more precise statement of this theorem is that one can find integers \(x_1\), \(x_2\), \(\ldots\), \(x_n\), not all zero, such that the absolute values of \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\) are all \(<1\), except when a linear substitution with integer coefficients and determinant \(\pm 1\) can transform the forms \(\xi_1\), \(\xi_2\), \(\ldots\), \(\xi_n\), in some order, into
\[x_1,\quad a_{21}x_1+x_2,\quad\ldots,\quad a_{n1}x_1+a_{n2}x_2+\cdots+x_n.\]

So, for example, if \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\) are any real quantities and \(T\) is a quantity \(>1\), there will be integers \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\), \(x_n\), with \(x_n\) nonzero, such that the absolute values of
\[x_1-a_1x_n,\quad x_2-a_2x_n,\quad\ldots,\quad x_{n-1}-a_{n-1}x_n,\quad\frac{x_n}{T^{n}}\]
are all \(<\frac{1}{T}\), except when \(T\) is an integer and \(a_1\), \(a_2\), \(\ldots\), \(a_{n-1}\), in some order, can be written as \(\frac{T_1}{T}\), \(\frac{T_2}{T^{2}}\), \(\ldots\), \(\frac{T_{n-1}}{T^{n-1}}\), with \(T_1\), \(T_2\), \(\ldots\), \(T_{n-1}\) integers relatively prime to \(T\).

Applying theorem \Go{en-eq-88-I}{(I)} to the function \(\Phi\) defined by the \(2n-2\) forms
\[x_1-a_1x_n\pm\frac{x_n}{S},\quad x_2-a_2x_n\pm\frac{x_n}{S},\quad\ldots,\quad x_{n-1}-a_{n-1}x_n\pm\frac{x_n}{S},\]
we conclude that we can always find integers \(x_1\), \(x_2\), \(\ldots\), \(x_{n-1}\), \(x_n\) with no common divisor other than one and with \(x_n\) positive, such that the absolute values of
\[\frac{x_1}{x_n}-a_1,\quad\frac{x_2}{x_n}-a_2,\quad\ldots,\quad\frac{x_{n-1}}{x_n}-a_{n-1}\]
\NFolio{MK11}{268}are less than an arbitrarily chosen positive quantity \(\varepsilon\) and at the same time
\[<\frac{n-1}{nx_n^{\frac{n}{n-1}}}.\]

Using certain other functions \(\varphi\), we get analogous theorems for complex quantities.

The theorems I set out in my last letter are also particular consequences of theorem \Go{en-eq-88-I}{(I)}. Finally, \Sp{Dirichlet}'s theorems on complex units follow from this theorem.

Next I establish this generalization of theorem \Go{en-eq-88-I}{(I)}:

For every function \(\varphi\) satisfying conditions \Go{en-eq-84-A}{(A)}, \Go{en-eq-84-B}{(B)}, \Go{en-eq-84-C}{(C)}, one can find \(n^{2}\) integers \(l_{hk}\) with nonzero determinant such that
\[\varphi(l_{11}, l_{21}, \ldots, l_{n1})\varphi(l_{12}, l_{22}, \ldots, l_{n2})\ldots\varphi(l_{1n}, l_{2n}, \ldots, l_{nn})\leqq\frac{2^{n}}{J}.\]

The determinant \(|l_{hk}|\) will then always be \(\leqq 1\cdot 2\ldots n\).

I also make a few remarks on the extreme cases of this relation. Here I cite only these two applications of the theorem:

Let \(a_{hk}(h,\penalty300  k=1,\penalty300  2,\penalty300  \ldots,\penalty300  n)\) be \(n^{2}\) real quantities with nonzero determinant, and let \(D\) be the absolute value of this determinant. Either there are \(n^{2}\) integers \(l_{hk}\) with nonzero determinant for which the composite system
\[\begin{pmatrix}a_{11}&\ldots&a_{1n}\\ \hdotsfor{3}\\ a_{n1}&\ldots&a_{nn}\end{pmatrix}\begin{pmatrix}l_{11}&\ldots&l_{1n}\\ \hdotsfor{3}\\ l_{n1}&\ldots&l_{nn}\end{pmatrix}=\begin{pmatrix}b_{11}&\ldots&b_{1n}\\ \hdotsfor{3}\\ b_{n1}&\ldots&b_{nn}\end{pmatrix}\]
satisfies all \(n^{n}\) inequalities
\[\pm b_{h_1 1}b_{h_2 2}\ldots b_{h_n n}<D,\quad(h_1=1, 2, \ldots, n; h_2=1, 2, \ldots, n; \ldots; h_n=1, 2, \ldots, n),\]
or there are \(n^{2}\) integers \(l_{hk}\) with determinant \(\pm 1\) for which this composite system, after a suitable permutation of the rows, takes a form
\[\begin{pmatrix}c_{11}&\ldots&c_{1n}\\ \hdotsfor{3}\\ c_{n1}&\ldots&c_{nn}\end{pmatrix}\]
satisfying the conditions
\[\begin{gathered}c_{hk}=0,\quad h>k,\\ 0<c_{11}\leqq c_{22}\leqq\cdots\leqq c_{nn},\\ 0\leqq c_{hk}<c_{hh},\quad h<k.\end{gathered}\]

A positive definite quadratic form in \(n\) variables with determinant \(D\) can always be transformed, by a substitution with integer coefficients and nonzero determinant \NFolio{MK11}{269}\(\left[\text{whose absolute value is }<2^{n}\frac{\Gamma\left(1+\frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^{n}}\right]\), into a form \(\sum b_{hk}y_hy_k\) satisfying the conditions
\[\begin{gathered}0<b_{11}\leqq b_{22}\leqq\cdots\leqq b_{nn},\quad\pm 2b_{hk}\leqq b_{hh},\quad(h<k),\\ b_{11}b_{22}\ldots b_{nn}<\left[\frac{2^{n}\Gamma\left(1+\frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^{n}}\right]^{2}D.\end{gathered}\]

In another chapter I give a new proof of the theorems that \Sp{Kronecker} established in his paper \emph{Näherungsweise ganzzahlige Auflösung linearer Gleichungen}\Qm{8}\Qt{8}{``Approximate Solution of Linear Equations in Integers''} (Werke, vol. III, 1, p. 47).

Finally, I turn to the method for reducing positive definite quadratic forms that you gave last in your letters to \Sp{Jacobi}. It follows from your arguments that any positive definite quadratic form \(f\) in \(n\) variables can be transformed, by a substitution with integer coefficients and determinant \(\pm 1\), into a form \(\sum b_{hk}y_hy_k\) that satisfies all the inequalities
\[\sum b_{hk}p_hp_k\geqq b_{mm},\]
where \(m\) is one of the numbers \(1\), \(2\), \(\ldots\), \(n\) and \(p_1\), \(p_2\), \(\ldots\), \(p_n\) are any integers for which the greatest common divisor of \(p_m\), \(p_{m+1}\), \(\ldots\), \(p_n\) is equal to \(1\).

I prove that among these inequalities there are finitely many from which all the others follow.

For a given form \(f\), in general there will be \(2^{n-1}\) forms satisfying these inequalities, all of which can be derived from one by the \(2^{n}\) substitutions
\[y_1=\pm z_1,\quad y_2=\pm z_2,\quad\ldots,\quad y_n=\pm z_n.\]
Since these inequalities are linear in the coefficients \(b_{hk}\), we conclude that the sum
\[\chi(D+1)+\chi(D+2)+\cdots+\chi(D+d),\]
with \(\chi(\Delta)\) denoting the number of classes of forms with integer coefficients and determinant \(\Delta\), has an asymptotic expression
\[\gamma D^{\frac{n-1}{2}}d.\]

I prove that
\[\gamma=\frac{\Gamma\left(\frac{2}{2}\right)\Gamma\left(\frac{3}{2}\right)\ldots\Gamma\left(\frac{n}{2}\right)}{\left[\Gamma\left(\frac{1}{2}\right)\right]^{2+3+\cdots+n}}S_2S_3\ldots S_n,\]
\NFolio{MK11}{270}where \(S_h\) denotes the sum
\[1+\frac{1}{2^{h}}+\frac{1}{3^{h}}+\frac{1}{4^{h}}+\cdots.\]
With this result I finally arrive at the following theorem:

\emph{Let \(\psi(x_1, \ldots, x_n)\) be any function continuous in the variables \(x_1\), \(\ldots\), \(x_n\) and satisfying conditions} \Go{en-eq-84-A}{(A)} \emph{for the functions \(\varphi\)} [\emph{or conditions} \Go{en-eq-84-A}{(A)} \emph{and} \Go{en-eq-84-C}{(C)}], \emph{and let \(J\) be the value of the integral \(\int\ldots\int dx_1\ldots dx_n\) over the domain \(\psi(x_1, \ldots, x_n)\leqq 1\). One can always find \(n^{2}\) real quantities \(a_{hk}\) with determinant \(1\) such that the relation}
\[0<\psi(a_{11}y_1+\cdots+a_{1n}y_n, \ldots, a_{n1}y_1+\cdots+a_{nn}y_n)\leqq\sqrt[n]{\frac{S_n}{J}}\left(\text{or }\leqq\sqrt[n]{\frac{2S_n}{J}}\right)\]
\emph{does not hold for any system of integers \(y_1\), \(\ldots\), \(y_n\).}

Applying this theorem to the function \(\psi=\sqrt{x_1^{2}+\cdots+x_n^{2}}\) gives a certain lower bound for the sharp bound on the minimum of positive definite quadratic forms, and this lower bound leads to the following observation:

If \(\beta_n\sqrt[n]{D}\) denotes the sharp bound on the minimum of positive definite quadratic forms in \(n\) variables with determinant \(D\), then
\[\lim_{n=\infty}\left(\frac{\log\beta_n}{\log n}\right)=1.\]

\selectlanguage{english}\frenchspacing
\UnitStart{5}{No. 5}{5. Properties of integers (1896)}
\Source{\emph{Mathematical Papers Read at the International Mathematical Congress, Chicago} 1893 (1896), pp.~201--207. \href{https://www.numdam.org/article/NAM_1896_3_15__393_0.pdf}{French translation by L. Laugel (1896)}. English, shortened: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~325 and 327--333.}
\PaperTitle{\NFolio{MK12}{201}On Properties of Integers Revealed by Spatial Intuition.}
\Center{By}
\Center{H. Minkowski \Name{in} Bonn.}
\noindent \Name{In} the theory of numbers, as in every other branch of analysis, discoveries are often made by geometrical reasoning, even though in the end perhaps only the analytic verifications are reported. For that reason alone I would not be in a position to exhaust my subject; nor is that my intention. I want to speak here only of the geometrical object that has the simplest relation to integers, the \emph{number lattice.} Given any parallel coordinates \(x\), \(y\), \(z\) in space, we mean by this the totality of the points \(x\), \(y\), \(z\) for which \(x\), \(y\), and \(z\) are all integers; to make it easier to picture, think of \(x\), \(y\), \(z\) as ordinary rectangular coordinates.

It is a figure cut out of the number lattice that is usually brought in to prove the rule of multiplication \((ab)c=a(bc)\). I would next have to mention the important relations involving greatest integers that \Sp{Dirichlet} (Crelle, vol. 47, Ueber ein die Division betreffendes Problem) found by geometrical means. But I want to confine myself here to questions in which the notion of infinity comes into play, that is, where we have to consider the \emph{whole} lattice, not just pieces of it. (What follows draws chiefly on parts of my book ``Geometrie der Zahlen'' (1895, published by B. G. Teubner); I should point out that there I do not restrict myself to systems of \emph{three} integers.)

I. The most important concept associated with the number lattice \NFolio{MK12}{202}is that of the \emph{volume} of a body; this concept in turn provides the basis for that of the triple integral. Take each point of the number lattice as the center of a cube of edge length 1 with faces parallel to the coordinate planes; the boundary is always to be counted as part of the cube. This gives a grid \(N\) of cubes that fills space without gaps, and no two of its cubes have any interior points in common. Now let \(K\) be any point set lying entirely in finitely many cubes of \(N\). Dilate this set \(K\) from an arbitrary point \(p\) in space, in all directions in any ratio \(\Omega:1\). This takes \(K\) to \(K_{\Omega}^{p}\). Next, let \(a_{\Omega}^{p}\) be the number of all \emph{those} cubes of \(N\) every single point of which is an \emph{interior} point of \(K_{\Omega}^{p}\), and let \(u_{\Omega}^{p}\) be the number of all cubes of \(N\) that contain \emph{at least one} point of \(K_{\Omega}^{p}\). Then, as C. \Sp{Jordan} (\emph{Journ. de Math.} 4 sér., t. 8. 1892, p. 77) has shown, \(\Omega^{-3}\cdot a_{\Omega}^{p}\) and \(\Omega^{-3}\cdot u_{\Omega}^{p}\) always converge as \(\Omega\) increases without bound, independently of \(p\), to definite limits \(A\) and \(U\), the \emph{inner} and \emph{outer} volumes of \(K\), respectively. We speak of the \emph{volume} of \(K\) \emph{without qualification} if it turns out that \(A=U\).

II. The deeper properties of the number lattice have to do with a generalization of the notion of the \emph{length of a straight line} that retains just the theorem that in a triangle the sum of two sides is never less than the third.

Consider a function \(S(ab)\) of two freely varying points \(a\) and \(b\), with only the following properties to begin with: (1) \(S(ab)\) is always to be positive when \(b\) is distinct from \(a\), and zero when \(b\) and \(a\) are identical; (2) if \(a\), \(b\), \(c\), \(d\) are four points, with \(b\) distinct from \(a\), and they satisfy a relation \(d-c=t(b-a)\) with positive \(t\), then we are always to have \(S(cd)=tS(ab)\); this relation is to be understood in the sense of the barycentric calculus and means that \(cd\) and \(ab\) are segments pointing in the same direction whose lengths (in the ordinary sense) are in the ratio \(t:1\). To distinguish it from ordinary length, we will call \(S(ab)\) the \emph{radial distance from \(a\) to \(b\)}.

\NFolio{MK12}{203}Let \(o\) be the origin; clearly all the values \(S(ab)\) are fixed as soon as the set of points \(u\) for which \(S(ou)\leqq 1\) is given. Let us call this point set the \emph{gauge body} of the radial distances; in every direction from \(o\) it must include a segment from \(o\) of finite, nonzero length.

If, in addition, for any three points \(a\), \(b\), \(c\) we always have
\[\EqKey{en-eq-120-3}S(ac)\leqq S(ab)+S(bc),\tag{3}\]
the radial distances will be called \emph{concordant}. Their gauge body then has the property that with any two points \(u\), \(v\) in it, it always contains the entire segment \(uv\); conversely, every \emph{nowhere concave body} with the origin in its interior is the gauge body of uniquely determined concordant radial distances.

Let \(E(ab)\) denote half the edge length of the cube with faces parallel to the coordinate planes that has \(a\) as its center and sends its boundary through \(b\). The \(E(ab)\) are to be taken as the simplest concordant \(S(ab)\). I gave the complete analytic solution of conditions (1), (2), \Go{en-eq-120-3}{(3)} in the first chapter of my G. d. Z. It turns out that, in particular, \Go{en-eq-120-3}{(3)} always makes \(S(ab)\) a \emph{continuous} function of the coordinates of \(a\) and \(b\); that there are also two positive quantities \(g\) and \(G\) such that
\[gE(ab)\leqq S(ab)\leqq GE(ab)\]
holds for all \(a\) and \(b\); and, finally, that the gauge body has a definite volume \(I\). The meaning of \(g\) and \(G\) is clear: the cube \(E(ou)\leqq\frac{1}{G}\) lies entirely in the gauge body, and the gauge body in turn lies entirely in the cube \(E(ou)\leqq\frac{1}{g}\).

We will call the \(S(ab)\) \emph{reversible} if
\[S(ba)=S(ab)\tag{4}\]
holds throughout. This is so if and only if the gauge body has the origin as its \emph{center}.

III. There are clearly points \(r\) in the number lattice for which \(E(or)=1\). Given any \emph{concordant} \(S(ab)\), these lattice points \(r\) then satisfy \(S(or)\leqq G\). Now this last \NFolio{MK12}{204}condition can in fact be met only by points \(r\) for which \(E(or)\leqq\frac{G}{g}\), and this condition in turn certainly holds for only finitely many lattice points. It is therefore necessarily among \emph{these} lattice points that we find the \emph{least} radial distance \(M\) that occurs among the distances from \(o\) to all the other lattice points, and in any case it is \(\leqq G\). If for any first lattice point \(a\) we now construct the body \(S(au)\leqq\frac{1}{2}M\), and for any other lattice point \(c\) the body \(S(uc)\leqq\frac{1}{2}M\), then by \Go{en-eq-120-3}{(3)} the two bodies have no interior point in common. If the radial distances are also assumed to be \emph{reversible}, the second body is identical with \(S(cu)\leqq\frac{1}{2}M\), and thus the different bodies \(S(au)\leqq\frac{1}{2}M\) for the different lattice points \(a\) meet at most at their boundaries.

Now let \(\Omega\) be any positive even integer, and construct the bodies just described for all the lattice points contained in the cube \(E(ou)\leqq\frac{\Omega}{2}\), the \((\Omega+1)^{3}\) points
\[x,y,z=0,\pm 1,\pm 2,\ldots\pm\frac{\Omega}{2}.\]
Since \(S(au)\leqq\frac{1}{2}M\leqq\frac{1}{2}G\) implies \(E(au)\leqq\frac{1}{2}\frac{G}{g}\), all these bodies lie in the cube \(E(ou)\leqq\frac{1}{2}\left(\Omega+\frac{G}{g}\right)\), whose volume is \(\left(\Omega+\frac{G}{g}\right)^{3}\). Since they all lie apart and each has volume \(\left(\frac{M}{2}\right)^{3}I\), we have the inequality
\[\left(\Omega+\frac{G}{g}\right)^{3}\geqq(\Omega+1)^{3}\left(\frac{M}{2}\right)^{3}I;\]
now \(M\) and \(I\) are fixed quantities and \(\Omega\) can be taken arbitrarily large, so we conclude:
\[\EqKey{en-eq-124-5}1\geqq\left(\frac{M}{2}\right)^{3}I.\tag{5}\]
\emph{There must therefore be at least one lattice point \(q\) distinct from \(o\) for which \(S(oq)\leqq\frac{2}{\sqrt[3]{I}}\).}

\NFolio{MK12}{205}The theorem on nowhere concave bodies with a center that we have just reached seems to me one of the most fruitful in the whole theory of numbers. Prompted by my study of the papers of \Sp{Dirichlet} and \Sp{Hermite} on quadratic forms (Crelle, vol. 40, p. 209 and p. 261), I first found it for ellipsoids (Crelle, vol. 107, p. 291); but its consequences for linear forms are of even greater interest, and I will now single out a few of them.

Equality in \Go{en-eq-124-5}{(5)} holds if and only if the bodies \(S(au)\leqq\frac{1}{2}M\) around the individual lattice points \(a\) fill space \emph{without gaps}. For this to happen, the entire boundary of the gauge body must first of all be formed by finitely many planes, and indeed by no more than \(2(2^{3}-1)\) planes; for each plane face of \(S(ou)\leqq M\) must then contain, even when its boundary is excluded, at least one lattice point \(x\), \(y\), \(z\), and for such lattice points in two faces not symmetric about \(o\), \(x\), \(y\), \(z\) can never have the same residues modulo 2, just as none of these points can satisfy \(x,\penalty300 y,\penalty300 z\equiv 0,\penalty300 0,\penalty300 0\Mod{2}\). For an octahedron, for example, equality in \Go{en-eq-124-5}{(5)} never holds.

IV. Let \(\xi\), \(\eta\), \(\zeta\) be three linear forms in \(x\), \(y\), \(z\) with nonzero determinant \(D\), either all three real or \(\xi\) real and \(\eta\), \(\zeta\) two forms with complex conjugate coefficients; let \(p\) also be any real quantity. The body \(K_p\) defined by
\[\EqKey{en-eq-127-6}\left(\frac{|\xi|^{p}+|\eta|^{p}+|\zeta|^{p}}{3}\right)^{\frac{1}{p}}\leqq 1\tag{6}\]
is then a nowhere concave body whenever \(p\geqq 1\); for the volume \(I_p\) of this body we find:
\[I_p=\frac{2^{3}}{\lambda_p^{3}|D|},\quad \lambda_p^{3}=\frac{3^{-\frac{3}{p}}\Gamma\left(1+\frac{3}{p}\right)}{\left\{\Gamma\left(1+\frac{1}{p}\right)\right\}^{3}}\text{ or }=\frac{2}{\pi}\frac{3^{-\frac{3}{p}}\Gamma\left(1+\frac{3}{p}\right)}{\Gamma\left(1+\frac{1}{p}\right)2^{-\frac{2}{p}}\Gamma\left(1+\frac{2}{p}\right)}.\]
It turns out, moreover, that for a body \(K_p\), when \(p\) is finite, equality in \Go{en-eq-124-5}{(5)} never comes into play. We thus have the theorem:

\NFolio{MK12}{206}\emph{If \(p\geqq 1\), there are always integers \(x\), \(y\), \(z\), not all zero, for which}
\[\left(\frac{|\xi|^{p}+|\eta|^{p}+|\zeta|^{p}}{3}\right)^{\frac{1}{p}}<\lambda_p|D|^{\frac{1}{3}}\]
\emph{holds.}

If we hold \(x\), \(y\), \(z\) fixed, the expression on the left in \Go{en-eq-127-6}{(6)} decreases continuously as \(p\) decreases for all values \(p\geqq 0\), unless \(|\xi|=|\eta|=|\zeta|\), in which case the expression is independent of \(p\). (With the same exception the decrease holds for all \(p\) if none of \(|\xi|\), \(|\eta|\), \(|\zeta|\) is zero.) It follows that each body \(K_p\) is contained in all the others with smaller \(p\), so that \(\frac{1}{I_p}\) and \(\lambda_p\) increase continuously with \(p\); for \(p=\infty\), the limit of \(\lambda_p^{3}\) is 1 or \(\frac{2}{\pi}\), respectively. For \(p=\infty\) the body \(K_p\) becomes the parallelepiped \(-1\leqq\xi\leqq 1\), \(-1\leqq\eta\leqq 1\), \(-1\leqq\zeta\leqq 1\) or the elliptic cylinder \(-1\leqq\xi\leqq 1\), \(\eta\zeta\leqq 1\); \(K_1\), on the other hand, is an octahedron or a double cone. Finally, for \(p=0\) the function on the left in \Go{en-eq-127-6}{(6)} becomes the geometric mean \(\sqrt[3]{|\xi\eta\zeta|}\), so we can add the theorem:

There are always integers \(x\), \(y\), \(z\), not all zero, for which we have \(|\xi\eta\zeta|<\lambda_1^{3}|D|\), and so all the more \(<|D|\).

These theorems and the corresponding ones for \(n\) linear forms in \(n\) variables have, in particular, fundamental applications in the theory of algebraic numbers, in proving \Sp{Dirichlet}'s theorems on complex units and in proving that the number of ideal classes is finite; they also made it possible for the first time to show the important fact that at least one prime always divides the discriminant of every algebraic number field.

V. Let \(a\) and \(b\) be any two real quantities and \(t\) any quantity \(>1\). Applying the theorems of III to the parallelepiped
\[-1\leqq x-az\leqq 1,\ -1\leqq y-bz\leqq 1,\ -1\leqq\frac{z}{t}\leqq 1\]
shows that there are always integers \(x\), \(y\), \(z\) for which
\[0<z\leqq t^{\frac{2}{3}},\quad |x-az|<\frac{1}{t^{\frac{1}{3}}},\quad |y-bz|<\frac{1}{t^{\frac{1}{3}}}\]
\NFolio{MK12}{207}holds. This result, though only for integral values of \(t\), had already been proved by \Sp{Kronecker} (Berichte d. Berl. Akad. 1884, p. 1073), using the seemingly trivial but nonetheless extremely fruitful principle (see \Sp{Dirichlet}, Verallgemeinerung eines Satzes aus der Lehre von den Kettenbrüchen, Werke vol. I, p. 636) that if a number of systems of quantities fall into a smaller number of regions, at least two of the systems must fall into one and the same region; this is one of the few cases in which that simpler principle already gives essentially the same consequences as the arithmetical theorem in III.

Considering the octahedron
\[|x-az|+\left|\frac{z}{t}\right|\leqq 1,\quad |y-bz|+\left|\frac{z}{t}\right|\leqq 1\]
(assuming \(t\geqq 3\)) shows that there are integers \(x\), \(y\), \(z\) for which both expressions on the left are \(<\left(\frac{3}{t}\right)^{\frac{1}{3}}\) and at the same time \(z>0\); for such integers we then also find:
\[\left|\frac{x}{z}-a\right|<\frac{2}{3z^{\frac{3}{2}}},\quad \left|\frac{y}{z}-b\right|<\frac{2}{3z^{\frac{3}{2}}}.\]

These theorems point to a way of successfully generalizing the results of the theory of continued fractions.

VI. If we consider arbitrary concordant and reversible \(S(ab)\), then \(2^{3}\) appears as the least upper bound for \(M^{3}I\). If we restrict ourselves to those \(S(ab)\) whose gauge bodies arise from \emph{one} given body by all possible linear transformations, we can always find, even in this restricted class of functions, some for which
\[M^{3}I>1+\frac{1}{2^{3}}+\frac{1}{3^{3}}+\frac{1}{4^{3}}+\ldots.\]
To prove this theorem requires an arithmetical theory of the continuous group of all linear transformations.

It remains to mention that the inequality \(M^{3}I\leqq 2^{3}\) for nowhere concave bodies with a center still allows a substantial generalization, which, however, I will not go into here.

\Name{Bonn}, \emph{June} 1893.

\selectlanguage{english}\frenchspacing
\UnitStart{6}{No. 6}{6. Theory of continued fractions (1896)}
\Source{\emph{Ann.\ Sci.\ École Norm.\ Sup.} (3) 13 (1896), pp.~41--60. \href{https://www.numdam.org/article/ASENS_1896_3_13__41_0.pdf}{French translation by L. Laugel}. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, chapter~X. German text from \emph{Gesammelte Abhandlungen} I (1911), pp.~278--292.}
\PaperTitle{On the Theory of Continued Fractions.\Fn{[Note of this edition.] The journal has a French translation by L.~Laugel, \emph{Généralisation de la théorie des fractions continues}. The text given here is Minkowski's own German, which the edition of 1911 printed from his manuscript.}}
\NFolio{MK18}{278}\Center{XIII.}
\Center{(Annales de l'École Normale supérieure, \(3^{\text{e}}\) série, t. XIII, pp. 41--60.)}
Studying Mr. \Sp{Hermite}'s papers in vols. 40, 41, and 47 of Crelle's Journal (Oeuvres, vol. I, p. 94, p. 100, p. 164, p. 193, p. 200) led me to some generalizations of the theory of continued fractions, which I will briefly report on below.

I. I will first speak of approximations to \emph{a single real quantity} by rational fractions.

Let \(\Omega\) be any value \(\geqq 1\). For any real quantity \(a\) that is neither an integer nor half an integer, we can determine a sequence of integers \(p_n\), \(q_n\) \((n=0,\penalty300 1,\penalty300 2,\penalty300 \ldots)\) in the following way. First let \(p_0=1\), \(q_0=0\); let \(f_0\) be the nearest integer to \(a\), and let \(p_1=f_0\), \(q_1=1\). Next, for an \(n\geqq 1\) and as long as \(p_n-aq_n\neq 0\), let \(\varepsilon_n\) be the sign of \(\frac{p_{n-1}-aq_{n-1}}{p_n-aq_n}\), and set the absolute value of this quotient equal to \(e_n+r_n\), where \(e_n\) is an integer and \(0\leqq r_n<1\); then put \(s_n=e_n-\varepsilon_n\frac{q_{n-1}}{q_n}\), and if \(r_n=0\) put \(f_n=e_n\), but if \(r_n>0\) put \(f_n=e_n\) or \(=e_n+1\), according to which of the inequalities
\[\EqKey{en-eq-142-A}\frac{(s_n+1)^{\Omega}-1}{1-(1-r_n)^{\Omega}}\begin{matrix}> \\ \text{or} \\ \leqq\end{matrix}\frac{s_n^{\Omega}-1}{1-r_n^{\Omega}}\tag{A}\]
holds; finally set \(p_{n+1}=f_np_n-\varepsilon_np_{n-1}\), \(q_{n+1}=f_nq_n-\varepsilon_nq_{n-1}\). We then have
\[\frac{p_n}{q_n}=f_0-\cfrac{\varepsilon_1}{f_1-\begin{array}{ll}\ddots & \\ & f_{n-2}-\cfrac{\varepsilon_{n-1}}{f_{n-1}}\end{array}}\quad (n=1,2,\ldots),\]
and the sequence of numbers \(p_n\), \(q_n\) has the following properties:

\NFolio{MK18}{279}1. If \(a\) is rational, the sequence stops at some index \(\nu\) for which \(\frac{p_{\nu}}{q_{\nu}}=a\).

2. We have \(0<q_1<q_2<\cdots\).

3. The numbers \(p_n\) and \(q_n\) are always relatively prime; we have
\[p_nq_{n+1}-q_np_{n+1}=\delta_n=\varepsilon_1\ldots\varepsilon_n.\]

4. Set \(t_0=\infty\), and if \(n\geqq 1\), set
\[|p_{n-1}-aq_{n-1}|^{\Omega}+t_nq_{n-1}^{\Omega}=|p_n-aq_n|^{\Omega}+t_nq_n^{\Omega}=T_n;\]
then \(t_0\), \(t_1\), \(t_2\), \(\ldots\) and \(T_1\), \(T_2\), \(\ldots\) are sequences of steadily decreasing positive quantities, and they converge to zero if \(a\) is irrational. We always have\Fn{[Note of this edition.] The edition of 1911 refers at this place to \emph{Geometrie der Zahlen}, p.~122.}
\[T_n\leqq\frac{\left[\Gamma\left(1+\frac{2}{\Omega}\right)\right]^{\frac{\Omega}{2}}}{\left[\Gamma\left(1+\frac{1}{\Omega}\right)\right]^{\Omega}}\sqrt{t_n}.\]
If \(a\) is rational, set \(t_{\nu+1}=0\) as well.

5. If \(t\) is any positive value that does not occur in the sequence \(t_0\), \(t_1\), \(t_2\), \(\ldots\), if \(t_n>t>t_{n+1}\), and if \(x\), \(y\) is any system of integers distinct from 0, 0, from \(p_n\), \(q_n\), and from \(-p_n\), \(-q_n\), then we always have
\[|x-ay|^{\Omega}+t|y|^{\Omega}>|p_n-aq_n|^{\Omega}+t|q_n|^{\Omega}.\FnM{en2}\]\FnT{en2}{[Note of this edition.] The French translation of 1896, \emph{Généralisation de la théorie des fractions continues}\Qm{9}, has a sixth section here, which the edition of 1911 gives in a note. It says: if \(a\) is irrational and a root of an equation of the second degree with rational coefficients, there are an index \(l\) and a number \(\mu\) such that from \(n=l\) on we always have
\[f_n=f_{n+\mu},\quad \varepsilon_{n+1}=\varepsilon_{n+1+\mu}.\]
}\Qt{9}{``Generalization of the Theory of Continued Fractions.''}

The following special cases of this expansion are particularly noteworthy:

1) \(\Omega=\infty\). In this case, for each \(n\geqq 1\) we always have \(f_n=e_n\), \(\varepsilon_{n+1}=-1\), and \(\frac{p_1}{q_1}\), \(\frac{p_2}{q_2}\), \(\ldots\) are the convergents of the ordinary continued fraction expansion for \(a\), with the first convergent omitted if the excess of \(a\) over the greatest integer contained in \(a\) is \(>\frac{1}{2}\).

2) \(\Omega=2\). Here the inequalities \Go{en-eq-142-A}{(A)} become
\[\frac{1}{r_n}\begin{matrix}> \\ \text{or} \\ \leqq\end{matrix}\frac{2s_n+1}{s_n+2},\]
and from property 5 we can see that this is the very continued fraction expansion to which Mr. \Sp{Hermite} was led in vol. 41 of Crelle's Journal, p. 195 (Oeuvres, vol. I, p. 108).

\NFolio{MK18}{280}3) \(\Omega=1\). The inequalities \Go{en-eq-142-A}{(A)} then become
\[\frac{1}{r_n}+\frac{1}{s_n}\begin{matrix}> \\ \text{or} \\ \leqq\end{matrix}2.\]
We always have \(T_n\leqq\sqrt{2t_n}\), and equality here occurs only if \(a=\frac{2PQ\mp 1}{2Q^2}\) \((Q>0)\) with \(P\), \(Q\) integers having no common divisor, and then only for an index \(n\) for which \(t_n=\frac{1}{2Q^2}\), \(q_{n-1}<Q<q_n\). Thus for every index \(n\) we will have:
\[\left|\frac{p_n}{q_n}-a\right|<\frac{1}{2q_n^2}.\]
--- Next, let \(b\) be any real quantity. For at least one system of integers \(X\), \(Y\) satisfying
\[X-1<\frac{q_nb}{\delta_{n-1}}<X+1,\quad Y-1<\frac{-q_{n-1}b}{\delta_{n-1}}<Y+1,\]
the numbers \(x=p_{n-1}X+p_nY\), \(y=q_{n-1}X+q_nY\) satisfy the inequality
\[|x-ay-b|+t_n|y|<\sqrt{t_n}.\]
If none of the equations \(x-ay=0\), \(x-b=0\), \(x-ay-b=0\) can be solved in integers \(x\), \(y\), it follows that there are infinitely many distinct pairs of integers \(x\), \(y\) for which
\[y\neq 0,\quad |x-ay-b|<\frac{1}{4|y|}\]
holds. Mr. \Sp{Hermite} gave this theorem in vol. 88 of Crelle's Journal, p. 15 (Oeuvres, vol. III), with the less sharp bound \(\sqrt{\frac{2}{27}}\) in place of \(\frac{1}{4}\).

II. I now consider the expression
\[\varphi=\left|\frac{\xi}{\varrho}\right|^{\Omega}+\left|\frac{\eta}{\sigma}\right|^{\Omega}+\left|\frac{\zeta}{\tau}\right|^{\Omega};\]
here \(\xi\), \(\eta\), \(\zeta\) are three linear forms in three variables \(x\), \(y\), \(z\), with all their coefficients \emph{real} and with nonzero determinant \(\Delta\), and \(\varrho\), \(\sigma\), \(\tau\) are positive parameters. Since we can use the system \(-\xi\), \(-\eta\), \(-\zeta\) in place of \(\xi\), \(\eta\), \(\zeta\), we may assume \(\Delta>0\). We can apply to this expression \(\varphi\) the same ideas that led me to the theorems in I.

Interpret \(x\), \(y\), \(z\) as parallel coordinates (for example, rectangular ones) for points in space. Then whenever \(\Omega\) has a value \(\geqq 1\), the condition \(\varphi\leqq 1\) defines a \emph{convex} body, for example, for \NFolio{MK18}{281}\(\Omega=1\) an \emph{octahedron}, for \(\Omega=2\) an \emph{ellipsoid}, and for \(\Omega=\infty\) the \emph{parallelepiped} bounded by the six planes
\[\xi=\pm\varrho,\quad \eta=\pm\sigma,\quad \zeta=\pm\tau.\]
I will denote this parallelepiped by \(\{\varrho,\sigma,\tau\}\) and call its three pairs of bounding planes its \(\xi\)-, \(\eta\)-, and \emph{\(\zeta\)-faces}, in that order.

The ordinary continued fraction expansion emerged above precisely when we took \(\Omega=\infty\); I will therefore restrict myself to this assumption in what follows.

1. Let us call the system of all points with integer coordinates \(x\), \(y\), \(z\) the \emph{lattice}, and any individual point in it a \emph{lattice point}. The substitution \(x=-x^*\), \(y=-y^*\), \(z=-z^*\) takes the lattice, and likewise each \(\{\varrho,\sigma,\tau\}\), into itself. Let us call a \(\{\varrho,\sigma,\tau\}\) \emph{free} if its \emph{interior} contains no lattice point other than the origin. A free \(\{\varrho,\sigma,\tau\}\) that always loses this property at even the slightest increase in any one of its parameters will be called an \emph{extreme} parallelepiped for \(\xi\), \(\eta\), \(\zeta\); such a parallelepiped must therefore have at least one lattice point in the interior of each face. By a theorem I first stated in the Bulletin des Sciences mathématiques, January 1893, \emph{Lettre à M. Hermite} (these Collected Papers, vol. I, p. 266), in a free \(\{\varrho,\sigma,\tau\}\) we always have
\[\varrho\sigma\tau\leqq\Delta,\]
that is, a \(\{\varrho,\sigma,\tau\}\) for which \(\varrho\sigma\tau=\Delta\) must always contain lattice points besides the origin, whether in the interior or only on the boundary. This fact can serve as the basis for finding an extreme \(\{\varrho,\sigma,\tau\}\).

2. Here, without naming the variables, I will denote a linear substitution simply by the square system of its coefficients, with the rows taken from the individual equations; for purposes of notation, a system of linear forms is to be thought of as a linear substitution.

To rule out a few special cases that would take only a little more space to deal with and would present no difficulty, I will assume from now on \emph{that not one of the three forms \(\xi\), \(\eta\), \(\zeta\) vanishes for integer values of \(x\), \(y\), \(z\) except for 0, 0, 0.} The following theorems then hold:

\emph{If \(\{a,g,l\}\) is an extreme parallelepiped for \(\xi\), \(\eta\), \(\zeta\), then we always have}
\[\EqKey{en-eq-158-1}agl<\Delta.\tag{1}\]
\NFolio{MK18}{282}\emph{It contains exactly one lattice point on each face, with lattice points of opposite coordinates on opposite faces. Among these points there is always one and only one way to choose three lattice points \(r\), \(s\), \(t\); \(r'\), \(s'\), \(t'\); \(r''\), \(s''\), \(t''\) on nonopposite faces \(\xi=\varepsilon a\), \(\eta=\varepsilon'g\), \(\zeta=\varepsilon''l\) so that \(\varepsilon\varepsilon'\varepsilon''=+1\) and so that, when the system \(\varepsilon\xi\), \(\varepsilon'\eta\), \(\varepsilon''\zeta\) is transformed by}
\[P=\begin{pmatrix}r, & r', & r'' \\ s, & s', & s'' \\ t, & t', & t''\end{pmatrix}\text{ \emph{into} }\Phi=\begin{pmatrix}a, & \pm b, & \pm c \\ \pm f, & g, & \pm h \\ \pm j, & \pm k, & l\end{pmatrix},\]
\emph{the quantities \(a\), \(b\), \(c\), \(f\), \(g\), \(h\), \(j\), \(k\), \(l\) are all positive and their signs give one of the following six systems:}
\[\begin{array}{ccc|ccc|ccc|ccc|ccc|ccc} & \text{I.} & & & \text{II.} & & & \text{III.} & & & \text{IV.} & & & \text{V.} & & & \text{VI.} & \\ \hline + & + & + & + & - & - & + & - & - & + & + & - & + & - & + & + & - & - \\ - & + & - & + & + & + & - & + & - & - & + & + & + & + & - & - & + & - \\ - & - & + & - & - & + & + & + & + & + & - & + & - & + & + & - & - & + \end{array}\]
\emph{It then turns out that the determinant of \(P\) in cases} I. \emph{through} V. \emph{is 1 and in case} VI. \emph{is 0, and we have}
\[\EqKey{en-eq-158-2}a>b,\quad a>c;\quad g>h,\quad g>f;\quad l>j,\quad l>k\tag{2}\]
\emph{together with the following further conditions, according to the individual cases, identified here by their numbers:}
\[\begin{array}{c|c|c} \text{I.} & \text{II.} & \text{III.} \\ \hline b+c>a, & h+f>g, & j+k>l, \\ f>h\text{ or }j>k & k>j\text{ or }b>c & c>b\text{ or }h>f \end{array}\]
\[\begin{array}{c|c|c} \text{IV.} & \text{V.} & \text{VI.} \\ \hline b>c\text{ or }h>f\text{ or }j>k & c>b\text{ or }f>h\text{ or }k>j & b+c=a,h+f=g,j+k=l. \end{array}\]
Of the two or three conditions joined here by the word \emph{or}, \emph{at least one} holds in each case.

In cases I through V let \(\{a,g,l\}\) be of the \emph{first} kind, and in case VI of the \emph{second kind}; the substitution \(P\), which in turn completely determines \(\{a,g,l\}\), will be called a substitution \emph{belonging} to \(\xi\), \(\eta\), \(\zeta\).

\emph{If an integral substitution \(P\) with determinant 1 is such that it takes \(\varepsilon\xi\), \(\varepsilon'\eta\), \(\varepsilon''\zeta\), with suitable signs \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\), into a system \(\Phi\) satisfying one of the foregoing conditions} I. \emph{through} V., \emph{then it is always a substitution belonging to \(\xi\), \(\eta\), \(\zeta\).}

3. For an extreme \(\{a,g,l\}\), form the systems \(P\) and \(\Phi\). If \(b>c\), then in \(\{b,g,l\}\) the lattice point \(r'\), \(s'\), \(t'\) lies on the \NFolio{MK18}{283}\emph{boundary} of both a \(\xi\)-face and an \(\eta\)-face, while the lattice point \(r''\), \(s''\), \(t''\) lies in the \emph{interior} of a \(\zeta\)-face. By the theorem in \Go{en-eq-158-1}{(1)}, \(\left\{b,\frac{\Delta}{bl},l\right\}\) must then contain a definite extreme \(\{b,g_1,l\}\) with a parameter \(g_1>g\), and this is \emph{the one with the greatest parameter \(a_0\) among all possible extreme \(\{a_0,g_0,l_0\}\) in which \(g_0\geqq g\), \(l_0\geqq l\), and \(a_0<a\)}. If \(b<c\), the same property belongs to a certain extreme \(\{c,g,l_1\}\) \((l_1>l)\). The \(\{b,g_1,l\}\) or \(\{c,g,l_1\}\) thus determined in each case will be called \emph{the \(\xi\)-neighbor of \(\{a,g,l\}\)}. We can again form the \(\xi\)-neighbor of this \(\xi\)-neighbor, and so on without end, clearly reaching a different extreme parallelepiped for \(\xi\), \(\eta\), \(\zeta\) each time. We can then define an \emph{\(\eta\)-neighbor} and a \emph{\(\zeta\)-neighbor} of \(\{a,g,l\}\) in the same way. The parallelepiped \(\{a,g,l\}\) itself is the \(\eta\)-neighbor or the \(\zeta\)-neighbor of its \(\xi\)-neighbor, according as \(b>c\) or \(b<c\). Now we have the following main theorem:

\emph{Starting from any extreme parallelepiped for \(\xi\), \(\eta\), \(\zeta\), we reach all the extreme parallelepipeds for \(\xi\), \(\eta\), \(\zeta\) by repeatedly forming all the neighbors.}

For let \(\{a,g,l\}\) and \(\{a_0,g_0,l_0\}\) be any two distinct extreme parallelepipeds. Since neither can be contained in the other, each has at least one parameter larger than the corresponding parameter of the other, and so one of them has only \emph{one} parameter larger; suppose, for instance, that \(a>a_0\), \(g<g_0\), \(l\leqq l_0\). The two parallelepipeds then have \(\Pi=\{a_0,g,l\}\) in common. Form the system \(P\) for \(\{a,g,l\}\); its point \(r'\), \(s'\), \(t'\) cannot lie in the \emph{interior} of \(\{a_0,g_0,l_0\}\), so \(b\geqq a_0\). Now if \(b>c\), or if \(b<c\) and \(l<l_0\), the \(\xi\)-neighbor of \(\{a,g,l\}\), which in these cases is \(\{b,g_1,l\}\) \((g_1>g)\) or \(\{c,g,l_1\}\) \((l_1>l)\), will have in common with \(\{a_0,g_0,l_0\}\) a parallelepiped \(\Pi_1\) \emph{that contains \(\Pi\) and is larger.} But if \(b<c\) and at the same time \(l=l_0\), then the \(\xi\)-neighbor of \(\{a,g,l\}\), which is now \(\{c,g,l_1\}\) \((l_1>l)\), again has only \(\Pi\) in common with \(\{a_0,g_0,l_0\}\); since \(c>a_0\), \(g<g_0\), \(l_1>l_0\), however, it certainly has in common with the \(\eta\)-neighbor of \(\{a_0,g_0,l_0\}\), by the case just considered, a parallelepiped \(\Pi_1\) \emph{that contains \(\Pi\) and is larger.} The two parallelepipeds that lead in each case to the parallelepiped denoted by \(\Pi_1\) may now be identical; if not, we proceed with them as with the two we started from, and so on. By the theorem in \Go{en-eq-158-1}{(1)}, every extreme parallelepiped that contains \(\Pi\) must lie entirely in the interior of \(\left\{\frac{\Delta}{gl},\frac{\Delta}{la_0},\frac{\Delta}{a_0g}\right\}\). Thus the three parameters of \(\Pi\), \(\Pi_1\), and so on can take only finitely many values, and a \emph{finite} number of steps of the kind just described must lead to a \NFolio{MK18}{284}complete connection of \(\{a,g,l\}\) and \(\{a_0,g_0,l_0\}\) through neighbors.

Thus all the extreme \(\{a,g,l\}\) form a definite \emph{chain in which, in a certain way, each link has its three neighbors attached directly to it, so that all the links are connected.}

\emph{The neighbors of an extreme \(\{a,g,l\}\) of the second kind are always all of the first kind.} To form the whole chain of extreme parallelepipeds for \(\xi\), \(\eta\), \(\zeta\), we will start with a link of the first kind; we then need only the \emph{algorithm} that takes us from an extreme \(\{a,g,l\}\) \emph{of the first kind} to any neighbor and, if this is of the second kind, straight on to the neighbors of that neighbor. Form the systems \(P\) and \(\Phi\) for \(\{a,g,l\}\), and let
\[\begin{pmatrix}A, & F, & J \\ B, & G, & K \\ C, & H, & L\end{pmatrix}\]
be the adjugate system of \(\Phi\), the system we would denote symbolically by \(\Delta\Phi^{-1}\). It will be enough to deal with the \(\xi\)-neighbor of \(\{a,g,l\}\), and then only under the assumption \(b>c\), since the other possible cases follow by suitable permutations of \(\xi\), \(\eta\), \(\zeta\) and the corresponding notation; in doing so we must bear in mind that in \(\Phi\) not only the rows but also the columns are assigned individually to the forms \(\xi\), \(\eta\), \(\zeta\).

When \(b>c\), the algorithm given below yields the \(\xi\)-neighbor of \(\{a,g,l\}\). In each case we give first which of cases I through V of 2 is to hold for the system \(\Phi\). The brackets [ ] are used in the familiar way to denote the \emph{greatest integer}. In each case the substitution shown is the one by which \(P\) must be multiplied on the right to get the substitution belonging to the \(\xi\)-neighbor; the three units beside it are the quotients of the units \(\varepsilon\), \(\varepsilon'\), \(\varepsilon''\) for the \(\xi\)-neighbor and for \(\{a,g,l\}\); the Roman numeral beneath them tells which of the six sign combinations of 2 occurs for the \(\xi\)-neighbor.

\Head{\HeadMark{6-h167}{Case II and Case V}Case II and Case V.}
Of the paired signs, the upper one refers to case II and the lower one to case V.
\[\left[\frac{G}{F}\right]=M,\quad \left[\frac{\pm H}{F}\right]=N;\quad a-bM-cN=u,\quad \pm j+kM-lN=v.\]
\NFolio{MK18}{285}\[\begin{array}{llr|l|l|r} & & & m & n & \delta \\ \hline \text{1)} & u<c, & v>k & M-1 & N+1 & +1 \\ \text{2)} & u<b-c, & v<0 & M & N-1 & -1 \\ \text{3), 4)} & u<b, & \text{but neither 1) nor 2)} & M & N & \\ & & \text{3)}\quad v>0 & & & -1 \\ & & \text{4)}\quad v<0 & & & +1 \\ \text{5)} & u>b, & v>0 & M & N+1 & +1 \\ \text{6)} & u>b, & v<0 & M+1 & N & -1 \end{array}\]
\[\begin{pmatrix}0, & \mp\delta, & 0 \\ \pm\delta, & \mp\delta m, & 0 \\ 0, & -\delta n, & 1\end{pmatrix}\quad \begin{gathered}\mp\delta,\mp\delta,+1; \\ \delta=+1,\text{ I.};\quad \delta=-1,\text{ IV.}\end{gathered}\]

\Head{\HeadMark{6-h169}{Case I}Case I.}
\noindent 1) \(j>k\),
\[\begin{pmatrix}0, & -1, & 0 \\ 1, & 1, & 0 \\ 0, & 0, & 1\end{pmatrix}\quad \begin{gathered}+,+,+; \\ \text{V.}\end{gathered}\]
2) \(j<k\),
\[\begin{pmatrix}0, & 1, & 0 \\ 1, & -1, & 0 \\ 0, & -1, & -1\end{pmatrix}\quad \begin{gathered}+,-,-; \\ \text{III.}\end{gathered}\]

\Head{\HeadMark{6-h171}{Case III}Case III.}
\noindent 1) \(a+c<2b\),
\[\begin{pmatrix}0, & 1, & 0 \\ 1, & 1, & 0 \\ 0, & -1, & -1\end{pmatrix}\quad \begin{gathered}-,+,-; \\ \text{II.}\end{gathered}\]

\Head{\HeadMark{6-h173}{Case IV}Case IV.}
\noindent 1) \(a<2b\), \(f<h\), \(j+k<l\),
\[\begin{pmatrix}0, & -1, & 0 \\ 1, & 1, & 0 \\ 0, & 0, & 1\end{pmatrix}\quad \begin{gathered}+,+,+; \\ \text{II.}\end{gathered}\]

\Head{\HeadMark{6-h175}{Case III, 2) and Case IV, 2)}Case III, 2) and Case IV, 2).}
The conditions under 1) are then not to hold. In what follows, the upper sign in each pair refers throughout to case III, the lower to case IV. \NFolio{MK18}{286}\[\begin{pmatrix}0, & 0, & 0 \\ -1, & 1, & 0 \\ 0, & \mp 1, & \pm 1\end{pmatrix}\quad \begin{gathered}\pm,+,\pm; \\ \text{VI.}\end{gathered}\]

It is only in these last circumstances, then, that the \(\xi\)-neighbor is of the second kind. The following table then shows the way to go directly from \(\{a,g,l\}\) to the neighbors of the \(\xi\)-neighbor. In each entry the substitution shown, the units alongside it, and the Roman numerals have the same meaning for the parallelepiped sought as the corresponding symbols above have for the \(\xi\)-neighbor. In the later cases \(m\), \(n\), \(\delta\) are to be worked out by the same rule as in the first case.

\Head{\HeadMark{6-h178}{Algorithm for the ξ-Neighbor of the ξ-Neighbor}Algorithm for the \(\xi\)-Neighbor of the \(\xi\)-Neighbor.}
1) \(b-c>c\);
\[\begin{gathered}\left[\frac{\pm G}{F}\right]=M,\quad \left[\frac{\pm G+H}{F}\right]=N; \\ a-(b-c)M-cN=u,\quad -j+(l-k)M-lN=v; \\ b-c=u^0,\quad c=u',\quad l-k=v'.\end{gathered}\]
\[\begin{array}{llr|l|l|r} & & & m & n & \delta \\ \hline \text{1)} & u<u', & v>v' & M-1 & N+1 & +1 \\ \text{2)} & u<u', & v'>v>0 & M & N+1 & -1 \\ \text{3)} & u>u', & v>0 & M & N+1 & +1 \\ \text{4)} & u<u^0, & v<0 & M & N & +1 \\ \text{5)} & u>u^0, & v<0 & M+1 & N+1 & -1 \end{array}\]
\[\begin{pmatrix}0, & \mp\delta, & 0 \\ -1, & -\delta m, & 0 \\ \pm 1, & \pm\delta(m-n), & \mp\delta\end{pmatrix}\quad \begin{gathered}\pm 1,-\delta,\mp\delta; \\ \delta=+1,\text{ V.};\quad \delta=-1,\text{ III.}\end{gathered}\]

2) \(b-c<c\);
\[\begin{gathered}\left[\frac{\pm K+L}{J}\right]=M,\quad \left[\frac{\pm K}{J}\right]=N; \\ a-cM-(b-c)N=u,\quad \pm f+hM-(g+h)N=v; \\ c=u^0,\quad b-c=u',\quad h=v'.\end{gathered}\]
\[\begin{pmatrix}0, & 0, & \mp\delta \\ 0, & -\delta, & -\delta n \\ \mp 1, & \pm\delta, & \mp\delta(m-n)\end{pmatrix}\quad \begin{gathered}\pm 1,-\delta,\mp\delta; \\ \delta=+1,\text{ IV.};\quad \delta=-1,\text{ II.}\end{gathered}\]
\emph{The \(\eta\)-neighbor of the \(\xi\)-neighbor} is \(\{a,g,l\}\) itself.

\NFolio{MK18}{287}\Head{\HeadMark{6-h181}{Algorithm for the ζ-Neighbor of the ξ-Neighbor}Algorithm for the \(\zeta\)-Neighbor of the \(\xi\)-Neighbor.}
1) \(k<l-k\);
\[\begin{gathered}\left[\frac{-H}{F}\right]=M,\quad \left[\frac{\mp G-H}{F}\right]=N; \\ j-(l-k)M-kN=u,\quad -a+(b-c)M-bN=v; \\ l-k=u^0,\quad k=u',\quad b-c=v'.\end{gathered}\]
\[\begin{pmatrix}0, & \mp\delta, & 0 \\ \delta, & -\delta(m-n), & -1 \\ 0, & \pm\delta m, & \pm 1\end{pmatrix}\quad \begin{gathered}\mp\delta,-\delta,\pm 1; \\ \delta=+1,\text{ IV.};\quad \delta=-1,\text{ I.}\end{gathered}\]

2) \(k>l-k\);
\[\text{2)}_1\quad j>k,\quad \begin{pmatrix}\pm 1, & 0, & 0 \\ 0, & 1, & 1 \\ \mp 1, & \mp 1, & 0\end{pmatrix}\quad \begin{gathered}\pm,+,\pm; \\ \text{II.}\end{gathered}\]

\(\text{2)}_2\) \(j<k\),
\[\text{in case III, 2): }\begin{pmatrix}-1, & 0, & 0 \\ -1, & -1, & 1 \\ 1, & 1, & 0\end{pmatrix}\quad \begin{gathered}-,-,+; \\ \text{V.}\end{gathered}\]
\[\text{in case IV, 2): }\begin{pmatrix}1, & 0, & 0 \\ 0, & -1, & 1 \\ 0, & -1, & 0\end{pmatrix}\quad \begin{gathered}+,-,-; \\ \text{V.}\end{gathered}\]

4. Let a real algebraic number field \(\Theta\) of degree three be given, whose conjugate fields \(\Theta'\), \(\Theta''\) are also real, so that its discriminant \(D\) is \emph{positive}. Let \(\alpha\), \(\beta\), \(\gamma\) be three integers of \(\Theta\) such that for rational integer values of \(x\), \(y\), \(z\) the form \(\xi=\alpha x+\beta y+\gamma z\) represents \emph{all} the integers of \(\Theta\); let \(\eta=\xi'\) and \(\zeta=\xi''\) be the forms conjugate to \(\xi\) in the fields \(\Theta'\) and \(\Theta''\). The determinant of \(\xi\), \(\eta\), \(\zeta\) is then \(\sqrt{D}\), and we may take it to be the positive value of this root, since \(-\alpha\), \(-\beta\), \(-\gamma\) can take the place of \(\alpha\), \(\beta\), \(\gamma\). The product \(\xi\eta\zeta=Nm\xi\) is a form in \(x\), \(y\), \(z\) with \emph{rational integer} coefficients and discriminant \(D\). If we apply to this form a substitution \(P\) of the chain belonging to \(\xi\), \(\eta\), \(\zeta\), we get a form \(\varphi\), again with rational integer coefficients, of discriminant \(D\) or 0 according as the determinant of \(P\) is one or zero; the inequalities 2.\Go{en-eq-158-1}{(1)} and 2.\Go{en-eq-158-2}{(2)} give certain upper bounds, depending only on \(D\), for the absolute values of all the coefficients of \(\varphi\). \emph{Thus all the infinitely many substitutions \(P\) yield from \(Nm\xi\) only finitely many different forms} \NFolio{MK18}{288}\emph{\(\varphi\).} By a \emph{unit} of the field \(\Theta\) we will mean an \emph{integer} of \(\Theta\) with norm 1.

Now let \(P\) and \(Q\) be \emph{two distinct} substitutions in the chain for \(\xi\), \(\eta\), \(\zeta\) that transform \(\xi\eta\zeta\) into \emph{one and the same} form \(\varphi\). Let \(P\) take \(\xi\), \(\eta\), \(\zeta\) into \(\Xi\), \(\mathrm{H}\), \(\mathrm{Z}\); then \(Q\) must take \(\xi\), \(\eta\), \(\zeta\) into the same forms up to factors, and by inequalities 2.\Go{en-eq-158-2}{(2)} there can also be \emph{no change in the order of the forms}, so that \(Q\) takes \(\xi\), \(\eta\), \(\zeta\) into \(\omega\Xi\), \(\omega'\mathrm{H}\), \(\omega''\mathrm{Z}\), in that order. The factors \(\omega\), \(\omega'\), \(\omega''\) then turn out to be conjugate numbers in the fields \(\Theta\), \(\Theta'\), \(\Theta''\), and we have \(\omega\omega'\omega''=1\). The factor \(\omega\) therefore represents a unit provided it is an \emph{algebraic integer}. This is always the case when \(P\) and \(Q\) have determinant 1. For then \(QP^{-1}\) takes the system \(\xi\), \(\eta\), \(\zeta\) into \(\omega\xi\), \(\omega'\eta\), \(\omega''\zeta\); so if \(E\) denotes the identity substitution and \(w\) an indeterminate parameter, then \(QP^{-1}-wE\) (using a familiar notation) takes \(\xi\), \(\eta\), \(\zeta\) into \((\omega-w)\xi\), \((\omega'-w)\eta\), \((\omega''-w)\zeta\). The determinant of \(QP^{-1}-wE\) is therefore \((\omega-w)(\omega'-w)(\omega''-w)\), and this relation shows that \(\omega\) is an integer.

For example, we can come upon two distinct substitutions \(P\) and \(Q\) of determinant 1 that transform \(Nm\xi\) into one and the same form \(\varphi\) by extending far enough a sequence of extreme parallelepipeds in which each parallelepiped is the \(\xi\)-neighbor of the preceding one. What then emerges is clearly a unit \(\omega\) for which, among the absolute values of \(\omega\), \(\omega'\), \(\omega''\), the first is \(<1\) and the second and third are \(>1\). Similarly, we can find a unit \(\omega\) for which the second of these absolute values is \(<1\) and the third and first are \(>1\), or, finally, one for which the third is \(<1\) and the first and second are \(>1\). Clearly any two of these three units are always \emph{independent}, that is, they cannot be expressed as powers of a single unit.

A substitution \(O\) of determinant 1 always takes the lattice into itself, and an extreme parallelepiped with substitution \(P\) thus gives another extreme parallelepiped, with substitution \(O^{-1}P\), though it need not belong to the same chain. On the other hand, if \(\omega\) is an integer of \(\Theta\), then a certain integral substitution \(O\) always takes \(\xi\) into \(\omega\xi\); the same substitution takes \(\eta\) into \(\omega'\eta\) and \(\zeta\) into \(\omega''\zeta\), so the determinant of \(O\) is \(\omega\omega'\omega''\), that is, 1 whenever \(\omega\) is a unit. From this we see: \emph{If \(\{\lambda,\mu,\nu\}\) is any extreme parallelepiped for \(\xi\), \(\eta\), \(\zeta\), \(P\) the substitution belonging to it, \(\omega\) any unit of \(\Theta\), and \(O\) the integral substitution that transforms \(\xi\) into \(\omega\xi\),} \NFolio{MK18}{289}\emph{then \(\left\{\frac{\lambda}{|\omega|},\frac{\mu}{|\omega'|},\frac{\nu}{|\omega''|}\right\}\) is always also an extreme parallelepiped for \(\xi\), \(\eta\), \(\zeta\), the substitution \(O^{-1}P\) belongs to it, and this substitution transforms \(Nm\xi\) into exactly the same form \(\varphi\) as \(P\).} Two extreme parallelepipeds related in the way just described will be called \emph{equivalent}.

This gives the following procedure for finding \emph{all} units of the field \(\Theta\). Start with any extreme parallelepiped for \(\xi\), \(\eta\), \(\zeta\), form its \(\varphi\), construct a neighbor, and form \(\varphi\) for it. Starting from the parallelepipeds found, keep forming neighbors and their forms \(\varphi\) as far as possible without having in the sequence two parallelepipeds of the first kind with the same form \(\varphi\) that also both have two neighbors with matching names in the sequence. We must in this way arrive at a limited number of extreme parallelepipeds, which we may call a \emph{fundamental sequence} for the chain belonging to \(\xi\), \(\eta\), \(\zeta\). Now for each pair among the resulting parallelepipeds \(\{\lambda,\mu,\nu\}\) that have the same form \(\varphi\), take the quotient of their parameters \(\lambda\); if it turns out to be an integer, then with a suitable sign it represents a unit. This gives a finite number of units from which all the units of the field \(\Theta\) can be derived by multiplication and division. From the foregoing there must certainly be two independent units among them, and we can always easily find two such units from which, by multiplication and division alone, \emph{all} units follow.~---

The algorithm presented in this paper for finding the units of a cubic field with positive discriminant is entirely analogous to solving \Sp{Pell}'s equation by forming a period of reduced indefinite binary quadratic forms, provided we use \Sp{Gauss}'s reduction conditions. I cannot go into cubic fields with negative discriminant here.

The simplest field \(\Theta\) is determined by \(2\cos\frac{2\pi}{7}\)\Fn{In his paper \emph{De la réduction des formes quadratiques ternaires positives et de son application aux irrationnelles du troisième degré} (Annales de l'École Normale supérieure, \(2^{\text{e}}\) série, supplément au tome IX), Mr. L. \Sp{Charve} has also treated this field, among other examples.}; \(\vartheta=2\cos\frac{2\pi}{7}\), \(\vartheta'=2\cos\frac{4\pi}{7}\), \(\vartheta''=2\cos\frac{6\pi}{7}\) are three conjugate algebraic \emph{integers}; their approximate values are
\[\vartheta=1.25,\quad \vartheta'=-0.45,\quad \vartheta''=-1.80,\]
\NFolio{MK18}{290}and so they are the roots of the equation
\[\vartheta^{3}+\vartheta^{2}-2\vartheta-1=0.\]
The discriminant of this equation is 49, a square, so \(\Theta\) is an \Sp{Abel}ian field. We have
\[(\vartheta'-\vartheta)(\vartheta''-\vartheta)(\vartheta''-\vartheta')=-7,\]
from which we deduce
\[\vartheta'=\vartheta^{2}-2,\quad \vartheta''=-\vartheta^{2}-\vartheta+1\]
and the relations that follow from these by cyclic permutation of \(\vartheta\), \(\vartheta'\), \(\vartheta''\). We can now take, in the notation above,
\[\alpha,\beta,\gamma=-1,\quad -\vartheta,\quad -\vartheta^{2}.\]
The coefficients of \(\xi\), \(\eta\), \(\zeta\) are then:
\[\begin{pmatrix} -1, & -1.25, & -1.55 \\ -1, & 0.45, & -0.20 \\ -1, & 1.80, & -3.25 \end{pmatrix}.\]
Now \(-\xi\), \(-\eta\), \(\zeta\) are taken by
\[P=\begin{pmatrix} 0, & 1, & 1 \\ 1, & 0, & 0 \\ 0, & 0, & -1 \end{pmatrix}\]
into
\[\Phi=\begin{pmatrix} 1.25, & 1, & -0.55 \\ -0.45, & 1, & 0.80 \\ 1.80, & -1, & 2.25 \end{pmatrix}=\begin{pmatrix} \vartheta, & 1, & 1-\vartheta^{2} \\ \vartheta', & 1, & 1-\vartheta'^{2} \\ -\vartheta'', & -1, & -1+\vartheta''^{2} \end{pmatrix}.\]
This system \(\Phi\) satisfies conditions 2. IV, so \(\{\vartheta,1,-1+\vartheta''^{2}\}=(\Phi)\) is an extreme parallelepiped for \(\xi\), \(\eta\), \(\zeta\), and \(P\) is the substitution belonging to it. Then \(P\) takes \(\xi\eta\zeta\) into
\[\varphi=-x^{3}-y^{3}-z^{3}+2x^{2}y+2y^{2}z+2z^{2}x+xy^{2}+yz^{2}+zx^{2}+xyz.\]
The fact that this form \(\varphi\) remains unchanged under cyclic permutations of \(x\), \(y\), \(z\) makes it plain that \(\Theta\) is an Abelian field. \emph{We also see here at once a characteristic property of all chains formed in the same way for Abelian fields.}

In finding the \(\xi\)-, \(\eta\)-, and \(\zeta\)-neighbors of \((\Phi)\), the same rule applies each time, here the rule for case IV, 2), so all these neighbors are of the second kind. In this way \(\Phi\) gives: \NFolio{MK18}{291}\[\begin{aligned} \Psi&=\begin{pmatrix} 1, & -0.45, & -0.55 \\ -1, & 1.80, & -0.80 \\ -1, & -1.25, & 2.25 \end{pmatrix} \\ \Psi'&=\begin{pmatrix} 1.25, & -0.55, & -0.70 \\ -0.45, & 0.80, & -0.35 \\ -1.80, & -2.25, & 4.05 \end{pmatrix} \\ \Psi''&=\begin{pmatrix} 2.25, & -1, & -1.25 \\ -0.55, & 1, & -0.45 \\ -0.80, & -1, & 1.80 \end{pmatrix}, \end{aligned}\]
and \(\varphi\) goes each time into the same form
\[\psi=x^{3}+y^{3}+z^{3}-x^{2}y-y^{2}z-z^{2}x-2xy^{2}-2yz^{2}-2zx^{2}+6xyz\]
of discriminant zero. The \(\xi\)-parameter in the corresponding extreme parallelepipeds \((\Psi)\), \((\Psi')\), \((\Psi'')\) is \(1\), \(\vartheta\), \(1+\vartheta\), and since the quotients of these quantities turn out to be integers, the parallelepipeds are equivalent. Conversely, \((\Phi)\) is the \(\eta\)-, \(\zeta\)-, \(\xi\)-neighbor of \((\Psi)\), \((\Psi')\), \((\Psi'')\), respectively, and so all the neighbors of \((\Psi)\), \((\Psi')\), \((\Psi'')\) are parallelepipeds equivalent to \((\Phi)\). Thus in \((\Phi)\), \((\Psi)\), \((\Psi')\), \((\Psi'')\) we already have a fundamental sequence of the chain belonging to \(\xi\), \(\eta\), \(\zeta\), and we arrive at the result that the units \(\vartheta\), \(\frac{-1}{1+\vartheta}=\vartheta'\), \(\frac{-1-\vartheta}{\vartheta}=\vartheta''\), which also satisfy the relation \(\vartheta\vartheta'\vartheta''=1\), yield all the units of the field \(\Theta\) by their powers and products of their powers. These units correspond to the transformations
\[\begin{pmatrix} 0, & 1, & -1 \\ 1, & 0, & 0 \\ -1, & 0, & -1 \end{pmatrix},\quad \begin{pmatrix} 0, & 0, & 1 \\ 0, & -1, & -1 \\ 1, & -1, & 0 \end{pmatrix},\quad \begin{pmatrix} -1, & -1, & 0 \\ -1, & 0, & 1 \\ 0, & 1, & 0 \end{pmatrix}\]
of the form \(\varphi\) into itself.~---

With slight modifications, the theorems of sections 2 and 3 can also be extended to linear forms by which zero can be represented rationally. For three forms of the special shape
\[x+ay+bz,\quad y+cz,\quad z,\]
we clearly always have an extreme parallelepiped in \(\{1,1,1\}\) and thus a definite starting point for their chain. The theorems of this section readily show that, when \(\alpha\), \(\beta\), \(\gamma\), \(\xi\), \(\eta\), \(\zeta\) have the meanings fixed above for the cubic field \(\Theta\), each substitution \(P\) in the chain belonging to \(\xi\), \(\eta\), \(\zeta\) whose parallelepiped \(\{\lambda,\mu,\nu\}\) has quotients \(\frac{\mu}{\lambda}\), \(\frac{\nu}{\mu}\) exceeding certain quantities \NFolio{MK18}{292}must also occur in the chain belonging to the forms
\[x+\frac{\beta}{\alpha}y+\frac{\gamma}{\alpha}z,\quad y+\frac{\alpha\gamma'-\alpha'\gamma}{\alpha\beta'-\alpha'\beta}z,\quad z.\]
The theorem corresponding to this one for two linear forms is precisely \Sp{Lagrange}'s theorem that for a real quadratic irrational the ordinary continued fraction expansion is periodic.

At the next opportunity I will return to the study of three forms of the shape
\[x-az,\quad y-bz,\quad z,\]
where \(a\), \(b\) are arbitrary real quantities, and to another, related and far more remarkable generalization of this theorem of \Sp{Lagrange}.

\Right{\Sp{Königsberg}, October 15, 1894.}
\selectlanguage{english}\frenchspacing
\UnitStart{7}{No. 7}{7. Theorems on convex polyhedra (1897)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1897), pp.~198--219. \href{https://www.mathnet.ru/eng/rm8872}{Russian translation by D. A. Raikov (1936)}.}
\PaperTitle{\NFolio{MK22}{198}General Theorems on Convex Polyhedra.}
\Center{By}
\Center{Hermann Minkowski in Zurich.}
\Center{Presented by David Hilbert at the meeting of July 31, 1897.}
A \Sp{convex body} is completely characterized\Fn{Geometrie der Zahlen, installment I, Leipzig, B. G. Teubner, 1896; p. 200. There I called the objects in question \Sp{nowhere concave} bodies; here I want to use the shorter term \Sp{convex}.} by the following properties: it is a closed point set, it has interior points, and every straight line that passes through its interior always has two points in common with its boundary (never more than two points if we also take into account convex bodies that extend to infinity). Because of this simple character, these objects play a certain role in treating some partial differential equations that arise in mathematical physics. More recently, in the book ``Geometrie der Zahlen,'' I have shown that remarkable arithmetical relations also attach to convex bodies. A particular appeal of the theorems on convex bodies, moreover, is that, as a rule, they hold for this whole category of objects without a single exception.

This paper arose out of attempts to prove the following theorem, which I had long suspected and whose elementary statement gives no hint of the difficulty of verifying it: If a finite number of \Sp{bodies}\Fn{As is readily seen from \Go{en-7-tV}{Theorem V} (p. 19) of the paper, the ``bodies with a center'' may here be taken, in any case, to include any closed point sets with a center that have a definite surface area.} \Sp{with a center} \NFolio{MK22}{199}meet one another only at their boundaries and together make up a \Sp{convex} body, then this body always has a center as well.

Here I deal only with those convex bodies whose entire boundary lies in finitely many planes and that do not extend to infinity; I develop some theorems on how such a \Sp{polyhedron} is uniquely determined from the \Sp{areas of its faces}, theorems that deserve attention both for how easily their content can be understood and for the methods their proofs require. These theorems and their extension to arbitrary convex bodies also shed new light on the property of the ball that, among all bodies with the same surface area, it has the greatest volume.

\Head{\SecKey{7-s1}\HeadMark{7-h202}{§ 1. Preliminary Remarks}§ 1. Preliminary Remarks.}
1. Take rectangular coordinates \(x\), \(y\), \(z\). When we speak of a direction \((\alpha, \beta, \gamma)\), we mean that \(\alpha\), \(\beta\), \(\gamma\) are the cosines of the angles that the direction makes with the directions of the coordinate axes. Let \(\mathfrak{P}\) be a \Sp{convex polyhedron} with \(n\) faces, which may be numbered in any order. Let \(J\) be the volume of \(\mathfrak{P}\) and \(F_{\nu}\) (\(\nu=1, \ldots n\)) the area of the \(\nu\)th face, so that \(O=F_1+\cdots+F_n\) is the surface area of \(\mathfrak{P}\). Let \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) further be the direction of a normal erected on the \(\nu\)th face and pointing toward the \Sp{outside} of \(\mathfrak{P}\). The \(n\) directions \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) are distinct, and in any case we can find three among them that are \Sp{independent}, that is, the directions cannot all lie in a single plane.

Let \(\mathfrak{p}\) be any interior point of \(\mathfrak{P}\), and for \(\nu=1, \ldots n\) let \(p_{\nu}\) be the length of the perpendicular dropped from \(\mathfrak{p}\) to the \(\nu\)th face of \(\mathfrak{P}\). If we keep the point \(\mathfrak{p}\) and the directions \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) fixed but let the lengths \(p_{\nu}\) vary, the polyhedron \(\mathfrak{P}\) changes, and with it the volume \(J\), according to the differential formula:
\[\EqKey{en-eq-204-1}dJ=F_1dp_1+\cdots+F_ndp_n. \tag{1}\]
If we want to apply this formula to the difference in volume of the two polyhedra that result from \(\mathfrak{P}\) by \Sp{dilatation} from the point \(\mathfrak{p}\) in all directions in the ratios \(t:1\) and \(t+dt:1\), respectively, we must replace \(F_{\nu}\) by \(F_{\nu}t^2\) and \(dp_{\nu}\) \NFolio{MK22}{200}by \(p_{\nu}dt\). Integrating the resulting formula with respect to \(t\) between 0 and 1 gives
\[\EqKey{en-eq-204-2}3J=F_1p_1+\cdots+F_np_n. \tag{2}\]

If we use, in place of \(\mathfrak{p}\), any other point in \(\mathfrak{P}\) with coordinates \(a\), \(b\), \(c\) relative to \(\mathfrak{p}\), then we must replace \(p_{\nu}\) by \(p_{\nu}-(a\alpha_{\nu}+b\beta_{\nu}+c\gamma_{\nu})\). Since \(a\), \(b\), \(c\) are arbitrary within certain limits, formula \Go{en-eq-204-2}{(2)} gives
\[\EqKey{en-eq-205-3}\sum F_{\nu}\alpha_{\nu}=0, \quad \sum F_{\nu}\beta_{\nu}=0, \quad \sum F_{\nu}\gamma_{\nu}=0, \tag{3}\]
where the sums run over the values \(\nu=1, \ldots n\). Thus the \(n\) directions \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) must also be such that these three equations \Go{en-eq-205-3}{(3)} admit a solution in \Sp{positive} quantities \(F_{\nu}\).

2. Let \((\alpha, \beta, \gamma)\) be any direction and let \(\Theta\) be the \Sp{maximum}, \(\vartheta\) the \Sp{minimum}, of \(\varphi=\alpha x+\beta y+\gamma z\) over the polyhedron \(\mathfrak{P}\). Then \(\mathfrak{P}\) is enclosed between the two parallel planes \(\varphi=\vartheta\) and \(\varphi=\Theta\), and we may call \(\Theta-\vartheta=d\) the \Sp{width} of the polyhedron in the direction \((\alpha, \beta, \gamma)\). If we project the entire surface of the polyhedron perpendicularly onto the plane \(\varphi=\vartheta\), the projection covers a certain polygon in that plane twice throughout its interior, and so the area of this polygon is certainly \(<\frac{1}{2}O\). Now the cylinder standing perpendicular to this polygon, with height \(d\) so that it extends from the plane \(\varphi=\vartheta\) to the plane \(\varphi=\Theta\), contains the whole polyhedron \(\mathfrak{P}\), and it follows that
\[\EqKey{en-eq-206-4}\frac{1}{2}Od>J. \tag{4}\]

Let \(\mathfrak{s}\) be the \Sp{center of gravity} of \(\mathfrak{P}\), and let \(s\) be its distance from the plane \(\varphi=\Theta\). If we choose any point of \(\mathfrak{P}\) in the plane \(\varphi=\vartheta\), the polyhedron \(\mathfrak{P}\) splits into pyramids that have this point as apex and the individual faces of \(\mathfrak{P}\) that do not pass through it as bases; these pyramids meet one another only at their boundaries. Since the center of gravity of a pyramid is at a distance from its base equal to \(1/4\) of its height, the center of gravity of each of these pyramids is at a distance \(\geqq\frac{1}{4}d\) from the plane \(\varphi=\Theta\), and so we also have \(s\geqq\frac{1}{4}d\); using \Go{en-eq-206-4}{(4)} we therefore get
\[s>\frac{J}{2O}. \tag{5}\]

Since this result holds for every direction \((\alpha, \beta, \gamma)\), \NFolio{MK22}{201}the ball of radius \(\frac{J}{2O}\) centered at \(\mathfrak{s}\) lies entirely in the interior of \(\mathfrak{P}\); it follows that
\[J>\frac{4\pi}{3}\left(\frac{J}{2O}\right)^3, \quad \frac{O^3}{J^2}>\frac{\pi}{6}.\]

If we now consider any point of \(\mathfrak{P}\) in the plane \(\varphi=\vartheta\), any point of \(\mathfrak{P}\) in the plane \(\varphi=\Theta\), and the great circle of this ball in the parallel plane \(\varphi=\Theta-s\), then along with this circle and the two points the polyhedron at once contains the two cones whose common base is the disk of this circle and whose apices are at those two points, respectively; it follows that
\[\EqKey{en-eq-209-6}\frac{1}{3}\pi\left(\frac{J}{2O}\right)^2d<J. \tag{6}\]

If we replace \((\alpha, \beta, \gamma)\) by \((-\alpha, -\beta, -\gamma)\), the planes \(\varphi=\vartheta\) and \(\varphi=\Theta\) exchange roles, and in place of \(s\geqq\frac{1}{4}d\) we get the further inequality \(s\leqq\frac{3}{4}d\).

Let \(s_{\nu}\) and \(d_{\nu}\) be the values of \(s\) and \(d\) for the direction \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\). For any point \(\mathfrak{p}\) in the interior of \(\mathfrak{P}\) we clearly always have
\[\EqKey{en-eq-211-7}p_{\nu}<d_{\nu}. \tag{7}\]
Finally, if we take the center of gravity \(\mathfrak{s}\) of the polyhedron as the point \(\mathfrak{p}\) referred to in \Go{en-eq-204-2}{(2)}, we see that the largest value among the distances \(s_{\nu}\) must be \(\geqq\frac{3J}{O}\). Combining this with \(s_{\nu}\leqq\frac{3}{4}d_{\nu}\) and with inequality \Go{en-eq-209-6}{(6)} gives
\[\frac{O^3}{J^2}>\frac{\pi}{3}. \tag{8}\]

3. By a \Sp{convex region} I will mean any closed point set that always contains, along with any two points, the entire segment joining them; a \Sp{convex body} is then such a convex region that also contains \Sp{interior} points, that is, one that does not lie entirely in a plane.

By a \Sp{supporting plane} of a convex region I mean a plane that does not have points of the region on both sides of it and that itself contains at least one point of the region. Through each point \NFolio{MK22}{202}of its boundary a convex region has at least one supporting plane. Further, if a convex region does \Sp{not extend to infinity}, for each direction \((\alpha, \beta, \gamma)\) there is one and only one supporting plane of the region that has this direction as its normal and leaves no point of the region on \Sp{the} side of the plane toward which the direction points. The equation of this supporting plane is \(\alpha x+\beta y+\gamma z=r^*\), where \(r^*\) is the \Sp{maximum} of \(\alpha x+\beta y+\gamma z\) in the region.~---

Now let any \(n\) distinct directions \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) for \(\nu=1, \ldots n\) be given, such that three independent ones can be found among them and such that the three equations
\[\EqKey{en-eq-214-9}\sum H_{\nu}\alpha_{\nu}=0, \quad \sum H_{\nu}\beta_{\nu}=0, \quad \sum H_{\nu}\gamma_{\nu}=0 \tag{9}\]
admit a solution in \Sp{positive} values \(H_{\nu}\). We can first show that there is in any case a polyhedron with \(n\) faces for which these are the directions of the outward normals to the faces. Indeed, the \(n\) inequalities
\[\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z-1\leqq 0 \quad (\nu=1, \ldots n) \tag{10}\]
define a convex region \(\Pi\). The \(n\) planes \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z=1\) are tangent planes to the ball \(x^2+y^2+z^2\leqq 1\). So \(\Pi\) contains this ball, and the boundary of the region \(\Pi\) is given by \(n\) supporting planes, but not by fewer. Now if \(x\), \(y\), \(z\) is a point of \(\Pi\), then \(p_{\nu}=1-\alpha_{\nu}x-\beta_{\nu}y-\gamma_{\nu}z\) is the length of the perpendicular dropped from \(x\), \(y\), \(z\) to the \(\nu\)th of those planes. Using the assumed solution of \Go{en-eq-214-9}{(9)}, we find \(\sum H_{\nu}p_{\nu}=\sum H_{\nu}\). Since the quantities \(H_{\nu}\) are all \(>0\), it follows that the lengths \(p_{\nu}\) cannot exceed a certain bound. Since among those \(n\) planes we can find three that intersect at just one point, \(\Pi\) is therefore contained in a certain parallelepiped and so cannot extend to infinity; thus \(\Pi\) is a polyhedron that meets the stated requirement. Let the volume of \(\Pi\) be \(=\frac{1}{\varrho^3}\).

Denote the linear form \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z\) by \(\varphi_{\nu}\). Now let \(r_{\nu}\) for \(\nu=1, \ldots n\) be any \(n\) quantities \(\geqq 0\), and let \(r\) be, say, the largest value among them. The inequalities
\[\varphi_{\nu}-r_{\nu}\leqq 0 \quad (\nu=1, \ldots n) \tag{11}\]
then define a convex region---call it \(\mathfrak{P}(r_{\nu})\)---that lies entirely in \NFolio{MK22}{203}the polyhedron that results when we dilate \(\Pi\) from the origin in the ratio \(r:1\). The region \(\mathfrak{P}(r_{\nu})\) may be a polyhedron with \(n\) or fewer faces of nonzero area, or it may reduce to a convex polygonal region in a plane, a segment, or even just the origin.

If \(\mathfrak{P}(r_{\nu})\) is not a polyhedron with \(n\) polygons as its boundary, not all \(n\) planes \(\varphi_{\nu}=r_{\nu}\) need actually contain points of the boundary of the polyhedron. In general, let \(r_{\nu}^*\) be the \Sp{maximum} of \(\varphi_{\nu}\) over the region \(\mathfrak{P}(r_{\nu})\). Then certainly \(r_{\nu}^*\leqq r_{\nu}\) and \(\mathfrak{P}(r_{\nu})\) is identical with \(\mathfrak{P}(r_{\nu}^*)\); the planes \(\varphi_{\nu}=r_{\nu}^*\) are now all supporting planes of this region. The quantities \(r_{\nu}^*\) determined in this way will be called the \Sp{tangential parameters} of \(\mathfrak{P}(r_{\nu})\).

Since such a region \(\mathfrak{P}(r_{\nu})\) does not extend to infinity, it will always have a definite volume \(J=J(r_{\nu})\), which in any case satisfies
\[\EqKey{en-eq-217-12}J\leqq\left(\frac{r}{\varrho}\right)^3; \tag{12}\]
further, the part of \(\mathfrak{P}(r_{\nu})\) in the plane \(\varphi_{\nu}=r_{\nu}^*\), which we will generally call the \(\nu\)th \Sp{face} of \(\mathfrak{P}(r_{\nu})\), will have a definite area \(F_{\nu}\); \(J\) and any \(F_{\nu}\) can also be zero. These quantities \(J\) and \(F_{\nu}\) (\(\nu=1, \ldots n\)) are clearly \Sp{continuous} functions of \(r_1\), \(\ldots\) \(r_n\) throughout the region defined by \(r_1\geqq 0\), \(\ldots\) \(r_n\geqq 0\).

If all the quantities \(F_{\nu}>0\) for \(\mathfrak{P}(r_{\nu})\), then the values \(r_{\nu}\) are at once tangential parameters. --- If for two regions \(\mathfrak{P}(q_{\nu})\) and \(\mathfrak{P}(r_{\nu})\) the systems \(q_{\nu}\) and \(r_{\nu}\) are tangential parameters, then for \(\mathfrak{P}((1-t)q_{\nu}+tr_{\nu})\), when \(0<t<1\), the values \((1-t)q_{\nu}+tr_{\nu}\) are also tangential parameters. We can see from this that the set of systems \(r_{\nu}\) that are tangential parameters forms a convex body in the \(n\)-dimensional manifold of all systems \(r_{\nu}\). The boundary of this body is given by finitely many supporting planes, all passing through the point \(r_1=0\), \(\ldots\) \(r_n=0\), so the body is a cone with this point as its apex. It is easy to characterize the cone by its edges, but I will not pursue this question, which we will not need for what follows. --- If, of two regions \(\mathfrak{P}(q_{\nu})\) and \(\mathfrak{P}(r_{\nu})\), neither reduces to the origin alone and one comes from the other by \Sp{dilatation and translation}, \NFolio{MK22}{204}that is, the two are \Sp{similar and similarly situated}, then their tangential parameters \(q_{\nu}^*\) and \(r_{\nu}^*\) satisfy a system of equations
\[q_{\nu}^*=a\alpha_{\nu}+b\beta_{\nu}+c\gamma_{\nu}+dr_{\nu}^* \tag{13}\]
with definite values \(a\), \(b\), \(c\), \(d\). Moreover, \(d>0\) always; if \(J(r_{\nu})>0\), then \(d=\frac{\sqrt[3]{J(q_{\nu})}}{\sqrt[3]{J(r_{\nu})}}\).

\Head{\SecKey{7-s2}\HeadMark{7-h219}{§ 2. The Foundations of the Investigation}§ 2. The Foundations of the Investigation.}
4. Mr. Hermann \Sp{Brunn}\Fn{\Sp{Ueber Ovale und Eiflächen}, p. 23, doctoral dissertation, Munich 1887; \Sp{Ueber Curven ohne Wendepunkte}, p. 50, habilitation thesis, Munich 1889.} has developed the following theorem: If a convex body is cut by three parallel planes \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), of which the middle one, \(\mathfrak{B}\), divides the distance between \(\mathfrak{A}\) and \(\mathfrak{C}\) in the ratio \(t:1-t\), and the sections of the body in \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) have areas \(A\), \(B\), \(C\), then the following inequality holds:
\[\sqrt{B}\geqq(1-t)\sqrt{A}+t\sqrt{C}.\]
Here the sign \(=\) holds only if the part of the body between the planes \(\mathfrak{A}\) and \(\mathfrak{C}\) is a cylinder or a truncated cone with its bases in those planes, or a cone with its base in one of the planes and its apex in the other. An analogous property of plane convex figures is very easy to see, and \Sp{Brunn}'s method of proving the inequality is essentially an inference from 2 to 3 dimensions, with the aid of the sections of the convex body by all those planes that cut its section in \(\mathfrak{A}\) along a family of parallel lines and that each divide its section in \(\mathfrak{C}\) into two pieces whose areas are in the same ratio as those of the corresponding pieces in \(\mathfrak{A}\). The limiting cases in which the sign \(=\) occurs in the inequality are particularly difficult to settle rigorously\Fn{Geometrie der Zahlen, §§ 56--57. --- H. \Sp{Brunn}, report on a paper: Exacte Grundlagen für eine Theorie der Ovale, Sitzungsber. d. math.-physik. Classe der bayer. Akad. d. Wiss. 1894, vol. XXIV, p. 101.}.

\Sp{Brunn} had also observed that the \NFolio{MK22}{205}theorems just mentioned can be extended to convex bodies in manifolds of more than three dimensions. The arguments needed for this are set out in full and in analytic form in §§ 56--57 of my ``Geometrie der Zahlen.''

5. Here the theorems in question will serve us for a manifold of 4 dimensions; they can also readily be put in the form of theorems about convex bodies in 3 dimensions. Once again I deal only with polyhedra.

Let the \(n\) directions \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) for \(\nu=1, \ldots n\) be as in 3, and let all the notation introduced there apply to them. Let \(q_{\nu}\) (\(\nu=1, \ldots n\)) and \(r_{\nu}\) (\(\nu=1, \ldots n\)) be two systems, each of \(n\) quantities \(\geqq 0\). Then
\[0\leqq t\leqq 1, \quad \alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z-(1-t)q_{\nu}-tr_{\nu}\leqq 0, \quad (\nu=1, \ldots n)\]
defines a convex region in the manifold of the four variables \(x\), \(y\), \(z\), \(t\). If this region lies entirely in a three-dimensional plane, all the quantities \(J((1-t)q_{\nu}+tr_{\nu})\) for \(0\leqq t\leqq 1\) are zero. Otherwise, if we apply the theorem in question to the sections of this region by \Sp{the} three planes given by \(t=0\), by \(t=1\), and by an arbitrary value \(t>0\) and \(<1\), we find the following inequality for this last value of \(t\):
\[\EqKey{en-eq-223-14}\sqrt[3]{J((1-t)q_{\nu}+tr_{\nu})}\geqq(1-t)\sqrt[3]{J(q_{\nu})}+t\sqrt[3]{J(r_{\nu})}. \tag{14}\]
Furthermore, if we also assume that the \(q_{\nu}\) are tangential parameters of \(\mathfrak{P}(q_{\nu})\) and the \(r_{\nu}\) of \(\mathfrak{P}(r_{\nu})\), then in particular the equality sign holds in this inequality if and only if all the \(q_{\nu}\) or all the \(r_{\nu}\) are zero, or the regions \(\mathfrak{P}(q_{\nu})\) and \(\mathfrak{P}(r_{\nu})\) can be obtained from one another by dilatation and translation, so that relations
\[q_{\nu}=a\alpha_{\nu}+b\beta_{\nu}+c\gamma_{\nu}+dr_{\nu} \quad (d>0)\]
hold.~---

If \(J(q_{\nu})\) and \(J(r_{\nu})\) are both \(>0\), and we set \(\frac{\sqrt[3]{J(q_{\nu})}}{\sqrt[3]{J(r_{\nu})}}=d\), then substituting \(\frac{(1-t)d}{t}=\frac{1-\tau}{\tau}\) in \Go{en-eq-223-14}{(14)} and multiplying by \(\frac{\tau}{t}\) gives
\[\sqrt[3]{J((1-\tau)\frac{q_{\nu}}{d}+\tau r_{\nu})}\geqq(1-\tau)\sqrt[3]{J\left(\frac{q_{\nu}}{d}\right)}+\tau\sqrt[3]{J(r_{\nu})}=\sqrt[3]{J(r_{\nu})}.\]
\NFolio{MK22}{206}We see from this that inequality \Go{en-eq-223-14}{(14)} essentially comes down to the simpler theorem: if \(J(q_{\nu})=J(r_{\nu})\), then for \(0<t<1\) we always have \(J((1-t)q_{\nu}+tr_{\nu})\geqq J(r_{\nu})\).

6. We now write \(\sqrt[3]{J((1-t)q_{\nu}+tr_{\nu})}=j(t)\). This function \(j(t)\) is continuous in \(t\) on the interval \(0\leqq t\leqq 1\), and rule \Go{en-eq-223-14}{(14)}, taken in its general form, further gives
\[\EqKey{en-eq-225-15}j(t)\geqq\frac{t_1-t}{t_1-t_0}j(t_0)+\frac{t-t_0}{t_1-t_0}j(t_1) \tag{15}\]
for \(0\leqq t_0<t<t_1\leqq 1\). This inequality shows that if we take \(t\), \(u\) as rectilinear coordinates of a point in a two-dimensional plane \(\mathfrak{E}\), then \(0\leqq t\leqq 1\), \(u=j(t)\) describes, in short, a \Sp{convex arc} in this plane, with its convex side toward increasing \(u\); it may also have straight segments or even be a single segment.

Now let us assume in particular that the \(q_{\nu}\) and the \(r_{\nu}\), and hence all the systems \((1-t)q_{\nu}+tr_{\nu}\) for \(0\leqq t\leqq 1\), are tangential parameters, that neither all the \(q_{\nu}\) nor all the \(r_{\nu}\) are zero, and that \(\mathfrak{P}(q_{\nu})\) and \(\mathfrak{P}(r_{\nu})\) cannot be obtained from one another by dilatation and translation. Then, by the arguments in 5, the sign \(>\) always holds in inequality \Go{en-eq-225-15}{(15)}, so the convex arc just described contains no straight segment. Let \(J\) be the volume and \(F_{\nu}\) the area of the \(\nu\)th face of \(\mathfrak{P}((1-t)q_{\nu}+tr_{\nu})\), with \(t\) any value \(>0\) and \(<1\). We then see easily from equation \Go{en-eq-204-1}{(1)} that
\[(1-\overline{t})(F_1q_1+\cdots+F_nq_n)+\overline{t}(F_1r_1+\cdots+F_nr_n)=3J^{\frac{2}{3}}\overline{u},\]
with \(\overline{t}\), \(\overline{u}\) taken as coordinates of a variable point in \(\mathfrak{E}\), represents the unique tangent to this convex arc at the point \(t\), \(u=j(t)\). The point where this tangent meets the line \(\overline{t}=1\) has ordinate
\[\overline{u}=\frac{F_1r_1+\cdots+F_nr_n}{3J^{\frac{2}{3}}}.\]
By the nature of \Sp{an arc convex toward increasing \(u\) and containing no straight segments}, the expression
\[\EqKey{en-eq-226-16}\frac{F_1r_1+\cdots+F_nr_n}{3J^{\frac{2}{3}}} \tag{16}\]
(in which \(r_1\), \(\ldots\) \(r_n\) are fixed and \(J\), \(F_1\), \(\ldots\) \(F_n\) vary with \(t\)) \NFolio{MK22}{207}will therefore be, \Sp{as \(t\) increases} from \(t=0\) to \(t=1\), a \Sp{steadily decreasing function} of \(t\). In particular, then, this expression will always be greater at \(t=0\) than at \(t=1\), that is, \(>J^{\frac{1}{3}}\).

\Head{\SecKey{7-s3}\HeadMark{7-h227}{§ 3. Polyhedra Circumscribed about a Sphere}§ 3. Polyhedra Circumscribed about a Sphere.}
7. If in particular we take all \(r_{\nu}=1\), and thus take the polyhedron \(\Pi\) from 3 for \(\mathfrak{P}(r_{\nu})\), expression \Go{en-eq-226-16}{(16)} becomes
\[\frac{O}{3J^{\frac{2}{3}}},\]
where \(J\) is the volume and \(O=F_1+\cdots+F_n\) the total surface area of \(\mathfrak{P}((1-t)q_{\nu}+t)\). For the polyhedron \(\Pi\), by \Go{en-eq-204-2}{(2)}, \(3J=O\); so if the volume of \(\Pi\) is denoted, as in 3, by \(\frac{1}{\varrho^3}\), we have \(\frac{O}{3J^{\frac{2}{3}}}=\frac{1}{\varrho}\).

For \Sp{those} cases in which \(\frac{O^3}{J^2}\) appears in the indeterminate form \(\frac{0}{0}\), note the following. If a region \(\mathfrak{P}(p_{\nu})\) has volume \(J>0\) and the \(p_{\nu}\) are tangential parameters, then by \Go{en-eq-211-7}{(7)} and \Go{en-eq-209-6}{(6)} we always have \(p_{\nu}<\frac{12}{\pi}J^{\frac{1}{3}}\left(\frac{O^3}{J^2}\right)^{\frac{2}{3}}\) for this region. If we now let the \(p_{\nu}\) vary continuously as tangential parameters and converge to limits that are not all zero, while \(J\) tends to zero, then the ratio \(\frac{O^3}{J^2}\) will always grow \Sp{beyond every bound}, even if \(O\) tends to zero at the same time.

We state the results reached here as follows:

\SecKey{7-tI}\Sp{Theorem I. Let \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) for \(\nu=1, \ldots n\) be any \(n\) distinct directions such that three of them are independent and the equations}
\[\sum H_{\nu}\alpha_{\nu}=0, \quad \sum H_{\nu}\beta_{\nu}=0, \quad \sum H_{\nu}\gamma_{\nu}=0\]
\Sp{admit a solution in \(n\) positive quantities \(H_{\nu}\). Then and only then are there polyhedra \(\mathfrak{P}\) with \(n\) or fewer faces whose outward normal directions are among those \(n\) directions. Among these polyhedra there are} \NFolio{MK22}{208}\Sp{some with \(n\) faces that are circumscribed about spheres; these are precisely the ones that are similar and similarly situated to the polyhedron \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z\leqq 1\) (\(\nu=1, \ldots n\)). Among all polyhedra \(\mathfrak{P}\), these last have the minimum of \(\frac{O^3}{J^2}\), the ratio of the cube of the surface area to the square of the volume.}

\Sp{Let \(\mathfrak{P}_0\) also be any one of the polyhedra \(\mathfrak{P}\) that does not belong to the special class just mentioned. If we construct, for the \(n\) supporting planes of \(\mathfrak{P}_0\) with directions \((\alpha_{\nu}, \beta_{\nu}, \gamma_{\nu})\) as outward normals, parallel planes at a distance \(l\) toward the exterior of the polyhedron, these planes bound a certain polyhedron \(\mathfrak{P}_l\). Then for these polyhedra \(\mathfrak{P}_l\) the function \(\frac{O^3}{J^2}\) steadily decreases as \(l\) increases, and its limit at \(l=\infty\) is that minimum value of \(\frac{O^3}{J^2}\).}

If we dilate each polyhedron \(\mathfrak{P}_l\) from the origin to a polyhedron \(\overline{\mathfrak{P}}_l\) with surface area \(=\frac{3}{\varrho^3}\), then for these polyhedra \(\overline{\mathfrak{P}}_l\) \Sp{the volume steadily increases with \(l\)}, and \(\overline{\mathfrak{P}}_{\infty}\) coincides with \(\Pi\).

The first part of \Go{en-7-tI}{Theorem I} was already proved by Mr. L. \Sp{Lindelöf}\Fn{Propriétés générales des polyèdres\Qm{10} qui, sous une étendue superficielle donnée, renferment le plus grand volume, Math. Ann. vol. 2, p. 150. --- Mémoire couronné par l'Académie\Qm{11} Royale des Sciences de Berlin du prix Steiner en 1880.}\Qt{10}{``General Properties of Polyhedra That Enclose the Greatest Volume for a Given Surface Area''}\Qt{11}{``Memoir awarded the Steiner Prize in 1880 by the Royal Academy of Sciences in Berlin.''} by interesting arguments of quite a different kind. Here we have found not only the corresponding maximizing property of the polyhedron \(\Pi\), but also, for every polyhedron \(\mathfrak{P}\) that is not similar and similarly situated to \(\Pi\), a well-defined, simple transition to a polyhedron of that kind, along which the ratio \(\frac{O^3}{J^2}\) steadily decreases and converges to its minimum.

If we use the corresponding theorems for arbitrary convex bodies in the same way as we have just used inequality \Go{en-eq-223-14}{(14)} and the remarks on when equality holds in it, we arrive at the following theorems:

\NFolio{MK22}{209}\Sp{Among all convex bodies, balls have the minimum of \(\frac{O^{3}}{J^{2}}\). If \(\mathfrak{K}_{0}\) is a convex body that is not a ball, and for each supporting plane of \(\mathfrak{K}_{0}\) we construct a parallel plane at distance \(l\) on the side facing away from the body, then all these parallel planes again bound a convex body \(\mathfrak{K}_{l}\) for each such distance. For these bodies \(\mathfrak{K}_{l}\) the function \(\frac{O^{3}}{J^{2}}\) steadily decreases as \(l\) increases, and its limit at \(l=\infty\) is its value for balls. While for a ball \(O^{3}=36\pi J^{2}\) holds, it follows that for every convex body that is not a ball the familiar inequality \(O^{3}>36\pi J^{2}\) holds.}

The boundary of \(\mathfrak{K}_{l}\) is the \Sp{outer parallel surface} at distance \(l\) from the boundary of \(\mathfrak{K}_{0}\), and this observation makes it easy to extend the last theorems to nonconvex bodies as well, as I will explain on another occasion.

\Head{\SecKey{7-s4}\HeadMark{7-h238}{§ 4. Determining a Convex Polyhedron from the Areas of Its Faces}§ 4. Determining a Convex Polyhedron from the Areas of Its Faces.}
8. Let all the notation be as in 5, and set, in general, \(\sqrt[3]{J(r_{\nu})}=\psi(r_{\nu})\); inequality \Go{en-eq-223-14}{(14)} then becomes
\[\EqKey{en-eq-239-17}\psi((1-t)q_{\nu}+tr_{\nu})\geqq(1-t)\psi(q_{\nu})+t\psi(r_{\nu}).\tag{17}\]
Now let \(\mathfrak{W}\) be the region in the manifold of the \(n+1\) variables \(r_{1}\), \(\ldots\) \(r_{n}\), \(w\) defined by
\[r_{1}\geqq 0,\ldots r_{n}\geqq 0,\quad 0\leqq w\leqq\psi(r_{\nu}).\]
We see from \Go{en-eq-239-17}{(17)} that if any two points belong to this region \(\mathfrak{W}\), every point of the segment joining them always belongs to it as well. Since, in addition, the continuity of \(\psi(r_{\nu})\) as a function of the \(r_{\nu}\) makes this region a closed point set in that manifold, it is a \Sp{convex body} there, though one that extends to infinity. Because of the relation \(\psi(tr_{\nu})=t\psi(r_{\nu})\) (\(t\geqq 0\)), \(\mathfrak{W}\) is a cone with its apex at the origin \(r_{1}=0\), \(\ldots\) \(r_{n}=0\).

\NFolio{MK22}{210}Let \(\mathfrak{V}\) further be the set of points defined by
\[r_{1}\geqq 0,\ldots r_{n}\geqq 0,\quad w=\psi(r_{\nu}).\]
The \Sp{boundary} of \(\mathfrak{W}\) is made up of the points of \(\mathfrak{W}\) for which \(w=0\), together with the set \(\mathfrak{V}\). By the nature of a convex body, there is therefore at least one (\(n\)-dimensional) \Sp{supporting plane} to \(\mathfrak{W}\) through each point of \(\mathfrak{V}\), that is, a plane that has all of \(\mathfrak{W}\) on one side, apart from the points of \(\mathfrak{W}\) that it itself contains.

If \(p_{1}\), \(\ldots\) \(p_{n}\) are all \(>0\), and \(J\) is the volume and \(F_{\nu}\) the area of the \(\nu\)th face of \(\mathfrak{P}(p_{\nu})\), then, as we readily see from equation \Go{en-eq-204-1}{(1)}, the set \(\mathfrak{V}\) has at the point \(r_{1}=p_{1}\), \(\ldots\) \(r_{n}=p_{n}\), \(w=\psi(p_{\nu})\) the \Sp{tangent plane} given by the equation
\[3J^{\frac{2}{3}}w=F_{1}r_{1}+\cdots+F_{n}r_{n}.\]
This is thus the only plane through the point that could be a supporting plane to \(\mathfrak{W}\) at all, so for any point \(r_{1}\), \(\ldots\) \(r_{n}\), \(w\) in \(\mathfrak{W}\) we always have
\[\EqKey{en-eq-241-18}3J^{\frac{2}{3}}w\leqq F_{1}r_{1}+\cdots+F_{n}r_{n}.\tag{18}\]

9. We can now prove the following theorem:

\SecKey{7-tII}\Sp{Theorem II. Let \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) for \(\nu=1,\ldots n\) be any \(n\) directions among which there are three independent ones, and let \(F_{\nu}\) for \(\nu=1,\ldots n\) be any \(n\) given positive quantities such that}
\[\sum F_{\nu}\alpha_{\nu}=0,\quad\sum F_{\nu}\beta_{\nu}=0,\quad\sum F_{\nu}\gamma_{\nu}=0\]
\Sp{holds. Finally, let \(\mathfrak{o}\) be any given point. Then there is always one and only one convex polyhedron with \(\mathfrak{o}\) as its center of gravity and with \(n\) faces, one face for each direction \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\), that direction being its outward normal and \(F_{\nu}\) its area.}

\Sp{Proof.} For simplicity, we take \(\mathfrak{o}\) to be the origin of coordinates. For the given \(n\) directions \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) we use the notation introduced in 3 and 8 and, following 8, form the point sets \(\mathfrak{W}\) and \(\mathfrak{V}\) in an \(n+1\)-dimensional manifold.

First let us suppose that a region \(\mathfrak{P}(p_{\nu})\) with \(F_{\nu}\) as the area of its \(\nu\)th face in each case and with \(\mathfrak{o}\) as its center of gravity is already known, and let us prove that there can be no \Sp{other} region of the same kind. Since we require all \(F_{\nu}>0\), \NFolio{MK22}{211}the \(p_{\nu}\) are certainly \Sp{tangential parameters}; since in any case they are not all zero, it follows from \Go{en-eq-204-2}{(2)} that \(J(p_{\nu})>0\). Now the center of gravity is certainly an \Sp{interior} point of \(\mathfrak{P}(p_{\nu})\), so the quantities \(p_{\nu}\) are all \(>0\). By \Go{en-eq-241-18}{(18)}, for every system \(r_{1}\geqq 0\), \(\ldots\) \(r_{n}\geqq 0\), since \(r_{1}\), \(\ldots\) \(r_{n}\), \(w=\psi(r_{\nu})\) is then a point in \(\mathfrak{W}\), we always have
\[3(\psi(p_{\nu}))^{2}\psi(r_{\nu})\leqq F_{1}r_{1}+\cdots+F_{n}r_{n}.\]
Now let \(\mathfrak{P}(q_{\nu})\) also be a region with \(\mathfrak{o}\) as its center of gravity and \(F_{\nu}\) as the area of its \(\nu\)th face. Then \(F_{1}q_{1}+\cdots+F_{n}q_{n}=3(\psi(q_{\nu}))^{3}\), and the preceding inequality therefore gives \(\psi(p_{\nu})\leqq\psi(q_{\nu})\). In exactly the same way we would find \(\psi(q_{\nu})\leqq\psi(p_{\nu})\), so first we would have to have \(\psi(p_{\nu})=\psi(q_{\nu})\). The point \(r_{1}=q_{1}\), \(\ldots\) \(r_{n}=q_{n}\), \(w=\psi(q_{\nu})\) would then lie in the supporting plane
\[3(\psi(p_{\nu}))^{2}w=F_{1}r_{1}+\cdots+F_{n}r_{n}\]
to \(\mathfrak{W}\) through the point \(r_{1}=p_{1}\), \(\ldots\) \(r_{n}=p_{n}\), \(w=\psi(p_{\nu})\). With both points in one supporting plane, the whole segment joining them would have to belong to the boundary of \(\mathfrak{W}\), and so to \(\mathfrak{V}\); it would follow that in the inequality
\[\psi((1-t)p_{\nu}+tq_{\nu})\geqq(1-t)\psi(p_{\nu})+t\psi(q_{\nu})\quad\text{ for }0<t<1\]
the equality sign would always hold. By the remarks on \Go{en-eq-223-14}{(14)}, this would mean that the system \(q_{\nu}\) had the form
\[q_{\nu}=a\alpha_{\nu}+b\beta_{\nu}+c\gamma_{\nu}+dp_{\nu}\]
with a coefficient \(d>0\). Now \(d\) would be the ratio \(\sqrt[3]{J(q_{\nu})}:\sqrt[3]{J(p_{\nu})}\), hence \(=1\), and since the centers of gravity of \(\mathfrak{P}(p_{\nu})\) and \(\mathfrak{P}(q_{\nu})\) are also to agree, we would further have \(a=0\), \(b=0\), \(c=0\); so \(\mathfrak{P}(q_{\nu})\) would not differ from \(\mathfrak{P}(p_{\nu})\).

I will now denote the section of \(\mathfrak{W}\) by the plane \(w=1\) by \(\mathfrak{W}'\). Let \(\frac{1}{\varrho^{3}}\) also denote the volume of the special polyhedron \(\mathfrak{P}(r_{\nu}=1)\); the point \(r_{1}=\varrho\), \(\ldots\) \(r_{n}=\varrho\), \(w=1\) then lies in \(\mathfrak{W}'\) and \(\mathfrak{V}\). Now assume any positive values \(F_{\nu}\) of the kind specified in the theorem, and let \(F\) be the minimum of these values. Then for each point \(r_{1}=r_{1}'\), \(\ldots\) \(r_{n}=r_{n}'\), \(w=1\) in \(\mathfrak{W}'\), if \(r'\) denotes the maximum of the values \(r_{\nu}'\), \Go{en-eq-217-12}{(12)} gives
\[\EqKey{en-eq-246-19}F_{1}r_{1}'+\cdots+F_{n}r_{n}'\geqq Fr'\geqq F\varrho\sqrt[3]{J(r_{\nu}')}\geqq F\varrho.\tag{19}\]
For the point \(r_{1}'=\varrho\), \(\ldots\) \(r_{n}'=\varrho\), \(w=1\) in \(\mathfrak{W}'\), we have \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'=(\sum F_{\nu})\varrho\).

\NFolio{MK22}{212}Now the condition \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'\leqq(\sum F_{\nu})\varrho\) cuts out from \(\mathfrak{W}'\) a particular convex region in which all the coordinates \(r_{\nu}'\) have upper bounds. In this bounded region the expression \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'\) will have a definite minimum, which by \Go{en-eq-246-19}{(19)} will in any case be \(>0\) and which we will call \(3l^{2}\). Let \(r_{1}=p_{1}'\), \(\ldots\) \(r_{n}=p_{n}'\), \(w=1\) be a point of \(\mathfrak{W}'\) at which this minimum is attained. This minimum is also the minimum of \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'\) in the whole region \(\mathfrak{W}'\), so in \(\mathfrak{W}'\) we always have \(F_{1}r_{1}'+\cdots+F_{n}r_{n}'\geqq 3l^{2}\), and hence in the region \(\mathfrak{W}\), which is a cone with its apex at the origin, we always have \(F_{1}r_{1}+\cdots+F_{n}r_{n}\geqq 3l^{2}w\). The plane
\[\EqKey{en-eq-247-20}F_{1}r_{1}+\cdots+F_{n}r_{n}=3l^{2}w\tag{20}\]
is now a supporting plane to \(\mathfrak{W}\) through the point \(r_{1}=p_{1}'\), \(\ldots\) \(r_{n}=p_{n}'\), \(w=1\). This point is therefore certainly a point of \(\mathfrak{V}\), and so the volume of \(\mathfrak{P}(p_{\nu}')\) is 1. Let \(a\), \(b\), \(c\) be the coordinates of the center of gravity of \(\mathfrak{P}(p_{\nu}')\), and set, in general,
\[q_{\nu}'=p_{\nu}'-a\alpha_{\nu}-b\beta_{\nu}-c\gamma_{\nu}.\]
Since \(J(p_{\nu}')=1\), all the quantities \(q_{\nu}'>0\); \(\mathfrak{P}(q_{\nu}')\) now comes from \(\mathfrak{P}(p_{\nu}')\) by translation and has the origin \(\mathfrak{o}\) as its center of gravity. By the three linear equations assumed for the quantities \(F_{\nu}\), the point \(r_{1}=q_{1}'\), \(\ldots\) \(r_{n}=q_{n}'\), \(w=1\) also lies in the plane \Go{en-eq-247-20}{(20)}. Since only one supporting plane to \(\mathfrak{W}\) passes through this point, it is clear that for the polyhedron \(\mathfrak{P}(q_{\nu}')\) the area of the \(\nu\)th face is \(=\frac{F_{\nu}}{l^{2}}\). The polyhedron \(\mathfrak{P}(lq_{\nu}')\) then has \(F_{\nu}\) as the area of its \(\nu\)th face and \(\mathfrak{o}\) as its center of gravity, so it is exactly the kind of polyhedron the theorem requires.

10. Once again let the \(n\) directions \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) be such that the region \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z\leqq 1\) does not extend to infinity, and let \(F_{\nu}\) (\(\nu=1,\ldots n\)) be any \(n\) quantities \(\geqq 0\) such that \(\sum F_{\nu}\alpha_{\nu}=0\), \(\sum F_{\nu}\beta_{\nu}=0\), \(\sum F_{\nu}\gamma_{\nu}=0\). These quantities are not to be all zero, so that \(F_{1}+\cdots+F_{n}=O>0\); but now they need not all be \(>0\).

We consider the directions \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) for which an \(F_{\nu}>0\) is given. In the \Sp{first} case, where there are already three independent directions among these, \Go{en-7-tII}{Theorem II} gives, among the regions \(\mathfrak{P}(r_{\nu})\) for the given \(n\) directions, one and only one polyhedron \(\mathfrak{P}(p_{\nu})\) with \(F_{\nu}\) as the area of its \(\nu\)th face for \(\nu=1,\ldots n\) and with an \NFolio{MK22}{213}arbitrary center of gravity; we then take \(\mathrm{J}(F_{\nu})\) to mean the volume of this polyhedron. In the \Sp{second} case, on the other hand, let all those directions \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) for which an \(F_{\nu}>0\) is given belong to a single plane \(\mathrm{E}\). If we then approach the given system \(F_{\nu}\) in any way by systems \(F_{\nu}^{(0)}\) that fall under the first case and construct for each the corresponding polyhedron \(\mathfrak{P}(p_{\nu}^{(0)})\) as before, the orthogonal projection of the surface of these polyhedra \(\mathfrak{P}(p_{\nu}^{(0)})\) onto the plane \(\mathrm{E}\) will eventually tend to zero. With it, the smallest of their \Sp{widths} \(d\) (see 2) in the directions of this plane will always tend to zero, and hence, by formula \Go{en-eq-206-4}{(4)}, \(\frac{1}{2}Od>J\), so will \(\mathrm{J}(F_{\nu}^{(0)})\). In this second case we accordingly set \(\mathrm{J}(F_{\nu})=0\). Finally, if all the quantities \(F_{\nu}=0\), we likewise set \(\mathrm{J}(F_{\nu})=0\).

In this way the value \(\mathrm{J}(F_{\nu})\) is now uniquely determined for every system \(F_{\nu}\) in the region defined by
\[\EqKey{en-eq-250-21}F_{\nu}\geqq 0,\quad\sum F_{\nu}\alpha_{\nu}=0,\quad\sum F_{\nu}\beta_{\nu}=0,\quad\sum F_{\nu}\gamma_{\nu}=0,\tag{21}\]
and, as we readily see from \Go{en-7-tII}{Theorem II} and the remarks just made, this value is a continuous function of the \(F_{\nu}\) throughout this region.

We now set \((\mathrm{J}(F_{\nu}))^{\frac{2}{3}}=\Psi(F_{\nu})\). Then, if \(G_{\nu}\) and \(H_{\nu}\) (\(\nu=1,\ldots n\)) are any two systems in the region \Go{en-eq-250-21}{(21)} and, in addition, \(\Psi(H_{\nu})>0\), we always have for every value \(t>0\) and \(<1\) the inequality
\[\Psi((1-t)G_{\nu}+tH_{\nu})\geqq(1-t)\Psi(G_{\nu})+t\Psi(H_{\nu}),\]
and the sign \(=\) holds here only if \(G_{1}:\ldots:G_{n}=H_{1}:\ldots:H_{n}\).

It is immediately clear that in the case last specified this inequality holds, and with the sign \(=\). Now suppose that \(G_{1}:\ldots:G_{n}=H_{1}:\ldots:H_{n}\) does not hold. By \Go{en-eq-241-18}{(18)}, for every system of quantities \(r_{\nu}\geqq 0\) we always have
\[\EqKey{en-eq-252-22}G_{1}r_{1}+\cdots+G_{n}r_{n}\geqq 3\Psi(G_{\nu})\psi(r_{\nu}),\tag{22}\]
\[\EqKey{en-eq-252-23}H_{1}r_{1}+\cdots+H_{n}r_{n}\geqq 3\Psi(H_{\nu})\psi(r_{\nu}).\tag{23}\]
Since \(\Psi(H_{\nu})>0\) and \(t>0\), there is a definite polyhedron \(\mathfrak{P}(p_{\nu})\) with \((1-t)G_{\nu}+tH_{\nu}\) as the area of its \(\nu\)th face and the origin as its center of gravity. For this polyhedron we then have
\[((1-t)G_{1}+tH_{1})p_{1}+\cdots+((1-t)G_{n}+tH_{n})p_{n}=3\Psi((1-t)G_{\nu}+tH_{\nu})\psi(p_{\nu}).\]
The \(p_{\nu}\) are all \(>0\), and so only one supporting plane to \(\mathfrak{W}\) passes through the point \(r_{1}=p_{1}\), \(\ldots\) \(r_{n}=p_{n}\), \(w=\psi(p_{\nu})\). \NFolio{MK22}{214}Now inequalities \Go{en-eq-252-22}{(22)}, \Go{en-eq-252-23}{(23)} also hold for \(r_{1}=p_{1}\), \(\ldots\) \(r_{n}=p_{n}\); for the reason just given, and because
\[(1-t)G_{1}+tH_{1}:\ldots:(1-t)G_{n}+tH_{n}=H_{1}:\ldots:H_{n}\]
does not hold, the sign \(>\) certainly holds in the second of these inequalities. Thus from them we have
\[((1-t)G_{1}+tH_{1})p_{1}+\cdots+((1-t)G_{n}+tH_{n})p_{n}>3((1-t)\Psi(G_{\nu})+t\Psi(H_{\nu}))\psi(p_{\nu});\]
comparing this relation with the preceding one gives at once the inequality we wished to prove.

Now let \(O\) be any positive quantity. Among all polyhedra \(\mathfrak{P}(r_{\nu})\) with total surface area \(=O\), there is, as we have already shown in 7, a polyhedron, completely determined up to translations, that really does have \(n\) faces and is circumscribed about a sphere. Let \(\Phi_{\nu}\) be the area of its \(\nu\)th face. If \(F_{\nu}\) (\(\nu=1,\ldots n\)) is any system of quantities \(\geqq 0\) in the region \Go{en-eq-250-21}{(21)}, different from the system of the \(\Phi_{\nu}\) (\(\nu=1,\ldots n\)) and likewise with sum \(F_{1}+\cdots+F_{n}=\mathrm{O}\), then by \Go{en-7-tI}{Theorem I} we always have \(\Psi(F_{\nu})<\Psi(\Phi_{\nu})\). Now take \(t\), \(u\) as rectilinear coordinates in a plane, and consider the points \(0\leqq t\leqq 1\), \(u=\Psi((1-t)F_{\nu}+t\Phi_{\nu})\). By the inequalities just established, these points form an arc in the plane, convex toward increasing \(u\), and by the observation just made, \(u\) has its greatest value at \(t=1\). By the nature of such an arc, if \(u\) is greatest where \(t\) is greatest, then along the entire arc \(u\) must steadily decrease as \(t\) decreases. Accordingly, \(\mathrm{J}((1-t)F_{\nu}+t\Phi_{\nu})\) is a steadily increasing function of \(t\) on the interval \(0\leqq t\leqq 1\). We have thus found a very remarkable \Sp{new process} for \Sp{passing from any of the polyhedra \(\mathfrak{P}(r_{\nu})\) that is not circumscribed about a sphere with \(n\) contacts to a polyhedron \(\mathfrak{P}(r_{\nu})\) of this special kind, in such a way that the surface area does not change and the volume steadily increases.}

\Head{\SecKey{7-s5}\HeadMark{7-h254}{§ 5. Convex Bodies with a Center}§ 5. Convex Bodies with a Center.}
11. Let \(n\) now be an even number \(=2m\), and let the \(2m\) directions \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) (\(\nu=1,\ldots 2m\)) consist of \(m\) pairs of opposite directions. As soon as there are three independent directions among these \(2m\) directions, as we now assume, \NFolio{MK22}{215}it is already clear that the region \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z-1\leqq 0\) (\(\nu=1,\ldots n\)) lies entirely within finite bounds; for then the six planes \(\alpha_{\nu}x+\beta_{\nu}y+\gamma_{\nu}z=1\) belonging to these three directions and the three opposite to them bound a parallelepiped that contains the entire region.

Let
\[\EqKey{en-eq-256-24}\alpha_{m+\mu}=-\alpha_{\mu},\ \beta_{m+\mu}=-\beta_{\mu},\ \gamma_{m+\mu}=-\gamma_{\mu}\quad(\mu=1,\ldots m).\tag{24}\]
Among the regions \(\mathfrak{P}(r_{\nu})\) for the \(2m\) given directions, we will now consider only those for which \(r_{m+\mu}=r_{\mu}\) for \(\mu=1,\ldots m\). We denote such a region by \(\mathfrak{P}\{r_{\mu}\}\); it is always a region with the origin as its \Sp{center}, and we always have \(F_{m+\mu}=F_{\mu}\) (\(\mu=1,\ldots m\)), where \(F_{\nu}\) means the area of the \(\nu\)th face of the region. If we denote the volume of \(\mathfrak{P}\{r_{\mu}\}\) by \(J\{r_{\mu}\}\), then \Go{en-eq-223-14}{(14)} gives at once
\[\sqrt[3]{J\{(1-t)q_{\mu}+tr_{\mu}\}}\geqq(1-t)\sqrt[3]{J\{q_{\mu}\}}+t\sqrt[3]{J\{r_{\mu}\}},\]
and the remarks on when the equality sign holds in \Go{en-eq-223-14}{(14)} carry over to this inequality with the corresponding changes. If we set \(\sqrt[3]{J\{r_{\mu}\}}=\psi\{r_{\mu}\}\), then the region defined by
\[r_{1}\geqq 0,\ldots r_{m}\geqq 0,\quad 0\leqq w\leqq\psi\{r_{\mu}\}\]
in the manifold of the \(m+1\) variables \(r_{1}\), \(\ldots\) \(r_{m}\), \(w\) is a \Sp{convex body}, and through every point where \(r_{1}>0\), \(\ldots\) \(r_{m}>0\), \(w=\psi\{r_{\mu}\}\) there is always only one supporting plane to this body.

If we now consider that, for any \(2m\) quantities \(F_{\nu}\geqq 0\) (\(\nu=1,\ldots 2m\)) with \(F_{m+\mu}=F_{\mu}\) (\(\mu=1,\ldots m\)), the equations \(\sum F_{\nu}\alpha_{\nu}=0\), \(\sum F_{\nu}\beta_{\nu}=0\), \(\sum F_{\nu}\gamma_{\nu}=0\) always hold by \Go{en-eq-256-24}{(24)}, then reasoning just as in 9 leads us to the following theorem:

\SecKey{7-tIII}\Sp{Theorem III. Let \((\alpha_{\mu},\beta_{\mu},\gamma_{\mu})\) for \(\mu=1,\ldots m\) be any \(m\) distinct directions, no two of them opposite and three of them independent. Let \(F_{\mu}\) for \(\mu=1,\ldots m\) be any \(m\) positive quantities, and let \(\mathfrak{o}\) be a given point. Then there is always one and only one convex polyhedron with \(\mathfrak{o}\) as its center and with \(2m\) faces parallel in pairs, the outward normal directions of the faces in each pair being} \NFolio{MK22}{216}\Sp{\((\alpha_{\mu},\beta_{\mu},\gamma_{\mu})\) and \((-\alpha_{\mu},-\beta_{\mu},-\gamma_{\mu})\) and the area of each face being \(F_{\mu}\).}

From this and \Go{en-7-tII}{Theorem II} we immediately draw a further conclusion:

\SecKey{7-tIV}\Sp{Theorem IV. A convex polyhedron with an even number of faces, parallel in pairs and equal in area within each pair, is always a polyhedron with a center.}

For let \(n=2m\) be the number of faces of the polyhedron, \((\alpha_{\nu},\beta_{\nu},\gamma_{\nu})\) for \(\nu=1,\ldots n\) the direction of the outward normal and \(F_{\nu}\) the area of its \(\nu\)th face, and suppose \(\alpha_{m+\mu}=-\alpha_{\mu}\), \(\beta_{m+\mu}=-\beta_{\mu}\), \(\gamma_{m+\mu}=-\gamma_{\mu}\), \(F_{m+\mu}=F_{\mu}\) (\(\mu=1,\ldots m\)). Finally, let \(\mathfrak{o}\) be the center of gravity of the polyhedron. By \Go{en-7-tII}{Theorem II} there can be only \Sp{one} convex polyhedron, hence only the one before us, for which all the data just mentioned are as specified. On the other hand, by \Go{en-7-tIII}{Theorem III} there is, for these very data, a convex polyhedron with \(\mathfrak{o}\) as its center, so the polyhedron before us must be a polyhedron with a center.

12. We can go on to state the following theorem:

\SecKey{7-tV}\Sp{Theorem V. If any finite number of} (not necessarily convex) \Sp{polyhedra, each with a center and meeting one another only at boundary points, fill a convex polyhedron by their union, then this composite convex polyhedron always has a center as well.}

For consider any face \(\mathfrak{F}\) of the convex polyhedron \(\mathfrak{P}\) put together in this way. Let \((\alpha,\beta,\gamma)\) be the direction of the outward normal to \(\mathfrak{F}\). Among the individual polyhedra whose union is \(\mathfrak{P}\), there must then be some that also have one or more faces with \((\alpha,\beta,\gamma)\) as the direction of their outward normal. In each individual polyhedron that concerns us here, since it has a center, the faces with outward normal in the direction \((\alpha,\beta,\gamma)\) are matched symmetrically about this center by the same number of faces with outward normal in the direction \((-\alpha,-\beta,-\gamma)\); and any two faces corresponding in this way always have the same area. If we take the total area of all the faces of the individual polyhedra whose outward normal is in the direction \NFolio{MK22}{217}\((\alpha,\beta,\gamma)\) and subtract from it the total area of all their faces whose outward normal is in the direction \((-\alpha,-\beta,-\gamma)\), then the difference must therefore be \(=0\). Now insofar as these various faces lie in the interior of \(\mathfrak{P}\), the totality of the faces in the first orientation is covered exactly by the totality of the faces in the other. Thus the part of the difference that comes from faces lying in the interior of \(\mathfrak{P}\) (apart perhaps from points of their boundaries) vanishes on its own. Further, the faces in the first orientation that lie on the boundary of \(\mathfrak{P}\) are precisely the ones that make up the face \(\mathfrak{F}\) of \(\mathfrak{P}\). It is now clear that faces in the other orientation must remain, which together make up a boundary face of \(\mathfrak{P}\) with outward normal in the direction \((-\alpha,-\beta,-\gamma)\) and with area exactly equal to that of \(\mathfrak{F}\). Accordingly, the faces of the convex polyhedron \(\mathfrak{P}\) are parallel in pairs and equal in area. By \Go{en-7-tIV}{Theorem IV}, \(\mathfrak{P}\) is therefore a polyhedron with a center.

\Head{\SecKey{7-s6}\HeadMark{7-h265}{§ 6. Convex Residue Regions}§ 6. Convex Residue Regions.}
The totality of points \(x\), \(y\), \(z\) for which \(x\), \(y\), and \(z\) are all rational integers will be called the \Sp{number lattice}; an individual point of it will be called a \Sp{lattice point}. By a \Sp{convex residue region} we mean a convex body \(\mathfrak{K}\) such that \(\mathfrak{K}=\mathfrak{K}_{0,0,0}\) and the totality of the bodies \(\mathfrak{K}_{a,b,c}\) that come from \(\mathfrak{K}_{0,0,0}\) by translations from the origin 0, 0, 0 to the various other lattice points \(a\), \(b\), \(c\) covers the whole of space \Sp{without gaps}, and in such a way that any two of these bodies meet \Sp{at most at boundary points}.

\SecKey{7-tVI}\Sp{Theorem VI. Every convex residue region is a convex polyhedron with a center and is bounded by no more than \(2(2^{3}-1)\) faces; moreover, each face is a convex polygon with a center.}

\Sp{Proof.} Let \(\mathfrak{K}=\mathfrak{K}_{0,0,0}\) be a convex residue region. We see at once that \(\mathfrak{K}\) cannot contain a bounded convex body of volume \(>1\) and must therefore itself be bounded; thus \(\mathfrak{K}\) will also meet only finitely many of the other bodies \(\mathfrak{K}_{a,b,c}\) at \NFolio{MK22}{218}boundary points. Since the body \(\mathfrak{K}\) can be separated from each of these bodies \(\mathfrak{K}_{a,b,c}\) that it meets by a common supporting plane, so that their common points lie in this plane and all the other points of one body lie on one side and those of the other on the other, it is clear, first of all, that \(\mathfrak{K}\) is in any case a convex polyhedron bounded by finitely many planes.

Let \(\mathfrak{L}\) be the body symmetric to \(\mathfrak{K}\) about the origin. Then \(\mathfrak{L}\) is also a convex residue region, so that all the bodies \(\mathfrak{L}_{a,b,c}\), formed from \(\mathfrak{L}\) by translations to the individual lattice points \(a\), \(b\), \(c\), fill the whole of space, with any two of them always entirely disjoint in their interiors. Among all these polyhedra \(\mathfrak{L}_{a,b,c}\), there will now be finitely many that enter the interior of \(\mathfrak{K}\), and the body \(\mathfrak{K}\) is then made up exactly of the individual polyhedra that \(\mathfrak{K}\) has in common with these individual bodies \(\mathfrak{L}_{a,b,c}\). Now each region \(\mathfrak{L}_{a,b,c}\) is symmetric to \(\mathfrak{K}\) about the point \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\); a polyhedron common to \(\mathfrak{K}\) and \(\mathfrak{L}_{a,b,c}\) will therefore be a polyhedron with \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\) as its center. Thus \(\mathfrak{K}\) is seen to be split into finitely many polyhedra with centers, so by \Go{en-7-tV}{Theorem V}, \(\mathfrak{K}\) is itself a polyhedron with a center.

Since translating a convex residue region obviously always gives another such region, let us now assume for simplicity that \(\mathfrak{K}\) has the origin as its center. Consider any face \(\mathfrak{S}\) of \(\mathfrak{K}=\mathfrak{K}_{0,0,0}\). Among all the other polyhedra \(\mathfrak{K}_{a,b,c}\) there are then one or more that meet this face in a piece of positive area (not merely at points of an edge). If \(\mathfrak{K}_{a,b,c}\) is such a polyhedron, the piece of \(\mathfrak{S}\) common to \(\mathfrak{K}\) and \(\mathfrak{K}_{a,b,c}\) is a polygon with \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\) as its center, since \(\mathfrak{K}_{a,b,c}\) is symmetric to \(\mathfrak{K}\) about the point \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\). The convex polygon \(\mathfrak{S}\) is thus seen to be split into polygons with centers, and it is also easy to see that these can meet one another only at their boundaries. Now a \NFolio{MK22}{219}theorem exactly corresponding to \Go{en-7-tV}{Theorem V} holds in two dimensions, so the face \(\mathfrak{S}\) is necessarily itself a polygon with a center.

As we have also seen, the face \(\mathfrak{S}\) contains, apart from its boundary, at least one point \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\) where \(a\), \(b\), \(c\) are integers. The numbers \(a\), \(b\), \(c\) can never all be even, since the lattice points lie in the interiors of the polyhedra under consideration.

On the other hand, no point \(\frac{a}{2}\), \(\frac{b}{2}\), \(\frac{c}{2}\) where \(a\), \(b\), \(c\) are integers but not all zero can lie in the interior of \(\mathfrak{K}\); otherwise \(\mathfrak{K}\) and the body \(\mathfrak{K}_{a,b,c}\) would have an interior point in common. Now let \(\overline{\mathfrak{S}}\) be a face of \(\mathfrak{K}\) distinct from \(\mathfrak{S}\) and also from the face parallel to \(\mathfrak{S}\), and let \(\frac{\overline{a}}{2}\), \(\frac{\overline{b}}{2}\), \(\frac{\overline{c}}{2}\) be a point in this face but not on its boundary, with integers \(\overline{a}\), \(\overline{b}\), \(\overline{c}\). Then it cannot be that \(\overline{a}\equiv a\), \(\overline{b}\equiv b\), \(\overline{c}\equiv c\ \ModB{\mon{2}}\), since otherwise \(\frac{\overline{a}+a}{4}\), \(\frac{\overline{b}+b}{4}\), \(\frac{\overline{c}+c}{4}\) would be a point of the kind just discussed in the interior of \(\mathfrak{K}\). Since there are altogether \(2^{3}-1\) systems \(a\), \(b\), \(c\) \(\mkern-8mu\ModB{\mon{2}}\) that are incongruent modulo 2 and different from 0, 0, 0 \(\mkern-8mu\ModB{\mon{2}}\), the boundary of \(\mathfrak{K}\) consists of at most \(2(2^{3}-1)\) faces.

\Go{en-7-tI}{Theorems I}--VI have been stated here only for convex polyhedra in a space of 3 dimensions; they and the proofs given here carry over directly to manifolds with arbitrarily many variables.

\Right{Zurich, July 22, 1897.}
\selectlanguage{english}\frenchspacing
\UnitStart{8}{No. 8}{8. Criterion for algebraic numbers (1899)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1899), pp.~64--88. English, with additions: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, chapter~IX, pp.~334--370.}
\PaperTitle{\NFolio{MK13}{64}A Criterion for Algebraic Numbers.}
\Center{By}
\Center{\textbf{Hermann Minkowski} in Zurich.}
\Center{Presented at the meeting of February 11, 1899, by D. \Sp{Hilbert}.}
In 1770 \Sp{Lagrange}\Fn{Abh. der Akad. zu Berlin, vol. XXIV, 1770; Werke, vol. II, p. 603 and following.} showed that the expansion of a real irrational quantity into an ordinary continued fraction is periodic if and only if the quantity is a root of a quadratic equation with rational coefficients. This theorem obviously provides a complete means of distinguishing real algebraic numbers of degree two from all other quantities. Ever since that discovery of \Sp{Lagrange}'s, there has been good reason to suspect that there is a more general theorem giving a complete criterion for real (or complex) algebraic numbers of arbitrary degree \(n\) and reducing, for \(n=2\) and real numbers, precisely to the theorem of \Sp{Lagrange}. Such a generalization is set out for the first time\Fn{For earlier attempts in this direction see P. \Sp{Bachmann}, Vorles. über die Natur der Irrationalzahlen, 1892, Lecture II and Lecture X.} in what follows.

\Head{\SecKey{8-s1}\HeadMark{8-h279}{§ 1. Arithmetic Lemmas}§ 1. Arithmetic Lemmas.}
1. I begin by deriving a few lemmas on which the later proofs will rest.

Let \(\xi_1\), \(\ldots\) \(\xi_\nu\) be a list of homogeneous linear forms in the \(n\) real variables \(x_1\), \(\ldots\) \(x_n\), with arbitrary real or complex coefficients. We require only that the system of equations \NFolio{MK13}{65}\(\xi_1=0\), \(\ldots\) \(\xi_\nu=0\) can be satisfied by just the \Sp{one real} system of values \(x_1=0\), \(\ldots\) \(x_n=0\).

We will denote the largest of the absolute values of \(x_1\), \(\ldots\) \(x_n\) by \(\max|x_k|\). If we assign arbitrary real values to \(x_1\), \(\ldots\) \(x_n\), we will denote the largest of the absolute values of \(\xi_1\), \(\ldots\) \(\xi_\nu\) by \(\max|\xi_\varkappa(x_1,\ldots x_n)|\) and also by \(f(x_1,\ldots x_n)\).

We then have
\[\EqKey{en-eq-283-1}f(-x_1,\ldots-x_n)=f(x_1,\ldots x_n),\tag*{1)}\]
\[\EqKey{en-eq-283-2}f(tx_1,\ldots tx_n)=tf(x_1,\ldots x_n),\text{ if }t>0\text{ }.\tag*{2)}\]
The function \(f(x_1,\ldots x_n)\) is a continuous function of the arguments \(x_1\), \(\ldots\) \(x_n\) and therefore has, in the \Sp{closed} region defined by \(\max|x_k|=1\) (that is, on the \Sp{boundary} of the cube defined by \(-1\leqq x_1\leqq 1\), \(\ldots\) \(-1\leqq x_n\leqq 1\)), a definite minimum \(g\), certainly \(>0\) by the requirement placed above on \(\xi_1\), \(\ldots\) \(\xi_\nu\), and a definite maximum \(G\). Then by \Go{en-eq-283-2}{2)} we always have
\[\EqKey{en-eq-283-3}g\max|x_k|\leqq f(x_1,\ldots x_n)\leqq G\max|x_k|.\tag*{3)}\]

Finally, if \(a_1\), \(\ldots\) \(a_n\) and \(b_1\), \(\ldots\) \(b_n\) are two real systems, we always have
\[\EqKey{en-eq-284-4}f(a_1+b_1,\ldots a_n+b_n)\leqq f(a_1,\ldots a_n)+f(b_1,\ldots b_n).\tag*{4)}\]
Indeed, for each individual linear form \(\xi_\iota\) we have
\[\begin{gathered} |\xi_\iota(a_1+b_1,\ldots a_n+b_n)|\leqq|\xi_\iota(a_1,\ldots a_n)|+|\xi_\iota(b_1,\ldots b_n)| \\ \leqq\max|\xi_\varkappa(a_1,\ldots a_n)|+\max|\xi_\varkappa(b_1,\ldots b_n)| \end{gathered},\]
and hence also \(\max|\xi_\varkappa(a_1+b_1,\penalty300 \ldots a_n+b_n)|\leqq\max|\xi_\varkappa(a_1,\penalty300 \ldots a_n)|+\max|\xi_\varkappa(b_1,\penalty300 \ldots b_n)|\).

If \(f(a_1,\ldots a_n)\leqq 1\) and \(f(b_1,\ldots b_n)\leqq 1\), and if \(0<t<1\), then by rules \Go{en-eq-284-4}{4)} and \Go{en-eq-283-2}{2)} we have
\[\EqKey{en-eq-285-5}f((1-t)a_1+tb_1,\ldots(1-t)a_n+tb_n)\leqq(1-t)f(a_1,\ldots a_n)+tf(b_1,\ldots b_n)\leqq 1.\tag*{5)}\]

By properties \Go{en-eq-285-5}{5)} and \Go{en-eq-283-1}{1)}, the region \(K\) defined by \(f(x_1,\ldots x_n)\leqq 1\) in the manifold of the \(x_1\), \(\ldots\) \(x_n\) is a \Sp{nowhere concave body} with the system \(x_1=0\), \(\ldots\) \(x_n=0\) (the origin) as its \Sp{center}. By \Go{en-eq-283-3}{3)}, the region \(K\) lies entirely within the cube \(\max|x_k|\leqq\frac{1}{g}\) and contains the cube \(\max|x_k|\leqq\frac{1}{G}\). The \(n\)-fold integral \NFolio{MK13}{66}\(\int dx_1\ldots dx_n\), taken over the region \(K\) (the volume of \(K\)), has a definite positive finite value \(J\).\Fn{We can also let the number \(\nu\) above grow without bound, provided we add the condition that the absolute values of the coefficients in all the forms \(\xi_\iota\) stay below a fixed bound, and in this way we arrive at the concept of an arbitrary nowhere concave body with the origin as its center. All the theorems derived in \Go{en-8-s1}{§ 1} hold unchanged for any such body.}

2. The totality of all systems \(x_1\), \(\ldots\) \(x_n\) for which \(x_1\), \(x_2\), \(\ldots\) and \(x_n\) are all integers will be called the \Sp{number lattice}, and the individual systems in it will be called \Sp{lattice points}.

A list of systems \(x_1=p_1^{(h)}\), \(\ldots\) \(x_n=p_n^{(h)}\) (\(h=1,\ldots m\) and \(m\leqq n\)) will be called \Sp{independent} if not all the determinants of order \(m\) in the matrix \(\|p_k^{(h)}\|\) formed from them are zero.

Let \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) for \(h=1\), \(\ldots\) \(n\) be any \(n\) independent lattice points, so that the substitution \(P\) given by
\[\EqKey{en-eq-289-6}x_k=p_k^{(1)}z_1+\cdots+p_k^{(n)}z_n\quad (k=1,\ldots n)\tag*{6)}\]
is integral and has a nonzero determinant. Then, as is well known, there is an integral substitution \(A\) with determinant \(=\pm 1\):
\[\EqKey{en-eq-289-7}x_k=a_k^{(1)}y_1+\cdots+a_k^{(n)}y_n\quad (k=1,\ldots n),\tag*{7)}\]
such that the formulas for \(P^{-1}A\) take the form
\[\EqKey{en-eq-289-8}z_1=\gamma_1^{(1)}y_1+\cdots+\gamma_1^{(n)}y_n,\ldots z_n=\gamma_n^{(n)}y_n\quad (\gamma_h^{(k)}=0,h>k),\tag*{8)}\]
and the following inequalities also hold:
\[\EqKey{en-eq-289-9}0<\gamma_h^{(h)}\leqq 1,\quad 0\leqq\gamma_h^{(k)}<\gamma_h^{(h)}(h<k).\tag*{9)}\]

Indeed, among all the lattice points whose coordinates have the form \(x_k=\gamma_1p_k^{(1)}\) with \(0<\gamma_1\leqq 1\) (\(k=1,\ldots n\)), there will be one for which \(\gamma_1\) is smallest; for this point let \(\gamma_1=\gamma_1^{(1)}\), \(x_k=a_k^{(1)}\). Then among all the lattice points with coordinates of the form \(x_k=\gamma_1p_k^{(1)}+\gamma_2p_k^{(2)}\) (\(k=1,\ldots n\)) and with \(0\leqq\gamma_1<\gamma_1^{(1)}\), \(0<\gamma_2\leqq 1\), we can find one for which \(\gamma_2\) is as small as possible; for this point let \(\gamma_2=\gamma_2^{(2)}\), \(\gamma_1=\gamma_1^{(2)}\), \(x_k=a_k^{(2)}\), and so on. Finally, among the lattice points with coordinates of the form \(x_k=\gamma_1p_k^{(1)}+\cdots+\gamma_np_k^{(n)}\) and with \(0\leqq\gamma_1<\gamma_1^{(1)}\), \(\ldots\) \(0\leqq\gamma_{n-1}<\gamma_{n-1}^{(n-1)}\), \(0<\gamma_n\leqq 1\), we can find one for which \(\gamma_n\) is as small as possible; for this point let \(\gamma_n=\gamma_n^{(n)}\), \(\ldots\) \(\gamma_1=\gamma_1^{(n)}\), \(x_k=a_k^{(n)}\).

Now, if \(x_k\) (\(k=1,\ldots n\)) is an arbitrary lattice point, we can determine \(y_n\), \(y_{n-1}\), \(\ldots\) \(y_1\) successively as integers \NFolio{MK13}{67}so that in the transformation
\[\begin{gathered} x_k-(y_na_k^{(n)}+y_{n-1}a_k^{(n-1)}+\cdots+y_1a_k^{(1)})=\gamma_np_k^{(n)}+\gamma_{n-1}p_k^{(n-1)}+\cdots+\gamma_1p_k^{(1)} \\ (k=1,\ldots n) \end{gathered}\]
we have \(0\leqq\gamma_n<\gamma_n^{(n)}\), \(0\leqq\gamma_{n-1}<\gamma_{n-1}^{(n-1)}\), \(\ldots\) \(0\leqq\gamma_1<\gamma_1^{(1)}\). Since the left-hand sides are in any case coordinates of a lattice point, the way \(\gamma_n^{(n)}\), \(\ldots\) \(\gamma_1^{(1)}\) were chosen means that we must have \(\gamma_n=0\), \(\gamma_{n-1}=0\), \(\ldots\) \(\gamma_1=0\) here. Thus we have relations of the form \Go{en-eq-289-7}{7)}, from which the formulas \Go{en-eq-289-8}{8)} then follow by the expressions for the \(a_k^{(h)}\). Thus by \Go{en-eq-289-7}{7)}, to each system of integers \(x_1\), \(\ldots\) \(x_n\) there correspond definite integral values \(y_1\), \(\ldots\) \(y_n\). Hence in the solution of \Go{en-eq-289-7}{7)},
\[y_h=b_h^{(1)}x_1+\cdots+b_h^{(n)}x_n\quad (h=1,\ldots n),\tag*{10)}\]
all the coefficients \(b_h^{(j)}\) must be integers, as we see by substituting the \(n\) systems \(x_j=1\), \(x_k=0\) (\(k\gtrless j\)) for \(j=1\), \(\ldots\) \(n\). Their determinant \(|b_h^{(j)}|\) is therefore an integer as well, and since it is the reciprocal of the determinant \(|a_k^{(h)}|\), which is also an integer, it follows that this last determinant must satisfy \(|a_k^{(h)}|=\pm 1\).

3. Let us look again at the function \(f=f(x_1,\ldots x_n)\) defined in 1. By \Go{en-eq-283-3}{3)}, there are only finitely many lattice points at which \(f\) does not exceed a given quantity. On the other hand, by \Go{en-eq-283-3}{3)}, \(f\leqq G\) certainly holds for the \(n\) \Sp{independent} systems \(x_j=1\), \(x_k=0\) (\(k\gtrless j\)) for \(j=1\), \(\ldots\) \(n\). Now, among all lattice points \Sp{distinct from the origin} for which \(f\leqq G\), choose a first lattice point \(p_1^{(1)}\), \(\ldots\) \(p_n^{(1)}\) so as to make \(f(p_1^{(1)},\ldots p_n^{(1)})=F_1\) as small as possible, then a second lattice point \(p_1^{(2)}\), \(\ldots\) \(p_n^{(2)}\), \Sp{independent of the first}, so as to make \(f(p_1^{(2)},\ldots p_n^{(2)})=F_2\) as small as possible, and so on up to an \(n\)th lattice point \(p_1^{(n)}\), \(\ldots\) \(p_n^{(n)}\), so that in the end the \Sp{determinant} satisfies \(|p_k^{(h)}|\gtrless 0\) and for this last point \(f(p_1^{(n)},\ldots p_n^{(n)})=F_n\) is as small as possible. For each of the lattice points to be chosen we have at any rate the choice between two opposite systems (\(p_1\), \(\ldots\) \(p_n\) and \(-p_1\), \(\ldots\) \(-p_n\)), and in some circumstances among several such pairs. Despite the freedom allowed in these choices, however, the system of the \(n\) values \(F_1\), \(F_2\), \(\ldots\) \(F_n\) is entirely determined from the outset.

Indeed, we certainly have
\[\EqKey{en-eq-293-11}F_1\leqq F_2\leqq\ldots\leqq F_n.\tag*{11)}\]
Now in place of the \(n\) lattice points \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) (\(h=1,\ldots n\)), \NFolio{MK13}{68}on which the discussion in 2 was based, imagine the \(n\) lattice points selected here; we can then carry over all the notation introduced there. The substitution \(A\) gives an exact correspondence between the lattice points \(x_1\), \(\ldots\) \(x_n\) and the integral systems \(y_1\), \(\ldots\) \(y_n\). By the definition of the values \(F_j\), at a lattice point where \(z_j\), \(z_{j+1}\), \(\ldots\) \(z_n\) are not all zero, or equivalently where \(y_j\), \(y_{j+1}\), \(\ldots\) \(y_n\) are not all zero, we always have \(f(x_1,\ldots x_n)\geqq F_j\). Now take any \(n\) independent lattice points \(x_1^{(h)}\), \(\ldots\) \(x_n^{(h)}\) for \(h=1\), \(\ldots\) \(n\), so that the determinant satisfies \(|x_k^{(h)}|\neq 0\), and let the systems \(y_1^{(h)}\), \(\ldots\) \(y_n^{(h)}\) correspond to them under substitution \Go{en-eq-289-7}{7)}. Then the determinant also satisfies \(|y_k^{(h)}|\neq 0\). Thus, if \(j\) is one of the values \(1\), \(\ldots\) \(n\), it cannot be that all \(n-j+1\) quantities \(y_j\), \(y_{j+1}\), \(\ldots\) \(y_n\) are zero at \(j\) or more of the points, so for at least \(n-j+1\) of the points the values satisfy \(f(x_1,\ldots x_n)\geqq F_j\). If we therefore arrange the \(n\) values \(f(x_1^{(h)},\ldots x_n^{(h)})\) in order of size in the list \(F_1^{*}\), \(\ldots\) \(F_n^{*}\), we always have \(F_j^{*}\geqq F_j\) (\(j=1,\ldots n\)), [so also \(\prod\limits_{h}^{1,n}f(x_1^{(h)},\ldots x_n^{(h)})\geqq F_1\ldots F_n\), with equality only if the \(n\) values \(f(x_1^{(h)},\ldots x_n^{(h)})\) agree, apart from their order, with \(F_1\), \(\ldots\) \(F_n\)]. Thus the values \(F_1\), \(\ldots\) \(F_n\) are completely determined as the smallest possible system of \(n\) values of the function \(f(x_1,\ldots x_n)\) for \(n\) independent lattice points.

Now in the fifth chapter of my book ``Geometrie der Zahlen'' (Part I, Leipzig, 1896) I showed that the inequality
\[F_1\ldots F_nJ\leqq 2^{n}\]
always holds, where \(J\) is the volume of the region \(f(x_1,\ldots x_n)\leqq 1\). The proof of this inequality requires a good deal of detailed argument. For the conclusions I have in mind here, however, all that matters is that we can give some upper bound for \(F_1\ldots F_nJ\) that depends only on \(n\) and not on the function \(f(x_1,\ldots x_n)\) itself. By considerably simpler reasoning than in the place cited, we can show the following.

\SecKey{8-tI}\emph{Lemma I.} \Sp{For the nowhere concave region \(f(x_1,\ldots x_n)\leqq 1\), the following inequality holds:}
\[\EqKey{en-eq-295-12}F_1\ldots F_nJ\leqq n!2^{n}.\tag*{12)}\]

4. To set up the proof of this inequality, we first find substitution \Go{en-eq-289-7}{7)} for the \(n\) lattice points \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) \NFolio{MK13}{69}for \(h=1\), \(\ldots\) \(n\) that we have chosen, and so introduce certain new variables \(y_1\), \(\ldots\) \(y_n\). Let \(K\) be the body \(f(x_1,\ldots x_n)\leqq 1\). For \(j=1\), \(\ldots\) \(n\) we will write \(K_j^{+}\) and \(K_j^{-}\) for the parts of \(K\) where \(y_j\geqq 0\) and \(y_j\leqq 0\), respectively, and where, in addition, (if \(j<n\)), \(y_{j+1}=0\), \(\ldots\) \(y_n=0\). Let \(K_j\) be the union of \(K_j^{+}\) and \(K_j^{-}\); the region \(K_n\) is nothing other than \(K\) itself.

Let \(y_1=\delta_1^{(1)}\), \(y_2=0\), \(\ldots\) \(y_n=0\) be the point (the system \(y_1\), \(\ldots\) \(y_n\)) of \(K_1^{+}\) for which \(y_1\) is largest; then let \(y_1=\delta_1^{(2)}\), \(y_2=\delta_2^{(2)}\), \(y_3=0\), \(\ldots\) \(y_n=0\) be a point of \(K_2^{+}\) for which \(y_2\) is as large as possible, and so on, until finally \(y_1=\delta_1^{(n)}\), \(y_2=\delta_2^{(n)}\), \(\ldots\) \(y_n=\delta_n^{(n)}\) is a point of \(K_n^{+}\) for which \(y_n\) is as large as possible. Here \(\delta_1^{(1)}\), \(\delta_2^{(2)}\), \(\ldots\) \(\delta_n^{(n)}\) are of course positive. We may also call these systems simply the points \(\mathfrak{d}_1\), \(\mathfrak{d}_2\), \(\ldots\) \(\mathfrak{d}_n\), and the opposite systems the points \(-\mathfrak{d}_1\), \(-\mathfrak{d}_2\), \(\ldots\) \(-\mathfrak{d}_n\).

We now introduce the substitution
\[\EqKey{en-eq-298-13}y_1=\delta_1^{(1)}v_1+\cdots+\delta_1^{(n)}v_n,\ldots y_n=\delta_n^{(n)}v_n\quad (\delta_h^{(k)}=0,h>k),\tag*{13)}\]
and set its determinant \(\delta_1^{(1)}\delta_2^{(2)}\ldots\delta_n^{(n)}=\Delta\). At the point \(\mathfrak{d}_j\) we then have \(v_j=1\), \(v_k=0\) (\(k\gtrless j\)); as a body with the origin as its center, \(K\) contains with each point \(\mathfrak{d}_j\) also the point \(-\mathfrak{d}_j\), that is, \(v_j=-1\), \(v_k=0\) (\(k\gtrless j\)). With these \(2n\) systems \(\pm\mathfrak{d}_1\), \(\ldots\) \(\pm\mathfrak{d}_n\), \(K\), as a nowhere concave body, at once contains (by \Go{en-eq-285-5}{5)}) the whole region defined by
\[\EqKey{en-eq-298-14}|v_1|+|v_2|+\cdots+|v_n|\leqq 1\tag*{14)}\]
(for \(n=3\) this region is an octahedron).

We can now give a second simple region (a parallelepiped) that in turn contains the whole body \(K\). Let \(j\) have one of the values \(1\), \(\ldots\) \(n-1\). We seek to construct an expression \(\varphi=v_j+\varepsilon^{(j+1)}v_{j+1}+\cdots+\varepsilon^{(n)}v_n\) with suitable constants \(\varepsilon^{(j+1)}\), \(\ldots\) \(\varepsilon^{(n)}\), such that \(\varphi\leqq 1\) throughout \(K\).

To begin with, in \(K_j\) we have \(v_j\leqq 1\). Now form \(\varphi=v_j+\varepsilon v_{j+1}\) with an arbitrary constant \(\varepsilon\). In \(K_j\) we have \(v_{j+1}=0\), \(v_j\leqq 1\), and hence \(\varphi\leqq 1\). As soon as \(\varepsilon\leqq-1\), we have \(\varphi\geqq 1\) at the point \(-\mathfrak{d}_{j+1}\), where \(v_{j+1}=-1\), \(v_j=0\); then \(\varphi\leqq 1\) must hold \Sp{throughout} \(K_{j+1}^{+}\). For if \(\varphi>1\) at any point of \(K_{j+1}^{+}\), the segment from that point to \(-\mathfrak{d}_{j+1}\) would meet the region \(K_j\) at a point where \(\varphi>1\) as well. On the other hand, as soon as \(\varepsilon>1\), we certainly have \(\varphi>1\) in \(K_{j+1}^{+}\) at the point \(\mathfrak{d}_{j+1}\). Thus the \Sp{maximum} of the expression \NFolio{MK13}{70}\(\varphi=v_j+\varepsilon v_{j+1}\) on the region \(K_{j+1}^{+}\) for a given \(\varepsilon\) is certainly \(>1\) when \(\varepsilon>1\), and certainly \(\leqq 1\) when \(\varepsilon\leqq-1\). But this maximum is obviously a function of \(\varepsilon\) that varies continuously with \(\varepsilon\), so there will be a definite \Sp{largest} value \(\varepsilon=\varepsilon_j^{(j+1)}\), in the interval \(-1\leqq\varepsilon\leqq 1\), for which this maximum is still \(\leqq 1\), that is, for which \(\varphi\leqq 1\) still holds throughout \(K_{j+1}^{+}\). Then for every value \(\varepsilon\) that is \(>\varepsilon_j^{(j+1)}\), there must be a point in \(K_{j+1}^{+}\) where \(\varphi>1\), and therefore, since \(\varphi\leqq 1\) must hold everywhere in \(K_j\), we must have \(\varphi\leqq 1\) everywhere in \(K_{j+1}^{-}\). This last assertion must still hold at the limiting value \(\varepsilon=\varepsilon_j^{(j+1)}\), so for this value \(\varphi\leqq 1\) always holds throughout \(K_{j+1}\).

If \(j+1<n\) as well, we turn to the new expression \(\varphi=v_j+\varepsilon_j^{(j+1)}v_{j+1}+\varepsilon v_{j+2}\) with an arbitrary constant \(\varepsilon\). In \(K_{j+1}\) we have \(v_{j+2}=0\) and so always \(\varphi\leqq 1\). For an \(\varepsilon\leqq-1\), at the point \(-\mathfrak{d}_{j+2}\) in \(K_{j+2}^{-}\) we have \(\varphi\geqq 1\), so in \(K_{j+2}^{+}\) we must have \(\varphi\leqq 1\) everywhere. In contrast, for an \(\varepsilon>1\), in \(K_{j+2}^{+}\) we have in particular \(\varphi>1\) at the point \(\mathfrak{d}_{j+2}\). There will now be a definite \Sp{largest} value \(\varepsilon=\varepsilon_j^{(j+2)}\), in the interval \(-1\leqq\varepsilon\leqq 1\), for which in \(K_{j+2}^{+}\) we still have \(\varphi\leqq 1\) everywhere. Then for every value \(\varepsilon>\varepsilon_j^{(j+2)}\) we must have \(\varphi>1\) somewhere in \(K_{j+2}^{+}\), and thus \(\varphi\leqq 1\) everywhere in \(K_{j+2}^{-}\); this last assertion must still hold, finally, at the limiting value \(\varepsilon=\varepsilon_j^{(j+2)}\). Thus \(\varphi=v_j+\varepsilon_j^{(j+1)}v_{j+1}+\varepsilon_j^{(j+2)}v_{j+2}\) is \(\leqq 1\) throughout \(K_{j+2}\).

It is now clear how to proceed if \(j+2<n\) still, and that we will finally arrive at an expression
\[\varphi_j=v_j+\varepsilon_j^{(j+1)}v_{j+1}+\cdots+\varepsilon_j^{(n)}v_n\]
with definite coefficients \(\varepsilon_j^{(j+1)}\), \(\ldots\) \(\varepsilon_j^{(n)}\) such that in \(K_n\), that is, in \(K\), we have \(\varphi_j\leqq 1\) everywhere. Because \(K\) is a body with the origin as its center, \(-\varphi_j\) takes the same set of values in \(K\) as \(\varphi_j\), so in \(K\) we also have \(-\varphi_j\leqq 1\), that is, \(\varphi_j\geqq-1\).

Finally, for \(\varphi_n=v_n\) we also always have \(\pm\varphi_n\leqq 1\) in \(K\).

In this way we can construct \(n\) forms:
\[\varphi_1=v_1+\varepsilon_1^{(2)}v_2+\cdots+\varepsilon_1^{(n)}v_n,\quad \varphi_2=v_2+\cdots+\varepsilon_2^{(n)}v_n,\ldots\varphi_n=v_n,\tag*{15)}\]
so that \(K\) is contained entirely in the region
\[-1\leqq\varphi_1\leqq 1,\quad -1\leqq\varphi_2\leqq 1,\ldots-1\leqq\varphi_n\leqq 1.\tag*{16)}\]

Now, taken over this region, the integral is \(\int dx_1\ldots dx_n=\int dy_1\ldots dy_n=\Delta\cdot \int dv_1\ldots dv_n=\Delta\cdot \int d\varphi_1\ldots d\varphi_n=2^{n}\Delta\), where \(\Delta\) \NFolio{MK13}{71}is the determinant of equations \Go{en-eq-298-13}{13)}, and so, since \(K\) is contained in this region, it follows that
\[\EqKey{en-eq-305-17}J\leqq 2^{n}\Delta.\tag*{17)}\]

On the other hand, the volume of region \Go{en-eq-298-14}{14)} is \(\int dx_1\ldots dx_n=\Delta\cdot \int dv_1\ldots dv_n=\frac{2^{n}}{n!}\Delta\), and since region \Go{en-eq-298-14}{14)} is contained wholly in \(K\), we have
\[\frac{2^{n}}{n!}\Delta\leqq J.\tag*{18)}\]

5. Since region \Go{en-eq-298-14}{14)} is contained in \(K\), on the boundary of \(K\), that is, when \(f(x_1,\ldots x_n)=1\), we have \(|v_1|+\cdots+|v_n|\geqq 1=f(x_1,\ldots x_n)\). By \Go{en-eq-283-2}{2)} and the corresponding rule for the expression \(|v_1|+\cdots+|v_n|\), we then have in general, for any system \(x_1\), \(\ldots\) \(x_n\), the inequality
\[\EqKey{en-eq-307-19}|v_1|+\cdots+|v_n|\geqq f(x_1,\ldots x_n).\tag*{19)}\]

For an arbitrary system \(x_1\), \(\ldots\) \(x_n\), using substitutions \Go{en-eq-289-7}{7)} and \Go{en-eq-298-13}{13)}, we form the expression
\[\left|\frac{v_1}{F_1}\right|+\cdots+\left|\frac{v_n}{F_n}\right|=\psi(x_1,\ldots x_n).\tag*{20)}\]
If \(x_1\), \(\ldots\) \(x_n\) is a lattice point distinct from the origin and, among its numbers \(y_1\), \(\ldots\) \(y_n\), say \(y_j\) is the last nonzero one, then by the definition of the values \(F_1\), \(\ldots\) \(F_n\) we have \(f(x_1,\ldots x_n)\geqq F_j\) at this point. Since, if \(j<n\), the quantities \(v_{j+1}\), \(\ldots\) \(v_n\) are zero at this point, 19) gives \(|v_1|+\cdots+|v_j|\geqq F_j\), and by \Go{en-eq-293-11}{11)} we further have
\[\psi(x_1,\ldots x_n)=\left|\frac{v_1}{F_1}\right|+\cdots+\left|\frac{v_j}{F_j}\right|\geqq\frac{|v_1|+\cdots+|v_j|}{F_j}\geqq 1.\]
It follows that \(\psi(x_1,\ldots x_n)<1\) cannot hold for any lattice point other than the origin. So the nowhere concave region defined by
\[\EqKey{en-eq-308-21}\psi(x_1,\ldots x_n)\leqq 1\tag*{21)}\]
(an octahedron for \(n=3\)) contains no lattice point other than the origin in its \Sp{interior} (that is, excluding the boundary). The integral \(\int dx_1\ldots dx_n\) over this region is \(=F_1\ldots F_n\cdot\frac{2^{n}\Delta}{n!}\).

\NFolio{MK13}{72}If \(x_1=2r_1\), \(\ldots\) \(x_n=2r_n\) and \(x_1=2s_1\), \(\ldots\) \(x_n=2s_n\) are any two distinct systems of \(n\) \Sp{even} integers each, then the two corresponding regions
\[\psi(x_1-2r_1,\ldots x_n-2r_n)\leqq 1,\quad \psi(x_1-2s_1,\ldots x_n-2s_n)\leqq 1\]
can never have an interior point in common. For, by analogy with \Go{en-eq-284-4}{4)} and \Go{en-eq-283-1}{1)}, we have
\[\begin{gathered} 2\psi(s_1-r_1,\ldots s_n-r_n)\leqq\psi(x_1-2r_1,\ldots x_n-2r_n)+\psi(2s_1-x_1,\ldots 2s_n-x_n) \\ \psi(2s_1-x_1,\ldots 2s_n-x_n)=\psi(x_1-2s_1,\ldots x_n-2s_n) \end{gathered},\]
so in such a case it would follow that \(2\psi(s_1-r_1,\ldots s_n-r_n)<2\), and thus the lattice point \(s_1-r_1\), \(\ldots\) \(s_n-r_n\), distinct from the origin, would lie in the interior of region \Go{en-eq-308-21}{21)}.

In region \Go{en-eq-308-21}{21)} we always have \(|v_j|\leqq F_j\leqq G\). Then, if \(\delta\) is the largest of the absolute values of the \(\delta_h^{(j)}\) in \Go{en-eq-298-13}{13)}, we have \(|y_h|\leqq n\delta G\), and if \(a\) is the largest of the absolute values of the \(a_k^{(h)}\) in \Go{en-eq-289-7}{7)}, we further have \(|x_k|\leqq n^{2}a\delta G\); call this bound \(d\). In \(\psi(x_1-2r_1,\ldots x_n-2r_n)\leqq 1\), if \(r\) is the largest of the absolute values of \(r_1\), \(\ldots\) \(r_n\), we then have \(|x_k-2r_k|\leqq d\), \(|x_k|\leqq 2r+d\).

Now let \(\Omega\) be any positive integer, and consider all the lattice points with even coordinates \(2r_1\), \(\ldots\) \(2r_n\) for which each of the quantities \(r_k\) has one of the values \(0\), \(\pm 1\), \(\ldots\) \(\pm\Omega\). No two of the corresponding regions \(\psi(x_1-2r_1,\ldots x_n-2r_n)\leqq 1\) have an interior point in common. They are all contained in the cube
\[-(2\Omega+d)\leqq x_k\leqq(2\Omega+d)\quad (k=1,\ldots n).\]
There are \((2\Omega+1)^{n}\) of these regions, and each has the same volume as region \Go{en-eq-308-21}{21)}. It follows that
\[(2\Omega+1)^{n}\cdot F_1\ldots F_n\frac{2^{n}}{n!}\Delta\leqq(4\Omega+2d)^{n}.\tag*{22)}\]

If we let the integer \(\Omega\) grow without bound in this inequality, we have
\[\EqKey{en-eq-312-23}F_1\ldots F_n\frac{2^{n}}{n!}\Delta\leqq 2^{n},\tag*{23)}\]
that is, the volume of region \Go{en-eq-308-21}{21)} must be \(\leqq 2^{n}\). By \Go{en-eq-305-17}{17)} this does indeed give \Go{en-8-tI}{Lemma I}, as we wished to prove.

6. The following is also of interest:

\SecKey{8-tII}\emph{Lemma II.} \Sp{The determinant \(|p_k^{(h)}|\) for \(n\) independent lattice points \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) (\(h=1,\ldots n\)) that give \(f(p_1^{(h)},\ldots p_n^{(h)})=F_h\) is always \(\leqq n!\) in absolute value.}

\NFolio{MK13}{73}In fact, the region defined by
\[\EqKey{en-eq-315-24}|z_1|+\cdots+|z_n|\leqq 1\tag*{24)}\]
likewise has no lattice point in its interior except the origin. For if \(x_1\), \(\ldots\) \(x_n\) is a point distinct from the origin in the \Sp{interior} of this region, and of its quantities \(z_1\), \(\ldots\) \(z_n\) the last nonzero one is \(z_j\), then \Go{en-eq-289-6}{6)}, together with \Go{en-eq-284-4}{4)}, \Go{en-eq-283-1}{1)}, and \Go{en-eq-283-2}{2)}, gives
\[\begin{gathered} f(x_1,\ldots x_n)\leqq|z_1|f(p_1^{(1)},\ldots p_n^{(1)})+\cdots+|z_j|f(p_1^{(j)},\ldots p_n^{(j)}) \\ \leqq(|z_1|+\cdots+|z_j|)F_j<F_j. \end{gathered}\]
Now the last nonzero one of its quantities \(y_1\), \(\ldots\) \(y_n\) is likewise \(y_j\), so the point cannot be a lattice point. The same reasoning as before for the analogous region \Go{en-eq-308-21}{21)} now shows that the volume of \Go{en-eq-315-24}{24)} is also certainly \(\leqq 2^{n}\). This volume is \(\frac{2^{n}}{n!}\) times the absolute value of the determinant \(|p_k^{(h)}|\); hence this absolute value is \(\leqq n!\).

The same result follows directly in another way. By \Go{en-eq-289-6}{6)}, \Go{en-eq-289-7}{7)}, and \Go{en-eq-289-8}{8)}, the absolute value of the determinant \(|p_k^{(h)}|\) is the reciprocal of the product \(\gamma_1^{(1)}\ldots\gamma_n^{(n)}\). For the lattice point \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) we have \(z_h=1\), \(z_k=0\) (\(k\gtrless h\)), so \(y_h=\frac{1}{\gamma_h^{(h)}}\), \(y_k=0\) (\(k>h\)). Since this point belongs to the region \(f\left(\frac{x_1}{F_h},\cdots\frac{x_n}{F_h}\right)\leqq 1\), by the definition of the quantities \(\delta_h^{(h)}\) in 4 we must have \(\frac{y_h}{F_h}\leqq\delta_h^{(h)}\) for it. Thus \(\frac{1}{\gamma_h^{(h)}}\leqq F_h\delta_h^{(h)}\), hence \(\frac{1}{\gamma_1^{(1)}\ldots\gamma_n^{(n)}}\leqq F_1\ldots F_n\Delta\), from which \Go{en-8-tII}{Lemma II} follows by \Go{en-eq-312-23}{23)}.

By \Go{en-eq-289-6}{6)}, \Go{en-eq-289-7}{7)}, and \Go{en-eq-289-8}{8)}, the coefficients \(\gamma_h^{(k)}\) in \Go{en-eq-289-8}{8)} are rational numbers with the determinant \(|p_k^{(h)}|\) as denominator, so they have a common denominator \(\leqq n!\). By inequalities \Go{en-eq-289-9}{9)}, therefore, only a limited number of expressions are possible from the outset for these coefficients, and hence for the whole substitution \(P^{-1}A\), and this number depends only on \(n\).

7. Finally, we add the following observation. For the system \(x_k=a_k^{(h)}\) (\(k=1,\ldots n\)) in \Go{en-eq-289-7}{7)} we have \(x_k=\gamma_1^{(h)}p_k^{(1)}+\cdots+\gamma_h^{(h)}p_k^{(h)}\). Now since the quantities \(\gamma_1^{(h)}\), \(\ldots\) \(\gamma_h^{(h)}\) are all \(\geqq 0\) and \(\leqq 1\), it follows by \Go{en-eq-284-4}{4)} and \Go{en-eq-283-2}{2)} that
\[f(a_1^{(h)},\ldots a_n^{(h)})\leqq f(p_1^{(1)},\ldots p_n^{(1)})+\cdots+f(p_1^{(h)},\ldots p_n^{(h)})\leqq hF_h.\]
\NFolio{MK13}{74}Taking \Go{en-eq-295-12}{12)} into account, we see that for the \(n\) integral systems \(a_1^{(h)}\), \(\ldots\) \(a_n^{(h)}\) (\(h=1,\ldots n\)), \Sp{whose determinant satisfies \(|a_k^{(h)}|=\pm 1\)}, the inequality
\[f(a_1^{(1)},\ldots a_n^{(1)})\ldots f(a_1^{(n)},\ldots a_n^{(n)})\leqq(n!)^{2}2^{n}\frac{1}{J}\tag*{25)}\]
holds.

\Head{\SecKey{8-s2}\HeadMark{8-h319}{§ 2. A Criterion for Algebraic Numbers of Degree n}§ 2. A Criterion for Algebraic Numbers of Degree \(n\).}
8. A real or complex quantity \(a\) is called an \Sp{algebraic number}, specifically of \Sp{degree} \(n\), if it satisfies an algebraic equation of degree \(n\)
\[x_1+x_2a+\cdots+x_na^{n-1}+x_{n+1}a^{n}=0\quad (x_{n+1}\neq 0)\]
with rational integer coefficients \(x_1\), \(x_2\), \(\ldots\) \(x_n\), \(x_{n+1}\), the last of which is \(\neq 0\), and does not already satisfy an equation of the same kind of lower degree. This is the \Sp{definition} of algebraic numbers of degree \(n\). In what follows I will develop a \Sp{theorem} \Sp{by which we can decide whether or not a given real or complex quantity \(a\) is an algebraic number of degree \(n\) simply by considering the values of the expression}
\[\EqKey{en-eq-320-26}\xi=x_1+x_2a+\cdots+x_na^{n-1}\tag*{26)}\]
\Sp{for rational integers \(x_1\), \(x_2\), \(\ldots\) \(x_n\).}

Let \(r\) be any positive integer, and let us allow \(x_1\), \(\ldots\) \(x_n\) in \Go{en-eq-320-26}{26)} to run through all systems of integers in which each number is \(\leqq r\) in absolute value and so belongs to the sequence \(0\), \(\pm 1\), \(\pm 2\), \(\ldots\) \(\pm r\), except for the single system \(x_1=0\), \(\ldots\) \(x_n=0\). Among these systems there are certainly sets of \(n\) \Sp{independent} systems (that is, with nonvanishing determinant \(|x_k^{(h)}|\)); for example, the \(n\) systems \(x_h^{(h)}=1\), \(x_k^{(h)}=0\) (\(k\gtrless h\)) for \(h=1\), \(\ldots\) \(n\) are independent. From all these systems we choose a first one, \(x_1=p_1^{(1)}\), \(\ldots\) \(x_n=p_n^{(1)}\), so that the absolute value of \(\xi\) is as small as possible. Since we can in any case choose between pairs of opposite systems, let us further assume that the last nonzero number among the \(p_k^{(1)}\) is greater than zero. For this system let \(\xi=\alpha_1\). Next we choose from those systems a second one, \(x_1=p_1^{(2)}\), \(\ldots\) \(x_n=p_n^{(2)}\), independent of \(p_1^{(1)}\), \(\ldots\) \(p_n^{(1)}\), for which the absolute value of \(\xi\) is now as small as possible, and let the last nonzero number among the \(p_k^{(2)}\) \NFolio{MK13}{75}again be \(>0\). For this second system let \(\xi=\alpha_2\). We continue until we have found an \(n\)th system \(x_1=p_1^{(n)}\), \(\ldots\) \(x_n=p_n^{(n)}\) independent of the preceding ones, for which the absolute value of \(\xi\) is again as small as possible, and let the last nonzero number among the \(p_k^{(n)}\) also be \(>0\). For this \(n\)th system let \(\xi=\alpha_n\). Then the substitution \(P\):
\[\EqKey{en-eq-321-27}x_k=p_k^{(1)}z_1+p_k^{(2)}z_2+\cdots+p_k^{(n)}z_n\quad (k=1,2,\ldots n)\tag*{27)}\]
has a nonzero determinant, and under \(P\) the form \(\xi\) becomes
\[\EqKey{en-eq-321-28}\xi P=\chi=\alpha_1z_1+\alpha_2z_2+\cdots+\alpha_nz_n.\tag*{28)}\]
In any case we have
\[\EqKey{en-eq-321-29}|\alpha_1|\leqq|\alpha_2|\leqq\ldots\leqq|\alpha_n|.\tag*{29)}\]
In special circumstances, depending on the quantity \(a\), the stated conditions may not yet determine the systems \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) uniquely, so that \(P\) can still be chosen in more than one way for the given \(r\). But by reasoning as in 3. we see that the system of \(n\) absolute values \(|\alpha_1|\), \(|\alpha_2|\), \(\ldots\) \(|\alpha_n|\) is in any case uniquely determined by the number \(r\). We call \(P\) \Sp{a substitution belonging to the number \(r\)}.

Let us now form a substitution \(P_1\) belonging to the number \(r_1=1\). It may also belong to \(r=2\), \(3\), \(\ldots\). If it does not belong to every number \(r\), let the greatest value \(r\) to which it belongs be \(r=r_2-1\) (where \(r_2\geqq 2\)). Next let \(P_2\) be a substitution belonging to \(r_2\), and let it belong to the numbers \(r\) that are \(\geqq r_2\) and \(<r_3\). Then let \(P_3\) be a substitution belonging to \(r_3\), and so on. We make one further stipulation: if, for one of these substitutions \(P_\iota\), some of the coefficients \(\alpha_1\), \(\ldots\) \(\alpha_n\) (say \(\alpha_1\), \(\ldots\) \(\alpha_j\)) turn out to be \(=0\) in the corresponding form \(\xi P_\iota=\chi\), the corresponding columns \(p_1^{(h)}\), \(\ldots\) \(p_n^{(h)}\) (\(h=1,\ldots j\)) are to be kept unchanged for all subsequent substitutions \(P_\varkappa\) (\(\varkappa>\iota\)). The resulting sequence of substitutions \(P_1\), \(P_2\), \(P_3\), \(\ldots\), whether it terminates or is infinite, is to be called the \Sp{chain of substitutions} belonging to \(a\).

In general, let \(\chi_\iota=\alpha_1^{(\iota)}z_1+\cdots+\alpha_n^{(\iota)}z_n\) be the form into which \(P_\iota\) carries \(\xi\). For two successive substitutions \(P_\iota\), \(P_{\iota+1}\) of the chain we have
\[\EqKey{en-eq-323-30}|\alpha_1^{(\iota+1)}|\leqq|\alpha_1^{(\iota)}|,\ldots|\alpha_n^{(\iota+1)}|\leqq|\alpha_n^{(\iota)}|\quad (\iota=1,2,\ldots),\tag*{30)}\]
\NFolio{MK13}{76}where the \(n\) equality signs certainly cannot all hold at once; otherwise \(P_\iota\) would also belong to the number \(r_{\iota+1}\), whereas it belongs only to values \(r\geqq r_\iota\) and \(\leqq r_{\iota+1}-1\). In every \(P_\iota\) all the coefficients are \(\leqq r_\iota\) in absolute value, and at least one is \(>r_\iota-1\), hence exactly \(=r_\iota\). From these facts we see that the sequence of numbers \(r_1\), \(r_2\), \(r_3\), \(\ldots\) is entirely determined by the quantity \(a\).

9. Without going further into the problem of finding the successive links of the chain in the simplest way, I will prove only the following theorem, which is of the greatest use in dealing with that problem.

\Sp{For every substitution of the chain the determinant is \(\leqq n!\) in absolute value.}

Let \(P\) in \Go{en-eq-321-27}{27)} be a substitution of the chain belonging to a number \(r\), and let \(\chi\) in \Go{en-eq-321-28}{28)} be the form into which \(P\) carries \(\xi\). Then the region defined by
\[\EqKey{en-eq-326-31}|z_1|+\cdots+|z_n|\leqq 1\tag*{31)}\]
cannot contain any lattice point in its interior (that is, where the sign \(<\) holds) except the origin. For if \(z_1\), \(\ldots\) \(z_n\) is any system in the interior of this region \Go{en-eq-326-31}{31)} other than \(0\), \(\ldots\) \(0\), and \(z_j\) is the last nonzero one of these quantities, we have for this system
\[\xi=\alpha_1z_1+\cdots+\alpha_jz_j,\ x_k=p_k^{(1)}z_1+\cdots+p_k^{(j)}z_j.\]

If, \Sp{first}, \(|\alpha_j|>0\), then \(|\xi|\leqq|\alpha_j|(|z_1|+\cdots+|z_j|)<|\alpha_j|\), \(|x_k|\leqq r(|z_1|+\cdots+|z_j|)<r\); in that case the system \(x_1\), \(\ldots\) \(x_n\) in question is not a lattice point, for at a lattice point where the absolute values satisfy \(|x_k|\leqq r\) and where \(z_j\neq 0\), we must have \(|\xi|\geqq|\alpha_j|\).

If, \Sp{second}, \(\alpha_j=0\), let \(P_\varkappa\) be the first substitution of the chain for which \(\alpha_1^{(\varkappa)}=\cdots=\alpha_j^{(\varkappa)}=0\), and if \(\varkappa>1\), let the first nonvanishing coefficient in the form \(\chi_{\varkappa-1}\) belonging to \(P_{\varkappa-1}\) be \(\alpha_{j'}^{(\varkappa-1)}\), with an index \(j'\leqq j\). Thus \(r_\varkappa\) is the least number for which the first \(j'\) columns of a substitution belonging to it all make \(\xi=0\). Now by a stipulation made in 8., the first \(j\) columns of \(P\) already belong to \(P_\varkappa\) and, if \(\varkappa>1\) and \(j'>1\), the first \(j'-1\) columns of \(P\) already belong to \(P_{\varkappa-1}\). For the system \(z_1\), \(\ldots\) \(z_n\) it now follows that \(\xi=0\), \(|x_k|\leqq r_\varkappa(|z_1|+\cdots+|z_j|)<r_\varkappa\). In the case \(\varkappa=1\) we have \(r_1=1\), so \(x_1\), \(\ldots\) \(x_n\) cannot be a lattice point here. But if \(\varkappa>1\) and \(x_1\), \(\ldots\) \(x_n\) were a lattice point here, then, since \(z_j\neq 0\), it would of course be distinct from the origin and, if \(j'>1\), also independent of the \NFolio{MK13}{77}lattice points in the first \(j'-1\) columns of \(P_{\varkappa-1}\); thus there would already have to be a number \(<r_\varkappa\) to which a substitution belonged in which at least \(j'\) columns all make \(\xi=0\).

From the fact that \Go{en-eq-326-31}{31)} contains no lattice point in its interior, it follows, as in the first proof of \Go{en-8-tII}{Lemma II} (see 6.), that the determinant \(|p_k^{(h)}|\) of \(P\) is \(\leqq n!\) in absolute value.

10. Let \(n>1\). We also set aside the case in which \(n=2\) and \(a\) is complex; in that case \(|\xi|=|x_1+ax_2|\) would lie below a given bound for only finitely many systems of integers \(x_1\), \(x_2\), so the chain of substitutions belonging to \(a\) would certainly terminate; on the other hand, a complex quantity \(a=b+ic\) is an algebraic number of degree two if and only if both \(b\) and \(c^{2}\) are rational.

The concepts developed in 8. now give the following complete

\Head{\HeadMark{8-h332}{Criterion for Algebraic Numbers of Degree n:}Criterion for Algebraic Numbers of Degree \(n\):}
Let \(a\) be an arbitrary real or complex quantity, with \(\sigma=1\) in the first case and \(\sigma=2\) in the second, and let \(n>\sigma\). Let
\[\xi=x_1+ax_2+\cdots+a^{n-1}x_n,\]
let \(P_1\), \(P_2\), \(P_3\), \(\ldots\) be the chain of substitutions in \(n\) variables belonging to \(a\), and let \(\chi_1\), \(\chi_2\), \(\chi_3\), \(\ldots\) be the forms into which \(P_1\), \(P_2\), \(P_3\), \(\ldots\) carry \(\xi\).

1° \Sp{If \(a\) is not an algebraic number of degree \(n\) or less, the chain never terminates and the equations \(\chi_1=0\), \(\chi_2=0\), \(\ldots\) are all distinct} (that is, no two of the forms \(\chi_1\), \(\chi_2\), \(\ldots\) differ only by a factor). All the coefficients in every form \(\chi_\varkappa\) are nonzero.

2° \Sp{If \(a\) is an algebraic number of degree \(n\), the chain never terminates, and among the equations \(\chi_1=0\), \(\chi_2=0\), \(\ldots\) only a} \textbf{finite} \Sp{number of distinct ones occur} (that is, all these infinitely many forms come from a finite number of them by multiplication by factors); \Sp{all the coefficients in every form \(\chi_\varkappa\) are nonzero.}

3° If \(a\) is an algebraic number of degree \(n-m\), where \(m>0\) and \(n-m>\sigma\), the chain never terminates, only finitely many distinct equations occur among \(\chi_1=0\), \(\chi_2=0\), \(\ldots\), and in the forms \(\chi_\varkappa\), from a certain one onward, the first \(m\) coefficients are always \(=0\), while the remaining \(n-m\) are always nonzero.

\NFolio{MK13}{78}4° If \(a\) is an algebraic number of degree \(\sigma\) (that is, real and rational, or complex and of degree two), the chain terminates after finitely many links.

11. We begin the proof of this theorem by establishing that if two of the equations \(\chi_1=0\), \(\chi_2=0\), \(\ldots\) are identical, the quantity \(a\) is necessarily an algebraic number of degree \(n\) or less.

Let \(\chi_\iota\) and \(\chi_\varkappa\) then be two of these forms that differ only by a factor \(\theta\), so that \(\chi_\varkappa=\theta\chi_\iota\). Let \(\iota<\varkappa\); by the remarks at \Go{en-eq-323-30}{30)}, the absolute value then satisfies \(|\theta|<1\). Let \(P_\iota\) and \(P_\varkappa\) be the substitutions of the chain that carry \(\xi\) into \(\chi_\iota\) and \(\chi_\varkappa\). Then \(P_\varkappa P_\iota^{-1}\) takes \(\xi\) into \(\theta\chi_\iota P_\iota^{-1}\), that is, into \(\theta\xi\). Let
\[|q_h^{(k)}|\quad (h,k=1,\ldots n),\tag*{32)}\]
with \(h\) taken as the row index and \(k\) as the column index, be the system of coefficients of the substitution \(P_\varkappa P_\iota^{-1}\). Comparing the coefficients in the forms \(\theta\xi\) and \(\xi P_\varkappa P_\iota^{-1}\) gives
\[\EqKey{en-eq-339-33}\theta a^{k-1}=q_1^{(k)}+aq_2^{(k)}+\cdots+a^{n-1}q_n^{(k)}\quad (k=1,\ldots n).\tag*{33)}\]
The coefficients \(q_h^{(k)}\) are all rational numbers. From these equations we get the determinant equation
\[\EqKey{en-eq-339-34}|\theta e_h^{(k)}-q_h^{(k)}|=0\quad \left(\begin{gathered} e_h^{(k)}=0,\ h\gtrless k;\ e_h^{(h)}=1 \\ h,k=1,\ldots n \end{gathered}\right),\tag*{34)}\]
which can be written symbolically as \(|\theta P_\iota P_\iota^{-1}-P_\varkappa P_\iota^{-1}|=0\).

If we take two successive equations \Go{en-eq-339-33}{33)}, for \(k=j\) and \(k=j+1\) (\(j=1,\ldots n-1\)), eliminating \(\theta\) between them gives
\[\EqKey{en-eq-340-35}q_1^{(j+1)}+a(q_2^{(j+1)}-q_1^{(j)})+\cdots+a^{n-1}(q_n^{(j+1)}-q_{n-1}^{(j)})-a^{n}q_n^{(j)}=0.\tag*{35)}\]
There are \(n-1\) such equations, for \(j=1\), \(\ldots\) \(n-1\).

\Sp{Either} at least one of them is such that not all the coefficients of the powers of \(a\) in it are zero; in that case the equation in question shows that the quantity \(a\) is an algebraic number of degree \(n\) or less.

\Sp{Or} the expressions in \(a\) on the left-hand sides of equations \Go{en-eq-340-35}{35)} for \(j=1\), \(\ldots\) \(n-1\) might all be identically zero; in that case we would have
\[q_1^{(j+1)}=0,\ q_2^{(j+1)}=q_1^{(j)},\ldots q_n^{(j+1)}=q_{n-1}^{(j)},\ 0=q_n^{(j)}\tag*{36)}\]
for \(j=1\), \(\ldots\) \(n-1\), and so, first of all, \NFolio{MK13}{79}\[q_1^{(2)}=0, q_1^{(3)}=0, \ldots q_1^{(n)}=0; \quad q_n^{(1)}=0, q_n^{(2)}=0, \ldots q_n^{(n-1)}=0,\]
and then, in general, if \(k>h\), \(q_h^{(k)}=q_{h-1}^{(k-1)}=\cdots=q_1^{(k-h+1)}=0\), and if \(k<h\), \(q_h^{(k)}=q_{h+1}^{(k+1)}=\cdots=q_n^{(n-h+k)}=0\), and finally \(q_1^{(1)}=q_2^{(2)}=\cdots=q_n^{(n)}\), a value we will set \(=q\). Equations \Go{en-eq-339-33}{33)} would now become \(\theta a^{k-1}=qa^{k-1}\) \((k=1,\ldots n)\); we would find \(\theta=q\) and would have in general \(q_h^{(k)}=qe_h^{(k)}\), so \(P_\varkappa P_\iota^{-1}=qP_\iota P_\iota^{-1}\) and hence \(P_\varkappa=\theta P_\iota\); each coefficient in \(P_\varkappa\) would be the corresponding coefficient from \(P_\iota\) multiplied by \(\theta\). Now at least one coefficient in \(P_\varkappa\) has absolute value \(=r_\varkappa\), and the absolute values of the coefficients in \(P_\iota\) are all \(\leqq r_\iota\); it would thus follow that \(r_\varkappa\leqq|\theta|r_\iota\), which would contradict \(r_\varkappa>r_\iota\) and \(|\theta|<1\). The second assumption, that none of equations \Go{en-eq-340-35}{35)} gives a condition on \(a\), is therefore untenable, so \(a\) is necessarily an algebraic number of degree \(n\) or less.

12. We now draw on the results of \Go{en-8-s1}{§ 1}. Let \(\varepsilon\) be an arbitrary positive quantity; for the linear forms \(\xi_1\), \(\xi_2\), \(\ldots\) that are the starting point of the considerations in \Go{en-8-s1}{§ 1} we take the \(n+1\) forms
\[x_1, \ldots x_n \text{ and } \frac{\xi}{\varepsilon}=\frac{1}{\varepsilon}(x_1+ax_2+\cdots+a^{n-1}x_n).\]
The body \(K\) is then the region defined by
\[-1\leqq x_1\leqq 1, \ldots -1\leqq x_n\leqq 1, \quad |\xi|\leqq\varepsilon. \tag*{37)}\]
In this region we obviously always have
\[|\xi|\leqq 1+|a|+\cdots+|a^{n-1}|;\]
let this quantity be called \(C^*\). We will therefore assume in any case that \(\varepsilon\leqq C^*\). By \Go{en-eq-295-12}{12)} we have the fundamental inequality
\[\EqKey{en-eq-343-12b}F_1\ldots F_nJ\leqq n!\,2^n, \tag*{12b)}\]
where \(J\) is the volume of \(K\) and the meaning of \(F_1\), \(\ldots\) \(F_n\) can be seen from 3.

Set \(\sigma=1\) if \(a\) is real and \(\sigma=2\) if \(a\) is complex, and in the latter case put \(\xi=\eta+i\zeta\), so that \(\eta\) and \(\zeta\) are forms with real coefficients. The condition \(|\xi|\leqq\varepsilon\) amounts to \(-\varepsilon\leqq\xi\leqq\varepsilon\) for \(\sigma=1\) and to \(\eta^2+\zeta^2\leqq\varepsilon^2\) for \(\sigma=2\). If we imagine adjoining to \(\xi\), or to \(\eta\), \(\zeta\), a further \(n-\sigma\) real linear forms \(v_1\), \(\ldots\) \(v_{n-\sigma}\) so as to have \(n\) forms with determinant 1, we see that as \(\varepsilon\) decreases to \NFolio{MK13}{80}zero, the ratio \(\frac{J}{2\varepsilon}\) for \(\sigma=1\) or \(\frac{J}{\pi\varepsilon^2}\) for \(\sigma=2\) converges to the value of the integral \(\int dv_1\ldots dv_{n-\sigma}\) over the region
\[|\xi|=0, \quad -1\leqq x_1\leqq 1, \ldots -1\leqq x_n\leqq 1,\]
and hence to a definite positive quantity. We can therefore specify a finite quantity \(M\) that depends on \(a\) but is \Sp{independent} \Sp{of} \(\varepsilon\), such that for all values \(\varepsilon\leqq C^*\) we always have
\[\left(\frac{n!\,2^n}{J}\right)^{\frac{1}{\sigma}}\varepsilon\leqq M. \tag*{38)}\]
Inequality \Go{en-eq-343-12b}{12b)} then becomes
\[\EqKey{en-eq-344-39}\varepsilon(F_1\ldots F_n)^{\frac{1}{\sigma}}\leqq M. \tag*{39)}\]
Since \(F_1\leqq\ldots\leqq F_n\), we get in particular
\[\EqKey{en-eq-344-40}\varepsilon F_1^{\frac{n}{\sigma}}\leqq M \tag*{40)}\]
and also
\[\EqKey{en-eq-344-41}\varepsilon^\sigma F_1^{n-1}F_n\leqq M^\sigma. \tag*{41)}\]
We will now draw some consequences from these inequalities \Go{en-eq-344-40}{40)} and \Go{en-eq-344-41}{41)}.

13. If in a form \(\chi\) of the chain the first coefficient turns out to be \(\alpha_1=0\), this equation shows that \(a\) is an algebraic number of degree \(n-1\) or less. Let us rule out this possibility for \(a\) for now. We then certainly have \(|\alpha_1|>0\) for every link of the chain. We show that in that case, as the chain progresses, the absolute value \(|\alpha_1|\) must eventually fall below any bound.

Let \(P\) in \Go{en-eq-321-27}{27)} be a substitution belonging to the number \(r\), and \(\chi\) in \Go{en-eq-321-28}{28)} the corresponding transform of \(\xi\). In 12. we take the parameter \(\varepsilon=\frac{|\alpha_1|}{r}\) (this quantity is \(\leqq C^*\), since \(|p_1^{(1)}|\), \(\ldots\) \(|p_n^{(1)}|\leqq r\)). Here we have a system of integers \(x_1\), \(\ldots\) \(x_n\) other than \(0\), \(\ldots\) \(0\), for which \(|x_k|\leqq r\) \((k=1,\ldots n)\) and \(\left|\frac{\xi}{\varepsilon}\right|=\frac{|\alpha_1|}{\left|\frac{\alpha_1}{r}\right|}=r\), but no such system for which we have \(|x_k|<r\) throughout and \(\left|\frac{\xi}{\varepsilon}\right|<r\). By the meaning of \(F_1\) (see 3.), we therefore have \(F_1=r\). \NFolio{MK13}{81}Inequality \Go{en-eq-344-40}{40)} now gives
\[|\alpha_1|\leqq Mr^{-\frac{n-\sigma}{\sigma}}. \tag*{42)}\]

This estimate for \(|\alpha_1|\) does indeed show that as \(r\) increases the value \(|\alpha_1|\) must eventually fall below any bound\Fn{If \(\alpha\), \(\beta\) are two real quantities with \(0<|\beta|\leqq|\alpha|\), there is an integer \(y\) such that \(|\alpha+y\beta|\leqq\frac{1}{2}|\beta|\). If \(\alpha\), \(\beta\), \(\gamma\) are three real or complex quantities with \(0<|\gamma|\leqq|\beta|\leqq|\alpha|\) and \(\frac{\gamma}{\beta}=\delta+i\varepsilon\) is not real, so that \(\varepsilon\neq 0\), we can find two real quantities \(v\), \(w\) such that \(\alpha+v\beta+w\gamma=\alpha+(v+\delta w)\beta+iw\varepsilon\beta=0\), and if \(z\) and \(y\) are then two integers such that \(|z-w|\leqq\frac{1}{2}\) and \(|y+\delta z-v-\delta w|\leqq\frac{1}{2}\), we will have \(|\alpha+y\beta+z\gamma|\leqq\frac{1}{\sqrt{2}}|\beta|\). With these tools we can see directly that in the forms \(\chi\) of the chain even \(|\alpha_n|\) eventually falls below any bound, except in the case where \(n=3\), \(a\) is complex, and the real part of \(a\) is rational, in which case only \(|\alpha_1|\) and \(|\alpha_2|\) fall below any bound while there is a positive lower bound for \(|\alpha_3|\), and also except in the cases where \(a\) is an algebraic number of degree \(\sigma\), in which cases the chain terminates with a final link.}. In the cases specified, in which \(\alpha_1\) can never become zero, the chain must therefore continue indefinitely; it can never terminate.

In particular, this shows that the chain never terminates if \(a\) is \Sp{not} an algebraic number of degree \(n\) or less. If we combine this with the result of 11 that under the same assumption no two of the forms \(\chi_\varkappa\) ever differ only by a factor, point 1° of our criterion is now fully established.

14. To prove point 2°, we now assume that \(a\) is given as an algebraic number of degree \(n\). In this case, besides inequality \Go{en-eq-344-39}{39)}, we can draw on the theorem that the \Sp{norm} of a nonzero algebraic \Sp{integer} is a nonzero \Sp{rational integer} and is therefore \(\geqq 1\) in absolute value.

Let
\[g_0a^n+g_1a^{n-1}+\cdots+g_n=0 \tag*{43)}\]
be the equation of degree \(n\) satisfied by \(a\), with rational integer coefficients having no common divisor and with \(g_0\) positive. If \(a\) is complex, so that \(\sigma=2\), let \(a^\circ\) be the complex conjugate of \(a\). Let the roots of that equation of degree \(n\) other than \(a\), or other than \(a\) and \(a^\circ\), respectively, be called \(a'\), \(a''\), \(\ldots\) \(a^{(n-\sigma)}\). Further, for a number \(\xi\) in the field of \(a\), let its conjugates in the fields of \((a^\circ)\), \(a'\), \(\ldots\) \(a^{(n-\sigma)}\) be denoted by \((\xi^\circ)\), \(\xi'\), \(\ldots\) \(\xi^{(n-\sigma)}\).

\NFolio{MK13}{82}The multiple \(g_0a\) is an algebraic \Sp{integer} of degree \(n\). Consequently, for a system of integers \(x_1\), \(\ldots\) \(x_n\) other than \(0\), \(\ldots\) \(0\), the value of \(g_0^{n-1}\xi\) is always a nonzero \Sp{integer} in the field of \(a\), so its norm in this field, \(Nm(g_0^{n-1}\xi)=g_0^{n(n-1)}\xi(\xi^\circ)\xi'\ldots\xi^{(n-\sigma)}\), is \(\geqq 1\) in absolute value; the factor \(\xi^\circ\) in parentheses is included for \(\sigma=2\), in which case \(|\xi^\circ|=|\xi|\). Let \(C\) be the greatest value among the \(n-\sigma\) expressions \(1+|a^{(j)}|+\cdots+|a^{(j)}|^{n-1}\) for \(j=1,\ldots n-\sigma\). If \(x_1\), \(\ldots\) \(x_n\) are \(\leqq r\) in absolute value, where \(r\) is a positive quantity, we have
\[\EqKey{en-eq-351-44}|\xi^{(j)}|\leqq Cr \quad (j=1,\ldots n-\sigma), \tag*{44)}\]
and we now get the inequality \(g_0^{n(n-1)}C^{n-\sigma}|\xi|^\sigma r^{n-\sigma}\geqq 1\), or
\[\EqKey{en-eq-351-45}|\xi|^\sigma r^{n-\sigma}\geqq b^\sigma, \tag*{45)}\]
where \(b\) is a certain constant that depends only on \(a\), not on the size of \(r\).

Let \(P\) again be the substitution of the chain belonging to an integer \(r\), and let \(\chi\) in \Go{en-eq-321-28}{28)} be the form \(\xi P\). Then, if we take the first column of \(P\) for \(x_1\), \(\ldots\) \(x_n\), 45) first gives
\[\EqKey{en-eq-352-46}|\alpha_1|\geqq br^{-\frac{n-\sigma}{\sigma}}. \tag*{46)}\]

Now let \(\varepsilon\) again be an arbitrary positive quantity \(\leqq C^*\), and consider inequality \Go{en-eq-344-41}{41)} for it. By the meaning of \(F_1\) in 12., there is a system of integers \(x_1\), \(\ldots\) \(x_n\) other than \(0\), \(\ldots\) \(0\), for which \(|x_k|\leqq F_1\) \((k=1,\ldots n)\) and \(\left|\frac{\xi}{\varepsilon}\right|\leqq F_1\), so that \(|\xi|\leqq\varepsilon F_1\). Inequality \Go{en-eq-351-45}{45)} therefore gives \((\varepsilon F_1)^\sigma F_1^{n-\sigma}\geqq b^\sigma\), or
\[\varepsilon F_1^{\frac{n}{\sigma}}\geqq b. \tag*{47)}\]
If we use this lower bound in \Go{en-eq-344-41}{41)}, it follows that
\[\EqKey{en-eq-353-48}\varepsilon F_n^{\frac{n}{\sigma}}\leqq B, \tag*{48)}\]
where \(B=\frac{M^n}{b^{n-1}}\) is again a constant depending only on \(a\), not on \(\varepsilon\).

We now take \(\varepsilon=\frac{|\alpha_n|}{r}\) in particular, where \(\alpha_n\) is the \NFolio{MK13}{83}last coefficient in \(\chi\). Then \(F_n=r\); for we have \(n\) independent systems of integers \(x_1\), \(\ldots\) \(x_n\) for which \(|x_k|\leqq r\) \((k=1,\ldots n)\) and \(\left|\frac{\xi}{\varepsilon}\right|\leqq\frac{|\alpha_n|}{\left|\frac{\alpha_n}{r}\right|}=r\), but by the meaning of \(|\alpha_n|\) we certainly do not have \(n\) independent systems of integers \(x_1\), \(\ldots\) \(x_n\) for which \(|x_k|<r\) \((k=1,\ldots n)\) and \(\left|\frac{\xi}{\varepsilon}\right|<r\). Formula \Go{en-eq-353-48}{48)} now gives
\[\EqKey{en-eq-354-49}|\alpha_n|\leqq Br^{-\frac{n-\sigma}{\sigma}}. \tag*{49)}\]
We put \Go{en-eq-352-46}{46)}, \Go{en-eq-354-49}{49)}, and \Go{en-eq-321-29}{29)} together in
\[\EqKey{en-eq-354-50}br^{-\frac{n-\sigma}{\sigma}}\leqq|\alpha_1|\leqq\ldots\leqq|\alpha_n|\leqq Br^{-\frac{n-\sigma}{\sigma}}. \tag*{50)}\]

We see first of all that as the chain progresses, even \(|\alpha_n|\) eventually falls below any bound. So the chain certainly never terminates.

We infer certain further inequalities for the norms of the numbers \(\alpha_k\) \((k=1,\ldots n)\) and for their conjugates \(\alpha_k^{(j)}\). By \Go{en-eq-351-44}{44)}, since the numbers in the \(k\)th column of \(P\), which give \(\xi=\alpha_k\), are \(\leqq r\), we have
\[\EqKey{en-eq-356-51}|\alpha_k^{(j)}|\leqq Cr \quad (j=1,\ldots n-\sigma). \tag*{51)}\]
If we combine this with the upper bound found in \Go{en-eq-354-49}{49)} for \(|\alpha_k|\), which when \(\sigma=2\) is also equal to \(|\alpha_k^\circ|\), it follows that
\[\EqKey{en-eq-356-52}|Nm(g_0^{n-1}\alpha_k)|\leqq g_0^{n(n-1)}B^\sigma C^{n-\sigma}, \tag*{52)}\]
where the bound on the right depends only on \(a\), not on the number \(r\). Now \(Nm(g_0^{n-1}\alpha_k)\) is a rational integer and so, by this inequality, can take only finitely many values over all possible values of \(r\).

On the other hand, since the number \(Nm(g_0^{n-1}\alpha_k)\) is nonzero, we have
\[|Nm(g_0^{n-1}\alpha_k)|=g_0^{n(n-1)}|\alpha_k(\alpha_k^\circ)\alpha_k'\ldots\alpha_k^{(n-\sigma)}|\geqq 1. \tag*{53)}\]
If we use here the upper bound from \Go{en-eq-354-50}{50)} for \(|\alpha_k|(|\alpha_k^\circ|)\) and the upper bound from \Go{en-eq-356-51}{51)} for the absolute values \(|\alpha_k'|\), \(\ldots\) \(|\alpha_k^{(n-\sigma)}|\) except for one factor \(|\alpha_k^{(j)}|\), then for this remaining absolute value we get
\[\EqKey{en-eq-357-54}|\alpha_k^{(j)}|\geqq cr \quad (j=1,\ldots n-\sigma), \tag*{54)}\]
where \(c=\frac{1}{g_0^{n(n-1)}B^\sigma C^{n-\sigma-1}}\) again depends only on \(a\), not on \(r\).

\NFolio{MK13}{84}Now if \(h\), \(k\) are any two of the indices \(1\), \(2\), \(\ldots\) \(n\), we have by \Go{en-eq-354-50}{50)}
\[\left|\frac{\alpha_k}{\alpha_h}\right|\left(=\left|\frac{\alpha_k^\circ}{\alpha_h^\circ}\right|\right)\leqq\frac{B}{b} \tag*{55)}\]
and from \Go{en-eq-356-51}{51)} and \Go{en-eq-357-54}{54)}
\[\left|\frac{\alpha_k^{(j)}}{\alpha_h^{(j)}}\right|\leqq\frac{C}{c} \quad (j=1,\ldots n-\sigma). \tag*{56)}\]
Moreover, \(g_0^{n-1}\alpha_h\) and \(g_0^{n-1}\alpha_k\) and all their conjugates are algebraic integers, and by \Go{en-eq-356-52}{52)} the rational integer \(|Nm(g_0^{n-1}\alpha_h)|\) lies below a definite bound that depends on \(a\) alone. It follows that in the equation of degree \(n\) for \(t\):
\[\EqKey{en-eq-358-57}Nm(g_0^{n-1}\alpha_h)\cdot\left(t-\frac{\alpha_k}{\alpha_h}\right)\left(\left(t-\frac{\alpha_k^\circ}{\alpha_h^\circ}\right)\right)\left(t-\frac{\alpha_k'}{\alpha_h'}\right)\cdots\left(t-\frac{\alpha_k^{(n-\sigma)}}{\alpha_h^{(n-\sigma)}}\right)=0 \tag*{57)}\]
all \(n+1\) coefficients on the left are rational integers and their absolute values lie below definite bounds that depend only on \(a\). Thus from the outset there are only finitely many possible systems of values for the coefficients of this equation over all \(r\), and hence from the outset only finitely many possible algebraic numbers for each ratio \(\frac{\alpha_k}{\alpha_h}\) over all \(r\). So when \(a\) is an algebraic number of degree \(n\), all the infinitely many linear forms \(\chi_1\), \(\chi_2\), \(\ldots\) of the chain can indeed exhibit only a \Sp{finite} number of distinct ratios \(\alpha_1:\alpha_2:\ldots:\alpha_n\) among their coefficients. They therefore all come from a finite number of them by multiplication by factors. This fully proves point 2° of our criterion.

15. We can add a remark about the nature of the factors \(\theta\) that occur here in relations \(\chi_\varkappa=\theta\chi_\iota\) and that, as quotients of numbers in the field of \(a\), certainly belong to that field too.

For each substitution \(P_\iota\) of the chain, the method set out in 2. lets us find an integral substitution \(A_\iota\) with determinant \(\pm 1\) such that the coefficients in \(P_\iota^{-1}A_\iota\) satisfy the conditions specified in \Go{en-eq-289-8}{8)} and \Go{en-eq-289-9}{9)} for the numbers \(\gamma_h^{(k)}\). In this substitution \(P_\iota^{-1}A_\iota\) the coefficients are rational numbers with the determinant of \(P_\iota\) as denominator. By what was proved in 9., this determinant is always \(\leqq n!\) in absolute value. Under conditions \Go{en-eq-289-8}{8)} and \Go{en-eq-289-9}{9)}, it follows that for \NFolio{MK13}{85}all the coefficients of \(P_\iota^{-1}A_\iota\) only a finite number of different values are possible from the outset. Combining this with the result just established in 14. shows that, throughout the infinite chain, there are likewise only finitely many different possibilities for the pair consisting of the equation \(\chi_\iota=0\) and the substitution \(P_\iota^{-1}A_\iota\).

If for two indices \(\iota\) and \(\varkappa\) we have both \(\chi_\varkappa=\theta\chi_\iota\), where \(\theta\) is a factor, and \(P_\varkappa^{-1}A_\varkappa=P_\iota^{-1}A_\iota\), then \(P_\varkappa P_\iota^{-1}=A_\varkappa A_\iota^{-1}\), so we have an integral substitution with determinant \(\pm 1\). This substitution carries the linear form \(\xi\) (in \Go{en-eq-320-26}{26)}) into \(\theta\xi\), while \(A_\iota A_\iota^{-1}\), that is, the identity substitution, carries \(\xi\) into \(\xi\). We thus get an equation of degree \(n\) for the factor \(\theta\), which can be written in the symbolic manner explained above at \Go{en-eq-339-34}{34)} as \(|\theta A_\iota A_\iota^{-1}-A_\varkappa A_\iota^{-1}|=0\) or \(|\theta A_\iota-A_\varkappa|=0\). In this equation all the coefficients are rational integers, and the first and last coefficients are each \(\pm 1\). Both \(\theta\) and \(\frac{1}{\theta}\) are then algebraic integers, so that \(\theta\) is a unit in the number field of \(a\). We thus have the following corollary: among the forms \(\chi_1\), \(\chi_2\), \(\ldots\) of the chain we can specify a finite number from which all the forms of the chain come by multiplication by factors that are \Sp{units} in the field of \(a\).

If \(\chi_\iota=\alpha_1z_1+\cdots+\alpha_nz_n\), \(\chi_\varkappa=\beta_1z_1+\cdots+\beta_nz_n\), and \(r_\iota\), \(r_\varkappa\) are the numbers to which \(P_\iota\), \(P_\varkappa\) belong, then by \Go{en-eq-356-51}{51)} and \Go{en-eq-357-54}{54)} we also have
\[cr_\iota\leqq|\alpha_k^{(j)}|\leqq Cr_\iota, \quad cr_\varkappa\leqq|\beta_k^{(j)}|\leqq Cr_\varkappa \quad \left(\begin{gathered} k=1,\ldots n, \\ j=1,\ldots n-\sigma \end{gathered}\right);\]
since \(\beta_k=\theta\alpha_k\), it follows that
\[\frac{c}{C}\frac{r_\varkappa}{r_\iota}\leqq|\theta^{(j)}|\leqq\frac{C}{c}\frac{r_\varkappa}{r_\iota} \quad (j=1,\ldots n-\sigma).\]
We then have the following relation, independent of the numbers \(r_\iota\), \(r_\varkappa\):
\[\frac{c^2}{C^2}\leqq\left|\frac{\theta^{(j_*)}}{\theta^{(j)}}\right|\leqq\frac{C^2}{c^2} \quad (j_*\neq j; j, j_*=1,\ldots n-\sigma). \tag*{58)}\]
Thus for the units \(\theta\) to which we are led here, the ratios of the absolute values of the \(n-\sigma\) conjugate values \(\theta'\), \(\ldots\) \(\theta^{(n-\sigma)}\) always lie between two bounds that can be specified in advance, a circumstance of outstanding importance for the further study of the chains of substitutions \NFolio{MK13}{86}belonging to algebraic numbers of degree \(n\).

16. Let \(a\) now be an algebraic number of degree \(n-m\), where \(m>0\) and \(<n\), and let
\[\EqKey{en-eq-363-59}g_{n-m}+g_{n-m-1}a+\cdots+g_0a^{n-m}=0 \tag*{59)}\]
be the equation of degree \(n-m\) satisfied by \(a\), with rational integer coefficients having no common divisor and with \(g_0\) positive. Let \(g^*\) be the greatest of the absolute values of the coefficients of this equation. From \Go{en-eq-363-59}{59)} we get
\[g_{n-m}a^{h-1}+g_{n-m-1}a^h+\cdots+g_0a^{n-m+h-1}=0 \quad (h=1,\ldots m),\]
that is, \(x_1+ax_2+\cdots+a^{n-1}x_n=0\) for a particular set of \(m\) systems of integers \(x_1\), \(\ldots\) \(x_n\) other than \(0\), \(\ldots\) \(0\). These \(m\) systems are independent of one another: if we write them in \(m\) columns, the last \(m\) rows of the resulting matrix, which contain the values \(x_{n-m+1}\), \(\ldots\) \(x_n\), form a square array with all the entries on the main diagonal \(=g_0\) and all those below it \(=0\), an array, then, with nonzero determinant \(g_0^m\). Moreover, all those numbers \(x_1\), \(\ldots\) \(x_n\) are \(\leqq g^*\) in absolute value.

Now let \(P\) be a substitution of the chain belonging to the number \(r\), and \(\chi\) the form into which \(P\) carries \(\xi\). From what we have just said, we see that as soon as \(r\geqq g^*\), we must have \(\alpha_1=0\), \(\ldots\) \(\alpha_m=0\) in \(\chi\). On the other hand, \(\alpha_{m+1}\) must always remain nonzero. For if we had \(m+1\) independent systems of integers \(x_1\), \(\ldots\) \(x_n\) for which \(\xi=0\), we could eliminate from the corresponding \(m+1\) equations the highest power of \(a\) occurring at each of \(m\) successive steps and so arrive at an equation for \(a\) with rational coefficients and of degree \(<n-m\).

Let \(\sigma=1\) or \(=2\) again, depending on whether \(a\) is real or complex, and in the latter case let \(a^\circ\) be the complex conjugate of \(a\). Further, let \(a'\), \(a''\), \(\ldots\) \(a^{(n-m-\sigma)}\) be the roots of the equation of degree \(n-m\) for \(a\) other than \(a\), or other than \(a\) and \(a^\circ\), respectively. Finally, if \(\alpha\) denotes a number in the field of \(a\), let \((\alpha^\circ)\), \(\alpha'\), \(\ldots\) \(\alpha^{(n-m-\sigma)}\) in general be the conjugate numbers in the fields of \((a^\circ)\), \(a'\), \(\ldots\) \(a^{(n-m-\sigma)}\).

We can now draw on the theorems established in 14. about the chains of substitutions in \(n\) variables belonging to algebraic numbers of degree \(n\), by replacing the number \(n\) there with the \NFolio{MK13}{87}value \(n-m\) here. The result in \Go{en-eq-354-49}{49)} then shows that in the present case, for an arbitrary number \(r\), we can always find \(n-m\) systems of integers \(y_1=y_1^{(k)}\), \(\ldots\) \(y_{n-m}=y_{n-m}^{(k)}\) \((k=1,\ldots n-m)\) with a nonzero determinant, such that all the numbers \(y_h^{(k)}\) in them are \(\leqq r\) in absolute value and for each of these \(n-m\) systems we have
\[|y_1+ay_2+\cdots+a^{n-m-1}y_{n-m}|\leqq\overline{B}r^{-\frac{n-m-\sigma}{\sigma}},\]
where \(\overline{B}\) is a certain constant depending only on \(a\), not on \(r\). If for each of these systems \(y_1\), \(\ldots\) \(y_{n-m}\) we then put \(x_1=y_1\), \(\ldots\) \(x_{n-m}=y_{n-m}\), \(x_{n-m+1}=0\), \(\ldots\) \(x_n=0\), we get \(n-m\) systems of integers \(x_1\), \(\ldots\) \(x_n\) independent of the \(m\) particular systems of this kind mentioned above. Thus as soon as \(r\geqq g^*\), besides \(|\alpha_1|=\cdots=|\alpha_m|=0\) we will always have
\[\EqKey{en-eq-366-60}0<|\alpha_{m+1}|\leqq\ldots\leqq|\alpha_n|\leqq\overline{B}r^{-\frac{n-m-\sigma}{\sigma}}. \tag*{60)}\]

Suppose first that \(n-m>\sigma\). We then see from \Go{en-eq-366-60}{60)} that the absolute values \(|\alpha_{m+1}|\), \(\ldots\) \(|\alpha_n|\) fall below any bound as the chain progresses, without ever becoming zero; so the chain certainly does not terminate. Moreover, we always have
\[\EqKey{en-eq-367-61}|\alpha_k^{(j)}|\leqq\overline{C}r \quad \left(\begin{gathered} k=m+1,\ldots n, \\ j=1,\ldots n-m-\sigma \end{gathered}\right) \tag*{61)}\]
if \(\overline{C}\) is the greatest of the values \(1+|a^{(j)}|+\cdots+|a^{(j)}|^{n-1}\) \((j=1,\ldots n-m-\sigma)\). On the other hand, \(g_0a\) is an algebraic integer, and hence so is every number \(g_0^{n-1}\alpha_k\) \((k=m+1,\ldots n)\), and since these numbers are nonzero their norms in the field of \(a\) must be \(\geqq 1\) in absolute value; thus we have
\[g_0^{(n-m)(n-1)}|\alpha_k|^\sigma|\alpha_k'\ldots\alpha_k^{(n-m-\sigma)}|\geqq 1 \quad (k=m+1,\ldots n). \tag*{62)}\]
If we use here the upper bounds given in \Go{en-eq-366-60}{60)} and \Go{en-eq-367-61}{61)}, respectively, for \(n-m-\sigma\) of the \(n-m-\sigma+1\) absolute values \(|\alpha_k|\), \(|\alpha_k'|\), \(\ldots\) \(|\alpha_k^{(n-m-\sigma)}|\), we get a lower bound for the one remaining absolute value; we find
\[|\alpha_k|\geqq\overline{b}r^{-\frac{n-m-\sigma}{\sigma}}, |\alpha_k^{(j)}|\geqq\overline{c}r \quad \left(\begin{gathered} k=m+1,\ldots n, \\ j=1,\ldots n-m-\sigma \end{gathered}\right) \tag*{63)}\]
with certain constants \(\overline{b}\) and \(\overline{c}\) independent of \(r\), and it then follows that
\[\EqKey{en-eq-367-64}\left|\frac{\alpha_k}{\alpha_h}\right|\left(=\left|\frac{\alpha_k^\circ}{\alpha_h^\circ}\right|\right)\leqq\frac{\overline{B}}{\overline{b}}, \quad \left|\frac{\alpha_k^{(j)}}{\alpha_h^{(j)}}\right|\leqq\frac{\overline{C}}{\overline{c}} \quad \left(\begin{gathered} h, k=m+1,\ldots n; h\gtrless k \\ j=1,\ldots n-m-\sigma \end{gathered}\right). \tag*{64)}\]
\NFolio{MK13}{88}On the other hand, from \Go{en-eq-366-60}{60)} and \Go{en-eq-367-61}{61)} we find the quantity \(g_0^{(n-m)(n-1)}\overline{B}^\sigma\overline{C}^{n-m-\sigma}\), which is independent of \(r\), as an upper bound for the absolute values of the norms of \(g_0^{n-1}\alpha_k\) \((k=m+1,\ldots n)\). Finally, from \Go{en-eq-367-64}{64)} and this last fact, by the same reasoning as for \Go{en-eq-358-57}{57)}, we conclude that for the ratios of the coefficients \(\alpha_{m+1}\), \(\ldots\) \(\alpha_n\) in \(\chi\) (assuming the number \(r\geqq g^*\)) only a finite number of algebraic numbers need be considered. Thus indeed all the forms \(\chi_1\), \(\chi_2\), \(\ldots\) of the chain can be derived from a finite number of them by multiplication by factors. This proves point 3° of the criterion. If we also use the fact that in the present case too, by 9., the determinant of every substitution of the chain is \(\leqq n!\) in absolute value, we can again add that from among the forms \(\chi_1\), \(\chi_2\), \(\ldots\) we can single out a finite number from which all these forms arise by multiplication by factors that are \Sp{units} in the number field of \(a\).

Finally, let \(n-m=\sigma\). If \(\sigma=2\), so that \(a\) is complex, then for \(r\geqq g^*\) only the coefficients \(\alpha_{n-1}\), \(\alpha_n\) remain nonzero in \(\chi\). In the quadratic equations
\[(t-g_0^{n-1}\alpha_{n-1})(t-g_0^{n-1}\alpha_{n-1}^\circ)=0, \quad (t-g_0^{n-1}\alpha_n)(t-g_0^{n-1}\alpha_n^\circ)=0\]
the coefficients are rational integers, and \Go{en-eq-366-60}{60)} gives us upper bounds for their absolute values that are independent of \(r\). Thus only finitely many values are possible for \(\alpha_{n-1}\), \(\alpha_n\). Now by a remark at \Go{en-eq-323-30}{30)} all the forms \(\chi_\varkappa\) of the chain are distinct, so the chain must terminate after finitely many links. --- If \(\sigma=1\), so that \(a\) is real and rational, then for \(r\geqq g^*\) only \(\alpha_n\) remains nonzero; here \(g_0^{n-1}\alpha_n\) is a rational integer and by \Go{en-eq-366-60}{60)} lies below a certain bound in absolute value, independent of \(r\). So here too the chain terminates after finitely many links. This proves the last point as well of the theorem stated in 10.

\Right{Zurich, February 9, 1899.}
\selectlanguage{english}\frenchspacing
\UnitStart{9}{No. 9}{9. Theory of units (1900)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1900), pp.~90--93}
\PaperTitle{\NFolio{MK14}{90}On the Theory of Units in Algebraic Number Fields.}
\Center{By}
\Center{Hermann Minkowski in Zurich.}
\Center{Presented by D. Hilbert at the meeting of March 3, 1900.}
In the theory of algebraic numbers it is of interest to ask whether in an arbitrary \Sp{Galois} field there always exists a unit whose conjugates include a complete system of independent units of the field. The following considerations answer this question in the affirmative.

1. I use chiefly the following theorem on the nonvanishing of a certain determinant:

\Sp{Lemma.} \emph{If, in a determinant of order \(m\)
\[A=|a_{hk}| \quad (h, k=1, 2,\ldots m)\]
formed from \(m^2\) real quantities, all the terms \(a_{hk}\) outside the main diagonal (that is, for \(h\gtrless k\)) are \(<0\), and if the sums}
\[a_{h1}+a_{h2}+\cdots+a_{hm}=s_h \quad (h=1, 2,\ldots m)\]
\emph{of the terms in the individual rows are all \(>0\), then the determinant is always \(>0\).}

\Sp{Proof.} For \(m=1\) the theorem is self-evident. To prove it for a given value \(m>1\), we assume it has already been established for all smaller values of \(m\). We set \(a_{hh}=s_h+a_{hh}^{\ast}\) \((h=1, 2,\ldots m)\) and expand the determinant \(A\) in the \(m\) quantities \(s_1\), \(s_2\), \(\ldots\) \(s_m\). The term in this expansion independent of \(s_1\), \(s_2\), \(\ldots\) \(s_m\) is a determinant \(A^*\) of order \(m\) in which the sum of all the terms in each row is zero, and which therefore has value zero. Further, the \NFolio{MK14}{91}coefficient of a product \(s_{k_1}s_{k_2}\cdots s_{k_l}\), when \(l\geqq 1\) and \(<m\), is a determinant of order \(m-l\), so of fewer than \(m\) rows, in which all the terms outside the main diagonal are negative and the sum of the terms in each row is greater than the sum of the terms in the corresponding row of \(A^*\), hence certainly \(>0\). By our assumption, each of these coefficients is therefore \(>0\). The term \(s_1s_2\ldots s_m\) also appears in the expansion. Since the determinant \(A\) is made up in this way entirely of positive terms, it is obviously \(>0\).

2. Now let \(\theta\) be an \Sp{algebraic number of degree \(n\)}, and among the \(n\) distinct conjugate algebraic numbers \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_n\), one of which is \(\theta\), let there be \(r\) real numbers and \(\frac{1}{2}(n-r)\) pairs of complex conjugates. We will set aside the case \(n=2\), \(r=0\). We put \(r+\frac{1}{2}(n-r)=m+1\), and assume that among the first \(m+1\) numbers \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{m+1}\) there are all the real numbers in the list and one number from each pair of complex conjugates; let the number \(\theta\) itself also be among these \(m+1\) numbers. If \(\varepsilon\) is a unit in the algebraic field of \(\theta\), then for \(h=1, 2,\ldots m+1\) let \(l_h(\varepsilon)\) mean the real part of the logarithm of the conjugate of \(\varepsilon\) in the field of \(\theta_h\), or twice that real part, according as \(\theta_h\) is real or imaginary. As the norm of a unit is \(\pm 1\), we always have
\[\EqKey{en-eq-377-1}l_1(\varepsilon)+l_2(\varepsilon)+\cdots+l_{m+1}(\varepsilon)=0. \tag*{1)}\]

As \Sp{Dirichlet} has shown, one can always find a unit in the field of \(\theta\) such that of its conjugates in the fields of \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{m+1}\), all have absolute values \(<1\) except for a single number in any one of these fields chosen at will. In this way, let \(\varepsilon^{(h)}\) for \(h=1, 2,\ldots m\) be a unit for which \(l_1(\varepsilon^{(h)})\), \(\ldots\) \(l_{h-1}(\varepsilon^{(h)})\), \(l_{h+1}(\varepsilon^{(h)})\), \(\ldots\) \(l_{m+1}(\varepsilon^{(h)})\), that is, all the values \(l_k(\varepsilon^{(h)})\) for \(k\gtrless h\), turn out to be \Sp{negative}. Then by \Go{en-eq-377-1}{1)} we have
\[l_1(\varepsilon^{(h)})+\cdots+l_h(\varepsilon^{(h)})+\cdots+l_m(\varepsilon^{(h)})>0.\]
The determinant
\[|l_k(\varepsilon^{(h)})| \quad (h, k=1, 2,\ldots m)\]
thus has the following character: every coefficient outside the main diagonal is negative and the sum of the terms in every row is positive. By the lemma in 1., \NFolio{MK14}{92}this determinant is therefore \(>0\). The units \(\varepsilon^{(1)}\), \(\varepsilon^{(2)}\), \(\ldots\) \(\varepsilon^{(m)}\) characterized here thus form a \Sp{complete} system of independent units in the field of \(\theta\).

In the method that \Sp{Dirichlet} gave for constructing a complete system of independent units in a number field, the units of the system are found successively, and to find a further unit as long as the system is not complete, one must know certain determinants formed from the logarithms of the units found earlier and of their conjugates. What we have set out here shows, by contrast, that it is always possible to find the required number of units separately, each on its own, so that together they form a complete system of independent units.

3. Now let the field of \(\theta\) be a \Sp{Galois} field, so that each of the numbers \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_n\) can be expressed as a rational function of any other of these numbers, with rational coefficients. Let us write in this way
\[\theta_h=R_h(\theta), \theta=S_h(\theta_h) \quad (h=1, 2,\ldots n),\]
where \(R_h\), \(S_h\) stand for rational functions with rational coefficients. Then \(S_h(R_h(\theta))=\theta\), and consequently in general \(S_h(R_h(\theta_k))=\theta_k\) for each index \(k=1, 2,\ldots n\). According as \(\theta\) is real or imaginary, the conjugates are either all real or all imaginary, so we have \(m+1=n\) or \(=\frac{1}{2}n\).

We find a unit \(\varepsilon=f(\theta)\) in the field of \(\theta\), where \(f(\theta)\) denotes a rational function of \(\theta\) with rational coefficients, so that of the \(m+1\) conjugate numbers \(f(\theta_1)\), \(f(\theta_2)\), \(\ldots\) \(f(\theta_{m+1})\), all except the single number \(f(\theta)\) have absolute values \(<1\). Then let \(\varepsilon_h\) for \(h=1, 2,\ldots m+1\) be the conjugate of \(\varepsilon\) in the field of \(\theta_h\), so that \(\varepsilon_h=f(\theta_h)=f(R_h(\theta))\); each \(\varepsilon_h\) is itself a number in the field of \(\theta\), and its conjugates in the fields of \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{m+1}\) are, in order,
\[\EqKey{en-eq-381-2}f(R_h(\theta_1)), f(R_h(\theta_2)),\ldots f(R_h(\theta_{m+1})). \tag*{2)}\]
Now for arbitrary values \(h\), \(k\) from the sequence \(1\), \(2\), \(\ldots\) \(m+1\), we always have \(R_h(\theta_k)=R_h(R_k(\theta))=\theta_g\), where \(g\) denotes one of the indices \(1\), \(2\), \(\ldots\) \(n\). For a fixed index \(h\), two distinct indices \(k\) cannot give the same value \(\theta_g\), nor can they give complex conjugate values \(\theta_g\), since the relation conversely gives \(\theta_k=S_h(\theta_g)\), and no two of the numbers \(\theta_1\), \(\theta_2\), \(\ldots\) \(\theta_{m+1}\) are equal or complex conjugate. Thus, apart from their order, the \NFolio{MK14}{93}absolute values of the quantities in \Go{en-eq-381-2}{2)} are identical to the absolute values of the quantities \(f(\theta_1)\), \(f(\theta_2)\), \(\ldots\) \(f(\theta_{m+1})\); so one of those absolute values is \(>1\) and the \(m\) others are all \(<1\). The inequality \(|f(R_h(\theta_k))|>1\) holds at the index \(k\) for which \(R_h(\theta_k)\) equals \(\theta\) or its complex conjugate, that is, for which \(\theta_k\) equals \(S_h(\theta)\) or its complex conjugate, respectively. For different values \(h\) in the sequence \(1\), \(2\), \(\ldots\) \(m+1\), the index \(k\) in question from the sequence \(1\), \(2\), \(\ldots\) \(m+1\) will be different each time. By the arguments in 2., any \(m\) of the numbers \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_{m+1}\) now form a complete system of independent units in the \Sp{Galois} field of \(\theta\). This gives the theorem:

\emph{In a Galois field we can always specify a unit such that every unit of the field is a product of a root of unity and powers of this unit and its conjugate units with rational exponents.}

Since every algebraic field is a subfield of a \Sp{Galois} field and its units are then also units of the \Sp{Galois} field, we have at the same time gained a remarkable theorem about the units in an arbitrary algebraic field.

\Right{\Sp{Zurich}, February 23, 1900.}
\selectlanguage{english}\frenchspacing
\UnitStart{10}{No. 10}{10. Approximation to a real quantity (1901)}
\Source{\emph{Math.\ Ann.} 54 (1901), pp.~91--124}
\PaperTitle{\NFolio{MK15}{91}On the Approximation of a Real Quantity by Rational Numbers.}
\Center{By}
\Center{\Name{Hermann Minkowski} in Zurich.}
Although the theory of approximating a real quantity by means of continued fractions has received much further attention since \Sp{Euler} and \Sp{Lagrange}, one of the most interesting theorems in this area seems to have gone unnoticed until now. Namely, among the different possible continued fraction expansions of a real quantity \(a\) in which the partial numerators are \(\pm 1\) and the partial denominators are positive integers, there is a particular kind of expansion (the one that converges best) \emph{for which all the convergents \(\frac{x}{y}\) can be characterized from the outset in the simplest way: the numerators and denominators of the individual convergents are exactly all the pairs of integers \(x\), \(y\) for which \(y>0\), \(x\) and \(y\) are relatively prime, and in addition the condition}
\[|(x-ay)y|<\frac{1}{2}\]
\emph{is satisfied.} The case in which \(a\) is equal to an integer \(+\frac{1}{2}\) must be set aside.\Fn{As is well known, a convergent series in descending powers of \(z\),
\[f(z)=c_{-m}z^m+c_{-m+1}z^{m-1}+\cdots+c_0+\frac{c_1}{z}+\frac{c_2}{z^2}+\cdots,\]
can be converted into a continued fraction
\[F_0(z)+\frac{1|}{|F_1(z)}+\frac{1|}{|F_2(z)}+\cdots,\]
so that \(F_0(z)\) is a polynomial in \(z\) and \(F_1(z)\), \(F_2(z)\), \(\cdots\) are polynomials in \(z\) of degree at least 1. The following theorem holds: a quotient \(\frac{P(z)}{Q(z)}\) of two relatively prime polynomials in \(z\) is a convergent of this continued fraction if and only if the expansion of
\[(P(z)-f(z)Q(z))Q(z)\]
in descending powers of \(z\) begins with a power of \(z\) whose exponent is negative. The theorem I state in the text supplies the analog in the theory of quantities to this theorem in the theory of functions, an analog that many a mathematician has probably felt was missing.}

\NFolio{MK15}{92}I have already drawn attention elsewhere\Fn{Annales de l'École Normale supérieure, \(3^{\text{e}}\) série, t. XIII; 1896.} to this continued fraction expansion, which has further remarkable properties, though I did not see at the time that the inequality just mentioned for the convergents already characterizes the expansion completely.

In what follows I give a \emph{theory of the system of two linear forms \(\alpha x+\beta y\), \(\gamma x+\delta y\)} with \emph{arbitrary} real coefficients and indeterminates taking \emph{integer} values, based on geometric considerations and thus very easy to visualize. Applying the results that come to light in this way to the more specific expressions \(x-ay\), \(y\) then gives, in particular, those theorems on the approximation of a quantity \(a\).

\Head{\SecKey{10-s1}§ 1.}
\SecKey{10-tI}\Sp{Theorem I.} \emph{If \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) are two linear forms with arbitrary real coefficients \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) and determinant \(\alpha\delta-\beta\gamma=1\), there are always integers \(x\), \(y\), not both zero, for which}
\[|\xi\eta|\leqq\frac{1}{2}\]
\emph{holds.}

If an \emph{integral} substitution \(x=pX+p'Y\), \(y=qX+q'Y\) with \emph{determinant} \(\pm 1\) is applied to the form \(\xi\eta\), we call \(\xi\eta\) \emph{equivalent} to the transformed form in the new variables \(X\), \(Y\). Along with \Go{en-10-tI}{Theorem I} we prove the following

\Sp{Corollary.} \emph{If \(\xi\eta\) is equivalent to neither the form \(XY\) nor the form \(\frac{1}{2}(X^2-Y^2)\), there are always integers \(x\), \(y\) for which \(\xi\neq 0\), \(\eta\neq 0\), and \(|\xi\eta|<\frac{1}{2}\).}

\Sp{Proof.} We interpret \(x\), \(y\) as arbitrary parallel coordinates in a plane; for each of the two coordinates we may still choose the unit distance parallel to its axis at will. Let \(O\) be the \emph{origin} \((x=0, y=0)\). If \(A\) denotes a point \(x=p\), \(y=q\) other than \(O\), the point \(x=-p\), \(y=-q\) symmetric to it about \(O\) will always be denoted by \(A_0\).

\NFolio{MK15}{93}Let the totality of points for which both \(x\) and \(y\) are integers be called the \emph{number lattice}, and let its individual points be called \emph{lattice points}.

If \(\varrho\), \(\sigma\) are positive parameters, the four points \(R\), \(R_0\), \(S\), \(S_0\) given by \(\xi=\varrho\), \(\eta=0\); \(\xi=-\varrho\), \(\eta=0\); \(\xi=0\), \(\eta=\sigma\); \(\xi=0\), \(\eta=-\sigma\) are the vertices of a parallelogram with \(O\) as its center and the lines \(\xi=0\), \(\eta=0\) as its \emph{diagonals.} We denote such a parallelogram by \(\mathfrak{P}(\varrho, \sigma)\). Its four sides have equations \(\pm\frac{\xi}{\varrho}\pm\frac{\eta}{\sigma}=1\), where for the two signs we take all four combinations \(+\), \(+\); \(-\), \(+\); \(-\), \(-\); \(+\), \(-\), and so the region of \(\mathfrak{P}(\varrho, \sigma)\) is given by
\[\left|\frac{\xi}{\varrho}\right|+\left|\frac{\eta}{\sigma}\right|\leqq 1.\]

We can now start with values of \(\varrho\) and \(\sigma\) so small that the corresponding parallelogram \(\mathfrak{P}(\varrho, \sigma)\) certainly contains no lattice point other than the origin \(O\). We then increase \(\varrho\) and \(\sigma\) \emph{while holding fixed the value of their ratio} \(\varrho:\sigma\). The parallelogram \(\mathfrak{P}(\varrho, \sigma)\) then expands away from \(O\) by the same factor in every direction. Eventually we must therefore reach values \(\varrho\), \(\sigma\) for which \(\mathfrak{P}(\varrho, \sigma)\) takes in further lattice points on its \emph{boundary}, while \(O\) is still the only lattice point in the \emph{interior} of \(\mathfrak{P}(\varrho, \sigma)\). At these values \(\varrho\), \(\sigma\), where we now pause, let \(A\) \((x=p, y=q)\) be a lattice point on the boundary of \(\mathfrak{P}(\varrho, \sigma)\). Since along with \(A\) the lattice point \(A_0\) \((x=-p, y=-q)\) also appears on the boundary of \(\mathfrak{P}(\varrho, \sigma)\), we can assume that at \(A\) we have \(\eta>0\) or else \(\eta=0\) and \(\xi>0\). At \(A\) we set \(\xi=\varepsilon\lambda\), \(\eta=\mu\), so that \(\mu\geqq 0\), \(\lambda\geqq 0\), \(\varepsilon=\pm 1\).

The integers \(p\), \(q\) certainly have no common divisor \(>1\), since the segment \(OA\) contains no lattice point between \(O\) and \(A\). We choose two integers \(r\), \(s\) in any way that gives \(ps-qr=\varepsilon\), and put
\[x=p\overline{X}+rY, \quad y=q\overline{X}+sY.\]
Let \(\varepsilon\xi=\lambda\overline{X}+\overline{\lambda}Y\), \(\eta=\mu\overline{X}+\overline{\mu}Y\). Then \(\varepsilon\xi\), \(\eta\) have determinant \(\varepsilon\varepsilon=1\) in \(\overline{X}\), \(Y\), and it follows that
\[\EqKey{en-eq-398-1}Y=\lambda\eta-\mu\varepsilon\xi. \tag{1}\]

The lattice points \(x\), \(y\) are exactly the points with integer coordinates \(\overline{X}\), \(Y\). On the line \(Y=0\), that is, the straight line through \(O\) and \(A\), these points form the infinite row of points corresponding to the values \(\overline{X}=\cdots-2,\penalty300  -1,\penalty300  0,\penalty300  1,\penalty300  2,\penalty300  \cdots\), where \(\overline{X}=0\) gives the origin, \NFolio{MK15}{94}\(\overline{X}=1\) gives the point \(A\), and all these points follow one another at a constant distance \(=OA\). On each of the lines \(Y=1\), \(Y=-1\), \(Y=2\), \(Y=-2\), \(\cdots\) parallel to \(Y=0\) they form a row of equally spaced points, always with the same constant distance \(=OA\) between neighboring points. Of all these parallel lines, \(Y=1\) and \(Y=-1\) are the two nearest to \(Y=0\).

\Figs{\OneFig{MK15_094.1}{1}}
1. First suppose that \(A\) is \emph{not} a \emph{vertex} of \(\mathfrak{P}(\varrho, \sigma)\), so that \(\lambda>0\), \(\mu>0\).\Fn{The letters \(R\) and \(R_0\) are placed in the figure on the assumption that \(\varepsilon=1\) for the point \(A\). Here and in the following figures, lattice points are indicated by small circles.} Let \(F\) be the point \(\xi=-\varepsilon\lambda\), \(\eta=\mu\). The parallelogram with vertices \(A\), \(F\), \(A_0\), \(F_0\) is defined by \(-\lambda\leqq\xi\leqq\lambda\), \(-\mu\leqq\eta\leqq\mu\) and, apart from its vertices, lies entirely in the interior of the parallelogram \(\mathfrak{P}(\varrho, \sigma)\).

Suppose further that \(A\) is also \emph{not the midpoint} of a side of \(\mathfrak{P}(\varrho, \sigma)\). The line through \(F\) parallel to \(A_0OA\) then meets the boundary of \(\mathfrak{P}(\varrho, \sigma)\) not only at \(F\) but also at a second point \(G\), so that the segment \(FG\) is obviously \emph{longer} than \(OA\). Likewise, any line parallel to \(A_0OA\) in the strip between \(A_0OA\) and \(FG\) would contain a segment \(>OA\) lying entirely in the interior of \(\mathfrak{P}(\varrho, \sigma)\). Now since the interior of \(\mathfrak{P}(\varrho, \sigma)\) contains no lattice point apart from \(O\), which lies on \(Y=0\), the lines \(Y=\pm 1\) must lie outside the strip bounded by the parallels \(FG\) and \(F_0G_0\); that is, at the point \(F\) we must in any case have \(|Y|<1\). Now at \(F\) we have \(Y=2\lambda\mu\), so that
\[2\lambda\mu<1.\]
The lattice point \(A\) is therefore of the kind required in \Go{en-10-tI}{Theorem I} and its corollary.

2. If \(A\) is the \emph{midpoint} of a side of \(\mathfrak{P}(\varrho, \sigma)\), so that \(\lambda=\frac{1}{2}\varrho\), \(\mu=\frac{1}{2}\sigma\), then \(A_0OA\), that is, the line \(Y=0\), is parallel to a side of \(\mathfrak{P}(\varrho, \sigma)\). Every line parallel to \(A_0OA\) that enters the interior of \(\mathfrak{P}(\varrho, \sigma)\) then has in common with \(\mathfrak{P}(\varrho, \sigma)\) a segment \(=A_0OA>OA\). The lines \(Y=\pm 1\) therefore cannot enter the interior of \(\mathfrak{P}(\varrho, \sigma)\), so \(\mathfrak{P}(\varrho, \sigma)\) lies entirely in the strip \(-1\leqq Y\leqq 1\). In particular, at the point \(F\) we therefore have \(Y\leqq 1\); that is, we have \NFolio{MK15}{95}\[2\lambda\mu\leqq 1.\]
So the point \(A\) is again of the kind required in \Go{en-10-tI}{Theorem I}.

Equality in this inequality (which would also mean \(\varrho\sigma=2\)) holds when a side of \(\mathfrak{P}(\varrho, \sigma)\) lies on the line \(Y=1\). Since the length of this side is \(=2OA\), it then either contains one lattice point \emph{inside} each of its two halves separated by \(F\), in which case we find \(\xi\neq 0\), \(\eta\neq 0\), \(|\xi\eta|<\frac{1}{2}\) for these lattice points by what was shown in 1., or else both its vertices and its midpoint \(F\) are lattice points. In the second case the midpoints of all four sides of \(\mathfrak{P}(\varrho, \sigma)\) would be lattice points. We can then assume that \(A\) is the midpoint of \(RS\), that is, \(\varepsilon=1\). If at \(F\) we have \(Y=1\), \(\overline{X}=g\), and we put \(\overline{X}=X+gY\), then \(A\left(\xi=\frac{1}{2}\varrho, \eta=\frac{1}{2}\sigma\right)\) and \(F\left(\xi=-\frac{1}{2}\varrho, \eta=\frac{1}{2}\sigma\right)\) are determined by \(X=1\), \(Y=0\) and \(X=0\), \(Y=1\), respectively, and so we have
\[\xi=\frac{1}{2}\varrho(X-Y), \eta=\frac{1}{2}\sigma(X+Y), \varrho\sigma=2, \xi\eta=\frac{1}{2}(X^2-Y^2).\]

3. Finally, suppose that the lattice point \(A\) is a \emph{vertex} of \(\mathfrak{P}(\varrho, \sigma)\), so that \(\xi=0\) or \(\eta=0\) there; then of course \(|\xi\eta|=0<\frac{1}{2}\) at this point. Thus in every case the lattice point \(A\) meets the conditions of \Go{en-10-tI}{Theorem I}.

To see that the corollary is true under these last circumstances too, take \(A\), say, to be the vertex \(R\) \((\xi=\varrho, \eta=0)\) of \(\mathfrak{P}(\varrho, \sigma)\). Then by \Go{en-eq-398-1}{(1.)} we have \(Y=\varrho\eta\). We now hold \(\varrho\) fixed and let the parameter \(\sigma\) vary. The diagonal \(R_0R\) \((A_0OA)\) of \(\mathfrak{P}(\varrho, \sigma)\) then stays fixed on \(Y=0\), while the endpoints \(S_0\), \(S\) of the other diagonal move along the line \(\xi=0\). For sufficiently small \(\sigma\), \(\mathfrak{P}(\varrho, \sigma)\) lies entirely in the region \(-1<Y<1\), so it certainly contains no lattice point apart from \(A_0\), \(O\), \(A\). When \(\sigma=\frac{1}{\varrho}\), \(\mathfrak{P}(\varrho, \sigma)\) reaches the line \(Y=1\) with its vertex \(S\) \((\xi=0, \eta=\sigma)\). If this vertex also falls on a lattice point, let \(Y=1\), \(\overline{X}=g\) at this point. If we then put \(\overline{X}=X+gY\), we have for \(S\): \(\xi=0\), \(\eta=\sigma\); \(X=0\), \(Y=1\); and for \(R\): \(\xi=\varrho\), \(\eta=0\); \(X=1\), \(Y=0\). So in this case we have
\[\xi=\varrho X, \quad \eta=\sigma Y, \quad \varrho\sigma=1, \quad \xi\eta=XY.\]

If, on the other hand, the point \(\xi=0\), \(\eta=\frac{1}{\varrho}\) does not fall on a lattice point, we can let \(\sigma\) grow beyond \(\frac{1}{\varrho}\) without any new \NFolio{MK15}{96}lattice points entering \(\mathfrak{P}(\varrho, \sigma)\) at first. As it grows, the segment cut out of the line \(Y=1\) by the region of \(\mathfrak{P}(\varrho, \sigma)\), whose moving endpoints we may call \(J\), \(K\), extends farther and farther at both ends, and eventually one of two things will happen:

Either, while we still have \(JK<OA\) for this segment, one of its endpoints (the point \(J\) in Fig. 2, for example) falls on a lattice point \(A'\) on the line \(Y=1\). Then, since \(JK<\frac{1}{2}A_0OA\), the parallelogram \(\mathfrak{P}(\varrho, \sigma)\) does not yet reach \(Y=2\), so it certainly contains no lattice point apart from \(O\), \(A\), \(A_0\), \(A'\), \(A_0'\). At the same time, the point \(A'\) on \(Y=1\) is nearer to \(S\) (at which \(Y<2\)) than to the other endpoint (\(A_0\) in Fig. 2) of the side of \(\mathfrak{P}(\varrho, \sigma)\) through it, so \(A'\) cannot be the midpoint of this side. In this case, by the earlier remarks, \(\xi\neq 0\), \(\eta\neq 0\), \(|\xi\eta|<\frac{1}{2}\) hold for \(A'\).

\Figs{\OneFig{MK15_096.2}{2}}
The other possible case is that only when the segment \(JK\) has grown to the length \(OA\) do both of its endpoints fall on lattice points. In this final position \(\mathfrak{P}(\varrho, \sigma)\) reaches \(Y=2\) just at its vertex \(S\), so that here too \(\mathfrak{P}(\varrho, \sigma)\) still contains no lattice point apart from \(O\) in its interior but has lattice points at the midpoints of all four sides. In this case, as was already shown above under 2., \(\xi\eta\) is equivalent to \(\frac{1}{2}(X^2-Y^2)\). Putting all the details together, we see that the corollary to \Go{en-10-tI}{Theorem I} is true.~---

We can also prove the inequality \(2\lambda\mu\leqq 1\) for the lattice point \(A\), and with it \Go{en-10-tI}{Theorem I}, by the following argument, which is based on the notion of \emph{area} and leads to a more far-reaching result.

For the relation \(|\xi\eta|\leqq\frac{1}{2}\) that we are to establish, we may interchange the roles of the forms \(\xi\), \(\eta\) and also replace \(\xi\) by \(-\xi\), though of course we must then also allow \(-1\) as a value for the determinant of \(\xi\), \(\eta\). We may therefore assume without essential restriction that \(A\) falls on the side \(RS\) of \(\mathfrak{P}(\varrho, \sigma)\), and moreover in such a way that \(RA\leqq AS\); that is, we assume \(\varepsilon=1\) and \(\frac{\lambda}{\varrho}\geqq\frac{\mu}{\sigma}\). Since \(A\) lies on the boundary of \(\mathfrak{P}(\varrho, \sigma)\), we have
\[\EqKey{en-eq-412-2}\frac{\lambda}{\varrho}+\frac{\mu}{\sigma}=1, \tag{2}\]
hence \(\frac{\lambda}{\varrho}=\frac{1}{2}+\omega\), \(\frac{\mu}{\sigma}=\frac{1}{2}-\omega\), \(\frac{\lambda\mu}{\varrho\sigma}=\frac{1}{4}-\omega^2\leqq\frac{1}{4}\). We will now \NFolio{MK15}{97}prove that for a parallelogram such as \(\mathfrak{P}(\varrho, \sigma)\), which contains a lattice point \(A\) on the boundary but has \(O\) as its only interior lattice point, we always have
\[\EqKey{en-eq-412-3}\varrho\sigma\leqq 2. \tag{3}\]
From this it follows at once that \(\lambda\mu\leqq\frac{1}{2}\). But \Go{en-eq-412-3}{(3)} is a stronger theorem.

The \emph{area} of \(\mathfrak{P}(\varrho, \sigma)\), that is, the double integral \(\int\int dxdy\) over this region, is \(=4\cdot\frac{1}{2}\varrho\sigma=2\varrho\sigma\), since \(\xi\), \(\eta\) have determinant \(\pm 1\) in \(x\), \(y\). Now let \(H\), \(K\) (Fig. 1) be the intersections of \(Y=1\) with the lines \(S_0R_0\) and \(RS\). By \Go{en-eq-412-2}{(2)}, the forms \(\frac{\xi}{\varrho}+\frac{\eta}{\sigma}\) and \(Y\) have determinant 1 in the variables \(\overline{X}\), \(Y\), and hence determinant \(\pm 1\) in \(x\), \(y\). Thus the area of the parallelogram \(K_0H_0KH\) is 4.

Now if the segment \(HK\) enters the \emph{interior} of \(\mathfrak{P}(\varrho, \sigma)\), then \(K\) lies on \(RS\) between \(A\) and \(S\), and \(HK\) has in common with \(\mathfrak{P}(\varrho, \sigma)\) a segment \(JK\) that must be \(\leqq OA\), since no lattice point other than \(O\) lies in the interior of \(\mathfrak{P}(\varrho, \sigma)\). Since \(JK\leqq OA\), \(J\) lies on \(R_0S\) in such a way that \(R_0J\geqq JS\). Consequently the area of the triangle \(JKS\) is no greater than that of the triangle \(JHR_0\). Now the parallelogram \(RSR_0S_0\) comes from the parallelogram \(K_0H_0KH\) by removing the triangles \(J_0H_0R\) and \(JHR_0\) and adding the triangles \(J_0K_0S_0\) and \(JKS\), which have no greater area. So the areas of the two parallelograms satisfy \(2\varrho\sigma\leqq 4\).

If, however, the segment \(HK\) does not enter the interior of \(\mathfrak{P}(\varrho, \sigma)\) at all, the parallelogram \(RSR_0S_0\) is entirely contained in the parallelogram \(K_0H_0KH\), and so again \(2\varrho\sigma\leqq 4\).

\Head{\SecKey{10-s2}§ 2.}
1. Let \(\xi\) and \(\eta\) have the same meaning as in \Go{en-10-tI}{Theorem I}. This time, however, we will rule out from the start the special cases in which the form \(\xi\eta\) in the variables \(x\), \(y\) is equivalent to the form \(XY\) or to the form \(\frac{1}{2}(X^2-Y^2)\) in the variables \(X\), \(Y\). Apart from these exceptional cases, we have the following theorem:

\SecKey{10-tII}\Sp{Theorem II.} \emph{If \(x=p\), \(y=q\) are two relatively prime integers for which \(|\xi|>0\) and \(|\xi\eta|<\frac{1}{2}\), we can always find two integers} \NFolio{MK15}{98}\emph{\(x=p'\), \(y=q'\) such that \(pq'-qp'=\pm 1\) and for which we again have \(|\xi\eta|<\frac{1}{2}\), but \(|\xi|\) is smaller than for the former system.}

\Sp{Proof.} Since we can just as well start with the system \(-p\), \(-q\) instead of \(p\), \(q\), we assume that for \(x=p\), \(y=q\) we have \(\xi=\varepsilon\lambda\), \(\eta=\mu\), with either \(\mu>0\), \(\lambda>0\), \(\varepsilon=\pm 1\) or \(\mu=0\), \(\lambda>0\), \(\varepsilon=1\). We choose any two integers \(r\), \(s\) such that
\[ps-qr=\varepsilon,\]
and put
\[x=p\overline{X}+rY, \quad y=q\overline{X}+sY.\]
If we then write
\[\varepsilon\xi=\lambda\overline{X}+\overline{\lambda}Y, \quad \eta=\mu\overline{X}+\overline{\mu}Y,\]
it follows also that
\[\lambda\overline{\mu}-\mu\overline{\lambda}=1, \quad Y=\lambda\eta-\mu\varepsilon\xi=\varepsilon(py-qx).\]

We denote the lattice point \(x=p\), \(y=q\) \((\xi=\varepsilon\lambda, \eta=\mu)\) by \(A\) and, when \(\mu>0\), the point \(\xi=-\varepsilon\lambda\), \(\eta=\mu\) by \(F\). For \(F\) we have \(Y=2\lambda\mu\), so that \(Y<1\) by our hypothesis on the lattice point \(A\). Thus the lines \(Y=\pm 1\) enclose the entire parallelogram with vertices \(A\), \(F\), \(A_0\), \(F_0\) between them without meeting it, so in particular \(F\) and \(F_0\) are certainly not lattice points.

\Figs{\OneFig{MK15_098.3}{3}}
The line \(Y=1\) now meets the lines \(\xi=-\varepsilon\lambda\), \(\xi=0\), \(\xi=\varepsilon\lambda\) at three points \(H\), \(J\), \(K\) (Fig. 3), for which \(\eta=\frac{1-\lambda\mu}{\lambda}\), \(\eta=\frac{1}{\lambda}\), \(\eta=\frac{1+\lambda\mu}{\lambda}\), respectively, all these quantities being \(>\mu\). Since \(HJ=JK=OA\), either all three points \(H\), \(J\), \(K\) on the line \(Y=1\) are lattice points, or there is a lattice point \(B\) inside the segment \(HJ\) and a lattice point \(C\) inside the segment \(JK\). In the latter case, let \(M\) be the intersection of the line \(FB\) (or \(A_0B\) in the case \(\mu=0\)) with the line \(\xi=0\), and \(N\) the intersection of the line \(AC\) with the line \(\xi=0\).

We now denote by \(A'\) \((x=p', y=q')\), \emph{first}, if \(J\) is a lattice point, this lattice point; \emph{second}, if no lattice point \NFolio{MK15}{99}falls at \(J\) and \(M\) is nearer to \(O\) than \(N\) is, so that \(OM<ON\), the lattice point \(B\); \emph{third}, if no lattice point falls at \(J\) and \(OM\geqq ON\), the lattice point \(C\). Since \(A'\) lies on \(Y=1\), we have \(pq'-qp'=\varepsilon=\pm 1\) in each case. We can then put \(\xi=\varepsilon'\lambda'\), \(\eta=\mu'\) for \(A'\), with \(\lambda'=0\) in the first case, \(\varepsilon'=-\varepsilon\), \(\lambda'>0\) in the second, and \(\varepsilon'=\varepsilon\), \(\lambda'>0\) in the third; in every case we also have \(\lambda'<\lambda\), \(\mu'>\mu\). In the first case we will take \(\varepsilon'=-\varepsilon\) as well. Here we will use \(\mathfrak{P}(\varrho, \sigma)\), with vertices \(RSR_0S_0\), for the particular, uniquely determined parallelogram with \(\xi=0\), \(\eta=0\) as diagonals whose boundary contains both \(A\) and \(A'\). Its vertex \(S(\xi=0, \eta=\sigma)\) falls at \(J\) in the first case, at \(M\) in the second, and at \(N\) in the third. We can now show that in each case this parallelogram \(\mathfrak{P}(\varrho, \sigma)\) contains no lattice point other than \(O\) in its interior, and that \(A'\) is not the midpoint of a side. By the considerations in \Go{en-10-s1}{§ 1} it follows that \(\lambda'\mu'<\frac{1}{2}\); and since we also have \(\lambda>\lambda'\geqq 0\), the lattice point \(p'\), \(q'\) will indeed have the properties required in \Go{en-10-tII}{Theorem II}. We now distinguish the three cases just mentioned:

If, \emph{first}, \(J\) is a lattice point, so that \(A'=J\), the parallelogram \(\mathfrak{P}(\varrho, \sigma)\) reaches the line \(Y=1\) only at \(J\). Thus the only lattice points it contains are \(O\) in the interior and \(A\), \(A_0\), \(J\), \(J_0\) on the boundary. In this case \(J\), \(J_0\) are the vertices \(S\), \(S_0\). Furthermore, since \(H\) lies outside this parallelogram \(\mathfrak{P}(\varrho, \sigma)\) and \(OH=AJ\), the point \(A\) is farther from \(S\) than is the midpoint \(\xi=\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) of the side containing \(A\) and \(S\). Thus \(\lambda>\frac{\varrho}{2}\), \(\mu<\frac{\sigma}{2}\). On the other hand, \(\lambda'=0<\frac{\varrho}{2}\), \(\mu'=\sigma>\frac{\sigma}{2}\). --- Note also that here we must have \(\mu>0\). For if \(\mu=0\), so that \(A\) too were a vertex of \(\mathfrak{P}(\varrho, \sigma)\), this parallelogram would have lattice points at all four vertices. Then by \Go{en-10-s1}{§ 1}, 3. the form \(\xi\eta\) in the variables \(x\), \(y\) would be equivalent to the form \(XY\) in the variables \(X\), \(Y\).

We now pursue the assumption that \(J\) is not a lattice point. Let \(G\) denote the intersection of the line \(FB\) with the line \(Y=0\); in the case \(\mu>0\) this point lies on \(A_0O\) extended beyond \(A_0\), while in the case \(\mu=0\) it coincides with \(A_0\). From the two similar triangles \(GOM\) and \(BJM\) on the one hand, and the two similar triangles \(OAN\) and \(JCN\) on the other, we get the proportions
\[\EqKey{en-eq-425-1}\frac{JM}{OJ+JM}=\frac{BJ}{GO}, \quad \frac{JN}{OJ+JN}=\frac{JC}{OA}. \tag{1}\]

\NFolio{MK15}{100}The \emph{second} of the cases above, \(A'=B\), occurs when \(J\) is not a lattice point and \(OM<ON\). Fig. 3 is drawn specifically for this case. Then \(FBM\) (\(A_0BM\) for \(\mu=0\)) determines a side of \(\mathfrak{P}(\varrho, \sigma)\). Here we always have \(Y<2\) at \(M\). For either \(BJ<JC\), in which case \(BJ+JC=A_0O\) gives \(BJ<\frac{1}{2}A_0O\leqq\frac{1}{2}GO\), and \Go{en-eq-425-1}{(1)} gives \(JM<OJ\). Or, if \(BJ\geqq JC\), then \(BJ+JC=OA\) gives \(JC\leqq\frac{1}{2}OA\), and the second relation in \Go{en-eq-425-1}{(1)} gives \(JN\leqq OJ\), so all the more do we have \(JM<OJ\). Thus in either case \(OM<2OJ\), which is just to say that \(Y<2\) at \(M\).

The parallelogram \(\mathfrak{P}(\varrho, \sigma)\) therefore lies entirely in the region \(-2<Y<2\). On the line \(Y=1\) it contains a segment with \(B\) as one endpoint and a point between \(J\) and \(C\) as the other; on the line \(Y=0\) it contains the segment \(A_0OA\). Thus the only lattice points in it are \(O\) in the interior and \(A\), \(A_0\), \(B\), \(B_0\) on the boundary. Furthermore, since \(BC=OA\), and since the segment \(BC\) enters the interior of \(\mathfrak{P}(\varrho, \sigma)\) at \(B\) but \(C\) lies outside it, \(B\) is \emph{nearer} to \(S(=M)\) than is the midpoint \(\xi=-\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) of the side of \(\mathfrak{P}(\varrho, \sigma)\) containing \(B\) and \(S\). Thus \(\lambda'<\frac{\varrho}{2}\), \(\mu'>\frac{\sigma}{2}\). For the same reason, on the other side, \(A\) is \emph{farther} from the vertex \(S(=M)\) than is the midpoint \(\xi=\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) of the side of \(\mathfrak{P}(\varrho, \sigma)\) containing \(A\) and \(S\), and hence \(\lambda>\frac{\varrho}{2}\), \(\mu<\frac{\sigma}{2}\).

We note the following about finding the lattice point \(A'\) in these first two cases. For \(A'\) we have \(\xi=-\varepsilon\lambda'\), \(\eta=\mu'\) and \(0\leqq\lambda'<\lambda\); on the other hand, \(\overline{X}=g\), \(Y=1\), where \(g\) is an integer, and then \(p'=r+gp\), \(q'=s+gq\). Now \(-\varepsilon\lambda'=\varepsilon(\overline{\lambda}+g\lambda)\), so we require \(0\leqq-\overline{\lambda}-g\lambda<\lambda\) or \(0\leqq-\frac{\overline{\lambda}}{\lambda}-g<1\). Thus \(g\) is the greatest integer contained in \(-\frac{\overline{\lambda}}{\lambda}\):
\[g=\left[-\frac{\overline{\lambda}}{\lambda}\right].\]

The relation \(Y=1\) for \(A'\) is equivalent to \(\lambda\mu'+\mu\lambda'=1\). If \(-\frac{\overline{\lambda}}{\lambda}\) is exactly an integer, then \(\lambda'=0\), \(A'=J\). Otherwise \(\lambda'>0\), and the point \(M\) on the line \(FB\) (\(A_0B\) for \(\mu=0\)) is determined by \(\xi=0\), \(\frac{\eta-\mu'}{\xi+\varepsilon\lambda'}=\frac{\eta-\mu}{\xi+\varepsilon\lambda}\), so that for \(M\) we have \(\eta(\lambda-\lambda')=\lambda\mu'-\mu\lambda'=2\lambda\mu'-1\). The point \(N\) on the line \(AC\), on the other hand, \NFolio{MK15}{101}since \(C\) here corresponds to the values \(\xi=-\varepsilon\lambda'+\varepsilon\lambda\), \(\eta=\mu'+\mu\), is determined by \(\xi=0\), \(\frac{\eta-\mu'-\mu}{\xi+\varepsilon\lambda'-\varepsilon\lambda}=\frac{\eta-\mu}{\xi-\varepsilon\lambda}\), so that for \(N\) we have \(\eta\lambda'=\lambda\mu'+\mu\lambda'=1\). The relation \(OM<ON\) thus comes down to \(\frac{2\lambda\mu'-1}{\lambda-\lambda'}<\frac{1}{\lambda'}\), that is, since \(\lambda>0\), to \(2\lambda'\mu'<1\).

Finally, as the \emph{third} case, let \(J\) not be a lattice point and let \(OM\geqq ON\). The point \(C\) must then serve as \(A'(\xi=\varepsilon'\lambda', \eta=\mu')\), so that \(\varepsilon'=\varepsilon\). For \(B\) we then have \(\xi=-\varepsilon(\lambda-\lambda')\), \(\eta=\mu'-\mu\); so first of all \(\mu'-\mu>\mu\). By the calculation just made, the relation \(OM\geqq ON\) here comes down to \(2(\lambda-\lambda')(\mu'-\mu)\geqq 1\).

First let \(OM>ON\). Since \(GO\geqq OA\), it follows from \(JM>JN\) by \Go{en-eq-425-1}{(1)} that \(BJ>JC\). This relation is equivalent here to \(\lambda-\lambda'>\lambda'\). Since \(BJ+JC=OA\), we then have \(JC<\frac{1}{2}OA\), and hence by \Go{en-eq-425-1}{(1)}, \(JN<OJ\). Thus at \(N\) we certainly have \(Y<2\). The parallelogram \(\mathfrak{P}(\varrho, \sigma)\) therefore does not reach \(Y=2\). On the line \(Y=1\) it contains a segment with one endpoint between \(B\) and \(J\) and the other at \(C\); on the line \(Y=0\) it contains the segment \(A_0OA\). Thus it contains no lattice point other than \(O\) and \(A\), \(A_0\), \(C\), \(C_0\). Furthermore, since \(B\) lies outside this parallelogram and \(AC=OB\), the segment \(AC\) is longer than half the side of \(\mathfrak{P}(\varrho, \sigma)\) containing \(A\) and \(C\). Thus \(C\) is nearer to \(S(=N)\), and \(A\) farther from \(S\), than is the midpoint \(\xi=\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) of that side; so \(\lambda'<\frac{\varrho}{2}<\lambda\), \(\mu'>\frac{\sigma}{2}>\mu\).

Now let \(OM=ON\), so that \(M\) coincides with \(N\). If we assume also that \(\mu>0\), so that \(A\) is not a vertex of \(\mathfrak{P}(\varrho, \sigma)\), then \(GO>A_0O\), and hence again \(BJ>JC\), \(\lambda-\lambda'>\lambda'\). All the preceding considerations apply, except that besides \(A\), \(A_0\), \(C\), \(C_0\), the lattice points \(B\) and \(B_0\) also lie on the boundary of \(\mathfrak{P}(\varrho, \sigma)\). Since \(OB\) is parallel to \(AC\), the point \(B\) is now the midpoint of a side of \(\mathfrak{P}(\varrho, \sigma)\), so that \(\lambda-\lambda'=\frac{\varrho}{2}\), \(\mu'-\mu=\frac{\sigma}{2}\). By contrast, since \(OB=AC\) and neither \(A\) nor \(C\) is a vertex of \(\mathfrak{P}(\varrho, \sigma)\), neither \(C\) nor \(A\) is the midpoint of a side; we again have \(\lambda'<\frac{\varrho}{2}<\lambda\), \(\mu'>\frac{\sigma}{2}>\mu\).

Finally, if \(OM=ON\) \emph{and in addition} \(\mu=0\), then \(A_0OA\) is a diagonal of \(\mathfrak{P}(\varrho, \sigma)\) and \(G\) coincides with \(A_0\). It follows that \(BJ=JC=\frac{1}{2}OA\), so that \(\lambda-\lambda'=\lambda'\), and further that \(JN=OJ\), \(CN=AC=OB\). Under these circumstances \(\mathfrak{P}(\varrho, \sigma)\) reaches just as far as \(Y=2\) at its vertex \(S\). \NFolio{MK15}{102}It again contains no lattice point other than \(O\) in its interior, but now not only \(B\) but also \(C\) is the midpoint of a side. For both \(B\) and \(C\) we then have \(|\xi\eta|=\frac{1}{2}\). This would be the case in which \(\xi\eta\) turns out to be equivalent to the form \(\frac{1}{2}(X^2-Y^2)\), a case we ruled out at the start.

The considerations in \Go{en-10-s1}{§ 1} now show that in every case the lattice point \(A'\) meets the requirements of \Go{en-10-tII}{Theorem II}. At the same time, the following \Sp{rule} has emerged for finding this lattice point \(x=p'\), \(y=q'\) from the lattice point \(A\):

\emph{Let \(g\) be the greatest integer contained in \(-\frac{\overline{\lambda}}{\lambda}\), and put \(h=g\) or \(h=g+1\) according as}
\[(-\overline{\lambda}-\lambda g)(\overline{\mu}+\mu g)<\text{ or }\geqq\frac{1}{2}.\]
\emph{Then \(p'=r+ph\), \(q'=s+qh\).}

2. Let us vary the parameters \(\varrho\), \(\sigma\) of the parallelogram \(\mathfrak{P}(\varrho, \sigma)\) considered in 1. by decreasing \(\sigma\), so that \(S\) and \(S_0\) move closer to \(O\), while the sides continue to pass through \(A\), \(A_0\) (and \(F\), \(F_0\)). As long as the decrease in \(\sigma\) does not reach a certain limit, we get a new parallelogram with \(\xi=0\), \(\eta=0\) as diagonals, which clearly contains no lattice points other than \(A_0\), \(O\), \(A\). This gives the following theorem:

\SecKey{10-tIII}\Sp{Theorem III.} \emph{If a lattice point \(x=p\), \(y=q\) is such that \(p\), \(q\) are relatively prime and \(|\xi\eta|<\frac{1}{2}\), we can always construct parallelograms}
\[\left|\frac{\xi}{\varrho}\right|+\left|\frac{\eta}{\sigma}\right|\leqq 1\]
\emph{that have the lattice point on their boundary and contain no lattice points at all apart from the three points \(x, y=p, q\); \(0, 0\); \(-p, -q\).}

If, on the other hand, a parallelogram of the kind described here exists for a lattice point \(x=p\), \(y=q\), the proof of \Go{en-10-tI}{Theorem I} shows that, conversely, \(p\), \(q\) are always relatively prime and that \(|\xi\eta|<\frac{1}{2}\) for them.

On the basis of \Go{en-10-tIII}{Theorem III}, we prove the following important \Sp{corollary} about the relation between the two lattice points denoted by \(A\) and \(A'\) in 1.:

\emph{There can be no lattice point \(x\), \(y\) distinct from \(A\), \(A_0\), \(A'\), \(A_0'\),} \NFolio{MK15}{103}\emph{for which \(x\), \(y\) are again relatively prime and \(|\xi\eta|<\frac{1}{2}\) again holds, but for which \(\lambda\geqq|\xi|\geqq\lambda'\).}

\Sp{Proof.} Suppose that there is a lattice point \(A^*\) of the kind described, and that for it \(|\xi|=\lambda^*\), \(|\eta|=\mu^*\). We denote (Fig. 4) the point \(\xi=\lambda\), \(\eta=\mu\) by \(E\), the point \(\xi=\lambda'\), \(\eta=\mu'\) by \(E'\), and the intersections of the line \(EE'\) with \(\eta=0\) and \(\xi=0\) by \(R\) and \(S\); further, we denote the point \(\xi=\lambda\), \(\eta=0\) by \(L\), the point \(\xi=\lambda'\), \(\eta=0\) by \(L'\), and finally the point \(\xi=\lambda^*\), \(\eta=\mu^*\) by \(E^*\). Under our hypotheses, \Go{en-10-tIII}{Theorem III} says that it must be possible to construct a parallelogram \(\mathfrak{P}(\varrho^*, \sigma^*)\) with \(\xi=0\), \(\eta=0\) as diagonals, whose boundary contains \(A^*\), but which contains neither \(A\) nor \(A'\). If \(R^*\), \(S^*\) are the vertices \(\xi=\varrho^*\), \(\eta=0\) and \(\xi=0\), \(\eta=\sigma^*\) of this parallelogram, then the segment \(R^*S^*\) contains \(E^*\), but neither \(E\) nor \(E'\) can belong to the triangle \(OR^*S^*\). Now, by hypothesis \(E^*\) lies in the strip \(\lambda'\leqq\xi\leqq\lambda\) and also satisfies \(\eta\geqq 0\). Thus \(E^*\) would have to lie in the quadrilateral \(L'LEE'\) without lying on its side \(EE'\). But \(O\) is the only lattice point in the interior of the parallelogram \(RSR_0S_0\), so \(E^*\) cannot lie in \(L'LEE'\) with the segment \(EE'\) excluded. A lattice point such as the one we supposed \(A^*\) to be cannot therefore exist.

\Figs{\OneFig{MK15_103.4}{4}}
In the same way it is clear that there can be no lattice point distinct from \(A\), \(A_0\), \(A'\), \(A_0'\) for which \(x\), \(y\) are again relatively prime and \(|\xi\eta|<\frac{1}{2}\) again holds, but for which \(\mu\leqq|\eta|\leqq\mu'\).

3. The substitution taken from \(A\) and \(A'\),
\[x=pX+p'Y, \quad y=qX+q'Y, \tag*{\(T\))}\]
whose determinant is \(pq'-qp'=\pm 1\), takes the form \(\xi\eta\) to an equivalent form
\[\varphi X^2+\chi XY+\psi Y^2=(\varepsilon\lambda X+\varepsilon'\lambda'Y)(\mu X+\mu'Y).\]

First we get the equation \(\chi^2-4\varphi\psi=1\).

Next, \(\varphi=\varepsilon\lambda\mu\), \(\psi=\varepsilon'\lambda'\mu'\), and we have \(|\varphi|<\frac{1}{2}\), \(|\psi|<\frac{1}{2}\). Further, when \(\varepsilon'=-\varepsilon\), we have \(\lambda\mu'+\mu\lambda'=1\), \(\lambda>\lambda'\geqq 0\), \(\mu'>\mu\geqq 0\) and \(\chi=\varepsilon(\lambda\mu'-\mu\lambda')=\varepsilon(1-2\mu\lambda')\); so in this case \(0<\varepsilon\chi\leqq 1\). If, on the other hand, \(\varepsilon'=\varepsilon\), we have \(\lambda\mu'-\mu\lambda'=1\), \(\lambda>2\lambda'>0\), \(\mu'>2\mu\geqq 0\) \NFolio{MK15}{104}and \(\chi=\varepsilon(\lambda\mu'+\mu\lambda')=\varepsilon(1+2\mu\lambda')\); since here \(2\mu\lambda'<\mu'\lambda'<\frac{1}{2}\), it follows that \(1\leqq\varepsilon\chi<\frac{3}{2}\). The relation \((\lambda-\lambda')(\mu'-\mu)\geqq\frac{1}{2}\), which holds in this second case, gives \(\varepsilon(\chi-\varphi-\psi)\geqq\frac{1}{2}\). --- The signs \(\varepsilon\) and \(\varepsilon'\) can thus be read from the value of \(\chi\) alone, except precisely when \(\chi=\pm 1\) (so that \(\varphi=0\) or \(\psi=0\)).

Since \(pq'-qp'=\pm 1\) already shows that \(p\) and \(q\) are relatively prime and that \(p'\) and \(q'\) are relatively prime, the particular circumstances that hold here for the two lattice points \(A(\xi=\varepsilon\lambda, \eta=\mu)\) and \(A'(\xi=\varepsilon'\lambda', \eta=\mu')\) are fully summed up by the relations \(\lambda>0\); \(\mu>0\), \(\varepsilon=\pm 1\) or \(\mu=0\), \(\varepsilon=1\); \(pq'-qp'=\varepsilon\); and further \emph{either}
\[\varepsilon'=-\varepsilon, \quad \lambda>\lambda'\geqq 0, \quad \lambda\mu<\frac{1}{2}, \quad \lambda'\mu'<\frac{1}{2}\]
\emph{or}
\[\varepsilon'=\varepsilon, \quad \lambda>\lambda'>0, \quad \lambda\mu<\frac{1}{2}, \quad (\lambda-\lambda')(\mu'-\mu)\geqq\frac{1}{2}.\]

One further point to note is that in this second set of conditions, for \(\varepsilon'=\varepsilon\), the inequality \(\lambda\mu<\frac{1}{2}\) is a consequence of the other inequalities. For here \(\lambda\mu'-\lambda'\mu=1\). From
\[(\lambda-\lambda')(\mu'-\mu)\geqq\frac{1}{2}\]
and \(\lambda>\lambda'\) it follows first of all that \(\mu'>\mu\); the former inequality can then be replaced by
\[\lambda\mu'+\lambda'\mu-\lambda\mu-\lambda'\mu'\geqq\frac{1}{2}(\lambda\mu'-\lambda'\mu),\]
that is,
\[\frac{1}{2}\lambda\mu'+\frac{3}{2}\lambda'\mu-\lambda\mu-\lambda'\mu'\geqq 0,\]
or
\[\frac{1}{2}(\lambda-\lambda')(\mu'-2\mu)\geqq\frac{1}{2}\lambda'(\mu'-\mu).\]
It follows that \(\mu'-2\mu>0\). If we now replace \(\lambda\mu'\) here by \(1+\lambda'\mu\), we finally get
\[\frac{1}{2}+2\lambda'\mu\geqq\lambda\mu+\lambda'\mu', \quad \text{hence} \quad \frac{1}{2}\geqq\lambda\mu+\lambda'(\mu'-2\mu),\]
and from this we see that indeed \(\frac{1}{2}>\lambda\mu\).

\NFolio{MK15}{105}\Head{\SecKey{10-s3}§ 3.}
If we bring together the results of \Go{en-10-s1}{§ 1} and \Go{en-10-s2}{§ 2} and add the theorems that follow when we interchange the roles of \(\xi\) and \(\eta\), replacing \(\xi\), \(\eta\) by \(\eta\), \(-\xi\), we arrive at the following theorem:

\SecKey{10-tIV}\Sp{Theorem IV.} \emph{Let \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) be two linear forms with arbitrary real coefficients and determinant \(\alpha\delta-\beta\gamma=1\); suppose, however, that the form \(\xi\eta\) in \(x\), \(y\) is not equivalent to the form \(XY\) or to the form \(\frac{1}{2}(X^2-Y^2)\) in \(X\), \(Y\). Then all systems of integers \(x\), \(y\) for which \(x\), \(y\) are relatively prime and \(|\xi\eta|<\frac{1}{2}\), with either \(\eta>0\) or \(\eta=0\), \(\xi>0\), can be arranged in a sequence in order of increasing \(\eta\). They are then also in order of decreasing \(|\xi|\).}

\emph{For every two successive systems \(x=p\), \(y=q\) and \(x=p'\), \(y=q'\) in the sequence, we always have}
\[pq'-qp'=\pm 1.\]

\emph{The sequence has a definite first system, for which \(\eta=0\), \(\xi>0\), and hence \(\frac{x}{\delta}=\frac{y}{-\gamma}\) with common ratio \(>0\), if \(\frac{\delta}{-\gamma}\) is rational; it has a definite last system, for which \(\xi=0\), \(\eta>0\), and hence \(\frac{x}{-\beta}=\frac{y}{\alpha}\) with common ratio \(>0\), if \(\frac{-\beta}{\alpha}\) is rational. It has no first system if \(\frac{\delta}{-\gamma}\) is irrational, and no last system if \(\frac{-\beta}{\alpha}\) is irrational; it is unbounded in both directions if both \(\frac{\delta}{-\gamma}\) and \(\frac{-\beta}{\alpha}\) are irrational.}

\emph{If the sequence has no last system, then as it proceeds \(|\xi|\) tends to zero and \(\eta\) increases beyond every bound; if it has no first system, then on taking its systems in reverse order \(|\xi|\) increases beyond every bound and \(\eta\) tends to zero.}

This last fact follows because only finitely many systems of the sequence can have \(|\xi|\) or \(\eta\) between given positive bounds. For if, say, \(\varrho_1\geqq|\xi|\geqq\varrho_0>0\), then \(|\xi\eta|<\frac{1}{2}\) and \(|\xi|\geqq\varrho_0\) also give \(|\eta|<\frac{1}{2\varrho_0}\); but a parallelogram \(|\xi|\leqq\varrho_1\), \(|\eta|\leqq\frac{1}{2\varrho_0}\) always contains only finitely many lattice points \(x\), \(y\).

The sequence of lattice points \(x\), \(y\) under consideration, arranged in order of increasing \(\eta\), will be called the \emph{chain for} the forms \(\xi\), \(\eta\). \NFolio{MK15}{106}A single lattice point \(x=p\), \(y=q\) in it will be called a \emph{link}, and the substitution formed from two successive links \(x=p\), \(y=q\) and \(x=p'\), \(y=q'\),
\[x=pX+p'Y, \quad y=qX+q'Y,\]
will be called a \emph{substitution of the chain}.

We denote the successive links by
\[p_i, q_i \quad (i=\cdots-2, -1, 0, 1, 2, \cdots),\]
assigning the index 0 to the \emph{first} link if there is one, and otherwise to an arbitrarily chosen link. For \(x=p_i\), \(y=q_i\) we put \(\xi=\varepsilon_i\lambda_i\), \(\eta=\mu_i\), with \(\mu_i\geqq 0\), \(\lambda_i\geqq 0\), \(\varepsilon_i=\pm 1\). We also write in general, wherever the indices apply,
\[\frac{\varepsilon_i}{\varepsilon_{i-1}}=\vartheta_i.\]
If there is a first link, then \(\varepsilon_0=1\). If there is a last index \(i=w\), so that \(\lambda_w=0\), we take \(\vartheta_w=-1\). We denote the substitution
\[x=p_{i-1}X_i+p_iY_i, \quad y=q_{i-1}X_i+q_iY_i,\]
or in short \(\begin{pmatrix} p_{i-1}, & p_i \\ q_{i-1}, & q_i \end{pmatrix}\), by \(T_i\).

We then have in general
\[\lambda_{i-1}>\lambda_i, \quad \mu_{i-1}<\mu_i,\]
and further
\[\EqKey{en-eq-458-1}\lambda_{i-1}\mu_i-\vartheta_i\mu_{i-1}\lambda_i=1, \quad p_{i-1}q_i-q_{i-1}p_i=\varepsilon_{i-1}. \tag{1}\]

The rule developed at the end of \Go{en-10-s2}{§ 2}, 1, which lets us derive the next link from any given link, gives a simple relation between three successive links: \(p_{i-1}\), \(q_{i-1}\); \(p_i\), \(q_i\); \(p_{i+1}\), \(q_{i+1}\). We can identify \(p_i\), \(q_i\) with the lattice point \(p\), \(q\) (\(\varepsilon_i\) with \(\varepsilon\), \(\lambda_i\) with \(\lambda\)) and \(p_{i+1}\), \(q_{i+1}\) with \(p'\), \(q'\) from \Go{en-10-s2}{§ 2}. For the numbers \(r\), \(s\) there, which must satisfy \(p_is-q_ir=\varepsilon_i\), we can then use \Go{en-eq-458-1}{(1)} to put \(s=-\vartheta_iq_{i-1}\), \(r=-\vartheta_ip_{i-1}\), and this gives
\[\xi=\varepsilon_i\overline{\lambda}=-\vartheta_i\varepsilon_{i-1}\lambda_{i-1}.\]
So \(\overline{\lambda}\) is to be replaced by \(-\lambda_{i-1}\). This gives the following \emph{rule:}

\emph{Let \(g_i\) be the greatest integer contained in \(\frac{\lambda_{i-1}}{\lambda_i}\) and put \(h_i=g_i\) or \(=g_i+1\) according as} \NFolio{MK15}{107}\[(\lambda_{i-1}-g_i\lambda_i)(g_i\mu_i-\vartheta_i\mu_{i-1})<\text{ \emph{or} }\geqq\frac{1}{2};\]
\emph{then}
\[p_{i+1}=-\vartheta_ip_{i-1}+h_ip_i, \quad q_{i+1}=-\vartheta_iq_{i-1}+h_iq_i,\]
\emph{and moreover \(\vartheta_{i+1}=-1\) in the first case and \(=1\) in the second.}

This gives
\[\EqKey{en-eq-461-2}\begin{aligned} & \begin{pmatrix} p_{i-1}, & p_i \\ q_{i-1}, & q_i \end{pmatrix}\begin{pmatrix} 0, & -\vartheta_i \\ 1, & h_i \end{pmatrix}=\begin{pmatrix} p_i, & p_{i+1} \\ q_i, & q_{i+1} \end{pmatrix}, \\ & \begin{pmatrix} \varepsilon_{i-1}\lambda_{i-1}, & \varepsilon_i\lambda_i \\ \mu_{i-1}, & \mu_i \end{pmatrix}\begin{pmatrix} 0, & -\vartheta_i \\ 1, & h_i \end{pmatrix}=\begin{pmatrix} \varepsilon_i\lambda_i, & \varepsilon_{i+1}\lambda_{i+1} \\ \mu_i, & \mu_{i+1} \end{pmatrix}. \end{aligned} \tag{2}\]
Thus
\[\begin{aligned} p_{i-1}X_i+p_iY_i&=p_iX_{i+1}+p_{i+1}Y_{i+1}, \\ q_{i-1}X_i+q_iY_i&=q_iX_{i+1}+q_{i+1}Y_{i+1} \end{aligned}\]
by virtue of
\[X_i=-\vartheta_iY_{i+1}, \quad Y_i=X_{i+1}+h_iY_{i+1}.\]

If we put \(-\frac{X_i}{Y_i}=t_i\) in general, it follows that
\[\EqKey{en-eq-462-3}\frac{-p_{i-1}t_i+p_i}{-q_{i-1}t_i+q_i}=\frac{-p_it_{i+1}+p_{i+1}}{-q_it_{i+1}+q_{i+1}}, \tag{3}\]
while
\[\EqKey{en-eq-462-4}t_i=\frac{\vartheta_i}{h_i-t_{i+1}}. \tag{4}\]
Note that the numerator and denominator on the right of \Go{en-eq-462-3}{(3)} are precisely the expressions that appear as the numerators of the two quotients when the numerator and denominator on the left are each rewritten in the natural way as a quotient of two polynomials in \(t_{i+1}\). From \Go{en-eq-462-3}{(3)} and \Go{en-eq-462-4}{(4)} we get at once, more generally,
\[\EqKey{en-eq-462-5}\frac{-p_{i-1}t_i+p_i}{-q_{i-1}t_i+q_i}=\frac{-p_{k-1}t_k+p_k}{-q_{k-1}t_k+q_k}, \quad i<k \tag{5}\]
if
\[\EqKey{en-eq-462-6}t_i=\frac{\vartheta_i}{h_i-\frac{\vartheta_{i+1}}{h_{i+1}-\ddots-\frac{\vartheta_{k-1}}{h_{k-1}-t_k}}}. \tag{6}\]
The same observation applies to how the numerator and denominator on the right of \Go{en-eq-462-5}{(5)} arise from the numerator and denominator on the left as it did for relations \Go{en-eq-462-3}{(3)} and \Go{en-eq-462-4}{(4)}.

Like \(\xi\), \(\eta\), the forms \(\eta\), \(-\xi\) have determinant 1. The chain for \(\eta\), \(-\xi\) is essentially the chain for \(\xi\), \(\eta\) in reverse. If \(p_i\), \(q_i\) run through the lattice points of the chain for \(\xi\), \(\eta\) in reverse order, \NFolio{MK15}{108}that is, with the indices \(i\) decreasing, then the systems \(x=-\varepsilon_ip_i\), \(y=-\varepsilon_iq_i\) (for which \(-\xi\geqq 0\)) are the links of the chain for \(\eta\), \(-\xi\). As for how this latter chain proceeds, note the following relation, which follows from \Go{en-eq-461-2}{(2)}:
\[\EqKey{en-eq-463-7}\begin{pmatrix} -\varepsilon_{i+1}p_{i+1}, & -\varepsilon_ip_i \\ -\varepsilon_{i+1}q_{i+1}, & -\varepsilon_iq_i \end{pmatrix}\begin{pmatrix} 0, & -\vartheta_{i+1} \\ 1, & h_i \end{pmatrix}=\begin{pmatrix} -\varepsilon_ip_i, & -\varepsilon_{i-1}p_{i-1} \\ -\varepsilon_iq_i, & -\varepsilon_{i-1}q_{i-1} \end{pmatrix}. \tag{7}\]

\Head{\SecKey{10-s4}§ 4.}
The following theorem builds on the theorems in \Go{en-10-s2}{§ 2}:

\SecKey{10-tV}\Sp{Theorem V.} \emph{If \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) are two linear forms with arbitrary real coefficients and determinant \(\alpha\delta-\beta\gamma=1\), and \(\xi_0\), \(\eta_0\) are any two given real quantities, then there are always integers \(x\), \(y\) for which}
\[|(\xi-\xi_0)(\eta-\eta_0)|\leqq\frac{1}{4}.\]

\Sp{Proof.} Let us first consider the cases in which there is an integral substitution with determinant \(\pm 1\) that takes the form \(\xi\eta\) in the variables \(x\), \(y\) to the form \(XY\) or to the form \(\frac{1}{2}(X^2-Y^2)\) in the new variables \(X\), \(Y\). Let the system of values \(\xi=\xi_0\), \(\eta=\eta_0\) correspond to the system \(X=X_0\), \(Y=Y_0\); the substitution then gives
\[(\xi-\xi_0)(\eta-\eta_0)=(X-X_0)(Y-Y_0), \text{ respectively }=\frac{1}{2}((X-X_0)^2-(Y-Y_0)^2).\]
If we now choose integers \(X\) and \(Y\) so that \(|X-X_0|\leqq\frac{1}{2}\), \(|(Y-Y_0)|\leqq\frac{1}{2}\), then in the first case, where \(\xi\eta\) is equivalent to \(XY\), we have \(|(\xi-\xi_0)(\eta-\eta_0)|\leqq\frac{1}{4}\). Note that equality really does occur here under certain circumstances, namely when both \(X_0\) and \(Y_0\) are integers plus \(\frac{1}{2}\). --- In the second case, where \(\xi\eta\) is equivalent to \(\frac{1}{2}(X^2-Y^2)\), we get even \(|(\xi-\xi_0)(\eta-\eta_0)|\leqq\frac{1}{8}\).

We now rule out the cases in which \(\xi\eta\) is equivalent to \(XY\) or to \(\frac{1}{2}(X^2-Y^2)\).

Consider any substitution
\[x=pX+p'Y, \quad y=qX+q'Y\]
\NFolio{MK15}{109}of the chain for \(\xi\), \(\eta\). We denote the lattice point \(p\), \(q\) by \(A\), and the lattice point \(p'\), \(q'\) by \(A'\). By \Go{en-10-s2}{§ 2} we have a uniquely determined parallelogram \(RSR_0S_0\), or \(\mathfrak{P}(\varrho, \sigma)\): \(\left|\frac{\xi}{\varrho}\right|+\left|\frac{\eta}{\sigma}\right|\leqq 1\), whose boundary contains both \(A\) and \(A'\). For a clearer picture, let us interpret the coordinates \(x\), \(y\) in the plane of the drawing in such a way that this parallelogram \(\mathfrak{P}(\varrho, \sigma)\) becomes a \emph{square} in the ordinary sense. For \(p\), \(q\) let \(\xi=\varepsilon\lambda\), \(\eta=\mu\), \((\lambda\geqq 0, \mu\geqq 0, \varepsilon=\pm 1)\), and for \(p'\), \(q'\) let \(\xi=\varepsilon'\lambda'\), \(\eta=\mu'\), \((\lambda'\geqq 0, \mu'\geqq 0, \varepsilon'=\pm 1)\). We must now examine separately the two cases \(\varepsilon'=-\varepsilon\) and \(\varepsilon'=\varepsilon\), which we distinguished in \Go{en-10-s2}{§ 2} as well.

1°. First let \(\varepsilon'=-\varepsilon\) and \(\lambda>\lambda'\geqq 0\), \(\mu'>\mu\geqq 0\). We cannot have both \(\mu=0\) and \(\lambda'=0\), since \(\xi\eta\) is not to be equivalent to \(XY\). Let \(M\) be the side midpoint \(\xi=\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) and \(M'\) the side midpoint \(\xi=-\frac{\varepsilon\varrho}{2}\), \(\eta=\frac{\sigma}{2}\) in \(\mathfrak{P}(\varrho, \sigma)\). From the remarks in \Go{en-10-s2}{§ 2}, \(A\) and \(A'\) lie on the boundary of \(\mathfrak{P}(\varrho, \sigma)\) in such a way that, going around it in one direction, we encounter \(A\), \(M\), \((S)\), \(A'\), \(M'\), \(A_0\), \(M_0\), \((S_0)\), \(A_0'\), \(M_0'\) in succession (see Fig. 5; so as not to complicate the figure, the sides of \(\mathfrak{P}(\varrho, \sigma)\) are not drawn in it). The point \(A\) is distinct from \(M\), and \(A'\) from \(M'\).

Since we can interchange the roles of \(\xi\) and \(\eta\), using \(\eta\), \(-\xi\) in place of \(\xi\), \(\eta\), we may also assume that \(\lambda'\mu'\geqq\lambda\mu\) (since we cannot have both \(\lambda'=0\) and \(\mu=0\), we then certainly have \(\lambda'>0\), so that \(A'\) is distinct from \(S\)). Now on each side of the square \(\mathfrak{P}(\varrho, \sigma)\) the value of \(\left|\frac{\xi\eta}{\varrho\sigma}\right|\) always decreases from the midpoint of the side toward its ends, and takes the same value on all four sides at the same \emph{distance} from the midpoint, distance being taken in the ordinary sense. Our assumption therefore comes down to requiring \(A'M'\leqq AM\).

Next we construct the square \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\), whose vertices on \(\eta=0\), \(\xi=0\) are half as far from \(O\) as \(R\), \(R_0\), \(S\), \(S_0\). The boundary of \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) contains the points \(X=\pm\frac{1}{2}\), \(Y=0\) and \(X=0\), \(Y=\pm\frac{1}{2}\). If we now center at each lattice point a square equal to \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) and with sides parallel to it, we get the squares outlined in solid lines in Fig. 5. The individual lattice points in this figure are marked by their coordinates \(X\), \(Y\). \NFolio{MK15}{110}The first square \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\), about the origin, touches the squares centered at \(A\), \(A'\), \(A_0\), \(A_0'\) along parts of its sides, while it does not meet any of the other squares. Clearly, then, no two of these squares overlap, and between them they leave equal, parallel rectangular gaps centered at the points \(X+\frac{1}{2}\), \(Y+\frac{1}{2}\) with integer \(X\), \(Y\).

For example, let \(GHJK\) be the rectangular gap with center \(X=\frac{1}{2}\), \(Y=\frac{1}{2}\), or \(L\), so that the sides \(GH\), \(HJ\), \(JK\), \(KG\)

\Figs{\OneFig{MK15_110.5}{5}}
\noindent abut on the squares with centers \(X, Y=0, 0\); \(1, 0\); \(1, 1\); \(0, 1\). Since \(AH\), \(M'GM\), \(A'K\) are all parallel to the line \(\eta=0\), we have \(GH=MA\leqq MS\) and \(GK=M'A'<M'S\), so that \(GH\geqq GK\), and moreover \(\frac{1}{2}RS\geqq GH\), \(\frac{1}{2}RS>GK\) (note that \(A'\) does not fall at \(S\)). In each rectangular gap, therefore, one side is shorter than a side of the square \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) and the other is at most as long.

By the \Sp{area} of a figure we will mean the value of the integral \(\int\int dXdY\) over it. Since \(\alpha\delta-\beta\gamma=1\), \(pq'-qp'=\pm 1\), the area of the square \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) is then \(\frac{1}{2}\varrho\sigma\), and the area of the rectangle \(GHJK\) is \(<\frac{1}{2}\varrho\sigma\). Now \NFolio{MK15}{111}throughout the plane there corresponds to each lattice point \(X=X^*\), \(Y=Y^*\), on the one hand, a parallelogram \(-\frac{1}{2}\leqq X-X^*\leqq\frac{1}{2}\), \(-\frac{1}{2}\leqq Y-Y^*\leqq\frac{1}{2}\) of area 1, and these parallelograms fill the whole plane without gaps or overlaps. On the other hand, to each lattice point \(X^*\), \(Y^*\) there corresponds here a square with center \(X^*\), \(Y^*\) of area \(\frac{1}{2}\varrho\sigma\) and a rectangle with center \(X^*+\frac{1}{2}\), \(Y^*+\frac{1}{2}\) of a certain area \(<\frac{1}{2}\varrho\sigma\), and these squares and rectangles likewise fill the whole plane without gaps or overlaps. It follows at once that
\[\frac{1}{2}\varrho\sigma<1<2\cdot\frac{1}{2}\varrho\sigma. \tag{1}\]

Let the ratio of the distance from \(O\) to the line \(GH\) to the distance from \(L\) to that line, namely \(\frac{1}{2}M'S:\frac{1}{2}M'A'\), be \(1:\varkappa-1\); then \(1<\varkappa<2\). If we now construct the square \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\) centered at \(O\), with sides parallel to those of \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\), its boundary passes through \(L\), and the square therefore covers one half of the gap \(GHJK\) completely. If we now center at each lattice point a square equal and parallel to this square \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\), these squares of the second kind, shown with dashed outlines in Fig. 5, will certainly cover the \emph{whole} plane without leaving gaps. Thus the point specified by taking \(\xi\), \(\eta\) equal to the given values \(\xi_0\), \(\eta_0\) must lie in at least one of these squares. For the lattice point \(x\), \(y\) at the center of that square, we then have
\[\EqKey{en-eq-477-2}\left|\frac{\xi-\xi_0}{\varrho}\right|+\left|\frac{\eta-\eta_0}{\sigma}\right|\leqq\frac{\varkappa}{2}. \tag{2}\]

Of all the other squares of this second kind, only the four centered at \(A\), \(A_0\), \(A'\), \(A_0'\) enter the interior of the square \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\). The four squares themselves do not overlap at all, nor do they reach the origin \(O\). Thus we see that the totality of these squares of the second kind covers the plane in such a way that no region is covered more than \Sp{twice}, while there are still certain \(\ulcorner\lrcorner\)-shaped portions centered at the individual lattice points, and just one of these squares \NFolio{MK15}{112}covers each of them. Consequently the area of the square \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\) must be \(<2\), that is,
\[\EqKey{en-eq-478-3}\frac{1}{2}\varkappa^2\varrho\sigma<2. \tag{3}\]

Since the geometric mean of two absolute values is no greater than their arithmetic mean, \Go{en-eq-477-2}{(2)} gives
\[\left|\frac{(\xi-\xi_0)(\eta-\eta_0)}{\varrho\sigma}\right|\leqq\left(\frac{\varkappa}{4}\right)^2,\]
and from this, by \Go{en-eq-478-3}{(3)}, we get
\[|(\xi-\xi_0)(\eta-\eta_0)|<\frac{1}{4}.\]

2°. Now let \(\varepsilon'=\varepsilon\) and \(\lambda>\lambda'>0\), \(\mu'>\mu\geqq 0\). Here \(A\) and \(A'\) lie on one and the same side of \(\mathfrak{P}(\varrho, \sigma)\). Neither \(A\) nor \(A'\) falls at the midpoint of that side, and \(A\), but not \(A'\), can be a vertex. The length of that side is \(\leqq 2AA'\).

Let us now pass to the square \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) and center at each lattice point a square equal and parallel to it. These squares give the picture shown in solid outlines in Fig. 6. The lattice points there are marked by their coordinates \(X\), \(Y\). The squares do not overlap and in general again leave equal, parallel rectangular gaps between them, centered at the points \(X+\frac{1}{2}\), \(Y+\frac{1}{2}\) for integer \(X\), \(Y\). These gaps disappear only if the lattice point \(X=-1\), \(Y=1\) also falls on the boundary of \(\mathfrak{P}(\varrho, \sigma)\) (when \((\lambda-\lambda')(\mu'-\mu)=\frac{1}{2}\)). If this special case does not occur, let \(GHJK\) be the rectangular gap with center \(L\): \(X=\frac{1}{2}\), \(Y=\frac{1}{2}\), with \(GH\), \(HJ\), \(JK\), \(KG\) its sides abutting on the squares centered at \(X, Y=0, 0\); \(1, 0\); \(1, 1\); \(0, 1\). Then the side \(GK\) is equal to a side of the square \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\), and the side \(GH\) is shorter. The limiting case \(GH=GK\) would occur only if \(A\) and \(A'\) both fell at vertices of \(\mathfrak{P}(\varrho, \sigma)\), which is ruled out because \(\xi\eta\) is not to be equivalent to the form \(XY\). Now, by reasoning as in 1°, we see that the area of the square \(\mathfrak{P}\left(\frac{\varrho}{2}, \frac{\sigma}{2}\right)\) together with that of the rectangle \(GHJK\) must equal 1, so that \NFolio{MK15}{113}\[\frac{1}{2}\varrho\sigma\leqq 1<2\cdot\frac{1}{2}\varrho\sigma. \tag{1}\]
The equation \(\frac{1}{2}\varrho\sigma=1\) holds when the gaps disappear, so that \(H\) coincides with \(G\) and \(J\) with \(K\).

Let the ratio of the distance from \(A\) to the line \(HJ\) to the distance from \(L\) to that line be \(1:\varkappa-1\); then \(1\leqq\varkappa<2\).

\Figs{\OneFig{MK15_113.6}{6}}
\noindent If we now construct the square \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\), it will completely cover half of the gap with center \(X=-\frac{1}{2}\), \(Y=\frac{1}{2}\). If we then center an equal and parallel square at each lattice point, these squares will therefore certainly fill the whole plane. Thus the point specified by giving \(\xi\), \(\eta\) the values \(\xi=\xi_0\), \(\eta=\eta_0\) must lie in at least one of these squares. For the lattice point \(x\), \(y\) at the center of that square, we then have
\[\EqKey{en-eq-484-2}\left|\frac{\xi-\xi_0}{\varrho}\right|+\left|\frac{\eta-\eta_0}{\sigma}\right|\leqq\frac{\varkappa}{2}. \tag{2}\]

On the other hand, these new squares cover no part of the plane more than \emph{twice}, while there are still certain rectangles centered at the individual lattice points, each belonging to just one of the squares. Consequently the area of the square \(\mathfrak{P}\left(\frac{\varkappa\varrho}{2}, \frac{\varkappa\sigma}{2}\right)\) must be less than 2, so \NFolio{MK15}{114}\[\EqKey{en-eq-485-3}\frac{1}{2}\varkappa^2\varrho\sigma<2. \tag{3}\]
From \Go{en-eq-484-2}{(2)} and \Go{en-eq-485-3}{(3)} we get, as above,
\[|(\xi-\xi_0)(\eta-\eta_0)|<\frac{1}{4}.\]
This completes the proof of \Go{en-10-tV}{Theorem V}.~---

We note one more thing. From \(1<\varrho\sigma\) and \(\varkappa^2\varrho\sigma<4\) we see that \(\varkappa^2<4\). Hence \Go{en-eq-484-2}{(2)} gives \(|\xi-\xi_0|<\varrho\); but by \Go{en-10-s2}{§ 2} we always have \(\varrho<2\lambda\). Now if the chain for \(\xi\), \(\eta\) has no last link, that is, if \(\frac{-\beta}{\alpha}\) is irrational, then \(\lambda\) tends to zero as we go through its links. In this case we can therefore find a lattice point \(x\), \(y\) for which \(|(\xi-\xi_0)(\eta-\eta_0)|<\frac{1}{4}\) and, in addition, \(|\xi-\xi_0|\) is less than any prescribed positive quantity.

\Head{\SecKey{10-s5}§ 5.}
Let \(a\) now be an arbitrary real quantity, and put \(\xi=x-ay\), \(\eta=y\). The form \((x-ay)y\) is equivalent to the form \(XY\) only if \(a\) is an integer, and to \(\frac{1}{2}(X^2-Y^2)\) only if \(a\) is an integer plus \(\frac{1}{2}\). We will set these two cases aside. The chain for \(\xi\), \(\eta\) here has a definite first link \(p_0\), \(q_0\). For it we must have \(\frac{p_0}{1}=\frac{q_0}{0}\) with common ratio \(>0\), so that \(p_0=1\), \(q_0=0\). For the second link \(p_1\), \(q_1\) we must have \(p_0q_1-q_0p_1=\varepsilon_0=1\), hence \(q_1=1\) and \(|(p_1-aq_1)q_1|<\frac{1}{2}\). Thus \(p_1\) is the integer \(h_0\) \Sp{nearest} to the quantity \(a\), for which \(|h_0-a|<\frac{1}{2}\). If we then put \(i=1\), \(t_k=0\) in formulas \Go{en-eq-462-5}{(5)} and \Go{en-eq-462-6}{(6)} of \Go{en-10-s3}{§ 3}, we get \(\frac{p_k}{q_k}=h_0-t_1\). The results of \Go{en-10-s3}{§ 3} now lead to the following theorem:

\SecKey{10-tVI}\Sp{Theorem VI.} \emph{Let \(a\) be an arbitrary real quantity, but neither an integer nor an integer plus \(\frac{1}{2}\). Form a sequence of systems of integers \(p_i\), \(q_i\) \((i=0,\penalty300  1,\penalty300  2,\penalty300  \cdots)\) as follows.}

\emph{Start with \(p_0=1\), \(q_0=0\), then take \(q_1=1\) and let \(p_1=h_0\) be the integer nearest to the quantity \(a\), so that \(|h_0-a|<\frac{1}{2}\). In general, once we have reached a system \(p_i\), \(q_i\) for which \(p_i-aq_i\neq 0\),} \NFolio{MK15}{115}\emph{form the quotient \(\frac{p_{i-1}-aq_{i-1}}{p_i-aq_i}\). Let \(\vartheta_i\) be its sign and \(g_i\) the greatest integer contained in the absolute value of this quotient; further, let \(h_i=g_i\) or \(=g_i+1\) according as}
\[|((p_{i-1}-aq_{i-1})-\vartheta_ig_i(p_i-aq_i))(g_iq_i-\vartheta_iq_{i-1})|<\text{ \emph{or} }\geqq\frac{1}{2}.\]
\emph{Then put}
\[p_{i+1}=h_ip_i-\vartheta_ip_{i-1}, \quad q_{i+1}=h_iq_i-\vartheta_iq_{i-1}.\]

\emph{The sequence of systems \(p_i\), \(q_i\) found in this way has the following properties:}

1°. \emph{If \(a\) is rational, the sequence stops at a certain system \(p_w\), \(q_w\) for which \(p_w-aq_w=0\). If \(a\) is irrational, the sequence can be continued indefinitely.}

2°. \emph{For every two successive systems we always have}
\[p_iq_{i+1}-q_ip_{i+1}=\vartheta_1\vartheta_2\cdots\vartheta_i=\pm 1.\]
\emph{The numbers \(p_i\), \(q_i\) are always relatively prime.}

3°. \emph{We have}
\[\frac{p_k}{q_k}=h_0-\frac{\vartheta_1|}{|h_1}-\frac{\vartheta_2|}{|h_2}-\cdots-\frac{\vartheta_{k-1}|}{|h_{k-1}}, \quad (k=1, 2, \cdots).\]
\emph{Here \(p_k\) and \(q_k\) themselves are the expressions that give the numerator and denominator, respectively, when the right-hand side is written in the natural way as a quotient of two polynomials in the \(h_i\) and \(\vartheta_i\).}

4°. \emph{We have}
\[\begin{gathered} 0<q_1<q_2<q_3\cdots, \\ \frac{1}{2}>|p_1-aq_1|>|p_2-aq_2|>|p_3-aq_3|, \cdots. \end{gathered}\]
\emph{All the more, the absolute values \(\left|\frac{p_k}{q_k}-a\right|\) decrease as the index increases. If \(a\) is irrational, the fractions \(\frac{p_k}{q_k}\) converge to the quantity \(a\) as the index increases.}

5°. \Sp{For each of the systems \(p_k\), \(q_k\) \((k=1, 2, \cdots)\) we have}
\[|(p_k-aq_k)q_k|<\frac{1}{2}.\]

\Sp{Conversely: If \(x\), \(y\) are any system of relatively prime integers for which \(y>0\) and}
\[|(x-ay)y|<\frac{1}{2}\]
\Sp{hold, then the pair \(x\), \(y\) always occurs among the systems \(p_k\), \(q_k\) \((k=1, 2, \cdots)\).}

\NFolio{MK15}{116}From \Go{en-10-tV}{Theorem V} we also see that \emph{if \(b\), \(c\) are any two further real quantities, we can always find integers \(x\), \(y\) such that}
\[|(x-ay-b)(y-c)|<\frac{1}{4},\]
\emph{and, if \(a\) is irrational, we can also arrange that \(|x-ay-b|\) is less than an arbitrarily small positive quantity.}\Fn{\Sp{Chebyshev} showed (in a paper written in Russian in the Mémoires of the St. Petersburg Academy, vol. X, Appendix 4, 1866) that if \(a\), \(b\) are real quantities, there are always integers \(x\), \(y\) for which \(|(x-ay-b)y|<\frac{1}{2}\). \Sp{Hermite} (Crelle's Journal, vol. 88, 1880) proved that the expression on the left can be made less than \(\sqrt{\frac{2}{27}}\) by choosing integers \(x\), \(y\). The theorem in the text gives a sharper result, since \(\frac{1}{4}<\sqrt{\frac{2}{27}}\).}

The continued fraction expansion defined here, with the convergents \(\frac{p_1}{q_1}\), \(\frac{p_2}{q_2}\), \(\cdots\) approximating the quantity \(a\), will be called the \Sp{diagonal continued fraction} for \(a\). For these convergents are related to the parallelograms having the lines \(x-ay=0\) and \(y=0\) as \Sp{diagonals} in just the same way as the convergents of the ordinary continued fraction expansion
\[a=l_0+\frac{1|}{|l_1}+\frac{1|}{|l_2}+\cdots,\]
where \(l_0\) is an integer and \(l_1\), \(l_2\), \(\cdots\) are all positive numbers, are related to the parallelograms centered at the origin with sides \Sp{parallel} to \(x-ay=0\), \(y=0\). For this \Sp{ordinary} continued fraction expansion (also called \Sp{regular} or \Sp{normal}) I would then propose the more descriptive name \Sp{parallel continued fraction}.

By a well-known theorem of \Sp{Lagrange}, every pair of numbers \(x\), \(y\) with \(x\), \(y\) relatively prime, \(y>0\), and \(\left|\frac{x}{y}-a\right|<\frac{1}{2y^2}\) occurs as the numerator and denominator of a convergent of the ordinary continued fraction expansion for \(a\). Thus all the convergents of the diagonal continued fraction for \(a\) occur among the convergents of the parallel continued fraction for \(a\), and so, unless the two expansions coincide, the parallel continued fraction always converges more slowly.

Let the diagonal continued fraction for \(a\) be denoted by \(a=DK\begin{pmatrix} & \vartheta_1,\penalty300  & \vartheta_2,\penalty300  & \cdots \\ h_0,\penalty300  & h_1,\penalty300  & h_2,\penalty300  & \cdots \end{pmatrix}\) and the parallel continued fraction for \(a\) by \(a=PK(l_0,\penalty300  l_1,\penalty300  l_2,\penalty300  \cdots)\). The geometric view of \NFolio{MK15}{117}parallel continued fractions already outlined above, which corresponds to the derivation of diagonal continued fractions given here, leads easily to the following theorem:

\emph{To get the sequence of numerators and denominators of all the convergents of the parallel continued fraction for \(a\) from the sequence of systems \(p_i\), \(q_i\) \((i=0,\penalty300 1,\penalty300 2,\penalty300 \cdots)\) for the diagonal continued fraction for \(a\), we need only extend the latter sequence as follows: whenever \(\vartheta_i=1\) (for some \(i\geqq 1\)), insert the new system \(p_i-p_{i-1}\), \(q_i-q_{i-1}\) between the two systems \(p_{i-1}\), \(q_{i-1}\) and \(p_i\), \(q_i\).}

From this theorem we derive the following \Sp{rule}, which lets us read off the parallel continued fraction \(a=PK(l_0,\penalty300 l_1,\penalty300 l_2,\penalty300 \cdots)\) at once from a diagonal continued fraction \(a=DK\begin{pmatrix} & \vartheta_1,\penalty300  & \vartheta_2,\penalty300  & \cdots \\ h_0,\penalty300  & h_1,\penalty300  & h_2,\penalty300  & \cdots\end{pmatrix}\):

\emph{From the sequence of numbers \(h_0\), \(h_1\), \(h_2\), \(\cdots\) we get the sequence of numbers \(l_0\), \(l_1\), \(l_2\), \(\cdots\) by replacing each number \(h_i\) as follows:}
\[\begin{array}{llll} h_i, & \text{\emph{if}} & \vartheta_i=-1, & \vartheta_{i+1}=-1, \\ h_i-1, & \text{\emph{if}} & \vartheta_i=1, & \vartheta_{i+1}=-1, \\ h_i-1,1, & \text{\emph{if}} & \vartheta_i=-1, & \vartheta_{i+1}=1, \\ h_i-2,1, & \text{\emph{if}} & \vartheta_i=1, & \vartheta_{i+1}=1 \end{array}.\]
\emph{We are also to take \(\vartheta_0=-1\) and apply the rule for \(i=0\) as well.}

Thus diagonal continued fractions are not only easier to handle because their convergents are more simply characterized; they also give us every detail about the quantities to be represented that parallel continued fractions reveal.

\Sp{Example}: The parallel continued fraction for \(\sqrt{13}\) is
\[PK(3,1,1;\ 1,1,6,1,1;\ 1,1,6,1,1;\cdots),\]
with convergents
\[\frac{3}{1},\frac{4}{1},\frac{7}{2};\frac{11}{3},\frac{18}{5},\frac{119}{33},\frac{137}{38},\frac{256}{71};\frac{393}{109},\frac{649}{180},\frac{4287}{1189},\frac{4936}{1369},\frac{9223}{2558};\cdots;\]
the diagonal continued fraction for \(\sqrt{13}\) is
\[DK\begin{pmatrix} & +, & -, & +, & +, & -, & +, & +, & \cdots \\ 4, & 2; & 2, & 8, & 2; & 2, & 8, & 2; & \cdots\end{pmatrix},\]
with convergents
\[\frac{4}{1},\frac{7}{2};\frac{18}{5},\frac{137}{38},\frac{256}{71};\frac{649}{180},\frac{4936}{1369},\frac{9223}{2558};\cdots,\]
that is, convergents numbered \(2,3;\) \(5,7,8;\) \(\cdots\) \(5k\), \(5k+2\), \(5k+3;\) \(\cdots\) in the former expansion.

\NFolio{MK15}{118}In contrast, the continued fraction expansion
\[K\begin{pmatrix} & \vartheta_1, & \vartheta_2, & \cdots \\ h_0, & h_1, & h_2, & \cdots\end{pmatrix}=h_0-\frac{\vartheta_1|}{|h_1}-\frac{\vartheta_2|}{|h_2}-\cdots,\]
in which \(\vartheta_1=\pm 1\), \(\vartheta_2=\pm 1\), \(\cdots\) and the \(h_1\), \(h_2\), \(\cdots\) are positive integers such that the remainders \(-\frac{\vartheta_k|}{|h_k}-\frac{\vartheta_{k+1}|}{|h_{k+1}}-\cdots\) always lie between \(-\frac{1}{2}\) and \(\frac{1}{2}\), would be, for \(\sqrt{13}\),
\[K\begin{pmatrix} & 1, & 1, & -1, & 1, & 1, & -1, & 1, & \cdots \\ 4, & 3; & 2, & 7, & 3; & 2, & 7, & 3; & \cdots\end{pmatrix},\]
with convergents
\[\frac{4}{1},\frac{11}{3};\frac{18}{5},\frac{137}{38},\frac{393}{109};\frac{649}{180},\frac{4936}{1369},\frac{14159}{3927};\cdots,\]
that is, convergents numbered \(2,4;\) \(5,7,9;\) \(\cdots\) \(5k\), \(5k+2\), \(5k+4;\) \(\cdots\) in the parallel continued fraction for \(\sqrt{13}\). Thus in this kind of expansion, on the one hand, not every convergent \(\frac{x}{y}\) satisfies the condition
\[\left|\frac{x}{y}-\sqrt{13}\right|<\frac{1}{2y^2};\]
on the other hand, not every fraction \(\frac{x}{y}\) with this property occurs among the convergents.

The diagonal continued fraction for the base of the natural logarithms is
\[e=DK\begin{pmatrix} & 1, & -1, & 1, & -1, & \cdots & 1, & -1, & \cdots \\ 3, & 3, & 2, & 5, & 2, & \cdots & 2m+1, & 2, & \cdots\end{pmatrix}.\]
The numerators and denominators of its convergents thus give all the solutions of the condition
\[-\frac{1}{2}<(x-ey)y<\frac{1}{2}\]
in relatively prime positive integers \(x\), \(y\).

\Head{\SecKey{10-s6}§ 6.}
1. An infinite diagonal continued fraction
\[DK\begin{pmatrix} & \vartheta_1, & \vartheta_2, & \cdots \\ h_0, & h_1, & h_2, & \cdots\end{pmatrix}\tag{1}\]
for an irrational quantity \(a\) will be called \Sp{periodic} if there is a positive number \(v\) such that, from a certain index \(j\) onward, we always have
\[\EqKey{en-eq-510-2}\vartheta_k=\vartheta_{k+v},\quad h_k=h_{k+v}\quad (k=j,j+1,j+2,\cdots).\tag{2}\]
The system of values \NFolio{MK15}{119}\[\begin{pmatrix}\vartheta_j, & \vartheta_{j+1}, & \cdots, & \vartheta_{j+v-1} \\ h_j, & h_{j+1}, & \cdots, & h_{j+v-1}\end{pmatrix}\]
will then be called a \Sp{period} of the continued fraction.

We first prove the following fact:

\emph{If the diagonal continued fraction for an irrational quantity \(a\) is periodic, then \(a\) is a root of a quadratic equation with rational coefficients.}

For the chain for the forms \(\xi=x-ay\), \(\eta=y\), we use the notation introduced in \Go{en-10-s3}{§ 3}. The substitution
\[T_i=\begin{pmatrix}p_{i-1}, & p_i \\ q_{i-1}, & q_i\end{pmatrix}\]
takes \(\xi\) to \(\varepsilon_{i-1}\lambda_{i-1}X_i+\varepsilon_i\lambda_iY_i\), so we have the formula for composition
\[(1,-a)\,T_i=(\varepsilon_{i-1}\lambda_{i-1},\varepsilon_i\lambda_i).\]
From \Go{en-10-s3}{§ 3}, equation \Go{en-eq-461-2}{(2)}, we derive the more general rule
\[\begin{gathered}(\varepsilon_{i-1}\lambda_{i-1},\varepsilon_i\lambda_i)\begin{pmatrix}0, & -\vartheta_i \\ 1, & h_i\end{pmatrix}\begin{pmatrix}0, & -\vartheta_{i+1} \\ 1, & h_{i+1}\end{pmatrix}\cdots\begin{pmatrix}0, & -\vartheta_{k-1} \\ 1, & h_{k-1}\end{pmatrix}=(\varepsilon_{k-1}\lambda_{k-1},\varepsilon_k\lambda_k), \\ i<k\end{gathered},\]
which gives us in particular a relation
\[\varepsilon_k\lambda_k=\varepsilon_{i-1}\lambda_{i-1}r_{i,k}+\varepsilon_i\lambda_is_{i,k},\]
where \(r_{i,k}\), \(s_{i,k}\) are certain integers depending only on the values \(\vartheta_i\), \(h_i\), \(\vartheta_{i+1}\), \(h_{i+1}\), \(\cdots\), \(\vartheta_{k-1}\), \(h_{k-1}\). Since \(\lambda_k\) tends to zero as \(k\) increases without bound, we see from this that the ratio \(\frac{\varepsilon_{i-1}\lambda_{i-1}}{\varepsilon_i\lambda_i}\) is completely determined by the infinite sequence of quantities \(\vartheta_k\), \(h_k\) for all indices \(k\geqq i\).

If, now, for some value \(v\) the relations \Go{en-eq-510-2}{(2)} hold for all indices \(k\geqq j\), then necessarily
\[\frac{\varepsilon_{j+v-1}\lambda_{j+v-1}}{\varepsilon_{j+v}\lambda_{j+v}}=\frac{\varepsilon_{j-1}\lambda_{j-1}}{\varepsilon_j\lambda_j}.\]
If we put \(\frac{\varepsilon_{j+v-1}\lambda_{j+v-1}}{\varepsilon_{j-1}\lambda_{j-1}}=\tau\), then \(0<|\tau|<1\), and it follows that
\[\varepsilon_{j+v-1}\lambda_{j+v-1}=\tau\varepsilon_{j-1}\lambda_{j-1},\quad \varepsilon_{j+v}\lambda_{j+v}=\tau\varepsilon_j\lambda_j.\]
Now we have
\[(1,-a)\,T_{j+v}=(\tau\varepsilon_{j-1}\lambda_{j-1},\tau\varepsilon_j\lambda_j),\quad (\varepsilon_{j-1}\lambda_{j-1},\varepsilon_j\lambda_j)\,T_j^{-1}=(1,-a),\]
which gives
\[(1,-a)\,T_{j+v}T_j^{-1}=(\tau,-\tau a).\]
\NFolio{MK15}{120}If we denote the coefficient array of the substitution \(T_{j+v}T_j^{-1}\) by \(\begin{pmatrix}\mathrm{p}, & \mathrm{r} \\ \mathrm{q}, & \mathrm{s}\end{pmatrix}\), this last formula means
\[\mathrm{p}-a\mathrm{q}=\tau,\quad \mathrm{r}-a\mathrm{s}=-\tau a.\]
From this we get
\[(\mathrm{r}-a\mathrm{s})+(\mathrm{p}-a\mathrm{q})a=0,\]
and here we cannot have \(\mathrm{q}=0\), for then we would have \(\mathrm{p}=\tau\), whereas \(\tau\) is not an integer, since \(|\tau|\) lies between 0 and 1.

2. We now prove the converse of the fact just established:

\Sp{Theorem} VII. \emph{If an irrational quantity \(a\) is a root of a quadratic equation with rational coefficients, then the diagonal continued fraction for \(a\) is always periodic.}

\Sp{Proof}. Let
\[n_0a^2+n_1a+n_2=0\]
be the equation for \(a\) in which \(n_0\), \(n_1\), \(n_2\) are relatively prime integers and \(n_0>0\). We have \(a=\frac{-n_1\pm\sqrt{n_1^2-4n_0n_2}}{2n_0}\), so that the integer \(D=n_1^2-4n_0n_2\) is positive and, since \(a\) is assumed irrational, certainly not the square of an integer. We denote the second root \(\frac{-n_1\mp\sqrt{D}}{2n_0}\) of that equation by \(\bar{a}\).

We put
\[\xi=x-ay=\alpha x+\beta y,\quad \eta=\frac{1}{a-\bar{a}}(x-\bar{a}y)=\gamma x+\delta y,\quad \zeta=y.\]
Both \(\xi\), \(\eta\) and \(\xi\), \(\zeta\) have determinant 1, and we have a relation
\[\zeta=\eta+b\xi,\quad b=-\frac{1}{a-\bar{a}}=\mp\frac{n_0}{\sqrt{D}}.\]
We also get
\[\pm\sqrt{D}\xi\eta=f=n_0x^2+n_1xy+n_2y^2.\]

We now consider the chain for the forms \(\xi\), \(\eta\). This chain is certainly unbounded in both directions. For this chain we use the notation introduced in \Go{en-10-s3}{§ 3}. In addition, let \(\xi_i\), \(\eta_i\) denote the expressions to which \(\xi\), \(\eta\) are taken by the substitution
\[x=p_{i-1}X_i+p_iY_i,\quad y=q_{i-1}X_i+q_iY_i,\tag{\(T_i\)}\]
and let \(\mathrm{T}_i\) denote the square array \(\begin{pmatrix}\varepsilon_{i-1}\lambda_{i-1}, & \varepsilon_i\lambda_i \\ \mu_{i-1}, & \mu_i\end{pmatrix}\) of the coefficients of \(\xi_i\), \(\eta_i\), so that \(\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}T_i=\mathrm{T}_i\).

The integral substitution \(T_i\), whose determinant is \(\pm 1\), takes the form \(f=\pm\sqrt{D}\xi\eta\) to a form \NFolio{MK15}{121}\[f_i=\pm\sqrt{D}\xi_i\eta_i=N_0X_i^2+N_1X_iY_i+N_2Y_i^2.\]
Here \(N_0\), \(N_1\), \(N_2\) are rational integers, and \(N_1^2-4N_0N_2=D\). Since \(D\) is not a square, we certainly have \(N_0\neq 0\), \(N_2\neq 0\). Moreover, by \Go{en-10-s2}{§ 2}, 3 the following relations hold:

\emph{either}
\[\frac{N_2}{N_0}<0,\quad \frac{N_1}{N_0}>0,\quad |N_0|<\frac{1}{2}\sqrt{D},\quad |N_2|<\frac{1}{2}\sqrt{D},\quad |N_1|<\sqrt{D}\]

\emph{or}
\[\begin{gathered}\frac{N_2}{N_0}>0,\quad \frac{N_1}{N_0}>0,\quad |N_0|<\frac{1}{2}\sqrt{D},\quad |N_2|<\frac{1}{2}\sqrt{D},\quad \sqrt{D}<|N_1|<\frac{3}{2}\sqrt{D}, \\ |N_1-N_0-N_2|>\frac{1}{2}\sqrt{D}.\end{gathered}\]
Thus in either case there are, from the outset, only finitely many possible systems of values for the integer coefficients \(N_0\), \(N_1\), \(N_2\) of a form \(f_i\). We are therefore sure to find two indices \(i=j\) and \(i=j+v\), with \(v>0\), for which the two forms \(f_j\) and \(f_{j+v}\) agree in their coefficients \(N_0\), \(N_1\), \(N_2\).

If we replace \(X_{j+v}\), \(Y_{j+v}\) in the forms \(\xi_{j+v}\), \(\eta_{j+v}\) by the symbols \(X_j\), \(Y_j\) for the variables in \(\xi_j\), \(\eta_j\), we get relations
\[\xi_{j+v}=\mathrm{A}\xi_j+\mathrm{B}\eta_j,\quad \eta_{j+v}=\Gamma\xi_j+\Delta\eta_j,\]
where the coefficients \(\mathrm{A}\), \(\mathrm{B}\), \(\Gamma\), \(\Delta\) are determined by \(\mathrm{T}_{j+v}=\begin{pmatrix}\mathrm{A}, & \mathrm{B} \\ \Gamma, & \Delta\end{pmatrix}\mathrm{T}_j\), and these relations must give \(\xi_{j+v}\eta_{j+v}=\xi_j\eta_j\). Comparing the coefficients of \(\xi_j^2\), \(\eta_j^2\), \(\xi_j\eta_j\) on the two sides of this equation gives \(\mathrm{A}\Gamma=0\), \(\mathrm{B}\Delta=0\), \(\mathrm{A}\Delta+\mathrm{B}\Gamma=1\). Thus we must have either
\[\EqKey{en-eq-523-3}\mathrm{B}=0,\quad \Gamma=0,\quad \mathrm{A}=\frac{1}{\Delta}=\tau;\quad \xi_{j+v}=\tau\xi_j,\quad \eta_{j+v}=\frac{1}{\tau}\eta_j\tag{3}\]
or
\[\mathrm{A}=0,\quad \Delta=0,\quad \mathrm{B}=\frac{1}{\Gamma}=\tau;\quad \xi_{j+v}=\tau\eta_j,\quad \eta_{j+v}=\frac{1}{\tau}\xi_j,\tag{3*}\]
with a nonzero factor \(\tau\). But the second kind of relation is impossible, since in the form \(\eta_j\) the second coefficient has a greater absolute value than the first, whereas in the form \(\xi_{j+v}\) the opposite must hold. So relations \Go{en-eq-523-3}{(3)} necessarily hold, and comparing the coefficients in \(\eta_j\) and \(\eta_{j+v}\) shows further that \(\tau\) is positive and \(<1\).

Equations \Go{en-eq-523-3}{(3)} give
\[\mathrm{T}_{j+v}=\begin{pmatrix}\tau, & 0 \\ 0, & \frac{1}{\tau}\end{pmatrix}\mathrm{T}_j,\quad \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}T_{j+v}T_j^{-1}=\begin{pmatrix}\tau, & 0 \\ 0, & \frac{1}{\tau}\end{pmatrix}\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}.\]
\NFolio{MK15}{122}If \(\begin{pmatrix}\mathrm{p}, & \mathrm{r} \\ \mathrm{q}, & \mathrm{s}\end{pmatrix}\) is the coefficient array of the substitution \(T_{j+v}T_j^{-1}\), where \(\mathrm{p}\), \(\mathrm{q}\), \(\mathrm{r}\), \(\mathrm{s}\) are integers and \(\mathrm{p}\mathrm{s}-\mathrm{q}\mathrm{r}=\pm 1\), then replacing \(x\), \(y\) in \(\xi\), \(\eta\) by \(\mathrm{p}x+\mathrm{r}y\), \(\mathrm{q}x+\mathrm{s}y\) takes them to the expressions \(\tau\xi\), \(\frac{1}{\tau}\eta\). These two expressions have the same product as \(\xi\) and \(\eta\). The inverse substitution takes \(\xi\), \(\eta\) to \(\frac{1}{\tau}\xi\), \(\tau\eta\). Now if we have a lattice point \(x\), \(y\) for which \(x\), \(y\) are relatively prime and \(\xi=\varepsilon\lambda\), \(\eta=\mu\) \((\mu>0,\ \lambda>0,\ \varepsilon=\pm 1)\), \(\lambda\mu<\frac{1}{2}\), then there is another lattice point for which \(x\), \(y\) are again relatively prime and \(\xi=\tau\varepsilon\lambda\), \(\eta=\frac{1}{\tau}\mu\), and a further lattice point for which \(x\), \(y\) are relatively prime and \(\xi=\frac{1}{\tau}\varepsilon\lambda\), \(\eta=\tau\mu\). Like the first, these two further lattice points must occur as links of the chain for \(\xi\), \(\eta\).

By \Go{en-eq-523-3}{(3)} we have \(\varepsilon_{j+v}\lambda_{j+v}=\tau\varepsilon_j\lambda_j\), \(\mu_{j+v}=\frac{1}{\tau}\mu_j\). Now the points \(\xi=\varepsilon_{j+v+1}\lambda_{j+v+1}\), \(\eta=\mu_{j+v+1}\) and \(\xi=\tau\varepsilon_{j+1}\lambda_{j+1}\), \(\eta=\frac{1}{\tau}\mu_{j+1}\), both of which occur as links of the chain, must also be identical. For if \(\mu_{j+v+1}>\frac{1}{\tau}\mu_{j+1}\), then the point \(\xi=\tau\varepsilon_{j+1}\lambda_{j+1}\), \(\eta=\frac{1}{\tau}\mu_{j+1}\) would be a link with \(\mu_{j+v}<\eta<\mu_{j+v+1}\), even though \(\eta=\mu_{j+v}\) and \(\eta=\mu_{j+v+1}\) correspond to two successive links. If, on the other hand, \(\mu_{j+v+1}<\frac{1}{\tau}\mu_{j+1}\), then \(\xi=\frac{1}{\tau}\varepsilon_{j+v+1}\lambda_{j+v+1}\), \(\eta=\tau\mu_{j+v+1}\) would be a link with \(\mu_j<\eta<\mu_{j+1}\), which is likewise impossible. Thus we must have \(\mu_{j+v+1}=\frac{1}{\tau}\mu_{j+1}\), and the two points must then coincide.

In the same way we infer in succession that
\[\EqKey{en-eq-526-4}\varepsilon_{k+v}\lambda_{k+v}=\tau\varepsilon_k\lambda_k,\quad \mu_{k+v}=\frac{1}{\tau}\mu_k\tag{4}\]
for \(k=j+2\), \(j+3\), \(\cdots\). We can then go backward through the indices and derive these relations \Go{en-eq-526-4}{(4)}, already established for \(k=j-1\) by \Go{en-eq-523-3}{(3)}, in succession for \(k=j-2\), \(j-3\), \(\cdots\). Thus relations \Go{en-eq-526-4}{(4)} hold for every possible index \(k\). We now have, for every index \(i\), \(\mathrm{T}_{i+v}=\begin{pmatrix}\tau, & 0 \\ 0, & \frac{1}{\tau}\end{pmatrix}\mathrm{T}_i\); on the other hand, by \Go{en-10-s3}{§ 3}, \Go{en-eq-461-2}{(2)} we have the rule \(\mathrm{T}_{i+1}=\mathrm{T}_i\begin{pmatrix}0, & -\vartheta_i \\ 1, & h_i\end{pmatrix}\). If \NFolio{MK15}{123}we apply the former formula for two successive indices \(i=k\), \(i=k+1\), and then the latter for \(i=k\) and \(i=k+v\), we get first \(\mathrm{T}_{k+v}^{-1}\mathrm{T}_{k+v+1}=\mathrm{T}_k^{-1}\mathrm{T}_{k+1}\) and then
\[\EqKey{en-eq-526-5}\vartheta_{k+v}=\vartheta_k,\quad h_{k+v}=h_k\quad (k=\cdots-2,-1,0,1,2,\cdots).\tag{5}\]
By these relations \Go{en-eq-526-5}{(5)} the chain for \(\xi\), \(\eta\) may be called \Sp{completely periodic}.

Finally, we bring in the form \(\zeta=y\) as well. For every link \(x=p_i\), \(y=q_i\) of the chain for the forms \(\xi\), \(\eta\), we have \(\eta>0\) and \(|\xi\eta|<\frac{1}{2}\). At the same time \(\sqrt{D}|\xi\eta|\) is always a rational integer. Since this number is \(<\frac{1}{2}\sqrt{D}\), it cannot exceed the greatest integer contained in \(\frac{1}{2}\sqrt{D}\). For this last integer we write \(\left[\frac{1}{2}\sqrt{D}\right]=\frac{1}{2}\sqrt{D}-d\); then \(0<d<1\). From \(\sqrt{D}|\xi\eta|\leqq\frac{1}{2}\sqrt{D}-d\), taking account of \(\zeta=y=\eta+b\xi\), we get
\[|\xi\zeta|\leqq\frac{1}{2}-\frac{d}{\sqrt{D}}+|b\xi^2|,\quad \zeta\geqq\eta-|b\xi|.\]
Now as we run through the sequence of links for \(\xi\), \(\eta\), both \(|\xi|\) and \(\left|\frac{\xi}{\eta}\right|\) decrease steadily. Once we go far enough in the sequence that \(|b\xi^2|<\frac{d}{\sqrt{D}}\) and \(\left|\frac{\xi}{\eta}\right|<\frac{1}{|b|}\), we have \(|\xi\zeta|<\frac{1}{2}\), \(\zeta>0\), so all the systems \(x=p_i\), \(y=q_i\) we now encounter must also be links of the chain for the forms \(\xi\), \(\zeta\).

Conversely, if the pair \(x\), \(y\) is a link of the chain for the forms \(\xi\), \(\zeta\), then for it \(\zeta>0\) and \(|\xi\zeta|<\frac{1}{2}\); from this we get
\[\sqrt{D}|\xi\eta|<\frac{1}{2}\sqrt{D}+|\sqrt{D}b\xi^2|,\quad \eta\geqq\zeta-|b\xi|.\]
If we now go far enough in the sequence of links for \(\xi\), \(\zeta\) that \(|\sqrt{D}b\xi^2|\leqq 1-d\) and \(\left|\frac{\xi}{\zeta}\right|<\frac{1}{|b|}\), it follows that \(\eta>0\) and, on the other hand, \(\sqrt{D}|\xi\eta|<\left[\frac{1}{2}\sqrt{D}\right]+1\). But since \(\sqrt{D}|\xi\eta|\) is always a rational integer, we must then have \(\sqrt{D}|\xi\eta|\leqq\left[\frac{1}{2}\sqrt{D}\right]<\frac{1}{2}\sqrt{D}\), and hence \(|\xi\eta|<\frac{1}{2}\). Thus the system \(x\), \(y\) in question always occurs among the links of the chain for \(\xi\), \(\eta\) as well.

In this way the chains for \(\xi\), \(\eta\) and for \(\xi\), \(\zeta\) agree completely throughout the rest of their course, starting at a certain link in each. Since the individual values \(\vartheta_i\), \(h_i\) in a chain are derived each time from three \NFolio{MK15}{124}successive links, the relations \Go{en-eq-526-5}{(5)} must therefore carry over, from a certain index on, to the chain for \(\xi=x-ay\), \(\zeta=y\): that is, the diagonal continued fraction for the quantity \(a\) is periodic.

Just as the diagonal continued fraction for \(a\) is related to the chain for the forms \(\xi\), \(\eta\), so the diagonal continued fraction for the conjugate algebraic number \(\bar{a}\) is related to the chain for the forms \((a-\bar{a})\eta\), \(-\frac{1}{a-\bar{a}}\xi\), or, what amounts to the same thing, to the chain for \(\eta\), \(-\xi\). The simple connection between the chain for \(\xi\), \(\eta\) and the chain for \(\eta\), \(-\xi\) was discussed at the end of \Go{en-10-s3}{§ 3}. From relation \Go{en-eq-463-7}{(7)} given there, it is now clear that if \(\begin{pmatrix}\vartheta_j,\penalty300  & \vartheta_{j+1},\penalty300  & \cdots,\penalty300  & \vartheta_{j+v-1} \\ h_j,\penalty300  & h_{j+1},\penalty300  & \cdots,\penalty300  & h_{j+v-1}\end{pmatrix}\) is a period of the diagonal continued fraction for \(a\), then \(\begin{pmatrix}\vartheta_j,\penalty300  & \vartheta_{j+v-1},\penalty300  & \cdots,\penalty300  & \vartheta_{j+1} \\ h_{j+v-1},\penalty300  & h_{j+v-2},\penalty300  & \cdots,\penalty300  & h_j\end{pmatrix}\) will be a period of the diagonal continued fraction for \(\bar{a}\).

\Right{\Sp{Zurich}, December 31, 1899.}
\selectlanguage{english}\frenchspacing
\UnitStart{11}{No. 11}{11. Some new theorems (1901)}
\Source{\emph{Bull.\ Sci.\ Math.} (2) 25 (1901), pp.~72--76}
\PaperTitle{Some New Theorems on the Approximation of Quantities by Rational Numbers;}
\NFolio{MK16}{72}\Center{Miscellany.}
\Center{\Name{By} Mr. H. Minkowski.}
In several of his classic papers on number theory, M. Hermite studied the minima of algebraic forms at integer values of the variables. This study led him to certain approximations, whose \emph{algebraic character} he brought out with perfect clarity. But for most of the inequalities we obtain in this area, it is still very difficult to determine the \emph{tightest bounds} in these inequalities and the \emph{extremal forms} to which those bounds are tied in each case. In a few particularly simple cases I will give such sharp bounds here; for the somewhat lengthy proofs I must refer the reader to the second installment of my \emph{Géométrie des nombres}, which B.-G. Teubner will publish shortly.

\Head{I.}
\textbf{1.} \Name{Theorem.} --- \emph{Let \(\varphi\), \(\chi\), \(\psi\), \(\omega\) be four linear forms in three variables \(x\), \(y\), \(z\), with arbitrary real coefficients, such that}
\[\varphi+\chi+\psi+\omega=0.\]
\NFolio{MK16}{73}\emph{Suppose that the determinant of any three of these forms is nonzero, and denote its absolute value by \(4D\).}

\emph{Then there always exist three integers \(x\), \(y\), \(z\), not all zero, such that all four forms \(\varphi\), \(\chi\), \(\psi\), \(\omega\) have absolute values at most equal to}
\[\sqrt[3]{\frac{4D}{1-\left(\frac{2}{3}\right)^3}}.\]

The bound \(d=\sqrt[3]{\frac{108}{19}D}\) given here is sharp. In general one can also find integers \(x\), \(y\), \(z\) other than the triple 0, 0, 0 for which the absolute values of \(\varphi\), \(\chi\), \(\psi\), \(\omega\) are all \(<d\). But there is one exception in which it will be impossible to meet this further condition: when there is a linear substitution with integer coefficients and determinant \(\pm 1\) that transforms the forms \(\varphi\), \(\chi\), \(\psi\), \(\omega\), in some order, into
\[d\left(X-\frac{2}{3}Y\right),\quad d\left(Y-\frac{2}{3}Z\right),\quad d\left(-\frac{2}{3}X+Z\right),\quad -\frac{1}{3}d(X+Y+Z).\]

\textbf{2.} The theorem we have just stated lends itself to a geometric interpretation that may find an application in crystallography:

Imagine a system of infinitely many octahedra, all congruent and oriented the same way, placed in space so that no two of these bodies ever overlap and their centers of gravity form a parallelepipedal lattice of points, of the kind Bravais considered in his theory of crystal structure. (All the octahedra can then be obtained from any one of them by the same system of translations.) There will be an arrangement in which the gaps left by the octahedra are as narrow as possible or, what amounts to the same thing, the space occupied by the bodies is as large as possible. This is the arrangement in which each octahedron has at least one point in common with fourteen others, and then \emph{the ratio of the space occupied by the octahedra to the space left free by these bodies will be 18 to 1.}

\NFolio{MK16}{74}\textbf{3.} Let \(\xi\), \(\eta\), \(\zeta\) be three forms in \(x\), \(y\), \(z\) with real coefficients and determinant \(\pm D\), where \(D>0\). In the theorem of No. \textbf{1} we can take
\[\varphi=-\xi+\eta+\zeta,\quad \chi=\xi-\eta+\zeta,\quad \psi=\xi+\eta-\zeta,\quad \omega=-\xi-\eta-\zeta.\]
\emph{There then exist integers \(x\), \(y\), \(z\) other than the triple 0, 0, 0 such that}
\[|\xi|+|\eta|+|\zeta|\leqq\sqrt[3]{\frac{108}{19}D}.\]
In the limiting case, for which the sign \(=\) is reserved, we can always avoid having \(|\xi|=|\eta|=|\zeta|\) all at once.

From this we then get
\[|\xi\eta\zeta|<\frac{4}{19}D.\]
Now we should note that in this last inequality the factor \(\frac{4}{19}\) could be replaced by an even smaller number.

\textbf{4.} On the other hand, in No. \textbf{1} we can also take
\[\frac{\varphi}{\sqrt[3]{2}},\quad \frac{\chi}{\sqrt[3]{2}},\quad \frac{\psi}{\sqrt[3]{2}},\quad \frac{\omega}{\sqrt[3]{2}}=\xi+\zeta,\quad -\xi+\zeta,\quad \eta-\zeta,\quad -\eta-\zeta.\]
We then see that \emph{there exist integers \(x\), \(y\), \(z\) other than the triple 0, 0, 0 such that}
\[|\xi|+|\zeta|\leqq\sqrt[3]{\frac{54}{19}D},\quad |\eta|+|\zeta|\leqq\sqrt[3]{\frac{54}{19}D}.\]
In the limiting case in which one of the two \(=\) signs must be used here, we can always make sure that neither \(\pm\xi=2\zeta\) nor \(\pm\eta=2\zeta\) holds.

Using the inequalities
\[\left|\left(\frac{\xi}{2}\right)^2\zeta\right|\leqq\left(\frac{2\left|\frac{\xi}{2}\right|+|\zeta|}{3}\right)^3,\quad \left|\left(\frac{\eta}{2}\right)^2\zeta\right|\leqq\left(\frac{2\left|\frac{\eta}{2}\right|+|\zeta|}{3}\right)^3,\]
we then find
\[|\xi^2\zeta|<\frac{8}{19}D,\quad |\eta^2\zeta|<\frac{8}{19}D.\]
In these last inequalities the bound is no longer sharp.

\NFolio{MK16}{75}\textbf{5.} Let \emph{\(a\), \(b\) be two real quantities} chosen arbitrarily. In the inequalities of No. \textbf{4} set
\[\xi=x-az,\quad \eta=y-bz,\quad \zeta=\frac{z}{t^3},\]
with \(t\) a positive parameter. We see that we can find integers \(x\), \(y\), \(z\), with \(z\) positive, so that \(x-az\), \(y-bz\) are smaller in absolute value than an arbitrarily given quantity \(\varepsilon\), \emph{and so that in this approximation we have at the same time}
\[\left|\frac{x}{z}-a\right|<\sqrt{\frac{8}{19}}\frac{1}{z^{\frac{3}{2}}},\quad \left|\frac{y}{z}-b\right|<\sqrt{\frac{8}{19}}\frac{1}{z^{\frac{3}{2}}}.\]

The constant \(\sqrt{\frac{8}{19}}=0{.}648\ldots\) that enters here is less than \(\frac{2}{3}\).

\Head{II.}
\textbf{6.} \Name{Theorem.} --- \emph{Let \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) be two linear forms with arbitrary complex coefficients, and let \(D=|\alpha\delta-\beta\gamma|>0\). In the algebraic field of \(i=\sqrt{-1}\) one can always find complex integers \(x\), \(y\) other than the pair 0, 0 such that}
\[|\xi|\leqq\sqrt{\frac{\sqrt{3}+1}{\sqrt{6}}D},\quad |\eta|\leqq\sqrt{\frac{\sqrt{3}+1}{\sqrt{6}}D}.\]

The bound \(d=\sqrt{\frac{\sqrt{3}+1}{\sqrt{6}}D}\) given here is sharp. In general there will also be complex integers \(x\), \(y\neq 0,0\) such that \(|\xi|<d\), \(|\eta|<d\). But there is just one case in which it will be impossible to satisfy these further inequalities: when a substitution
\[x=pX+rY,\quad y=qX+sY,\]
with \(p\), \(q\), \(r\), \(s\) integers in the field of \(i\) and determinant \(ps-qr=\pm 1\) or \(\pm i\), transforms \NFolio{MK16}{76}\(\xi\), \(\eta\) into
\[\lambda d\left\{X+\left[\frac{1}{2}-i\left(1-\frac{\sqrt{3}}{2}\right)\right]Y\right\},\quad \mu d\left\{\left[\frac{i}{2}+\left(1-\frac{\sqrt{3}}{2}\right)\right]X+Y\right\},\]
where \(\lambda\) and \(\mu\) are quantities whose absolute value is equal to 1.

\textbf{7.} \Name{Theorem.} --- \emph{Let \(\xi=\alpha x+\beta y\), \(\eta=\gamma x+\delta y\) be two linear forms with arbitrary complex coefficients, and let \(D=|\alpha\delta-\beta\gamma|>0\). In the algebraic field of \(j=\frac{-1+\sqrt{-3}}{2}\) one can always find complex integers \(x\), \(y\) other than the pair 0, 0 such that}
\[|\xi|\leqq\sqrt{D},\quad |\eta|\leqq\sqrt{D}.\]

Here the bound \(d=\sqrt{D}\) is sharp. In general there will also be complex integers \(x\), \(y\neq 0,0\) for which \(|\xi|\) and \(|\eta|\) are \(<d\), except when there is, in the field of \(j\), a linear substitution with integer coefficients and determinant equal to a unit of the field, under which \(\xi\), \(\eta\), in some order, become \(\lambda dX\), \(\mu d(\tau X+Y)\), with \(\lambda\) and \(\mu\) quantities whose absolute value is equal to 1 and \(\tau\) any complex quantity.

Notice this interesting fact: of these two corresponding theorems, the one for the algebraic field of the \emph{third root of unity} is much simpler than the one for the algebraic field of the \emph{fourth root of unity}.

\textbf{8.} Let \emph{\(a\) be a complex quantity} chosen arbitrarily. Setting
\[\xi=x-ay,\quad \eta=\frac{y}{t^2},\]
with \(t\) any real parameter \(>1\), we see that \emph{in the field of \(\frac{-1+\sqrt{-3}}{2}\)} (but not in the field of \(\sqrt{-1}\)), \emph{there will always be complex integers \(x\), \(y\) such that}
\[0<|y|\leqq t,\quad |x-ay|<\frac{1}{t},\]
from which we also get
\[|(x-ay)y|<1.\]

\selectlanguage{english}\frenchspacing
\UnitStart{12}{No. 12}{12. Length, surface area, volume (1901)}
\Source{\emph{Jahresber.\ Deutsch.\ Math.-Verein.} 9 (1901), pp.~115--121}
\PaperTitle{\NFolio{MK23}{115}On the Concepts of Length, Surface Area, and Volume.}
\Center{By Hermann Minkowski in Zurich.}
1. The concept of the integral of extension in a manifold, \(\int dx_{1}dx_{2}\ldots dx_{n}\), that is, for \(n=3\), the concept of the \Sp{volume of a body}, is one of the most elementary concepts in infinitesimal analysis; it is directly linked to the concept of number. (Cf. C. \Sp{Jordan}, Cours d'Analyse, \(2\)nd ed., vol. I, pp. 18--31.)

Much harder than introducing the concept of volume is establishing the \Sp{length of a curve} as the limit of the lengths of polygonal lines suitably inscribed in the curve, and the \Sp{surface area of a curved surface} as the limit of the surface areas of polyhedra suitably constructed in relation to the surface.

But these other concepts, length and surface area, can also be developed from the concept of volume alone by a simple passage to the limit:

Let \(C\) be a curve. Imagine a ball of radius \(r\) centered at each point of \(C\), with \(r\) a fixed positive quantity. The set of all points of space that lie in the interior or on the boundary of at least one of these balls defines the \Sp{region at distance \(\leqq r\) from the curve \(C\)}. Let \(V(r)\) be the volume of this region (if it has a definite volume). Then the limit of \(\frac{V(r)}{\pi r^{2}}\) as \(r\) decreases to zero (if this limit exists) can be introduced as the \Sp{length of the curve \(C\)}. --- Let \(F\) be a surface. In the same way, construct \NFolio{MK23}{116}the \Sp{region at distance \(\leqq r\) from \(F\)}. Let \(V(r)\) be the volume of this region. Then the limit of \(\frac{V(r)}{2r}\) as \(r\) decreases to zero (provided the quantity \(V(r)\) and this limit exist) can be introduced as the \Sp{surface area of the surface \(F\)}.

It is clear, to begin with, that this gives the length of a straight line segment and the area of a plane triangle exactly the values ordinarily assigned to them; consequently, in \Sp{regular} cases generally, lengths and surface areas have the same values in the sense just explained as in the usual sense.

2. The definition of surface area just given leads to a remarkable generalization of the concept of surface area, if in place of balls we use arbitrary convex bodies that are similar and similarly situated. Here I will restrict myself to closed surfaces.

By a \Sp{convex body} I mean a set of points in space that is closed, always has in common with any straight line either a segment or a point or no point, and finally does not lie entirely in a plane. A \Sp{convex surface} is to mean the entire boundary of a convex body. Take any convex body \(K\) as our starting point. Let \(G\) be the boundary of \(K\), and \(O\) a particular interior point of \(K\). I will call \(G\) the \Sp{surface at distance 1 from \(O\)} (also the \Sp{gauge surface for distances}). If \(P\) is any point and \(r\) a positive quantity, then the \Sp{surface at distance \(r\) from \(P\)} is to mean the convex surface \(H\) that encloses \(P\) and is similar and similarly situated to \(G\) in such a way that any two radius vectors pointing \Sp{in the same direction}, one from \(P\) to \(H\) and the other from \(O\) to \(G\), always have lengths in the constant ratio \(r:1\). The convex body enclosed by this surface \(H\) is then the region at distance \(\leqq r\) from \(P\).

Now let \(F\) be any \Sp{closed surface} lying entirely in a bounded region, that is, a set of points that divides all of space into two \Sp{closed} sets, \(A\) and \(J\), each of which has the set \(F\) as its \Sp{entire} boundary and which otherwise have no point in common. Of these two regions of space separated by \(F\), the one in which the coordinates of the points \NFolio{MK23}{117}are unbounded, \(A\), is to be called the \Sp{exterior region} of \(F\), and the other, \(J\), the \Sp{interior region} of \(F\). Around each point of \(F\) we mark out the body at distance \(\leqq r\) from that point. Let \(Q_{A}(r)\) and \(Q_{J}(r)\) be the parts of the regions \(A\) and \(J\), respectively, that are covered by the totality of these bodies, and let \(V_{A}(r)\) and \(V_{J}(r)\) be the volumes of \(Q_{A}(r)\) and \(Q_{J}(r)\), respectively. Then the limits of \(\frac{V_{A}(r)}{r}\) and \(\frac{V_{J}(r)}{r}\) as \(r\) decreases to zero are to be called the \Sp{generalized outer surface area} and the generalized \Sp{inner surface area}, respectively (abbreviated g. OSA and g. ISA), of \(F\), always with the tacit assumption that the volumes and limits in question exist. Half the sum of the g. OSA and g. ISA of \(F\) is to be called the \Sp{generalized surface area} of \(F\).

3. It is easy to show that the limits in question exist when the surface \(F\) under consideration and the gauge surface for distances \(G\) are both \Sp{convex surfaces}. The interior region \(J\) of \(F\) is then a convex body; let \(C_{0}\) be its volume. In this case the region \(Q_{A}(r)\) is always bounded by \(F\) and by a second convex surface \(F_{A}(r)\), the surface of those points in \(A\) for which the least distance from the points of \(F\) is \(r\).

Suppose first that \(J\) and \(K\) are both \Sp{polyhedra}, that is, each is bounded entirely by a \Sp{finite} number of planes. Then the convex body bounded by \(F_{A}(r)\) will also be a polyhedron for any value of \(r\). In any rectilinear coordinate system, the coordinates of the vertices of \(F_{A}(r)\) then turn out to be linear polynomials in \(r\), and the determinants of order three for the volumes of tetrahedra then give \(V_{A}(r)\) as a definite polynomial of degree three in \(r\), that is, \Sp{the fourth divided difference of the function \(V_{A}(r)\) is zero.}

Now any convex surface can always be approximated by two polyhedral surfaces, one lying entirely in the interior region and the other entirely in the exterior region of the surface, which are similar and similarly situated to one another, in such a way, moreover, that the ratio of linear dilatation taking the first polyhedral surface to the second is arbitrarily close to 1. (Cf. my Geometrie der Zahlen, p. 33.) If we apply this lemma both to the surface \(F\) and to the gauge surface \(G\), we see that the vanishing of the fourth divided difference of \(V_{A}(r)\) carries over \NFolio{MK23}{118}at once from polyhedral surfaces to any two convex surfaces \(F\), \(G\). Thus in every case the volume of the body bounded by \(F_{A}(r)\) will have an expression of the form
\[W(r)=C_{0}+V_{A}(r)=C_{0}+3C_{1}r+3C_{2}r^{2}+C_{3}r^{3},\]
where \(C_{0}\), \(C_{1}\), \(C_{2}\), \(C_{3}\) are certain constants independent of \(r\).

The generalized outer surface area of \(F\) is now \(3C_{1}\).

It is easy to see that moving the point \(O\) within \(K\) does not change the quantities \(C_{0}\), \(C_{1}\), \(C_{2}\), \(C_{3}\), so that they depend only on the two surfaces \(F\) and \(G\), not on the point \(O\). If we interchange the roles of these two surfaces, the values \(C_{3}\), \(3C_{2}\), \(3C_{1}\), \(C_{0}\) take the place of \(C_{0}\), \(3C_{1}\), \(3C_{2}\), \(C_{3}\). Thus \(C_{3}\) is the volume of \(K\), and \(3C_{2}\) is the generalized outer surface area of \(G\) when \(F\) is used as the gauge surface for distances. It follows that all the quantities \(C_{0}\), \(C_{1}\), \(C_{2}\), \(C_{3}\) are positive.

For the concept of generalized outer surface area introduced here, we single out the following property as \Sp{characteristic in a certain sense}:

\Sp{If one convex body contains another convex body within it, then the boundary of the former always has a greater generalized outer surface area.}

It can also be shown that the generalized inner surface area of a convex surface \(F\) is equal to the value found for its generalized outer surface area when the gauge surface for distances \(G\) is replaced by the surface symmetric to it about the point \(O\). Thus the g. OSA and g. ISA of a convex surface \(F\) are always equal when the gauge surface is a \Sp{surface with a center}.

If we now take \Sp{a sphere of radius 1 as the gauge surface}, then \(3C_{1}\) turns out to be the \Sp{surface area} of the convex surface \(F\) \Sp{in the usual sense}, while \(3C_{2}\) then gives the total mean curvature of \(F\).

Finally, we make the following observation:

If \(F\) and \(G\) are similar and similarly situated to one another (including the case in which one surface is obtained from the other by translation alone), then we have
\[\frac{C_{0}}{C_{1}}=\frac{C_{1}}{C_{2}}=\frac{C_{2}}{C_{3}}=\sqrt[3]{\frac{C_{0}}{C_{3}}}.\]

4. My main purpose in using these considerations here is to give a \Sp{new} and \Sp{rigorous proof} of the \NFolio{MK23}{119}theorem \Sp{that among all convex bodies of the same volume the ball has the smallest surface area,} and \Sp{at the same time to reduce this theorem to one that says more and is analytically simpler.}

I rely here on the following theorem proved by Mr. H. \Sp{Brunn}\Fn{Doctoral dissertation, Munich, 1887, p. 31. --- Mr. \Sp{Brunn} did, to be sure, explicitly express the opinion in the place cited that ``This theorem cannot be used to prove the maximal property of the ball.''}:

Let \(J_{0}\) and \(J_{1}\) be any two convex bodies, of volumes \(W_{0}\) and \(W_{1}\), respectively, that are not both similar and similarly situated to one another. Join every point of \(J_{0}\) to every point of \(J_{1}\) and divide each joining segment in a fixed ratio \(t:1-t\), where \(0<t<1\). The set of all the distinct points of division again fills a convex body \(J_{t}\), and its volume \(W_{t}\) satisfies the inequality
\[\sqrt[3]{W_{t}}>(1-t)\sqrt[3]{W_{0}}+t\sqrt[3]{W_{1}}.\]

Now assume that the surfaces \(F\) and \(G\) are not similar and similarly situated to one another. We can then apply this theorem by taking for \(J_{0}\) and \(J_{1}\) the two convex bodies bounded by two of the surfaces \(F_{A}(r)\) considered above, for any two values \(r=r_{0}\) and \(r=r_{1}\); \(J_{t}\) is then the body bounded by \(F_{A}(r)\) for \(r=(1-t)r_{0}+tr_{1}\). The resulting inequality amounts to saying that the curve given by
\[w=\sqrt[3]{W(r)}\]
for \(r\geqq 0\), if we take \(r\) and \(w\) as abscissa and ordinate in a plane, is everywhere convex on its side facing away from the \(r\)-axis, or, to put it another way, that
\[\frac{d^{2}\sqrt[3]{W(r)}}{dr^{2}}<0\]
throughout the region \(r\geqq 0\).

If we insert the expression for \(W(r)\) found in 3, it follows that
\[\begin{aligned}&-\frac{1}{2}[W(r)]^{\frac{5}{3}}\frac{d^{2}[W(r)]^{\frac{1}{3}}}{dr^{2}}\\&=(C_{1}^{2}-C_{0}C_{2})+(C_{1}C_{2}-C_{0}C_{3})r+(C_{2}^{2}-C_{1}C_{3})r^{2}\end{aligned}\]
\NFolio{MK23}{120}must always be \(>0\) for all values \(r\geqq 0\). For this, in turn, the two conditions
\[C_{1}^{2}-C_{0}C_{2}>0\tag*{I)}\]
and
\[C_{2}^{2}-C_{1}C_{3}>0,\tag*{II)}\]
or, in other words, the inequalities
\[\frac{C_{0}}{C_{1}}<\frac{C_{1}}{C_{2}}<\frac{C_{2}}{C_{3}},\]
are necessary and sufficient.

Notice that we can interchange the roles of the two surfaces \(F\) and \(G\), in which case the quantities \(C_{0}\), \(C_{1}\), \(C_{2}\), \(C_{3}\) are replaced by these same quantities in reverse order. By this reciprocity, we see that inequality I), taken for \Sp{any two convex surfaces}, already includes inequality II).

Now from I) we derive
\[C_{1}^{4}>C_{0}^{2}C_{2}^{2},\]
then from II)
\[C_{0}^{2}C_{2}^{2}>C_{0}^{2}C_{1}C_{3},\]
and thus, eliminating \(C_{2}\),
\[C_{1}^{3}>C_{0}^{2}C_{3}.\]
If we now take a sphere of radius 1 as the gauge surface for distances, then
\[C_{3}=\frac{4\pi}{3};\]
further, \(C_{0}\) is the volume and \(3C_{1}\) the surface area in the ordinary sense of the body bounded by \(F\). If we set
\[C_{0}=\frac{4\pi}{3}R^{3},\]
it follows that \(3C_{1}>4\pi R^{2}\), which is the theorem that among all convex bodies of the same volume the ball has the smallest surface area.

But here this property of the ball emerges as a consequence of the far more general and analytically simpler theorem
\[C_{1}^{2}>C_{0}C_{2},\]
which concerns any two convex bodies. In the special case in which we take one of the bodies to be the ball, this theorem yields two new relations that characterize the ball among all convex bodies: namely, among all convex \NFolio{MK23}{121}bodies of the same surface area, the ball has, first, \Sp{the smallest mean curvature} and, second, \Sp{the greatest product of volume and mean curvature}. Taken together, the two theorems give the familiar isoperimetric property of the ball as a corollary.

The close of the talk brought another theorem, on determining a closed convex surface when its Gaussian curvature at each point is prescribed arbitrarily as a function of the direction of the normal at that point.

\selectlanguage{english}\frenchspacing
\UnitStart{13}{No. 13}{13. Closed convex surfaces (1901)}
\Source{\emph{C.\ R.\ Acad.\ Sci.\ Paris} 132 (1901), pp.~21--24}
\PaperTitle{\NFolio{MK24}{21}Geometry. --- On Closed Convex Surfaces.}
\Center{Note by Mr. H. Minkowski.}
``We know that, of all bodies of equal volume, the sphere has the smallest surface area. It is this theorem that led me to the following results on closed convex surfaces.

``For greater simplicity, I will restrict myself to convex surfaces that at every point have a well-defined tangent plane and finite, well-defined principal radii of curvature.

``1. Let \(\Omega\) be the surface of the sphere of radius 1 centered at the origin \(O\), and let \(\cos\psi\sin\vartheta\), \(\sin\psi\sin\vartheta\), \(\cos\vartheta\) be the coordinates of any point \(\Pi\) on this surface \(\Omega\).

``Let \(K\) be any convex body and let
\[x\cos\psi\sin\vartheta+y\sin\psi\sin\vartheta+z\cos\vartheta=H\]
be the equation of the plane tangent to the surface of \(K\) with the direction \(O\Pi\) as its outward normal. This gives a single-valued function on the surface \(\Omega\), and once this function \(H(\vartheta,\psi)\) is specified, the body \(K\) is already fully determined.

``If we set
\[\begin{aligned}R&=\frac{\partial^{2}H}{\partial\vartheta^{2}}+H,\\S&=\frac{1}{\sin\vartheta}\frac{\partial^{2}H}{\partial\vartheta\,\partial\psi}-\frac{\cos\vartheta}{\sin^{2}\vartheta}\frac{\partial H}{\partial\psi},\\T&=\frac{1}{\sin^{2}\vartheta}\frac{\partial^{2}H}{\partial\psi^{2}}+\frac{\cos\vartheta}{\sin\vartheta}\frac{\partial H}{\partial\vartheta}+H,\end{aligned}\]
\NFolio{MK24}{22}the binary quadratic form \(Ru^{2}+2Suv+Tv^{2}\) will always be positive definite. We know that \(R+T\) is the sum and \(RT-S^{2}\) the product of the principal radii of curvature at the point where this tangent plane touches the surface of \(K\).

``2. With this understood, let \(K_{1}\), \(K_{2}\), \(K_{3}\) be any three convex bodies. We will distinguish the quantities \(H\), \(R\), \(S\), \(T\) for these bodies by adding the corresponding indices 1, 2, 3.

``I now consider the integral
\[\frac{1}{6}\int H_{1}(R_{2}T_{3}-2S_{2}S_{3}+T_{2}R_{3})d\omega=A_{1,2,3},\]
taken over all the elements \(d\omega=\sin\vartheta d\vartheta d\psi\) of the surface \(\Omega\).

``I call the value of this integral the \emph{mixed volume} of the bodies \(K_{1}\), \(K_{2}\), \(K_{3}\).

``This integral is always positive.

``\emph{The value of this integral does not change, no matter how we permute the three bodies on which it depends.} Moreover, the integral remains unchanged when these bodies are translated arbitrarily.

``If the three bodies are identical, the integral will represent the volume of that single body.

``3. We will say that three convex bodies \(K_{1}\), \(K_{2}\), \(K_{3}\) are \emph{independent} when there is no identity of the following form between their functions \(H_{1}\), \(H_{2}\), \(H_{3}\):
\[w_{1}H_{1}+w_{2}H_{2}+w_{3}H_{3}=x_{0}\cos\psi\sin\vartheta+y_{0}\sin\psi\sin\vartheta+z_{0}\cos\vartheta,\]
where \(w_{1}\), \(w_{2}\), \(w_{3}\), \(x_{0}\), \(y_{0}\), \(z_{0}\) are arbitrary constants independent of \(\vartheta\) and \(\psi\).

``If \(K_{1}\), \(K_{2}\), \(K_{3}\) are any convex bodies with functions \(H_{1}\), \(H_{2}\), \(H_{3}\), and \(w_{1}\), \(w_{2}\), \(w_{3}\) are arbitrary constants all \(\geqq 0\) but not all zero, then the function
\[H=w_{1}H_{1}+w_{2}H_{2}+w_{3}H_{3}\]
will in turn always determine a convex body \(K\). The volume of this body is then
\[f(w_{1},w_{2},w_{3})=\sum\sum\sum A_{i,k,l}w_{i}w_{k}w_{l}\quad(i,k,l=1,2,3),\]
where \(A_{i,k,l}\) denotes the mixed volume of \(K_{i}\), \(K_{k}\), \(K_{l}\). We then have the following theorem:

\NFolio{MK24}{23}``\emph{The surface}
\[f(w_{1},w_{2},w_{3})=1,\]
\emph{with \(w_{1}\), \(w_{2}\), \(w_{3}\) taken as rectilinear coordinates, is, in the domain defined by \(w_{1}\geqq 0\), \(w_{2}\geqq 0\), \(w_{3}\geqq 0\), a convex surface that turns its convex side away from the origin.}

``\emph{Moreover, if \(K_{1}\), \(K_{2}\), \(K_{3}\) are independent, this surface never contains three points on a straight line. The determinant}
\[\begin{vmatrix}A_{111}&A_{112}&A_{113}\\A_{121}&A_{122}&A_{123}\\A_{131}&A_{132}&A_{133}\end{vmatrix}\]
\emph{and the two analogous determinants in which the first index is replaced successively by the indices 2 and 3 are then positive. Furthermore,}
\[\begin{vmatrix}A_{111}&A_{112}\\A_{121}&A_{122}\end{vmatrix}\]
\emph{and all the corresponding determinants are negative.}

``In particular, this gives us the following:

``\emph{If \(K_{1}\), \(K_{2}\) are any two convex bodies that are not homothetic, we always have the inequalities}
\[A_{111}A_{122}<A_{112}^{2},\quad A_{112}A_{222}<A_{122}^{2}.\]

``Here \(A_{111}\) is the volume of \(K_{1}\). If we take \(K_{2}\) in particular to be a sphere of radius 1, the quantity \(3A_{112}\) will be the \emph{surface area} of \(K_{1}\), and in addition \(3A_{122}\) will be the \emph{total mean curvature} of this surface; finally, \(A_{222}=\frac{4\pi}{3}\). This leads us to the following theorem:

``\emph{Among all convex bodies with the same surface area, the sphere has (1) the largest product of volume and mean curvature and (2) the smallest mean curvature; it follows, finally, that it has the largest volume.}

``Another consequence of these last inequalities is this:

``\emph{If a convex body of volume 1 is not a cube with faces parallel to the coordinate planes, the arithmetic mean of the areas of its three projections onto the three coordinate planes is always \(>1\).}

``4. \emph{Let \(G=G(\vartheta,\psi)\) be a single-valued, continuous function on the surface of the sphere \(\Omega\), positive at every point of this surface} \NFolio{MK24}{24}\emph{and such that the three integrals}
\[\int\frac{\cos\psi\sin\vartheta}{G}d\omega,\quad\int\frac{\sin\psi\sin\vartheta}{G}d\omega,\quad\int\frac{\cos\vartheta}{G}d\omega,\]
\emph{taken over the surface \(\Omega\), all vanish. There then always exists a convex body \(K\) such that at any point on its surface where the direction cosines of the outward normal are \(\cos\psi\sin\vartheta\), \(\sin\psi\sin\vartheta\), \(\cos\vartheta\), the total curvature is equal to \(G(\vartheta,\psi)\), and this body \(K\) is uniquely determined up to a translation.}

``Indeed, among all convex bodies of volume 1 we can always find a body for whose function \(H\) the value of the integral
\[I=\int\frac{H}{G}d\omega,\]
taken over the surface \(\Omega\), is \emph{as small as possible}. This body is completely determined up to a translation. If the integral \(I\) has the value \(\mu\) for this body, then by a dilatation in the ratio \(\sqrt{\mu}:1\) we get the desired body \(K\), for which \(RT-S^{2}=\frac{1}{G}\).''

\selectlanguage{english}\frenchspacing
\UnitStart{14}{No. 14}{14. Periodic approximations (1902)}
\Source{\emph{Acta Math.} 26 (1902), pp.~333--351}
\PaperTitle{\NFolio{MK17}{333}On Periodic Approximations of Algebraic Numbers}
\Center{By}
\Center{Hermann Minkowski}
\Center{in Zurich.}
In discussing the problem of the algebraic solution of equations, \Name{Abel} says in one place (Oeuvres, vol. II, p. 217): ``Au lieu de demander une relation dont on ne sait pas si elle existe ou non, il faut demander si une telle relation est en effet possible''\Qm{12}\Qt{12}{``Instead of asking for a relation without knowing whether it exists or not, we must ask whether such a relation is in fact possible.''}. Following this very advice, we can try to approach another as yet unsolved problem in the varied field of solving equations. Here we want to consider the question:

\emph{Which algebraic numbers have periodic approximations analogous to those that real algebraic numbers of degree two exhibit through the periodicity of their expansions in ordinary continued fractions?}

\Head{\SecKey{14-s1}\HeadMark{14-h612}{§ 1. Periodic Substitution Chains}§ 1. Periodic Substitution Chains.}
1. Let \(\alpha\) be any quantity, and set \(l=1\) or \(=2\) according as \(\alpha\) is real or complex. If \(\alpha\) is an \emph{algebraic number of degree \(n\)}, that is, a root of an equation of degree \(n\) irreducible in the domain of rational numbers, then the expression
\[\xi=x_1+\alpha x_2+\ldots+\alpha^{n-1}x_n\]
can never vanish for rational integers \(x_1\), \(x_2\), \(\ldots\) \(x_n\) that are not all zero, but it can come arbitrarily close to zero provided \(n>l\). Here we always assume that \(n>l\). For \NFolio{MK17}{334}the approximations of this form \(\xi\) to zero, the following theorems then hold, as I showed in my paper ``\emph{Ein Kriterium für die algebraischen Zahlen}'' (\Sp{Göttinger Nachrichten} of February 11, 1899):

\emph{For the number \(\alpha\), and for any real quantity \(r\geqq 1\), we can always construct a substitution}
\[x_h=s_h^{(1)}y_1+s_h^{(2)}y_2+\ldots+s_h^{(n)}y_n\quad (h=1,2,\ldots n)\tag*{S)}\]
\emph{with the following properties:}

1° \emph{All the coefficients \(s_h^{(k)}\) are rational integers, and the quotients \(\frac{s_h^{(k)}}{r}\) do not exceed a certain quantity independent of \(r\) in absolute value.}

2° \emph{The determinant of \(S\) is \(\neq 0\) and lies in absolute value below a certain bound independent of \(r\).}

3° \emph{If \(S\) carries \(\xi\) into}
\[\varphi=\rho_1y_1+\rho_2y_2+\ldots+\rho_ny_n,\]
\emph{then the absolute values of}
\[\rho_1r^{\frac{n-l}{l}},\rho_2r^{\frac{n-l}{l}},\ldots\rho_nr^{\frac{n-l}{l}}\]
\emph{all lie below a certain bound independent of \(r\).}

4° \emph{Only finitely many different systems of ratios \(\rho_1:\rho_2:\ldots:\rho_n\) come into consideration from the outset, and they do not depend on \(r\).}

These conditions are always satisfied, for example, if, as explained in that paper, we choose \(S\) among all the substitutions whose coefficients \(s_h^{(k)}\) are drawn from the list 0, \(\pm 1\), \(\pm 2\), \(\ldots\) \(\pm[r]\) and whose determinant is \(\neq 0\), in such a way that first \(|\rho_1|\), then \(|\rho_2|\), \(\ldots\) and finally \(|\rho_n|\) are as small as possible. The determinant of \(S\) is then certainly always \(\leqq\underline{|n}\) in absolute value.

The substitution \(S\) also gives us certain rational approximations to all numbers in the field of \(\alpha\) if \(\alpha\) is real, or, if \(\alpha\) is complex, to all real numbers in \emph{the} field generated by the field of \(\alpha\) and its complex conjugate.

\NFolio{MK17}{335}Conversely, we have the theorem: \emph{The quantity \(\alpha\) is necessarily an algebraic number of degree \(n\) (assuming \(n>l\)) if for every real quantity \(r\geqq 1\) we can always construct for it a substitution \(S\) satisfying conditions 1°, 2°, 3°, 4°.}

2. From now on we always take \(\alpha\) to be an algebraic number of degree \(n\) and assume \(n>l\). Take an unbounded sequence of increasing numbers \(r_1\geqq 1\), \(r_2\), \(r_3\), \(\ldots\) and construct the substitutions \(S_1\), \(S_2\), \(S_3\), \(\ldots\) for these numbers in the way just described. \emph{A substitution chain of this kind for the number \(\alpha\) is to be called periodic if the sequence of substitutions \(Q_1\), \(Q_2\), \(Q_3\), \(\ldots\) derived from it by the composition formulas}
\[S_2=S_1Q_1,\quad S_3=S_2Q_2,\quad \ldots\quad S_{j+1}=S_jQ_j,\quad \ldots\]
\emph{consists, apart from finitely many initial terms, of the periodic repetition of one and the same finite sequence of substitutions}, that is, if an index \(j_0\) and a positive number \(p_0\) can be given such that \(Q_j=Q_{j+p_0}\) holds for every index \(j\geqq j_0\).

\emph{We ask what characterizes those algebraic numbers \(\alpha\) for which periodic substitution chains exist.}

3. If the chain \(S_1\), \(S_2\), \(S_3\), \(\ldots\) for \(\alpha\) is periodic, then with the notation just introduced we have
\[Q_j=S_j^{-1}S_{j+1};\quad S_j^{-1}S_{j+1}=S_{j+p_0}^{-1}S_{j+p_0+1},j\geqq j_0,\]
hence
\[S_{j+p_0}S_j^{-1}=S_{j+p_0+1}S_{j+1}^{-1}\]
if \(j\geqq j_0\). If we set \(S_{j_0+p_0}S_{j_0}^{-1}=P_0\), it follows in general that
\[S_{j+p_0}=P_0S_j,\quad S_{j+fp_0}=P_0^fS_j\]
for every index \(j\geqq j_0\) and every exponent \(f=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\).

Let \(\varphi_j\) denote the linear form into which \(S_j\) carries \(\xi\). Among the infinitely many substitutions \(S_{j_0+fp_0}\) for \(f=0,\penalty300 1,\penalty300 2,\penalty300 \ldots\), since only finitely many values are possible for their determinants by 2°, and only finitely many systems of values for the ratios \NFolio{MK17}{336}of the coefficients \(\rho_1:\rho_2:\ldots:\rho_n\) in the corresponding forms \(\varphi_{j_0+fp_0}\) by 4°, we can certainly find two substitutions \(S_{j_0+cp_0}=S\) and \(S_{j_0+dp_0}=T\) \((d>c)\) \emph{such that, first, \(TS^{-1}=P=P_0^{d-c}\) is an integral substitution with determinant 1 and, second, in the two forms \(\varphi_{j_0+cp_0}=\varphi\) and \(\varphi_{j_0+dp_0}=\psi\) the \(n\) coefficients stand in exactly the same ratios}, so that \(\psi=\vartheta\varphi\), where \(\vartheta\) is a constant factor. (The first requirement, for example, is certainly satisfied if we choose \(S\) and \(T\) so that their determinants have the same value and each pair of corresponding coefficients is congruent modulo that determinant.) As a quotient of coefficients in \(\psi\) and \(\varphi\), the factor \(\vartheta\) lies, like those numbers, in the field of \(\alpha\). If we set \((d-c)p_0=p\), then from \(T=PS\), \(\psi=\vartheta\varphi\), by virtue of \(Q_j=Q_{j+p}\) \((j\geqq j_0)\), we get the relations
\[S_{j+p}=PS_j,\quad \varphi_{j+p}=\vartheta\varphi_j\]
for every index \(j\geqq j_0\). More generally, we then have
\[S_{j+fp}=P^fS_j,\quad \varphi_{j+fp}=\vartheta^f\varphi_j\quad (j\geqq j_0)\]
for \(f=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\). Since the absolute values of the coefficients in the forms \(\varphi_j\) tend to zero as the index \(j\) increases, we must have \(|\vartheta|<1\).

4. If \(\alpha\) is complex, let \(\alpha^0\) denote its complex conjugate. Let \(\alpha'\), \(\alpha''\), \(\ldots\) \(\alpha^{(n-l)}\) denote the \(n-l\) roots of the irreducible equation for \(\alpha\) other than \(\alpha\), or other than \(\alpha\) and \(\alpha^0\), respectively. Further, we denote the conjugates of a number \(\vartheta\) or of a form \(\xi\) of the field of \(\alpha\), in the fields of \((\alpha^0)\), \(\alpha'\), \(\ldots\) \(\alpha^{(n-l)}\), by adding the corresponding upper indices (0), 1, \(\ldots\) \(n-l\). The substitution \(P=S_{j_0+p}S_{j_0}^{-1}\) carries \(\xi\) into \(\vartheta\xi\) and, because the equation of degree \(n\) for \(\alpha\) is irreducible, also carries \((\xi^0)\), \(\xi'\), \(\ldots\) \(\xi^{(n-l)}\) into \((\vartheta^0\xi^0)\), \(\vartheta'\xi'\), \(\ldots\) \(\vartheta^{(n-l)}\xi^{(n-l)}\). Now if \(t\) denotes an indeterminate parameter and \(E\) the identity substitution, then the substitution \(tE-P\) carries \(\xi\), \(\ldots\) \(\xi^{(n-l)}\) into \((t-\vartheta)\xi\), \(\ldots\) \((t-\vartheta^{(n-l)})\xi^{(n-l)}\). Consequently \(|tE-P|\), that is, the \emph{determinant} of \(tE-P\), equals the product \((t-\vartheta)\ldots(t-\vartheta^{(n-l)})\). This relation, which holds identically in \(t\), shows that \(\vartheta\) satisfies the equation \(|tE-P|=0\). \NFolio{MK17}{337}Since \(P\) is an integral substitution and its determinant is 1, this shows that \(\vartheta\) is an \emph{integer} and a \emph{unit} in the field of \(\alpha\).

5. Now let \(a_0\) be a rational integer such that \(a_0\alpha\) is an algebraic \emph{integer}. Then the coefficients of the product \(a_0^{n-1}\xi\) are all algebraic \emph{integers}. Hence \emph{the corresponding \(n\) coefficients \(a_0^{n-1}\rho_k(k=1,2,\ldots n)\) in every individual form \(a_0^{n-1}\varphi_j\) are likewise always nonzero algebraic integers, so that their norms in the field of \(\alpha\) are always \(\geqq 1\) in absolute value}. By property 1° of the substitutions \(S_j\), each absolute value
\[\frac{|\rho_k^{(h)}|}{r_j}\quad (h=1,\ldots,n-l;k=1,2,\ldots,n)\]
does not exceed a certain bound independent of \(j\). If we use these inequalities for all indices \(h=1,\ldots n-l\) except an arbitrary index \(g\) in this sequence, and also take into account property 3° for \(S_j\) and, if \(l=2\), the further relation \(|\rho_k|=|\rho_k^0|\), then we get from the inequality
\[|Nm\,a_0^{n-1}\rho_k|\geqq 1\]
a certain \emph{positive lower} bound, independent of \(r_j\), for the one remaining factor \(\frac{|\rho_k^{(g)}|}{r_j}\). \emph{Thus all the absolute values \(\frac{|\rho_k^{(g)}|}{r_j}\) for the form \(\varphi_j\) now lie between two definite finite positive bounds independent of \(r_j\)}. Consequently \emph{the quotients of any two of the \(n-l\) conjugate values}
\[\rho_k',\rho_k'',\ldots\rho_k^{(n-l)}\quad (k=1,2,\ldots n)\]
for each coefficient in all the forms \(\varphi_j\) always lie, in absolute value, between two fixed positive finite bounds independent of the values \(r_j\). If we now consider the relations \(\varphi_{j+fp}=\vartheta^f\varphi_j\) for \(f=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\), we see finally that the absolute values of the quotients of any two of the \(n-l\) quantities
\[\vartheta'^f,\vartheta''^f,\ldots(\vartheta^{(n-l)})^f\]
\NFolio{MK17}{338}must also lie between two fixed positive finite bounds, \emph{and these bounds hold for all values \(f=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\) at once}. The unit \(\vartheta\) can therefore only be such that the equations
\[|\vartheta'|=|\vartheta''|=\ldots=|\vartheta^{(n-l)}|\]
hold. If we denote the common value of these last absolute values by \(\eta\) and set \(|\vartheta|=\varepsilon\), with which \(|\vartheta^0|\) also coincides in the case \(l=2\), then the equation \(Nm\,\vartheta=1\) becomes \(\varepsilon^l\eta^{n-l}=1\), and from \(\varepsilon<1\) it follows that \(\eta>1\). In this way we arrive at the theorem:

\emph{For an algebraic number \(\alpha\) of degree \(n\) to have a periodic substitution chain, there must be a unit \(\vartheta\) in the field of \(\alpha\) with absolute value \(<1\) whose conjugates in the conjugate fields (apart from the number \(\vartheta^0\) in the field of the complex conjugate number \(\alpha^0\), if \(\alpha\) is complex) all have the same absolute value.}

6. \emph{The condition just found is also sufficient for the existence of a periodic substitution chain for the number \(\alpha\).} For suppose there is a unit \(\vartheta_0\) of the kind in question in the field of \(\alpha\). Let \(P_0\) denote the linear substitution that carries the \(n\) forms \(\xi\), \((\xi^0)\), \(\ldots\) \(\xi^{(n-l)}\) into the forms \(\vartheta_0\xi\), \((\vartheta_0^0\xi^0)\), \(\ldots\) \(\vartheta_0^{(n-l)}\xi^{(n-l)}\). This substitution has only \emph{rational} coefficients and a \emph{determinant} \(=\pm 1\). Then \(P_0^f\), where \(f\) denotes one of the numbers 1, 2, 3, \(\ldots\), carries \(\xi\), \(\ldots\) \(\xi^{(n-l)}\) into \(\vartheta_0^f\xi\), \(\ldots\) \((\vartheta_0^{(n-l)})^f\xi^{(n-l)}\). Since these powers \(\vartheta_0^f\) are all algebraic \emph{integers}, it is easy to see that in all those substitutions \(P_0^f\) the coefficients are rational numbers whose denominators do not exceed a certain number determined by the quantity \(\alpha\) but independent of the exponents \(f\), while their determinants are all \(=\pm 1\). Consequently we can certainly find, among those infinitely many substitutions \(P_0^f\), two, \(P_0^c\) and \(P_0^d\) \((d>c)\), such that \(P_0^d(P_0^c)^{-1}=P\) is a substitution with \emph{integer} coefficients. If we then set \(\vartheta_0^{d-c}=\vartheta\), \(|\vartheta|^{-\frac{l}{n-l}}=\eta\), we have in the sequence
\[S_1=E,\quad S_2=P,\quad S_3=P^2,\quad \ldots\]
\NFolio{MK17}{339}a periodic substitution chain for the number \(\alpha\) with the properties specified in 1 and 2, provided we also set the corresponding quantities \(r_j\) to be \(r_j=\eta^{j-1}(j=1,\penalty300 2,\penalty300 3,\penalty300 \ldots)\).

\Head{\SecKey{14-s2}\HeadMark{14-h630}{§ 2. Units of a Special Kind}§ 2. Units of a Special Kind.}
7. We now want to pursue the requirement that the special unit \(\vartheta\) exist in the field of \(\alpha\). The polynomial of degree \(n\) in \(t\) given by
\[F(t)=(t-\vartheta)\ldots(t-\vartheta^{(n-l)})\]
has \emph{rational integer} coefficients; of its roots, \(l\) have absolute value \(\varepsilon<1\) and \(n-l\) have absolute value \(\eta>1\). Every factor of this polynomial \(F(t)\) that is irreducible in the domain of rational numbers vanishes at one or more of the numbers \(\vartheta\), \(\ldots\) \(\vartheta^{(n-l)}\), and consequently, because the equation with the roots \(\alpha\), \(\ldots\) \(\alpha^{(n-l)}\) is irreducible, it must in each case vanish at all these numbers \(\vartheta\), \(\ldots\) \(\vartheta^{(n-l)}\); thus \(F(t)\) is necessarily a power of a single irreducible polynomial. In view of the absolute values of the roots, clearly only two cases are possible: \emph{Either} \(F(t)\) is itself irreducible, in which case \(\vartheta\) already determines the field of \(\alpha\), \emph{or} \(\alpha\) is complex and \(l=2\), but \(\vartheta=\vartheta^0\) is real and \(F(t)\) is the square of an irreducible polynomial. In the latter case \(\vartheta\) determines a real subfield of degree \(\frac{n}{2}\) of the complex field of \(\alpha\). We also note that every power \(\vartheta^2\), \(\vartheta^3\), \(\ldots\) satisfies the same conditions as are assumed here for \(\vartheta\).

8. By a theorem of \Name{Dirichlet}, the field of the number \(\alpha\) certainly contains a unit of absolute value \(<1\), provided only that \(n>l\). From this we can already see that the field of \(\alpha\) certainly contains a unit \(\vartheta\) of the required kind in the following cases:

1° \emph{if \(\alpha\) is real and \(n=2\)}, 2° \emph{if \(\alpha\) is real, \(n=3\), and the field of \(\alpha\) has two conjugate fields that are complex,}

3° \emph{if \(\alpha\) is complex and \(n=3\)}, 4° \emph{if \(\alpha\) is complex, \(n=4\), and the conjugate fields of the field of \(\alpha\) are all complex.}

For in these cases the sequence \(\vartheta'\), \(\ldots\) \(\vartheta^{(n-l)}\) consists either of a single real number or of two complex conjugates, with the special case of \NFolio{MK17}{340}two equal real numbers. Further, in each of the following cases the field of \(\alpha\) also contains a unit \(\vartheta\) of the required kind:

5° \emph{if \(\alpha\) is complex, \(n=4\), and the field of \(\alpha\) has a real subfield of degree two}, 6° \emph{if \(\alpha\) is complex, \(n=6\), and the field of \(\alpha\) has a real subfield of degree three whose two conjugate fields are complex.}

For in these cases we can take for \(\vartheta\) a real unit of absolute value \(<1\) in the corresponding subfield of \(\alpha\). Then \(\vartheta^0=\vartheta\), and the sequence \(\vartheta'\), \(\ldots\) \(\vartheta^{(n-l)}\) consists of two equal real numbers or two equal pairs of complex conjugates, respectively. We can now prove the theorem:

\emph{The six cases listed here are the only ones in which the field of \(\alpha\) contains a unit \(\vartheta\) of the kind in question, and hence the only cases in which the number \(\alpha\) has periodic substitution chains.}

9. We first discuss the case of \emph{a real number \(\alpha\)}; here \(l=1\), \(\vartheta=\pm\varepsilon\), \(\varepsilon\eta^{n-1}=1\). We have the following possibilities to consider:

1) Among the numbers \(\alpha'\), \(\ldots\) \(\alpha^{(n-1)}\) there are \emph{at least two real ones}, say \(\alpha^{(h)}\) and \(\alpha^{(k)}\). Then \(\vartheta^{(h)}\) and \(\vartheta^{(k)}\) are real as well, and since these numbers cannot be equal but have the same absolute value, we would have to have \(\vartheta^{(h)}=-\vartheta^{(k)}\) and hence \((\vartheta^{(h)})^2=(\vartheta^{(k)})^2\). But the number \(\vartheta^2=\varepsilon^2\) is distinct from its \(n-1\) conjugates, so it too satisfies an irreducible equation of degree \(n\), and its \(n-1\) conjugates would therefore all have to be distinct from one another. This case is therefore impossible.

2) Among the numbers \(\alpha'\), \(\ldots\) \(\alpha^{(n-1)}\) there is \emph{only one real} number, \(\alpha^{(g)}\). For \(n=2\) this is the case listed above under 1°. But if \(n>2\), then among those numbers we also have at least one pair of complex conjugates, say \(\alpha^{(h)}\) and \(\alpha^{(k)}\). The number \(\vartheta^2=\varepsilon^2\) satisfies an irreducible equation of degree \(n\); another root of this equation is \(=(\vartheta^{(g)})^2=\eta^2\), and the \(n-2\) remaining roots are \(=\eta^2\) in absolute value. Now we can give an equation with rational coefficients of degree \(\frac{n(n-1)}{2}\) whose roots are the products of every pair of distinct members of the \(n\) \NFolio{MK17}{341}quantities \(\vartheta\), \(\vartheta'\), \(\ldots\) \(\vartheta^{(n-1)}\). This equation has \(n-1\) roots of absolute value \(\varepsilon\eta\), with the remaining roots of absolute value \(\eta^2\), including in particular the root \(\vartheta^{(h)}\vartheta^{(k)}=\eta^2\). It would therefore also have to have all the other roots of that irreducible equation of degree \(n\) for \(\eta^2\); but since \(\varepsilon<1<\eta\), it certainly would not have the root \(\varepsilon^2\). This case is therefore impossible for \(n>2\).

3) The numbers \(\alpha'\), \(\ldots\) \(\alpha^{(n-1)}\) are \emph{all complex}; they then split into \(\frac{n-1}{2}\) pairs of complex conjugate quantities. For \(n=3\) this is the case listed above under 2°. Now let \(n>3\). We form the equation of degree \(\frac{n(n-1)}{2}\) with rational coefficients whose roots are the products of every pair of the \(n\) quantities \(\vartheta^{-n+1}\), \(\vartheta'^{-n+1}\), \(\ldots\) \((\vartheta^{(n-1)})^{-n+1}\). This equation has \(n-1\) roots of absolute value \((\varepsilon\eta)^{-n+1}=\eta^{(n-1)(n-2)}\), and the remaining roots are all of absolute value \(\eta^{-2(n-1)}=\varepsilon^2\), including \(\frac{n-1}{2}\) roots \(=\varepsilon^2=\vartheta^2\). It would therefore also have to have all the quantities \(\vartheta'^2\), \(\ldots\) \((\vartheta^{(n-1)})^2\) of absolute value \(\eta^2\) as roots, so that we would have to have \(\eta^2=\eta^{(n-1)(n-2)}\), that is, \(n=3\). For \(n>3\) this case is therefore impossible.

10. We now go on to consider the \emph{case of a complex number \(\alpha\)}; here \(l=2\), \(\varepsilon^2\eta^{n-2}=1\).

\emph{Let us first assume that \(\vartheta=\vartheta^0\), so that it is real.} The quantity \(\vartheta\) is then a root of an irreducible equation of degree \(\frac{n}{2}\). Thus the field of \(\alpha\) has a real subfield of degree \(\frac{n}{2}\), and in this subfield \(\vartheta\) is to be a unit of absolute value \(<1\) whose conjugates in the conjugate fields all have the same absolute value. We can therefore use the arguments in 9, and either \(\frac{n}{2}=2\), or else \(\frac{n}{2}=3\) and the field of \(\vartheta\) has two conjugate fields that are complex. This brings us to the circumstances for the field of \(\alpha\) listed above under 5° and 6°.

\emph{Now suppose, on the other hand, that \(\vartheta\neq\vartheta^0\).} Then \(\vartheta\) satisfies an irreducible equation of degree \(n\) and already determines the field of \(\alpha\) completely. We again distinguish three cases:

\NFolio{MK17}{342}1) Among the numbers \(\alpha'\), \(\ldots\) \(\alpha^{(n-2)}\) there are \emph{at least two real ones}, \(\alpha^{(h)}\) and \(\alpha^{(k)}\). Then \(\vartheta^{(h)}\) and \(\vartheta^{(k)}\) are real as well, and since they have the same absolute value but are distinct, we can only have \(\vartheta^{(h)}=-\vartheta^{(k)}\). Then \((\vartheta^{(h)})^2=(\vartheta^{(k)})^2\). The rational equation of degree \(n\) with roots \(\vartheta^2\), \(\ldots\) \((\vartheta^{(n-2)})^2\) therefore has only double roots, and consequently we must have \(\vartheta^2=(\vartheta^0)^2\). Thus the power \(\vartheta^2\) determines a real subfield of degree \(\frac{n}{2}\) of the field of \(\alpha\), and since \((\vartheta^{(h)})^2\) is real besides, by what we have just seen only the case \(n=4\) listed under 5° can occur here.

2) Among the numbers \(\alpha'\), \(\ldots\) \(\alpha^{(n-2)}\) there is \emph{only one real} number, \(\alpha^{(g)}\). For \(n=3\) this is the case named under 3°. If \(n>3\), then among those numbers we also have \(\frac{n-3}{2}\) pairs of complex conjugate quantities. We have \(\vartheta^{(g)}=\pm\eta\); since \(-\vartheta^{(g)}\) does not here satisfy the same equation with rational coefficients as \(\vartheta^{(g)}\), we must also have \(\vartheta^0\neq-\vartheta\), hence \((\vartheta^0)^2\neq\vartheta^2\) and therefore \(\vartheta^2\neq\varepsilon^2,(\vartheta^0)^2\neq\varepsilon^2\). Thus the rational equation of degree \(n\) with roots \(\vartheta^2\), \(\ldots\) \((\vartheta^{(n-2)})^2\) is irreducible, and among the roots of this equation there are two nonreal roots of absolute value \(\varepsilon^2\) and also a root \(=\eta^2\). Now form the rational equation of degree \(\frac{n(n-1)}{2}\) whose roots are the products of every pair of the \(n\) quantities \(\vartheta\), \(\ldots\) \(\vartheta^{(n-2)}\). This equation has one root \(=\varepsilon^2\), then \(2(n-2)\) roots of absolute value \(\varepsilon\eta\), and the remaining roots of absolute value \(\eta^2\), among them \(\frac{n-3}{2}\) roots \(=\eta^2\). Because of these last roots, however, it would have to have all the roots of that irreducible equation for \(\eta^2\). This case is therefore impossible for \(n>3\).

3) The numbers \(\alpha'\), \(\ldots\) \(\alpha^{(n-2)}\) are \emph{all complex} and thus split into \(\frac{n-2}{2}\) pairs of complex conjugate quantities; \(n\) is even here. For \(n=4\) this is the case listed above under 4°. Now let \(n\geqq 6\). If we form the equation of degree \(\frac{n(n-1)}{2}\) whose roots are the products of every pair of the \(n\) quantities \(\vartheta\), \(\ldots\) \(\vartheta^{(n-2)}\), then this equation with rational coefficients has one root \(=\varepsilon^2\), then \(2(n-2)\) roots of absolute value \(\varepsilon\eta\), and the remaining roots of absolute value \(\eta^2\), of which \(\frac{n-2}{2}\) are equal to \(\eta^2\). If, \NFolio{MK17}{343}on the other hand, we form the equation of degree \(\frac{n(n-1)}{2}\) whose roots are the powers with exponent \(-\frac{n-2}{2}\) of the roots of this last equation, then this new equation with rational coefficients has one root \(=\varepsilon^{-(n-2)}=\eta^{\frac{(n-2)^2}{2}}\), then \(2(n-2)\) roots of absolute value \((\varepsilon\eta)^{\frac{-(n-2)}{2}}=\eta^{\frac{(n-2)(n-4)}{4}}\), and the remaining roots of absolute value \(\eta^{-(n-2)}=\varepsilon^2\), of which \(\frac{n-2}{2}\) are equal to \(\varepsilon^2\). Now this second equation has no root of absolute value \(\varepsilon\eta\), and if we suppose first that \(n>6\), it has no root of absolute value \(\eta^2\) either. In the case \(n>6\), the common factor of the two equations just formed could therefore have only the one root \(\varepsilon^2\), so \(\varepsilon^2=\vartheta\vartheta^0\) would have to be rational. But \(\varepsilon^2\), like \(\vartheta\), would be a unit, an algebraic number of norm \(\pm 1\), so we would necessarily have \(\varepsilon^2=1\), contrary to the hypothesis \(\varepsilon<1\). Thus the assumption \(n>6\) is inadmissible here.

Finally, \emph{in the case \(n=6\)}, the first equation mentioned has one root \(=\varepsilon^2\), 8 roots of absolute value \(\varepsilon\eta\), and 6 of absolute value \(\eta^2\); the second equation formed has one root \(=\eta^8\), 8 roots of absolute value \(\eta^2\), and 6 of absolute value \(\varepsilon^2\), of which 2 are equal to \(\varepsilon^2\). The equation irreducible in the domain of rational numbers with \(\varepsilon^2\) as a root, since it is a factor of both these equations, can therefore have only roots of absolute value \(\eta^2\) besides \(\varepsilon^2\). Because \(\varepsilon^2\eta^4=1\) and \(\varepsilon^2=\vartheta\vartheta^0\) is in any case a unit, it will contain two such roots in all. These two roots can be neither equal nor negatives of one another, and therefore cannot be real \(=\pm\eta^2\) either; they must be complex and conjugate to one another. Suppose here that \(\vartheta'\) and \(\vartheta''\) are complex conjugates, as are \(\vartheta'''\) and \(\vartheta^{(4)}\). Since we are still free to interchange the labels of \(\vartheta'''\) and \(\vartheta^{(4)}\), we may suppose that the roots of that equation for \(\varepsilon^2\) are \(\vartheta\vartheta^0\), \(\vartheta'\vartheta'''\), \(\vartheta''\vartheta^{(4)}\).

The quantity \(\varepsilon^2\) thus determines a cubic field whose two conjugate fields are complex. Now suppose that the polynomial \(F(t)\), which is irreducible in the domain of rational numbers and vanishes at \(t=\vartheta\), is split into irreducible factors in the field of \(\varepsilon^2\), and let \(G(t)\) be the factor that has the root \(t=\vartheta\). Since \(\varepsilon^2\) is real, the coefficients of \(G(t)\) are all real as well, so that along with the root \(\vartheta\) it must also have the complex conjugate quantity \(\vartheta^0=\frac{\varepsilon^2}{\vartheta}\) \NFolio{MK17}{344}as a root, and thus \(G\left(\frac{\varepsilon^2}{\vartheta}\right)=0\) also holds. Then the equation \(G\left(\frac{\varepsilon^2}{t}\right)=0\) must hold for every root of the equation \(G(t)=0\), which is irreducible in the field of \(\varepsilon^2\). But the quantities \(\frac{\varepsilon^2}{\vartheta'}\), \(\frac{\varepsilon^2}{\vartheta''}\), \(\frac{\varepsilon^2}{\vartheta'''}\), \(\frac{\varepsilon^2}{\vartheta^{(4)}}\) all have absolute value \(\frac{\varepsilon^2}{\eta}\neq\eta\) and \(\neq\varepsilon\), and so are not roots of \(F(t)=0\) and hence not roots of \(G(t)=0\) either. Thus \(G(t)\) cannot have any of the quantities \(\vartheta'\), \(\vartheta''\), \(\vartheta'''\), \(\vartheta^{(4)}\) as roots, so we can simply write \(G(t)=(t-\vartheta)(t-\vartheta^0)\). Accordingly, \(\vartheta\) is a root of a quadratic equation in the field of \(\varepsilon^2\), and the field of degree six of \(\vartheta\), that is, the field of \(\alpha\), has in the field of \(\varepsilon^2\) a real subfield of degree three whose two conjugate fields are complex. We thus come to the case listed above under 6°.

We can say more precisely how the field of \(\alpha\) is formed in the circumstances assumed here. The functions conjugate to \(G(t)\) in the fields of \(\vartheta'\vartheta'''\) and \(\vartheta''\vartheta^{(4)}\) will be \((t-\vartheta')(t-\vartheta''')\) and \((t-\vartheta'')(t-\vartheta^{(4)})\). Since \(|\vartheta'|=|\vartheta'''|\), the quotient \(\frac{\vartheta'-\vartheta'''}{\vartheta'+\vartheta'''}\) is purely imaginary, so \(\left(\frac{\vartheta'-\vartheta'''}{\vartheta'+\vartheta'''}\right)^2\) is a negative real quantity. This quantity, like \(\vartheta'+\vartheta'''\) and \(\vartheta'\vartheta'''\), lies in the field of \(\vartheta'\vartheta'''\). Now since it is real, it is identical to its conjugate in the complex conjugate field of \(\vartheta''\vartheta^{(4)}\), so it must be rational and hence at the same time equal to the conjugate quantity \(\left(\frac{\vartheta-\vartheta^0}{\vartheta+\vartheta^0}\right)^2\) in the field of \(\vartheta\vartheta^0\). Thus \(\frac{\vartheta}{\vartheta^0}\) is either \(=\frac{\vartheta'}{\vartheta'''}\) or \(=\frac{\vartheta'''}{\vartheta'}\). Since we are free to interchange the labels of the pairs \(\vartheta'\), \(\vartheta''\) and \(\vartheta'''\), \(\vartheta^{(4)}\), we may suppose that \(\frac{\vartheta}{\vartheta^0}=\frac{\vartheta'}{\vartheta'''}\); the latter value is also \(=\frac{\vartheta^{(4)}}{\vartheta''}\). If we set \(\frac{\vartheta}{\vartheta^0}=\delta\), then \(\delta=\frac{\vartheta^2}{\vartheta\vartheta^0}\), and its conjugates are \(\frac{\vartheta'^2}{\vartheta'\vartheta'''}=\delta\), \(\frac{(\vartheta^{(4)})^2}{\vartheta''\vartheta^{(4)}}=\delta\) and the three reciprocal values \(=\frac{1}{\delta}\). Now \(\delta\) has absolute value 1 and, like \(\vartheta\), is a unit; thus either \(\delta=-1\), or \(\delta\) is a root of unity that determines a field of degree two. In the former case \(\vartheta^0=-\vartheta\), \(\vartheta=\pm i\varepsilon\), \(\vartheta^2=(\vartheta^0)^2\). In the latter case \(\delta\) could at first be \NFolio{MK17}{345}a third, fourth, or sixth root of unity. Now it follows that \(\vartheta=\delta^{\frac{1}{2}}\varepsilon\), \(\vartheta^0=\frac{1}{\delta^{\frac{1}{2}}}\varepsilon\), and further, using \(\varepsilon\eta^2=\varepsilon\vartheta'\vartheta''=1\), we have the relation
\[Nm(\vartheta+\vartheta^0)=(\vartheta+\vartheta^0)(\vartheta'+\vartheta''')(\vartheta''+\vartheta^{(4)})=\frac{\delta+1}{\delta^{\frac{1}{2}}}\left(1+\frac{1}{\delta}\right)(1+\delta).\]
So we also need \(\frac{\delta+1}{\delta^{\frac{1}{2}}}\) to be rational, and this is so only if \(\delta\) is a \emph{third} root of unity, with \(\delta^3=1\). Then finally \(\vartheta=\pm\frac{\varepsilon}{\delta}\), \(\vartheta^0=\pm\delta\varepsilon\), \(\vartheta^3=(\vartheta^0)^3\), and \(\vartheta+\vartheta^0=\mp\varepsilon\), so that the field of \(\varepsilon^2\) also contains the quantity \(\varepsilon\) itself, and the field of \(\alpha\) is formed from the field of degree three of \(\varepsilon\) and the field of degree two of \(\delta=\frac{-1\pm\sqrt{-3}}{2}\).

\Head{\SecKey{14-s3}\HeadMark{14-h652}{§ 3. The Complex Cubic Irrational Numbers}§ 3. The Complex Cubic Irrational Numbers.}
11. \emph{In the cases in which periodic substitution chains are possible for the algebraic number \(\alpha\), the problem now arises of constructing such a chain for \(\alpha\) when only the value of \(\alpha\) is given and the conjugate algebraic numbers of \(\alpha\) are still unknown.} For real algebraic numbers of degree two, the periodic expansion in an ordinary continued fraction does precisely what is required here. We now want to show that this requirement can also be met in one other case, namely, when we are dealing with \emph{a complex quantity \(\alpha\) that is supposed to be a root of an irreducible equation of degree three}, and so \emph{we arrive at a criterion for complex algebraic numbers of degree three entirely analogous to the one that \Name{Lagrange} established for real algebraic numbers of degree two in the periodicity of their continued fraction expansion.}

Let \(\alpha\) now be a complex quantity satisfying an equation of degree three that is irreducible in the domain of rational numbers. With \(\alpha\) we are at once also given its complex conjugate \(\alpha^0\); on the other hand, \NFolio{MK17}{346}for the time being we must do without knowing the third, real root \(\alpha'\) of that equation. We set
\[\xi=x_1+\alpha x_2+\alpha^2x_3.\]
For each rational integer \(r\geqq 1\), we determine a substitution \(S\) given by
\[x_h=s_h^{(1)}y_1+s_h^{(2)}y_2+s_h^{(3)}y_3\quad (h=1,2,3).\]
Each of the coefficients \(s_h^{(k)}\) is to be chosen from the numbers 0, \(\pm 1\), \(\pm 2\), \(\ldots\) \(\pm r\), and the determinant is to be \(\neq 0\), in such a way that in the form
\[\varphi=\rho_1y_1+\rho_2y_2+\rho_3y_3,\]
into which \(S\) carries \(\xi\), first \(|\rho_1|\) is as small as possible, then \(|\rho_2|\), and finally \(|\rho_3|\). For each of the systems \(s_1^{(k)}\), \(s_2^{(k)}\), \(s_3^{(k)}\), we always have a pair of opposite systems \(x_1\), \(x_2\), \(x_3\) and \(-x_1\), \(-x_2\), \(-x_3\) to choose from, and we will make the additional assumption that in every column \(s_1^{(k)}\), \(s_2^{(k)}\), \(s_3^{(k)}\) of \(S\) the last nonzero number is always \(>0\). \emph{The substitution \(S\) in question is then completely and uniquely determined by the number \(r\).} For we can never find two systems \(x_1\), \(x_2\), \(x_3\) that are \(\neq 0,0,0\), distinct from one another and not opposite to one another, for which \(\xi=\rho\), \(\xi=\sigma\), and yet \(|\rho|=|\sigma|\). For then we would have \(\frac{\rho\rho^0}{\sigma\sigma^0}=1\), and considering the norm of \(\frac{\rho}{\sigma}\) in the field of \(\alpha\) would show that the conjugate of \(\frac{\rho}{\sigma}\) in the field of \(\alpha'\) was rational. But then \(\frac{\rho}{\sigma}\) itself would be rational, and therefore necessarily \(=\pm 1\), so the two systems \(x_1\), \(x_2\), \(x_3\) in question would have to be either equal or opposite after all. The substitution \(S\), completely determined in this way by \(r\), satisfies the requirements listed in 1, as already mentioned there. We will say that this substitution \(S\) \emph{belongs} to the number \(r\).

We now set \(r_1=1\) and find the substitution \(S_1\) belonging to \(r_1\). This substitution may also belong to \(r=2,3,\ldots\); let \(r_2-1\) be the greatest integer to which it belongs. Then let \(S_2\) be the substitution belonging to \NFolio{MK17}{347}\(r_2\), and let \(r_3-1\) be the greatest integer to which \(S_2\) belongs; let \(S_3\) be the one belonging to \(r_3\), etc. Then the following theorem holds:

\emph{The substitution chain \(S_1\), \(S_2\), \(S_3\), \(\ldots\) constructed in this way for the complex cubic irrational number \(\alpha\) is always periodic.}

12. Indeed, in the field of \(\alpha\) we can always give a unit \(\vartheta_0\) whose absolute value is \(<1\), and choose it so that \(\vartheta_0'>0\). Then, as the reasoning in 6 shows, we can find a power \(\vartheta_0^f=\vartheta\) \((f>0)\) of this unit such that the linear substitution \(P\) that carries the forms \(\xi\), \(\xi^0\), \(\xi'\) into \(\vartheta\xi\), \(\vartheta^0\xi^0\), \(\vartheta'\xi'\) has only \emph{integer} coefficients. Here \(\vartheta\vartheta^0\vartheta'>0\), and the determinant of \(P\) is 1.

We now write the solution of
\[\xi=x_1+\alpha x_2+\alpha^2x_3,\quad \xi^0=x_1+\alpha^0x_2+(\alpha^0)^2x_3,\quad \xi'=x_1+\alpha'x_2+\alpha'^2x_3\]
in the form
\[x_h=\beta_h\xi+\beta_h^0\xi^0+\beta_h'\xi'\quad (h=1,2,3);\]
here \(\beta_h\), \(\beta_h^0\), \(\beta_h'\) are in each case conjugate numbers in the fields of \(\alpha\), \(\alpha^0\), \(\alpha'\).

Now let \(S\), given by
\[x_h=s_h^{(1)}y_1+s_h^{(2)}y_2+s_h^{(3)}y_3\quad (h=1,2,3),\]
be a substitution in the chain constructed above, and let \(r\) be the least number to which this substitution \(S\) belongs, so that \(r\) is the greatest of the absolute values of the 9 coefficients \(s_h^{(k)}\). If \(S\) carries \(\xi\) into
\[\varphi=\rho_1y_1+\rho_2y_2+\rho_3y_3,\]
it follows that
\[s_h^{(1)}y_1+s_h^{(2)}y_2+s_h^{(3)}y_3=\beta_h\varphi+\beta_h^0\varphi^0+\beta_h'\varphi'\]
and hence that
\[s_h^{(k)}=\beta_h\rho_k+\beta_h^0\rho_k^0+\beta_h'\rho_k'\quad (h,k=1,2,3).\]
By property 3° mentioned in 1, we can give a positive constant \(M\) that depends only on \(\alpha\) and not at all on \(r\), such that \(|\rho_1|r^{\frac{1}{2}}\), \(|\rho_2|r^{\frac{1}{2}}\), \(|\rho_3|r^{\frac{1}{2}}\) are always \(\leqq M\) for every value of \(r\). Then, as in 5, by considering the norms of \(\rho_1\), \(\rho_2\), \(\rho_3\) \NFolio{MK17}{348}and taking into account that the norm of a nonzero \emph{integer} is always \(\geqq 1\), we arrive at another positive constant, independent of \(r\), which we will write as \(\frac{M}{N}\), such that \(|\rho_1'|r^{-1}\), \(|\rho_2'|r^{-1}\), \(|\rho_3'|r^{-1}\) are always \(\geqq\frac{M}{N}\).

With these inequalities we can now establish certain properties of the substitution \(T=PS\) once \(r\) exceeds a certain quantity. The substitution \(T=PS\) carries the forms \(\xi\), \(\xi^0\), \(\xi'\) into \(\vartheta\varphi\), \(\vartheta^0\varphi^0\), \(\vartheta'\varphi'\). If
\[x_h=t_h^{(1)}y_1+t_h^{(2)}y_2+t_h^{(3)}y_3\quad (h=1,2,3)\]
is the expression for this substitution \(T\), it therefore follows that
\[t_h^{(k)}=\vartheta\beta_h\rho_k+\vartheta^0\beta_h^0\rho_k^0+\vartheta'\beta_h'\rho_k'\quad (h,k=1,2,3).\]
Then we have
\[\frac{t_h^{(k)}}{s_h^{(k)}}=\vartheta'\frac{1+\frac{\vartheta\beta_h}{\vartheta'\beta_h'}\frac{\rho_k}{\rho_k'}+\frac{\vartheta^0\beta_h^0}{\vartheta'\beta_h'}\frac{\rho_k^0}{\rho_k'}}{1+\frac{\beta_h}{\beta_h'}\frac{\rho_k}{\rho_k'}+\frac{\beta_h^0}{\beta_h'}\frac{\rho_k^0}{\rho_k'}}.\]
Set \(|\vartheta|=\varepsilon\), so that \(\vartheta'=\varepsilon^{-2}\), and denote the greatest of the absolute values \(\left|\frac{\beta_h}{\beta_h'}\right|\) for \(h=1,2,3\) by \(\gamma\). From this, by the inequalities just mentioned, \emph{provided that \(2\gamma Nr^{-\frac{3}{2}}<1\)}, we have on the one hand
\[\frac{t_h^{(k)}}{s_h^{(k)}}\geqq\vartheta'\frac{1-2\varepsilon^3\gamma Nr^{-\frac{3}{2}}}{1+2\gamma Nr^{-\frac{3}{2}}}>\vartheta'\left(1-2(\varepsilon^3+1)\gamma Nr^{-\frac{3}{2}}\right),\]
and on the other
\[\frac{t_h^{(k)}}{s_h^{(k)}}\leqq\vartheta'\frac{1+2\varepsilon^3\gamma Nr^{-\frac{3}{2}}}{1-2\gamma Nr^{-\frac{3}{2}}}<\vartheta'\left(1+2(\varepsilon^3+1)\gamma Nr^{-\frac{3}{2}}\right).\]
Now take \(r\) large enough that the stronger condition
\[\EqKey{en-eq-660-I}2\vartheta'(\varepsilon^3+1)\gamma Nr^{-\frac{1}{2}}<\frac{1}{2}\tag{I}\]
\NFolio{MK17}{349}is satisfied. Since all the numbers \(s_h^{(k)}\) are \(\leqq r\) in absolute value and at least one of them is \(=\pm r\), we find that the absolute values of the numbers \(t_h^{(k)}\) are all \(<\vartheta'r+\frac{1}{2}\) and at least one of these absolute values is \(>\vartheta'r-\frac{1}{2}\). Thus the greatest of the absolute values of the 9 coefficients \(t_h^{(k)}\) will be \emph{equal to the integer nearest to \(\vartheta'r\)}, which we will denote by \(\overline{r}\). We also find that all the numbers \(s_h^{(k)}\neq 0\) and all the quotients \(\frac{t_h^{(k)}}{s_h^{(k)}}>0\), so in each system \(t_1^{(k)}\), \(t_2^{(k)}\), \(t_3^{(k)}\) of \(T\) the last nonzero number is certainly positive, that is, \(t_3^{(k)}>0\), just as we assume the corresponding property for \(S\).

13. Conversely, from the very same relations we have just dealt with, we see the following fact: Let \(T\) be a substitution in the chain constructed in 11 for the number \(\alpha\), let \(\overline{r}\) be the least number to which \(T\) belongs, and let \(\overline{r}>\vartheta'\). If we form the substitution \(S=P^{-1}T\), then, \emph{as soon as \(\overline{r}\) satisfies the inequality \(2\gamma N\overline{r}^{-\frac{3}{2}}<1\)}, the relations
\[\frac{1}{\vartheta'}\left(1+2\left(\frac{1}{\varepsilon^3}+1\right)\gamma N\overline{r}^{-\frac{3}{2}}\right)>\frac{s_h^{(k)}}{t_h^{(k)}}>\frac{1}{\vartheta'}\left(1-2\left(\frac{1}{\varepsilon^3}+1\right)\gamma N\overline{r}^{-\frac{3}{2}}\right).\]
always hold between each pair of corresponding coefficients \(t_h^{(k)}\) of \(T\) and \(s_h^{(k)}\) of \(S\). If we now impose the stronger inequality
\[\EqKey{en-eq-661-II}\frac{2}{\vartheta'}\left(\frac{1}{\varepsilon^3}+1\right)\gamma N\overline{r}^{-\frac{1}{2}}<\frac{1}{2}\tag{II}\]
on \(\overline{r}\), the greatest of the absolute values of the coefficients \(s_h^{(k)}\) will therefore \emph{agree with the integer nearest to \(\vartheta'^{-1}\overline{r}\)}.

14. Now, as in 12, let \(S\) again be any substitution in that chain, and suppose that both the least number \(r\) to which \(S\) belongs satisfies condition \Go{en-eq-660-I}{(I)} and the integer \(\overline{r}\) nearest to \(\vartheta'r\) satisfies condition \Go{en-eq-661-II}{(II)}. \emph{We can then assert that \(T=PS\) is always also a substitution in that chain} and belongs to \(\overline{r}\) as its least number. For by \Go{en-eq-660-I}{(I)}, in \(T\) all the \NFolio{MK17}{350}coefficients \(t_h^{(k)}\) are certainly \(\leqq\overline{r}\) in absolute value, and in each column of \(T\) the last nonzero number is also \(>0\). Now if the substitution \(T^*\) in the chain belonging to the number \(\overline{r}\) were different from \(T\) and carried \(\xi\) into \(\vartheta(\rho_1^*y_1+\rho_2^*y_2+\rho_3^*y_3)\), then we would have either \(|\rho_1^*|<|\rho_1|\), or \(|\rho_1^*|=|\rho_1|\), \(|\rho_2^*|<|\rho_2|\), or \(|\rho_1^*|=|\rho_1|\), \(|\rho_2^*|=|\rho_2|\), \(|\rho_3^*|<|\rho_3|\). In the substitution \(S^*=P^{-1}T^*\), all the coefficients would then, by \Go{en-eq-661-II}{(II)}, be in absolute value
\[<\frac{\overline{r}}{\vartheta'}+\frac{1}{2}<\frac{1}{\vartheta'}\left(\vartheta'r+\frac{1}{2}\right)+\frac{1}{2}<r+1,\]
and so, being integers, also \(\leqq r\), and \(S^*\) would carry \(\xi\) into \(\rho_1^*y_1+\rho_2^*y_2+\rho_3^*y_3\), with the conditions just stated holding. But then \(S\) could not be the substitution in the chain belonging to the number \(r\).

Conversely, if \(T\) is a substitution in that chain belonging to a number \(\overline{r}>\vartheta'\) as its least number, and if \(\overline{r}\) satisfies condition \Go{en-eq-661-II}{(II)} and the integer \(r\) nearest to \(\vartheta'^{-1}\overline{r}\) satisfies condition \Go{en-eq-660-I}{(I)}, then in just the same way we see that \(S=P^{-1}T\) is always also a substitution in the chain and belongs to \(r\) as its least number.

15. We now choose the quantity \(r_{j_0}\) in the sequence \(r_1\), \(r_2\), \(r_3\), \(\ldots\) so that inequality \Go{en-eq-660-I}{(I)} holds with \(r=r_{j_0}\) and inequality \Go{en-eq-661-II}{(II)} with \(\overline{r}=\vartheta'r_{j_0}-\frac{1}{2}\). Then, along with the substitution \(S_{j_0}\), the substitution \(PS_{j_0}\) occurs at some later place in the chain; let it be \(=S_{j_0+p}\). Here \(r_{j_0+p}\) will be the integer nearest to \(\vartheta'r_{j_0}\). Now \Go{en-eq-660-I}{(I)} also holds for every quantity \(r=r_j\) with \(j>j_0\), and \Go{en-eq-661-II}{(II)} also holds for every quantity \(\overline{r}=r_{j+p}\) with \(j>j_0\). Thus with \emph{each} substitution \(S_j(j>j_0)\) the substitution \(PS_j\) will also belong to the chain, occurring at a later place the larger \(j\) is; and conversely, with each substitution \(S_{j+p}(j>j_0)\) the substitution \(P^{-1}S_{j+p}\) will also belong to the chain, likewise occurring at a later place the larger \(j\) is. It then follows that the substitutions \(PS_{j_0}\), \(PS_{j_0+1}\), \(PS_{j_0+2}\), \(\ldots\) \emph{all} occur in the chain, each substitution \emph{later} than the one named before it, but that on the other hand no substitution in the chain can occur \emph{between} these successive substitutions, so that in general
\[PS_j=S_{j+p}\]
\NFolio{MK17}{351}for \(j=j_0\), \(j_0+1\), \(j_0+2\), \(\ldots\). From these relations we get
\[S_j^{-1}S_{j+1}=S_{j+p}^{-1}S_{j+p+1}\]
for \(j\geqq j_0\), that is, the chain \(S_1\), \(S_2\), \(S_3\), \(\ldots\) is indeed periodic, as was to be shown.

It can be proved \emph{that for every substitution \(S\) in the chain the determinant can take only the values \(\pm 1\)} or \(\pm 2\), and on the strength of this fact \emph{a simple algorithm for constructing the successive substitutions in the chain} can be set up, as I will explain elsewhere.

\Right{Zurich, 1902.}
\selectlanguage{english}\frenchspacing
\UnitStart{15}{No. 15}{15. Volume and surface area (1903)}
\Source{\emph{Math.\ Ann.} 57 (1903), pp.~447--495}
\PaperTitle{\NFolio{MK26}{447}Volume and Surface Area.}
\Center{By}
\Center{\Name{Hermann Minkowski} in Göttingen.}
For convex bodies there is an elementary way to develop the concept of surface area from the simpler concept of volume. Following this path leads to some very remarkable extensions of the fact that among all bodies of the same volume the ball has the smallest surface area.

If a convex body \(\mathfrak{K}\) is given and \(x\), \(y\), \(z\) denote the rectangular coordinates of a point in \(\mathfrak{K}\), then a linear expression \(ux+vy+wz\), with \(u\), \(v\), \(w\) fixed quantities, always attains a definite maximum \(H(u,v,w)\) in \(\mathfrak{K}\). This function \(H(u,v,w)\) of three arbitrary real arguments, the supporting plane function of \(\mathfrak{K}\), completely characterizes the convex body \(\mathfrak{K}\). The volume of the body \(\mathfrak{K}\) appears as a certain homogeneous expression \(V_H^3\) of degree three in all the values \(H(u,v,w)\). Polarizing this expression gives, for any three convex bodies \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), a symbolic product \(V_{H_1}V_{H_2}V_{H_3}\), the mixed volume of the three bodies \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\). This quantity is invariant under arbitrary translations of the individual bodies. If two of the bodies are identified with a particular body \(\mathfrak{K}\) and the third with a ball of radius 1, then three times their mixed volume is the surface area of \(\mathfrak{K}\).

The following important theorem holds for mixed volumes: For any three bodies of volume 1, the mixed volume is always \(\geqq 1\), and it is \(=1\) only if the three bodies are homothetic to one another. That every convex body that is not a ball has a greater surface area than a ball of the same volume is only a special case of this theorem.

This fundamental inequality also admits the following interpretation: In the manifold of all possible functions \(H(u,v,w)\) of three real arguments \(u\), \(v\), \(w\), call a single function \NFolio{MK26}{448}\(H(u,v,w)\) a ``point,'' and call the collection of functions \((1-t)H_1+tH_2\) for \(0\leqq t\leqq 1\) that can be derived from two functions \(H_1\) and \(H_2\) the ``segment'' joining \(H_1\) and \(H_2\). Then the totality of the supporting plane functions \(H\) of all convex bodies with volume \(\geqq 1\) has the property of always containing, with any two points, the entire segment joining them, and thus constitutes a ``convex figure'' in that manifold.

If we consider the tangent planes of the figure, its convex character is equivalent to the following theorem:

On the sphere of radius 1 centered at the origin, imagine mass spread out with any continuous and everywhere positive surface density, but in such a way that the center of gravity of the entire distribution falls at the origin. Then there exists a closed convex surface for which the product of the radii of curvature at each point equals the surface density at the point of the sphere with the same normal; and this surface is completely determined up to an arbitrary translation by which it can still be varied.

In this theorem we recognize a statement about a certain second-order quadratic partial differential equation, whose solvability under certain conditions is established here by a distinctive method that will probably lend itself to a number of further applications.

\Head{\SecKey{15-s1}\HeadMark{15-h676}{§ 1. The Supporting Plane Function of a Convex Body}§ 1.\NL The Supporting Plane Function of a Convex Body.}
1. Let \(x\), \(y\), \(z\) be rectangular coordinates of a point in space, and let \(\mathfrak{M}\) denote a \emph{closed} set of points \(x\), \(y\), \(z\) that lies entirely in a ball of \emph{finite} radius, but not wholly in a single plane. For any fixed values of \(u\), \(v\), \(w\), the expression \(ux+vy+wz\) has a definite \emph{maximum} over all the points \(x\), \(y\), \(z\) in \(\mathfrak{M}\); call it \(H(u,v,w)\).

\emph{This function \(H(u,v,w)\) of three arbitrary real arguments} obviously \emph{satisfies the following conditions} \Go{en-eq-678-1}{(1)}--\Go{en-eq-678-4}{(4)}:
\[\EqKey{en-eq-678-1}H(0,0,0)=0; \tag{1}\]
\[\EqKey{en-eq-678-2}H(tu,tv,tw)=tH(u,v,w) \tag{2}\]
if \(t>0\). If \(u_1\), \(v_1\), \(w_1\) and \(u_2\), \(v_2\), \(w_2\) are any two systems of arguments, there is always at least one point \(x\), \(y\), \(z\) in \(\mathfrak{M}\) for which
\[(u_1+u_2)x+(v_1+v_2)y+(w_1+w_2)z=H(u_1+u_2,v_1+v_2,w_1+w_2),\]
and since at this point we certainly have \NFolio{MK26}{449}\[u_1x+v_1y+w_1z\leqq H(u_1,v_1,w_1),\quad u_2x+v_2y+w_2z\leqq H(u_2,v_2,w_2),\]
it follows that we always have
\[\EqKey{en-eq-678-3}H(u_1+u_2,v_1+v_2,w_1+w_2)\leqq H(u_1,v_1,w_1)+H(u_2,v_2,w_2). \tag{3}\]
The maximum of \(-(ux+vy+wz)\) in \(\mathfrak{M}\) is \(H(-u,-v,-w)\), so throughout \(\mathfrak{M}\) we have
\[-H(-u,-v,-w)\leqq ux+vy+wz\leqq H(u,v,w).\]
If the values satisfy \(u,\penalty300 v,\penalty300 w\neq 0,\penalty300 0,\penalty300 0\), then, since \(\mathfrak{M}\) is not to lie wholly in a plane, we must always have
\[\EqKey{en-eq-678-4}H(u,v,w)+H(-u,-v,-w)>0. \tag{4}\]

2. A plane that contains at least one point of the boundary of \(\mathfrak{M}\), but leaves all of \(\mathfrak{M}\) on one side of it except for the points it has in common with \(\mathfrak{M}\), is what we call a \emph{supporting plane to \(\mathfrak{M}\).}

\emph{If \(H(u,v,w)\) is an arbitrary real function of three real arguments \(u\), \(v\), \(w\) that satisfies all the conditions \Go{en-eq-678-1}{(1)}--\Go{en-eq-678-4}{(4)}, we call the region \(\mathfrak{K}\) of points \(x\), \(y\), \(z\) defined by all the inequalities}
\[\EqKey{en-eq-680-5}ux+vy+wz\leqq H(u,v,w) \tag{5}\]
\emph{for all possible systems of values \(u\), \(v\), \(w\) a convex body.}

We call the function \(H\) the \emph{supporting plane function} of \(\mathfrak{K}\), since the inequalities \Go{en-eq-680-5}{(5)} obviously tell us exactly what the supporting planes to \(\mathfrak{K}\) are.

If \(H(u,v,w)\) is derived from the point set \(\mathfrak{M}\) as in 1, then the region \(\mathfrak{K}\) defined by the inequalities \Go{en-eq-680-5}{(5)} is \emph{the smallest convex body containing \(\mathfrak{M}\)}; that is, \(\mathfrak{K}\) is necessarily part of \emph{every} convex body that contains all of \(\mathfrak{M}\).

If \(\mathfrak{K}^{*}\) is a second convex body with supporting plane function \(H^{*}(u,v,w)\), then \(\mathfrak{K}\) is entirely contained in \(\mathfrak{K}^{*}\) if and only if we always have
\[H(u,v,w)\leqq H^{*}(u,v,w).\]

3. A convex body, on the other hand, is completely characterized by these properties: \emph{first}, that every straight line has in common with it a segment, a point, or no point; \emph{second}, that it contains at least four points that do not lie in a plane.

4. If \(\mathfrak{p}\) is an arbitrary point, we mean by \(\mathfrak{K}+\mathfrak{p}\) the body formed from \(\mathfrak{K}\) by the \emph{translation} that takes the origin to \(\mathfrak{p}\). If \(a\), \(b\), \(c\) are the coordinates of \(\mathfrak{p}\), the supporting plane function of \(\mathfrak{K}+\mathfrak{p}\) becomes
\[H(u,v,w)+au+bv+cw.\]

\NFolio{MK26}{450}If we apply to \(\mathfrak{K}\) a \emph{dilatation} from the origin in all directions in a fixed positive ratio \(t:1\), we denote the resulting body by \(t\mathfrak{K}\); a supporting plane function is then \(tH(u,v,w)\).

5. We denote by \(\mathfrak{G}\) the ball \(x^2+y^2+z^2\leqq 1\) of radius 1 with the origin \(\mathfrak{o}\) as its center, by \(\mathfrak{E}\) the sphere \(x^2+y^2+z^2=1\), and by \(\alpha\), \(\beta\), \(\gamma\) the coordinates of an arbitrary point on \(\mathfrak{E}\), or the \emph{direction} from the origin to this point. By property \Go{en-eq-678-2}{(2)}, all the values of the function \(H\) are already determined by its values \(H(\alpha,\beta,\gamma)\) at the points on \(\mathfrak{E}\). We call the inequality
\[\alpha x+\beta y+\gamma z\leqq H(\alpha,\beta,\gamma)\]
the \emph{condition for the supporting plane to \(\mathfrak{K}\) with outward normal \((\alpha,\beta,\gamma)\).}

By properties \Go{en-eq-678-1}{(1)}--\Go{en-eq-678-4}{(4)}, the function \(H(u,v,w)\) is a \emph{continuous} function of its arguments, and consequently the values \(H(\alpha,\beta,\gamma)\) on \(\mathfrak{E}\) have a definite \emph{maximum} \(G\). If a value satisfies \(H(\alpha,\beta,\gamma)\leqq 0\), then by \Go{en-eq-678-4}{(4)} the corresponding value \(H(-\alpha,-\beta,-\gamma)\) is positive and greater in absolute value; thus \(G\) is in any case \(>0\). Using \Go{en-eq-678-3}{(3)} and \Go{en-eq-678-2}{(2)}, we get the inequality
\[\EqKey{en-eq-688-6}|H(u+u_0,v+v_0,w+w_0)-H(u_0,v_0,w_0)|\leqq G\sqrt{u^2+v^2+w^2}. \tag{6}\]

\Head{\SecKey{15-s2}\HeadMark{15-h689}{§ 2. Approximation of an Arbitrary Convex Body by Perfect Ovaloids}§ 2.\NL Approximation of an Arbitrary Convex Body by Perfect Ovaloids.}
6. If \(\varphi=0\) is the equation of a plane and the convex body \(\mathfrak{K}\) lies entirely in the region \(\varphi\leqq 0\), then \(\varphi\leqq 0\) is called a \emph{half-space containing \(\mathfrak{K}\).} If a half-space \(\varphi\leqq 0\) containing \(\mathfrak{K}\) is such that we \emph{cannot} write \(\varphi=t_1\varphi_1+t_2\varphi_2\) with \(t_1>0\), \(t_2>0\) and with \(\varphi_1\leqq 0\), \(\varphi_2\leqq 0\) two \emph{different} half-spaces containing \(\mathfrak{K}\), then \(\varphi\leqq 0\) is called an \emph{extreme half-space containing \(\mathfrak{K}\).} The plane \(\varphi=0\) is then certainly a supporting plane to \(\mathfrak{K}\) and is called an \emph{extreme supporting plane} to \(\mathfrak{K}\). A convex body with a \emph{finite} number of extreme supporting planes is called a \emph{(convex) polyhedron.}

7. By a \emph{perfect ovaloid} we mean a convex body whose \emph{boundary} is defined by an \emph{analytic} equation in the rectangular coordinates \(x\), \(y\), \(z\) and, moreover, has at every point a \emph{well-defined} \emph{tangent plane} that always makes only \emph{first-order contact}.

8. \emph{If \(\mathfrak{K}\) is an arbitrary convex body with the origin as an interior point and \(\varepsilon\) is an arbitrary positive quantity, a perfect ovaloid \(\mathfrak{Q}\) can always be found that contains the body \(\mathfrak{K}\) and is itself contained in \((1+\varepsilon)\mathfrak{K}\).}

\NFolio{MK26}{451}Let \(H(u,v,w)\) be the supporting plane function of \(\mathfrak{K}\). Since the origin lies in the interior of \(\mathfrak{K}\), we have \(H(\alpha,\beta,\gamma)>0\) in every direction. Now let \(g\) be the \emph{minimum} of the values \(H(\alpha,\beta,\gamma)\) on the sphere \(\mathfrak{E}\); then \(g>0\) as well. We imagine all of space filled by a \emph{grid of} equal \emph{cubes} of edge length \(\delta\). Let \(\mathfrak{W}\) be the whole region occupied by all those cubes of the grid that contain even a single point of \(\mathfrak{K}\), and let \(\mathfrak{P}\) be the smallest convex body containing the whole region \(\mathfrak{W}\). Then \(\mathfrak{P}\) is a polyhedron, and for every direction \((\alpha,\beta,\gamma)\) the distance from the origin to the supporting plane to \(\mathfrak{P}\) with \((\alpha,\beta,\gamma)\) as its outward normal is on the one hand \(\geqq H(\alpha,\beta,\gamma)\) and on the other hand
\[\leqq H(\alpha,\beta,\gamma)+\delta\sqrt{3}\leqq H(\alpha,\beta,\gamma)\left(1+\frac{\delta\sqrt{3}}{g}\right).\]
Thus \(\mathfrak{P}\) contains the body \(\mathfrak{K}\) in its interior and is itself entirely contained in \(\left(1+\frac{\delta\sqrt{3}}{g}\right)\mathfrak{K}\).

Let the polyhedron \(\mathfrak{P}\) have \(n\) faces. Since \(\mathfrak{P}\) contains the origin in its interior, we can write the conditions for these \(n\) extreme supporting planes to \(\mathfrak{P}\) in the form
\[\EqKey{en-eq-694-7}\chi_1\leqq 1,\ \chi_2\leqq 1,\ \cdots\ \chi_n\leqq 1, \tag{7}\]
where \(\chi_1\), \(\chi_2\), \(\cdots\) \(\chi_n\) are \emph{homogeneous} linear expressions in \(x\), \(y\), \(z\). Now let \(\omega\) be an arbitrary positive quantity, which we take to be \(>\lg n\), and let \(\mathfrak{Q}\) be the region defined by the inequality
\[\EqKey{en-eq-694-8}\Omega=e^{\omega\chi_1}+e^{\omega\chi_2}+\cdots+e^{\omega\chi_n}\leqq ne^{\omega}. \tag{8}\]

This region \(\mathfrak{Q}\) certainly contains the polyhedron \(\mathfrak{P}\) defined by the inequalities \Go{en-eq-694-7}{(7)}. On the other hand, \(\mathfrak{Q}\) lies entirely in \(\left(1+\frac{\lg n}{\omega}\right)\mathfrak{P}\); for at every point outside the latter polyhedron at least one of the quantities \(\chi_1\), \(\chi_2\), \(\cdots\) \(\chi_n\) is always \(>1+\frac{\lg n}{\omega}\), and so the left-hand side in \Go{en-eq-694-8}{(8)} is \(>ne^{\omega}\). From the way \(\mathfrak{P}\) lies in relation to \(\mathfrak{K}\), it follows further that \(\mathfrak{Q}\) contains the body \(\mathfrak{K}\) and is itself contained in
\[\left(1+\frac{\delta\sqrt{3}}{g}\right)\left(1+\frac{\lg n}{\omega}\right)\mathfrak{K}.\]
We can now take \(\delta\) so small and \(\omega\) so large that the factor multiplying \(\mathfrak{K}\) here is \(\leqq 1+\varepsilon\).

The boundary of \(\mathfrak{Q}\) is the \emph{analytic} surface \(\Omega=ne^{\omega}\). We find the expression
\[\frac{\partial\Omega}{\partial x}x+\frac{\partial\Omega}{\partial y}y+\frac{\partial\Omega}{\partial z}z=\omega\chi_1e^{\omega\chi_1}+\omega\chi_2e^{\omega\chi_2}+\cdots+\omega\chi_ne^{\omega\chi_n}; \tag{9}\]
\NFolio{MK26}{452}on the boundary of \(\mathfrak{Q}\) it is therefore always \(\geqq\omega e^{\omega}-\frac{n-1}{e}\), since at every point there at least one of the quantities satisfies \(\chi\geqq 1\) and, on the other hand, \(\zeta e^{\zeta}\geqq-\frac{1}{e}\) always holds. Taking \(e^{\omega}>n\) into account, we see from this that \(\frac{\partial\Omega}{\partial x}\), \(\frac{\partial\Omega}{\partial y}\), \(\frac{\partial\Omega}{\partial z}\) can never all be zero at the same time on the boundary of \(\mathfrak{Q}\), so there is always a well-defined tangent plane at every point of this boundary.

Further, when \(x\), \(y\), \(z\) are written as linear functions of a parameter \(t\), we always find
\[\EqKey{en-eq-697-10}\frac{d^2\Omega}{dt^2}=\omega^2\left(\left(\frac{d\chi_1}{dt}\right)^2e^{\omega\chi_1}+\left(\frac{d\chi_2}{dt}\right)^2e^{\omega\chi_2}+\cdots+\left(\frac{d\chi_n}{dt}\right)^2e^{\omega\chi_n}\right)>0. \tag{10}\]
It follows from this relation that on an arbitrary straight segment the expression \(\Omega(x,y,z)\) always takes its greatest value at one or both endpoints, and hence that \(\mathfrak{Q}\) always contains, along with any two points, the entire segment joining them. On the other hand, it is clear from \Go{en-eq-697-10}{(10)} that every tangent plane to \(\mathfrak{Q}\) makes only first-order contact with \(\mathfrak{Q}\). Thus \(\mathfrak{Q}\) does indeed have the properties required by our theorem.

9. By this theorem, for a given convex body \(\mathfrak{K}\) that contains the origin \(\mathfrak{o}\) in its interior and has supporting plane function \(H\), we can always construct an infinite sequence of perfect ovaloids \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\cdots\) with supporting plane functions \(Q'\), \(Q''\), \(\cdots\) such that the sequence of quotients
\[\frac{Q'(\alpha,\beta,\gamma)}{H(\alpha,\beta,\gamma)},\ \frac{Q''(\alpha,\beta,\gamma)}{H(\alpha,\beta,\gamma)},\cdots\]
converges to the limit 1, and does so \emph{uniformly} for all systems \(\alpha\), \(\beta\), \(\gamma\) on the whole sphere \(\mathfrak{E}\). When this is the case, we will say that the sequence of convex bodies \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\cdots\) has the convex body \(\mathfrak{K}\) as its \emph{limit}, or \emph{converges} to \(\mathfrak{K}\).

Further, if \(\mathfrak{p}\) is an arbitrary point, we call the body \(\mathfrak{K}+\mathfrak{p}\), which contains \(\mathfrak{p}\) as an interior point, the \emph{limit} of the bodies
\[\mathfrak{Q}'+\mathfrak{p},\ \mathfrak{Q}''+\mathfrak{p},\cdots.\]

\Head{\SecKey{15-s3}\HeadMark{15-h700}{§ 3. Volume of a Convex Body}§ 3.\NL Volume of a Convex Body.}
10. Every convex body has a definite volume and also a definite center of gravity, which is always an interior point of the body.

\NFolio{MK26}{453}11. We introduce polar coordinates for the points \(\alpha\), \(\beta\), \(\gamma\) of the sphere \(\mathfrak{E}\) and set
\[\alpha=\sin\vartheta\cos\psi,\quad \beta=\sin\vartheta\sin\psi,\quad \gamma=\cos\vartheta,\]
taking \(\vartheta\) and \(\psi\) within the limits \(0\leqq\vartheta\leqq\pi\), \(0\leqq\psi\leqq 2\pi\). We write further
\[\begin{aligned}\alpha_1&=\frac{\partial\alpha}{\partial\vartheta}=\cos\vartheta\cos\psi,&\beta_1&=\frac{\partial\beta}{\partial\vartheta}=\cos\vartheta\sin\psi,&\gamma_1&=\frac{\partial\gamma}{\partial\vartheta}=-\sin\vartheta,\\ \alpha_2&=\frac{1}{\sin\vartheta}\frac{\partial\alpha}{\partial\psi}=-\sin\psi,&\beta_2&=\frac{1}{\sin\vartheta}\frac{\partial\beta}{\partial\psi}=\cos\psi,&\gamma_2&=\frac{1}{\sin\vartheta}\frac{\partial\gamma}{\partial\psi}=0;\end{aligned}\]
the three equations
\[\EqKey{en-eq-702-11}\xi=\alpha_1x+\beta_1y+\gamma_1z,\quad \eta=\alpha_2x+\beta_2y+\gamma_2z,\quad \zeta=\alpha x+\beta y+\gamma z \tag{11}\]
then always give an orthogonal transformation of the coordinates \(x\), \(y\), \(z\) with determinant \(=+1\).

12. Let \(\mathfrak{K}\) be a perfect ovaloid, \(\mathfrak{F}\) its bounding surface, and \(H(u,v,w)\) the supporting plane function of \(\mathfrak{K}\). We write
\[H(\alpha,\beta,\gamma)=H(\vartheta,\psi)=H.\]
The supporting plane to \(\mathfrak{K}\) with outward normal \((\alpha,\beta,\gamma)\) has the equation
\[\EqKey{en-eq-703-12}\zeta=H(\vartheta,\psi); \tag{12}\]
here it is also a tangent plane to \(\mathfrak{F}\) and touches \(\mathfrak{F}\) at a definite point \(\mathfrak{p}\). The whole surface \(\mathfrak{F}\) is thus put into pointwise correspondence with the sphere \(\mathfrak{E}\) by parallel normals. Let \(x\), \(y\), \(z\), \(\alpha\), \(\beta\), \(\gamma\), \(\vartheta\), \(\psi\) now stand specifically for the corresponding data of the point \(\mathfrak{p}\), and let us indicate changes in these quantities in passing to another point on \(\mathfrak{F}\) by prefixing \(\Delta\); further, let \(\Delta\xi\), \(\Delta\eta\), \(\Delta\zeta\) denote the values of the expressions \Go{en-eq-702-11}{(11)} when \(\Delta x\), \(\Delta y\), \(\Delta z\) replace \(x\), \(y\), \(z\) in them. Then on \(\mathfrak{F}\) in a certain neighborhood of \(\mathfrak{p}\) we have an expansion of \(\Delta\zeta\) in powers of \(\Delta\xi\), \(\Delta\eta\):
\[\Delta\zeta=-\frac{1}{2}(\mathrm{P}\Delta\xi^2+2\Sigma\Delta\xi\Delta\eta+\mathrm{T}\Delta\eta^2)+(\Delta\xi,\Delta\eta)_3+\cdots.\]
The quadratic terms in it form a negative definite form, so \(\mathrm{P}>0\), \(\mathrm{P}\mathrm{T}-\Sigma^2>0\). Since \(\mathrm{P}\mathrm{T}-\Sigma^2\neq 0\), we can then, in a certain neighborhood of \(\mathfrak{p}\), express the values \(\Delta\xi\), \(\Delta\eta\) in terms of \(\frac{\partial\Delta\zeta}{\partial\Delta\xi}\) and \(\frac{\partial\Delta\zeta}{\partial\Delta\eta}\); these last quantities can be written at once in terms of \(\Delta\alpha\), \(\Delta\beta\), \(\Delta\gamma\). We see from this that the coordinates \(x\), \(y\), \(z\) of the point \(\mathfrak{p}\) of \(\mathfrak{F}\) where the outward normal has direction \(\alpha\), \(\beta\), \(\gamma\), and in turn the corresponding value \(H(\alpha,\beta,\gamma)\), are \emph{analytic} functions of the quantities \(\alpha\), \(\beta\), \(\gamma\) on \(\mathfrak{E}\).

\NFolio{MK26}{454}Since the plane \Go{en-eq-703-12}{(12)} is a tangent plane to \(\mathfrak{F}\), we have
\[\EqKey{en-eq-704-13}\alpha\frac{\partial x}{\partial\vartheta}+\beta\frac{\partial y}{\partial\vartheta}+\gamma\frac{\partial z}{\partial\vartheta}=0, \quad \frac{1}{\sin\vartheta}\left(\alpha\frac{\partial x}{\partial\psi}+\beta\frac{\partial y}{\partial\psi}+\gamma\frac{\partial z}{\partial\psi}\right)=0, \tag{13}\]
and in view of this, the general formulas \Go{en-eq-702-11}{(11)} give us the following equations for finding the coordinates \(x\), \(y\), \(z\) of the point \(\mathfrak{p}\):
\[\EqKey{en-eq-704-14}\xi=\frac{\partial H(\vartheta,\psi)}{\partial\vartheta}, \quad \eta=\frac{1}{\sin\vartheta}\frac{\partial H(\vartheta,\psi)}{\partial\psi}, \quad \zeta=H(\vartheta,\psi). \tag{14}\]

13. To express the volume \(V\) of the body \(\mathfrak{K}\), we now divide the sphere \(\mathfrak{E}\) into surface elements \(d\omega=\sin\vartheta d\vartheta d\psi\). Each element \(d\omega\) has as its image by parallel normals an element \(df\) on the surface \(\mathfrak{F}\), and in each case we construct the pyramid with the origin \(\mathfrak{o}\) as its vertex and the element \(df\) as its base. The height of this pyramid, taken with a certain sign, is \(=H(\alpha,\beta,\gamma)\), and its volume with the same sign is therefore
\[\EqKey{en-eq-705-15}\frac{1}{3}Hdf=\frac{1}{3}\left|x,\frac{\partial x}{\partial\vartheta},\frac{\partial x}{\partial\psi}\right|d\vartheta d\psi. \tag{15}\]
(Here and in what follows, we denote a three-row determinant whose first-row entries depend on the coordinate \(x\) and whose second- and third-row entries are to be written in the same way using \(y\) and \(z\), respectively, simply by giving the first row alone.) The body \(\mathfrak{K}\) is now the aggregate of all these elementary pyramids in such a way that its volume is exactly
\[\EqKey{en-eq-705-16}V=\frac{1}{3}\int Hdf=\frac{1}{3}\int\int\left|x,\frac{\partial x}{\partial\vartheta},\frac{\partial x}{\partial\psi}\right|d\vartheta d\psi, \tag{16}\]
where the integrals are to extend over the whole surface \(\mathfrak{F}\) and the whole sphere \(\mathfrak{E}\), respectively.

14. We now set
\[\begin{gathered}\alpha\frac{\partial^{2}x}{\partial\vartheta^{2}}+\beta\frac{\partial^{2}y}{\partial\vartheta^{2}}+\gamma\frac{\partial^{2}z}{\partial\vartheta^{2}}=-R, \quad \frac{1}{\sin\vartheta}\left(\alpha\frac{\partial^{2}x}{\partial\vartheta\partial\psi}+\beta\frac{\partial^{2}y}{\partial\vartheta\partial\psi}+\gamma\frac{\partial^{2}z}{\partial\vartheta\partial\psi}\right)=-S, \\ \frac{1}{\sin^{2}\vartheta}\left(\alpha\frac{\partial^{2}x}{\partial\psi^{2}}+\beta\frac{\partial^{2}y}{\partial\psi^{2}}+\gamma\frac{\partial^{2}z}{\partial\psi^{2}}\right)=-T.\end{gathered}\]
Differentiating the two equations \Go{en-eq-704-13}{(13)}, once with respect to \(\vartheta\) and once with respect to \(\psi\), gives us the further relations
\[\begin{aligned}R&=\alpha_1\frac{\partial x}{\partial\vartheta}+\beta_1\frac{\partial y}{\partial\vartheta}+\gamma_1\frac{\partial z}{\partial\vartheta}, \quad S=\frac{1}{\sin\vartheta}\left(\alpha_1\frac{\partial x}{\partial\psi}+\beta_1\frac{\partial y}{\partial\psi}+\gamma_1\frac{\partial z}{\partial\psi}\right), \\ S&=\alpha_2\frac{\partial x}{\partial\vartheta}+\beta_2\frac{\partial y}{\partial\vartheta}+\gamma_2\frac{\partial z}{\partial\vartheta}, \quad T=\frac{1}{\sin\vartheta}\left(\alpha_2\frac{\partial x}{\partial\psi}+\beta_2\frac{\partial y}{\partial\psi}+\gamma_2\frac{\partial z}{\partial\psi}\right).\end{aligned}\]
Now
\[\Delta x=\frac{\partial x}{\partial\vartheta}\Delta\vartheta+\frac{\partial x}{\partial\psi}\Delta\psi+\frac{1}{2}\left(\frac{\partial^{2}x}{\partial\vartheta^{2}}\Delta\vartheta^{2}+2\frac{\partial^{2}x}{\partial\vartheta\partial\psi}\Delta\vartheta\Delta\psi+\frac{\partial^{2}x}{\partial\psi^{2}}\Delta\psi^{2}\right)+\cdots,\cdots;\]
\NFolio{MK26}{455}in view of these last expressions and of \Go{en-eq-704-13}{(13)}, we then get from equations \Go{en-eq-702-11}{(11)}
\[\begin{gathered}\Delta\xi=R\Delta\vartheta+S\sin\vartheta\Delta\psi+\cdots, \quad \Delta\eta=S\Delta\vartheta+T\sin\vartheta\Delta\psi+\cdots, \\ \Delta\zeta=-\frac{1}{2}(R\Delta\vartheta^{2}+2S\sin\vartheta\Delta\vartheta\Delta\psi+T\sin^{2}\vartheta\Delta\psi^{2})+\cdots,\end{gathered}\]
and eliminating \(\Delta\vartheta\) and \(\Delta\psi\) from these gives an expansion
\[\Delta\zeta=-\frac{1}{2}\left(\frac{T\Delta\xi^{2}-2S\Delta\xi\Delta\eta+R\Delta\eta^{2}}{RT-S^{2}}\right)+(\Delta\xi,\Delta\eta)_3+\cdots.\]

From this we read off the quantities \(\mathrm{P}\), \(\Sigma\), \(\mathrm{T}\) used in 12:
\[\mathrm{P}=\frac{T}{RT-S^{2}}, \quad \Sigma=\frac{-S}{RT-S^{2}}, \quad \mathrm{T}=\frac{R}{RT-S^{2}},\]
so that
\[RT-S^{2}=\frac{1}{\mathrm{P}\mathrm{T}-\Sigma^{2}}\]
gives \emph{the product}, and
\[R+T=\frac{\mathrm{P}+\mathrm{T}}{\mathrm{P}\mathrm{T}-\Sigma^{2}}\]
\emph{the sum of the principal radii of curvature} of the surface \(\mathfrak{F}\) at the point \(\mathfrak{p}\), while the inclination of the lines of curvature on \(\mathfrak{F}\) through \(\mathfrak{p}\) to the directions \(\alpha_1\), \(\beta_1\), \(\gamma_1\); \(\alpha_2\), \(\beta_2\), \(\gamma_2\) depends on \(\frac{2S}{R-T}\).

Starting from the relations \Go{en-eq-704-14}{(14)}, we get the following expressions for \(R\), \(S\), \(T\) in terms of the function \(H=H(\vartheta,\psi)\) alone:
\[\EqKey{en-eq-708-17}\left\{\begin{aligned}R&=\frac{\partial^{2}H}{\partial\vartheta^{2}}+H, \\ S&=\frac{1}{\sin\vartheta}\frac{\partial^{2}H}{\partial\vartheta\partial\psi}-\frac{\cos\vartheta}{\sin^{2}\vartheta}\frac{\partial H}{\partial\psi}, \\ T&=\frac{1}{\sin^{2}\vartheta}\frac{\partial^{2}H}{\partial\psi^{2}}+\frac{\cos\vartheta}{\sin\vartheta}\frac{\partial H}{\partial\vartheta}+H.\end{aligned}\right. \tag{17}\]
Here we always have \(R>0\), \(RT-S^{2}>0\), and these inequalities already include in full the general conditions \Go{en-eq-678-1}{(1)}--\Go{en-eq-678-4}{(4)} for the supporting plane function \(H\).

If we multiply the determinant \(\left|x,\frac{\partial x}{\partial\vartheta},\frac{\partial x}{\partial\psi}\right|\) on the left by the determinant \(1\) of the substitution \Go{en-eq-702-11}{(11)}, we find that it is \(=H(RT-S^{2})\sin\vartheta\), so that \Go{en-eq-705-15}{(15)} gives
\[\EqKey{en-eq-709-18}df=(RT-S^{2})d\omega \tag{18}\]
and \Go{en-eq-705-16}{(16)} gives
\[V=\frac{1}{3}\int H(RT-S^{2})d\omega. \tag{19}\]

\NFolio{MK26}{456}\emph{The volume \(V\) thus appears as a certain homogeneous expression of degree three in the values \(H(\vartheta,\psi)\).}

15. If a convex body \(\mathfrak{K}\) is the limit of an infinite sequence of perfect ovaloids \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\cdots\), then the volumes of these ovaloids converge to the volume of \(\mathfrak{K}\). This fact follows solely from the circumstance that when one ovaloid contains another, the former always has a larger volume. Further, the coordinates of the centers of gravity of \(\mathfrak{Q}'\), \(\mathfrak{Q}''\), \(\cdots\) converge to the coordinates of the center of gravity of \(\mathfrak{K}\).

\Head{\SecKey{15-s4}\HeadMark{15-h712}{§ 4. Families of Convex Bodies. Mixed Volume of Three Bodies}§ 4.\NL Families of Convex Bodies. Mixed Volume of Three Bodies.}
16. If \(H_1\), \(H_2\), \(\cdots\) \(H_m\) are the supporting plane functions of \(m\) convex bodies \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\cdots\) \(\mathfrak{K}_m\), then the function
\[H(u,v,w)=t_1H_1(u,v,w)+t_2H_2(u,v,w)+\cdots+t_mH_m(u,v,w),\]
when the parameters \(t_1\), \(t_2\), \(\cdots\) \(t_m\) are all \(\geqq 0\) but not all \(=0\), also always satisfies all the conditions \Go{en-eq-678-1}{(1)}--\Go{en-eq-678-4}{(4)} in \Go{en-15-s1}{§ 1} and is therefore again the supporting plane function of a convex body. We denote this body by
\[\EqKey{en-eq-713-20}\mathfrak{K}=t_1\mathfrak{K}_1+t_2\mathfrak{K}_2+\cdots+t_m\mathfrak{K}_m \tag{20}\]
and call the totality of the bodies \(\mathfrak{K}\) that can be derived in this way from given basic bodies \(\mathfrak{K}_i\) a \emph{family of convex bodies.}

17. If \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\cdots\) \(\mathfrak{K}_m\) are \emph{perfect ovaloids}, the same holds for every body \(\mathfrak{K}\) of the family \Go{en-eq-713-20}{(20)}. If we denote the points on the boundaries of \(\mathfrak{K}\), \(\mathfrak{K}_i\) where there is a given (and the same) outward normal \(\alpha\), \(\beta\), \(\gamma\) by \(x\), \(y\), \(z\); \(x_i\), \(y_i\), \(z_i\), then from equations \Go{en-eq-704-14}{(14)} we find that the following relations hold:
\[\EqKey{en-eq-714-21}x=t_1x_1+t_2x_2+\cdots+t_mx_m,\cdots. \tag{21}\]
Now if we express the volume \(V\) of \(\mathfrak{K}\) by formula \Go{en-eq-705-16}{(16)}, these equations \Go{en-eq-714-21}{(21)} give \(V\) as a homogeneous expression of degree three in the parameters \(t_i\):
\[\EqKey{en-eq-714-22}V=\sum V_{jkl}t_jt_kt_l \quad (j,k,l=1,2,\cdots m). \tag{22}\]
We take the coefficients \(V_{jkl}\) whose indices are not all equal to be introduced in such a way that they do not change when the indices are permuted. Each coefficient \(V_{jkl}\) depends only on the three corresponding bodies \(\mathfrak{K}_j\), \(\mathfrak{K}_k\), \(\mathfrak{K}_l\); we also denote it by \(V(\mathfrak{K}_j,\mathfrak{K}_k,\mathfrak{K}_l)\) and call it the \emph{mixed volume} of the bodies \(\mathfrak{K}_j\), \(\mathfrak{K}_k\), \(\mathfrak{K}_l\).

\NFolio{MK26}{457}18. Let us now consider the mixed volume \(V_{123}=V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) of three perfect ovaloids \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\). If we write
\[J_{123}=\frac{1}{3}\int\int\left|x_1,\frac{\partial x_2}{\partial\vartheta},\frac{\partial x_3}{\partial\psi}\right|d\vartheta d\psi\]
and define the analogous expressions for the permutations of the indices \(1\), \(2\), \(3\), then
\[6V_{123}=(J_{123}+J_{132})+(J_{231}+J_{213})+(J_{312}+J_{321}).\]
Now
\[\begin{aligned}\frac{1}{3}\int\int\frac{\partial}{\partial\vartheta}\left|x_1,x_2,\frac{\partial x_3}{\partial\psi}\right|d\vartheta d\psi&=J_{123}-J_{213}+\frac{1}{3}\int\int\left|x_1,x_2,\frac{\partial^{2}x_3}{\partial\vartheta\partial\psi}\right|d\vartheta d\psi, \\ \frac{1}{3}\int\int\frac{\partial}{\partial\psi}\left|x_1,x_2,\frac{\partial x_3}{\partial\vartheta}\right|d\vartheta d\psi&=J_{231}-J_{132}+\frac{1}{3}\int\int\left|x_1,x_2,\frac{\partial^{2}x_3}{\partial\vartheta\partial\psi}\right|d\vartheta d\psi.\end{aligned}\]
The left-hand sides of these two equations are zero because the integrands are derivatives with respect to \(\vartheta\) and \(\psi\), respectively, and the integrations extend over the whole sphere \(\mathfrak{E}\). Subtracting the relations that follow gives
\[\EqKey{en-eq-715-23}J_{123}+J_{132}=J_{231}+J_{213}; \tag{23}\]
then, by cyclically permuting \(1\), \(2\), \(3\) here, we find that these expressions are also \(=J_{312}+J_{321}\), so that
\[V_{123}=\frac{1}{2}(J_{123}+J_{132}).\]

If in \(J_{123}\) we multiply the determinant \(\left|x_1,\frac{\partial x_2}{\partial\vartheta},\frac{\partial x_3}{\partial\psi}\right|\) on the left by the determinant \(1\) of the substitution \Go{en-eq-702-11}{(11)}, and give the corresponding subscripts to the expressions \(R\), \(S\), \(T\) formed according to formulas \Go{en-eq-708-17}{(17)} for \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), we get
\[J_{123}=\frac{1}{3}\int H_1(R_2T_3-S_2S_3)d\omega;\]
we express \(J_{132}\) in the same way, and finally get
\[\EqKey{en-eq-716-24}V_{123}=\frac{1}{6}\int H_1(R_2T_3-2S_2S_3+T_2R_3)d\omega. \tag{24}\]
\emph{By equation} \Go{en-eq-715-23}{(23)} \emph{this expression has the important property that it does not change its value under arbitrary permutations of \(1\), \(2\), \(3\).}

19. We make a few simple observations about this formula. The quantities \(R_3\), \(S_3\), \(T_3\) are unchanged by a translation of \(\mathfrak{K}_3\), so \(V_{123}\) is unchanged as well; and since \(V_{123}=V_{231}=V_{132}\), we have the following in general:

\NFolio{MK26}{458}\emph{The value \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) is unchanged by arbitrary translations of the individual bodies \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\).}

The expression \(R_2T_3-2S_2S_3+T_2R_3\), as the simultaneous invariant of two positive definite binary quadratic forms, is always \(>0\). If \(\mathfrak{K}_1\) has the origin in its interior (as can always be arranged by translating \(\mathfrak{K}_1\)), then \(H_1(\vartheta,\psi)>0\) throughout, and in that case \(V_{123}>0\) as well. In view of the theorem just proved, we therefore have in general:

\emph{The quantity \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) is always \(>0\).}

If the body \(\mathfrak{K}_1\) is contained in another perfect ovaloid \(\mathfrak{K}_1^{*}\) with supporting plane function \(H_1^{*}\), then \(H_1(\vartheta,\psi)\leqq H_1^{*}(\vartheta,\psi)\) always holds, and from \Go{en-eq-716-24}{(24)} we read off
\[V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\leqq V(\mathfrak{K}_1^{*},\mathfrak{K}_2,\mathfrak{K}_3). \tag{25}\]
Finally we note the rule: if \(t\) is a positive factor, then
\[\EqKey{en-eq-721-26}V(t\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)=tV(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3). \tag{26}\]

20. If the bodies \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) are all identical to one and the same body \(\mathfrak{K}\), then \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) becomes the \emph{volume} of \(\mathfrak{K}\).

The supporting plane function of the ball \(\mathfrak{G}(x^{2}+y^{2}+z^{2}\leqq 1)\) is constant, \(=1\), for the systems \(\alpha\), \(\beta\), \(\gamma\) on \(\mathfrak{E}\). If \(H\), \(R\), \(S\), \(T\) refer to a perfect ovaloid \(\mathfrak{K}\) and we denote its surface element by \(df\) and its entire \emph{surface area} by \(O\), it follows from \Go{en-eq-716-24}{(24)} that
\[3V(\mathfrak{G},\mathfrak{K},\mathfrak{K})=\int(RT-S^{2})d\omega=\int df=O, \tag{27}\]
and by \Go{en-eq-715-23}{(23)} we also arrive at the expression
\[O=3V(\mathfrak{K},\mathfrak{G},\mathfrak{K})=\frac{1}{2}\int H(R+T)d\omega. \tag{28}\]
On the other hand,
\[3V(\mathfrak{G},\mathfrak{G},\mathfrak{K})=\frac{1}{2}\int(R+T)d\omega=\int\frac{\frac{1}{2}(R+T)}{RT-S^{2}}df; \tag{29}\]
the quantity \(\frac{\frac{1}{2}(R+T)}{RT-S^{2}}\) here means the mean curvature at the surface element \(df\), and we may thus call \(3V(\mathfrak{G},\mathfrak{G},\mathfrak{K})\) \emph{the integral of the mean curvature} of \(\mathfrak{K}\). We then also have the relation
\[3V(\mathfrak{G},\mathfrak{G},\mathfrak{K})=3V(\mathfrak{K},\mathfrak{G},\mathfrak{G})=\int Hd\omega. \tag{30}\]

21. If \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\cdots\) \(\mathfrak{K}_m\) are arbitrary convex bodies, then by \Go{en-15-s2}{§ 2} we can represent each of these bodies \(\mathfrak{K}_i\) as the limit of a sequence of perfect \NFolio{MK26}{459}ovaloids \(\mathfrak{Q}_i\). Using the rules derived in 19, we can then show that each expression \(V(\mathfrak{Q}_j,\mathfrak{Q}_k,\mathfrak{Q}_l)\) always converges to a definite limit independent of the choice of the approximating ovaloids. We denote this limit by \(V(\mathfrak{K}_j,\mathfrak{K}_k,\mathfrak{K}_l)\) and call it the \emph{mixed volume of} \(\mathfrak{K}_j\), \(\mathfrak{K}_k\), \(\mathfrak{K}_l\). All the rules in 19 and the expansion \Go{en-eq-714-22}{(22)} then carry over at once to arbitrary convex bodies.

There are some fundamental inequalities for mixed volumes, culminating in the theorem that any three bodies of volume \(1\) always give a mixed volume \(\geqq 1\). To prepare for the proof of these inequalities, we first deal with the corresponding questions in the plane.

\Head{\SecKey{15-s5}\HeadMark{15-h726}{§ 5. Ovals. Mixed Area of Two Ovals}§ 5.\NL Ovals. Mixed Area of Two Ovals.}
22. We now consider figures in a plane \(z=\text{const.}\) Let \(H(u,v)\) be a real function of two real arguments with the properties:
\[\begin{aligned}&H(0,0)=0, \quad H(tu,tv)=tH(u,v), \quad \text{if } t>0 \text{ holds}, \\ &H(u_1+u_2,v_1+v_2)\leqq H(u_1,v_1)+H(u_2,v_2), \\ &H(u,v)+H(-u,-v)>0, \quad \text{if } u,v\neq 0,0 \text{ holds}.\end{aligned}\]
We call the region \(\mathfrak{F}\) of points \(x\), \(y\) in the plane \(z=\text{const.}\) defined by all the inequalities
\[ux+vy\leqq H(u,v)\]
for all possible systems \(u\), \(v\) an \emph{oval} in this plane, and we call \(H(u,v)\) the \emph{supporting line function} of this oval. Every such oval \(\mathfrak{F}\) has a definite area and also a definite center of gravity; the center of gravity is always an interior point of the oval.

If \(s\) is a positive value \(>0\), then \(sH(u,v)\) is again the supporting line function of an oval, which we then call \(s\mathfrak{F}\).

23. We call an oval \(\mathfrak{F}\) a \emph{perfect oval} if the boundary of \(\mathfrak{F}\) is given by an \emph{analytic} equation in \(x\), \(y\) and at every point has a \emph{well-defined} \emph{tangent} that always makes only \emph{first-order contact}.

If \(\mathfrak{F}\) is an arbitrary oval with the origin as its center of gravity, and \(\varepsilon\) is an arbitrary positive quantity, we can always find a perfect oval \(\mathfrak{F}^{*}\), also with the origin as its center of gravity, that contains \(\mathfrak{F}\) and is itself entirely contained in \((1+\varepsilon)\mathfrak{F}\). Every oval can be represented as the \emph{limit} of perfect ovals with the same center of gravity.

\NFolio{MK26}{460}24. Let \(\mathfrak{F}\) be a perfect oval and \(H(u,v)\) its supporting line function. We denote by \(\alpha\), \(\beta\) the coordinates of a point on the circle \(x^{2}+y^{2}=1\), or the direction from \(x=0\), \(y=0\) to that point, introduce \(\alpha=\cos\vartheta\), \(\beta=\sin\vartheta\), \(0\leqq\vartheta\leqq 2\pi\), and write \(H(\alpha,\beta)=H(\vartheta)=H\). The radius of curvature of the boundary of \(\mathfrak{F}\) at a point \(\mathfrak{p}\) where the outward normal has direction \((\alpha,\beta)\) is \(R=H+\frac{\partial^{2}H}{\partial\vartheta^{2}}\), and the area of \(\mathfrak{F}\) is given by the expression
\[\EqKey{en-eq-731-31}F=\frac{1}{2}\int\limits_{0}^{2\pi}H\left(H+\frac{\partial^{2}H}{\partial\vartheta^{2}}\right)d\vartheta. \tag{31}\]

We have a few more observations to make about the area of \(\mathfrak{F}\), which we will use shortly.

Let \(a\) be the least and \(A\) the greatest value of \(x\) in \(\mathfrak{F}\), and, for an \(x\) that is \(\geqq a\) and \(\leqq A\), let us denote by \(y(x)\) the length of the chord of \(\mathfrak{F}\) parallel to the \(y\)-axis along which the corresponding abscissa \(x\) is constant. The function \(y(x)\) is regular in the interior of the interval \(a\leqq x\leqq A\) and approaches zero continuously at the endpoints. \emph{Furthermore, \(\frac{dy}{dx}\) is a function that always decreases as \(x\) increases in this interval.} It follows in particular that
\[\frac{\int\limits_{a}^{x}\frac{dy}{dx}dx}{\int\limits_{a}^{x}dx}=\frac{y}{x-a}\]
is always a decreasing function of \(x\), and similarly \(\frac{y}{A-x}\) is always an increasing function of \(x\).

The area \(F\) of \(\mathfrak{F}\) can also be written
\[\EqKey{en-eq-734-32}F=\int\limits_{a}^{A}y(x)dx. \tag{32}\]

Now if, for \(a\leqq x\leqq A\), we set
\[\int\limits_{a}^{x}y(x)dx=\tau F,\]
then \(\tau=\tau(x)\) is a function of the upper limit \(x\) of this integral that \emph{increases} \emph{continuously} from \(0\) to \(1\) as \(x\) runs from \(a\) to \(A\); \emph{so we can, conversely, take the upper limit of this integral to be a} \NFolio{MK26}{461}\emph{definite function \(x(\tau)\) of the value \(\tau\) in the interval \(0\leqq\tau\leqq 1\).} We have
\[y\frac{dx}{d\tau}=F, \quad \frac{d(y^{2})}{d\tau}=2F\frac{dy}{dx}.\]
By the second equation here, \(\frac{d(y^{2})}{d\tau}\) is a function that always decreases as \(\tau\) increases; hence \(\frac{y^{2}}{\tau}\) is always a decreasing function of \(\tau\), and \(\frac{y^{2}}{1-\tau}\) always an increasing one.

Let the length of the chord \(\mathfrak{b}\mathfrak{c}\) of \(\mathfrak{F}\) on the line \(x=\frac{a+A}{2}\), that is, \(y\left(\frac{a+A}{2}\right)\), be \(=h\). The tangents to \(\mathfrak{F}\) at the endpoints of this chord form, with the lines \(x=a\) and \(x=A\), a trapezoid containing all of \(\mathfrak{F}\); hence
\[\EqKey{en-eq-736-33}(A-a)h\geqq F. \tag{33}\]
On the other hand, \(\mathfrak{F}\) contains the triangle \(\mathfrak{a}\mathfrak{b}\mathfrak{c}\) with that chord \(\mathfrak{b}\mathfrak{c}\) as its base and its vertex at the point \(\mathfrak{a}\) of \(\mathfrak{F}\) where \(x=a\); therefore
\[\frac{1}{4}(A-a)h<\tau\left(\frac{a+A}{2}\right)F,\]
from which, in view of \Go{en-eq-736-33}{(33)}, we now get \(\tau\left(\frac{a+A}{2}\right)>\frac{1}{4}\); similarly we find \(\tau\left(\frac{a+A}{2}\right)<\frac{3}{4}\).

Consequently, for a value \(\tau>\frac{3}{4}\) we always have \(x(\tau)>\frac{a+A}{2}\). Since \(\frac{y}{A-x}\) and \(\frac{y^{2}}{1-\tau}\) increase as \(x\) and \(\tau\) increase, respectively, we then have
\[\frac{y}{A-x}>\frac{h}{\frac{1}{2}(A-a)}, \quad (1-\tau)F=\int\limits_{x}^{A}ydx>\frac{(A-x)^{2}h}{A-a},\]
from which \Go{en-eq-736-33}{(33)} yields
\[\EqKey{en-eq-737-34}A-x(\tau)<(A-a)\sqrt{1-\tau}; \tag{34}\]
on the other hand, we get
\[\EqKey{en-eq-737-35}\frac{y^{2}}{1-\tau}>\frac{h^{2}}{1-\tau\left(\frac{a+A}{2}\right)}>\frac{4}{3}h^{2}, \quad \frac{y^{2}}{\tau}>\frac{4}{3}\frac{(1-\tau)}{\tau}\frac{F^{2}}{(A-a)^{2}}. \tag{35}\]

If we assume that the center of gravity of \(\mathfrak{F}\) lies at the origin, then considering the \(x\)-coordinate of the center of gravity gives the equation
\[0=\frac{1}{F}\int\limits_{a}^{A}xydx=\int\limits_{0}^{1}xd\tau,\]
\NFolio{MK26}{462}from which integration by parts gives
\[\EqKey{en-eq-738-36}A=\int\limits_{a}^{A}\tau dx, \quad A=F\int\limits_{0}^{1}\frac{\tau d\tau}{y}. \tag{36}\]
If we divide \(\mathfrak{F}\) into triangles with \(\mathfrak{a}\) as their vertex and the individual arc elements along the perimeter of \(\mathfrak{F}\) as their bases, then for the center of gravity of each of these triangles we obviously have \(A-x>\frac{1}{3}(A-a)\). The same relation must therefore hold for the center of gravity of \(\mathfrak{F}\) itself; that is, we have
\[\EqKey{en-eq-738-37}A>\frac{A-a}{3}. \tag{37}\]

25. Let \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) be two arbitrary ovals and \(H_1(u,v)\), \(H_2(u,v)\) their supporting line functions. Then \((1-t)H_1(u,v)+tH_2(u,v)\), if \(t>0\) and \(<1\), is always also the supporting line function of an oval, which we denote by \(\mathfrak{F}=(1-t)\mathfrak{F}_1+t\mathfrak{F}_2\). The following way of generating the same oval is dual to this construction of \(\mathfrak{F}\). Join each point \(\mathfrak{f}_1\) of \(\mathfrak{F}_1\) to each point \(\mathfrak{f}_2\) of \(\mathfrak{F}_2\), and always divide the joining segment \(\mathfrak{f}_1\mathfrak{f}_2\) at a point \(\mathfrak{f}\) so that
\[\mathfrak{f}=(1-t)\mathfrak{f}_1+t\mathfrak{f}_2\]
(that is, so that the lengths of the segments \(\mathfrak{f}_1\mathfrak{f}\) and \(\mathfrak{f}\mathfrak{f}_2\) are in the ratio \(t:1-t\)). The set of all distinct points \(\mathfrak{f}\) found in this way then forms exactly the region of the oval \(\mathfrak{F}\). In this construction of \(\mathfrak{F}\) it is convenient to think of \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) as lying in two different planes \(z=\text{const.}\), say \(\mathfrak{F}_1\) in \(z=0\) and \(\mathfrak{F}_2\) in \(z=1\). Then \(\mathfrak{F}=(1-t)\mathfrak{F}_1+t\mathfrak{F}_2\) is the cut made by the plane \(z=t\) through the smallest convex body that contains both ovals \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) in their entirety.

The area of the oval \(\mathfrak{F}\) has an expression
\[\EqKey{en-eq-740-38}F=(1-t)^{2}F_{11}+2(1-t)tF_{12}+t^{2}F_{22}, \tag{38}\]
where \(F_{11}\) stands for the area of \(\mathfrak{F}_1\), \(F_{22}\) for that of \(\mathfrak{F}_2\), and \(F_{12}\) for a further constant, which we call the \emph{mixed area} of \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\). \(F_{12}\) does not change under arbitrary translations of \(\mathfrak{F}_1\) or of \(\mathfrak{F}_2\).

If \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) are perfect ovals, then starting from formula \Go{en-eq-731-31}{(31)} we find
\[F_{12}=\frac{1}{2}\int\limits_{0}^{2\pi}H_1\left(H_2+\frac{\partial^{2}H_2}{\partial\vartheta^{2}}\right)d\vartheta=\frac{1}{2}\int\limits_{0}^{2\pi}H_2\left(H_1+\frac{\partial^{2}H_1}{\partial\vartheta^{2}}\right)d\vartheta,\]
where \(H_1\) stands for \(H_1(\cos\vartheta,\sin\vartheta)\) and \(H_2\) for \(H_2(\cos\vartheta,\sin\vartheta)\).

\NFolio{MK26}{463}If \(\mathfrak{F}_2\) is the disk \(x^{2}+y^{2}\leqq 1\), then \(H_2\) is constant here, \(=1\), \(F_{22}=\pi\), and \(2F_{12}\) becomes the \emph{length of the perimeter} of \(\mathfrak{F}_1\).

26. We now want to prove the theorem \emph{that the following inequality always holds:}
\[\EqKey{en-eq-743-39}F_{12}\geqq\sqrt{F_{11}F_{22}}. \tag{39}\]
This inequality is equivalent to the following relation for the expression \(F\) expanded in \Go{en-eq-740-38}{(38)}:
\[\EqKey{en-eq-743-40}\sqrt{F}\geqq(1-t)\sqrt{F_{11}}+t\sqrt{F_{22}}. \tag{40}\]

It is especially valuable to settle the limiting cases of inequality \Go{en-eq-743-39}{(39)} as well. We will get the corollary \emph{that equality holds in this inequality if and only if \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) are homothetic} (that is, they can be obtained from one another by translation and dilatation, and are similar and similarly situated).

For simplicity we take the center of gravity of \(\mathfrak{F}_1\) and that of \(\mathfrak{F}_2\) to lie at the origin (as can always be arranged by translating these ovals). Then \(H_1(\alpha,\beta)\) and \(H_2(\alpha,\beta)\) are always \(>0\). On the circle \(\alpha^{2}+\beta^{2}=1\) the function
\[\EqKey{en-eq-745-41}\frac{\sqrt{F_{11}}H_2(\alpha,\beta)}{\sqrt{F_{22}}H_1(\alpha,\beta)}, \tag{41}\]
which is continuous there, has a definite \emph{maximum}, which we call \(D\). What this value means is that the oval \(\frac{1}{\sqrt{F_{22}}}\mathfrak{F}_2\) of area \(1\) is contained in the oval \(\frac{s}{\sqrt{F_{11}}}\mathfrak{F}_1\) of area \(s^{2}\) if \(s\geqq D\), but is not entirely contained in it if \(s<D\). If \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) are homothetic, the ovals \(\frac{1}{\sqrt{F_{22}}}\mathfrak{F}_2\) and \(\frac{1}{\sqrt{F_{11}}}\mathfrak{F}_1\) coincide, so their mixed area is also \(=1\), hence \(F_{12}=\sqrt{F_{11}F_{22}}\), while on the other hand \(D=1\).

Now let us pursue the assumption that \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) are \emph{not homothetic}. Then we must have \(D>1\). We will now establish an inequality
\[\frac{F_{12}}{\sqrt{F_{11}F_{22}}}-1\geqq\Pi(D),\]
where \(\Pi(D)\) will be a continuous function of \(D\) that is always \(>0\) for a value \(D>1\). This relation makes it plain that we always have \(F_{12}>\sqrt{F_{11}F_{22}}\) when \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) are not homothetic.

\emph{Clearly, a relation of this kind with a continuous function \(\Pi(D)\) need only be proved for perfect ovals.} Our lemma in 23 on approximating an arbitrary oval by perfect ovals then gives the relation at once for all ovals.

\NFolio{MK26}{464}27. Let \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) now be two perfect ovals, and let them not be homothetic. We rotate the coordinate axes about the origin so that the positive \(x\)-axis lies in a direction for which the function \Go{en-eq-745-41}{(41)} attains its greatest value \(D\); that is, we assume
\[\EqKey{en-eq-748-42}\frac{\sqrt{F_{11}}H_2(1,0)}{\sqrt{F_{22}}H_1(1,0)}=D. \tag{42}\]

Let \(t\) now be any fixed value \(>0\) and \(<1\). For the oval \(\mathfrak{F}=(1-t)\mathfrak{F}_1+t\mathfrak{F}_2\) we use the symbols \(a\), \(A\), \(y(x)\) as they were defined for an oval \(\mathfrak{F}\) in 24. We denote the corresponding quantities for \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) by \(a_1\), \(A_1\), \(y_1(x)\), \(a_2\), \(A_2\), \(y_2(x)\); in particular, \(A_1=H_1(1,0)\), \(A_2=H_2(1,0)\). We then have the following expressions for \(a\) and \(A\), the least and greatest values of \(x\) in \(\mathfrak{F}\), respectively:
\[\EqKey{en-eq-749-43}a=(1-t)a_1+ta_2, \quad A=(1-t)A_1+tA_2. \tag{43}\]
By formula \Go{en-eq-734-32}{(32)} we express the areas of \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) as
\[\EqKey{en-eq-749-44}F_{11}=\int\limits_{a_1}^{A_1}y_1(x)dx, \quad F_{22}=\int\limits_{a_2}^{A_2}y_2(x)dx. \tag{44}\]

We now set, for \(a_1\leqq x_1\leqq A_1\), \(a_2\leqq x_2\leqq A_2\),
\[\EqKey{en-eq-750-45}\int\limits_{a_1}^{x_1}y_1(x)dx=\tau F_{11}, \quad \int\limits_{a_2}^{x_2}y_2(x)dx=\tau F_{22}, \tag{45}\]
and introduce the upper limits of these integrals as functions \(x_1(\tau)\), \(x_2(\tau)\) of the value \(\tau\), which ranges over the interval \(0\leqq\tau\leqq 1\). By taking \(\tau\) to be one and the same argument in both functions, we establish a certain correspondence between the chords of \(\mathfrak{F}_1\) and of \(\mathfrak{F}_2\) parallel to the \(y\)-axis\Fn{The idea of matching the parallel chords in two ovals by the ratio of the areas of the two pieces into which they divide their respective ovals is due to Mr. H. \Sp{Brunn} (cf. \emph{Ovale und Eiflächen}, inaugural dissertation, Munich, 1887, p. 23).}.

We now call on the method given in 25 for generating the oval \(\mathfrak{F}\) from the points of \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\), and apply it first to the points of the chord \(\mathfrak{p}_1\mathfrak{q}_1\) of \(\mathfrak{F}_1\) on the line \(x=x_1(\tau)\) and the points of the chord \(\mathfrak{p}_2\mathfrak{q}_2\) of \(\mathfrak{F}_2\) on the line \(x=x_2(\tau)\). From this we see that \(\mathfrak{F}\) must in any case contain, on the line
\[\EqKey{en-eq-751-46}x=(1-t)x_1(\tau)+tx_2(\tau), \tag{46}\]
\NFolio{MK26}{465}all the points that this line cuts out of the trapezoid \(\mathfrak{p}_1\mathfrak{q}_1\mathfrak{q}_2\mathfrak{p}_2\). The lengths of the chords \(\mathfrak{p}_1\mathfrak{q}_1\) and \(\mathfrak{p}_2\mathfrak{q}_2\) are \(y_1(x_1(\tau))\) and \(y_2(x_2(\tau))\), respectively; thus the length \(y(x)\) of the chord \(\mathfrak{p}\mathfrak{q}\) of \(\mathfrak{F}\) on the line given by \Go{en-eq-751-46}{(46)} must in any case satisfy the inequality
\[\EqKey{en-eq-751-47}y(x)\geqq(1-t)y_1(x_1(\tau))+ty_2(x_2(\tau)). \tag{47}\]

For the area \(F\) of the oval \(\mathfrak{F}\) we have
\[F=\int\limits_{a}^{A}y(x)dx.\]
Now the function \(x\) given by \Go{en-eq-751-46}{(46)} increases continuously and, by \Go{en-eq-749-43}{(43)}, ranges from \(a\) to \(A\) as \(\tau\) increases from \(0\) to \(1\), so we can use this function to change the variable in the integral for \(F\). If for short we write \(x_1\), \(y_1\) and \(x_2\), \(y_2\) for \(x_1(\tau)\), \(y_1(x_1(\tau))\) and \(x_2(\tau)\), \(y_2(x_2(\tau))\) and use \Go{en-eq-751-47}{(47)}, we get
\[F\geqq\int\limits_{0}^{1}((1-t)y_1+ty_2)\left((1-t)\frac{dx_1}{d\tau}+t\frac{dx_2}{d\tau}\right)d\tau.\]
We now bring in expression \Go{en-eq-740-38}{(38)} for \(F\) and use equations \Go{en-eq-749-44}{(44)}; this gives
\[2F_{12}\geqq\int\limits_{0}^{1}\left(y_1\frac{dx_2}{d\tau}+y_2\frac{dx_1}{d\tau}\right)d\tau.\]
Here we substitute from \Go{en-eq-750-45}{(45)}
\[\frac{dx_1}{d\tau}=\frac{F_{11}}{y_1}, \quad \frac{dx_2}{d\tau}=\frac{F_{22}}{y_2},\]
and finally arrive at
\[\EqKey{en-eq-752-48}2\left(F_{12}-\sqrt{F_{11}F_{22}}\right)\geqq\int\limits_{0}^{1}\frac{\left(y_1\sqrt{F_{22}}-y_2\sqrt{F_{11}}\right)^{2}}{y_1y_2}d\tau. \tag{48}\]

On the other hand, by formula \Go{en-eq-738-36}{(36)} we have
\[A_1=F_{11}\int\limits_{0}^{1}\frac{\tau d\tau}{y_1}, \quad A_2=F_{22}\int\limits_{0}^{1}\frac{\tau d\tau}{y_2},\]
so that
\[\EqKey{en-eq-753-49}\int\limits_{0}^{1}\frac{y_1\sqrt{F_{22}}-y_2\sqrt{F_{11}}}{y_1y_2}\tau d\tau=\frac{A_2}{\sqrt{F_{22}}}-\frac{A_1}{\sqrt{F_{11}}}=(D-1)\frac{A_1}{\sqrt{F_{11}}}>0. \tag{49}\]

\NFolio{MK26}{466}Using this last relation, we seek to derive a positive lower bound for the integral on the right-hand side in \Go{en-eq-752-48}{(48)}. A difficulty here is that \(\frac{\tau}{\sqrt{y_1y_2}}\) grows beyond all bounds as \(\tau=1\) is approached. Now let \(\delta\) be a positive quantity \(<\frac{1}{4}\). Then
\[F_{22}\int\limits_{1-\delta}^{1}\frac{\tau d\tau}{y_2}<F_{22}\int\limits_{1-\delta}^{1}\frac{d\tau}{y_2}=A_2-x_2(1-\delta);\]
by \Go{en-eq-737-34}{(34)} and \Go{en-eq-738-37}{(37)} we find that the right-hand side here is \(<3A_2\sqrt{\delta}\), and from \Go{en-eq-753-49}{(49)} we get the inequality
\[\EqKey{en-eq-754-50}\int\limits_{0}^{1-\delta}\frac{y_1\sqrt{F_{22}}-y_2\sqrt{F_{11}}}{y_1y_2}\tau d\tau>\left(D(1-3\sqrt{\delta})-1\right)\frac{A_1}{\sqrt{F_{11}}}. \tag{50}\]

Inequality \Go{en-eq-752-48}{(48)} still holds if we extend the integration on the right only to the upper limit \(1-\delta\). In the interval from \(0\) to \(1-\delta\), by an observation made in 24, \(\frac{y_1}{\sqrt{\tau}}\) and \(\frac{y_2}{\sqrt{\tau}}\) are steadily decreasing functions, and in view of \Go{en-eq-737-35}{(35)} and \Go{en-eq-738-37}{(37)} and the fact that \(\tau<1\), we have throughout
\[\frac{y_1y_2}{\tau^{2}}>\frac{4}{27}\delta\frac{F_{11}F_{22}}{A_1A_2}.\]
With this, we get from \Go{en-eq-752-48}{(48)} the relation
\[2\left(F_{12}-\sqrt{F_{11}F_{22}}\right)\geqq\frac{4}{27}\delta\frac{F_{11}F_{22}}{A_1A_2}\int\limits_{0}^{1-\delta}\frac{\left(y_1\sqrt{F_{22}}-y_2\sqrt{F_{11}}\right)^{2}}{y_1^{2}y_2^{2}}\tau^{2}d\tau.\]

If we denote the integrand in \Go{en-eq-754-50}{(50)} by \(\Psi\) for short, then
\[\int\limits_{0}^{1-\delta}(\Psi+s)^{2}d\tau\]
is always \(\geqq 0\) for every real value of \(s\), and consequently
\[\EqKey{en-eq-756-51}\int\limits_{0}^{1-\delta}\Psi^{2}d\tau\geqq\frac{1}{1-\delta}\left(\int\limits_{0}^{1-\delta}\Psi d\tau\right)^{2}. \tag{51}\]
In view of \Go{en-eq-754-50}{(50)}, this relation now leads us, if we also replace \(1-\delta\) in the denominator on the right by \(1\), to
\[2\left(F_{12}-\sqrt{F_{11}F_{22}}\right)\geqq\frac{4}{27}\delta\frac{F_{11}F_{22}}{A_1A_2}\frac{A_1^{2}}{F_{11}}\left(D(1-3\sqrt{\delta})-1\right)^{2}.\]

\NFolio{MK26}{467}The maximum of \(3\sqrt{\delta}(D-1-3D\sqrt{\delta})\) occurs at \(3\sqrt{\delta}=\frac{D-1}{2D}\), with \(\delta<\frac{1}{36}\) and hence certainly \(<\frac{1}{4}\), and is \(=\frac{(D-1)^{2}}{4D}\). With this value of \(\delta\), and using \Go{en-eq-748-42}{(42)} as well, we get
\[\frac{F_{12}}{\sqrt{F_{11}F_{22}}}-1\geqq\frac{1}{2^{3}\cdot 3^{5}}\frac{(D-1)^{4}}{D^{3}}. \tag{52}\]

In the form written here (with the sign \(\geqq\)), this relation carries over immediately to arbitrary ovals. It does indeed give the theorem \emph{that \(F_{12}>\sqrt{F_{11}F_{22}}\) always holds if \(\mathfrak{F}_1\) and \(\mathfrak{F}_2\) are not homothetic.}

28. If we take \(\mathfrak{F}_2\) to be a disk of radius \(1\), then \(2F_{12}\) is the length of the perimeter of \(\mathfrak{F}_1\), while we must set \(F_{22}=\pi\). The inequality derived from \Go{en-eq-743-39}{(39)} in this case,
\[\frac{2F_{12}}{2\pi}\geqq\sqrt{\frac{F_{11}}{\pi}},\]
says \emph{that every oval other than a circle always has smaller area than a circle of the same perimeter. This assertion can at once be extended to nonconvex regions as well}, since for every closed and connected figure that is not an oval and has a definite area and a definite perimeter length, there is always a definite smallest oval containing the entire figure, and for this oval the area is larger and the perimeter smaller than for the original figure.

\Head{\SecKey{15-s6}\HeadMark{15-h760}{§ 6. A Cubic Inequality for Mixed Volumes}§ 6.\NL A Cubic Inequality for Mixed Volumes.}
29. We now seek to derive the corresponding facts for space. First we make a few preliminary observations.

Let \(\mathfrak{K}\) be a perfect ovaloid, \(c\) the least and \(C\) the greatest value of \(z\) in \(\mathfrak{K}\). For each value of \(z\) that is \(\geqq c\) and \(\leqq C\), we denote by \(\mathfrak{F}(z)\) the cut made in \(\mathfrak{K}\) by the plane in which the given value of \(z\) is constant, and by \((f(z))^{2}\) the area of \(\mathfrak{F}(z)\). At values in the interior of the interval \(c\leqq z\leqq C\), the cuts \(\mathfrak{F}(z)\) are ovals and the function \(f(z)\) is always regular; at the endpoints \(f(z)\) approaches zero continuously. If \(c<z'<z<z''<C\), \(z=(1-t)z'+tz''\), then, since \(\mathfrak{K}\) is a convex body, the oval cut \(\mathfrak{F}(z)\) in any case contains the whole oval represented by \((1-t)\mathfrak{F}(z')+t\mathfrak{F}(z'')\), so that by inequality \Go{en-eq-743-40}{(40)} we certainly have
\[f(z)\geqq(1-t)f(z')+tf(z'').\]
\NFolio{MK26}{468}From these properties we see that if we interpret \(z\) and \(f\) as rectangular coordinates in a plane, the region
\[\EqKey{en-eq-762-53}c\leqq z\leqq C, \quad 0\leqq f\leqq f(z) \tag{53}\]
is an oval in this plane, and consequently \(\frac{df(z)}{dz}\) steadily decreases as \(z\) increases.

The volume \(V\) of \(\mathfrak{K}\) is given by
\[V=\int\limits_{c}^{C}(f(z))^{2}dz. \tag{54}\]
Now if, for \(c\leqq z\leqq C\), we set
\[\int\limits_{c}^{z}(f(z))^{2}dz=\tau V,\]
then \(\tau=\tau(z)\) increases continuously from \(0\) to \(1\) as the upper limit \(z\) increases from \(c\) to \(C\). Conversely, we can then introduce the upper limit \(z\) of this integral as a definite function \(z(\tau)\) of the value \(\tau\), which in turn will increase continuously from \(c\) to \(C\) as \(\tau\) increases from \(0\) to \(1\). If for short we set \(f(z(\tau))=f\), we have
\[f^{2}\frac{dz}{d\tau}=V.\]
We further infer from this
\[\frac{d(f^{3})}{d\tau}=3\frac{df}{dz}V,\]
so that \(\frac{d(f^{3})}{d\tau}\) also steadily decreases as \(\tau\) increases; hence \(\frac{f^{3}}{\tau}\) will be a steadily decreasing function of \(\tau\) and \(\frac{f^{3}}{1-\tau}\) a steadily increasing one.

Consider again the oval defined by \Go{en-eq-762-53}{(53)} in its \(zf\)-plane. Let \(h\) be the length of the chord of this oval on which \(z=\frac{c+C}{2}\), so that \(h=f\left(\frac{c+C}{2}\right)\). The tangent to the oval at the endpoint \(f=h\) of this chord forms, with the lines \(z=c\), \(z=C\), and \(f=0\), a trapezoid containing the entire oval. This gives
\[\EqKey{en-eq-764-55}V<\frac{4}{3}(C-c)h^{2}. \tag{55}\]
On the other hand, the triangle with that chord as its base and with vertex \(z=c\), \(f=0\) is contained entirely in the region \(z\leqq\frac{c+C}{2}\) of the oval, and from this we get
\[\frac{1}{6}(C-c)h^{2}<\tau\left(\frac{c+C}{2}\right)V;\]
\NFolio{MK26}{469}using relation \Go{en-eq-764-55}{(55)}, we then have
\[\tau\left(\frac{c+C}{2}\right)>\frac{1}{8}.\]
Similarly, we find \(1-\tau\left(\frac{c+C}{2}\right)>\frac{1}{8}\), and hence \(\tau\left(\frac{c+C}{2}\right)<\frac{7}{8}\).

Thus for a value \(\tau>\frac{7}{8}\) we will always have \(z(\tau)>\frac{c+C}{2}\); it then follows that
\[\frac{f(z)}{C-z}>\frac{h}{\frac{1}{2}(C-c)}, \quad (1-\tau)V=\int\limits_{z}^{C}(f(z))^{2}dz>\frac{4}{3}\frac{(C-z)^{3}}{(C-c)^{2}}h^{2},\]
from which \Go{en-eq-764-55}{(55)} gives the inequality
\[\EqKey{en-eq-765-56}C-z(\tau)<(C-c)\sqrt[3]{1-\tau}, \tag{56}\]
and we further find
\[\EqKey{en-eq-765-57}\frac{(f(z))^{3}}{1-\tau}>\frac{h^{3}}{1-\tau\left(\frac{c+C}{2}\right)}>\frac{8}{7}h^{3}, \quad \frac{(f(z))^{3}}{\tau}>\frac{8}{7}\frac{1-\tau}{\tau}\left(\frac{3}{4}\frac{V}{C-c}\right)^{\frac{3}{2}}. \tag{57}\]

Suppose that the center of gravity of \(\mathfrak{K}\) lies at the origin. Then considering the \(z\)-coordinate of this center of gravity gives the equation
\[\EqKey{en-eq-766-58}0=\frac{1}{V}\int\limits_{c}^{C}zf^{2}dz=\int\limits_{0}^{1}zd\tau, \quad C=\int\limits_{c}^{C}\tau dz=V\int\limits_{0}^{1}\frac{\tau d\tau}{f^{2}}. \tag{58}\]
If we divide \(\mathfrak{K}\) into pyramids with their vertex at the point of \(\mathfrak{K}\) for which \(z=c\) and the individual surface elements of \(\mathfrak{K}\) as their bases, then for the center of gravity of each of these pyramids we have \(C-z>\frac{1}{4}(C-c)\). The same relation therefore holds for the center of gravity of \(\mathfrak{K}\) itself; that is, we have
\[\EqKey{en-eq-766-59}C-c<4C. \tag{59}\]

30. Let \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) now be two arbitrary convex bodies with supporting plane functions \(H_1\) and \(H_2\), and let \(t\) be an arbitrary value \(>0\) and \(<1\). If we join each point \(\mathfrak{k}_1\) of \(\mathfrak{K}_1\) to each point \(\mathfrak{k}_2\) of \(\mathfrak{K}_2\) and always divide the segment \(\mathfrak{k}_1\mathfrak{k}_2\) at the point \(\mathfrak{k}=(1-t)\mathfrak{k}_1+t\mathfrak{k}_2\), then the totality of all distinct points \(\mathfrak{k}\) formed in this way fills exactly the convex body \(\mathfrak{K}=(1-t)\mathfrak{K}_1+t\mathfrak{K}_2\), which has as its supporting plane function \(H=(1-t)H_1+tH_2\) (cf. formula \Go{en-eq-714-21}{(21)} in \Go{en-15-s4}{§ 4}). The volume of this body \(\mathfrak{K}\) is given by an expression
\[\EqKey{en-eq-767-60}V=(1-t)^{3}V_0+3(1-t)^{2}tV_1+3(1-t)t^{2}V_2+t^{3}V_3, \tag{60}\]
in which \(V_0\), \(V_1\), \(V_2\), \(V_3\) denote the mixed volumes
\[\EqKey{en-eq-767-61}V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_1), \quad V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_2), \quad V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_2), \quad V(\mathfrak{K}_2,\mathfrak{K}_2,\mathfrak{K}_2); \tag{61}\]
\NFolio{MK26}{470}thus in particular \(V_0\) is the volume of \(\mathfrak{K}_1\) and \(V_3\) that of \(\mathfrak{K}_2\). These four constants are unchanged by arbitrary translations of \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\).

We now want to prove the theorem:

\emph{For these constants in the expression for \(V\), the following inequality always holds:}
\[\EqKey{en-eq-769-62}V_1^{3}\geqq V_0^{2}V_3; \tag{62}\]
\emph{equality holds here if and only if \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) are homothetic} (can be obtained from one another by translation and dilatation).

From the outset, we suppose \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) translated so that both the center of gravity of \(\mathfrak{K}_1\) and that of \(\mathfrak{K}_2\) come to lie at the origin. Then the supporting plane functions of these bodies, \(H_1(u,v,w)\) and \(H_2(u,v,w)\), are always \(>0\) for all arguments \(u,\penalty300 v,\penalty300 w\neq 0,\penalty300 0,\penalty300 0\). Let \(D\) be the maximum of the function
\[\EqKey{en-eq-770-63}\frac{\sqrt[3]{V_0}H_2(\alpha,\beta,\gamma)}{\sqrt[3]{V_3}H_1(\alpha,\beta,\gamma)} \tag{63}\]
on the whole sphere \(\mathfrak{E}\) \((\alpha^{2}+\beta^{2}+\gamma^{2}=1)\). Then the body \(\frac{1}{\sqrt[3]{V_3}}\mathfrak{K}_2\) of volume \(1\) is contained in the body \(\frac{s}{\sqrt[3]{V_0}}\mathfrak{K}_1\) of volume \(s^{3}\) if \(s\geqq D\), but is not wholly contained in it if \(s<D\). If \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) are homothetic, then \(D=1\), and from rule \Go{en-eq-721-26}{(26)} in 19 we see that in this case \(\frac{V_1}{V_0}=\frac{V_2}{V_1}=\frac{V_3}{V_2}\) and hence \(V_1^{3}=V_0^{2}V_3\).

If \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) are not homothetic, as we will now assume, then \(D>1\), and we will show that in this case there is an inequality
\[\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1\geqq\Pi(D),\]
where \(\Pi(D)\) is a continuous function of \(D\) that is always \(>0\) for a value \(D>1\). A relation of this kind with a \emph{continuous} function \(\Pi(D)\) need only be proved for perfect ovaloids \(\mathfrak{K}_1\), \(\mathfrak{K}_2\); by our lemma in \Go{en-15-s2}{§ 2} on approximating arbitrary convex bodies by perfect ovaloids, it then holds at once for all convex bodies.

31. Let \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) now be two perfect ovaloids, and let them not be homothetic to each other. We place the coordinate axes so that the positive \(z\)-axis lies in a direction for which the function \Go{en-eq-770-63}{(63)} attains its greatest value \(D\). We use the symbols \(c\), \(C\), \(\mathfrak{F}(z)\), \(f(z)\) for the body \(\mathfrak{K}=(1-t)\mathfrak{K}_1+t\mathfrak{K}_2\) as they were defined for the body \(\mathfrak{K}\) in 29, and denote the corresponding quantities and regions for \(\mathfrak{K}_1\) or \(\mathfrak{K}_2\) in the same way, adding \NFolio{MK26}{471}the subscript \(1\) or \(2\). Then \(C_1=H_1(0,0,1)\), \(C_2=H_2(0,0,1)\), and by the assumption just made,
\[\EqKey{en-eq-772-64}\frac{\sqrt[3]{V_0}C_2}{\sqrt[3]{V_3}C_1}=D>1. \tag{64}\]
The least and greatest values of \(z\) in \(\mathfrak{K}\) are determined by
\[c=(1-t)c_1+tc_2, \quad C=(1-t)C_1+tC_2. \tag{65}\]

We now set, for \(c_1\leqq z_1\leqq C_1\), \(c_2\leqq z_2\leqq C_2\),
\[\EqKey{en-eq-773-66}\int\limits_{c_1}^{z_1}(f_1(z))^{2}dz=\tau V_0, \quad \int\limits_{c_2}^{z_2}(f_2(z))^{2}dz=\tau V_3, \tag{66}\]
and conversely take the upper limits of these two integrals as functions \(z_1(\tau)\), \(z_2(\tau)\) of the variable \(\tau\), which ranges over the interval \(0\leqq\tau\leqq 1\). By using the same argument for \(\tau\) in both functions, we get a certain correspondence between the cuts \(\mathfrak{F}_1(z_1(\tau))\) of \(\mathfrak{K}_1\) and \(\mathfrak{F}_2(z_2(\tau))\) of \(\mathfrak{K}_2\).

On the other hand, we express the volume of \(\mathfrak{K}\) by the formula
\[\EqKey{en-eq-774-67}V=\int\limits_{c}^{C}(f(z))^{2}dz. \tag{67}\]
If we set
\[\EqKey{en-eq-774-68}z=(1-t)z_1(\tau)+tz_2(\tau), \tag{68}\]
then this function of \(\tau\) increases continuously through the values from \(c\) to \(C\) as \(\tau\) runs from \(0\) to \(1\). We now apply the construction discussed in 30, which lets us derive the points of \(\mathfrak{K}\) from the points of \(\mathfrak{K}_1\) and of \(\mathfrak{K}_2\), specifically to the points \(\mathfrak{f}_1\) of \(\mathfrak{K}_1\) in its cut \(\mathfrak{F}_1(z_1(\tau))\) and the points \(\mathfrak{f}_2\) of \(\mathfrak{K}_2\) in its cut \(\mathfrak{F}_2(z_2(\tau))\), taking \(\tau\) to be any value \(>0\) and \(<1\). The set of points \(\mathfrak{f}=(1-t)\mathfrak{f}_1+t\mathfrak{f}_2\) that result then forms exactly the region
\[\EqKey{en-eq-774-69}(1-t)\mathfrak{F}_1(z_1(\tau))+t\mathfrak{F}_2(z_2(\tau)) \tag{69}\]
in the plane \(z=\text{const.}\) determined by the value \(z\) in \Go{en-eq-774-68}{(68)}. Thus the cut \(\mathfrak{F}(z)\) of \(\mathfrak{K}\) at this value \(z\) must certainly contain the whole region \Go{en-eq-774-69}{(69)}. Using relation \Go{en-eq-743-40}{(40)} from 26, we get
\[f(z)\geqq(1-t)f_1(z_1(\tau))+tf_2(z_2(\tau)). \tag{70}\]
If for short we write \(z_1\), \(f_1\), \(z_2\), \(f_2\) for \(z_1(\tau)\), \(f_1(z_1(\tau))\), \(z_2(\tau)\), \(f_2(z_2(\tau))\), we now get from \Go{en-eq-774-67}{(67)}
\[V\geqq\int\limits_{0}^{1}((1-t)f_1+tf_2)^{2}\left((1-t)\frac{dz_1}{d\tau}+t\frac{dz_2}{d\tau}\right)d\tau.\]

\NFolio{MK26}{472}We now use the expression \Go{en-eq-767-60}{(60)} for \(V\), make use also of
\[V_0=\int\limits_{0}^{1}f_1^{2}\frac{dz_1}{d\tau}d\tau,\]
and finally let the quantity \(t\) approach the limit zero in the resulting inequality. This brings us to the inequality
\[3V_1\geqq\int\limits_{0}^{1}\left(f_1^{2}\frac{dz_2}{d\tau}+2f_1f_2\frac{dz_1}{d\tau}\right)d\tau.\]
By equations \Go{en-eq-773-66}{(66)} we have
\[f_1^{2}\frac{dz_1}{d\tau}=V_0, \quad f_2^{2}\frac{dz_2}{d\tau}=V_3,\]
and so we get further
\[3V_1\geqq\int\limits_{0}^{1}\left(V_3\frac{f_1^{2}}{f_2^{2}}+2V_0\frac{f_2}{f_1}\right)d\tau.\]

If we set
\[\frac{f_1}{\sqrt[3]{V_0}}=\varphi_1, \quad \frac{f_2}{\sqrt[3]{V_3}}=\varphi_2, \tag{71}\]
this last inequality can be rewritten as
\[\EqKey{en-eq-776-72}3\left(\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1\right)\geqq\int\limits_{0}^{1}\left(\frac{\varphi_1^{2}}{\varphi_2^{2}}-3+\frac{2\varphi_2}{\varphi_1}\right)d\tau=\int\limits_{0}^{1}\frac{(\varphi_1-\varphi_2)^{2}(\varphi_1+2\varphi_2)}{\varphi_1\varphi_2^{2}}d\tau. \tag{72}\]

On the other hand, by \Go{en-eq-766-58}{(58)} we have
\[\frac{C_1}{\sqrt[3]{V_0}}=\int\limits_{0}^{1}\frac{\tau d\tau}{\varphi_1^{2}}, \quad \frac{C_2}{\sqrt[3]{V_3}}=\int\limits_{0}^{1}\frac{\tau d\tau}{\varphi_2^{2}},\]
hence
\[\EqKey{en-eq-777-73}\int\limits_{0}^{1}\frac{(\varphi_1-\varphi_2)(\varphi_1+\varphi_2)\tau}{\varphi_1^{2}\varphi_2^{2}}d\tau=\frac{C_2}{\sqrt[3]{V_3}}-\frac{C_1}{\sqrt[3]{V_0}}=(D-1)\frac{C_1}{\sqrt[3]{V_0}}>0. \tag{73}\]

If we now take a positive quantity \(\delta<\frac{1}{8}\), then using \Go{en-eq-765-56}{(56)} and \Go{en-eq-766-59}{(59)} gives
\[\int\limits_{1-\delta}^{1}\frac{\tau d\tau}{\varphi_2^{2}}<\int\limits_{1-\delta}^{1}\frac{d\tau}{\varphi_2^{2}}=\frac{C_2-z_2(1-\delta)}{\sqrt[3]{V_3}}<4\sqrt[3]{\delta}\frac{C_2}{\sqrt[3]{V_3}};\]
\NFolio{MK26}{473}with this, \Go{en-eq-777-73}{(73)} yields
\[\EqKey{en-eq-778-74}\int\limits_{0}^{1-\delta}\frac{(\varphi_1-\varphi_2)(\varphi_1+\varphi_2)\tau}{\varphi_1^{2}\varphi_2^{2}}d\tau>\left(D(1-4\sqrt[3]{\delta})-1\right)\frac{C_1}{\sqrt[3]{V_0}}. \tag{74}\]

Inequality \Go{en-eq-776-72}{(72)} remains valid if we extend the integration on the right-hand side only as far as the upper limit \(1-\delta\). If we denote the integrand in \Go{en-eq-778-74}{(74)} by \(\Psi\), the integrand in \Go{en-eq-776-72}{(72)} becomes
\[\EqKey{en-eq-779-75}\frac{(\varphi_1+2\varphi_2)\varphi_1^{3}\varphi_2^{2}}{(\varphi_1+\varphi_2)^{2}\tau^{2}}\Psi^{2}. \tag{75}\]
Now in the interval \(0<\tau\leqq 1-\delta\), by \Go{en-eq-765-57}{(57)} and \Go{en-eq-766-59}{(59)}, we have
\[\frac{\varphi_1^{2}}{\tau^{\frac{2}{3}}}>\frac{3}{7^{\frac{2}{3}}\cdot 4}\delta^{\frac{2}{3}}\frac{\sqrt[3]{V_0}}{C_1}, \quad \frac{\varphi_2^{2}}{\tau^{\frac{2}{3}}}>\frac{3}{7^{\frac{2}{3}}\cdot 4}\delta^{\frac{2}{3}}\frac{\sqrt[3]{V_3}}{C_2};\]
by \Go{en-eq-772-64}{(64)}, the first of the two lower bounds here is the greater. On the other hand, \(\frac{\varphi_1(\varphi_1+2\varphi_2)}{(\varphi_1+\varphi_2)^{2}}\geqq\frac{3}{4}\) if \(\varphi_1\geqq\varphi_2\), and \(\frac{\varphi_2(\varphi_1+2\varphi_2)}{(\varphi_1+\varphi_2)^{2}}\geqq\frac{3}{4}\) if \(\varphi_2\geqq\varphi_1\). Thus the factor multiplying \(\Psi^{2}\) in \Go{en-eq-779-75}{(75)} is always
\[>\frac{27}{7^{\frac{4}{3}}\cdot 64}\frac{\sqrt[3]{V_0V_3}}{C_1C_2}\delta^{\frac{4}{3}}\]
in the interval \(0<\tau\leqq 1-\delta\). Using the auxiliary formula \Go{en-eq-756-51}{(51)}, which we used before, we now get
\[3\left(\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1\right)>\frac{3^{3}}{7^{\frac{4}{3}}\cdot 2^{14}}\left(4\sqrt[3]{\delta}\right)^{4}\frac{\left(D(1-4\sqrt[3]{\delta})-1\right)^{2}}{D}.\]
The product \(\left(4\sqrt[3]{\delta}\right)^{2}\left(D-1-4\sqrt[3]{\delta}D\right)\) attains its greatest value at \(4\sqrt[3]{\delta}=\frac{2(D-1)}{3D}\), where \(\delta<\frac{1}{216}\), hence certainly \(<\frac{1}{8}\), and is then \(=\frac{4(D-1)^{3}}{27D^{2}}\). With this value of \(\delta\) we finally get
\[\EqKey{en-eq-779-76}\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1\geqq\frac{1}{2^{10}\cdot 3^{4}\cdot 7^{\frac{4}{3}}}\frac{(D-1)^{6}}{D^{5}}. \tag{76}\]

In this form the inequality carries over at once to any two convex bodies \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\), and does indeed make it plain \emph{that, if \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) are not homothetic, the inequality}
\[V_1>\sqrt[3]{V_0^{2}V_3}\]
\emph{always holds.}

32. If we interchange the roles of \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\), then, as we can see from \Go{en-eq-767-61}{(61)}, the quantities \(V_0\), \(V_1\), \(V_2\), \(V_3\) are replaced by those same quantities in reverse \NFolio{MK26}{474}order, and \(V_1\geqq\sqrt[3]{V_0^{2}V_3}\) yields the inequality \(V_2\geqq\sqrt[3]{V_0V_3^{2}}\). Together these two inequalities give the following estimate for the expression \(V\) in \Go{en-eq-767-60}{(60)}:
\[\EqKey{en-eq-781-77}\sqrt[3]{V}\geqq(1-t)\sqrt[3]{V_0}+t\sqrt[3]{V_3}. \tag{77}\]

If we denote by \(d\) the \emph{minimum} of the function \Go{en-eq-770-63}{(63)} on the sphere \(\mathfrak{E}\), then the body \(\frac{d}{\sqrt[3]{V_0}}\mathfrak{K}_1=\mathfrak{L}_1\) is entirely contained in the body \(\frac{1}{\sqrt[3]{V_3}}\mathfrak{K}_2=\mathfrak{L}_2\). Consequently
\[V(\mathfrak{L}_2,\mathfrak{L}_2,\mathfrak{L}_2)\geqq V(\mathfrak{L}_1,\mathfrak{L}_1,\mathfrak{L}_2);\]
that is,
\[1\geqq\frac{d^{2}V_1}{\sqrt[3]{V_0^{2}V_3}}, \quad \frac{1}{d^{2}}-1\geqq\frac{V_1}{\sqrt[3]{V_0^{2}V_3}}-1.\]
Combining this with inequality \Go{en-eq-779-76}{(76)} gives
\[\EqKey{en-eq-782-78}\frac{1}{d^{2}}-1\geqq\frac{1}{2^{10}\cdot 3^{4}\cdot 7^{\frac{4}{3}}}\frac{(D-1)^{6}}{D^{5}}. \tag{78}\]

If we interchange the roles of \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\), then \(D\) must be replaced by \(\frac{1}{d}\) and \(d\) by \(\frac{1}{D}\), so we may also interchange \(D\) and \(\frac{1}{d}\) in this relation \Go{en-eq-782-78}{(78)}.

33. If we take a ball of radius \(1\) for \(\mathfrak{K}_2\), then \(V_3=\frac{4\pi}{3}\), and \(3V_1\) defines for us the \emph{surface area} of \(\mathfrak{K}_1\). The inequality that follows from \Go{en-eq-769-62}{(62)},
\[\sqrt[2]{\frac{3V_1}{4\pi}}\geqq\sqrt[3]{\frac{V_0}{\frac{4\pi}{3}}},\]
says:

\emph{Every convex body that is not a ball always has a larger surface area than a ball of the same volume\Fn{Among the literature on this theorem, we mention: \Sp{Steiner}, Ueber Maximum und Minimum bei den Figuren etc., Crelle's Journal vol. 24, 1842 (also Werke vol. II). --- H. A. \Sp{Schwarz}, Gött. Nachr. 1884 (also Ges. Abh. vol. II). --- J. O. \Sp{Müller}, inaugural dissertation, Göttingen 1903.}.}

Let \(\mathfrak{K}_1\) now be a perfect ovaloid to begin with. We denote by \(df\) an element of the boundary of \(\mathfrak{K}_1\), by \(\alpha\), \(\beta\), \(\gamma\) the outward normal to this element, by \(d\omega^{*}\) an element of the sphere \(\mathfrak{E}\), and by \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) the outward normal to \(d\omega^{*}\). Then the orthogonal projection of the boundary of \(\mathfrak{K}_1\) onto a plane perpendicular to the direction \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) has area
\[P(\alpha^{*},\beta^{*},\gamma^{*})=\frac{1}{2}\int|\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}|df.\]
\NFolio{MK26}{475}\emph{The arithmetic mean of all the quantities \(P(\alpha^{*},\beta^{*},\gamma^{*})\) over all possible directions \((\alpha^{*},\beta^{*},\gamma^{*})\) is now}
\[\frac{\int P(\alpha^{*},\beta^{*},\gamma^{*})d\omega^{*}}{\int d\omega^{*}}=\frac{1}{8\pi}\int\int|\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}|dfd\omega^{*}=\frac{1}{4}\int df=\frac{3}{4}V_1,\]
\emph{that is, equal to one fourth of the surface area of \(\mathfrak{K}_1\).} This result carries over at once from perfect ovaloids to arbitrary convex bodies. Combining it with the theorem just proved, we get the corollary:

\emph{Among the cylinders circumscribed about any convex body that is not a ball, there are always some with a larger cross-section than the cylinders circumscribed about a ball of the same volume as the body.}

34. Next we take for \(\mathfrak{K}_2\) the cube of edge length \(1\):
\[-\frac{1}{2}\leqq x\leqq\frac{1}{2}, \quad -\frac{1}{2}\leqq y\leqq\frac{1}{2}, \quad -\frac{1}{2}\leqq z\leqq\frac{1}{2}.\]
For this body \(H_2(\alpha,\beta,\gamma)=\frac{1}{2}(|\alpha|+|\beta|+|\gamma|)\), and consequently, by \Go{en-eq-716-24}{(24)} and \Go{en-eq-709-18}{(18)}, \(3V_1=3V(\mathfrak{K}_2,\mathfrak{K}_1,\mathfrak{K}_1)\) represents the sum of the areas of the three orthogonal projections of the body \(\mathfrak{K}_1\) onto the three coordinate planes, while \(V_3=1\). From our general inequality \Go{en-eq-769-62}{(62)} we get the theorem:

\emph{If a convex body of volume \(V\) is projected orthogonally onto three mutually orthogonal planes, then the sum of the areas of these three projections is always \(\geqq 3V^{\frac{2}{3}}\), and is \(=3V^{\frac{2}{3}}\) only if the body is a cube with faces parallel to the three planes.} Among such three mutually orthogonal projections of the body there is then certainly at least one with area \(\geqq V^{\frac{2}{3}}\).

\Head{\SecKey{15-s7}\HeadMark{15-h790}{§ 7. Further Inequalities for Mixed Volumes}§ 7.\NL Further Inequalities for Mixed Volumes.}
35. Let \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\) again be two arbitrary convex bodies, and let \(V_0\), \(V_1\), \(V_2\), \(V_3\) have their former meanings for these bodies (see \Go{en-eq-767-61}{(61)}). The volume of a body \(s_1\mathfrak{K}_1+s_2\mathfrak{K}_2\), where \(s_1>0\) and \(s_2>0\), is given by
\[s_1^{3}V_0+3s_1^{2}s_2V_1+3s_1s_2^{2}V_2+s_2^{3}V_3.\]
If we apply this formula to a body
\[(1+t)\mathfrak{K}_1+ts\mathfrak{K}_2=\mathfrak{K}_1+t(\mathfrak{K}_1+s\mathfrak{K}_2),\]
with \(t\) and \(s>0\), and collect the terms of the resulting formula in powers of \(t\), we arrive at the following observation:

\NFolio{MK26}{476}If \(\mathfrak{K}_1\), \(\mathfrak{K}_2\) are replaced by \(\mathfrak{K}_1\), \(\mathfrak{K}_1+s\mathfrak{K}_2\), then \(V_0\), \(V_1\), \(V_2\), \(V_3\) are replaced by the quantities
\[V_0, \quad V_0+sV_1, \quad V_0+2sV_1+s^{2}V_2, \quad V_0+3sV_1+3s^{2}V_2+s^{3}V_3.\]
Under this substitution the inequality \(V_1^{3}-V_0^{2}V_3\geqq 0\) now becomes the inequality
\[\begin{aligned}&(V_0+sV_1)^{3}-V_0^{2}(V_0+3sV_1+3s^{2}V_2+s^{3}V_3) \\ &=s^{2}(3V_0(V_1^{2}-V_0V_2)+s(V_1^{3}-V_0^{2}V_3))\geqq 0.\end{aligned}\]
If we let the positive quantity \(s\) decrease to zero, we get the following inequality, quadratic in the quantities \(V_i\):
\[\EqKey{en-eq-792-79}V_1^{2}\geqq V_0V_2. \tag{79}\]

36. If we interchange the roles of the bodies \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\), then \(V_0\), \(V_1\), \(V_2\), \(V_3\) are replaced by the same quantities in reverse order, and \Go{en-eq-792-79}{(79)} gives the other inequality
\[\EqKey{en-eq-793-80}V_2^{2}\geqq V_1V_3. \tag{80}\]

On the other hand, eliminating \(V_2\) from the two quadratic inequalities \Go{en-eq-792-79}{(79)} and \Go{en-eq-793-80}{(80)} gives
\[V_1^{3}\geqq\frac{V_0^{2}V_2^{2}}{V_1}\geqq V_0^{2}V_3,\]
bringing us back to the cubic inequality from which we started. Thus that cubic inequality and the quadratic inequality \Go{en-eq-792-79}{(79)} each follow from the other.

Yet there is an essential difference in the way these inequalities depend on one another: the equality cases of the quadratic inequality immediately give those of the cubic inequality, whereas the conditions for equality in the cubic inequality do not, conversely, tell us fully when equality holds in the quadratic one.

37. We can also derive the quadratic inequality \(V_1^{2}\geqq V_0V_2\) directly, by reasoning like that which led to the sharper inequality \Go{en-eq-779-76}{(76)}, and in doing so we also learn the equality cases of this quadratic inequality. Here we will content ourselves with stating the result without proof.

We call a supporting plane \(\varphi\leqq 0\) of a convex body \(\mathfrak{K}\) a \emph{vertex supporting plane} of \(\mathfrak{K}\) if we can write \(\varphi=t_1\varphi_1+t_2\varphi_2+t_3\varphi_3\) with \(t_1\), \(t_2\), \(t_3\) all \(>0\) and with \(\varphi_1\leqq 0\), \(\varphi_2\leqq 0\), \(\varphi_3\leqq 0\) three supporting planes of \(\mathfrak{K}\) whose outward normal directions are \emph{independent}, that is, do not lie in a single plane. A convex body \(\mathfrak{K}\) is called a \emph{cap body} of a convex body \(\mathfrak{K}'\) if, with the exception \NFolio{MK26}{477}only of certain vertex supporting planes, all its other supporting planes are also supporting planes of \(\mathfrak{K}'\). To form the most general \emph{cap body of a ball}, we take the ball as the basic constituent, mark off on its surface a finite or infinite number of spherical caps, none as large as or larger than half the surface of the ball and no two meeting except possibly at boundary points, and then fit the ball on each of these spherical caps with the conical cap that has the spherical cap as its base and whose lateral surface has generators that touch the ball along the boundary of the spherical cap.

The following theorem now holds:

\emph{In the inequality \(V_1^{2}\geqq V_0V_2\) for two arbitrary convex bodies \(\mathfrak{K}_1\) and \(\mathfrak{K}_2\), equality holds if and only if \(\mathfrak{K}_1\) is homothetic to \(\mathfrak{K}_2\) or to a cap body of \(\mathfrak{K}_2\).}

A perfect ovaloid has no vertex supporting planes and so can never be a cap body of another convex body. Thus if \(\mathfrak{K}_1\) is a perfect ovaloid, equality holds in \(V_1^{2}\geqq V_0V_2\) only if \(\mathfrak{K}_2\) and \(\mathfrak{K}_1\) themselves are homothetic.

If we take \(\mathfrak{K}_2\) to be a ball of radius \(1\), then \(V_0\) is the volume, \(3V_1\) the surface area, and \(3V_2\) the integral of mean curvature of \(\mathfrak{K}_1\), and \(V_3=\frac{4\pi}{3}\). Then \(V_1^{2}\geqq V_0V_2\) holds, with equality here if and only if \(\mathfrak{K}_1\) is a ball or a cap body of a ball. Second, \(V_2^{2}\geqq V_1V_3\) holds, and equality in this inequality holds if and only if \(\mathfrak{K}_1\) is itself a ball.

\emph{Thus among all convex bodies of equal surface area, balls and cap bodies of balls give the maximum of the product of the volume and the integral of mean curvature, while balls alone give the minimum of the integral of mean curvature.} From these two facts together it follows that among all convex bodies of equal surface area, balls have the greatest volume.

38. Let \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) now be three arbitrary convex bodies. The volume of a body \(\mathfrak{K}=s_1\mathfrak{K}_1+s_2\mathfrak{K}_2+s_3\mathfrak{K}_3\), with \(s_1,s_2,s_3\geqq 0\) but not all \(0\), is given by a ternary cubic form
\[V=\sum V_{jkl}s_js_ks_l,\]
where each index runs through the values \(1\), \(2\), \(3\). The coefficient \(V_{jkl}\) denotes the mixed volume \(V(\mathfrak{K}_j,\mathfrak{K}_k,\mathfrak{K}_l)\).

We now apply the inequality \(V_1^{2}-V_0V_2\geqq 0\) proved for two convex bodies, taking as the first body \NFolio{MK26}{478}\(p_1\mathfrak{K}_1+p_2\mathfrak{K}_2+p_3\mathfrak{K}_3\) and as the second \(q_1\mathfrak{K}_1+q_2\mathfrak{K}_2+q_3\mathfrak{K}_3\), where \(p_1\), \(\cdots\) \(q_3\) are all positive parameters. If we put
\[V_{jk1}p_1+V_{jk2}p_2+V_{jk3}p_3=P_{jk},\]
we have here
\[V_0=\sum P_{jk}p_jp_k, \quad V_1=\sum P_{jk}p_jq_k, \quad V_2=\sum P_{jk}q_jq_k.\]
We further put
\[q_1=tp_1+r_1, \quad q_2=tp_2+r_2, \quad q_3=tp_3+r_3;\]
\emph{here \(r_1\), \(r_2\), \(r_3\) can have arbitrary real values}, and with positive \(p_1\), \(p_2\), \(p_3\) we can always choose \(t\) so large that \(q_1\), \(q_2\), \(q_3\) are all \(>0\) as well. The inequality in question now becomes
\[\left(\sum P_{jk}p_jr_k\right)^{2}-\left(\sum P_{jk}p_jp_k\right)\left(\sum P_{jk}r_jr_k\right)\geqq 0.\]

We now put \(p_3=1\) and let the positive values \(p_1\), \(p_2\) approach zero as their limit. This gives
\[(V_{133}r_1+V_{233}r_2)^{2}-V_{333}(V_{113}r_1^{2}+2V_{123}r_1r_2+V_{223}r_2^{2})\geqq 0,\]
and the inequality must hold for arbitrary values \(r_1\), \(r_2\). If we now set
\[\Delta^{(3)}=\begin{vmatrix}V_{113}, & V_{123}, & V_{133} \\ V_{213}, & V_{223}, & V_{233} \\ V_{313}, & V_{323}, & V_{333}\end{vmatrix}\]
and denote the cofactor of the entry \(V_{jk3}\) here by \(W_{jk}^{(3)}\), the inequality takes the form
\[\EqKey{en-eq-805-81}-W_{22}^{(3)}r_1^{2}+2W_{21}^{(3)}r_1r_2-W_{11}^{(3)}r_2^{2}\geqq 0. \tag{81}\]
The determinant of the binary quadratic form here on the left is \(V_{333}\Delta^{(3)}\), so it follows that
\[\Delta^{(3)}\geqq 0.\]

Further, we have in particular \(-W_{22}^{(3)}\geqq 0\), \(-W_{11}^{(3)}\geqq 0\). Now if, say, \(-W_{22}^{(3)}>0\), the relation
\[W_{22}^{(3)}W_{33}^{(3)}-(W_{23}^{(3)})^{2}=V_{113}\Delta^{(3)}\]
gives the inequality
\[-W_{33}^{(3)}=V_{123}^{2}-V_{113}V_{223}\geqq 0.\]
The same reasoning gives this inequality if \(-W_{11}^{(3)}>0\).

But if both \(-W_{22}^{(3)}=0\) and \(-W_{11}^{(3)}=0\), then, since \Go{en-eq-805-81}{(81)} is to hold for arbitrary \(r_1\) and \(r_2\), we must also have \(W_{12}^{(3)}=0\). In \(\Delta^{(3)}\) the first and third rows are then proportional, as are the second and third, and so
\[\Delta^{(3)}=0, \quad -W_{33}^{(3)}=0.\]

\NFolio{MK26}{479}Thus in every case we have
\[\EqKey{en-eq-808-82}V_{123}^{2}\geqq V_{113}V_{223}. \tag{82}\]
If we combine this inequality with the two inequalities
\[\EqKey{en-eq-808-83}V_{113}^{3}\geqq V_{111}^{2}V_{333}, \quad V_{223}^{3}\geqq V_{222}^{2}V_{333}, \tag{83}\]
which express the relation \(V_1^{3}\geqq V_0^{2}V_3\) for \(\mathfrak{K}_1\) and \(\mathfrak{K}_3\), and for \(\mathfrak{K}_2\) and \(\mathfrak{K}_3\), respectively, then eliminating \(V_{113}\) and \(V_{223}\) gives
\[V_{123}^{3}\geqq V_{111}V_{222}V_{333}. \tag{84}\]
Equality in this inequality can hold only if there is equality in \emph{both} inequalities \Go{en-eq-808-83}{(83)}. This brings us to the following theorem:

\emph{Three arbitrary convex bodies of volume \(1\)} \(\Big(\)here \(\frac{1}{\sqrt[3]{V_{111}}}\mathfrak{K}_1\), \(\frac{1}{\sqrt[3]{V_{222}}}\mathfrak{K}_2\), \(\frac{1}{\sqrt[3]{V_{333}}}\mathfrak{K}_3\Big)\) \emph{always give a mixed volume} \(\Big(\)namely \(\frac{V_{123}}{\sqrt[3]{V_{111}V_{222}V_{333}}}\Big)\), \emph{which is \(\geqq 1\) and is \(=1\) only if all three bodies are homothetic to one another.}

The earlier inequality \(V_1^{3}\geqq V_0^{2}V_3\) follows from this theorem as a special case, just as the inequality \(V_1^{2}\geqq V_0V_2\) follows from \Go{en-eq-808-82}{(82)}, when the second and third bodies are taken to be identical.

39. Let \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\cdots\) \(\mathfrak{K}_m\) be \(m\) arbitrary convex bodies. We apply inequality \Go{en-eq-808-82}{(82)} for three convex bodies, taking as the first body \(\sum p_i\mathfrak{K}_i\), as the second \(\sum(tp_i+r_i)\mathfrak{K}_i\), and as the third \(\sum s_i\mathfrak{K}_i\) \((i=1,2,\cdots m)\), where the \(r_i\) are arbitrary quantities and the values \(p_i\), \(tp_i+r_i\), \(s_i\) are all positive. If we put
\[V(\mathfrak{K}_j,\mathfrak{K}_k,\mathfrak{K}_l)=V_{jkl}, \quad V_{jk1}s_1+V_{jk2}s_2+\cdots+V_{jkm}s_m=S_{jk},\]
the inequality in question becomes
\[\left(\sum S_{jk}p_jr_k\right)^{2}-\left(\sum S_{jk}p_jp_k\right)\left(\sum S_{jk}r_jr_k\right)\geqq 0.\]
It means that when the quadratic form \(\sum S_{jk}r_jr_k\) is transformed into a sum of squares of independent real linear forms with positive or negative signs, it must give \emph{a single square with a positive sign and otherwise only squares with negative signs}. In particular, the determinant of this form, multiplied by \((-1)^{m-1}\), must therefore always be \(\geqq 0\), that is, for arbitrary positive values \(s_1\), \(s_2\), \(\cdots\) \(s_m\) the inequality
\[(-1)^{m-1}|V_{jk1}s_1+V_{jk2}s_2+\cdots+V_{jkm}s_m|\geqq 0 \tag{85}\]
must always hold.

\NFolio{MK26}{480}\Head{\SecKey{15-s8}\HeadMark{15-h812}{§ 8. Continuously Curved Convex Bodies}§ 8.\NL Continuously Curved Convex Bodies.}
40. The general theorem \(V_1^{3}\geqq V_0^{2}V_3\) for two arbitrary convex bodies is very closely connected with certain questions about the curvature of convex bodies.

If \(\mathfrak{K}\) and \(\mathfrak{K}'\) are two arbitrary convex bodies, we will call the value \(3V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})\) the \emph{relative surface area of \(\mathfrak{K}\) with respect to \(\mathfrak{K}'\)}. Let \(H\) and \(H'\) be the supporting plane functions of \(\mathfrak{K}\) and \(\mathfrak{K}'\). We first take \(\mathfrak{K}\) to be a perfect ovaloid and use the notation introduced in \Go{en-15-s3}{§ 3}. By \Go{en-eq-716-24}{(24)} and \Go{en-eq-709-18}{(18)} we then have the expression
\[\EqKey{en-eq-814-86}3V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})=\int H'(RT-S^{2})d\omega=\int H'df. \tag{86}\]
Here \(df\) denotes the surface element on the boundary of \(\mathfrak{K}\) that corresponds by parallel normals to the element \(d\omega\) of the sphere \(\mathfrak{E}\), and \(RT-S^{2}\) denotes the product of the principal radii of curvature, the reciprocal of Gaussian curvature, at that element \(df\).

If we put \(H'=H+\delta H\), then the body \((1-t)\mathfrak{K}+t\mathfrak{K}'\), for \(t>0\) and \(<1\), has the supporting plane function \(H+t\delta H\). The difference between the volume of this body and the volume of \(\mathfrak{K}\) is then, up to quantities of order \(t^{2}\), equal to
\[t\int\delta H(RT-S^{2})d\omega=t\int\delta Hdf.\]

41. These relations, which hold at any rate for a perfect ovaloid \(\mathfrak{K}\), now lead us to the following definition:

\emph{A convex body \(\mathfrak{K}\) is called continuously curved if there exists a function \(F=F(\alpha,\beta,\gamma)\), continuous and everywhere positive on the sphere \(\mathfrak{E}\), such that the relative surface area of \(\mathfrak{K}\) with respect to an arbitrary convex body \(\mathfrak{K}'\) with supporting plane function \(H'\) is always given by:}
\[\EqKey{en-eq-817-87}3V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})=\int H'Fd\omega. \tag{87}\]

We will call this function \(F(\alpha,\beta,\gamma)\) (or \(F(\vartheta,\psi)\)) the \emph{curvature function} of the body \(\mathfrak{K}\). To begin with, it is clear that for a continuously curved body \(\mathfrak{K}\) this function is uniquely determined. For suppose that for \(\mathfrak{K}\) there were a second continuous positive function \(F^{*}(\alpha,\beta,\gamma)\) on \(\mathfrak{E}\) that could take the place of \(F\) in \Go{en-eq-817-87}{(87)} in the same \NFolio{MK26}{481}way. Then for every convex body \(\mathfrak{K}'\) we would always have
\[\EqKey{en-eq-818-88}\int H'F^{*}d\omega=\int H'Fd\omega, \quad \int H'(F^{*}-F)d\omega=0. \tag{88}\]
Since \(F^{*}-F\) is not zero everywhere on \(\mathfrak{E}\), we can find a point on \(\mathfrak{E}\) where \(F^{*}-F\neq 0\), and then, since \(F^{*}-F\) is continuous on \(\mathfrak{E}\), we can mark off a whole spherical cap about that point (which we choose smaller than a hemisphere), such that \(F^{*}-F\) is everywhere \(\neq 0\) on the cap and consequently of constant sign, say always \(>0\). We fit onto this spherical cap the conical cap that has it as its base and whose lateral surface has generators that touch the sphere \(\mathfrak{E}\) along the boundary of the spherical cap. If we now take for \(\mathfrak{K}'\) in equation \Go{en-eq-818-88}{(88)} first the body made up of the ball \(\mathfrak{G}\) and this cap, and then \(\mathfrak{G}\) itself, the integral \(\int H'(F^{*}-F)d\omega\) has a greater value in the first case than in the second and so cannot be zero in both.

42. If we apply to the body \(\mathfrak{K}'\) for which \Go{en-eq-817-87}{(87)} was formed the translation from the origin to a point \(a\), \(b\), \(c\), then \(H'(\alpha,\beta,\gamma)\) must be replaced by
\[H'(\alpha,\beta,\gamma)+a\alpha+b\beta+c\gamma.\]
Since the value \(3V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})\) does not change under this translation and the quantities \(a\), \(b\), \(c\) are entirely arbitrary, we see that:

\emph{The curvature function \(F\) for a continuously curved body must always satisfy the three equations:}
\[\EqKey{en-eq-820-89}\int\alpha Fd\omega=0, \quad \int\beta Fd\omega=0, \quad \int\gamma Fd\omega=0. \tag{89}\]

On the other hand, it is clear that if we translate \(\mathfrak{K}\), the curvature function is invariant. Among all the bodies derived from \(\mathfrak{K}\) by translations, we can single out one by fixing the position of its center of gravity.

If \(t\) is a positive parameter, then \(t\mathfrak{K}\) has curvature function \(t^{2}F\) when \(F\) is the curvature function of \(\mathfrak{K}\). This follows immediately from the formula
\[3V(\mathfrak{K}',t\mathfrak{K},t\mathfrak{K})=3t^{2}V(\mathfrak{K}',\mathfrak{K},\mathfrak{K}).\]

43. In what follows we will set out to prove the following very remarkable theorem:

\emph{If \(F(\alpha,\beta,\gamma)\) is a function prescribed arbitrarily on the sphere \(\mathfrak{E}\), continuous and everywhere positive there, and satisfying the three equations}
\[\int\alpha Fd\omega=0, \quad \int\beta Fd\omega=0, \quad \int\gamma Fd\omega=0,\]
\NFolio{MK26}{482}\emph{then there is always a continuously curved convex body \(\mathfrak{K}\) with \(F(\alpha,\beta,\gamma)\) as its curvature function, and this body is determined up to an arbitrary translation by which it may still be changed}, so it is uniquely determined if we require in addition that its center of gravity lie at the origin.

We first prove the last part: if the requirements set here can be met at all, they can be met by only one body. Indeed, suppose that a convex body \(\mathfrak{K}\) has been found with \(F\) as its curvature function and its center of gravity at the origin, and let \(H\) be the supporting plane function of \(\mathfrak{K}\). It is clear to begin with that among the bodies homothetic to \(\mathfrak{K}\) no other body shares these two properties with \(\mathfrak{K}\).

The volume of \(\mathfrak{K}\) is given by
\[V=\frac{1}{3}\int HFd\omega.\]
Now if \(\mathfrak{K}'\), with supporting plane function \(H'\) and volume \(V'\), is an arbitrary convex body not homothetic to \(\mathfrak{K}\), then the general theorem \(\frac{V_1}{\sqrt[3]{V_3}}>\frac{V_0}{\sqrt[3]{V_0}}\), applied to the bodies \(\mathfrak{K}\) and \(\mathfrak{K}'\), gives
\[\frac{1}{3}\int\frac{H'}{\sqrt[3]{V'}}Fd\omega>\frac{1}{3}\int\frac{H}{\sqrt[3]{V}}Fd\omega. \tag{90}\]
Here \(\frac{H}{\sqrt[3]{V}}\) and \(\frac{H'}{\sqrt[3]{V'}}\) are the supporting plane functions of the bodies
\[\mathfrak{L}=\frac{1}{\sqrt[3]{V}}\mathfrak{K} \text{ and } \mathfrak{L}'=\frac{1}{\sqrt[3]{V'}}\mathfrak{K}',\]
and these two bodies, homothetic to \(\mathfrak{K}\) and \(\mathfrak{K}'\), respectively, are characterized by having volume \(=1\).

This brings us to the following result, which shows that the body \(\mathfrak{K}\) is uniquely determined.

\emph{Consider, for all possible convex bodies \(\mathfrak{L}\) of volume \(1\), the integral}
\[J(\mathfrak{L})=\frac{1}{3}\int LFd\omega,\]
\emph{where \(L=L(\alpha,\beta,\gamma)\) denotes the supporting plane function of \(\mathfrak{L}\) and \(F=F(\alpha,\beta,\gamma)\) the given function of the arguments \(\alpha\), \(\beta\), \(\gamma\), the normal at \(d\omega\). If there is a continuously curved convex body \(\mathfrak{K}\) with \(F\) as its curvature function, then this integral \(J(\mathfrak{L})\) has a least value \(J\) for one particular body \(\mathfrak{L}\) with the origin as its center of gravity (and for the bodies obtained from it by} \NFolio{MK26}{483}\emph{translation), and then \(\mathfrak{K}\) is identical to \(\sqrt{J}\mathfrak{L}\) or is obtained from the latter body by a translation.}

44. This also points us to a certain variational problem closely connected with the task before us. Indeed, we see at once that the differential equation for this variational problem is
\[RT-S^{2}=F(\vartheta,\psi),\]
where \(F\) is the given function satisfying equations \Go{en-eq-820-89}{(89)}, and we are to find the function \(H(\vartheta,\psi)\) occurring in \(R\), \(S\), \(T\). From the expressions for \(R\), \(S\), \(T\) in \Go{en-eq-708-17}{(17)}, this is a second-order quadratic differential equation for \(H(\vartheta,\psi)\) of the \Sp{Monge--Ampère} type. If on the surface of the body we seek we introduce the coordinate \(z\) as a function of \(x\), \(y\), the equation becomes
\[rt-s^{2}=f(p,q)\]
for this function \(z(x,y)\), where we put
\[\frac{\partial z}{\partial x}=p, \quad \frac{\partial z}{\partial y}=q, \quad \frac{\partial^{2}z}{\partial x^{2}}=r, \quad \frac{\partial^{2}z}{\partial x\partial y}=s, \quad \frac{\partial^{2}z}{\partial y^{2}}=t,\]
and
\[\frac{f(p,q)}{(1+p^{2}+q^{2})^{2}}=F\]
can be prescribed as an arbitrary single-valued continuous function of
\[\alpha=\frac{-p}{\sqrt{1+p^{2}+q^{2}}}, \quad \beta=\frac{-q}{\sqrt{1+p^{2}+q^{2}}}, \quad \gamma=\frac{1}{\sqrt{1+p^{2}+q^{2}}},\]
subject only to equations \Go{en-eq-820-89}{(89)}.

We will now solve a certain problem with only a \emph{finite} number of parameters, a kind of difference equation, so to speak, and then pass to the limit from this problem to reach the solution of the problem posed here, which concerns a continuous function \(F\).

\Head{\SecKey{15-s9}\HeadMark{15-h831}{§ 9. Determining a Polyhedron from the Normals and Areas of Its Faces}§ 9.\NL Determining a Polyhedron from the Normals and Areas of Its Faces.}
45. Let \(\mathfrak{P}\) be an arbitrary polyhedron with \(n\) faces, numbered in some order. We will assume that the origin lies in \(\mathfrak{P}\) itself, either in the interior or on the boundary of \(\mathfrak{P}\). For \(i=1,2,\cdots n\) we write \((\alpha_i,\beta_i,\gamma_i)\) for the outward \NFolio{MK26}{484}normal, \(F_i\) for the area of the \(i\)th face of \(\mathfrak{P}\), \(p_i\) for the length of the perpendicular dropped from the origin to the plane of that face, and finally \(V\) for the volume of \(\mathfrak{P}\).

The directions \((\alpha_i,\beta_i,\gamma_i)\) certainly do not all lie in \emph{one} plane, and the quantities \(F_i\) are all \(>0\). Under a translation of the polyhedron \(\mathfrak{P}\) all the quantities \(\alpha_i\), \(\beta_i\), \(\gamma_i\), \(F_i\) remain unchanged.

By representing the polyhedron \(\mathfrak{P}\) as the limit of perfect ovaloids by the method developed in \Go{en-15-s2}{§ 2} and using formula \Go{en-eq-814-86}{(86)}, we arrive at the following rule:

\emph{If \(\mathfrak{Q}\) is an arbitrary convex body, \(Q\) its supporting plane function, and we put \(Q(\alpha_i,\beta_i,\gamma_i)=q_i\) in general, then the mixed volume is}
\[\EqKey{en-eq-835-91}V(\mathfrak{Q},\mathfrak{P},\mathfrak{P})=\frac{1}{3}(F_1q_1+F_2q_2+\cdots+F_nq_n). \tag{91}\]

In particular, this gives us the expression
\[V=\frac{1}{3}(F_1p_1+F_2p_2+\cdots+F_np_n). \tag{92}\]
for the volume of \(\mathfrak{P}\).

Just as we deduced the three equations \Go{en-eq-820-89}{(89)} from \Go{en-eq-817-87}{(87)}, so by translating the body \(\mathfrak{Q}\) arbitrarily we infer from \Go{en-eq-835-91}{(91)} that the three equations must hold:
\[\EqKey{en-eq-837-93}\sum F_i\alpha_i=0, \quad \sum F_i\beta_i=0, \quad \sum F_i\gamma_i=0 \quad (i=1,2,\cdots n). \tag{93}\]

If we denote the volume of \(\mathfrak{Q}\) by \(V_{*}\) and form our general inequality \(\frac{3V_1}{\sqrt[3]{V_3}}\geqq\frac{3V_0}{\sqrt[3]{V_0}}\) with the polyhedron \(\mathfrak{P}\) as the first body and the body \(\mathfrak{Q}\) as the second, we find that
\[\EqKey{en-eq-838-94}\frac{F_1q_1+F_2q_2+\cdots+F_nq_n}{V_{*}^{\frac{1}{3}}}\geqq\frac{F_1p_1+F_2p_2+\cdots+F_np_n}{V^{\frac{1}{3}}} \tag{94}\]
always holds, with equality only if \(\mathfrak{Q}\) is homothetic to \(\mathfrak{P}\).

We will now prove the following theorem\Fn{I first published this theorem in the paper \emph{Allgemeine Lehrsätze über die konvexen Polyeder}, Gött. Nachr. 1897.}:

\emph{Suppose that \(n\) arbitrary directions \((\alpha_i,\beta_i,\gamma_i)\) are given for \(i=1,2,\cdots n\), not all lying in one plane, together with \(n\) arbitrary positive quantities \(F_i\), satisfying the three equations}
\[\sum F_i\alpha_i=0, \quad \sum F_i\beta_i=0, \quad \sum F_i\gamma_i=0 \quad (i=1,2,\cdots n).\]
\NFolio{MK26}{485}\emph{Then there is always a polyhedron \(\mathfrak{P}\) with \(n\) faces for which the directions \((\alpha_i,\beta_i,\gamma_i)\) are the outward normals and the quantities \(F_i\) the areas of these faces. This polyhedron \(\mathfrak{P}\) is completely determined up to an arbitrary translation by which it can still be varied}, so it is uniquely determined if the position of its center of gravity is also prescribed arbitrarily.

46. To prove this theorem, we now consider the totality of all possible polyhedra with \(n\) or fewer faces whose outward face normals are drawn only from the \(n\) directions \((\alpha_i,\beta_i,\gamma_i)\) and which also contain the origin.

If \(q_1\), \(q_2\), \(\cdots\) \(q_n\) are any \(n\) quantities, all \(\geqq 0\), such that the \(n\) inequalities
\[\EqKey{en-eq-842-95}\alpha_ix+\beta_iy+\gamma_iz\leqq q_i \quad (i=1,2,\cdots n) \tag{95}\]
define a genuine polyhedron, we denote this polyhedron by \(\mathfrak{K}(q_1,q_2,\cdots q_n)\) or \(\mathfrak{K}(q_i)\) and its volume by \(V(q_1,q_2,\cdots q_n)\) or \(V(q_i)\). Some of these inequalities may follow from the rest, so that the polyhedron may have fewer than \(n\) actual faces. We also denote by \(q_i^{*}\) the greatest value of \(\alpha_ix+\beta_iy+\gamma_iz\) in \(\mathfrak{K}(q_i)\). For those indices \(i\) for which \(\mathfrak{K}\) has an actual face with normal \((\alpha_i,\beta_i,\gamma_i)\), we always have \(q_i^{*}=q_i\), whereas for the other indices we can assert only \(q_i\geqq q_i^{*}\). We call \(q_1^{*}\), \(q_2^{*}\), \(\cdots\) \(q_n^{*}\) the \emph{tangential parameters} of \(\mathfrak{K}(q_1,q_2,\cdots q_n)\); evidently
\[\mathfrak{K}(q_1,q_2,\cdots q_n)=\mathfrak{K}(q_1^{*},q_2^{*},\cdots q_n^{*}).\]

Now if a polyhedron \(\mathfrak{P}=\mathfrak{K}(p_1,p_2,\cdots p_n)\) meeting the requirements of our theorem exists, then inequality \Go{en-eq-838-94}{(94)} shows that, among all the bodies \(\mathfrak{K}(q_1,q_2,\cdots q_n)\) in question, this very polyhedron \(\mathfrak{P}\) and the bodies homothetic to it give the least value of the expression
\[\frac{F_1q_1+F_2q_2+\cdots+F_nq_n}{\left(V(q_1,q_2,\cdots q_n)\right)^{\frac{1}{3}}}.\]
This makes the last part of the theorem clear to begin with: the polyhedron \(\mathfrak{P}\) we seek can certainly be determined in only one way, apart from a translation.

We will now show that this polyhedron \(\mathfrak{P}\) actually exists.

47. First of all, we show that under the assumptions on the \(n\) directions \((\alpha_i,\beta_i,\gamma_i)\) there certainly are polyhedra \(\mathfrak{K}(q_1,q_2,\cdots q_n)\). Indeed, the region \(\mathfrak{K}(1,1,\cdots 1)=\mathfrak{K}(1)\) defined by the \(n\) inequalities
\[\EqKey{en-eq-845-96}\alpha_ix+\beta_iy+\gamma_iz\leqq 1 \quad (i=1,2,\cdots n) \tag{96}\]
is such a polyhedron, and \NFolio{MK26}{486}in fact has \(n\) faces. For these inequalities are the conditions for \(n\) \emph{different} tangent planes to the ball \(\mathfrak{G}\), so the region contains the ball \(\mathfrak{G}\) and has those \(n\) planes as extreme supporting planes. On the other hand, this region \(\mathfrak{K}(1)\) cannot extend to infinity, for the distance of any point \(x\), \(y\), \(z\) in it from the \(i\)th of those supporting planes is
\[t_i=1-\alpha_ix-\beta_iy-\gamma_iz\geqq 0,\]
and the equations \Go{en-eq-837-93}{(93)} then give us
\[\sum F_it_i=\sum F_i \quad (i=1,2,\cdots n).\]

Since the values \(F_i\) are all \(>0\), it follows that each quantity \(t_i\) has an upper bound. Now among the supporting planes \Go{en-eq-845-96}{(96)} we can certainly pick three that intersect in a point. The upper bounds on the three corresponding quantities \(t_i\) then give three planes parallel to them, which together with the first three determine a parallelepiped that must contain the whole region \(\mathfrak{K}(1)\). The region is therefore bounded. We set the volume of \(\mathfrak{K}(1)\) \(=\frac{1}{l^{3}}\); then \(\mathfrak{K}(l,l,\cdots l)\) has volume \(1\). More generally, for arbitrary finite values \(q_1\), \(q_2\), \(\cdots\) \(q_n\), the region defined by the inequalities \Go{en-eq-842-95}{(95)} is bounded, and when the values \(q_i\) are all positive it is always a genuine polyhedron, though not always one with \(n\) faces.

48. We now consider, in the \(n\)-dimensional manifold \(\mathfrak{M}\) of \(n\) freely varying real quantities \(q_1\), \(q_2\), \(\cdots\) \(q_n\), the region \(\mathfrak{B}\) of all such systems \(q_1\), \(q_2\), \(\cdots\) \(q_n\), ``points'' \((q_i)\), \emph{for which \(q_1\geqq 0\), \(q_2\geqq 0\), \(\cdots\) \(q_n\geqq 0\) and for which the quantities \(q_1\), \(q_2\), \(\cdots\) \(q_n\) give a polyhedron \(\mathfrak{K}(q_1,q_2,\cdots q_n)\) of volume}
\[V(q_1,q_2,\cdots q_n)\geqq 1.\]

Let \((r_i)\) and \((s_i)\) \((i=1,2,\cdots n)\) be any two points of this region \(\mathfrak{B}\), let \((r_i^{*})\) and \((s_i^{*})\) be the tangential parameters of \(\mathfrak{K}(r_i)\) and \(\mathfrak{K}(s_i)\), respectively, and let \(t\) be a value \(>0\) and \(<1\). Then by \Go{en-eq-781-77}{(77)} the region \((1-t)\mathfrak{K}(r_i)+t\mathfrak{K}(s_i)\) derived from these two polyhedra has volume
\[\geqq\left((1-t)\sqrt[3]{V(r_i)}+t\sqrt[3]{V(s_i)}\right)^{3}\geqq((1-t)+t)^{3}=1.\]
The supporting plane function of this last region has the value \((1-t)r_i^{*}+ts_i^{*}\) at the arguments \(\alpha_i\), \(\beta_i\), \(\gamma_i\). This region therefore either coincides with or, if it does not, is at any rate entirely contained in the region
\[\alpha_ix+\beta_iy+\gamma_iz\leqq(1-t)r_i^{*}+ts_i^{*} \quad (i=1,2,\cdots n),\]
\NFolio{MK26}{487}which is thus certainly a polyhedron too; all the more, then, is the region derived from the two polyhedra contained in the polyhedron \(\mathfrak{K}((1-t)r_i+ts_i)\). The latter polyhedron must therefore also have volume \(\geqq 1\), so
\[V((1-t)r_i+ts_i)\geqq 1.\]

The region \(\mathfrak{B}\) thus has the property that, with any two points \((r_i)\), \((s_i)\), it always contains the whole ``segment'' of points \(((1-t)r_i+ts_i)\) joining them, and can therefore be called a \emph{``convex figure''} in the manifold \(\mathfrak{M}\). Since \(V(q_1,q_2,\cdots q_n)\) is a continuous function of its arguments, the region \(\mathfrak{B}\) is also \emph{closed}, and its boundary is formed by the points \((q_i)\) for which
\[V(q_1,q_2,\cdots q_n)=1.\]
We now ask for the least value in the whole region \(\mathfrak{B}\) of the linear expression
\[\EqKey{en-eq-849-97}F_1q_1+F_2q_2+\cdots+F_nq_n \tag{97}\]
formed with the given positive quantities \(F_i\). The region \(\mathfrak{B}\) extends to infinity. In particular, \(q_1=q_2=\cdots=q_n=l\) is a point of \(\mathfrak{B}\). Now the inequality
\[F_1q_1+F_2q_2+\cdots+F_nq_n\leqq l(F_1+F_2+\cdots+F_n)\]
cuts out a bounded part of \(\mathfrak{B}\) that contains at least that particular point. In this part the expression \Go{en-eq-849-97}{(97)} certainly has a definite least value, which will also be the minimum of this expression \Go{en-eq-849-97}{(97)} throughout the region \(\mathfrak{B}\).

Let this least value of \Go{en-eq-849-97}{(97)} in \(\mathfrak{B}\) be \(3V^{\frac{2}{3}}\), and let \(r_1\), \(r_2\), \(\cdots\) \(r_n\) be a point of \(\mathfrak{B}\) at which it is attained. The point \((r_i)\) then lies on the boundary of \(\mathfrak{B}\) in any case, so \(\mathfrak{K}(r_i)\) is a polyhedron of volume \(1\). If we translate this polyhedron so that its center of gravity goes to the origin, the parameters \(r_i\) are replaced by certain values \(r_i+a\alpha_i+b\beta_i+c\gamma_i\). But for these values the expression \Go{en-eq-849-97}{(97)} has exactly the same value, since we have assumed that the quantities \(F_i\) satisfy the equations \Go{en-eq-837-93}{(93)}. We can therefore take the parameters \(r_i\) from the outset to be such that the center of gravity of \(\mathfrak{K}(r_i)\) lies at the origin. The quantities \(r_1\), \(r_2\), \(\cdots\) \(r_n\) are then necessarily all \(>0\). For all points \((q_i)\) in \(\mathfrak{B}\) we now have the inequality
\[\EqKey{en-eq-850-98}F_1q_1+F_2q_2+\cdots+F_nq_n\geqq 3V^{\frac{2}{3}}, \tag{98}\]
so this is the condition for a ``supporting plane'' of \(\mathfrak{B}\) through the point \((r_i)\), that is, a plane with no point of \(\mathfrak{B}\) at all on one side of it.

\NFolio{MK26}{488}For the polyhedron \(\mathfrak{K}(r_1,r_2,\cdots r_n)\), let \(\Phi_i\) in general denote the area of the face with outward normal \((\alpha_i,\beta_i,\gamma_i)\), with \(\Phi_i=0\) if no such face actually occurs in the polyhedron. We can then show that the plane
\[\frac{1}{3}(\Phi_1q_1+\Phi_2q_2+\cdots+\Phi_nq_n)=1,\]
which in any case passes through the point \((r_i)\), is the \emph{only} supporting plane of \(\mathfrak{B}\) through this point, so that the \(n\) equations
\[\EqKey{en-eq-851-99}\Phi_i=\frac{F_i}{V^{\frac{2}{3}}} \quad (i=1,2,\cdots n) \tag{99}\]
must hold. For if these \(n\) equations did not all hold, we could find in the supporting plane of \(\mathfrak{B}\) given by \Go{en-eq-850-98}{(98)} a point \((r_i+s_i)\) for which
\[\frac{1}{3}(\Phi_1s_1+\Phi_2s_2+\cdots+\Phi_ns_n)>0\]
while we still have \(r_i+s_i>0\) for every index. Now \(V(r_i)=1\), and by \Go{en-eq-835-91}{(91)} the mixed volume is
\[V(\mathfrak{K}(r_i+s_i),\mathfrak{K}(r_i),\mathfrak{K}(r_i))=1+\frac{1}{3}\sum\Phi_is_i>1.\]
Consequently, by expression \Go{en-eq-767-60}{(60)}, the volume of \((1-t)\mathfrak{K}(r_i)+t\mathfrak{K}(r_i+s_i)\) is certainly \(>1\) for sufficiently small positive values \(t\), and all the more, by the remarks above, we have
\[V((1-t)r_i+t(r_i+s_i))=V(r_i+ts_i)>1.\]
But this could not be the case, because the point \((r_i+ts_i)\) lies in a supporting plane of \(\mathfrak{B}\) and so certainly cannot be an interior point of \(\mathfrak{B}\).

This proves that the \(n\) equations \Go{en-eq-851-99}{(99)} must indeed hold. If we put \(V^{\frac{1}{3}}r_i=p_i\), then the polyhedron \(\mathfrak{K}(p_i)\) has face areas \(F_i\) for the normals \((\alpha_i,\beta_i,\gamma_i)\), and thus meets exactly the requirements of our theorem in 45.

\Head{\SecKey{15-s10}\HeadMark{15-h853}{§ 10. Determining a Convex Body from a Given Curvature Function}§ 10.\NL Determining a Convex Body from a Given Curvature Function.}
49. On the theorem we have just proved about polyhedra we now base the proof of the theorem in 43 on the existence of a continuously curved convex body for a given curvature function. In this proof \NFolio{MK26}{489}we will find the lower bound derived in \Go{en-eq-779-76}{(76)} for the difference \(V_1-\sqrt[3]{V_0^{2}V_3}\) particularly useful.

First we have a remark to make about certain partitions of the sphere \(\mathfrak{E}\) \((x^{2}+y^{2}+z^{2}=1)\). By the \emph{angular distance} between two points \(\mathfrak{r}\) and \(\mathfrak{r}^{*}\) on \(\mathfrak{E}\) we mean the angle \(\mathfrak{r}\mathfrak{o}\mathfrak{r}^{*}\) between the radii from the origin \(\mathfrak{o}\) to those points. Let \(\theta\) be an arbitrary positive value, which we take to be \(<\frac{\pi}{4}\). We choose successive points \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\cdots\) on \(\mathfrak{E}\) so that the angular distance of each new point from all the preceding ones is \(>\theta\). Since the surface area of \(\mathfrak{E}\) is finite, we cannot go on forming such a sequence indefinitely, but \emph{we arrive} in the end \emph{at a finite sequence \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\cdots\) \(\mathfrak{r}_n\) such that} now \emph{for any point \(\mathfrak{r}\) on \(\mathfrak{E}\), at least one of the \(n\) angular distances from \(\mathfrak{r}\) to \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\cdots\) \(\mathfrak{r}_n\) is always \(\leqq\theta\).}

Let \(\xi_i\), \(\eta_i\), \(\zeta_i\) be the coordinates of \(\mathfrak{r}_i\) \((i=1,2,\cdots n)\). The \(n\) inequalities
\[\xi_ix+\eta_iy+\zeta_iz\leqq 1 \quad (i=1,2,\cdots n)\]
then determine a polyhedron with \(n\) faces \(\mathfrak{R}_i\), contained entirely in the ball with center \(\mathfrak{o}\) and radius \(\frac{1}{\operatorname{tg}\theta}\). The pyramid \(\mathfrak{o}\mathfrak{R}_i\), with \(\mathfrak{o}\) as its apex and \(\mathfrak{R}_i\) as its base, cuts out a portion \(\mathfrak{E}_i\) of the sphere \(\mathfrak{E}\), the region of all points \(\mathfrak{r}\) on \(\mathfrak{E}\) whose angular distance from the point \(\mathfrak{r}_i\) in question is no greater than from any of the other \(n-1\) points \(\mathfrak{r}_j\) \((j\gtrless i)\). Let \(E_i\) be the area of \(\mathfrak{E}_i\). The domain \(\mathfrak{E}_i\) certainly contains all points on \(\mathfrak{E}\) at angular distance \(\leqq\frac{\theta}{2}\) from \(\mathfrak{r}_i\) and is itself contained entirely in the domain of all points on \(\mathfrak{E}\) at angular distance \(\leqq\theta\) from \(\mathfrak{r}_i\). It follows that
\[2\pi\left(1-\cos\frac{\theta}{2}\right)<E_i<2\pi(1-\cos\theta).\]
Since in addition
\[E_1+E_2+\cdots+E_n=4\pi,\]
we have
\[\frac{1}{2}n\left(1-\cos\frac{\theta}{2}\right)<1<\frac{1}{2}n(1-\cos\theta).\]

50. Let \(F(\alpha,\beta,\gamma)\) now be the given function, continuous and positive everywhere on \(\mathfrak{E}\), which satisfies the three equations
\[\EqKey{en-eq-857-100}\int\alpha Fd\omega=0, \quad \int\beta Fd\omega=0, \quad \int\gamma Fd\omega=0 \tag{100}\]
and is to be shown to be the curvature function of a certain convex body.

\NFolio{MK26}{490}If \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) also denote an arbitrary point on \(\mathfrak{E}\), then
\[S(\alpha^{*},\beta^{*},\gamma^{*})=\frac{1}{2}\int|\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}|F(\alpha,\beta,\gamma)d\omega \tag{101}\]
defines a function of the arguments \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) which is likewise continuous and positive everywhere on \(\mathfrak{E}\). This function then has a definite \emph{minimum} on \(\mathfrak{E}\), which we call \(S_0\) and which is still \(>0\).

51. We now imagine mass distributed over the sphere \(\mathfrak{E}\), with the surface density at a point \(\alpha\), \(\beta\), \(\gamma\) given by \(F(\alpha,\beta,\gamma)\). Since the sector \(\mathfrak{o}\mathfrak{E}_i\), with \(\mathfrak{o}\) as its apex and \(\mathfrak{E}_i\) as its base, is a convex body, and since the points on \(\mathfrak{E}_i\) have angular distance \(\leqq\theta\) from \(\mathfrak{r}_i\), the center of gravity of the mass on the domain \(\mathfrak{E}_i\) is a point \(\mathfrak{q}_i\) at a distance \(\varrho_i>\cos\theta\) and \(<1\) from \(\mathfrak{o}\), so situated that the ray \(\mathfrak{o}\mathfrak{q}_i\), when extended, meets a point \(\mathfrak{p}_i\) inside \(\mathfrak{E}_i\). We denote the coordinates of \(\mathfrak{p}_i\) by \(\alpha_i\), \(\beta_i\), \(\gamma_i\), so that \(\varrho_i\alpha_i\), \(\varrho_i\beta_i\), \(\varrho_i\gamma_i\) are the coordinates of \(\mathfrak{q}_i\). If we also put
\[\EqKey{en-eq-859-102}\int\limits_{(\mathfrak{E}_i)}Fd\omega=\frac{F_i}{\varrho_i}, \tag{102}\]
then
\[\int\limits_{(\mathfrak{E}_i)}\alpha Fd\omega=\alpha_iF_i, \quad \int\limits_{(\mathfrak{E}_i)}\beta Fd\omega=\beta_iF_i, \quad \int\limits_{(\mathfrak{E}_i)}\gamma Fd\omega=\gamma_iF_i; \tag{103}\]
the four integrals are to be taken over the region \(\mathfrak{E}_i\). For the \(n\) directions \(\alpha_i\), \(\beta_i\), \(\gamma_i\) and \(n\) positive quantities \(F_i\) thus introduced, equations \Go{en-eq-857-100}{(100)} now give the relations
\[\sum\alpha_iF_i=0, \quad \sum\beta_iF_i=0, \quad \sum\gamma_iF_i=0 \quad (i=1,2,\cdots n). \tag{104}\]

Every point on \(\mathfrak{E}\) has angular distance \(\leqq\theta\) from at least one of the points \(\mathfrak{r}_i\), and hence certainly has angular distance \(<2\theta\) from the corresponding point \(\mathfrak{p}_i\), because \(\mathfrak{r}_i\) always has angular distance \(<\theta\) from \(\mathfrak{p}_i\). Since we have assumed \(2\theta<\frac{\pi}{2}\), it follows that the \(n\) directions \(\alpha_i\), \(\beta_i\), \(\gamma_i\) certainly cannot all lie in one plane.

By the theorem in 45 there is now a uniquely determined polyhedron \(\mathfrak{P}\) with \(n\) faces, having the directions \((\alpha_i,\beta_i,\gamma_i)\) as their outward normals and the quantities \(F_i\) as their areas, and having in addition its center of gravity at the origin.

52. We now have a few more general estimates to discuss.

\NFolio{MK26}{491}If \(\mathfrak{K}\) is an arbitrary convex body with its center of gravity at the origin, and \(H\) is its supporting plane function, we will write the integral
\[\EqKey{en-eq-863-105}\frac{1}{3}\int H(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma)d\omega=J(\mathfrak{K}). \tag{105}\]
Let \(G\) be the maximum of the values \(H(\alpha,\beta,\gamma)\) on \(\mathfrak{E}\), that is, the radius of the smallest ball centered at the origin that contains the whole body \(\mathfrak{K}\), and let, say, \(G\alpha^{*}\), \(G\beta^{*}\), \(G\gamma^{*}\) be a point on the boundary of \(\mathfrak{K}\) at distance \(G\) from the origin. By the definition of the supporting plane function, we then certainly always have
\[\EqKey{en-eq-863-106}G(\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*})\leqq H(\alpha,\beta,\gamma). \tag{106}\]
On the other hand, since the center of gravity of \(\mathfrak{K}\) lies at the origin, inequality \Go{en-eq-766-59}{(59)} always gives us
\[\EqKey{en-eq-863-107}H(\alpha,\beta,\gamma)\leqq 3H(-\alpha,-\beta,-\gamma). \tag{107}\]

We now apply inequality \Go{en-eq-863-106}{(106)} to the integral \Go{en-eq-863-105}{(105)} for all directions \(\alpha\), \(\beta\), \(\gamma\) for which \(\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}\geqq 0\), and use \Go{en-eq-863-107}{(107)} for the other directions. If we note also that, by equations \Go{en-eq-857-100}{(100)}, the integral
\[\frac{1}{2}\int|\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}|F(\alpha,\beta,\gamma)d\omega,\]
taken over the hemispheres of \(\mathfrak{E}\) where \(\alpha\alpha^{*}+\beta\beta^{*}+\gamma\gamma^{*}\geqq 0\) and \(\leqq 0\), respectively, has the same value in both cases and so, by the meaning given to \(S_0\) in 50, must be \(\geqq\frac{1}{2}S_0\) each time, it follows that
\[\EqKey{en-eq-864-108}J(\mathfrak{K})\geqq\frac{1}{3}\left(S_0+\frac{1}{3}S_0\right)G=\frac{4}{9}S_0G. \tag{108}\]
If we put
\[\int F(\alpha,\beta,\gamma)d\omega=O_0, \tag{109}\]
then on the other hand
\[\EqKey{en-eq-864-110}\frac{1}{3}O_0G\geqq J(\mathfrak{K}). \tag{110}\]

For \(F(\alpha,\beta,\gamma)=1\), which in any case satisfies the relations \Go{en-eq-857-100}{(100)}, we get in particular
\[\EqKey{en-eq-865-111}\frac{4\pi}{3}G\geqq\frac{1}{3}\int Hd\omega\geqq\frac{4\pi}{9}G. \tag{111}\]

If we put \(H(\alpha_i,\beta_i,\gamma_i)=q_i\), then by \Go{en-eq-835-91}{(91)} the mixed volume is
\[\EqKey{en-eq-866-112}V(\mathfrak{K},\mathfrak{P},\mathfrak{P})=\frac{1}{3}(F_1q_1+F_2q_2+\cdots+F_nq_n). \tag{112}\]
\NFolio{MK26}{492}Every point \(\alpha\), \(\beta\), \(\gamma\) on \(\mathfrak{E}\) has angular distance \(<2\theta\) from at least one point \(\alpha_i\), \(\beta_i\), \(\gamma_i\), and so has straight-line distance \(<2\sin\theta\) from it. By inequality \Go{en-eq-688-6}{(6)} in \Go{en-15-s1}{§ 1} we then always have:
\[|H(\alpha,\beta,\gamma)-H(\alpha_i,\beta_i,\gamma_i)|<2\sin\theta\cdot G.\]

Using this relation and formulas \Go{en-eq-859-102}{(102)}, we get from \Go{en-eq-863-105}{(105)} and \Go{en-eq-866-112}{(112)}, on the one hand,
\[\EqKey{en-eq-867-113}J(\mathfrak{K})>V(\mathfrak{K},\mathfrak{P},\mathfrak{P})-2\sin\theta\cdot O_0G, \tag{113}\]
and on the other,
\[\EqKey{en-eq-867-114}\frac{1}{\cos\theta}V(\mathfrak{K},\mathfrak{P},\mathfrak{P})>J(\mathfrak{K})-2\sin\theta\cdot O_0G. \tag{114}\]

53. We first use the inequalities just derived to establish certain bounds on the size of the polyhedron \(\mathfrak{P}\) constructed in 51. Let \(P(u,v,w)\) be the supporting plane function of \(\mathfrak{P}\), \(N\) the maximum of the values \(P(\alpha,\beta,\gamma)\), and \(V\) the volume of \(\mathfrak{P}\). From \Go{en-eq-865-111}{(111)} we have
\[\frac{4\pi}{3}N\geqq\frac{1}{3}\int P(\alpha,\beta,\gamma)d\omega\geqq\frac{4\pi}{9}N. \tag{115}\]
The surface area of \(\mathfrak{P}\) is
\[F_1+F_2+\cdots+F_n<O_0 \text{ and } >\cos\theta\cdot O_0. \tag{116}\]
If we now apply the general inequalities \(V_1^{3}\geqq V_0^{2}V_3\), \(V_2^{3}\geqq V_0V_3^{2}\) for two arbitrary convex bodies to the polyhedron \(\mathfrak{P}\) and the ball \(\mathfrak{G}\), this gives us
\[\EqKey{en-eq-868-117}\frac{1}{27}O_0^{3}>\frac{4\pi}{3}V^{2}, \quad \frac{4\pi}{3}N^{3}>V. \tag{117}\]

From \Go{en-eq-867-113}{(113)} we get
\[\EqKey{en-eq-869-118}J(\mathfrak{P})>V-2\sin\theta\cdot O_0N, \tag{118}\]
and from \Go{en-eq-867-114}{(114)} and \Go{en-eq-864-108}{(108)} we get
\[\EqKey{en-eq-869-119}\frac{V}{\cos\theta}>J(\mathfrak{P})-2\sin\theta\cdot O_0N\geqq\left(\frac{4}{9}S_0-2\sin\theta\cdot O_0\right)N. \tag{119}\]
With the aid of the second inequality in \Go{en-eq-868-117}{(117)}, it follows that
\[\EqKey{en-eq-869-120}V^{\frac{2}{3}}>\left(\frac{3}{4\pi}\right)^{\frac{1}{3}}\cos\theta\left(\frac{4}{9}S_0-2\sin\theta\cdot O_0\right). \tag{120}\]

We now take an angle \(\theta_0\) small enough that certainly
\[\sin\theta_0<\frac{2}{9}\frac{S_0}{O_0},\]
and then from \Go{en-eq-869-120}{(120)} we get a positive quantity \(V_0\) independent of \(\theta\) \NFolio{MK26}{493}and afterward from the second inequality in \Go{en-eq-868-117}{(117)} a quantity \(N_0\) independent of \(\theta\), such that
\[\EqKey{en-eq-870-121}V\geqq V_0, \quad N_0\geqq N \tag{121}\]
always holds if \(\theta\leqq\theta_0\), as we will assume from now on.

The polyhedron \(\frac{1}{V^{\frac{1}{3}}}\mathfrak{P}\) has volume \(1\). From \Go{en-eq-869-119}{(119)} we have
\[J\left(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\right)=\frac{1}{V^{\frac{1}{3}}}J(\mathfrak{P})<\left(\frac{4\pi}{3}\right)^{\frac{2}{3}}\frac{1}{\cos\theta_0}N_0^{2}+2\sin\theta_0\cdot\frac{O_0N_0}{V_0^{\frac{1}{3}}}. \tag{122}\]
We set the quantity on the right here \(=\frac{4}{9}S_0M_0\), so that
\[\EqKey{en-eq-871-123}J\left(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\right)<\frac{4}{9}S_0M_0. \tag{123}\]

54. Let \(\mathfrak{L}\) now be an arbitrary convex body of volume \(1\) with the origin as its center of gravity, and \(L(u,v,w)\) the supporting plane function of \(\mathfrak{L}\). We ask when
\[\EqKey{en-eq-872-124}J(\mathfrak{L})\leqq J\left(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\right) \tag{124}\]
can hold. By formula \Go{en-eq-864-108}{(108)} and inequality \Go{en-eq-871-123}{(123)}, this certainly requires that \(\mathfrak{L}\) be contained entirely in the interior of the ball of radius \(M_0\) centered at the origin, so that \(L(\alpha,\beta,\gamma)<M_0\) always holds. By \Go{en-eq-867-113}{(113)} we then have
\[\EqKey{en-eq-872-125}J(\mathfrak{L})>V(\mathfrak{L},\mathfrak{P},\mathfrak{P})-2\sin\theta\cdot O_0M_0. \tag{125}\]

We now use the results of \Go{en-15-s6}{§ 6}. Let \(D\) be the maximum of the quotients
\[\EqKey{en-eq-873-126}\frac{V^{\frac{1}{3}}L(\alpha,\beta,\gamma)}{P(\alpha,\beta,\gamma)}. \tag{126}\]
Then by \Go{en-eq-779-76}{(76)} we have the inequality
\[\frac{V(\mathfrak{L},\mathfrak{P},\mathfrak{P})}{V^{\frac{2}{3}}}-1\geqq\varkappa\frac{(D-1)^{6}}{D^{5}}, \tag{127}\]
where \(\varkappa\) denotes the numerical constant \(\frac{1}{2^{10}\cdot 3^{4}\cdot 7^{\frac{4}{3}}}\). From \Go{en-eq-872-125}{(125)}, \Go{en-eq-872-124}{(124)}, \Go{en-eq-869-119}{(119)}, and \Go{en-eq-870-121}{(121)} we now infer
\[\left(\frac{1}{\cos\theta}-1\right)+2\sin\theta\cdot O_0\left(\frac{M_0}{V_0^{\frac{2}{3}}}+\frac{N_0}{V_0}\right)>\varkappa\frac{(D-1)^{6}}{D^{5}}. \tag{128}\]
This inequality gives us an upper bound for \(D-1\) that tends to zero as \(\theta\) decreases to zero.

\NFolio{MK26}{494}On the other hand, if \(d\) denotes the minimum of the function \Go{en-eq-873-126}{(126)}, then by \Go{en-eq-782-78}{(78)} and the remark following that inequality we have
\[D^{2}-1\geqq\varkappa\frac{(1-d)^{6}}{d}, \tag{129}\]
which in turn gives an upper bound for \(1-d\) that tends to zero along with \(\theta\). We can therefore give a quantity \(\varepsilon\) that tends to zero along with \(\theta\), such that
\[1+\varepsilon\geqq D, \quad d\geqq\frac{1}{1+\varepsilon},\]
and we have reached the following result:

\emph{If}
\[J(\mathfrak{L})\leqq J\left(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\right)\]
\emph{is to hold, then \(\mathfrak{L}\) must be contained entirely in \((1+\varepsilon)\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\) and must itself contain the polyhedron \(\frac{1}{1+\varepsilon}\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\), where \(\varepsilon\) is a certain quantity depending on the angle \(\theta\) and likewise tending to zero as \(\theta\) decreases to zero.}

55. This result shows at once (see 9.) that if we let the angle \(\theta\) decrease to zero, the polyhedron \(\frac{\mathfrak{P}}{V^{\frac{1}{3}}}\) must converge to a definite convex body \(\mathfrak{L}\) with the following property: among all convex bodies of volume \(1\) with the origin as their center of gravity, it is for this body that the integral
\[J(\mathfrak{L})=\frac{1}{3}\int L(\alpha,\beta,\gamma)F(\alpha,\beta,\gamma)d\omega,\]
with \(L\) denoting the supporting plane function of \(\mathfrak{L}\), takes its least value. If we denote this minimum of the integral by \(J\), then \(V^{\frac{2}{3}}\) converges at the same time to \(J\) (see \Go{en-eq-869-118}{(118)} and \Go{en-eq-869-119}{(119)}), and the polyhedron \(\mathfrak{P}\) converges to the body \(\mathfrak{K}=J^{\frac{1}{2}}\mathfrak{L}\).

If now \(\mathfrak{K}'\) is an arbitrary convex body, \(H'\) its supporting plane function, and \(G'\) the maximum of the values \(H'(\alpha,\beta,\gamma)\), then \Go{en-eq-867-113}{(113)}, \Go{en-eq-867-114}{(114)}, and \Go{en-eq-864-110}{(110)} give
\[|J(\mathfrak{K}')-V(\mathfrak{K}',\mathfrak{P},\mathfrak{P})|<\left(\frac{1}{3}(1-\cos\theta)+2\sin\theta\right)O_0G'.\]
Since, as \(\theta\) decreases to zero, the quantity \(V(\mathfrak{K}',\mathfrak{P},\mathfrak{P})\) converges to \NFolio{MK26}{495}\(V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})\), we see that the representation
\[V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})=J(\mathfrak{K}'), \text{ i.e. } =\frac{1}{3}\int H'Fd\omega\]
holds in general. Thus the convex body \(\mathfrak{K}\) we have found is indeed continuously curved with \(F(\alpha,\beta,\gamma)\) as its curvature function, and this completes the proof of the theorem in 43.

56. We can extend this theorem on determining a convex body from a given curvature function \(F\) to cases in which the given function \(F\) is not everywhere continuous. In particular, all convex bodies that ordinarily have \emph{constant} positive curvature, and have infinite curvature only at singular points, can be characterized by the following statement:

Let arbitrary portions \(\mathfrak{N}\) of the sphere \(\mathfrak{E}\) be marked off with a definite nonzero area, in such a way that the center of gravity of these portions \(\mathfrak{N}\) taken by themselves lies at the origin, as does that of the whole sphere \(\mathfrak{E}\). Then there is always one and only one convex body \(\mathfrak{K}\) with its center of gravity at the origin such that, for any convex body \(\mathfrak{K}'\), we have
\[V(\mathfrak{K}',\mathfrak{K},\mathfrak{K})=\frac{1}{3}\int\limits_{(\mathfrak{N})}H'd\omega,\]
where \(H'\) denotes the supporting plane function of \(\mathfrak{K}'\) and the integral is to be taken only over the portions \(\mathfrak{N}\) of the sphere \(\mathfrak{E}\).

\selectlanguage{english}\frenchspacing
\UnitStart{16}{No. 16}{16. Densest lattice packing (1904)}
\Source{\emph{Nachr.\ Ges.\ Wiss.\ Göttingen} (1904), pp.~311--355}
\PaperTitle{\NFolio{MK19}{311}Densest Lattice Packing of Congruent Bodies.}
\Center{By}
\Center{H. Minkowski.}
\Center{Presented at the meeting of June 25, 1904.}
We are concerned here with the following problem: \Sp{An arbitrary basic body \(K\) is given. Infinitely many bodies, all congruent to \(K\) and oriented parallel to it, are to be packed in space in a lattice arrangement so that no two of the bodies penetrate one another and the part of space filled by the bodies is as large as possible compared with the part they leave empty.}

By a \Sp{lattice arrangement} of the bodies we mean that corresponding points in them form a parallelepipedal point system (lattice). We restrict the investigation to convex bodies.

The solution of this problem allows interesting applications in the theory of numbers and is also of importance for the theory of the structure of crystals\Fn{On the latter point, cf. \Sp{Lord Kelvin}, Baltimore lectures on molecular dynamics, London 1904, p. 618 ff.}. Knowledge of the densest packing of \Sp{balls} yields (\Go{en-16-s7}{§ 7}) almost immediately all the facts of the \Sp{Gauss--Dirichlet} theory of parallel lattices (that is, the theorems on the arithmetical reduction of positive ternary quadratic forms). The densest packing of \Sp{octahedra} (\Go{en-16-s9}{§ 9}) gives information about the simultaneous approximation of two quantities by rational numbers with the same denominator. Finally, the general theorems derived here on certain \NFolio{MK19}{312}inequalities (\Go{en-16-s5}{§ 5}), when applied to parallelepipeds and octahedra in one case and to circular cylinders and double cones in the other, form the basis for the most convenient algorithms for finding the fundamental units in cubic number fields of positive and negative discriminant, respectively.

\Head{\SecKey{16-s1}\HeadMark{16-h886}{§ 1. Analytic Formulation of the Problem and Reduction to the Case of Bodies with a Center of Symmetry}§ 1. Analytic Formulation of the Problem and Reduction to the Case of Bodies with a Center of Symmetry.}
1. Let \(K\) be an arbitrary convex body. We introduce rectangular coordinates \(\xi\), \(\eta\), \(\zeta\) with a point \(O\) as origin, which we take to lie in the interior of \(K\). Let \(J\) be the volume of \(K\). If \(\lambda\), \(\mu\), \(\nu\) are any values, we denote the greatest value of the linear expression \(\lambda\xi+\mu\eta+\nu\zeta\) over the points \(\xi\), \(\eta\), \(\zeta\) in the whole region of \(K\) by \(H(\lambda,\mu,\nu)\). This function \(H\) determines the body \(K\) completely; it is called the \Sp{supporting plane function} of \(K\). It satisfies the conditions
\[\begin{gathered} \left.\begin{aligned} &H(0,0,0)=0,\quad H(\lambda,\mu,\nu)>0 \\ &H(t\lambda,t\mu,t\nu)=tH(\lambda,\mu,\nu) \end{aligned}\right\}(\lambda,\mu,\nu\neq 0,0,0;\ t>0), \\ H(\lambda_1+\lambda_2,\mu_1+\mu_2,\nu_1+\nu_2)\leqq H(\lambda_1,\mu_1,\nu_1)+H(\lambda_2,\mu_2,\nu_2), \end{gathered}\]
and every function \(H(\lambda,\mu,\nu)\) satisfying these conditions is the supporting plane function of a convex body with \(O\) in its interior\Fn{Math. Ann. vol. 57, p. 447.}.

2. If \(P\) denotes a point \(\xi\), \(\eta\), \(\zeta\), we call the point \(-\xi\), \(-\eta\), \(-\zeta\) the \Sp{opposite point} of \(P\) and denote it by \(P'\).

The opposite points of all the points of \(K\) form the convex body \(K'\) with the supporting plane function
\[H'(\lambda,\mu,\nu)=H(-\lambda,-\mu,-\nu);\]
this body is the reflection of \(K\) in the point \(O\).

The function \(\frac{1}{2}(H(\lambda,\penalty300 \mu,\penalty300 \nu)+H(-\lambda,\penalty300 -\mu,\penalty300 -\nu))\) is then the supporting plane function of a certain convex body, which we denote by \(\frac{1}{2}(K+K')\) and which has a \Sp{center of symmetry} at \(O\). This body is the region of all points that can occur as the midpoint of a segment joining a point of \(K\) to a point of \(K'\).

If, for example, \(K\) is a \Sp{tetrahedron}, then \(\frac{1}{2}(K+K')\) is an \Sp{octahedron} with faces parallel to the faces of the tetrahedron.

The volume of \(\frac{1}{2}(K+K')\) is always greater than the volume of \(K\) if \(K\) is a body without a center of symmetry (l. c. \Go{en-15-s7}{§ 7}). If \NFolio{MK19}{313}\(K\) itself has a center of symmetry, then \(K'\) and in turn \(\frac{1}{2}(K+K')\) are obtained from \(K\) by mere translation.

3. Let
\[\EqKey{en-eq-893-1}\xi=\alpha_1x+\alpha_2y+\alpha_3z,\quad \eta=\beta_1x+\beta_2y+\beta_3z,\quad \zeta=\gamma_1x+\gamma_2y+\gamma_3z \tag{1}\]
be an arbitrary linear substitution with a nonzero determinant whose absolute value we call \(\Delta\). We consider the \Sp{number lattice} in \(x\), \(y\), \(z\), that is, the \Sp{parallelepipedal} system \((\mathfrak{G})\) of all points \(G\) whose coordinates \(x\), \(y\), \(z\) are all \Sp{integers}. We call the region
\[0\leqq x<1,\quad 0\leqq y<1,\quad 0\leqq z<1\]
the \Sp{fundamental parallelepiped} of the lattice \((\mathfrak{G})\); its volume is \(\Delta\). Translating this region from \(O\) to each point of the lattice gives a covering of space exactly once, without gaps.

We further imagine applying to the body \(K\) these \Sp{translations of the lattice}, the displacements from the origin \(O\) to the individual lattice points \(G\), and \Sp{we assume that all the bodies so obtained} \(K_G\) (including the body \(K=K_O\)) \Sp{are separate}, that is, \Sp{they meet one another at most on their boundaries}.

\Sp{For this it is enough that \(K\) in particular not penetrate any of the other bodies \(K_G\).} If \(G\) is now any lattice point other than \(O\), there must be some plane separating \(K\) from \(K_G\) in such a way that any points they have in common lie in that plane, while otherwise \(K\) lies entirely on one side and \(K_G\) entirely on the other side of the plane. If \(\lambda\), \(\mu\), \(\nu\) are the direction cosines of the perpendicular dropped from \(O\) to the plane, then the plane is at a distance \(\geqq H(\lambda,\mu,\nu)\) from \(O\) and at a distance \(\geqq H(-\lambda,-\mu,-\nu)\) from \(G\). The plane through \(G\) parallel to it therefore has a distance from \(O\)
\[\geqq H(\lambda,\mu,\nu)+H(-\lambda,-\mu,-\nu).\]
The lattice point \(G\) thus lies outside or on the boundary of the body \(\mathfrak{K}=K+K'\), which is formed by a dilatation of the body \(\frac{1}{2}(K+K')\) about its center \(O\) in the ratio \(2:1\). From this we draw in particular the following conclusion:

\Sp{A convex body \(K\) gives, under the translations of a lattice \((\mathfrak{G})\), only separate \NFolio{MK19}{314}bodies if and only if the same holds for the corresponding convex body \(\frac{1}{2}(K+K')\) with a center of symmetry.}

4. We denote the boundary of \(\mathfrak{K}=K+K'\) by \(\mathfrak{F}\). We define a function \(\varphi(\xi,\eta,\zeta)\) for arbitrary real arguments by stipulating the equation \(\varphi(\xi,\eta,\zeta)=1\) for points \(\xi\), \(\eta\), \(\zeta\) on the surface \(\mathfrak{F}\), and in general
\[\varphi(t\xi,t\eta,t\zeta)=t\varphi(\xi,\eta,\zeta)\]
for positive \(t\), together with \(\varphi(0,0,0)=0\).

That \(\mathfrak{K}\) is a convex body is expressed by the general functional inequality
\[\EqKey{en-eq-898-2}\varphi(\xi_1+\xi_2,\eta_1+\eta_2,\zeta_1+\zeta_2)\leqq\varphi(\xi_1,\eta_1,\zeta_1)+\varphi(\xi_2,\eta_2,\zeta_2), \tag{2}\]
and that \(\mathfrak{K}\) has a center of symmetry at \(O\) by the functional equation
\[\varphi(-\xi,-\eta,-\zeta)=\varphi(\xi,\eta,\zeta).\]

In view of substitution \Go{en-eq-893-1}{(1)} we also set
\[\varphi(\xi,\eta,\zeta)=f(x,y,z).\]
\Sp{For all the bodies \(K_G\) to lie separately,} then, \Sp{for every integral system \(x\), \(y\), \(z\) other than \(0\), \(0\), \(0\), the inequality}
\[\EqKey{en-eq-899-3}f(x,y,z)\geqq 1\quad (x,y,z\neq 0,0,0) \tag{3}\]
\Sp{must hold.}

5. In infinite space each lattice point \(G\) is now assigned, on the one hand, exactly one volume \(=\Delta\), and on the other a body congruent to \(K\) with volume \(J\). So we must in any case have
\[\EqKey{en-eq-900-4}J\leqq\Delta, \tag{4}\]
and we can say that the ratio of the space filled by the bodies \(K_G\) to the whole of infinite space is \(J:\Delta\).

We note in particular that the bodies \(K_G\) fill space without gaps if \(J=\Delta\). Now the volume \(J^{*}\) of \(\frac{1}{2}(K+K')\) is likewise \(\leqq\Delta\), but it is \(>J\) if \(K\) has no center of symmetry. We conclude that a covering of space without gaps by the bodies \(K_G\) necessarily requires \(K\) to have a center of symmetry.

\Sp{The task we now set ourselves is to choose the coefficients \(\alpha_1\), \(\ldots\) \(\gamma_3\) of substitution \Go{en-eq-893-1}{(1)}} \NFolio{MK19}{315}\Sp{so that all the inequalities \Go{en-eq-899-3}{(3)} are satisfied and the absolute value of the determinant, \(\Delta\), is as small as possible.}

\Head{\SecKey{16-s2}\HeadMark{16-h903}{§ 2. Lemma on Integral Substitutions}§ 2. Lemma on Integral Substitutions.}
6. Let \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) be any three points other than \(O\) of the lattice in \(x\), \(y\), \(z\), lying in three \Sp{independent} directions from \(O\), that is, directions not lying in one plane. The question then is how to build up the whole lattice \((\mathfrak{G})\) from the four points \(O\), \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\).

Each point \(P(x,y,z)\) in space has definite values \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) associated with it, such that the vector \(OP\) is related to the vectors \(O\mathfrak{A}\), \(O\mathfrak{B}\), \(O\mathfrak{C}\) by the relation
\[OP=\mathfrak{x}\cdot O\mathfrak{A}+\mathfrak{y}\cdot O\mathfrak{B}+\mathfrak{z}\cdot O\mathfrak{C}.\]
Thus \(x\), \(y\), \(z\) are certain linear forms in \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) with \Sp{integer} coefficients. We call the region
\[0\leqq\mathfrak{x}<1,\quad 0\leqq\mathfrak{y}<1,\quad 0\leqq\mathfrak{z}<1\]
simply the parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\), and we call \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) the coordinates \Sp{belonging to this parallelepiped}.

The lattice \((\mathfrak{G})\) has this \Sp{fundamental property}: If \(G_0\), \(G_1\), \(G_2\) are any three points of the lattice, then the point \(G_3\) for which the vector equality \(G_2G_3=G_0G_1\) holds always belongs to the lattice as well. Because of this \Sp{parallelogram} character of the lattice, we can specify three particular lattice points \(A\), \(B\), \(C\) completely and uniquely by the following requirements (Fig. 1):

1) \(A\) is to be distinct from \(O\) and to lie on the segment \(O\mathfrak{A}\) as close as possible to \(O\);

2) \(B\) is to lie in the plane \(O\mathfrak{A}\mathfrak{B}\) off the line \(O\mathfrak{A}\), on the same side of it as \(\mathfrak{B}\), first as close as possible to this line and then so placed that the vector from \(O\) to some point of the ray \(O\mathfrak{B}\) is of the form
\[OB+X\cdot OA,\]
with \(0\leqq X<1\);

\Figs{\OneFig{MK19_315.1}{1}}
3) \(C\) is to lie outside the plane \(O\mathfrak{A}\mathfrak{B}\) on the same side \NFolio{MK19}{316}as \(\mathfrak{C}\), first as close as possible to this plane and then so placed that the vector from \(O\) to some point of the ray \(O\mathfrak{C}\) is of the form
\[OC+X\cdot OA+Y\cdot OB,\]
with \(0\leqq X<1\), \(0\leqq Y<1\).

7. Once \(A\), \(B\), \(C\) have been found, we have a definite relation between vectors for each point \(P\) in space:
\[OP=X\cdot OA+Y\cdot OB+Z\cdot OC.\]
For integral \(X\), \(Y\), \(Z\), the point \(P\) is always a lattice point of \((\mathfrak{G})\), and consequently \(x\), \(y\), \(z\) are linear forms with \Sp{integer} coefficients in \(X\), \(Y\), \(Z\). But by the way \(A\), \(B\), \(C\) were determined, there can be no lattice point \(x\), \(y\), \(z\) other than the origin for which \(0\leqq Z<1\), \(0\leqq Y<1\), \(0\leqq X<1\). Consequently there is no lattice point \(x\), \(y\), \(z\) at all except those for which \(X\), \(Y\), \(Z\) also have integral values, that is, \(X\), \(Y\), \(Z\) too are linear forms with \Sp{integer} coefficients in \(x\), \(y\), \(z\). Hence not only the determinant of the forms \(x\), \(y\), \(z\) in \(X\), \(Y\), \(Z\) but also its reciprocal is an integer, so this determinant is \(\pm 1\), and the lattice \((\mathfrak{G})\) is therefore identical in every respect to the number lattice in \(X\), \(Y\), \(Z\). This brings us to the following theorem:

\Sp{If \(x\), \(y\), \(z\) are arbitrary linear forms with integer coefficients in \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) with a nonzero determinant, then we can always (and in only one way) introduce three linear forms \(X\), \(Y\), \(Z\) in \(x\), \(y\), \(z\) with integer coefficients and determinant \(\pm 1\) so that we have the relations}
\[X=a_1\mathfrak{x}+a_2\mathfrak{y}+a_3\mathfrak{z},\quad Y=b_2\mathfrak{y}+b_3\mathfrak{z},\quad Z=c_3\mathfrak{z},\]
\Sp{where the integer coefficients satisfy the conditions}
\[a_1>0,\quad b_2>0,\quad c_3>0;\quad 0\leqq\frac{a_2}{b_2},\quad \frac{a_3}{c_3},\quad \frac{b_3}{c_3}<1.\]

We call the introduction of the variables \(X\), \(Y\), \(Z\) in place of \(x\), \(y\), \(z\) the \Sp{reduction} of the number lattice \((\mathfrak{G})\) with respect to the parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\), and we also call \(O(ABC)\) the \Sp{reduced fundamental parallelepiped}.

\NFolio{MK19}{317}\Head{\SecKey{16-s3}\HeadMark{16-h914}{§ 3. Closing Up a Lattice Packing in Three Directions}§ 3. Closing Up a Lattice Packing in Three Directions.}
8. We think of the 9 coefficients \(\alpha_1\), \(\ldots\) \(\gamma_3\) in \Go{en-eq-893-1}{(1)} that orient a lattice \((\mathfrak{G})\) with respect to the body \(K\) as continuously variable, with all the inequalities \Go{en-eq-899-3}{(3)} to remain in force, so that no lattice point other than \(O\) falls in the \Sp{interior} of the region \(\mathfrak{K}=K+K'\). By \Go{en-eq-900-4}{(4)} we must always continue to have \(\Delta\geqq J\). We first want to show:

\Sp{A minimum of \(\Delta\) can in any case occur only when three lattice points, in three independent directions from \(O\), come to lie on the boundary of \(\mathfrak{K}\).}

Indeed, suppose that on the boundary \(\mathfrak{F}\) of \(\mathfrak{K}\) there are either a) no lattice points at all, or b) just one pair of lattice points at the ends of a diameter through \(O\), or c) several pairs of lattice points, but only in a single plane through \(O\). We then choose three lattice points \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) that do not lie in a plane with \(O\): arbitrarily in case a), in case b) so that \(\mathfrak{A}\) lies on \(\mathfrak{F}\), or in case c) so that \(\mathfrak{A}\) and \(\mathfrak{B}\) lie on \(\mathfrak{F}\). We now carry out the reduction of the lattice \((\mathfrak{G})\) with respect to the parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\) by the method set out in \Go{en-16-s2}{§ 2}, and let \(O(ABC)\) be the new reduced fundamental parallelepiped.

We vary the substitution \Go{en-eq-893-1}{(1)} by holding \(A\) and \(B\) fixed while moving \(C\) in a straight line toward the point \(O\). As we do so, the value of \(\Delta\), the volume of the fundamental parallelepiped, decreases, while the lattice points already on \(\mathfrak{F}\) are left completely undisturbed. Because of the condition \(\Delta\geqq J\), the variation must eventually reach a stage at which another lattice point outside the plane \(OAB\) comes to lie on \(\mathfrak{F}\).

Since this procedure can be carried out in all three cases a), b), c), we can indeed vary the lattice \((\mathfrak{G})\), preserving the relations \Go{en-eq-899-3}{(3)} and continuously decreasing \(\Delta\), until on \(\mathfrak{F}\) we find three lattice points \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) in three independent directions from \(O\).

9. Along with \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), their opposite points \(\mathfrak{A}'\), \(\mathfrak{B}'\), \(\mathfrak{C}'\) also lie on \(\mathfrak{F}\). With these six points the convex body \(\mathfrak{K}\) contains the entire region of the octahedron \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) having these six points as its vertices. We will call this octahedron \NFolio{MK19}{318}simply \Sp{the octahedron determined by \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\)} and denote it by Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\).

If this octahedron contains any lattice point \(G\) other than \(O\) and the vertices, then this point also belongs to \(\mathfrak{K}\) and must therefore also lie on the surface \(\mathfrak{F}\). Suppose, for instance, that \(G\) lies outside the plane \(O\mathfrak{A}\mathfrak{B}\). Then Okt \((\mathfrak{A}\mathfrak{B}G)\) has smaller volume than Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\). From this we draw the following conclusion:

\Sp{If from among all the lattice points that may be present on the boundary of \(\mathfrak{K}\) three points \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) not lying in a plane with \(O\) are chosen so that Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) has the least possible volume, then this octahedron certainly contains no lattice point apart from the vertices and the center.}

\Head{\SecKey{16-s4}\HeadMark{16-h923}{§ 4. Lattice Octahedra}§ 4. Lattice Octahedra.}
10. An octahedron \(\mathfrak{A}\mathfrak{B}\mathfrak{C}\mathfrak{A}'\mathfrak{B}'\mathfrak{C}'\) with center \(O\), whose six vertices are lattice points (which do not lie in a single plane) and which contains no lattice point other than \(O\) and the vertices, is to be called a \Sp{lattice octahedron}. Our question now is: how can we reconstruct the whole given lattice \((\mathfrak{G})\) from such an octahedron?

For every point \(P(x,y,z)\) there are definite quantities \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) for which
\[OP=\mathfrak{x}\cdot O\mathfrak{A}+\mathfrak{y}\cdot O\mathfrak{B}+\mathfrak{z}\cdot O\mathfrak{C}\]
holds. The region of Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) is then defined by
\[\EqKey{en-eq-925-5}|\mathfrak{x}|+|\mathfrak{y}|+|\mathfrak{z}|\leqq 1. \tag{5}\]

Following \Go{en-16-s2}{§ 2}, we reduce the number lattice with respect to the parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\). Let \(O(ABC)\) be the reduced fundamental parallelepiped and let \(X\), \(Y\), \(Z\) be the corresponding new lattice coordinates. They satisfy the relations
\[\EqKey{en-eq-926-6}X=a_1\mathfrak{x}+a_2\mathfrak{y}+a_3\mathfrak{z},\quad Y=b_2\mathfrak{y}+b_3\mathfrak{z},\quad Z=c_3\mathfrak{z} \tag{6}\]
with the conditions
\[a_1>0;\quad b_2>0,\quad 0\leqq\frac{a_2}{b_2}<1;\quad c_3>0,\quad 0\leqq\frac{a_3}{c_3},\quad \frac{b_3}{c_3}<1,\]
while the given lattice \((\mathfrak{G})\) coincides exactly with \NFolio{MK19}{319}all the integral systems \(X\), \(Y\), \(Z\). For \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\) we have, respectively,
\[X,Y,Z=a_1,0,0;\quad a_2,b_2,0;\quad a_3,b_3,c_3.\]

Since there is no lattice point in the interior of the segment \(O\mathfrak{A}\) in the lattice octahedron, we find first that \(A=\mathfrak{A}\) and \(a_1=1\).

Next, for \(\mathfrak{z}=0\), that is, in the plane \(O\mathfrak{A}\mathfrak{B}\), inequality \Go{en-eq-925-5}{(5)} reads
\[\left|X-\frac{a_2}{b_2}Y\right|+\left|\frac{Y}{b_2}\right|\leqq 1.\]
Now if \(b_2>1\), and hence \(\geqq 2\), we could take \(Y=1\) and, since \(0\leqq a_2<b_2\), choose \(X=0\) or \(=1\) so that \(\left|X-\frac{a_2}{b_2}\right|\leqq\frac{1}{2}\). The inequality above would then hold, and we would have found in the plane \(O\mathfrak{A}\mathfrak{B}\) a lattice point belonging to the octahedron and different from \(O\), \(\mathfrak{A}\), \(\mathfrak{A}'\), \(\mathfrak{B}\), \(\mathfrak{B}'\), contrary to the nature of a lattice octahedron. Thus we must have \(b_2=1\) and \(a_2=0\), and so we find \(B=\mathfrak{B}\).

Inequality \Go{en-eq-925-5}{(5)} now reads
\[\EqKey{en-eq-929-7}\left|X-\frac{a_3}{c_3}Z\right|+\left|Y-\frac{b_3}{c_3}Z\right|+\left|\frac{Z}{c_3}\right|\leqq 1. \tag{7}\]

We distinguish several cases. If \(c_3>1\) and is \Sp{odd}, say \(=2d+1\), we set \(Z=1\) and can choose \(X=0\) or \(1\) and \(Y=0\) or \(1\) so that \(\left|X-\frac{a_3}{c_3}\right|<\frac{1}{2}\) and \(\left|Y-\frac{b_3}{c_3}\right|<\frac{1}{2}\). The sum on the left of inequality \Go{en-eq-929-7}{(7)} is then
\[\leqq\frac{d}{2d+1}+\frac{d}{2d+1}+\frac{1}{2d+1}=1;\]
we would thus have found a lattice point in Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) other than \(O\) and the vertices, which our hypothesis rules out.

If \(c_3>1\) and is \Sp{even}, say \(=2d\), we can similarly choose \(Z=1\) and \(X=0\) or \(1\), \(Y=0\) or \(1\), so that \(\left|X-\frac{a_3}{c_3}\right|\leqq\frac{1}{2}\) and \(\left|Y-\frac{b_3}{c_3}\right|\leqq\frac{1}{2}\). Unless equality holds in both these inequalities at once, the sum on the left of \Go{en-eq-929-7}{(7)} will then be
\[\leqq\frac{(d-1)+d+1}{2d}=1,\]
\NFolio{MK19}{320}and again Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) would not be a lattice octahedron. In the exceptional case just mentioned, however, we would have \(a_3=d\), \(b_3=d\), \(c_3=2d\), and if \(d>1\), the lattice point \(X,\penalty300 Y,\penalty300 Z=1,\penalty300 1,\penalty300 2\) would lie in the interior of the segment \(O\mathfrak{C}\), and thus in the interior of Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\).

We see, then, that for \(a_3\), \(b_3\), \(c_3\) the only possible systems of values are \(0\), \(0\), \(1\) or \(1\), \(1\), \(2\).

In the first case equations \Go{en-eq-926-6}{(6)} become
\[X=\mathfrak{x},\quad Y=\mathfrak{y},\quad Z=\mathfrak{z},\]
and the original number lattice \((\mathfrak{G})\) in \(x\), \(y\), \(z\) coincides exactly with the number lattice in \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\). In this case we call Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) a \Sp{lattice octahedron of the first kind}.

In the second case we have
\[X=\mathfrak{x}+\mathfrak{z},\quad Y=\mathfrak{y}+\mathfrak{z},\quad Z=2\mathfrak{z}.\]
We get integer values for \(X\), \(Y\), \(Z\) first when \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) are integers, and also when \(\mathfrak{x}-\frac{1}{2}\), \(\mathfrak{y}-\frac{1}{2}\), \(\mathfrak{z}-\frac{1}{2}\) are integers. In particular, the point \(C^{*}\) given by
\[\mathfrak{x}=\frac{1}{2},\quad \mathfrak{y}=\frac{1}{2},\quad \mathfrak{z}=\frac{1}{2},\]
that is, the center of the parallelepiped \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\), is a point of the lattice in \(x\), \(y\), \(z\). Here the whole original lattice \((\mathfrak{G})\) consists of the lattice in \(\mathfrak{x}\), \(\mathfrak{y}\), \(\mathfrak{z}\) and the points we get from that lattice by translation from \(O\) to \(C^{*}\). In this case we call Okt \((\mathfrak{A}\mathfrak{B}\mathfrak{C})\) a \Sp{lattice octahedron of the second kind}. The volume of the parallelepiped \(O(ABC)\) is here half the volume of \(O(\mathfrak{A}\mathfrak{B}\mathfrak{C})\).

11. We can now state the following theorem characterizing lattice octahedra:

\Sp{Let \(x_1\), \(y_1\), \(z_1\); \(x_2\), \(y_2\), \(z_2\); \(x_3\), \(y_3\), \(z_3\) be the coordinates of three lattice points \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\). The octahedron with vertices \(\mathfrak{A}\), \(\mathfrak{B}\), \(\mathfrak{C}\), \(\mathfrak{A}'\), \(\mathfrak{B}'\), \(\mathfrak{C}'\) is a lattice octahedron of the first kind if the determinant formed from those coordinates is \(\pm 1\), and a lattice octahedron of the second kind if that determinant is \(\pm 2\) and, in addition,}
\[\frac{1}{2}(x_1+x_2+x_3),\quad \frac{1}{2}(y_1+y_2+y_3),\quad \frac{1}{2}(z_1+z_2+z_3)\]
\Sp{are integers.}

12. We add one more remark. If we take \(0\leqq a_3\leqq b_3\leqq c_3\) and \(c_3\geqq 2\), the left side of \Go{en-eq-929-7}{(7)} is even \(<1\) for at least one of the systems \(X,\penalty300 Y,\penalty300 Z=0,\penalty300 0,\penalty300 1\); \NFolio{MK19}{321}\(0,1,1\); \(1,1,1\), unless \(c_3=2d+1\) and \(a_3,b_3=d,d\); \(d,d+1\); \(d+1,d+1\), or \(c_3=2d\) and \(a_3,b_3=d-1,d\); \(d,d+1\) or \(=d,d\). In these exceptional cases the left side of \Go{en-eq-929-7}{(7)} takes, for the system \(X,\penalty300 Y,\penalty300 Z=1,\penalty300 1,\penalty300 2\), the value \(\frac{4}{2d+1}\) (\(<1\) for \(c_3>3\)), \(\frac{4}{2d}\) (\(<1\) for \(c_3>4\)), or \(\frac{2}{2d}\) (\(<1\) for \(c_3>2\)), respectively. Thus among the four systems \(X\), \(Y\), \(Z\) just mentioned we always find at least one for which the left side of \Go{en-eq-929-7}{(7)} is \(<1\), except when
\[a_3,b_3,c_3=0,1,2;\ 1,1,2;\ 1,2,2;\ 1,1,3;\ 1,2,3;\ 2,2,3;\ 1,2,4;\ 2,3,4.\]

\Head{\SecKey{16-s5}\HeadMark{16-h938}{§ 5. Reduction of the Infinitely Many Inequalities of the Problem to a Finite Number}§ 5. Reduction of the Infinitely Many Inequalities of the Problem to a Finite Number.}
13. We again assume that no lattice point other than \(O\) lies in the interior of \(\mathfrak{K}\), but that on the boundary \(\mathfrak{F}\) of \(\mathfrak{K}\) there are three lattice points \(A\), \(B\), \(C\)---we are changing the notation a little here---that determine a lattice octahedron of the first or second kind. We introduce coordinates \(X\), \(Y\), \(Z\) relative to the parallelepiped \(O(ABC)\) and write the function defined in 4 for \(\mathfrak{K}\) as
\[\varphi(\xi,\eta,\zeta)=F(X,Y,Z).\]
The functional conditions given there then become
\[F(tX,tY,tZ)=tF(X,Y,Z),\quad t>0,\]
\[\EqKey{en-eq-939-8}F(X_1,Y_1,Z_1)+F(X_2,Y_2,Z_2)\geqq F(X_1+X_2,Y_1+Y_2,Z_1+Z_2), \tag{8}\]
\[F(-X,-Y,-Z)=F(X,Y,Z). \tag{9}\]
Since the points \(A\), \(B\), \(C\) lie on \(\mathfrak{F}\), we have
\[\EqKey{en-eq-939-10}F(1,0,0)=1,\quad F(0,1,0)=1,\quad F(0,0,1)=1. \tag{10}\]

Further, by our hypothesis, the inequality
\[\EqKey{en-eq-940-I}F(X,Y,Z)\geqq 1\quad (X,Y,Z\neq 0,0,0) \tag{I}\]
is to hold for every integral system \(X\), \(Y\), \(Z\) other than \(0\), \(0\), \(0\); and if Okt \((ABC)\) is a lattice octahedron of the second kind, the inequality
\[\EqKey{en-eq-940-II}F\left(X+\tfrac{1}{2},Y+\tfrac{1}{2},Z+\tfrac{1}{2}\right)\geqq 1 \tag{II}\]
\NFolio{MK19}{322}is also to hold for every integral system \(X\), \(Y\), \(Z\) (including the system \(0\), \(0\), \(0\) here).

14. We now want to show that, because the three equations \Go{en-eq-939-10}{(10)} hold, certain of these inequalities, \Sp{finite in number}, imply all the rest.

Indeed, let us first single out from \Go{en-eq-940-I}{(I)} the inequalities in which the numbers \(X\), \(Y\), \(Z\) take only the values \(0\) or \(\pm 1\). These are
\[\EqKey{en-eq-942-11}F(\pm 1,\pm 1,0)\geqq 1,\quad F(\pm 1,0,\pm 1)\geqq 1,\quad F(0,\pm 1,\pm 1)\geqq 1, \tag{11}\]
\[\EqKey{en-eq-942-12}F(\pm 1,\pm 1,\pm 1)\geqq 1, \tag{12}\]
for all possible choices of the individual signs \(\pm 1\).

Now suppose that all of \Go{en-eq-939-10}{(10)}, \Go{en-eq-942-11}{(11)}, \Go{en-eq-942-12}{(12)} hold, but that some inequality \Go{en-eq-940-I}{(I)} fails. Let \(G\) \((X,\penalty300 Y,\penalty300 Z=a,\penalty300 b,\penalty300 c)\) be a lattice point for which
\[F(a,b,c)<1.\]
We may take \(0\leqq a\leqq b\leqq c\) \((c\geqq 2)\), since we can interchange the roles of \(\pm X\), \(\pm Y\), \(\pm Z\). Then all the points of Okt \((ABG)\) that lie outside the plane \(OAB\) are in the interior of \(\mathfrak{K}\). This octahedron is defined by
\[\left|X-\frac{a}{c}Z\right|+\left|Y-\frac{b}{c}Z\right|+\left|\frac{Z}{c}\right|\leqq 1.\]
We now reason as in 10: unless \(a\), \(b\), \(c\) are of the form \(d\), \(d\), \(2d\), there is always at least one of the lattice points with \(Z=1\), \(X=0\) or \(1\), \(Y=0\) or \(1\) in this octahedron. Yet by one of the inequalities \Go{en-eq-939-10}{(10)}, \Go{en-eq-942-11}{(11)}, \Go{en-eq-942-12}{(12)}, the lattice point in question could not lie in the interior of \(\mathfrak{K}\). Thus we see that, to ensure the totality of the inequalities \Go{en-eq-940-I}{(I)}, we need only add to \Go{en-eq-942-11}{(11)} and \Go{en-eq-942-12}{(12)} the following:
\[\EqKey{en-eq-943-13}F(\pm 1,\pm 1,\pm 2)\geqq 1,\quad F(\pm 1,\pm 2,\pm 1)\geqq 1,\quad F(\pm 2,\pm 1,\pm 1)\geqq 1. \tag{13}\]
We have thus proved the theorem:

\Sp{If} Okt \((ABC)\) \Sp{is a lattice octahedron of the first kind, conditions \Go{en-eq-939-10}{(10)}, \Go{en-eq-942-11}{(11)}, \Go{en-eq-942-12}{(12)}, \Go{en-eq-943-13}{(13)} imply the totality of the infinitely many inequalities \Go{en-eq-940-I}{(I)}.}

If Okt \((ABC)\) is a \Sp{lattice octahedron of the second kind}, then by giving \(X\), \(Y\), \(Z\) \NFolio{MK19}{323}the values \(0\) and \(-1\), we find among the inequalities \Go{en-eq-940-II}{(II)} in particular the inequalities
\[\EqKey{en-eq-945-14}F\left(\pm\tfrac{1}{2},\pm\tfrac{1}{2},\pm\tfrac{1}{2}\right)\geqq 1. \tag{14}\]
We will now show:

\Sp{If} Okt \((ABC)\) \Sp{is a lattice octahedron of the second kind, equations \Go{en-eq-939-10}{(10)} and inequalities \Go{en-eq-945-14}{(14)} already suffice to imply the totality of the infinitely many inequalities \Go{en-eq-940-I}{(I)} and \Go{en-eq-940-II}{(II)}.}

First, all the inequalities \Go{en-eq-940-I}{(I)} follow from \Go{en-eq-945-14}{(14)}, since in particular \Go{en-eq-942-11}{(11)}, \Go{en-eq-942-12}{(12)}, \Go{en-eq-943-13}{(13)} follow. For from \Go{en-eq-945-14}{(14)}, taking \Go{en-eq-939-8}{(8)} into account, we conclude that
\[\begin{aligned} &F(1,1,1)\geqq 2, \\ &F(1,1,0)+F(0,0,1)\geqq F(1,1,1)\geqq 2,\quad F(1,1,0)\geqq 1, \\ &F(1,1,2)+F(0,0,-1)\geqq F(1,1,1),\quad F(1,1,2)\geqq 1, \end{aligned}\]
and similarly when the signs of the individual variables are changed and their order is permuted.

As for inequalities \Go{en-eq-940-II}{(II)}, let us suppose that \Go{en-eq-945-14}{(14)} holds but that there is still a lattice point \(G\left(X,Y,Z=a+\frac{1}{2},b+\frac{1}{2},c+\frac{1}{2}\right)\), where \(a\), \(b\), \(c\) are integers, for which
\[F\left(\frac{2a+1}{2},\frac{2b+1}{2},\frac{2c+1}{2}\right)<1.\]
Without any essential restriction we may take
\[0\leqq\frac{2a+1}{2}\leqq\frac{2b+1}{2}\leqq\frac{2c+1}{2}\]
and \(2c+1\geqq 3\). Now Okt \((ABG)\), that is, the region
\[\left|X-\frac{2a+1}{2c+1}Z\right|+\left|Y-\frac{2b+1}{2c+1}Z\right|+\left|\frac{2Z}{2c+1}\right|\leqq 1,\]
contains the point \(X=\frac{1}{2}\), \(Y=\frac{1}{2}\), \(Z=\frac{1}{2}\). For at this point the sum on the left is
\[\frac{(c-a)+(c-b)+1}{2c+1}\leqq 1,\]
so we would also have to have \(F\left(\frac{1}{2},\frac{1}{2},\frac{1}{2}\right)<1\), contradicting one of the inequalities \Go{en-eq-945-14}{(14)}. Thus, together with the three equations \Go{en-eq-939-10}{(10)}, inequalities \Go{en-eq-945-14}{(14)} do indeed imply all the inequalities \Go{en-eq-940-I}{(I)} and \Go{en-eq-940-II}{(II)}.

\NFolio{MK19}{324}15. By the remark in 12, if an integral system \(G(a,b,c)\) satisfies \(0\leqq a\leqq b\leqq c\) and \(c\geqq 2\), and \(a\), \(b\), \(c\) do not coincide with one of the systems
\[0,1,2;\ 1,1,2;\ 1,2,2;\ 1,1,3;\ 1,2,3;\ 2,2,3;\ 1,2,4;\ 2,3,4,\]
we find at least one of the lattice points \(0,0,1\); \(0,1,1\); \(1,1,1\); \(1,1,2\) even in the \Sp{interior} of Okt \((ABG)\). Hence \(G\) cannot lie on the boundary of \(\mathfrak{K}\) either, and we must instead have
\[F(a,b,c)>1.\]

\Head{\SecKey{16-s6}\HeadMark{16-h950}{§ 6. The Neighboring Bodies in a Densest Packing}§ 6. The Neighboring Bodies in a Densest Packing.}
16. From what we have just shown, it is clear that when the coefficients \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\gamma_3\) in \Go{en-eq-893-1}{(1)}, that is, the lattice \((\mathfrak{G})\), are varied continuously, not a single one of the inequalities \Go{en-eq-940-I}{(I)}, or of \Go{en-eq-940-I}{(I)} and \Go{en-eq-940-II}{(II)}, is violated so long as the three equations \Go{en-eq-939-10}{(10)} and the finite set of inequalities \Go{en-eq-942-11}{(11)}, \Go{en-eq-942-12}{(12)}, \Go{en-eq-943-13}{(13)} or \Go{en-eq-945-14}{(14)}, respectively, remain in force. \Sp{While always observing these conditions}, \Go{en-eq-939-10}{(10)}--\Go{en-eq-943-13}{(13)} or \Go{en-eq-939-10}{(10)}, \Go{en-eq-945-14}{(14)}, respectively, \Sp{we now seek to vary \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\gamma_3\) continuously so that \(\Delta\) decreases or at least does not increase, and so that equality holds in as many independent inequalities of the set in question as possible.}

17. In the first case, let us assume that Okt \((ABC)\) is a \Sp{lattice octahedron of the first kind}. We may also assume \Sp{that at no stage of the variations we are about to make will three lattice points appear on \(\mathfrak{F}\) that determine a lattice octahedron of the second kind.}

To begin with, suppose equality holds in none of the inequalities \Go{en-eq-942-11}{(11)}, \Go{en-eq-942-12}{(12)}, \Go{en-eq-943-13}{(13)}. We project the whole region of the body \(\mathfrak{K}\) in the direction \(OC\) onto any plane through \(O\) that does not contain that direction. This gives a certain convex figure \(\mathfrak{P}\) in the plane, with center \(O\); let \(\mathfrak{A}\) and \(\mathfrak{B}\) be the projections of \(A\) and \(B\) in that figure (Fig. 2). In general we can now hold \(B\) and \(C\) fixed and move \(A\) continuously along the boundary of \(\mathfrak{K}\) so that \(\mathfrak{A}\) moves in a straight line toward \(O\) and \NFolio{MK19}{325}\(\Delta\) decreases as it does so. Such a variation is impossible at first only if \(A\) lies \Sp{inside} a segment that runs along the surface \(\mathfrak{F}\) and is parallel to \(OC\), and that naturally projects to a boundary point of \(\mathfrak{P}\). In that case we would first move \(A\) toward an endpoint of the segment, with no change in \(\Delta\), and then, if no new lattice point has appeared on \(\mathfrak{F}\) in the meantime, decrease \(\Delta\) in the way described. Now since \(\Delta\) cannot fall below the bound given from the outset, \(J\), the volume of \(K\), the process just described must eventually lead to a state in which the sign \(=\) appears in one of the inequalities \Go{en-eq-942-11}{(11)}, \Go{en-eq-942-12}{(12)}, \Go{en-eq-943-13}{(13)}.

\Figs{\OneFig{MK19_325.2}{2}}
If, for example, we were to get \(F(1,1,2)=1\), then by the theorem in 11 the points \(-1,0,0\); \(0,-1,0\); \(1,1,2\) would be three lattice points on \(\mathfrak{F}\) determining a lattice octahedron of the second kind, which we have ruled out. Thus none of the inequalities \Go{en-eq-943-13}{(13)} comes into consideration at present. \Sp{Let us now make the further assumption, for the time being, that throughout the variations the inequalities}
\[F(\pm 1,\pm 1,\pm 1)>1\]
\Sp{remain in force.} Then for now only the inequalities \Go{en-eq-942-11}{(11)} come into consideration for equality. Since we can interchange the designations \(Y\) and \(Z\), and also \(X\) and \(-X\), we may assume that the lattice point \(S(-1,0,1)\) appears on the surface \(\mathfrak{F}\), so that
\[F(-1,0,1)=1.\]
By
\[F(1,0,1)+F(-1,0,1)\geqq F(0,0,2)=2,\]
this equation ensures the inequality \(F(1,0,1)\geqq 1\); that is, as long as \(C\) and \(S\) stay on \(\mathfrak{F}\), the point \(1,0,1\) certainly cannot fall in the interior of \(\mathfrak{K}\).

Suppose the remaining inequalities \Go{en-eq-942-11}{(11)} still have the sign \(>\). We can now work with the point \(B\) as we did earlier with \(A\), again using the parallel projection \NFolio{MK19}{326}of \(\mathfrak{K}\) in the direction \(OC\), and without increasing \(\Delta\) we can bring about the sign \(=\) in a further inequality \Go{en-eq-942-11}{(11)}. Since we can still interchange \(X\) and \(Z\) and also replace \(Y\) by \(-Y\), we may assume that it is the lattice point \(R(0,1,-1)\) that now reaches \(\mathfrak{F}\). Having \(R\) and \(C\) on \(\mathfrak{F}\) also ensures that \(0,1,1\) does not fall in the interior of \(\mathfrak{K}\).

Now suppose \(F(\pm 1,\pm 1,0)>1\) still holds. The segments \(S'A\) and \(RB\) are both parallel and equal in length to \(OC\). We now use the same parallel projection of \(\mathfrak{K}\) in the direction \(OC\) onto a plane that gave us the figure \(\mathfrak{P}\) for the whole body \(\mathfrak{K}\), but apply it only to all those chords of \(\mathfrak{K}\) parallel to \(OC\) whose length is \(\geqq OC\). In that plane we get a new figure \(\mathfrak{Q}\) with center \(O\), contained entirely in the earlier figure \(\mathfrak{P}\) and containing in particular the points \(\mathfrak{A}\) and \(\mathfrak{B}\) (Fig. 2). Because \(\mathfrak{K}\) is a convex body, this figure \(\mathfrak{Q}\) also has the property that with any two points it contains the whole segment joining them. Thus \(\mathfrak{Q}\) is again a convex oval.

If \(\mathfrak{B}\) lies on the \Sp{boundary} of \(\mathfrak{Q}\), we note that the points of the boundary of \(\mathfrak{Q}\) that are points of accumulation of points in \(\mathfrak{P}\) not belonging to \(\mathfrak{Q}\) correspond to chords of \(\mathfrak{K}\) parallel to \(OC\) and of length \Sp{exactly} \(OC\). On the other hand, the points of the boundary of \(\mathfrak{Q}\) that also belong to the boundary of \(\mathfrak{P}\) correspond to lines parallel to \(OC\) that meet \Sp{only the boundary} of \(\mathfrak{K}\). Consequently, while keeping \(A\) and \(C\) fixed, we can always carry out any continuous change of \(\mathfrak{B}\) on the boundary of \(\mathfrak{Q}\) so that both \(B\) and the point \(R\) linked to it in the prescribed way remain on the boundary of \(\mathfrak{K}\) throughout. In general we can now move \(\mathfrak{B}\) continuously along the boundary of \(\mathfrak{Q}\) closer to the line \(O\mathfrak{A}\) and so decrease \(\Delta\). Only if \(\mathfrak{B}\) lies in the interior of a segment of that boundary parallel to \(O\mathfrak{A}\) must we first bring \(\mathfrak{B}\) to an endpoint of the segment, an operation during which \(\Delta\) does not change. We note that in the latter situation the surface \(\mathfrak{F}\) is certain to contain a straight line segment: if \(\mathfrak{B}\) also belongs to the boundary of \(\mathfrak{P}\), it is the segment \(RB\); otherwise, it is the whole segment in a supporting plane to \(\mathfrak{K}\) through \(B\) whose projection is the segment just mentioned on the boundary of \(\mathfrak{Q}\).

If \(\mathfrak{B}\) were in the \Sp{interior} of \(\mathfrak{Q}\), then the supporting planes to \(\mathfrak{K}\) through \(B\) and \(R\) would in any event be distinct. For these planes \NFolio{MK19}{327}the distances measured in the direction \(OC\) would then have to be \(\geqq OC\) throughout certain neighborhoods of \(B\) and \(R\). The planes would therefore be parallel, and we could move \(B\) in its plane so that \(\mathfrak{B}\) moved in a straight line toward \(O\). Of course, our conclusion here would conflict with the other assumption, that \(C\) was to lie on \(\mathfrak{F}\) itself.

We can now proceed, without increasing \(\Delta\), to a state in which the sign \(=\) eventually appears in one of the inequalities \(F(\pm 1,\pm 1,0)\geqq 1\) as well. If we were to get \(F(1,1,0)=1\), we would have in \(-1,0,1\); \(0,-1,1\); \(1,1,0\) three lattice points on \(\mathfrak{F}\) determining a lattice octahedron of the second kind. Since we have ruled that out for the time being, the only possibility left is that the lattice point \(T(1,-1,0)\) also appears on \(\mathfrak{F}\).

18. If the six lattice points \(A\), \(B\), \(C\), \(R\), \(S\), \(T\) all lie on \(\mathfrak{F}\), we see from
\[\begin{aligned} &F(1,1,2)+F(-1,0,1)+F(0,-1,1)\geqq 4F(0,0,1), \\ &F(1,-1,2)+F(-1,1,0)\geqq 2F(0,0,1), \\ &F(-1,-1,2)+F(1,-1,0)\geqq 2F(0,-1,1), \\ &F(1,1,1)+F(-1,0,1)+F(0,-1,1)\geqq 3F(0,0,1) \end{aligned}\]
and so on that the only inequalities among \Go{en-eq-942-11}{(11)}, \Go{en-eq-942-12}{(12)}, \Go{en-eq-943-13}{(13)} that still have to be required separately are
\[F(-1,1,1)\geqq 1,\quad F(1,-1,1)\geqq 1,\quad F(1,1,-1)\geqq 1.\]
If \(F(1,1,-1)=1\), we would have in \(0,0,1\); \(1,-1,0\); \(1,1,-1\) three lattice points on \(\mathfrak{F}\) determining a lattice octahedron of the second kind. At present, then, we must require the sign \(>\) in these three inequalities.

19. We now consider the possibility put aside at first in 17, that equality holds in one of the inequalities \(F(\pm 1,\pm 1,\pm 1)\geqq 1\); but we still rule out the appearance on \(\mathfrak{F}\) of three lattice points determining a lattice octahedron of the second kind.

Suppose, for example, that besides \(A\), \(B\), \(C\), the lattice point \(D(1,1,1)\) also lies on \(\mathfrak{F}\). Then by
\[F(-1,-1,1)+F(1,1,1)\geqq 2F(0,0,1)\]
and so on, all the inequalities \Go{en-eq-942-12}{(12)} are ensured. The segment \(AD\) is parallel and equal to \(B'C\). Using a parallel projection of \(\mathfrak{K}\) in this direction, we follow essentially the method \NFolio{MK19}{328}set out in 17 for decreasing \(\Delta\), and we may now also assume that equality holds in one of the inequalities \Go{en-eq-942-11}{(11)}. If, for instance, \(F(1,-1,0)=1\), we would have in \(0,0,-1\); \(1,1,1\); \(1,-1,0\) three lattice points on \(\mathfrak{F}\) determining a lattice octahedron of the second kind, which was not to happen. Let us now assume, say, that \(N(1,1,0)\) lies on \(\mathfrak{F}\). Then the segments \(ON\), \(CD\), \(A'B\) are parallel and equal in length. We use a parallel projection of \(\mathfrak{K}\) in the direction \(ON\) and may finally assume, say, that \(L(0,1,1)\) also lies on \(\mathfrak{F}\). The accompanying figure shows us that the substitution

\Figs{\OneFig{MK19_328.3}{3}}
\noindent \[X^{*}=Z,\quad Y^{*}=X-Y,\quad Z^{*}=Y-Z\]
reduces this case to the one already treated in 17.

20. We now assume, as the second case, that Okt \((ABC)\) is a \Sp{lattice octahedron of the second kind}. We must then assume, besides the three equations \Go{en-eq-939-10}{(10)}, the inequalities \Go{en-eq-945-14}{(14)}
\[F\left(\pm\tfrac{1}{2},\pm\tfrac{1}{2},\pm\tfrac{1}{2}\right)\geqq 1.\]

At first let none of these inequalities have the sign \(=\). We proceed essentially by the method developed in 17. We use a parallel projection of \(\mathfrak{K}\) in the direction \(OC\) and can vary \(\alpha_1\), \(\ldots\) \(\gamma_3\) so that \(\Delta\) decreases or stays constant and equality eventually holds in one of these inequalities. Suppose, say, that the lattice point \(N\) \(\left(\frac{1}{2},\frac{1}{2},-\frac{1}{2}\right)\) and its opposite point \(N'\) lie on the surface \(\mathfrak{F}\), while the other inequalities \Go{en-eq-945-14}{(14)} still have the sign \(>\). Now \(CB\) is parallel to the plane through \(O\), \(A\), and \(N\) (Fig. 4). We use a parallel projection of \(\mathfrak{K}\) in the direction \(CB\), hold fixed the point \(A\) and the direction and length of the segment \(CB\), and with them the point \(N\),

\Figs{\OneFig{MK19_328.4}{4}}
\noindent \NFolio{MK19}{329}and by varying \(B\) so that \(\Delta\) decreases or stays unchanged, we can reach a state in which a further inequality \Go{en-eq-945-14}{(14)} holds as an equality. Let the lattice point \(L\left(-\frac{1}{2},\frac{1}{2},\frac{1}{2}\right)\), say, come onto the surface \(\mathfrak{F}\). This last process would have been used in exactly the same way if the surface \(\mathfrak{F}\) had already contained \(M\left(\frac{1}{2},-\frac{1}{2},\frac{1}{2}\right)\) as well as \(N\), since the segment \(MN\) is parallel and equal to \(CB\). It is immediately clear from this that we can also reach a state in which three of the four pairs of lattice points \(\pm\frac{1}{2}\), \(\pm\frac{1}{2}\), \(\pm\frac{1}{2}\), say the three pairs \(L\), \(L'\), \(M\), \(M'\), \(N\), \(N'\), lie on \(\mathfrak{F}\).

Under the substitution
\[X^{*}=Y+Z,\quad Y^{*}=X+Z,\quad Z^{*}=X+Y,\]
the points \(A\), \(B\), \(C\), \(L\), \(M\), \(N\) and the lattice point \(\frac{1}{2}\), \(\frac{1}{2}\), \(\frac{1}{2}\) now have the new coordinates
\[X^{*},Y^{*},Z^{*}=0,1,1;\ 1,0,1;\ 1,1,0;\ 1,0,0;\ 0,1,0;\ 0,0,1;\ 1,1,1.\]
The original number lattice \((\mathfrak{G})\) becomes identical with the number lattice in \(X^{*}\), \(Y^{*}\), \(Z^{*}\); and to ensure that no lattice point other than \(O\) lies in the interior of \(\mathfrak{K}\), we have just one condition left to meet, that the point \(X^{*},\penalty300 Y^{*},\penalty300 Z^{*}=1,\penalty300 1,\penalty300 1\) does not fall in the interior of \(\mathfrak{K}\).

21. These considerations have led us to the following result:

\Sp{To find the minimum (or the various minima that exist) of \(\Delta\) for a given convex body \(K\), it is enough to consider arrangements of the lattice \((\mathfrak{G})\) with one of the following configurations of its points:}

\Sp{either (I) the points}
\[1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,-1;\ -1,0,1;\ 1,-1,0\]
\Sp{lie on the boundary of \(\mathfrak{K}=K+K'\) and the points \(-1,1,1\); \(1,-1,1\); \(1,1,-1\) lie outside \(\mathfrak{K}\),}

\Sp{or (II) the points}
\[1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ 1,0,1;\ 1,1,0\]
\Sp{lie on the boundary of \(\mathfrak{K}\) and the point \(1,1,1\) lies outside \(\mathfrak{K}\),}

\Sp{or (III) the points}
\[1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ 1,0,1;\ 1,1,0 \text{ and } 1,1,1\]
\Sp{lie on the boundary of \(\mathfrak{K}\).}

\NFolio{MK19}{330}From any arrangement of the lattice \((\mathfrak{G})\) of the kind described here that gives a minimum of \(\Delta\), we can in some circumstances---but only when the boundary of \(\mathfrak{K}\) contains straight line segments---pass by continuous variation, without changing the value of \(\Delta\), to other arrangements of \((\mathfrak{G})\) that are not of that kind. These would then likewise determine densest lattice packings of the basic body \(K\).

\Figs{\OneFig{MK19_330.5}{5}}
The six lattice points listed in (I), together with their opposite points with respect to \(O\), form the vertices of a cuboctahedron, and the seven lattice points named in (III), together with their opposite points with respect to \(O\), form the vertices of a rhombic dodecahedron (Fig. 5).

\Head{\SecKey{16-s7}\HeadMark{16-h979}{§ 7. Arithmetical Equivalence of Positive Ternary Quadratic Forms}§ 7. Arithmetical Equivalence of Positive Ternary Quadratic Forms.}
22. Before we go further with our general problem, let us look more closely at the example of the densest packing of spheres.

Let \(K\) be a sphere of radius \(\frac{1}{2}\), so that for the body \(\mathfrak{K}=K+K'\) we have \(\varphi(\xi,\eta,\zeta)=(\xi^{2}+\eta^{2}+\zeta^{2})^{\frac{1}{2}}\). Then in
\[\begin{aligned} \varphi^{2}&=(\alpha_1x+\alpha_2y+\alpha_3z)^{2}+(\beta_1x+\beta_2y+\beta_3z)^{2}+(\gamma_1x+\gamma_2y+\gamma_3 z)^{2} \\ &=e_{11}x^{2}+2e_{12}xy+2e_{13}xz+e_{22}y^{2}+2e_{23}yz+e_{33}z^{2}=h(x,y,z) \end{aligned}\]
we have a \Sp{positive ternary quadratic form} with determinant \(D=\Delta^{2}\).

To find the densest lattice packing of spheres of radius \(\frac{1}{2}\), by 21 we need only discuss the following two assumptions:

\NFolio{MK19}{331}\LineKey{en-eq-983-II}\Go{en-eq-983-II}{(II)} The surface \(h(x,y,z)=1\) contains the six lattice points
\[x,y,z=1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ 1,0,1;\ 1,1,0;\]
then we would have to have
\[h(x,y,z)=x^{2}-xy-xz+y^{2}-yz+z^{2}=\left(x-\tfrac{1}{2}y-\tfrac{1}{2}z\right)^{2}+\tfrac{3}{4}(y-z)^{2},\]
and that surface would be a cylindrical surface, not a sphere.

\LineKey{en-eq-984-I}\Go{en-eq-984-I}{(I)} The surface \(h(x,y,z)=1\) contains the six lattice points
\[x,y,z=1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,-1;\ -1,0,1;\ 1,-1,0;\]
then we have
\[h(x,y,z)=x^{2}+xy+xz+y^{2}+yz+z^{2},\]
and \(D=\Delta^{2}=\frac{1}{2}\). We thus arrive at the result:

\Sp{In the densest lattice packing of equal spheres, the space filled by the spheres is to the whole infinite space as \(\frac{\pi}{6}:\frac{1}{\sqrt{2}}\). This packing is characterized by the fact that every sphere touches other spheres at the 12 vertices of a cuboctahedron.}

The very same theorem evidently holds for the densest packing of ellipsoids.

The corresponding problem in two dimensions is similarly connected with the transformation of \(\xi^{2}+\eta^{2}\) into \(x^{2}+xy+y^{2}\). With equal disks alone, no two of which penetrate one another and whose centers form a parallelogrammatic system of points, one can fill \Sp{at most} the fraction \(\frac{\pi}{4}:\frac{\sqrt{3}}{2}\) of the whole infinite plane.

23. I now want to show that the \Sp{theory of the arithmetical equivalence of positive ternary quadratic forms}, whose principal theorems were established by \Sp{Seeber} and \Sp{Gauss} and have since been derived in several other ways\Fn{\Sp{Seeber}, Untersuchungen über die Eigenschaften der p. t. qu. Formen, Freiburg i. Br. 1831. --- \Sp{Gauss}, Gött. gel. Anz. 1831 (also Werke vol. II, p. 188). --- \Sp{Dirichlet}, Crelle's Journal vol. 40, p. 209 (also Werke vol. II, p. 27). --- \Sp{Hermite}, Crelle's Journal vol. 40, p. 173, vol. 79, p. 17. --- \Sp{Selling}, Crelle's Journal vol. 77, p. 143. --- \Sp{Korkin} and \Sp{Zolotarev}, Math. Ann. vol. 6, p. 366.}, can be deduced in full and by simple reasoning \NFolio{MK19}{332}from nothing but the fact just proved about the densest packing of spheres.

Let
\[e_{11}x^{2}+2e_{12}xy+\cdots+e_{33}z^{2}=h(x,y,z)=(f(x,y,z))^{2}\]
be any positive ternary quadratic form with positive determinant \(D\). We put the form \(h\) in the shape
\[h=(\alpha_1x+\alpha_2y+\alpha_3z)^{2}+(\beta_1x+\beta_2y+\beta_3z)^{2}+(\gamma_1x+\gamma_2y+\gamma_3z)^{2}\]
\(=\xi^{2}+\eta^{2}+\zeta^{2}\) in any way we choose, and interpret \(\xi\), \(\eta\), \(\zeta\) as rectangular coordinates in space. The expression \(\sqrt{h}=f(x,y,z)\) then represents the distance from the origin \(O\) to the variable point \(P\) specified by \(x\), \(y\), \(z\).

24. We consider the lattice \((\mathfrak{G})\) of points with integer values \(x\), \(y\), \(z\) and choose in this lattice a first lattice point \(A\) other than the origin so that \Sp{the distance \(OA\) is as small as possible}; next, a second lattice point \(B\) outside the line through \(O\) and \(A\) so that \Sp{the distance \(OB\) is as small as possible}; and finally a third lattice point \(C\) outside the plane through \(O\), \(A\), and \(B\) so that \Sp{the distance \(OC\) is as small as possible}. Let \(l_1\), \(m_1\), \(n_1\); \(l_2\), \(m_2\), \(n_2\); \(l_3\), \(m_3\), \(n_3\) be the values of \(x\), \(y\), \(z\) for \(A\), \(B\), \(C\), and \(f_1\), \(f_2\), \(f_3\) the distances of these points from \(O\).

We set
\[\EqKey{en-eq-991-15}x=l_1X+l_2Y+l_3Z,\quad y=m_1X+m_2Y+m_3Z,\quad z=n_1X+n_2Y+n_3Z \tag{15}\]
and let \(d\) be the determinant of these expressions. Let the form \(h\) pass under this linear substitution into
\[E_{11}X^{2}+2E_{12}XY+\cdots+E_{33}Z^{2}=H(X,Y,Z);\]
then \(E_{11}=f_1^{2}\), \(E_{22}=f_2^{2}\), \(E_{33}=f_3^{2}\). We put \(H\) in the shape
\[H=(A_1X+A_2Y+A_3Z)^{2}+(B_2Y+B_3Z)^{2}+(\Gamma_3Z)^{2}\]
with \(A_1\), \(B_2\), \(\Gamma_3>0\), and set
\[\Phi=\left(\frac{A_1X+A_2Y+A_3Z}{f_1}\right)^{2}+\left(\frac{B_2Y+B_3Z}{f_2}\right)^{2}+\left(\frac{\Gamma_3Z}{f_3}\right)^{2}.\]

25. In the space of the rectangular coordinates \(\xi\), \(\eta\), \(\zeta\), the surface \(\Phi=1\) represents an ellipsoid with one principal axis in the \NFolio{MK19}{333}line \(OA\), a principal axis perpendicular to it in the plane \(OAB\), and a third principal axis perpendicular to that plane, of lengths \(f_1\), \(f_2\), \(f_3\), respectively. For every lattice point other than \(O\) on the line \(OA\) \((Y=0,\ Z=0)\) we have \(H\geqq f_1^{2}\), \(\Phi\geqq 1\); for every lattice point off that line in the plane \(OAB\) \((Z=0)\) we have \(H\geqq f_2^{2}\), \(\Phi\geqq 1\); and for every lattice point outside the plane \(OAB\) we have \(H\geqq f_3^{2}\), \(\Phi\geqq 1\). \Sp{Thus no lattice point \(x\), \(y\), \(z\) other than the origin lies in the interior of the ellipsoid \(\Phi\leqq 1\).}

If we now construct the body \(\Phi\leqq\frac{1}{4}\) and all the bodies obtained from it by translations from the origin to the individual lattice points \(x\), \(y\), \(z\), all these ellipsoids arranged in a lattice will have in common at most points on their boundaries. Hence by 22 the ratio of the volume of \(\Phi\leqq\frac{1}{4}\) to the volume of the fundamental parallelepiped of the lattice \((\mathfrak{G})\), that is, \(\frac{\pi}{6}f_1f_2f_3:\sqrt{D}\), is certainly \(\leqq\frac{\pi}{6}:\frac{1}{\sqrt{2}}\); that is, we have
\[\EqKey{en-eq-993-16}f_1f_2f_3\leqq\sqrt{2D},\quad E_{11}E_{22}E_{33}\leqq 2D. \tag{16}\]

On the other hand, the determinant of \(H\) in \(x\), \(y\), \(z\) works out to \(\left(\frac{A_1B_2\Gamma_3}{d}\right)^{2}\), so that
\[A_1B_2\Gamma_3=|d|\sqrt{D}\]
follows. Now for the points \(A\), \(B\), \(C\) we have, respectively, \(H=f_1^{2}\), \(f_2^{2}\), \(f_3^{2}\), which gives
\[A_1=f_1,\quad B_2\leqq f_2,\quad \Gamma_3\leqq f_3.\]
Hence
\[f_1f_2f_3\geqq|d|\sqrt{D}.\]
Taking \Go{en-eq-993-16}{(16)} into account, this gives
\[\EqKey{en-eq-994-17}|d|\leqq\sqrt{2}, \tag{17}\]
and therefore \(d=\pm 1\). Thus the determinant of substitution \Go{en-eq-991-15}{(15)} is \(\pm 1\), the lattice in \(X\), \(Y\), \(Z\) is identical with the lattice \((\mathfrak{G})\) in \(x\), \(y\), \(z\), and the form \(H\) is \Sp{arithmetically equivalent} to the given form \(h\).

26. Because of the way in which the points \(A\), \(B\), \(C\) and their distances \(OA\), \(OB\), \(OC\) were introduced, all the following inequalities hold for the form \NFolio{MK19}{334}\(H\):
\[\EqKey{en-eq-995-18}0<E_{11}\leqq E_{22}\leqq E_{33}, \tag{18}\]
\[\EqKey{en-eq-995-19}\begin{array}{ccc} H(X,0,0)\geqq E_{11}, & H(X,Y,0)\geqq E_{22}, & H(X,Y,Z)\geqq E_{33}, \\ (X\neq 0) & (Y\neq 0) & (Z\neq 0) \end{array}, \tag{19}\]
where \(X\), \(Y\), \(Z\) are arbitrary integers. Conversely, it is clear that when substitution \Go{en-eq-991-15}{(15)} has integer coefficients and determinant \(\pm 1\), these inequalities completely describe the character of the lattice points \(A\), \(B\), \(C\) that concerns us here.

A ternary quadratic form \(H(X,Y,Z)\) that satisfies all the inequalities \Go{en-eq-995-18}{(18)}, \Go{en-eq-995-19}{(19)} is called \Sp{reduced}.

Similarly, a binary quadratic form
\[H(X,Y)=E_{11}X^{2}+2E_{12}XY+E_{22}Y^{2}\]
is called \Sp{reduced} if it satisfies all the inequalities
\[\begin{array}{ccc} 0<E_{11}\leqq E_{22}, & H(X,0)\geqq E_{11}, & H(X,Y)\geqq E_{22} \\ & (X\neq 0) & (Y\neq 0) \end{array},\]
where \(X\), \(Y\) are arbitrary integers. It is clear that if \(H(X,Y,Z)\) is a reduced ternary form, the three binary forms \(H(X,Y,0)\), \(H(X,0,Z)\), \(H(0,Y,Z)\) obtained from it by setting one variable at a time equal to zero are themselves necessarily reduced.

From the set of inequalities \Go{en-eq-995-19}{(19)} we single out in particular the following:
\[\EqKey{en-eq-998-20}H(\pm 1,1,0)\geqq E_{22},\quad H(\pm 1,0,1)\geqq E_{33},\quad H(0,\pm 1,1)\geqq E_{33}, \tag{20}\]
that is,
\[E_{11}\geqq 2|E_{12}|,\quad E_{11}\geqq 2|E_{13}|,\quad E_{22}\geqq 2|E_{23}|,\]
and further
\[\EqKey{en-eq-998-21}H(\pm 1,\pm 1,1)\geqq E_{33}. \tag{21}\]
These last inequalities \Go{en-eq-998-21}{(21)} hold automatically as a consequence of \Go{en-eq-998-20}{(20)} if the quantities \(E_{12}\), \(E_{13}\), \(E_{23}\) are all three positive, if one is positive and two are negative, or if at least one of them vanishes. But if all three quantities are negative, or two are positive and one negative, \Go{en-eq-998-21}{(21)} gives the one new condition
\[E_{11}+E_{22}\geqq 2|E_{12}|+2|E_{13}|+2|E_{23}|.\]

\NFolio{MK19}{335}We now want to show \Sp{that the particular inequalities \Go{en-eq-995-18}{(18)}, \Go{en-eq-998-20}{(20)}, \Go{en-eq-998-21}{(21)}, finite in number, imply all the infinitely many inequalities \Go{en-eq-995-19}{(19)}} and thus already completely determine the character of \(H\) as a reduced form.

27. To this end we consider the manifold of the six independent variables \(E_{11}\), \(E_{12}\), \(\ldots\) \(E_{33}\) and, within it, the region \((\mathfrak{H})\) defined by all the inequalities \Go{en-eq-995-18}{(18)}, \Go{en-eq-995-19}{(19)} for these variables, with the condition \(E_{11}>0\) replaced by \(E_{11}\geqq 0\). To each \Sp{point} \(E_{11}\), \(E_{12}\), \(\ldots\) \(E_{33}\) in this \Sp{reduced chamber} \((\mathfrak{H})\) there corresponds a ternary form \(H\) that is never negative. Since inequalities \Go{en-eq-995-18}{(18)}, \Go{en-eq-995-19}{(19)} are linear and homogeneous in the variables \(E_{11}\), \(E_{12}\), \(\ldots\) \(E_{33}\), with any two points (forms) \(H^{(0)}\), \(H^{(1)}\) the region \((\mathfrak{H})\) always contains the whole segment joining them, that is, the systems of coefficients of the forms \((1-t)H^{(0)}+tH^{(1)}\) for all parameter values \(t\geqq 0\) and \(\leqq 1\). It is thus a \Sp{convex body} in the manifold of the \(E_{11}\), \(E_{12}\), \(\ldots\) \(E_{33}\). By the general principles governing the boundary of a convex body\Fn{Geometrie der Zahlen, Leipzig 1896.}, to define the region \((\mathfrak{H})\) we need explicitly require only those of inequalities \Go{en-eq-995-18}{(18)}, \Go{en-eq-995-19}{(19)} for which there is a point in \((\mathfrak{H})\) satisfying the inequality in question with the sign \(=\) and all the inequalities \Go{en-eq-995-18}{(18)}, \Go{en-eq-995-19}{(19)} different from it with the sign \(>\) (\(<\)).

Any point \(H\) in \((\mathfrak{H})\) that does \Sp{not} correspond to a \Sp{strictly} positive form is certainly, by the property of \((\mathfrak{H})\) just stated, a \Sp{point of accumulation} of strictly positive reduced forms. Inequality \Go{en-eq-993-16}{(16)} for the latter forms then gives the same inequality for \(H\), so for \(H\) we must have \(D=0\), \(E_{11}=0\). By \Go{en-eq-998-20}{(20)} the latter relation also implies \(E_{12}=0\), \(E_{13}=0\), and so the inequality \(E_{11}\geqq 0\) can be dispensed with in defining \((\mathfrak{H})\). But any point of \((\mathfrak{H})\) for which \(E_{11}>0\) certainly gives a strictly positive form.

28. Let us now pick out one of inequalities \Go{en-eq-995-18}{(18)}, \Go{en-eq-995-19}{(19)} that is \Sp{necessary} in the sense just discussed; let it be, say, an inequality
\[H(a,b,c)\geqq E_{33},\]
\NFolio{MK19}{336}where \(a\), \(b\), \(c\) are integers and \(c\neq 0\). Then there is some strictly positive form \(H=(E_{11},E_{12},\ldots E_{33})\) in the region \((\mathfrak{H})\) whose coefficients satisfy this inequality with the sign \(=\) and all the inequalities \Go{en-eq-995-18}{(18)}, \Go{en-eq-995-19}{(19)} different from it with the sign \(>\).

As in 24, let \(OABC\) denote the fundamental parallelepiped of the lattice in \(X\), \(Y\), \(Z\). Since \(c\neq 0\), the lattice point \(G\) \((X=a,\ Y=b,\ Z=c)\) lies outside the plane \(OAB\) and there has the same distance \(\sqrt{H}\) from \(O\) as \(C\). Thus in looking for any reduced form equivalent to \(H\) we could use the point \(G\) in place of \(C\), and by \Go{en-eq-994-17}{(17)} the determinant formed from the coordinates of \(A\), \(B\), \(G\) must then be \(\pm 1\); that is, we have \(c=\pm 1\).

From the remark at the end of 22 about the densest lattice packing of disks in the plane, we similarly conclude that to characterize a reduced binary form
\[H(X,Y)=E_{11}X^{2}+2E_{12}XY+E_{22}Y^{2}\]
the inequalities
\[0\leqq E_{11}\leqq E_{22},\quad H(X,1)\geqq E_{22}\]
certainly suffice.

We see from this, first, that in defining a reduced ternary form the only inequalities from \Go{en-eq-995-19}{(19)} we need are
\[H(X,1,0)\geqq E_{22},\quad H(X,Y,1)\geqq E_{33}.\]

Suppose now that \(b\neq 0\). Since the quantity \(E_{33}\) drops out of the inequalities just listed, we can replace the coefficient \(E_{33}\) in the form \(H(X,Y,Z)\) by the value \(E_{33}^{*}=E_{22}\), and the resulting new form \(H^{*}\) will also be reduced. For this form \(H^{*}\) we now have
\[H^{*}(a,b,c)=E_{22}^{*}.\]
Since \(b\neq 0\), in looking for any reduced form equivalent to \(H^{*}\) we can put the point \(G\) in place of \(B\) while keeping \(A\) and \(C\) unchanged. The determinant formed from the coordinates of \(A\), \(G\), \(C\) must now be \(\pm 1\), and so \(b=\pm 1\).

The analogous argument for binary forms shows that a reduced binary form \(H(X,\penalty300 Y)=(E_{11},\penalty300 E_{12},\penalty300 E_{22})\) is fully characterized by the inequalities \NFolio{MK19}{337}\[0\leqq E_{11}\leqq E_{22},\quad H(\pm 1,1)\geqq E_{22}.\]

In view of this, for a reduced ternary form \(H(X,Y,Z)\) we now need consider only the following inequalities from \Go{en-eq-995-19}{(19)}:
\[H(\pm 1,1,0)\geqq E_{22},\quad H(\pm 1,0,1)\geqq E_{33},\quad H(X,\pm 1,1)\geqq E_{33}.\]

Suppose now, for example, that \(c=1\), \(b=-1\), and \(a\neq 0\). In \(H^{*}\) we replace the coefficients \(E_{22}^{*}\), \(E_{23}^{*}\), \(E_{33}^{*}\) by \(E_{22}^{*}-\varepsilon\), \(E_{23}^{*}-\frac{1}{2}\varepsilon\), \(E_{33}^{*}-\varepsilon\), where \(\varepsilon>0\). The new form \(H^{**}\) satisfies the relations
\[E_{22}^{**}=E_{33}^{**},\quad H^{**}(a,b,c)=E_{22}^{**}\]
and
\[H^{**}(\pm 1,1,0)\geqq E_{22}^{**},\quad H^{**}(\pm 1,0,1)\geqq E_{33}^{**},\quad H^{**}(X,-1,1)\geqq E_{33}^{**}.\]
just as before. We assume \(\varepsilon\leqq E_{22}^{*}-E_{11}^{*}\), so that we still have \(E_{11}^{**}\leqq E_{22}^{**}\). Now if, as we let \(\varepsilon\) increase continuously from \(0\) to the bound just named, equality were eventually to hold in one of the inequalities \(H^{**}(X,1,1)\geqq E_{33}^{**}\), then for the corresponding form \(H^{**}\), which would still be reduced, we could take the points \(1,0,0\); \(X,1,1\); \(a,-1,1\) in place of \(A\), \(B\), \(C\). But the determinant formed from the coordinates of these points would be \(=2\), in contradiction with condition \Go{en-eq-994-17}{(17)}. Thus \(H^{**}\) must remain reduced all the way to \(\varepsilon=E_{22}^{*}-E_{11}^{*}\). At this value of \(\varepsilon\) we now have \(E_{11}^{**}=E_{22}^{**}\). Hence for \(H^{**}\) the point \(G\) can now take the place of \(A\) while \(B\) and \(C\) retain their roles, and so finally the determinant formed from the coordinates of \(G\), \(B\), \(C\) must satisfy the same condition, that is, \(a=\pm 1\). This does indeed prove the assertion made in 26.

29. We state the theorems we have proved as follows:

\Sp{For any given positive ternary quadratic form \(h(x,y,z)\) we can always find an integral linear substitution with determinant \(\pm 1\) that takes \(h(x,y,z)\) into a form}
\[H(X,Y,Z)=E_{11}X^{2}+2E_{12}XY+\cdots+E_{33}Z^{2}\]
\Sp{that satisfies the inequalities}
\[0<E_{11}\leqq E_{22}\leqq E_{33},\quad 2|E_{12}|\leqq E_{11},\quad 2|E_{13}|\leqq E_{11},\quad 2|E_{23}|\leqq E_{22}\]
\NFolio{MK19}{338}\Sp{and, if \(E_{12}E_{13}E_{23}<0\), also satisfies the inequality}
\[2|E_{12}|+2|E_{13}|+2|E_{23}|\leqq E_{11}+E_{22}.\]

\Sp{The form \(H\) retains this character if we replace \(X\) by \(\pm X\), \(Y\) by \(\pm Y\), and \(Z\) by \(\pm Z\) in any way. Apart from these possible changes, the substitution and this reduced form \(H\) equivalent to \(h\) are completely determined, provided equality holds in none of the inequalities mentioned. In every case, however, the values \(E_{11}\), \(E_{22}\), \(E_{33}\) are uniquely determined. Moreover, the assumed inequalities imply all the inequalities}
\[\begin{array}{ccc} H(X,Y,Z)\geqq E_{11}, & H(X,Y,Z)\geqq E_{22}, & H(X,Y,Z)\geqq E_{33} \\ (X,Y,Z\neq 0,0,0) & (Y,Z\neq 0,0) & (Z\neq 0) \end{array}\]
\Sp{for integral \(X\), \(Y\), \(Z\).}

\Sp{Finally, we have the relation} (Gauss's theorem):
\[E_{11}E_{22}E_{33}\leqq 2D.\]
\Sp{For a given \(D\), equality holds in this inequality only when}
\[\begin{aligned} H&=\sqrt[3]{2D}(X^{2}+Y^{2}+Z^{2}+XY+XZ+YZ), \text{ or} \\ &=\sqrt[3]{2D}(X^{2}+Y^{2}+Z^{2}-XY-YZ) \end{aligned}\]
\Sp{or when the form is obtained from these by permuting the variables and changing their signs; all these particular reduced forms are equivalent to one another} (cf. also Fig. 3 in 19).

\Head{\SecKey{16-s8}\HeadMark{16-h1014}{§ 8. Further Conditions for a Densest Packing}§ 8. Further Conditions for a Densest Packing.}
30. We now return to the problem of the densest packing for an arbitrary convex basic body \(K\). The quantity \(\Delta\), which we seek to minimize for \(K\) subject to certain inequalities, is a function of the nine variables \(\alpha_1\), \(\alpha_2\), \(\ldots\) \(\gamma_3\) that we use to specify \NFolio{MK19}{339}a lattice. By 21 we can assume that at a minimum of \(\Delta\) certain 6 or 7 equations, respectively, hold. We are therefore still short of 3 or 2 further equations, respectively, to characterize a minimum of \(\Delta\), and these are what we now want to find.

31. We first consider what happens in case \Go{en-eq-984-I}{(I)} of 21:

\Sp{The points}
\[\begin{array}{cccccc} \mathfrak{L}, & \mathfrak{M}, & \mathfrak{N}, & \mathfrak{R}, & \mathfrak{S}, & \mathfrak{T} \\ 1,0,0; & 0,1,0; & 0,0,1; & 0,1,-1; & -1,0,1; & 1,-1,0 \end{array}\]
\Sp{are to lie on the surface \(\mathfrak{F}\), the boundary of \(\mathfrak{K}\), and the points \(-1,1,1\); \(1,-1,1\); \(1,1,-1\) are to lie outside \(\mathfrak{K}\).} We further assume that there are no three lattice points on \(\mathfrak{F}\) that determine a lattice octahedron of the second kind.

Can any lattice points at all besides the 6 named and their 6 opposite points appear on the surface \(\mathfrak{F}\)? By 15 the only lattice points that can be on the surface \(\mathfrak{F}\) besides \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) are those whose coordinates, apart from their order and signs, give one of the following systems:
\[\begin{aligned} &0,1,1;\ 1,1,1;\ 0,1,2;\ 1,1,2;\ 1,2,2; \\ &1,1,3;\ 1,2,3;\ 2,2,3;\ 1,2,4;\ 2,3,4. \end{aligned}\]
Now from the general functional inequality \Go{en-eq-939-8}{(8)} for a convex body we derive in particular the following inequalities:
\[\begin{aligned} &F\left(\begin{matrix} 2 \\ -2 \end{matrix},3,\pm 4\right)+F(-1,1,0)+F(-1,0,0)\geqq 4F\left(\begin{matrix} 0 \\ -1 \end{matrix},1,\pm 1\right), \\ &F\left(-1,\begin{matrix} 2 \\ -2 \end{matrix},\pm 4\right)+F(1,-1,0)+F(0,-1,0)\geqq 4F\left(0,\begin{matrix} 0 \\ -1 \end{matrix},\pm 1\right), \\ &F(a,b,c)+aF(-1,0,1)+bF(0,-1,1)\geqq(a+b+c)F(0,0,1), \\ &\quad (a,b,c=2,2,3;\ 1,2,3;\ 1,1,3;\ 1,2,2;\ 1,1,2), \\ &F\left(\begin{matrix} 2 \\ -1 \end{matrix},-2,3\right)+F(1,-1,0)\geqq 3F\left(\begin{matrix} 1 \\ 0 \end{matrix},-1,1\right), \\ &F(-2,-2,3)+F(-1,0,0)+F(0,-1,0)\geqq 3F(-1,-1,1), \\ &F(1,-2,3)+F(1,-1,0)+F(1,0,0)\geqq 3F(1,-1,1), \\ &F(-1,2,3)+2F(0,-1,1)+F(1,0,0)\geqq 5F(0,0,1), \end{aligned}\]
\NFolio{MK19}{340}\[\begin{aligned} &F(-1,1,3)+F(1,-1,0)\geqq 3F(0,0,1), \\ &F(-1,2,2)+F(-1,0,0)\geqq 2F(-1,1,1), \\ &F(1,-2,2)+F(1,0,0)\geqq 2F(1,-1,1), \\ &F(1,-1,2)+F(1,-1,0)\geqq 2F(1,-1,1), \\ &F(0,1,2)+F(0,-1,1)\geqq 3F(0,0,1). \end{aligned}\]
From these inequalities and the further ones we get by permuting the variables, we can at once discard a number of the systems named, since they lie outside the body \(\mathfrak{K}\). The only lattice points that might still lie on \(\mathfrak{F}\) are those whose coordinates, apart from their order, give one of the systems
\[-1,-1,3;\ -1,-1,2;\ 0,-1,2;\ 1,1,1;\ 0,1,1.\]
But if one of these lattice points lies on \(\mathfrak{F}\), then by 11 we get three lattice points on \(\mathfrak{F}\) determining a lattice octahedron of the second kind from one of the sets of systems \(0,0,-1\); \(1,-1,0\); \(-1,-1,3\) or \(1,0,0\); \(0,1,0\); \(-1,-1,2\) or \(1,0,0\); \(-1,1,0\); \(0,-1,2\) or \(-1,0,0\); \(0,-1,1\): \(1,1,1\) or \(1,-1,0\); \(1,0,-1\); \(0,1,1\). We are therefore to assume now that the surface \(\mathfrak{F}\) contains no further lattice points besides \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) and their opposite points.

Through each of the points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) we draw a supporting plane to \(\mathfrak{K}\). Let the equations of these planes be
\[\EqKey{en-eq-1019-22}\begin{aligned} L&\equiv X+\lambda_2Y+\lambda_3Z=1, \\ M&\equiv \mu_1X+Y+\mu_3Z=1, \\ N&\equiv \nu_1X+\nu_2Y+Z=1, \\ R&\equiv (\varrho_2-\varrho_1)X+\varrho_2Y-(1-\varrho_2)Z=1, \\ S&\equiv -(1-\sigma_3)X+(\sigma_3-\sigma_2)Y+\sigma_3Z=1, \\ T&\equiv \tau_1X-(1-\tau_1)Y+(\tau_1-\tau_3)Z=1. \end{aligned} \tag{22}\]
Each expression \(L\), \(M\), \(N\), \(R\), \(S\), \(T\) must stay throughout the region of \(\mathfrak{K}\) within the limits \(\geqq -1\) and \(\leqq 1\). For those six lattice points the form \(L\) takes the values, respectively,
\[1,\lambda_2,\lambda_3,\lambda_2-\lambda_3,-1+\lambda_3,1-\lambda_2;\]
\NFolio{MK19}{341}hence \(\lambda_2\), \(\lambda_3\) are both \(\geqq 0\) and \(\leqq 1\). For the six points the form \(R\) takes the values, respectively,
\[\varrho_2-\varrho_1,\varrho_2,-1+\varrho_2,1,-1+\varrho_1,-\varrho_1;\]
hence \(\varrho_2\), \(\varrho_1\) are both \(\geqq 0\) and \(\leqq 1\). The same holds for \(\mu_3\), \(\mu_1\); \(\nu_1\), \(\nu_2\); \(\sigma_3\), \(\sigma_2\); \(\tau_1\), \(\tau_3\).

We now imagine the \(X\), \(Y\), \(Z\) coordinates fixed in their present meaning, while we vary the lattice \((\mathfrak{G})\) continuously by moving the points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) to the places with \(X\), \(Y\), \(Z\) coordinates
\[1+\varepsilon X_1,\varepsilon Y_1,\varepsilon Z_1;\ \varepsilon X_2,1+\varepsilon Y_2,\varepsilon Z_2;\ \varepsilon X_3,\varepsilon Y_3,1+\varepsilon Z_3,\]
where \(\varepsilon\) is a positive parameter. The points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) are to stay in the respective supporting planes or on the sides of those planes away from the origin; that is, the inequalities
\[L_1\geqq 0,\quad M_2\geqq 0,\quad N_3\geqq 0,\quad R_2-R_3\geqq 0,\quad -S_1+S_3\geqq 0,\quad T_1-T_2\geqq 0\]
are to hold. Here we denote the values of the forms \(L\), \(M\), \(\ldots\) \(T\) for the system \(X_i\), \(Y_i\), \(Z_i\) by appending the index \(i\). By the foregoing remarks, no lattice point will in any event enter the interior of \(\mathfrak{K}\) as long as \(\varepsilon\) does not exceed a certain bound.

In this variation of \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), the value of the determinant \(\Delta\) changes from \(\Delta(0)\) to
\[\Delta(\varepsilon)=\Delta(0)(1+\varepsilon(X_1+Y_2+Z_3)+\varepsilon^{2}(\ )+\varepsilon^{3}(\ )).\]

Now if \(X_1+Y_2+Z_3\geqq 0\) is not a necessary consequence of the six inequalities above, we could choose \(\varepsilon\) positive and so small that \(\Delta\) would decrease. For a minimum of \(\Delta\) it is therefore necessary that the left side of this last inequality be a homogeneous linear combination of the left sides of the six earlier inequalities with nonnegative coefficients. That is, \Sp{at a minimum of \(\Delta\) the three equations}
\[\EqKey{en-eq-1022-23}\begin{aligned} X&=lL-sS+tT, \\ Y&=rR+mM-tT, \\ Z&=-rR+sS+nN \end{aligned} \tag{23}\]
\Sp{must hold with certain (in fact all nonnegative) factors \(l\), \(m\), \(n\), \(r\), \(s\), \(t\).}

\NFolio{MK19}{342}32. We now consider what happens in case \Go{en-eq-983-II}{(II)} of 21:

\Sp{The points}
\[\begin{array}{cccccc} \mathfrak{L}, & \mathfrak{M}, & \mathfrak{N}, & \mathfrak{R}, & \mathfrak{S}, & \mathfrak{T} \\ 1,0,0; & 0,1,0; & 0,0,1; & 0,1,1; & 1,0,1; & 1,1,0 \end{array}\]
\Sp{are to lie on the surface \(\mathfrak{F}\) and the point \(1,1,1\) outside \(\mathfrak{K}\).}

Through each of the points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) we draw a supporting plane to \(\mathfrak{K}\). Let the equations of these planes be
\[\EqKey{en-eq-1025-24}\begin{aligned} L&\equiv X-\lambda_2Y-\lambda_3Z=1, \\ M&\equiv -\mu_1X+Y-\mu_3Z=1, \\ N&\equiv -\nu_1X-\nu_2Y+Z=1, \\ R&\equiv -\varrho_1X+\varrho_2Y+(1-\varrho_2)Z=1, \\ S&\equiv (1-\sigma_3)X-\sigma_2Y+\sigma_3Z=1, \\ T&\equiv \tau_1X+(1-\tau_1)Y-\tau_3Z=1. \end{aligned} \tag{24}\]
Throughout \(\mathfrak{K}\) the expressions \(L\), \(M\), \(N\), \(R\), \(S\), \(T\) must stay \(\geqq -1\) and \(\leqq 1\). For those six lattice points the form \(L\) takes the values, respectively,
\[1,\ -\lambda_2,\ -\lambda_3,\ -\lambda_2-\lambda_3,\ 1-\lambda_3,\ 1-\lambda_2;\]
hence \(0\leqq\lambda_2\leqq 1\), \(0\leqq\lambda_3\leqq 1\), and \(\lambda_2+\lambda_3\leqq 1\). For the six points the form \(R\) takes the values, respectively,
\[-\varrho_1,\ \varrho_2,\ 1-\varrho_2,\ 1,\ -\varrho_1+1-\varrho_2,\ -\varrho_1+\varrho_2;\]
hence \(0\leqq\varrho_2\leqq 1\), and either \(0\leqq\varrho_1\leqq 1\), or \(0\leqq -\varrho_1\) with both \(-\varrho_1\leqq\varrho_2\) and \(-\varrho_1\leqq 1-\varrho_2\). The corresponding conditions hold for \(\mu_3\), \(\mu_1\); \(\nu_1\), \(\nu_2\); \(\sigma_3\), \(\sigma_2\); \(\tau_1\), \(\tau_3\).

We now vary \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) so that their new positions with respect to the old \(X\), \(Y\), \(Z\) coordinate system are
\[1+\varepsilon X_1,\varepsilon Y_1,\varepsilon Z_1;\ \varepsilon X_2,1+\varepsilon Y_2,\varepsilon Z_2;\ \varepsilon X_3,\varepsilon Y_3,1+\varepsilon Z_3,\]
where \(\varepsilon\) is a parameter. Each of the six points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) is to stay in the supporting plane to \(\mathfrak{K}\) drawn for it; that is, the equations
\[L_1=0,\quad M_2=0,\quad N_3=0,\quad R_2+R_3=0,\quad S_1+S_3=0,\quad T_1+T_2=0\]
are to hold for the respective systems \(X_i\), \(Y_i\), \(Z_i\).

Now if there are no further lattice points on the surface \(\mathfrak{F}\) besides \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) and their opposite points, then for sufficiently small \(|\varepsilon|\) no lattice points enter \(\mathfrak{K}\) during the \NFolio{MK19}{343}variation of the lattice we are about to make. An argument like that in 31 then shows \Sp{that for a minimum of \(\Delta\) the three equations}
\[\EqKey{en-eq-1027-25}\begin{aligned} X&=lL+sS+tT, \\ Y&=rR+mM+tT, \\ Z&=rR+sS+nN \end{aligned} \tag{25}\]
\Sp{must hold with some factors \(l\), \(m\), \(n\), \(r\), \(s\), \(t\).}

If, however, there are further lattice points on \(\mathfrak{F}\), we can in any event, as we will now show, \Sp{choose} the forms \(L\), \(M\), \(\ldots\) \(T\) so that no lattice point enters the interior of \(\mathfrak{K}\) in the variation in question for sufficiently small \(|\varepsilon|\). We again find equations \Go{en-eq-1027-25}{(25)} necessary for a minimum of \(\Delta\).

Indeed, we take account of the remark in 15 and use the following inequalities, together with the corresponding relations under permutations of the variables:
\[\begin{gathered} F\left(\begin{matrix} 3 \\ -1 \end{matrix},\begin{matrix} 2 \\ -2 \end{matrix},\pm 4\right)+F(1,1,0)+F(0,1,0)\geqq 4F\left(\begin{matrix} 1 \\ 0 \end{matrix},\begin{matrix} 1 \\ 0 \end{matrix},\pm 1\right), \\ F\left(\begin{matrix} 2 \\ -1 \end{matrix},\begin{matrix} 2 \\ -1 \end{matrix},\pm 3\right)+F(1,1,0)\geqq 3F\left(\begin{matrix} 1 \\ 0 \end{matrix},\begin{matrix} 1 \\ 0 \end{matrix},\pm 1\right), \\ F(-a,-b,c)+aF(1,0,1)+bF(0,1,1)\geqq(a+b+c)F(0,0,1), \\ (-a,-b,c=-1,-2,3;\ -1,-2,2;\ -1,-1,2), \\ F(-2,2,3)+2F(-1,-1,0)+3F(-1,0,-1)\geqq 7F(-1,0,0), \\ F(1,2,3)+F(1,1,0)+F(1,0,0)\geqq 3F(1,1,1), \\ F(1,-1,3)+F(0,1,1)+F(-1,0,0)\geqq 4F(0,0,1), \\ F(1,2,2)+F(1,0,0)\geqq 2F(1,1,1), \\ F(-1,2,2)+\tfrac{1}{2}F(1,1,0)+\tfrac{1}{2}F(1,0,1)\geqq\tfrac{5}{2}F(0,1,1), \\ F(1,1,2)+F(1,1,0)\geqq 2F(1,1,1), \\ F(0,-1,2)+F(0,1,1)\geqq 3F(0,0,1). \end{gathered}\]
The only lattice points that might still lie on \(\mathfrak{F}\) are therefore those whose coordinates, apart from their order, give one of the following systems:
\[-1,1,2;\ 0,1,2;\ -1,1,1;\ 0,-1,1.\]

If \(F(-1,1,2)=1\), then by the expression for \(L\) in \Go{en-eq-1025-24}{(24)} we must have \(L=X\), and we can therefore choose \(S=L\) \NFolio{MK19}{344}and \(T=L\). We then get \(X_1=0\), \(X_2=0\), \(X_3=0\) from the equations above. The body \(\mathfrak{K}\) lies entirely in the region \(-1\leqq X\leqq 1\), and the lattice points in the bounding planes \(X=\pm 1\) remain in those planes during the variation. At the same time, a further lattice point on \(\mathfrak{F}\) in the plane \(X=0\) might be the point \(0,1,2\) or \(0,2,1\) or \(0,-1,1\). For this to happen we would have to have \(\varrho_2=1\), \(\varrho_2=0\), or \(\nu_2=0\), respectively, and could then choose \(M=R\), \(N=R\), or \(R=N\), respectively, so that the ensuing variation would not bring that lattice point into the interior of \(\mathfrak{K}\).

If \(F(-1,1,1)=1\), we again find \(L=X\), and exactly the same remarks apply.

If \(F(0,1,2)=1\), then necessarily \(N=-Y+Z\), and we can choose \(S=N\) and \(T=-N\) to achieve what we have in mind. At the same time, the lattice point \(-1,1,1\) might lie on \(\mathfrak{F}\) in the plane \(-Y+Z=0\), in which case we take this relation first and proceed as in the preceding case.

If \(F(0,-1,1)=1\), then \(\mu_3=0\), \(\nu_2=0\), and the section of \(\mathfrak{K}\) by the plane \(X=0\) is the quadrilateral with vertices \(0,\pm 1,\pm 1\). We can then choose \(R=N\), so that along with \(0,0,1\) and \(0,1,1\) the point \(0,-1,1\) also stays in the plane \(N=1\). If two points such as \(1,-1,0\) and \(-1,0,1\) are both on \(\mathfrak{F}\) at the same time, then \(L=X\), and we can proceed as before in the case \(F(-1,1,1)=1\).

33. Finally, we consider case III of 21. \Sp{The seven lattice points}
\[\begin{array}{ccccccc} \mathfrak{L}, & \mathfrak{M}, & \mathfrak{N}, & \mathfrak{R}, & \mathfrak{S}, & \mathfrak{T}, & \mathfrak{Q} \\ 1,0,0; & 0,1,0; & 0,0,1; & 0,1,1; & 1,0,1; & 1,1,0 & \text{ and } 1,1,1 \end{array}\]
\Sp{are to lie on \(\mathfrak{F}\).}

For the first 6 points we use the same notation as in 32, and let
\[\EqKey{en-eq-1035-26}Q\equiv\varkappa_1X+\varkappa_2Y+\varkappa_3Z=1\quad (\varkappa_1+\varkappa_2+\varkappa_3=1) \tag{26}\]
be the equation of a supporting plane to \(\mathfrak{K}\) through the point \(\mathfrak{Q}\). For those 7 lattice points the expression \(Q\) takes the values, respectively,
\[\varkappa_1,\ \varkappa_2,\ \varkappa_3,\ \varkappa_2+\varkappa_3,\ \varkappa_1+\varkappa_3,\ \varkappa_1+\varkappa_2,\ \varkappa_1+\varkappa_2+\varkappa_3=1,\]
so that \(\varkappa_1\), \(\varkappa_2\), \(\varkappa_3\) are all \(\geqq 0\) and \(\leqq 1\). Further, for the point \(\mathfrak{Q}\) the expression \(R=1-\varrho_1\), so we must now have \(0\leqq\varrho_1\leqq 1\), and likewise for \(\sigma_2\), \(\tau_3\).

\NFolio{MK19}{345}We now move the points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) to
\[1+\varepsilon X_1,\varepsilon Y_1,\varepsilon Z_1;\ \varepsilon X_2,1+\varepsilon Y_2,\varepsilon Z_2;\ \varepsilon X_3,\varepsilon Y_3,1+\varepsilon Z_3.\]
The points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{Q}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) are to stay in the respective supporting planes to \(\mathfrak{K}\), so for the systems \(X_i\), \(Y_i\), \(Z_i\) the relations
\[\EqKey{en-eq-1036-27}\begin{gathered} L_1=0,\quad M_2=0,\quad N_3=0,\quad Q_1+Q_2+Q_3=0, \\ R_2+R_3=0,\quad S_1+S_3=0,\quad T_1+T_2=0, \end{gathered} \tag{27}\]
are to hold. Provided that for sufficiently small absolute value of \(\varepsilon\) these variations carry no lattice point into the interior of \(\mathfrak{K}\), an argument like that in 32 shows \Sp{that for a minimum of \(\Delta\) the three equations}
\[\EqKey{en-eq-1036-28}\begin{aligned} X&=lL+sS+tT+qQ, \\ Y&=rR+mM+tT+qQ, \\ Z&=rR+sS+nN+qQ \end{aligned} \tag{28}\]
\Sp{must hold with some constants \(l\), \(m\), \(n\), \(q\), \(r\), \(s\), \(t\).} The stated condition is met at once if \(\mathfrak{F}\) contains no lattice points at all besides \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{Q}\), \(\mathfrak{R}\), \(\mathfrak{S}\), \(\mathfrak{T}\) and their opposite points. Otherwise it can at least always be met by a suitable choice of the expressions \(L\), \(M\), \(N\), \(Q\), \(R\), \(S\), \(T\).

Indeed, as the inequalities developed in 32 show, besides the points already considered there, the points \(1,2,3\); \(1,2,2\); \(1,1,2\) and the systems obtained from them by permuting the coordinates might now also come into consideration as lattice points on \(\mathfrak{F}\). Under the substitution
\[X^{*}=-X,\quad Y^{*}=Y-X,\quad Z^{*}=Z-X,\]
the systems of values \(X\), \(Y\), \(Z\) given by
\[\begin{gathered} 1,0,0;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ 1,0,1;\ 1,1,0;\ 1,1,1; \\ 1,2,3;\ 1,2,2;\ 1,1,2;\ -1,1,0;\ 0,-1,1 \end{gathered}\]
pass into the systems of values \(X^{*}\), \(Y^{*}\), \(Z^{*}\) given by
\[\begin{gathered} -1,-1,-1;\ 0,1,0;\ 0,0,1;\ 0,1,1;\ -1,-1,0;\ -1,0,-1;\ -1,0,0; \\ -1,1,2;\ -1,1,1;\ -1,0,1;\ 1,2,1;\ 0,-1,1 \end{gathered}.\]
The appearance on \(\mathfrak{F}\) of any of the lattice points just mentioned is dealt with in essentially the same way as the appearance in 32 of one of the points \(-1,1,2\); \(-1,1,1\); \(-1,0,1\).

\NFolio{MK19}{346}There is only one new possibility to consider: that two points such as \(1,-1,0\) and \(1,1,2\) are both on \(\mathfrak{F}\). For this we must have \(\lambda_2=0\), \(\mu_1=0\), \(\nu_1+\nu_2=1\), \(\varkappa_3=0\). We can in any event find a relation
\[l_0L+m_0M+n_0N=q_0Q\]
with coefficients \(l_0\), \(m_0\), \(n_0\), \(q_0\) that are not all zero. Since the roles of the pairs \(\mathfrak{L}\), \(\mathfrak{M}\) and \(\mathfrak{N}\), \(\mathfrak{Q}'\), as well as those of the members of each pair, can be interchanged here, we may assume that \(|l_0|\), \(|m_0|\), \(|n_0|\) are all \(\leqq|q_0|\). Using the points \(1,1,1\) and \(0,0,-1\), we get from the last equation
\[l_0(1-\lambda_3)+m_0(1-\mu_3)=q_0,\quad l_0\lambda_3+m_0\mu_3=n_0.\]
If \(\lambda_3=0\), we would get \(L=X\), a case we could deal with as in 32. We therefore take \(\lambda_3>0\) and likewise \(\mu_3>0\). The two equations then show that \(l_0\), \(m_0\), and hence \(n_0\) have the same sign as \(q_0\), and we arrange that \(l_0+m_0=n_0+q_0=1\). We can now choose
\[T=l_0L+m_0M=-n_0N+q_0Q. \tag{29}\]
Then \(T=1\) is indeed a supporting plane to \(\mathfrak{K}\) through the point \(\mathfrak{T}\), and for the variation in question equations \Go{en-eq-1036-27}{(27)} give
\[l_0L_2+m_0M_1=0,\quad -n_0(N_1+N_2+N_3)-q_0Q_3=0.\]
Thus neither \(L_2\) and \(M_1\) on the one hand, nor \(N_1+N_2+N_3\) and \(Q_3\) on the other, can have two nonzero values with the same sign. Now for the point \(1,-1,0\) the variation gives \(L=1-\varepsilon L_2\), \(-M=1-\varepsilon M_1\), so at least one of these two quantities remains \(\geqq 1\); and for the varied point \(1,1,2\) we get \(N=1+\varepsilon(N_1+N_2+N_3)\), \(Q=1+\varepsilon Q_3\), so at least one of these two quantities remains \(\geqq 1\).

\Head{\SecKey{16-s9}\HeadMark{16-h1039}{§ 9. Densest Packing of Tetrahedra}§ 9. Densest Packing of Tetrahedra.}
34. We now apply our results in particular to the densest packing of \Sp{tetrahedra} or of \Sp{octahedra}. Put
\[\varphi=-\xi+\eta+\zeta,\quad \chi=\xi-\eta+\zeta,\quad \psi=\xi+\eta-\zeta,\quad \omega=-\xi-\eta-\zeta\]
so that \NFolio{MK19}{347}\[\EqKey{en-eq-1040-30}\varphi+\chi+\psi+\omega=0. \tag{30}\]
The inequalities
\[\varphi\leqq\tfrac{1}{4},\quad \chi\leqq\tfrac{1}{4},\quad \psi\leqq\tfrac{1}{4},\quad \omega\leqq\tfrac{1}{4}\]
define the region of a tetrahedron. On the other hand, throughout this region \(\varphi\), \(\chi\), \(\psi\), \(\omega\) are always \(\geqq -\frac{3}{4}\). We now take this tetrahedron as our basic body \(K\). Its volume is \(J=\frac{1}{24}\). The corresponding body \(\frac{1}{2}(K+K')\) with a center admits arrangements in which the bodies about the various lattice points lie apart, and does so for precisely the same lattices \((\mathfrak{G})\) as \(K\). This body is then the octahedron
\[-\tfrac{1}{2}\leqq\varphi\leqq\tfrac{1}{2},\quad -\tfrac{1}{2}\leqq\chi\leqq\tfrac{1}{2},\quad -\tfrac{1}{2}\leqq\psi\leqq\tfrac{1}{2},\quad -\tfrac{1}{2}\leqq\omega\leqq\tfrac{1}{2}\]
we can combine these eight inequalities into the single condition
\[|\xi|+|\eta|+|\zeta|\leqq\tfrac{1}{2}.\]
The volume of this octahedron \(\frac{1}{2}(K+K')\) is \(\frac{1}{6}\). We now substitute
\[\xi=\alpha_1X+\alpha_2Y+\alpha_3Z,\quad \eta=\beta_1X+\beta_2Y+\beta_3Z,\quad \zeta=\gamma_1X+\gamma_2Y+\gamma_3Z\]
with the determinant of the three linear expressions \(\neq 0\), and ask for the minimum of the absolute value \(\Delta\) of this determinant when the origin is the only point of the entire number lattice in \(X\), \(Y\), \(Z\) that falls inside the octahedron \(\mathfrak{K}=K+K'\).

We apply the various rules of \Go{en-16-s8}{§ 8} in turn. Apart from the one exceptional case touched on at the end of 33., which, as we will see, does not arise here, we may always suppose that we have chosen faces of this octahedron for the 6 or 7 supporting planes of \(\mathfrak{K}\) to be introduced each time. We may therefore assume that each of the forms \(L\), \(M\), \(N\), \(\ldots\) coincides with one of the expressions \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\).

35. Let us deal first with a special case of the kind that came up in 32. Suppose the circumstances of case \Go{en-eq-983-II}{(II)} there hold, and let \(\omega=Z\). The section of \(\mathfrak{K}\) by the plane \(Z=0\) is then a hexagon with center \(O\) and with its diagonals parallel to its sides. On this hexagon lie the lattice points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{T}\) (\(1,0,0\); \(0,1,0\); \(1,1,0\)). We may assume that the expressions \(L\), \(M\), \(T\), taken in some order, coincide with \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), for if two of those points were to lie on one and the same side of the \NFolio{MK19}{348}hexagon, all three points would have to be vertices of the hexagon.

In view of the expressions \Go{en-eq-1025-24}{(24)}, equation \Go{en-eq-1040-30}{(30)} now gives \(\mu_1 = 1-\tau_1\), \(\lambda_2 = \tau_1\), and equations \Go{en-eq-1027-25}{(25)} then lead to \(\tau_1 = \frac{1}{2}\), so that the 3 lattice points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{T}\) and their opposite points are the midpoints of the sides of the hexagon. By varying \(\mathfrak{N}(0, 0, 1)\) continuously on the face \(Z = 1\), leaving \(\Delta\) unchanged, we can in particular arrive at the following expressions:
\[\begin{gathered} L = X-\frac{1}{2}Y-\frac{1}{2}Z, M = -\frac{1}{2}X+Y-\frac{1}{2}Z, T = \frac{1}{2}X+\frac{1}{2}Y, \\ N = R = S = Z; \end{gathered}\]
the face \(Z = 1\) of \(\mathfrak{K}\) then contains the five lattice points
\[-1, -1, 1; 0, 0, 1; 1, 1, 1; 1, 0, 1; 0, 1, 1.\]
If we now move \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) to
\[1+\varepsilon, \varepsilon, \varepsilon; -\varepsilon, 1-\varepsilon, -\varepsilon; -\varepsilon, -2\varepsilon, 1\]
taking \(\varepsilon\) \Sp{positive}, then for sufficiently small \(\varepsilon\) no lattice point enters the interior of \(\mathfrak{K}\) and \(\Delta\) becomes \(\Delta(1-\varepsilon^2)\). So we have no minimum of \(\Delta\) here.

36. Having disposed of this special case, we turn first to the circumstances of case \Go{en-eq-984-I}{(I)} in 31., where the points \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\); \(0, 1, -1\); \(-1, 0, 1\); \(1, -1, 0\) are to lie on \(\mathfrak{F}\) and \(-1, 1, 1\); \(1, -1, 1\); \(1, 1, -1\) outside \(\mathfrak{K}\).

Since the only possibilities for the 6 expressions \(L\), \(M\), \(N\), \(R\), \(S\), \(T\) in \Go{en-eq-1019-22}{(22)} are the four pairs \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\), we must be able to pick out either three of these expressions or two pairs of them that agree up to the factor \(\pm 1\).

The conditions on the coefficients in \Go{en-eq-1019-22}{(22)} rule out \(L = -M\). --- The assumption \(L = R\) leads to \(L = X+Y\). The section of \(\mathfrak{K}\) by the plane \(X+Y = 0\) is then a hexagon with only two pairs of lattice points on its boundary, represented by \(\mathfrak{N}\) and \(\mathfrak{T}\), and by varying either \(\mathfrak{N}\) alone or \(\mathfrak{T}\) alone we can reduce the value of \(\Delta\).

If we picture the tetrahedron formed by the vectors \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\); \(0, 1, -1\); \(-1, 0, 1\); \(1, -1, 0\) (Fig. 3 on the left in 19.) and notice how the roles of the individual vectors can be interchanged, it is clear from our last remarks that we can rule out equality altogether for any two of the expressions \(\pm L\), \(\ldots\) \(\pm T\) if the corresponding \NFolio{MK19}{349}systems \(\mathfrak{L}\), \(\mathfrak{L}'\), \(\ldots\) \(\mathfrak{T}\), \(\mathfrak{T}'\) represent two vectors in that tetrahedron that either meet head to tail at a vertex or lie on opposite edges. So we need discuss only the following assumptions:

1) \(L = M = N\). --- This gives \(L = X+Y+Z\). Suppose, say, that this expression \(= \omega\). The circumstances then correspond exactly to those of the case \(\omega = Z\), which we dealt with first in 35., and \(\Delta\) is not a minimum here.

2) \(L = M\), \(R = -S\). --- Here we find
\[L = X+Y+\lambda_3 Z, R = \varrho_2(X+Y)-(1-\varrho_2)Z.\]
From the third equation in \Go{en-eq-1022-23}{(23)},
\[Z = -rR+sS+nN\]
we then get either \(R = -Z\), a case we can dispose of much as in 35., or \(N\equiv 0 \Mod{X+Y, Z}\). In the latter case the determinant of \(L\), \(R\), \(N\) would be zero, whereas here we must take these forms to be three distinct expressions among \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\) if we are to avoid going back over cases already settled.

3) \(L = N\), \(R = -S\). --- Here we have
\[N = X+\nu_2 Y+Z, R = \varrho_2(X+Y)-(1-\varrho_2)Z\]
and the equation for \(Z\) just mentioned requires either \(N = X+Y+Z\) or \(R = -Z\), both cases we have already settled.

37. We turn next to the circumstances of case \Go{en-eq-983-II}{(II)} in 32., where the points \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\); \(0, 1, 1\); \(1, 0, 1\); \(1, 1, 0\) are to lie on \(\mathfrak{F}\) and \(1, 1, 1\) outside \(\mathfrak{K}\).

The conditions on the coefficients in the expressions \Go{en-eq-1025-24}{(24)} rule out \(L = M\). --- The assumption \(L = -M\) leads to \(L = X-Y\), and we can deal with it here in essentially the same way as with the special case we took up first in 35. --- Further, \(L = R\), \(L = -S\) and \(L = -T\) are all impossible. --- The assumption \(R = -S\) leads to \(R = -X+Y\).

Since the three pairs \(L\), \(R\); \(M\), \(S\); \(N\), \(T\) can exchange roles, only the following distinct cases now remain to be discussed. In treating each one we assume that the circumstances of all the preceding cases are excluded:

\NFolio{MK19}{350}1) \(R = S = N\). --- Here it follows that \(N = Z\), and this would be the case of 35.

2) \(R = S = T\). --- We then have \(R = \frac{1}{2}(X+Y+Z)\). The relations \Go{en-eq-1027-25}{(25)} lead to \(\lambda_2 = \lambda_3\), \(\mu_1 = \mu_3\), \(\nu_1 = \nu_2\). By \Go{en-eq-1040-30}{(30)} we must then have \(\pm L\pm M\pm N = R\), and this condition necessarily gives us the expressions
\[L = X-\frac{1}{4}Y-\frac{1}{4}Z, M = -\frac{1}{4}X+Y-\frac{1}{4}Z, N = -\frac{1}{4}X-\frac{1}{4}Y+Z.\]
If we now move the points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) to
\[1, \varepsilon, -\varepsilon; \varepsilon, 1, -\varepsilon; 0, 0, 1\]
then for \(\varepsilon\) sufficiently small in absolute value no lattice point enters the interior of \(\mathfrak{K}\), and \(\Delta\) becomes \(\Delta(1-\varepsilon^2)\). So we have no minimum of \(\Delta\) here.

3) \(R = -L\), \(S = -M\). --- We find
\[L = X-\lambda_2 Y-(1-\lambda_2)Z, M = -\mu_1 X+Y-(1-\mu_1)Z.\]
At the point \(1, 1, 1\) we have \(L = 0\), \(M = 0\) and must therefore have \(N\neq 0\), since \(L\), \(M\), \(N\) are three of the expressions \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\). Hence \(\nu_1+\nu_2<1\), and so \(N\) differs from \(-T\) as well. We must now have \(\pm L\pm M\pm N = T\). Since \(1, 1, 1\) does not lie in the interior of \(\mathfrak{K}\), this necessarily gives \(\nu_1 = 0\), \(\nu_2 = 0\), and so \(N = Z\).

4) \(R = -L\), \(S = N\). --- Here we find
\[-R = X-\lambda_2 Y-(1-\lambda_2)Z, N = -\nu_2 Y+Z\]
and the third equation in \Go{en-eq-1027-25}{(25)}
\[Z = rR+sS+nN\]
requires \(N = Z\).

5) \(R = M\), \(S = L\). --- We then have
\[M = -\mu_1 X+Y, L = X-\lambda_2 Y\]
and the first equation in \Go{en-eq-1027-25}{(25)}, \(X = lL+sS+tT\), would give \(L = X\) or \(T = \tau_1 X+(1-\tau_1)Y\). But in the latter case the determinant of \(L\), \(M\), \(T\) would be zero, whereas these forms are to represent three of the expressions \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\).

6) \(R = M\), \(S = N\). --- Here we would have
\[R = -\mu_1 X+Y, N = -\nu_2 Y+Z\]
\NFolio{MK19}{351}and the equation for \(Z\) mentioned in case 4) would require \(N = Z\) or \(R = Y\).

7) \(R = S\), \(T = N\). --- We then find
\[N = -\nu_1 X-(1-\nu_1)Y+Z, R = \varrho_2(X+Y)+(1-\varrho_2)Z, \varrho_2\leqq\frac{1}{2},\]
and the relation for \(Z\) now gives either \(R = Z\) or else \(N = -\frac{1}{2}X-\frac{1}{2}Y+Z\). In the latter case equations \Go{en-eq-1027-25}{(25)} and the relation \(\pm L\pm M\pm N = R\) lead us further to the expressions
\[\begin{gathered} L = X-\frac{1}{4}Y-\frac{1}{8}Z, M = -\frac{1}{4}X+Y-\frac{1}{8}Z, \\ R = S = \frac{1}{4}X+\frac{1}{4}Y+\frac{3}{4}Z. \end{gathered}\]
If we now move the points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\) to
\[1-\frac{1}{2}\varepsilon, -\frac{3}{2}\varepsilon, -\varepsilon; -\frac{3}{2}\varepsilon, 1-\frac{1}{2}\varepsilon, -\varepsilon; \varepsilon, \varepsilon, 1+\varepsilon\]
then for \(\varepsilon\) sufficiently small in absolute value no lattice point enters the interior of \(\mathfrak{K}\), and \(\Delta\) becomes \(\Delta(1-\varepsilon^2)\). So here \(\Delta\) is not a minimum.

8) \(R = S\), \(T = L\). --- Here we have
\[S = \varrho_2(X+Y)+(1-\varrho_2)Z, L = X-\lambda_3 Z\]
and \(X = lL+sS+tT\) necessarily gives \(L = X\) or \(S = Z\).

Thus in case \Go{en-eq-983-II}{(II)} too we have found no instance of a minimum of \(\Delta\).

38. Finally we turn to the circumstances of case (III) in 33., where the seven points \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\); \(0, 1, 1\); \(1, 0, 1\); \(1, 1, 0\); \(1, 1, 1\) are to lie on \(\mathfrak{F}\).

The assumption \(R = S\) would now, since here we have \(\varrho_1\) and \(\sigma_2\geqq 0\), give \(R = Z\). --- If we note further that the four points \(\mathfrak{L}\), \(\mathfrak{M}\), \(\mathfrak{N}\), \(\mathfrak{Q}'\) are entirely interchangeable in their roles, we can confine our discussion to the following assumptions and suppose in addition that \(L\), \(M\), \(N\), \(-Q\) are identical with \(\pm\varphi\), \(\pm\chi\), \(\pm\psi\), \(\pm\omega\):

1) \(L = -R\), \(M = -S\), \(N = -T\). --- At the point \(1, 1, 1\) we would find \(L = 0\) and likewise \(M = 0\), \(N = 0\), which is impossible.

2) \(L = S\), \(M = R\), \(N = -T\). --- Here we would have
\[L = X-\lambda_2 Y, M = -\mu_1 X+Y, N = -\nu_1 X-(1-\nu_1)Y+Z,\]
and \(\pm L\pm M\pm N = Q\) together with \Go{en-eq-1035-26}{(26)} necessarily gives \(Q = Z\).

\NFolio{MK19}{352}3) \(L = S\), \(M = T\), \(N = R\). --- In this case we find first of all
\[L = X-\lambda_2 Y, M = Y-\mu_3 Z, N = -\nu_1 X+Z.\]
If \(1, 0, -1\) lay on \(\mathfrak{F}\), we would necessarily have \(N = Z\). So the exceptional case discussed at the end of 33. does not arise here.

From \(\pm L\pm M\pm N = Q\) we get \((1-\nu_1)+(1-\lambda_2)+(1-\mu_3) = 1\). The relations \Go{en-eq-1036-28}{(28)} in 33. then give \(\lambda_2 = \mu_3 = \nu_1\). Thus we arrive here, in essence, at the following expressions for the forms \(\varphi\), \(\chi\), \(\psi\), \(\omega\):
\[\EqKey{en-eq-1068-31}\begin{gathered} \varphi = X-\frac{2}{3}Y, \chi = Y-\frac{2}{3}Z, \psi = -\frac{2}{3}X+Z, \\ \omega = -\frac{1}{3}X-\frac{1}{3}Y-\frac{1}{3}Z. \end{gathered}\tag{31}\]
With these expressions we have \(\Delta = \frac{1}{4}\left(1-\frac{8}{27}\right) = \frac{19}{108}\). That in this one remaining case \(\Delta\) must indeed be a minimum goes without saying and is easy to verify.

39. If we note further that in the expressions \Go{en-eq-1068-31}{(31)} for \(\varphi\), \(\chi\), \(\psi\), \(\omega\) the form \(\omega\) stands out by itself, and among the others the cyclic order \(\varphi\), \(\chi\), \(\psi\) stands out, we can at last state the result:

\Sp{Given infinitely many tetrahedra (octahedra), all congruent to and oriented parallel to one of their number, the tetrahedron}
\[-\xi+\eta+\zeta\leqq\frac{1}{4}, \xi-\eta+\zeta\leqq\frac{1}{4}, \xi+\eta-\zeta\leqq\frac{1}{4}, -\xi-\eta-\zeta\leqq\frac{1}{4}\]
\Sp{(the octahedron}
\[|\xi|+|\eta|+|\zeta|\leqq\frac{1}{2}),\]
\Sp{we can arrange them in a densest lattice packing in eight ways. To get these packings, take either \(\pm\xi\), \(\pm\eta\), \(\pm\zeta\) or \(\pm\xi\), \(\pm\zeta\), \(\pm\eta\), choose the signs in any way that makes their product \(+1\), and set the three expressions equal to}
\[-\frac{2}{6}X+\frac{3}{6}Y+\frac{1}{6}Z, \frac{1}{6}X-\frac{2}{6}Y+\frac{3}{6}Z, \frac{3}{6}X+\frac{1}{6}Y-\frac{2}{6}Z\]
\Sp{in that order, taking the points of the number lattice in \(X\), \(Y\), \(Z\) for the centers of gravity of the bodies. The space occupied by the tetrahedra (octahedra), the space they leave} \NFolio{MK19}{353}\Sp{free, and the whole of infinite space are then in the ratio}
\[\frac{1}{24}\left(\frac{1}{6}\right):\frac{29}{216}\left(\frac{1}{108}\right):\frac{19}{108}.\]

For the case of the densest packing of tetrahedra or octahedra characterized by the expressions \Go{en-eq-1068-31}{(31)}, Fig. 6 shows the positions of the lattice points in the half of the net formed by the faces \(\varphi = 1\), \(\chi = 1\), \(\psi = 1\), \(\omega = -1\) of the octahedron \(\mathfrak{K}\).

\Figs{\OneFig{MK19_353.6}{6}}
40. We can also put this theorem in the following purely arithmetical dress:

\Sp{If \(\xi\), \(\eta\), \(\zeta\) are three linear forms in the variables \(x\), \(y\), \(z\) with arbitrary real coefficients and a nonzero determinant of absolute value \(\Delta\), we can always find integral values of \(x\), \(y\), \(z\), not all zero, such that}
\[|\xi|+|\eta|+|\zeta|\]
\Sp{and hence the absolute value of each of the four expressions}
\[-\xi+\eta+\zeta, \xi-\eta+\zeta, \xi+\eta-\zeta, -\xi-\eta-\zeta\]
\Sp{is \(\leqq\sqrt[3]{\frac{108}{19}\Delta}\).}

Here we can replace the sign \(\leqq\) by \(<\) unless \(\xi\), \(\eta\), \(\zeta\) are of just the kind for which \(\pm\xi\), \(\pm\eta\), \(\pm\zeta\), with some choice of signs and in some order, can be transformed by an integral linear substitution of determinant \(\pm 1\) into the expressions
\[-\frac{2}{6}X+\frac{3}{6}Y+\frac{1}{6}Z, \frac{1}{6}X-\frac{2}{6}Y+\frac{3}{6}Z, \frac{3}{6}X+\frac{1}{6}Y-\frac{2}{6}Z.\]

41. Let \(\xi\), \(\eta\), \(\zeta\) again be three linear forms in \(x\), \(y\), \(z\) with arbitrary real coefficients and a nonzero determinant of absolute value \(\Delta\). If we put
\[\omega_1 = \xi+\zeta, \omega_2 = -\xi+\zeta, \omega_3 = \eta-\zeta, \omega_4 = -\eta-\zeta\]
\NFolio{MK19}{354}we get
\[\omega_1+\omega_2+\omega_3+\omega_4 = 0.\]
Applying the theorem of 40. to these four expressions \(\omega_1\), \(\omega_2\), \(\omega_3\), \(\omega_4\) shows that we can always find integral values of \(x\), \(y\), \(z\) different from \(0, 0, 0\) for which
\[|\xi|+|\zeta|, |\eta|+|\zeta|\]
are both \(\leqq\sqrt[3]{\frac{54}{19}\Delta}\).

With the help of the inequalities
\[\frac{|\xi^2\zeta|}{4}\leqq\left(\frac{2\left|\frac{\xi}{2}\right|+|\zeta|}{3}\right)^3, \frac{|\eta^2\zeta|}{4}\leqq\left(\frac{2\left|\frac{\eta}{2}\right|+|\zeta|}{3}\right)^3\]
it follows further that
\[|\xi^2\zeta|\leqq\frac{8}{19}\Delta, |\eta^2\zeta|\leqq\frac{8}{19}\Delta.\]

We note also that in the limiting case, the only one in which the sign \(=\) was needed in the last theorem, we can always choose the system \(x\), \(y\), \(z\) here so that neither \(\xi = \pm 2\zeta\) nor \(\eta = \pm 2\zeta\) holds, and this makes the sign \(=\) unnecessary in these further inequalities.

If we apply the result in particular to the expressions
\[\xi = x-az, \eta = y-bz, \zeta = \frac{z}{t}\]
where \(a\), \(b\) are any two real quantities and \(t\) is a positive parameter \(\left(>\frac{54}{19}\right)\), we come to the theorem:

\Sp{Given any two real quantities \(a\), \(b\), we can always find integers \(x\), \(y\), \(z\) such that \(z>0\), both \(|x-az|\) and \(|y-bz|\) are arbitrarily small, and at the same time the inequalities}
\[\left|\frac{x}{z}-a\right|<\sqrt{\frac{8}{19}}\cdot\frac{1}{z^{\frac{3}{2}}}, \left|\frac{y}{z}-b\right|<\sqrt{\frac{8}{19}}\cdot\frac{1}{z^{\frac{3}{2}}}\]
\Sp{hold.}

The constant \(\sqrt{\frac{8}{19}}\) is \(= 0{.}648\ldots\).

\NFolio{MK19}{355}\Head{\SecKey{16-s10}\HeadMark{16-h1082}{§ 10. A Note on a Paper by Lord Kelvin}§ 10. A Note on a Paper by Lord Kelvin.}
42. In the Baltimore lectures, appendix H, p. 618 ff., \Sp{Lord Kelvin} treats the densest lattice packings of congruent convex bodies oriented parallel to one another and starts from the assumption \Sp{that a densest packing contains four bodies each of which touches the other three.} This does in fact happen in case \Go{en-eq-984-I}{(I)} (cf. 21., for spheres, for example) with the bodies packed about the four points \(0, 0, 0\); \(1, 0, 0\); \(0, 1, 0\); \(0, 0, 1\), and in case (III) (for octahedra, for example) with the bodies about the four points \(0, 0, 0\); \(1, 0, 0\); \(1, 1, 0\); \(1, 1, 1\). But the assumption does not hold in case \Go{en-eq-983-II}{(II)}.

This case \Go{en-eq-983-II}{(II)} occurs, for example, when we take as basic body the polyhedron bounded by the 12 planes
\[\begin{aligned} X-\delta Y-\delta Z &= \pm\frac{1}{2}, \\ -\delta X+Y-\delta Z &= \pm\frac{1}{2}, \\ -\delta X-\delta Y+Z &= \pm\frac{1}{2}, \\ \varepsilon X+\frac{1}{2}Y+\frac{1}{2}Z &= \pm\frac{1}{2}, \\ \frac{1}{2}X+\varepsilon Y+\frac{1}{2}Z &= \pm\frac{1}{2}, \\ \frac{1}{2}X+\frac{1}{2}Y+\varepsilon Z &= \pm\frac{1}{2} \end{aligned}\]
where \(0<\delta<\frac{1}{2}\) and \(0<\varepsilon<\frac{1}{2}\). For sufficiently small values of \(\delta\) and of \(\varepsilon\) it is easy to see that translating this polyhedron from the origin to every point with integral coordinates \(X\), \(Y\), \(Z\) gives a system of bodies in a densest lattice packing.

\selectlanguage{english}\frenchspacing
\UnitStart{17}{No. 17}{17. On the geometry of numbers (1905)}
\Source{\emph{Verh.\ dritten Internat.\ Math.-Kongr.\ Heidelberg} 1904 (1905), pp.~164--173. English in part: \href{https://archive.org/details/developmentofmin00hanc}{H.~Hancock (1939)}, pp.~32--34 and 451--452.}
\PaperTitle{\NFolio{MK20}{164}On the Geometry of Numbers.}
\Center{(With figures for projection on a double plate.)}
\Center{By}
\Center{H. \Name{Minkowski} of Göttingen.}
I should like to try to give a brief account here of a distinctive chapter of the theory of numbers, a chapter with many applications, which \Sp{Charles Hermite} once spoke of as the ``introduction des variables continues dans la théorie des nombres''\Qm{13}\Qt{13}{``introduction of continuous variables into the theory of numbers''}. Some of its more prominent problems concern estimating the least absolute values of continuously varying expressions for integral values of the variables.

Most of the facts in this field can be represented geometrically, and this circumstance has played so decisive a part in the recent advances here that I have gone so far as to call the whole field the \Sp{geometry of numbers}.

(Fig. 1.) The first figure illustrates for the plane the theorem that may rightly be called the \Sp{fundamental theorem} of the geometry of numbers, for it comes into play in almost every investigation in this field.

\PlateHead{1}{Number lattice and convex curves.}{reconstruction}
\Figs{\OneFig{MK20_plate.1}{}}
\begin{gather*}
f(x, y)\colon\\
\EqKey{en-eq-900001-1}f(x, y)>0,\quad x, y\neq 0, 0;\quad f(0, 0)=0,\tag{1}\\
\EqKey{en-eq-900001-2}f(tx, ty)=tf(x, y),\quad t>0,\tag{2}\\
\EqKey{en-eq-900001-3}f(-x, -y)=f(x, y),\tag{3}\\
\EqKey{en-eq-900001-4}f(x_1, y_1)+f(x_2, y_2)\geqq f(x_1+x_2, y_1+y_2),\tag{4}\\
f(x, y)\leqq 1,\quad \iint dx\,dy=J;\tag{5}\\
f(x, y)\leqq\frac{2}{\sqrt{J}}.\tag{6}
\end{gather*}

Let us imagine that we have introduced any system of parallel coordinates \(x\), \(y\) in the plane. We are still free to choose the unit of length on each axis as we please. The points with integral coordinates \(x\), \(y\) form the \Sp{number lattice} in \(x\), \(y\). We can support this lattice in many ways by a framework of congruent homothetic parallelograms covering the plane without gaps and having the lattice points as their vertices. When the plane is covered completely and just once, each lattice point thus has, so to speak, a corresponding domain of area \(\int\int dx\,dy = 1\).

Now let us imagine any closed convex curve \NFolio{MK20}{165}with a center at the origin. It may have straight stretches too. We dilate the domain it encloses about the origin (or contract it) in the same ratio in all directions until we have a homothetic figure, that is, one similar and similarly placed, the one outlined in green, with the origin as the only lattice point in its interior but with at least one more lattice point on its boundary. If we now contract this green figure about the origin in the ratio \(1:2\) and construct the corresponding domain about every other lattice point, we clearly get domains no two of which penetrate one another. Now when the plane is covered without gaps, the average area per lattice point is \(= 1\). Hence the area of such a domain outlined in red must be \(<1\), or else \(= 1\) if these red domains too fill the plane without gaps. The domain enclosed by the green curve therefore has area \(\leqq 4\). Finally, if we expand it to a homothetic domain of area exactly 4, we come to the fundamental theorem:

\Sp{A convex domain with its center at the origin and area 4 always contains at least one more lattice point.}

The formulas in the figure give the analytic expression of this theorem. If a function \(f(x, y)\) satisfies conditions \Go{en-eq-900001-1}{(1)}---\Go{en-eq-900001-4}{(4)} and \(J\) is the area of the domain \(f\leqq 1\), we can always find integers \(x\), \(y\), not both zero, for which we have \(f\leqq 2J^{-\frac{1}{2}}\). \Go{en-eq-900001-1}{(1)} says that \(f\) is positive definite, \Go{en-eq-900001-2}{(2)} that it is homogeneous of degree one, \Go{en-eq-900001-3}{(3)} that the domain \(f\leqq 1\) has a center, and if we define the \Sp{length} of the segment joining two points with relative coordinates \(x\), \(y\) by \(f(x, y)\), then \Go{en-eq-900001-4}{(4)} says that in a triangle the sum of the lengths of two sides must never be less than the length of the third.

(Fig. 2.) The next figure illustrates a particularly fine application of this theorem. As you know, ordinary continued fraction expansions are simpler for functions of one variable than for real quantities. A function \(f(z)\) that has a pole at \(z = \infty\) can be expanded in a continued fraction \Go{en-eq-900002-1}{(1)} in which \(F_0(z)\) and the denominators \(F_1(z)\), \(F_2(z)\), \(\cdots\) are polynomials. We can characterize the convergents of this continued fraction at the outset, without first having to find them one by one from the expansion. Every quotient \(P(z)/Q(z)\) of two \NFolio{MK20}{166}coprime polynomials occurs here as a convergent if the expression \Go{en-eq-900002-2}{(2)}, expanded in descending powers of \(z\), begins with a power whose exponent is negative. Although the analogy between the properties of polynomials and those of integers goes very far indeed, there seemed to be no counterpart in arithmetic to the theorem just mentioned. We find that counterpart in the fact that for any real quantity \(a\) all the fractions \(x/y\) in lowest terms that satisfy the inequality \Go{en-eq-900002-3}{(3)}, for which, then, \((x-ay)y\) lies between the limits \(-\frac{1}{2}\) and \(\frac{1}{2}\), arrange themselves as the convergents of a certain continued fraction expansion \Go{en-eq-900002-4}{(4)} with integral \(g_0\) and with \(g_1\), \(g_2\), \(\cdots\) all positive integers.\Fn{As the statement stands here, \(a\) must not happen to be half an odd integer.}

\PlateHead{2}{Diagonal chains.}{reconstruction}
\Figs{\OneFig{MK20_plate.2}{}}
\begin{gather*}
\begin{aligned}\EqKey{en-eq-900002-1}f(z)&=c_mz^m+\cdots+c_0+\frac{c_1}{z}+\frac{c_2}{z^2}+\cdots\\
&=F_0(z)-\cfrac{1}{F_1(z)-\cfrac{1}{F_2(z)-\cdots}};\end{aligned}\tag{1}\\
\EqKey{en-eq-900002-2}\bigl(P(z)-f(z)Q(z)\bigr)Q(z).\tag{2}\\
\EqKey{en-eq-900002-3}\left|\frac{x}{y}-a\right|<\frac{1}{2y^2},\tag{3}\\
\EqKey{en-eq-900002-4}a=g_0-\cfrac{\pm1}{g_1-\cfrac{\pm1}{g_2-\cdots}}\tag{4}\\
\xi=\alpha x+\beta y,\quad \eta=\gamma x+\delta y,\quad \alpha\delta-\beta\gamma=1;\tag{5}\\
-\tfrac12<\xi\eta<\tfrac12.\tag{6}
\end{gather*}

To consider a somewhat more general situation, let \(\xi\), \(\eta\) be two binary linear forms in \(x\), \(y\) with arbitrary real coefficients and determinant \(= 1\) (in the special case we would take \(\xi = x-ay\), \(\eta = y\)). There is then \Sp{a connection, very easy to picture, between all the possible solutions of the inequality \(|\xi\eta|<\frac{1}{2}\) in integers \(x\), \(y\) with no common divisor.}\Fn{We assume here that \(\xi\eta\) does not happen to be arithmetically equivalent to the form \(\frac{1}{2}(X^2-Y^2)\).} We draw the straight lines \(\xi = 0\), \(\eta = 0\), say at right angles to one another, and the two hyperbolas \(\xi\eta = \frac{1}{2}\) and \(\xi\eta = -\frac{1}{2}\). We draw any tangent to the branch of the hyperbola in the first \(\xi\), \(\eta\)-quadrant and construct its reflections in the three other quadrants, so that we get a parallelogram of tangents with diagonals \(\xi = 0\), \(\eta = 0\). Now such a parallelogram always contains at least one primitive solution (that is, one consisting of relatively prime integers \(x, y\neq 0, 0\)) of the inequality \(|\xi\eta|<\frac{1}{2}\), and it contains at most two distinct such solutions, in which case the determinant formed from the coordinates \(x\), \(y\) of these solutions is always \(\pm 1\). We do not count two opposite systems \(x\), \(y\) and \(-x\), \(-y\) as distinct here. Conversely, for every primitive solution \(x\), \(y\) there is a shape of this parallelogram of tangents in which it contains only this solution (and \(-x\), \(-y\)), and on the other hand, unless \(\xi = 0\) for this solution, there is also a shape in which it contains this solution and in addition a second primitive solution with smaller \(|\xi|\). If we now deform the parallelogram of tangents continuously by letting the tangents slide along the respective branches of the hyperbolas, we get alternately the shapes drawn in red and green, with one and with two primitive solutions, and there \NFolio{MK20}{167}emerges the whole set of primitive solutions of the Diophantine inequality \(|\xi\eta|<\frac{1}{2}\), in order of decreasing \(|\xi|\) (and increasing \(|\eta|\)) --- \Sp{the diagonal chain belonging to the forms \(\xi\), \(\eta\)}.

(Fig. 3.) \Sp{Chebyshev} was probably the first to take up inhomogeneous Diophantine inequalities and to develop a theorem of the following kind about them: Given any two real quantities \(a\), \(b\), we can always find integers \(x\), \(y\) for which the inequality \Go{en-eq-900003-1}{(1)} holds. In place of the factor \(\frac{1}{4}\) on the right Chebyshev has a somewhat less favorable constant here. The conclusions that take us furthest in this direction grow out of the drawings that follow:

\PlateHead{3}{Inhomogeneous linear expressions.}{reconstruction}
\Figs{\OneFig{MK20_plate.3a}{}}
\Figs{\OneFig{MK20_plate.3b}{}}
\begin{gather*}
\EqKey{en-eq-900003-1}|x-ay-b|<\frac{1}{4|y|}.\tag{1}\\
\xi=\alpha x+\beta y,\quad \eta=\gamma x+\delta y,\quad \alpha\delta-\beta\gamma=1;\tag{2}\\
\EqKey{en-eq-900003-3}|(\xi-\xi_0)(\eta-\eta_0)|<\frac14.\tag{3}
\end{gather*}

Let \(\xi\), \(\eta\) again stand for two linear forms in \(x\), \(y\) with arbitrary real coefficients and determinant \(= 1\). With the help of two consecutive terms of the diagonal chain belonging to \(\xi\), \(\eta\) discussed a moment ago, we can construct a system of corresponding parallelograms centered at the individual lattice points, the red parallelograms, with diagonals parallel to the lines \(\xi = 0\), \(\eta = 0\). No two penetrate one another, yet each adjoins four others (six or eight when the plane is covered without gaps). There are still two possibilities here, shown in the upper and lower drawings. Either each side of a parallelogram meets one neighbor, or only two sides meet neighbors, two on each side. Now the red parallelograms still leave gaps between them (in general). We dilate them about their centers into homothetic parallelograms in just the ratio that makes each grow more than halfway across the adjoining gaps. This gives us the parallelograms drawn in green, which now cover the whole plane, in part several times over. It turns out that the new regions cover no part of the plane more than twice, and consequently the area \(\int\int dx\,dy\) of a green parallelogram is \(\leqq 2\). This fact leads to the following theorem:

\Sp{Given any two real values \(\xi_0\), \(\eta_0\), we can always find integers \(x\), \(y\) such that the inequality \Go{en-eq-900003-3}{(3)} holds.} The theorem stated a moment ago about the expression \(x-ay-b\) is only a special case of this more general assertion.~---

The arithmetical fundamental theorem on convex figures extends readily to space and to manifolds of any dimension. One of the most valuable applications \NFolio{MK20}{168}of the theorem gives simple proofs of \Sp{Dirichlet}'s theorems on units in algebraic number fields.

For the parallelepipedal point lattice in space formed by the integral systems of 3 variables \(x\), \(y\), \(z\) we thus have the theorem: \Sp{A convex body with its center at the origin and volume \(\int\int\int dx\,dy\,dz\geqq 8\) always contains at least one more lattice point.}

On this theorem we base genuinely useful \Sp{methods for finding all the units in a given cubic number field.}

(Fig. 4.) Suppose first we have a real cubic field of \Sp{negative} discriminant, so that the two conjugate fields are complex conjugates of one another. There is then in the field a uniquely determined positive fundamental unit of smallest possible absolute value \(>1\). The upper drawing in Fig. 4 will make clear how to find this unit. Let \(\xi\) be a basis form of the given field and \(\eta\), \(\zeta\) the conjugate forms in the conjugate fields. If \(\lambda\), \(\mu\) are positive parameters, the equations \(\xi = \pm\lambda\) give us two planes and \(|\eta| = \mu\) an elliptic cylindrical surface. We can choose the two parameters \(\lambda\), \(\mu\) so that the bounded cylindrical region \Go{en-eq-900004-1}{(1)} (the red cylinder in the figure) has both a lattice point \(A\) on one base and a lattice point \(B\) on the lateral surface (and of course at the same time the lattice points \(A'\), \(B'\) diametrically opposite them across the origin). Now we need a new lattice point \(C\), so that later we can read off from the coordinates of \(A\), \(B\), \(C\) a linear substitution useful here. We vary the elliptic cylinder \Go{en-eq-900004-1}{(1)} itself, holding fixed in the two bases the parallel diameters whose plane passes through \(B\), \(B'\), but dilating the diameters conjugate to them and expanding the whole cylindrical region accordingly until we see a new lattice point \(C\) appear on its lateral surface. In this state (with the rims drawn in black) we call the cylinder \Sp{extreme}. We find that the determinant formed from the coordinates of \(A\), \(B\), \(C\) equals \(\pm 1\) unless in special circumstances it is zero. From any extreme cylinder we can now pass to a neighboring narrower extreme cylinder. We contract the original bases homothetically toward the axis until their rims pass through \(A\), \(A'\), bringing these points onto the lateral surface. We can then, without letting lattice points enter the interior of the cylinder, \NFolio{MK20}{169}lengthen it, moving the bases away from the origin parallel to their initial positions until they again meet lattice points \(D\), \(D'\), and from this further stage we can make an extreme cylinder as before. Thus there is a definite \Sp{chain of extreme cylinders}, and a study of the lattice points that appear on their bases leads us with certainty to the fundamental unit of the given cubic number field.~---

\PlateHead{4}{Chain algorithms for three linear forms.}{reconstruction}
\noindent\begin{minipage}[c]{.21\linewidth}\centering\OneFig{MK20_plate.4a}{}\end{minipage}\hfill\begin{minipage}[c]{.77\linewidth}
{\centering 1°\enspace One real, two complex conjugate forms:\par}
\begin{gather*}
\left\{\begin{gathered}\xi=\alpha x+\beta y+\gamma z,\\ \eta=(\alpha'+i\alpha'')x+(\beta'+i\beta'')y+(\gamma'+i\gamma'')z,\\ \zeta=(\alpha'-i\alpha'')x+(\beta'-i\beta'')y+(\gamma'-i\gamma'')z;\end{gathered}\right.\\
\EqKey{en-eq-900004-1}-\lambda\leqq\xi\leqq\lambda,\quad |\eta|\leqq\mu.\tag{1}
\end{gather*}
\end{minipage}\par\medskip
\Needspace{42mm}{\centering 2°\enspace Three real forms:\par}
\begin{gather*}
\begin{aligned}\xi&=\alpha x+\beta y+\gamma z,\\ \eta&=\alpha'x+\beta'y+\gamma'z,\\ \zeta&=\alpha''x+\beta''y+\gamma''z,\end{aligned}\qquad\text{Det.}\gtrless 0;\\
|\xi|,\ |\eta|,\ |\zeta|\leqq\sqrt[3]{|\text{Det.}|}.\tag{2}
\end{gather*}
\Figs{\begin{tabular}[t]{@{}c@{}}\LineKey{en-eq-900004-I}I\\[4pt]\OneFig{MK20_plate.4I}{}\\[7pt]\(A+B+C\)\\[1pt]{\small\begin{tabular}[t]{@{}c@{}}not in the interior of the\\parallelepiped;\end{tabular}}\end{tabular}\FigGap \begin{tabular}[t]{@{}c@{}}\LineKey{en-eq-900004-II}II\\[4pt]\OneFig{MK20_plate.4II}{}\\[7pt]\(A+B\) and \(A+B-C\)\\[1pt]{\small\begin{tabular}[t]{@{}c@{}}not in the interior;\end{tabular}}\end{tabular}\FigGap \begin{tabular}[t]{@{}c@{}}\LineKey{en-eq-900004-III}III\\[4pt]\OneFig{MK20_plate.4III}{}\\[7pt]\(A+B+C=0.\)\end{tabular}}

The general theorem on convex bodies, applied to parallelepipeds, leads to the corollary: \Sp{If \(\xi\), \(\eta\), \(\zeta\) are any three linear forms in \(x\), \(y\), \(z\) with arbitrary real coefficients and determinant \(\pm\Delta\), where \(\Delta>0\), we can always find integers for the variables \(x\), \(y\), \(z\), not all zero, such that the absolute values of all three forms are \(\leqq\sqrt[3]{\Delta}\).}

Now let us take a cubic field of \Sp{positive} discriminant, whose conjugate fields are therefore all real, and suppose we want to find all the units in the field. Let \(\xi\), \(\eta\), \(\zeta\) be conjugate basis forms in the field and its two conjugate fields. We then consider all the ``extreme'' parallelepipeds with center at the origin and faces parallel to the planes \(\xi = 0\), \(\eta = 0\), \(\zeta = 0\) that contain no point of the entire lattice but the origin in their interior, yet have a lattice point of their own on each face. There are infinitely many parallelepipeds of this kind here. They are linked together in a definite chain, and once we know it we can be sure of finding all the units in the given number field. A simple algorithm takes us from an extreme parallelepiped to its neighbors in the chain. It depends above all on how the lattice points on the faces of the parallelepiped lie relative to the midlines of the faces. In this respect there are essentially three possibilities, shown in the figures \Go{en-eq-900004-I}{(I)}, \Go{en-eq-900004-II}{(II)}, \Go{en-eq-900004-III}{(III)}. In cases \Go{en-eq-900004-I}{(I)} and \Go{en-eq-900004-II}{(II)} the determinant formed from the coordinates of \(A\), \(B\), \(C\) proves to be 1. In case \Go{en-eq-900004-III}{(III)} it is zero, and the center of gravity of the triangle \(ABC\) falls at the origin.

(Fig. 5.) I single out one more attractive problem, which also has a place in the theory of crystal structure:

\Sp{Let us imagine that we are given any basic body in space. Let infinitely many bodies congruent to it and oriented parallel to it} \NFolio{MK20}{170}\Sp{be so arranged that their centers of gravity form a parallelepipedal system of points and no two bodies penetrate one another. Under what circumstances do the bodies fit together as closely as is at all possible,} that is, when is the volume of the gaps between them reduced to a minimum?

When the basic body is an \Sp{octahedron}, Fig. 5 gives the solution of the problem. In the densest lattice packing in question every single octahedron must touch fourteen neighbors in a definite way. Here we see half the net of one of the octahedra unfolded in a plane, with the 7 centrally symmetric patches where the octahedron meets its neighbors marked on the four faces (half of each outline in red). In this case of densest packing the ratio of the minimum volume left in the gaps between the octahedra to the volume occupied by the octahedra is \(1:18\). This result admits of the following purely arithmetical formulation:

\PlateHead{5}{Densest packing of octahedra.}{reconstruction}
\Figs{\OneFig{MK20_plate.5}{}}
\begin{gather*}
\begin{gathered}\varphi=-\xi+\eta+\zeta,\quad \chi=\xi-\eta+\zeta,\quad \psi=\xi+\eta-\zeta,\\ \omega=-\xi-\eta-\zeta,\end{gathered}\\
\varphi+\chi+\psi+\omega=0,\quad \text{Det.}(\xi, \eta, \zeta)=\Delta;\tag{1}\\
\EqKey{en-eq-900005-2}|\varphi|,\ |\chi|,\ |\psi|,\ |\omega|\leqq\sqrt[3]{\frac{108}{19}\Delta}.\tag{2}\\
\EqKey{en-eq-900005-3}\pm(x-az)\pm\frac{z}{t}=1,\quad \pm(y-bz)\pm\frac{z}{t}=1;\tag{3}\\
\EqKey{en-eq-900005-4}\left|\frac{x}{z}-a\right|,\ \left|\frac{y}{z}-b\right|<\sqrt{\frac{8}{19}}\,\frac{1}{z^{\frac32}},\quad\left(\sqrt{\frac{8}{19}}=0.648\ldots\right)\tag{4}
\end{gather*}

\Sp{If \(\varphi\), \(\chi\), \(\psi\), \(\omega\) are any four linear forms in \(x\), \(y\), \(z\) with arbitrary real coefficients, the sum of the forms being identically zero and any three of them having determinant \(\pm 4\Delta(\Delta>0)\), we can always find integers \(x\), \(y\), \(z\), not all zero, such that the inequalities \Go{en-eq-900005-2}{(2)} hold.}

We make one more noteworthy application of this result. Let \(a\), \(b\) be any two real quantities and \(t\) a positive parameter. The 8 planes \Go{en-eq-900005-3}{(3)} then determine an octahedron. Since we can moreover take \(t\) as large as we please, we have this corollary:

\Sp{We can always approximate any two real quantities \(a\), \(b\) as closely as we please by fractions \(x/z\) and \(y/z\) with the same denominator and at the same time in such a way that the inequalities \Go{en-eq-900005-4}{(4)} hold.}

(Fig. 6.) We now raise the question: How do the theorems on the approximation of a real quantity by numbers of the natural domain of rationality carry over to the domain of complex quantities? Here we naturally look first for approximations in the number field of the third or the fourth root of unity. In the field of the third root of unity things are much simpler and the theorems turn out very much like those for real quantities. Here I will touch only on the more involved relations in the \Sp{field of the fourth root of unity}.

Let \(\xi\), \(\eta\) be two linear forms in the two complex variables \(x+ix'\), \(y+iy'\) with arbitrary complex coefficients and determinant \NFolio{MK20}{171}\(\Delta\neq 0\). We direct our attention to those ``extreme'' pairs of numbers \(x+ix', y+iy'\neq 0, 0\) in the number field of \(i\) for which we can give no pair of numbers of the same kind that makes both \(|\xi|\) and \(|\eta|\) smaller. We can multiply the two numbers of a pair by one and the same unit \(-1\), \(\pm i\). Here we do not count the resulting associated pair as distinct from the original one. We can now arrange all the extreme pairs in a chain in order of magnitude of \(|\xi|\) (and at the same time of \(|\eta|\)). It is easy to characterize two neighboring pairs of the chain together a priori. In fact, the corresponding determinant \Go{en-eq-900006-2}{(2)} is either (\(A\)) a unit \(\pm 1\), \(\pm i\) or (\(B\)) equal to \((1+i)\) times a unit. We use these two pairs as the columns of the matrix of a substitution to be applied to \(\xi\), \(\eta\) and so get for \(\xi\), \(\eta\) the expressions \Go{en-eq-900006-3}{(3)}, in which \(|\varrho|\), \(|\sigma|\) are both \(\leqq 1\). By replacing the second pair by an associated pair and, if need be, changing \(i\) to \(-i\) as well, we can bring \(\varrho\) into the octant of the unit circle marked in red in the drawings (or \(1/\varrho\) into the conjugate octant outside this circle). We must now distinguish cases (\(A\)) and (\(B\)). The larger drawing refers to the first, the smaller to the second. In case (\(A\)) certain circles of radius 1 or \(\frac{1}{\sqrt{2}}\) divide that octant into five pieces, numbered consecutively I---V in the figure. Whenever \(\varrho\) falls in a particular one of these, \(\sigma\) can fall only in those pieces of the unit circle outlined in green that bear the very same number. The absolute value of the determinant \(|1-\varrho\sigma|\) is least when \(\varrho\), \(\sigma\) correspond to the acute corners of the figure marked with little crosses. In case (\(B\)), \(\varrho\) can fall only in the red region (I) and \(\sigma\) then only in the green region (I). The most important result we draw from this is the following:

\PlateHead{6}{Linear forms in the field of \(\sqrt[4]{1}\).}{reconstruction}
\Figs{\OneFig{MK20_plate.6A}{}\FigGap \OneFig{MK20_plate.6B}{}}
\begin{gather*}
\begin{gathered}\xi=(\alpha+i\alpha')(x+ix')+(\beta+i\beta')(y+iy'),\\ \eta=(\gamma+i\gamma')(x+ix')+(\delta+i\delta')(y+iy'),\end{gathered}\quad \text{Det.}(\xi, \eta)=\Delta;\tag{1}\\
\EqKey{en-eq-900006-2}\begin{vmatrix}x_1+ix_1' & x_2+ix_2'\\ y_1+iy_1' & y_2+iy_2'\end{vmatrix},\tag{2}\\
\EqKey{en-eq-900006-3}\begin{gathered}\xi=\lambda e^{i\varphi}\bigl(X+iX'+\varrho(Y+iY')\bigr),\\ \eta=\mu e^{i\psi}\bigl(\sigma(X+iX')+Y+iY'\bigr),\end{gathered}\tag{3}\\
\EqKey{en-eq-900006-4}|\xi|,\ |\eta|\leqq\sqrt{\frac{\sqrt3+1}{\sqrt6}|\Delta|}.\tag{4}
\end{gather*}

\Sp{In the forms \(\xi\), \(\eta\) we can always substitute for \(x+ix'\), \(y+iy'\) integers of the field of \(i\), not both zero, in such a way that the inequalities \Go{en-eq-900006-4}{(4)} hold.}~---

Finally I should like to add a few words about \Sp{criteria for algebraic numbers}.

(Fig. 7.) With this figure I try to bring out a new side of Lagrange's familiar \Sp{criterion for a real quadratic irrational}. Here on the left vertical side of a square of side 1, the \(y\)-axis, we have made repeated bisections, so that one by one we get all the points whose ordinate is a purely dyadic number, that is, a rational number with a power of 2 for denominator. To each \NFolio{MK20}{172}interval or point of division that turns up on the \(y\)-axis we now assign an interval or a rational point of division on the \(x\)-axis, the lower horizontal side, as follows. First the end values \(y = 0\) and \(y = 1\) are to correspond to the end values \(x = 0\) and \(x = 1\). Then whenever we bisect an interval there, we insert here between the endpoints \(a/b\), \(a'/b'\) of the corresponding interval, with \(a\) and \(b\), and likewise \(a'\) and \(b'\), taken relatively prime, a new point of division at \(x = (a+a')/(b+b')\). In this way all the points with rational abscissas appear in turn as points of division on the horizontal side, and the correspondence between the abscissas and ordinates constructed at the same time gives us the graph of a steadily increasing function \(y = ?(x)\), first for all rational \(x\), then extended by the requirement of continuity to arbitrary real arguments in the interval \(0\leqq x\leqq 1\), while \(y\) likewise ranges freely over this interval. If now \(x\) is a quadratic irrational and so leads to a periodic continued fraction expansion, the value \(y = ?(x)\) accordingly has a periodic binary expansion and \(y\) consequently proves to be rational. We thus have the theorems:

\PlateHead{7}{Criterion for the real quadratic irrationals.}{reconstruction}
\Figs{\OneFig{MK20_plate.7}{}}
\[\frac{a}{b}\cdots\frac{a+a'}{b+b'}\cdots\frac{a'}{b'}.\]
{\centering\(y=\mathord{?}(x)\):\quad\begin{tabular}{@{}l@{\quad}l@{}}\(x\) a quadratic irrational, & \(y\) rational and not dyadic;\\ \(x\) rational, & \(y\) dyadic.\end{tabular}\par}

\Sp{If \(x\) is a quadratic irrational, \(y\) is rational but not purely dyadic. If \(x\) is rational, \(y\) is purely dyadic. And these theorems are fully reversible.}

(Fig. 8.) The last figure now shows a generalization of these theorems to \Sp{cubic irrationals} that Mr. \Sp{Louis Kollros} developed in his dissertation (Zürich 1904):

Here on the one hand we take a square in which \(\xi\), \(\eta\) range from 0 to 1, divide it first by the diagonal \(\xi = \eta\) into two isosceles right triangles and then divide every isosceles right triangle that arises into two isosceles right triangles by joining the apex to the midpoint of the hypotenuse. On the other hand a second square, in which \(x\), \(y\) range from 0 to 1, undergoes at the same time a certain subdivision into triangles that corresponds step by step to the first. We first match the four corners of the square with the four corners of the first square having the same coordinates, and then the line \(x = y\) with the line \(\xi = \eta\). After that, whenever we bisect a hypotenuse there and then draw a straight line, we make the following construction here. Between the endpoints of the corresponding segment, whose coordinates are \(a/c\), \(b/c\) and \(a'/c'\), \(b'/c'\), with the numbers \(a\), \(b\), \(c\) and likewise \(a'\), \(b'\), \(c'\) taken relatively prime, we insert as a new point of division the point with coordinates \(x = (a+a')/(c+c')\), \(y = (b+b')/(c+c')\) and then draw the corresponding straight line. This establishes two uniquely invertible \NFolio{MK20}{173}relations \Go{en-eq-900008-1}{(1)}, first for all rational \(x\), \(y\) and dyadic \(\xi\), \(\eta\) and then, by the requirement of continuity, quite generally for arbitrary arguments and function values between 0 and 1. Now in the course of this work \Sp{Kollros} finds the following theorems, which admittedly still lack a proof on one essential point, but whose truth seems highly plausible in the light of a great many examples:

\PlateHead{8}{Criterion for the real cubic irrationals.}{reconstruction}
\Figs{\OneFig{MK20_plate.8L}{}\FigGap \OneFig{MK20_plate.8R}{}}
\begin{gather*}
\frac{a}{c},\ \frac{b}{c}\cdots\frac{a+a'}{c+c'},\ \frac{b+b'}{c+c'}\cdots\frac{a'}{c'},\ \frac{b'}{c'},\\
\EqKey{en-eq-900008-1}\xi=\varphi(x, y),\quad \eta=\psi(x, y).\tag{1}
\end{gather*}
{\centering\begin{tabular}{@{}l@{}}1, \(x\), \(y\) independent numbers in a cubic field;\\ \(\xi\), \(\eta\) rational,\\ none of the numbers \(\xi\), \(\eta\), \(\xi-\eta\), \(\xi+\eta\) dyadic.\end{tabular}\par}\addvspace{8pt}

\Sp{If 1, \(x\), \(y\) are three independent numbers in a real cubic field, then \(\xi\), \(\eta\) are rational and none of the quantities \(\xi\), \(\eta\), \(\xi+\eta\), \(\xi-\eta\) is purely dyadic. If \(x\), \(y\) belong to a quadratic field without both being rational, then \(\xi\), \(\eta\) are rational and one of the quantities \(\xi\), \(\eta\), \(\xi+\eta\), \(\xi-\eta\) is purely dyadic. If \(x\), \(y\) are both rational, \(\xi\), \(\eta\) are both purely dyadic. These theorems are completely reversible.}

Taking \(y = x^2\), we thus get a complete criterion for \(x\) to be a real cubic irrational. It must be particularly stressed that these theorems seem to hold for all cubic fields and not just, say, for those of negative discriminant, in which there is only \Sp{one} fundamental unit.

I could go on with this list of particular results from the geometry of numbers. But perhaps I have already reached my goal and you may have gained the impression that we are dealing here with questions that touch the very foundations of the theory of quantities, that are easy to grasp, and that show us algebra, arithmetic and geometry working together in harmony.

\selectlanguage{english}\frenchspacing
\UnitStart{18}{No. 18}{18. Domain of discontinuity (1905)}
\Source{\emph{J.\ reine angew.\ Math.} 129 (1905), pp.~220--274}
\PaperTitle{\NFolio{MK21}{220}Domain of Discontinuity for Arithmetical Equivalence.}
\Center{By Mr. \emph{Hermann Minkowski} in Göttingen.}
\Head{\HeadMark{18-h1124}{Contents:}Contents:}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{llr} & & \text{Page} \\ & \text{Statement of the Problem} & 220 \\ \text{§ 1.} & \text{Character of Positive Quadratic Forms} & 222 \\ \text{§ 2.} & \text{Ordering in an \(n\)-Dimensional Manifold} & 223 \\ \text{§ 3.} & \text{Lowest Forms in a Class} & 224 \\ \text{§ 4.} & \text{Reduced Forms} & 227 \\ \text{§ 5.} & \text{The Walls of the Reduced Space} & 230 \\ \text{§ 6.} & \text{The Edges of the Reduced Space} & 238 \\ \text{§ 7.} & \text{The Neighboring Chambers of the Reduced Space} & 240 \\ \text{§ 8.} & \text{The Determinant Surface} & 243 \\ & & \text{Page} \\ \text{§ 9.} & \text{The Problem of the Densest Lattice Packing of Spheres} & 245 \\ \text{§ 10.} & \text{Determination of the Extreme Classes of Forms} & 247 \\ \text{§ 11.} & \text{Binary, Ternary, and Quaternary Forms} & 250 \\ \text{§ 12.} & \text{Volume of the Reduced Space up to the Determinant Surface} & 251 \\ \text{§ 13.} & \text{Use of \emph{Dirichlet} Series} & 254 \\ \text{§ 14.} & \text{Evaluation of the Volume} & 264 \\ \text{§ 15.} & \text{Maximum Density in Lattice Packings of Spheres} & 268 \\ \text{§ 16.} & \text{Asymptotic Law for the Class Numbers of Integral Forms} & 269 \end{array}\]\par\endgroup

\ShortRule
\Head{\HeadMark{18-h1127}{Statement of the Problem}Statement of the Problem.}
This paper makes repeated use of methods developed by \emph{Dirichlet}.

I set myself the following problem:

Let a system of \(n\) linear forms \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) in \(n\) variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\), with arbitrary real coefficients
\[\frac{\partial\xi_h}{\partial x_k} = \alpha_{hk}\]
and nonzero determinant, be called \emph{arithmetically equivalent} to a second such system \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_n\) if each of the two systems can be transformed into the other by a homogeneous linear \emph{substitution with} \NFolio{MK21}{221}\emph{integer coefficients throughout}. We are now to construct \emph{in the manifold \(\mathsf{A}\) of the \(n^2\) real parameters \(\alpha_{hk}\) a region \(\mathsf{B}\)} in which \emph{every} complete collection (\emph{class}) of mutually equivalent systems is represented \emph{by a point}, and if the point lies in the interior of the region, by just one point.

We can reduce this problem at once to a corresponding problem on positive quadratic forms. From \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) we form the sum of squares
\[\xi_1^2+\xi_2^2+\cdots+\xi_n^2 = f.\]
It is a \emph{positive quadratic form in the \(n\) variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\)} with coefficients
\[\frac{1}{2}\frac{\partial^2 f}{\partial x_h\partial x_k} = a_{hk} = \alpha_{1h}\alpha_{1k}+\alpha_{2h}\alpha_{2k}+\cdots+\alpha_{nh}\alpha_{nk}.\]
We consider the \(\frac{n(n+1)}{2}\)-dimensional manifold \(A\) of the \(\frac{n(n+1)}{2}\) freely varying real parameters \(a_{hk}\). To each point \(f = (a_{hk})\) of this manifold \(A\) for which the form \(f\) proves to be positive definite, the equations we have just written assign in turn a domain \(\mathsf{A}(f)\) of dimension \(\frac{n(n-1)}{2}\) consisting of points \((\alpha_{hk})\) in the manifold \(\mathsf{A}\).

We carry over the notions of arithmetical equivalence and class in the natural way to positive quadratic forms, and \emph{we seek in the manifold \(A\) a region \(B\) in which every class of positive quadratic forms is represented by a point, and if the point falls in the interior of \(B\), by just one point.}

The domains \(\mathsf{A}(f)\) for all points \(f\) lying in \(B\) then form the required domain of discontinuity \(\mathsf{B}\) in the manifold \(\mathsf{A}\).

I will show that \emph{the domain of discontinuity \(B\) for the arithmetical equivalence of positive quadratic forms} can be constructed so as to form \emph{in the manifold \(A\) a convex cone bounded by a finite number of planes}, whose vertex is the origin represented by \(f = 0\).

This theorem brings the theory of arithmetical equivalence for positive quadratic forms in \(n\) variables to the same level it reached for ternary forms with the paper by \NFolio{MK21}{222}\emph{Dirichlet: Über die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen}.

The part of the domain of discontinuity \(B\) that corresponds to forms \(f\) with determinant \(\leqq 1\) has finite volume. For \(n = 2\) this volume comes down essentially to the non-Euclidean area of the fundamental domain of the elliptic modular function \(J(\omega)\). Here we succeed in finding that volume in general by the very principles on which \emph{Dirichlet} based his calculation of the class numbers of integral binary quadratic forms, \emph{and it is precisely in the application we are to make here that the analytic element in these principles comes out in its purest form.}

Certain asymptotic laws concerning forms with integer coefficients are connected with that volume. On the other hand, the value of the volume lets us draw an inference about the densest packing of congruent spheres in \(n\)-dimensional space.

I refer the reader for the literature on these questions to the detailed references in my paper in vol. 107 of this journal.

\Head{\SecKey{18-s1}\HeadMark{18-h1139}{§ 1. Character of Positive Quadratic Forms}§ 1. Character of Positive Quadratic Forms.}
Let
\[f(x_1, x_2, \ldots x_n) = \sum a_{hk}x_h x_k \quad (h, k = 1, 2, \ldots n)\]
be a quadratic form in the \(n\) variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\) with real coefficients \(a_{hk}\). We always assume \(a_{kh} = a_{hk}\) for \(h<k\). We denote the determinant of order \(\nu\) formed from rows \(h_1\), \(h_2\), \(\ldots\) \(h_\nu\) and columns \(k_1\), \(k_2\), \(\ldots\) \(k_\nu\) of the square array of the \(a_{hk}\) by
\[D\begin{pmatrix} h_1, h_2, \ldots h_\nu \\ k_1, k_2, \ldots k_\nu \end{pmatrix}.\]

1. As is well known, a necessary and sufficient condition for \(f\) to be a \emph{positive definite} form is that the \(n\) determinants
\[D\begin{pmatrix} 1, 2, \ldots h \\ 1, 2, \ldots h \end{pmatrix} = D_h \text{ for } h = 1, 2, \ldots n\]
\NFolio{MK21}{223}all be positive. The last of these quantities, \(D_n\), is the determinant of the form \(f\). We also denote its value by \(D(f)\). We set in addition \(D_0 = 1\),
\[\underset{(h = 1, 2, \ldots n)}{\frac{D_h}{D_{h-1}} = q_h;} \quad \frac{D\begin{pmatrix} 1, \ldots h-1, h \\ 1, \ldots h-1, k \end{pmatrix}}{D\begin{pmatrix} 1, \ldots h-1, h \\ 1, \ldots h-1, h \end{pmatrix}} = \gamma_{hk} \quad \begin{pmatrix} h = 1, \ldots n-1 \\ k = h+1, \ldots n \end{pmatrix}.\]
Then we also have \(q_h>0\) for every index, and the identity
\[\EqKey{en-eq-1141-1}f = q_1\zeta_1^2+q_2\zeta_2^2+\cdots+q_n\zeta_n^2\tag{1.}\]
with
\[\EqKey{en-eq-1141-2}\zeta_1 = x_1+\gamma_{12}x_2+\cdots+\gamma_{1n}x_n, \quad \zeta_2 = x_2+\cdots+\gamma_{2n}x_n, \ldots \zeta_n = x_n\tag{2.}\]
\emph{makes plain the character of \(f\) as a positive form}.

2. Comparing the coefficients of \(x_1^2\), \(x_2^2\), \(\ldots\) \(x_n^2\) on the two sides of \Go{en-eq-1141-1}{(1.)} gives
\[a_{11} = q_1, \quad a_{22}\geqq q_2, \ldots a_{nn}\geqq q_n\tag{3.}\]
and \emph{multiplying these inequalities gives}
\[a_{11}a_{22}\ldots a_{nn}\geqq D(f).\tag{4.}\]

3. If \(L\) is a given positive value and we are to have \(f\leqq L\), it follows from \Go{en-eq-1141-1}{(1.)} that
\[|\zeta_n|\leqq\sqrt{\frac{L}{q_n}}, \quad |\zeta_{n-1}|\leqq\sqrt{\frac{L}{q_{n-1}}}, \ldots |\zeta_1|\leqq\sqrt{\frac{L}{q_1}}\]
and in view of the expressions \Go{en-eq-1141-2}{(2.)} only a \emph{finite} number of distinct integral systems \(x_n\), \(x_{n-1}\), \(\ldots\) \(x_1\) can satisfy these inequalities. We have therefore the theorem:

\emph{A positive quadratic form \(f\) can take values that do not exceed a given bound \(L\) for only a finite number of integral systems of values of the variables.}

\Head{\SecKey{18-s2}\HeadMark{18-h1145}{§ 2. Ordering in an n-Dimensional Manifold}§ 2. Ordering in an \(n\)-Dimensional Manifold.}
If \(a_1\), \(a_2\), \(\ldots\) \(a_n\) and \(b_1\), \(b_2\), \(\ldots\) \(b_n\) are two distinct systems of \(n\) quantities each and we have
\[a_1 = b_1, \ldots, a_{l-1} = b_{l-1}, a_l>b_l\]
\NFolio{MK21}{224}where \(l\) can stand for any of the values \(1, 2, \ldots n\), we will call the first system \emph{higher} than the second and the second \emph{lower} than the first, more precisely higher or lower \emph{in position \(l\)}.

Suppose we are given an infinite set of systems \(S(a_1, a_2, \ldots a_n)\) with the following property. Take any system \(a_1\), \(a_2\), \(\ldots\) \(a_n\) from it and let \(l\) be any one of the numbers \(1, 2, \ldots n\). Among all the systems \(b_1\), \(b_2\), \(\ldots\) \(b_n\) of the set that are lower than the first system precisely in position \(l\), the quantity \(b_l\) is to take only a \emph{finite} number of distinct values each time.

\emph{If we form}, starting from any system \(S\) of the set and going as far as we can, \emph{a sequence of systems \(S\), \(S^{(1)}\), \(S^{(2)}\), \(\ldots\) in which each is lower than the one before it, this sequence must always break off after a finite number of steps.} Thus after a finite number of steps we must finally reach a system for which there is no lower one in the set and which accordingly is the \emph{lowest} system in the set.

For \(n = 1\) the assertion is evident. Now let \(n>1\). Consider all the systems \(a_1\), \(b_2\), \(\ldots\) \(b_n\) of the set that agree with the starting system \(S(a_1, a_2, \ldots a_n)\) in the first entry \(a_1\). The systems \(b_2\), \(\ldots\) \(b_n\) that occur in them form a set of systems of \(n-1\) entries with a property exactly like the one we assume for the given set of systems of \(n\) entries. Now suppose we have already proved the theorem with \(n-1\) in place of \(n\). Then a sequence \(S\), \(S^{(1)}\), \(S^{(2)}\), \(\ldots\) can go on for only a \emph{finite} number of terms with \emph{the first entry unchanged} and \emph{a drop each time in one of the positions from the second to the \(n\)th}. Since by hypothesis \emph{a drop precisely in the first position} can likewise occur only a finite number of times, the theorem we are to prove is at once clear for systems of \(n\) entries.

\Head{\SecKey{18-s3}\HeadMark{18-h1150}{§ 3. Lowest Forms in a Class}§ 3. Lowest Forms in a Class.}
We have already mentioned the notion of arithmetical equivalence of positive quadratic forms in the introduction. Here two positive forms
\[f = \sum a_{hk}x_h x_k, g = \sum b_{hk}y_h y_k \quad (h, k = 1, \ldots n)\]
\NFolio{MK21}{225}are \emph{equivalent} if and only if we can take \(f\) into \(g\) by an \emph{integral transformation of determinant} \(\pm 1\).

1. If in this case
\[a_{11} = b_{11}, \quad a_{22} = b_{22}, \ldots a_{nn} = b_{nn}\tag{5.}\]
let us say that \(f\) and \(g\) are \emph{on a level}. If on the other hand
\[a_{11} = b_{11}, \ldots a_{l-1, l-1} = b_{l-1, l-1}, \quad a_{ll}>b_{ll}\tag{6.}\]
where \(l\) can have any of the values \(1, 2, \ldots n\), we will call \(f\) \emph{higher} than \(g\) and \(g\) \emph{lower} than \(f\), more precisely higher or lower \emph{in position \(l\)}.

Let
\[\EqKey{en-eq-1153-7}x_h = s_{h1}y_1+s_{h2}y_2+\cdots+s_{hn}y_n \quad (h = 1, 2, \ldots n)\tag{7.}\]
be an integral substitution of determinant \(\pm 1\) that takes \(f\) into \(g\). Then we have
\[b_{kk} = f(s_{1k}, \ldots s_{nk}) \quad (k = 1, 2, \ldots n).\]

If \emph{\(g\) is lower than \(f\) in position \(l\)}, it follows that
\[\EqKey{en-eq-1154-8}f(s_{11}, \ldots s_{n1}) = a_{11}, \ldots f(s_{1, l-1}, \ldots s_{n, l-1}) = a_{l-1, l-1}, f(s_{1l}, \ldots s_{nl})<a_{ll}.\tag{8.}\]
Further, \emph{the matrix}
\[\EqKey{en-eq-1154-9}\left\| s_{hk}\right\| \quad (h = 1, 2, \ldots n; k = 1, 2, \ldots l)\tag{9.}\]
\emph{formed from the first \(l\) columns} of the substitution \Go{en-eq-1153-7}{(7.)} is \emph{unimodular}, that is, the greatest common divisor of all the determinants of order \(l\) that can be formed from it equals 1.

It is now easy to decide \emph{whether the class of \(f\) contains a form \(g\) lower than \(f\).} We take for \(l\) each of the values \(1, 2, \ldots n\) in turn, considering each time the system of conditions \Go{en-eq-1154-8}{(8.)}. By \Go{en-18-s1}{§ 1} only a \emph{finite} number of integers \(s_{hk}(k\leqq l)\) can possibly satisfy these conditions each time. As soon as one of the systems of solutions in question makes the \emph{matrix} \Go{en-eq-1154-9}{(9.)} \emph{unimodular}, we can, as is well known, add to this matrix \(n-l\) more columns of integer coefficients \(s_{hk}(k = l+1, \ldots n)\) so that the resulting square array has determinant \(\pm 1\), and the corresponding substitution \Go{en-eq-1153-7}{(7.)} then does indeed take \(f\) into a form \(g\) lower in position \(l\). \emph{Each time only a finite number of distinct values are possible for \(b_{ll}\).}

\NFolio{MK21}{226}2. By the lemma in \Go{en-18-s2}{§ 2} we can now find \emph{in every class \(f\) a form \(g\)} \emph{for which there is no lower form in the class} and which we therefore call a \emph{lowest} form of the class. All equivalent forms on a level with it are likewise lowest forms of the class.

3. If the substitution \Go{en-eq-1153-7}{(7.)} is to take the form \(f\) into a form \emph{on a level} with it, the \(n\) equations
\[f(s_{11}, \ldots s_{n1}) = a_{11}, \ldots f(s_{1n}, \ldots s_{nn}) = a_{nn}\]
must hold. Only a finite number of integral systems \(s_{hk}\) satisfy them, and so \emph{there are} certainly also \emph{only finitely many integral substitutions of determinant \(\pm 1\) that take a form into forms on a level with it.} In particular we see that \emph{every positive form has only a finite number of integral transformations into itself}.

4. Every form \(f\) goes over into forms on a level with it under the \(2^n\) substitutions
\[\EqKey{en-eq-1158-10}x_1 = \pm y_1, x_2 = \pm y_2, \ldots x_n = \pm y_n\tag{10.}\]
where we can take each of the \(n\) signs independently of the others to be \(+\) or \(-\).

5. For the moment let us call a form \(f\) and its entire class \emph{general} if an equation
\[f(x_1, x_2, \ldots x_n) = f(y_1, y_2, \ldots y_n)\]
with integral values \(x_1\), \(x_2\), \(\ldots\) \(x_n\); \(y_1\), \(y_2\), \(\ldots\) \(y_n\) can never hold unless the system \(y_1\), \(y_2\), \(\ldots\) \(y_n\) agrees with \(x_1\), \(x_2\), \(\ldots\) \(x_n\) or with \(-x_1\), \(-x_2\), \(\ldots\) \(-x_n\). In particular \(f\) will have this property if there is no homogeneous linear relation with integer coefficients between the \(\frac{n(n+1)}{2}\) coefficients \(a_{hk}\) of \(f\). If in particular we compare the two systems
\[x_h = 1, x_{h+1} = 1, x_k = 0 \text{ and } y_h = 1, y_{h+1} = -1, y_k = 0 \quad (k\gtrless h, h+1)\]
we see that in a general form \(f\) every coefficient \(a_{h, h+1}\) is certainly different from zero.

If the class \(f\) is general, it is clear that the only substitutions taking any form in it into equivalent forms on a level with it are the \(2^n\) substitutions \Go{en-eq-1158-10}{(10.)}, and the class always contains \emph{a unique lowest form \(g\) that} \NFolio{MK21}{227}\emph{satisfies the conditions}
\[b_{12}>0, \quad b_{23}>0, \ldots b_{n-1, n}>0\]
\emph{as well.}

6. We denote by \(E\) \emph{the identity substitution}. For each substitution \(S\) we denote by \(-S\) its \emph{opposite}, the substitution we get by changing all the coefficients \(s_{hk}\) to their negatives \(-s_{hk}\).

\Head{\SecKey{18-s4}\HeadMark{18-h1162}{§ 4. Reduced Forms}§ 4. Reduced Forms.}
What \emph{Hermite} (this journal, vol. 40) introduced as reduced forms were essentially the lowest forms of a class. His aim was to find among these forms a domain of discontinuity \(B\) of the kind described in the introduction. Here we simplify \emph{Hermite}'s definition by leaving aside certain more complicated properties that we would have to require of lowest forms but that would make themselves felt only on parts of the boundary of the domain of discontinuity.

1. Let \(l\) be one of the numbers \(1, 2, \ldots n\), and let \(s_1^{(l)}\), \(s_2^{(l)}\), \(\ldots\) \(s_n^{(l)}\) stand here \emph{in general for any system of \(n\) integers} \emph{in which the greatest common divisor} of the last \(n-(l-1)\) of them, that is, \emph{of \(s_l^{(l)}\), \(s_{l+1}^{(l)}\), \(\ldots\) \(s_n^{(l)}\), equals \(1\).} Further, let \(e_1^{(l)}\), \(e_2^{(l)}\), \(\ldots\) \(e_n^{(l)}\) stand in particular for column \(l\) of the identity substitution \(E\).

\emph{For every system \(s_1^{(l)}\), \(s_2^{(l)}\), \(\ldots\) \(s_n^{(l)}\)} we can clearly always construct \emph{an integral substitution \(S^{(l)}\) of determinant \(\pm 1\)} \emph{in whose square array of coefficients the first \(l-1\) columns look just as they do in the identity substitution \(E\) and column \(l\) consists of that very system}, that is, a substitution
\[\begin{aligned} x_h &= y_h+s_h^{(l)}y_l+s_{h, l+1}y_{l+1}+\cdots+s_{hn}y_n \quad (h<l), \\ x_h &= s_h^{(l)}y_l+s_{h, l+1}y_{l+1}+\cdots+s_{hn}y_n \quad (h\geqq l). \end{aligned}\]

A substitution \(S^{(l)}\) of this kind takes a form
\[f = \sum a_{hk}x_h x_k \text{ into } g = \sum b_{hk}y_h y_k,\]
so that we \NFolio{MK21}{228}have
\[b_{11} = a_{11}, \ldots b_{l-1, l-1} = a_{l-1, l-1}, \quad b_{ll} = f(s_1^{(l)}, s_2^{(l)}, \ldots s_n^{(l)}).\]
In particular, when \(f\) is a lowest form in its class, we must always have \(b_{ll}\geqq a_{ll}\).

2. We now give the following definition:

\emph{A quadratic form}
\[f(x_1, x_2, \ldots x_n) = \sum a_{hk}x_h x_k\]
\emph{is to be called a reduced form if it satisfies all the inequalities}
\[\EqKey{en-eq-1168-I}f(s_1^{(l)}, s_2^{(l)}, \ldots s_n^{(l)})\geqq a_{ll}\tag{I.}\]
\emph{for every \(l = 1, 2, \ldots n\) and all integral systems \(s_1^{(l)}\), \(s_2^{(l)}\), \(\ldots\) \(s_n^{(l)}\) in which the greatest common divisor of the numbers \(s_l^{(l)}\), \(s_{l+1}^{(l)}\), \(\ldots\) \(s_n^{(l)}\) equals \(1\), and also the conditions:}
\[\EqKey{en-eq-1168-II}a_{12}\geqq 0, \quad a_{23}\geqq 0, \ldots a_{n-1, n}\geqq 0.\tag{II.}\]

In the inequalities \Go{en-eq-1168-I}{(I.)} we expressly exclude each time the two systems \(s_h^{(l)} = e_h^{(l)}(h = 1, \ldots n)\) and \(s_h^{(l)} = -e_h^{(l)}(h = 1, \ldots n)\), for which \Go{en-eq-1168-I}{(I.)} would impose no real condition on the \(a_{hk}\).

In defining a reduced form we do \emph{not assume at the outset that \(f\) is} a \emph{positive form}.

3. In a class of positive forms, a lowest form that also satisfies the additional conditions \Go{en-eq-1168-II}{(II.)} is always a reduced form. By the results of \Go{en-18-s3}{§ 3}, therefore, \emph{there is} \emph{always at least one reduced form in every class of positive forms.}

4. The inequalities \Go{en-eq-1168-I}{(I.)} belonging to the index \(l\) say \emph{that \(a_{ll}\) is the minimum of all the values \(f(x_1, x_2, \ldots x_n)\) for integers \(x_1\), \(x_2\), \(\ldots\) \(x_n\) for which \(x_l\), \(x_{l+1}\), \(\ldots\) \(x_n\) have no common divisor \(>1\).}

A substitution \(S^{(l)}\) takes all the integral systems \(x_1\), \(x_2\), \(\ldots\) \(x_n\) in which \(x_l\), \(x_{l+1}\), \(\ldots\) \(x_n\) have no common divisor \(>1\) into all the integral systems \(y_1\), \(y_2\), \(\ldots\) \(y_n\) in which \(y_l\), \(y_{l+1}\), \(\ldots\) \(y_n\) have no common divisor \(>1\).

5. If a positive form \(f\) satisfies the conditions \Go{en-eq-1168-I}{(I.)} only for \(l = 1, 2, \ldots m-1\) and fails to satisfy them for \(l = m\), we can derive from it by a substitution \(S^{(m)}\) an equivalent form satisfying the corresponding conditions for \(l = 1, 2, \ldots m-1\) and also for \(l = m\).

We have simply to find all the integral systems \(s_1^{(m)}\), \(s_2^{(m)}\), \(\ldots\) \(s_n^{(m)}\) for which \(f(s_1^{(m)}, s_2^{(m)}, \ldots s_n^{(m)})<a_{mm}\) and at the same time \(s_m^{(m)}\), \(s_{m+1}^{(m)}\), \(\ldots\) \(s_n^{(m)}\) \NFolio{MK21}{229}have no common divisor \(>1\). By hypothesis there are such systems. There are only finitely many of them. Pick out those that give the form \(f\) its least value and then put any one of them into \(S^{(m)}\) as column \(m\), and we will have reached our goal.

Notice that the type \(S^{(1)}\) represents an \emph{arbitrary} integral substitution of determinant \(\pm 1\) and further that \emph{given two} distinct \emph{substitutions \(S^{(l)}(l<n)\) with exactly the same column \(l\), the second is the product of the first and a substitution \(S^{(l+1)}\)}. These remarks then give us a method of finding for a given positive form \(f\) \emph{all} the integral substitutions that take it into equivalent reduced forms.

At the same time we see that \emph{the number of these reducing substitutions for any given positive form \(f\) is always finite}.

6. These considerations make one further point clear: \emph{A reduced form for which equality holds in none of the inequalities} \Go{en-eq-1168-I}{(I.)} \emph{and} \Go{en-eq-1168-II}{(II.)} \emph{can remain reduced only under the identity substitution \(E\) or its opposite \(-E\).}

7. We now take the coefficients \(a_{hk}\) of a quadratic form as \emph{coordinates of a point \(f\) in a manifold \(A\) of \(\frac{n(n+1)}{2}\) dimensions}. In this manifold we denote by \(B\) the region of the points \(f\) that satisfy all the inequalities \Go{en-eq-1168-I}{(I.)} and \Go{en-eq-1168-II}{(II.)}. We call \(B\) the \emph{reduced space.} Our last result then says:

\emph{A form \(f\) in the interior of the reduced space \(B\)}, that is, one for which equality holds in none of the inequalities \Go{en-eq-1168-I}{(I.)} and \Go{en-eq-1168-II}{(II.)}, \emph{goes over into a form outside \(B\) under every unimodular integral substitution other than \(E\) and \(-E\).}

In particular a \emph{general} class is always represented by an \emph{interior} point of \(B\).

Every pair of opposite unimodular integral substitutions \(S\), \(-S\) takes the region \(B\) into a definite \emph{equivalent chamber} \(B_S = B_{-S}\), and \emph{the chambers corresponding to distinct} such \emph{pairs \(S\), \(-S\) can meet only at boundary points.} All the chambers \(B_S\) together cover the entire space of positive forms.

\NFolio{MK21}{230}\Head{\SecKey{18-s5}\HeadMark{18-h1183}{§ 5. The Walls of the Reduced Space}§ 5. The Walls of the Reduced Space.}
The inequalities \Go{en-eq-1168-I}{(I.)} defining a reduced form \(f\) are \emph{infinite in number}. We will now prove the theorem:

\emph{Among the inequalities} \Go{en-eq-1168-I}{(I.)} \emph{there are finitely many that imply all the others.}

Proof: 1. \emph{Let \(n = 2\) to begin with}, so that
\[f = a_{11}x_1^2+2a_{12}x_1x_2+a_{22}x_2^2.\]
Taking \(s_1^{(2)} = \pm 1\), \(s_2^{(2)} = 1\) in \Go{en-eq-1168-I}{(I.)}, we find
\[\EqKey{en-eq-1186-11}a_{11}\pm 2a_{12}+a_{22}\geqq a_{22}, \mp a_{12}\leqq\frac{1}{2}a_{11}.\tag{11.}\]
These two conditions for the two signs \(\pm\) also give \(a_{11}\geqq 0\). If we take \(s_1^{(1)} = 0\), \(s_2^{(1)} = 1\), we get
\[\EqKey{en-eq-1186-12}a_{22}\geqq a_{11}.\tag{12.}\]

If \(a_{11} = 0\), then \Go{en-eq-1186-11}{(11.)} also gives \(a_{12} = 0\), and since \(a_{22}\geqq 0\), all the inequalities \Go{en-eq-1168-I}{(I.)} already hold.

If \(a_{11}>0\), then \Go{en-eq-1186-11}{(11.)} and \Go{en-eq-1186-12}{(12.)} give
\[a_{12}^2\leqq\frac{1}{4}a_{11}^2\leqq\frac{1}{4}a_{11}a_{22}, \quad D_2 = a_{11}a_{22}-a_{12}^2\geqq\frac{3}{4}a_{11}a_{22}.\]
If we write
\[f = q_1(x_1+\gamma_{12}x_2)^2+q_2x_2^2,\]
we have
\[q_1 = a_{11}, \gamma_{12} = \frac{a_{12}}{a_{11}}, \pm\gamma_{12}\leqq\frac{1}{2}, q_2 = \frac{D_2}{q_1}\geqq\frac{3}{4}a_{22}.\]
Now for integers \(s_1\), \(s_2\), if \(|s_1|>1\) and \(s_2 = 1\), we have
\[f(\pm|s_1|, 1) = a_{11}(s_1^2-|s_1|)+(a_{11}\pm 2a_{12})|s_1|+a_{22}>a_{22};\]
on the other hand, if \(|s_2|>1\), we have
\[f(s_1, s_2)\geqq q_2s_2^2\geqq 3a_{22}>a_{22}.\]
\emph{It is thus clear that} \Go{en-eq-1186-11}{(11.)} \emph{and} \Go{en-eq-1186-12}{(12.)} \emph{already imply all the inequalities} \Go{en-eq-1168-I}{(I.)}.

2. \emph{Now let \(n>2\).} If we set some of the variables \(x_1\), \(\ldots\) \(x_n\) equal to zero, and the variables that remain are \(x_{h_1}\), \(x_{h_2}\), \(\ldots\) \(x_{h_m}(h_1<h_2<\cdots<h_m)\), then \(f\) becomes a form \(f\{x_{h_1}, x_{h_2}, \ldots x_{h_m}\}\) in these \(m\) variables, and the conditions \NFolio{MK21}{231}corresponding to \Go{en-eq-1168-I}{(I.)} for this form are, as one readily sees, special cases of the conditions \Go{en-eq-1168-I}{(I.)} for the form \(f\) itself. Thus every form in fewer than \(n\) variables that can be derived in this way from a reduced form \(f\) also has the character of a reduced form for its number of variables, apart from the additional requirements \Go{en-eq-1168-II}{(II.)}.

If \emph{first} we single out from the inequalities \Go{en-eq-1168-I}{(I.)} for \(f\) those that are just what is needed to ensure that \emph{all the binary forms}
\[a_{hh}x_h^2+2a_{hk}x_hx_k+a_{kk}x_k^2 \quad (h<k)\]
\emph{satisfy the conditions} \Go{en-eq-1168-I}{(I.)} \emph{for reduced forms}, we are dealing with certain inequalities finite in number, \emph{and these inequalities come down to the following:}
\[\EqKey{en-eq-1190-13}\pm 2a_{hk}\leqq a_{hh} \quad (h<k)\tag{13.}\]
\emph{and}
\[\EqKey{en-eq-1190-14}0\leqq a_{11}\leqq a_{22}\leqq\cdots\leqq a_{nn}.\tag{14.}\]

3. We now assume that \emph{the theorem to be proved has already been established for forms in fewer than \(n\) variables}, and, \emph{second}, we can choose from the inequalities \Go{en-eq-1168-I}{(I.)} a \emph{finite} number that ensure that \emph{all the forms \(f\{x_{m+1}, x_{m+2}, \ldots x_n\}\) derived from \(f\) for \(m = 1, 2, \ldots n-2\) are reduced.}

Suppose now, for instance, that
\[0 = a_{11} = a_{22} = \cdots = a_{mm}(1\leqq m<n), 0<a_{m+1, m+1}.\]
Then by \Go{en-eq-1190-13}{(13.)} \emph{all coefficients \(a_{hk}(h\leqq k)\) in which the index \(h\) has one of the values \(1, 2, \ldots m\) are zero}, and \(f\) simply becomes \(f\{x_{m+1}, \ldots x_n\}\). The inequalities \Go{en-eq-1168-I}{(I.)} for this latter form then \emph{already imply all the inequalities} \Go{en-eq-1168-I}{(I.)} \emph{for \(f\).}

4. \emph{From now on we assume that \(a_{11}>0\).} From the inequalities \Go{en-eq-1168-I}{(I.)} we single out, \emph{third}, those, \emph{finite} in number, that ensure that \emph{all the forms \(f\{x_1, x_2, \ldots x_m\}\) that can be derived from \(f\) for \(m = 2, 3, \ldots n-1\) are also reduced.}

5. We will now show (in 5.--8.) that, \emph{fourth}, we can add a further \emph{finite} number of the inequalities \Go{en-eq-1168-I}{(I.)} to those already chosen \emph{in such a way that they imply for the determinant \NFolio{MK21}{232}\(D_n\) of the form \(f\) an inequality}
\[\EqKey{en-eq-1194-15}D_n\geqq\lambda_n a_{11}a_{22}\cdots a_{nn},\tag{15.}\]
\emph{where \(\lambda_n\) denotes a certain positive constant that depends only on \(n\)} and not on the coefficients of the particular form \emph{\(f\).}

By 1. this already holds for \(n = 2\), with the value \(\lambda_2 = \frac{3}{4}\), and we take it as \emph{already proved for forms in fewer than \(n\) variables}.

Let \(m\) now be one of the values \(1, 2, \ldots n-1\). Using the notation introduced in \Go{en-18-s1}{§ 1}, we have for the determinant of the form \(f\{x_1, x_2, \ldots x_m\}\) the inequality
\[\EqKey{en-eq-1196-16}D\begin{pmatrix} 1, 2, \ldots m \\ 1, 2, \ldots m \end{pmatrix} = D_m\geqq\lambda_m a_{11}a_{22}\cdots a_{mm} \quad (m\leqq n-1),\tag{16.}\]
and for the determinant of the form \(f\{x_{m+1}, x_{m+2}, \ldots x_n\}\) the inequality
\[\EqKey{en-eq-1196-17}D\begin{pmatrix} m+1, m+2, \ldots n \\ m+1, m+2, \ldots n \end{pmatrix} = \overline{D}_{n-m}\geqq\lambda_{n-m}a_{m+1, m+1}a_{m+2, m+2}\cdots a_{nn}.\tag{17.}\]
In the cases \(m = 1\) and \(m = n-1\) we set \(\lambda_1 = 1\).

If we now expand the expression for the determinant \(D_n\) of \(f\), it contains \(m!(n-m)!\) terms that can be grouped into the product \(D_m\overline{D}_{n-m}\), and another \(n!-m!(n-m)!\) terms of the type
\[\pm a_{1k_1}a_{2k_2}\cdots a_{mk_m}a_{m+1, k_{m+1}}\cdots a_{nk_n},\]
where \(k_1\), \(k_2\), \(\ldots\) \(k_m\) \emph{do not} agree, apart from their order, with \(1, 2, \ldots m\), so that \emph{among the indices \(k_{m+1}\), \(\ldots\) \(k_n\) there is also, in every case, at least one of the numbers} \(1, 2, \ldots m\). By the relations \(a_{hk} = a_{kh}\) and the inequalities \Go{en-eq-1190-13}{(13.)}, each such term now turns out to have absolute value
\[\leqq\frac{1}{4}a_{11}a_{22}\cdots a_{mm}a_{mm}a_{m+2, m+2}\cdots a_{nn}.\]
If we use the inequalities \Go{en-eq-1196-16}{(16.)} and \Go{en-eq-1196-17}{(17.)} and let \(\lambda_n\) be a positive constant to be fixed below, we now find
\[\begin{aligned} D_n-\lambda_n a_{11}a_{22}\cdots a_{nn}\geqq\{&(\lambda_m\lambda_{n-m}-\lambda_n)a_{m+1, m+1} \\ &-\frac{1}{4}(n!-m!(n-m)!)a_{mm}\}a_{11}a_{22}\cdots a_{mm}a_{m+2, m+2}\cdots a_{nn}. \end{aligned}\]

\NFolio{MK21}{233}We may assume that
\[1 = \lambda_1>\lambda_2>\cdots>\lambda_{n-1}.\]
For now we choose the positive quantity \(\lambda_n\) in any way we like, but smaller than each of the products \(\lambda_m\lambda_{n-m}\) for \(m = 1, 2, \ldots n-1\), and write, for short,
\[\frac{1}{4}\frac{(n!-m!(n-m)!)}{\lambda_m\lambda_{n-m}-\lambda_n} = \varkappa_{m+1} \quad (m = 1, 2, \ldots n-1).\]
\emph{Then the inequality} \Go{en-eq-1194-15}{(15.)} with that value of \(\lambda_n\) will certainly \emph{already hold if for at least one of the indices \(m = 1, 2, \ldots n-1\) we find}
\[a_{m+1, m+1}\geqq\varkappa_{m+1}a_{mm}.\]

6. We now need only deal with the \emph{assumption that all the inequalities}
\[\EqKey{en-eq-1199-18}\varkappa_2a_{11}>a_{22}, \varkappa_3a_{22}>a_{33}, \ldots \varkappa_na_{n-1, n-1}>a_{nn}\tag{18.}\]
\emph{hold.}

The inequalities \Go{en-eq-1196-16}{(16.)}, together with \Go{en-eq-1190-14}{(14.)} and the fact that \(a_{11}>0\), show that \emph{the determinants}
\[D_1, D_2, \ldots D_{n-1}\]
are certainly \emph{positive}, \emph{and hence that}
\[q_1 = D_1, q_2 = \frac{D_2}{D_1}, \ldots q_{n-1} = \frac{D_{n-1}}{D_{n-2}}\]
\emph{are all finite and} \(>0\). So, whether the determinant satisfies \(D_n>0\) and \(f\) is therefore positive or not, \emph{we can at any rate already write \(f\) in the form} given in \Go{en-18-s1}{§ 1}:
\[\EqKey{en-eq-1200-19}f = q_1\zeta_1^2+q_2\zeta_2^2+\cdots+q_n\zeta_n^2,\tag{19.}\]
\[\EqKey{en-eq-1200-20}\zeta_1 = x_1+\gamma_{12}x_2+\cdots+\gamma_{1n}x_n, \zeta_2 = x_2+\cdots+\gamma_{2n}x_n, \ldots \zeta_n = x_n,\tag{20.}\]
with
\[q_n = \frac{D_n}{D_{n-1}}, \gamma_{hk} = \frac{D\begin{pmatrix} 1, \ldots h-1, h \\ 1, \ldots h-1, k \end{pmatrix}}{D_h} \quad \begin{pmatrix} h = 1, \ldots n-1 \\ k = h+1, \ldots n \end{pmatrix}.\]

The determinant in the numerator of the above quotient for \(\gamma_{hk}\) consists of \(h!\) terms. In view \NFolio{MK21}{234}of the inequalities \Go{en-eq-1190-13}{(13.)}, each of them has absolute value \(\leqq\frac{1}{2}a_{11}a_{22}\cdots a_{hh}\), while by \Go{en-eq-1196-16}{(16.)} the denominator of the quotient is \(\geqq\lambda_h a_{11}a_{22}\cdots a_{hh}\). So we have
\[\EqKey{en-eq-1201-21}|\gamma_{hk}|\leqq\frac{1}{2}\frac{h!}{\lambda_h} \quad \begin{pmatrix} h = 1, \ldots n-1 \\ k = h+1, \ldots n \end{pmatrix}.\tag{21.}\]

From \Go{en-eq-1200-19}{(19.)} and \Go{en-eq-1200-20}{(20.)} we have
\[q_1 = a_{11}, q_2\leqq a_{22}, \ldots q_{n-1}\leqq a_{n-1, n-1},\]
and from this, in view of \Go{en-eq-1199-18}{(18.)}, it follows that
\[\EqKey{en-eq-1202-22}q_1 = a_{11}, q_2<\varkappa_2a_{11}, \ldots q_{n-1}<\varkappa_2\varkappa_3\cdots\varkappa_{n-1}a_{11}.\tag{22.}\]

7. What matters above all now is to see that we can pick out, \emph{from the inequalities} \Go{en-eq-1168-I}{(I.)}, \emph{a finite number} \emph{from which it follows that \(q_n\) too is \(>0\)}, and thus \emph{that} \(f\) is an essentially positive form. For this important step in the proof we can use the elementary principle that \emph{Dirichlet} used so masterfully in the theory of algebraic units: \emph{when a number of systems of quantities are distributed among a smaller number of regions, there must be some region that takes in at least two of the systems at once.}

Using the same \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_n\) as in the expression \Go{en-eq-1200-19}{(19.)} for \(f\), we form the \emph{auxiliary form}
\[F = \zeta_1^2+\varkappa_2\zeta_2^2+\cdots+\varkappa_2\varkappa_3\ldots\varkappa_{n-1}\zeta_{n-1}^2+\mu\zeta_n^2,\tag{23.}\]
where \(\mu\) is to have the following meaning. Let \(t_1\), \(t_2\), \(\ldots\) \(t_{n-1}\) be the respective \emph{least integers} for which
\[\EqKey{en-eq-1204-24}t_1^2\geqq n, t_2^2\geqq n\varkappa_2, \ldots t_{n-1}^2\geqq n\varkappa_2\varkappa_3\cdots\varkappa_{n-1}\tag{24.}\]
holds, and set
\[\EqKey{en-eq-1204-25}\mu = \frac{1}{nt_1^2t_2^2\cdots t_{n-1}^2}.\tag{25.}\]

Thus \(\mu\) is a definite positive quantity, so \(F\) is a \emph{positive} form in the variables \(x_1\), \(x_2\), \(\ldots\) \(x_n\).

We show \emph{that integers can be found for \(x_1\), \(x_2\), \(\ldots\) \(x_n\), with \(x_n\gtrless 0\), for which \(F\leqq 1\).}

Indeed, to begin with, \(\zeta_n = x_n\). We set \(x_n = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots t_1t_2\cdots t_{n-1}\) in turn, and for each of these values of \(x_n\) we can choose \(x_{n-1}\), \(x_{n-2}\), \(\ldots\) \(x_1\) in \NFolio{MK21}{235}succession to be \emph{integers} in such a way that
\[\EqKey{en-eq-1207-26}0\leqq\zeta_{n-1}<1, 0\leqq\zeta_{n-2}<1, \ldots 0\leqq\zeta_1<1.\tag{26.}\]
This gives us \(t_1t_2\cdots t_{n-1}+1\) systems of values \(x_1\), \(x_2\), \(\ldots\) \(x_n\) that all \emph{differ in \(x_n\)} and all satisfy these conditions \Go{en-eq-1207-26}{(26.)}.

If, for \(h = n-1, n-2, \ldots 1\), we now decompose each interval \(0\leqq\zeta_h<1\) into the \(t_h\) intervals
\[0\leqq\zeta_h<\frac{1}{t_h}, \frac{1}{t_h}\leqq\zeta_h<\frac{2}{t_h}, \ldots \frac{t_h-1}{t_h}\leqq\zeta_h<1,\]
the entire domain defined by \Go{en-eq-1207-26}{(26.)} is split into \(t_1t_2\cdots t_{n-1}\) completely separate domains, and among those systems \(x_1\), \(x_2\), \(\ldots\) \(x_n\), of which there are \(>t_1t_2\cdots t_{n-1}\), we will surely be able to find \emph{some two}, say
\[x_1', x_2', \ldots x_n'; x_1'', x_2'', \ldots x_n'' \quad (x_n''>x_n'),\]
for which \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_{n-1}\) lie in the \emph{same} subdomain.

For the system \emph{formed by subtracting the two}
\[x_1 = x_1''-x_1', x_2 = x_2''-x_2', \ldots x_n = x_n''-x_n',\]
the inequalities
\[\EqKey{en-eq-1209-27}|\zeta_1|<\frac{1}{t_1}, \ldots |\zeta_{n-1}|<\frac{1}{t_{n-1}}, |\zeta_n|\leqq t_1t_2\cdots t_{n-1}\tag{27.}\]
then hold, and at the same time \(x_n>0\). From \Go{en-eq-1209-27}{(27.)}, \Go{en-eq-1204-24}{(24.)}, and \Go{en-eq-1204-25}{(25.)} we see that the first \(n-1\) terms of the expression \(F\) are consequently each \(<\frac{1}{n}\), and the \(n\)th is \(\leqq\frac{1}{n}\), so that for the integral system of values \(x_1\), \(x_2\), \(\ldots\) \(x_n\) in question, with \(x_n\) positive, the whole expression \(F\) is certainly \(<1\).

We now rid the system \(x_1\), \(x_2\), \(\ldots\) \(x_n\) we have found of any common divisor \(>1\) that the numbers may have, without losing the inequality \(F\leqq 1\).

On the other hand, \emph{using only} the expressions \Go{en-eq-1200-20}{(20.)} for \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_n\) and \emph{the inequalities} \Go{en-eq-1201-21}{(21.)} \emph{for the coefficients \(\gamma_{hk}\), we can specify in advance a finite number} of particular \emph{integral systems \(x_1\), \(x_2\), \(\ldots\) \(x_n\) with \(x_n\) positive and with no common divisor \(>1\)}, which are \emph{the only such systems} that need even be considered as \emph{possibly satisfying the inequalities} \Go{en-eq-1209-27}{(27.)}. We find all the systems in question and now, \emph{fourth}, single out from the inequalities \Go{en-eq-1168-I}{(I.)} \NFolio{MK21}{236}those that say that \emph{for these particular systems we must always} have \(f(x_1, x_2, \ldots x_n)\geqq a_{11}\).

\emph{Then}, as a consequence of all the inequalities \Go{en-eq-1168-I}{(I.)} already singled out, \emph{we must necessarily have}
\[\EqKey{en-eq-1212-28}q_n\geqq\mu a_{11}.\tag{28.}\]
For in the expression \Go{en-eq-1200-19}{(19.)} for \(f\), the coefficients of \(\zeta_1^2\), \(\zeta_2^2\), \(\ldots\) \(\zeta_{n-1}^2\) are, by \Go{en-eq-1202-22}{(22.)}, none of them greater than in the multiple \(a_{11}F\) of \(F\). Now if \(q_n<\mu a_{11}\), we would therefore always have \(f<a_{11}F\) for nonzero \(x_n\). But we have an integral system \(x_1\), \(x_2\), \(\ldots\) \(x_n\) with \(x_n\) nonzero for which \(F\leqq 1\), while for that system we are already requiring that \(a_{11}\leqq f\) by one of the inequalities \Go{en-eq-1168-I}{(I.)}; so we would have a contradiction, and the inequality \Go{en-eq-1212-28}{(28.)} does indeed follow.

8. Multiplying \Go{en-eq-1212-28}{(28.)} by all the inequalities \Go{en-eq-1199-18}{(18.)} gives
\[q_n>\frac{\mu}{\varkappa_2\varkappa_3\cdots\varkappa_n}a_{nn},\]
and multiplying this inequality in turn by the inequality for \(D_{n-1}\) from \Go{en-eq-1196-16}{(16.)} gives
\[D_n>\frac{\lambda_{n-1}\mu}{\varkappa_2\varkappa_3\cdots\varkappa_n}a_{11}a_{22}\cdots a_{nn}.\]

From the meaning of \(\mu\) seen in \Go{en-eq-1204-24}{(24.)} and \Go{en-eq-1204-25}{(25.)}, we can now make a \emph{definitive} choice of \(\lambda_n\) so that \emph{the inequality} \Go{en-eq-1194-15}{(15.)} \emph{for \(D_n\) follows again from this.} We need only choose \(\lambda_n\) smaller than the \(n-1\) quantities \(\lambda_m\lambda_{n-m}(m<n)\) in such a way that
\[\lambda_{n-1}\geqq\lambda_n n\varkappa_2\varkappa_3\cdots\varkappa_n([\sqrt{n}]+1)^2([\sqrt{n\varkappa_2}]+1)^2\cdots([\sqrt{n\varkappa_2\cdots\varkappa_{n-1}}]+1)^2.\]
The brackets \([\ ]\) are meant here as the familiar sign for the greatest integer. We can always meet this requirement on \(\lambda_n\), however, since, given how \(\varkappa_2\), \(\ldots\) \(\varkappa_n\) depend on \(\lambda_n\), the expression on the right decreases as \(\lambda_n\) does and tends to zero.

With \(\lambda_n\) chosen in this way, the inequalities \Go{en-eq-1168-I}{(I.)} singled out so far now imply that \emph{the inequality} \Go{en-eq-1194-15}{(15.)} \emph{for \(D_n\) holds in all cases.}

9. Applying \Go{en-eq-1196-16}{(16.)} or \Go{en-eq-1194-15}{(15.)}, as appropriate, to the numerator of a quantity \(q_h = D_h:D_{h-1}\) and the inequality \NFolio{MK21}{237}\[D_{h-1}\leqq a_{11}a_{22}\cdots a_{h-1, h-1}\]
to the denominator, we find in general that
\[q_h\geqq\lambda_h a_{hh} \quad (h = 1, 2, \ldots n),\]
and now it is indeed easy to see that we can specify a finite number of the inequalities \Go{en-eq-1168-I}{(I.)} that imply all the others.

\emph{For each value \(l = 1, 2, \ldots n\) we set down the following inequalities:}
\[\EqKey{en-eq-1217-29}\lambda_n\zeta_n^2<1, \lambda_{n-1}\zeta_{n-1}^2<1, \ldots \lambda_l\zeta_l^2<1,\tag{29.}\]
\[\EqKey{en-eq-1217-30}\lambda_{l-1}\zeta_{l-1}^2<\frac{l-1}{4}, \lambda_{l-2}\zeta_{l-2}^2<\frac{l-2}{4}, \ldots \lambda_2\zeta_2^2<\frac{2}{4}, \lambda_1\zeta_1^2\leqq\frac{1}{4},\tag{30.}\]
\emph{with the expressions}
\[\EqKey{en-eq-1217-31}\zeta_1 = x_1+\gamma_{12}x_2+\cdots+\gamma_{1n}x_n, \zeta_2 = x_2+\cdots+\gamma_{2n}x_n, \ldots \zeta_n = x_n\tag{31.}\]
\emph{and the restrictions}
\[|\gamma_{hk}|\leqq\frac{1}{2}\frac{h!}{\lambda_h}.\tag{32.}\]
Plainly, only a \emph{finite} number of integral systems \(x_1\), \(x_2\), \(\ldots\) \(x_n\) can satisfy these conditions in each case. \emph{From among them we choose all the systems \(s_1^{(l)}\), \(s_2^{(l)}\), \(\ldots\) \(s_n^{(l)}\) in which \(s_l^{(l)}\), \(s_{l+1}^{(l)}\), \(\ldots\) \(s_n^{(l)}\) have no common divisor \(>1\), and for each of the systems in question we require the condition} \Go{en-eq-1168-I}{(I.)}.

\emph{The inequalities singled out in this way so far from among the inequalities} \Go{en-eq-1168-I}{(I.)} \emph{then necessarily imply the totality of these infinitely many inequalities.}

Indeed, let \(x_1 = s_1^{(l)}\), \(\ldots\) \(x_n = s_n^{(l)}\) be an integral system that is not one of those just singled out, and in which \(s_l^{(l)}\), \(\ldots\) \(s_n^{(l)}\) have no common divisor \(>1\). Then, in particular, with the expressions \(\zeta_1\), \(\zeta_2\), \(\ldots\) \(\zeta_n\) belonging to \(f\), \emph{not all} the inequalities \Go{en-eq-1217-29}{(29.)}, \Go{en-eq-1217-30}{(30.)} hold for this system.

We assume \emph{first} that, say, \(\lambda_h\zeta_h^2\geqq 1\) and \(h\geqq l\) for this system. Then from
\[f = q_1\zeta_1^2+q_2\zeta_2^2+\cdots+q_n\zeta_n^2,\]
using \(q_h\geqq\lambda_h a_{hh}\) and \(a_{hh}\geqq a_{ll}\), we have at once \(f\geqq a_{ll}\).

\emph{Second}, suppose that, for \(f\), the system in question satisfies all the inequalities \Go{en-eq-1217-29}{(29.)}, and let \(h(<l)\) be the \emph{largest} index for which, instead of the inequality stated in \Go{en-eq-1217-30}{(30.)}, we have the inequality \NFolio{MK21}{238}\(\lambda_h\zeta_h^2\geqq\frac{1}{4}h\) or \(\zeta_1^2>\frac{1}{4}\), according as \(h>1\) or \(= 1\). Then, since \(q_h\geqq\lambda_h a_{hh}\), for the system \(x_1\), \(\ldots\) \(x_n\) in question we have in any case
\[\EqKey{en-eq-1221-33}f(x_1, \ldots x_n)\geqq\frac{1}{4}(a_{11}+a_{22}+\cdots+a_{hh})+q_{h+1}\zeta_{h+1}^2+\cdots+q_n\zeta_n^2.\tag{33.}\]
Now we imagine the numbers \(x_{h+1}\), \(\ldots\) \(x_n\) held fixed, but in place of \(x_h\), \(x_{h-1}\), \(\ldots\) \(x_1\) we choose in turn, as we plainly can, integers \(x_h^*\), \(x_{h-1}^*\), \(\ldots\) \(x_1^*\) so that the corresponding new expressions \Go{en-eq-1217-31}{(31.)} satisfy the conditions
\[\EqKey{en-eq-1221-34}-\frac{1}{2}\leqq\zeta_h^*\leqq\frac{1}{2}, -\frac{1}{2}\leqq\zeta_{h-1}^*\leqq\frac{1}{2}, \ldots -\frac{1}{2}\leqq\zeta_1^*\leqq\frac{1}{2}.\tag{34.}\]
We have thus found a modified integral system \(x_1^*\), \(\ldots\) \(x_n^*\) in which \(x_l^* = x_l\), \(\ldots\) \(x_n^* = x_n\) have no common divisor \(>1\), and which now satisfies \emph{all} the conditions \Go{en-eq-1217-29}{(29.)}, \Go{en-eq-1217-30}{(30.)}, so for it we are already assuming \(f\geqq a_{ll}\). Now, since we always have \(a_{kk}\geqq q_k\), \Go{en-eq-1221-33}{(33.)} and \Go{en-eq-1221-34}{(34.)} give
\[f(x_1, \ldots x_n)\geqq f(x_1^*, \ldots x_n^*)\geqq a_{ll}.\]

10. We can state our final result as follows:

\emph{The reduced space \(B\) is a convex cone with its apex at the origin \(f = 0\), bounded by a finite number of planes passing through that point.}

\Head{\SecKey{18-s6}\HeadMark{18-h1224}{§ 6. The Edges of the Reduced Space}§ 6. The Edges of the Reduced Space.}
1. Throughout the reduced space \(B\) we have \(a_{11}\geqq 0\); \emph{its points for which \(a_{11}>0\) correspond to positive forms; its points for which \(a_{11} = 0\)} also satisfy the conditions \(a_{12} = 0\), \(a_{13} = 0\), \(\ldots\) \(a_{1n} = 0\) and \emph{form a manifold of only \(\frac{n(n-1)}{2}\) dimensions on the boundary of \(B\).}

The inequalities that characterize the reduced space each have the form
\[\sum m_{hk}a_{hk}\geqq 0,\tag{I, II.}\]
where the \(m_{hk}\) are certain given numerical coefficients. It follows that:

\emph{If \(f\) is a reduced form, then so is every product \(cf\), where \(c\) is a} \NFolio{MK21}{239}\emph{positive factor; if \(f\) and \(g\) are two reduced forms, then so is every combination \((1-t)f+tg\), where \(0<t<1\).}

2. The general principles about linear inequalities that I set out in § 19 of my ``\emph{Geometrie der Zahlen}'' tell us the following about which of all the inequalities \Go{en-eq-1168-I}{(I.)} and \Go{en-eq-1168-II}{(II.)} are \emph{actually necessary} to define the space \(B\).

Let us call a reduced form \(\varphi\) that does not vanish identically an \emph{edge form} of the reduced space \emph{if \(\varphi\) cannot be written as the sum of two reduced forms} neither of which vanishes identically and neither of which is a positive multiple of the other.

\emph{An edge form is characterized completely as a reduced form for which some \(\frac{n(n+1)}{2}-1\) of the inequalities} (I, II.) \emph{whose left sides are linearly independent functions of the \(a_{hk}\) are satisfied with the sign \(=\).}

If we count forms that are multiples of one another as \emph{not essentially different}, there are \emph{only finitely many essentially different edge forms.} The rays from the origin through them are the \emph{edges} of the reduced space.

\emph{Of the inequalities} (I, II.) \emph{the only ones essential to the definition of the reduced space are those that, with the sign \(=\), give a plane containing \(\frac{n(n+1)}{2}-1\) independent edges of the reduced space}, that is, \(\frac{n(n+1)}{2}-1\) edges through which only a single plane can be drawn. \emph{The inequalities characterized in this way determine the walls of the reduced space. All the remaining inequalities} (I, II.) \emph{can be left out of the definition of the reduced space, since they follow from these inequalities.}

3. We choose \emph{one form on each edge} of the reduced space, \emph{say the one for which the first nonzero coefficient among \(a_{11}\), \(a_{22}\), \(\ldots\) \(a_{nn}\) has the value \(1\).} This gives us a finite number of completely determined forms \(\varphi_1\), \(\varphi_2\), \(\ldots\) \(\varphi_r\). Since the reduced space is a convex cone extending from the origin, we have the theorem:

\emph{Every reduced form \(f\) can be written} (in one way or in infinitely many ways) \emph{in the form}
\[\EqKey{en-eq-1234-35}f = c_1\varphi_1+c_2\varphi_2+\cdots+c_r\varphi_r,\tag{35.}\]
\NFolio{MK21}{240}\emph{with coefficients \(c_1\), \(c_2\), \(\ldots\) \(c_r\) that are all \(\geqq 0\), and conversely every form that can be written in this way is reduced.}

\Head{\SecKey{18-s7}\HeadMark{18-h1235}{§ 7. The Neighboring Chambers of the Reduced Space}§ 7. The Neighboring Chambers of the Reduced Space.}
We prove one more theorem about reduced forms:

\emph{There are only finitely many integral substitutions of determinant \(\pm 1\) that can take positive reduced forms into forms that are again reduced.}

We can also state this theorem as follows:

\emph{In the domain of positive forms, the reduced space borders on only finitely many of the equivalent chambers.}

1. Let \(S\):
\[x_h = s_{h1}y_1+s_{h2}y_2+\cdots+s_{hn}y_n \quad (h = 1, 2, \ldots n)\]
be a unimodular integral substitution that takes
\[f = \sum a_{hk}x_hx_k \text{ into } g = \sum b_{hk}y_hy_k,\]
where both forms are reduced and \(a_{11}>0\).

We then have
\[\EqKey{en-eq-1241-36}f(s_{1k}, s_{2k}, \ldots s_{nk}) = b_{kk} \quad (k = 1, 2, \ldots n).\tag{36.}\]
If the \emph{last} of the numbers \(s_{1k}\), \(s_{2k}\), \(\ldots\) \(s_{nk}\) that is \emph{nonzero} is \(s_{hk}\), then, since its absolute value must be at least 1, our earlier notation \(q_h\) for \(f\) gives
\[b_{kk}\geqq q_h\geqq\lambda_h a_{hh}\geqq\lambda_n a_{hh}.\]

2. From this we conclude first that \emph{for every index \(l\), without exception,} we must have
\[b_{ll}\geqq\lambda_n a_{ll} \quad (l = 1, 2, \ldots n).\FnM{en3}\]\par\nobreak \FnT{en3}{A similar argument is found in \emph{C. Jordan}, Journ. de l'École polyt. t. XXIX, cahier 48, p. 127.}

For if we had, for some index \(l\),
\[b_{ll}<\lambda_n a_{ll},\]
then we would also have \NFolio{MK21}{241}\[b_{11}\leqq b_{22}\leqq\cdots\leqq b_{ll}<\lambda_n a_{ll}\leqq\lambda_n a_{l+1, l+1}\leqq\cdots\leqq\lambda_n a_{nn},\]
and so none of the quantities
\[s_{hk}(h = l, l+1, \ldots n; k = 1, 2, \ldots l)\]
could be the last nonzero number in its column, the \(k\)th; that is, these quantities would have to be \emph{all zero}. But in the determinant of the substitution \(S\) they are the entries common to certain \(l\) columns and \(n-l+1\) rows, so that determinant would be zero, whereas it should be \(\pm 1\).

\emph{In exactly the same way}, since \(g\) too is taken into \(f\) by a unimodular integral substitution, we will \emph{always} have
\[\EqKey{en-eq-1244-37}a_{kk}\geqq\lambda_n b_{kk} \quad (k = 1, 2, \ldots n).\tag{37.}\]

3. Suppose, first, that \emph{for every index \(k = 1, 2, \ldots n-1\)} we \emph{always} find
\[\EqKey{en-eq-1245-38}b_{kk}\geqq\lambda_n a_{k+1, k+1}.\tag{38.}\]
Then by \Go{en-eq-1244-37}{(37.)} we have in general
\[a_{kk}\geqq\lambda_n^2a_{k+1, k+1},\]
and further
\[a_{11}\geqq\lambda_n^{2k-2}a_{kk}\geqq\lambda_n^{2k-1}b_{kk} \quad (k = 1, 2, \ldots n).\]

The values of \(\zeta_1\), \(\ldots\) \(\zeta_n\) belonging to the numbers \(x_1 = s_{1k}\), \(\ldots\) \(x_n = s_{nk}\) then satisfy, by \Go{en-eq-1241-36}{(36.)} and since we have \(q_h\geqq\lambda_n a_{hh}\geqq\lambda_n a_{11}\) in general, the inequality
\[\lambda_n^{2k}(\zeta_1^2+\zeta_2^2+\cdots+\zeta_n^2)\leqq 1.\]
It follows that for each column \(s_{1k}\), \(\ldots\) \(s_{nk}\) of \(S\) only a \emph{finite} number of integral systems come into consideration.

4. If the assumption \Go{en-eq-1245-38}{(38.)} does not always hold, let \emph{\(l\) be the largest index for which}
\[b_{l-1, l-1}<\lambda_n a_{ll} \quad (l\geqq 2)\tag{39.}\]
\emph{holds.} We then have \emph{four} points to consider, one after another.

\emph{First}, an argument like the one in 2. shows that in any case \emph{all the coefficients}
\[s_{hk}(h = l, l+1, \ldots n; k = 1, 2, \ldots l-1)\]
\NFolio{MK21}{242}\emph{are zero.} Thus the substitution \(S\) can be written
\[\begin{aligned} x_h &= s_{h1}y_1+\cdots+s_{h, l-1}y_{l-1}+s_{hl}y_l+\cdots+s_{hn}y_n \quad (h<l), \\ x_h &= s_{hl}y_l+\cdots+s_{hn}y_n \quad (h\geqq l). \end{aligned}\]

Now
\[x_h = s_{h1}y_1+\cdots+s_{h, l-1}y_{l-1} \quad (h = 1, 2, \ldots l-1)\]
is a unimodular integral substitution in \(l-1\) variables, and it takes the positive form
\[f(x_1, \ldots x_{l-1}, 0, \ldots 0) \text{ into } g(y_1, \ldots y_{l-1}, 0, \ldots 0),\]
both forms being reduced forms in \(l-1\) variables. If we take the theorem to be proved, which is evident for forms in one variable, as already proved for forms in fewer than \(n\) variables, then, \emph{second, for the coefficients}
\[s_{hk}(h = 1, 2, \ldots l-1; k = 1, 2, \ldots l-1)\]
\emph{only a finite number of systems} come into consideration.

Our assumption about the number \(l\) implies that, if \(l<n\), the relations
\[b_{kk}\geqq\lambda_n a_{k+1, k+1} \quad (k = l, l+1, \ldots n-1)\]
hold, from which by \Go{en-eq-1244-37}{(37.)} we infer further that
\[a_{kk}\geqq\lambda_n^2a_{k+1, k+1} \quad (k = l, l+1, \ldots n-1)\]
and then that
\[a_{ll}\geqq\lambda_n^{2k-2l}a_{kk}\geqq\lambda_n^{2k-2l+1}b_{kk} \quad (k = l, l+1, \ldots n-1, n);\]
the latter relation holds also for \(l = n\), \(k = n\).

Equation \Go{en-eq-1241-36}{(36.)} for \(b_{kk}\) then gives, for the values \(\zeta_l\), \(\zeta_{l+1}\), \(\ldots\) \(\zeta_n\) belonging to \(s_{lk}\), \(s_{l+1, k}\), \(\ldots\) \(s_{nk}\), the relation
\[\lambda_n^{2k-2l+2}(\zeta_l^2+\zeta_{l+1}^2+\cdots+\zeta_n^2)\leqq 1.\]
From this we see, \emph{third}, that \emph{for the numbers}
\[s_{hk}(h = l, l+1, \ldots n; k = l, l+1, \ldots n)\]
\emph{only a finite number of systems} come into consideration.

Finally, as a reduced form \(g\) must in particular satisfy all the inequalities
\[g(y_1, \ldots y_{l-1}, e_l^{(k)}, \ldots e_n^{(k)})\geqq b_{kk} \quad (k = l, l+1, \ldots n),\]
\NFolio{MK21}{243}in which \(e_k^{(k)} = 1\), the other numbers satisfy \(e_h^{(k)} = 0\), and \(y_1\), \(\ldots\) \(y_{l-1}\) are arbitrary integers. Given the particular form already established for the substitution \(S\), these inequalities come down to all the inequalities
\[f(x_1, \ldots x_{l-1}, s_{lk}, \ldots s_{nk})\geqq f(s_{1k}, \ldots s_{l-1, k}, s_{lk}, \ldots s_{nk}) \quad (k = l, l+1, \ldots n)\]
for arbitrary integers \(x_1\), \(\ldots\) \(x_{l-1}\).

An argument like the one used at the end of \Go{en-18-s5}{§ 5} now shows that the combinations \(\zeta_{l-1}\), \(\ldots\) \(\zeta_1\) belonging to \(s_{1k}\), \(\ldots\) \(s_{nk}(k\geqq l)\) must in any case satisfy the conditions
\[\frac{1}{4}(q_1+\cdots+q_h)\geqq q_1\zeta_1^2+\cdots+q_h\zeta_h^2 \quad (h = l-1, \ldots 1),\]
and all the more so the conditions
\[\lambda_n\zeta_{l-1}^2\leqq\frac{l-1}{4}, \ldots \lambda_n\zeta_1^2\leqq\frac{1}{4}.\]
So, \emph{fourth}, \emph{for the numbers}
\[s_{hk}(h = 1, 2, \ldots l-1; k = l, l+1, \ldots n)\]
too, \emph{only a finite number of systems} come into consideration.

This completes the proof on all points.

\Head{\SecKey{18-s8}\HeadMark{18-h1255}{§ 8. The Determinant Surface}§ 8. The Determinant Surface.}
The space of positive forms is crossed by the \emph{family of surfaces} \(D(f) = \text{const.}\), each surface containing all the forms \(f\) for one and the same positive value of the determinant. All the surfaces of this family are similar to one another and similarly situated with respect to the origin, so for most purposes it is enough to consider just the one surface \(D(f) = 1\), say.

Here we prove the following theorem:

\emph{If \(f\) and \(g\) are two distinct positive forms of determinant \(1\) and \(t\) is an arbitrary value \(>0\) and \(<1\), then the likewise positive form \((1-t)f+tg\) always has determinant \(>1\).}

As is well known, we can always (provided even just one of the forms \(f\) and \(g\) is positive) find a \emph{linear transformation} of determinant 1 \emph{with} \NFolio{MK21}{244}\emph{entirely real coefficients that takes \(f\) and \(g\) simultaneously into sums}
\[\alpha_1z_1^2+\alpha_2z_2^2+\cdots+\alpha_nz_n^2, \beta_1z_1^2+\beta_2z_2^2+\cdots+\beta_nz_n^2\]
that contain only the squares of the new variables. The determinant of the combination \((1-t)f+tg\) then has the general product expression
\[\Delta(t) = (\alpha_1+t(\beta_1-\alpha_1))(\alpha_2+t(\beta_2-\alpha_2))\cdots(\alpha_n+t(\beta_n-\alpha_n)),\]
and by hypothesis
\[\Delta(0) = \alpha_1\alpha_2\cdots\alpha_n = 1, \quad \Delta(1) = \beta_1\beta_2\cdots\beta_n = 1.\]

Now we find
\[\frac{d^2\log\Delta(t)}{dt^2} = -\left(\frac{\beta_1-\alpha_1}{\alpha_1+t(\beta_1-\alpha_1)}\right)^2-\cdots-\left(\frac{\beta_n-\alpha_n}{\alpha_n+t(\beta_n-\alpha_n)}\right)^2.\]
This expression is therefore always \(<0\) throughout the interval \(0\leqq t\leqq 1\), that is, \emph{the curve \(u = \log\Delta(t)\) in a \(t\), \(u\) plane is always convex away from the \(t\)-axis in the range \(0\leqq t\leqq 1\).} Thus this function \(u\), since its value is \(= 0\) at the two endpoints of the interval, is \(>0\) throughout its interior, and so we always have \(\Delta(t)>1\) there, as we wanted to show.

If we put
\[c(1-t)\alpha_h = a_h, ct\beta_h = b_h \quad (h = 1, 2, \ldots n),\]
with \(c\) a positive factor, then the inequality proved for the expression \(\Delta(t)\) amounts to the theorem:

\emph{If \(a_1\), \(a_2\), \(\ldots\) \(a_n\) and \(b_1\), \(b_2\), \(\ldots\) \(b_n\) are all positive quantities, without its happening that \(a_1:a_2:\ldots:a_n = b_1:b_2:\ldots:b_n\), then the relation}
\[\sqrt[n]{(a_1+b_1)(a_2+b_2)\ldots(a_n+b_n)}>\sqrt[n]{a_1a_2\ldots a_n}+\sqrt[n]{b_1b_2\ldots b_n}.\]
\emph{always holds.}

We can also express the result for the surface \(D(f) = 1\) as follows:

\emph{If at any point of the determinant surface \(D(f) = 1\) corresponding to a positive form \(f\) we construct the tangent plane to the surface, then throughout the domain of positive forms this surface, apart from the point of contact, lies entirely on the side of the plane away from the origin.}

If we put the position of the tangent plane to \(D(f) = \text{const.}\) through a point \(f\), relative to any second point \(g\) of the surface, into \NFolio{MK21}{245}a formula, then by the simultaneous transformation of \(f\) and \(g\) into sums of squares already used above we arrive at
\[\EqKey{en-eq-1265-40}\frac{1}{n}\left(\frac{\beta_1}{\alpha_1}+\frac{\beta_2}{\alpha_2}+\cdots+\frac{\beta_n}{\alpha_n}\right)>\sqrt[n]{\frac{\beta_1\beta_2\cdots\beta_n}{\alpha_1\alpha_2\ldots\alpha_n}},\tag{40.}\]
that is, simply at the familiar \emph{inequality between the arithmetic and geometric means of \(n\) positive quantities} that are not all equal.

We can describe the character of the surface \(D(f) = 1\) still more briefly as follows:

\emph{In the domain of positive forms the determinant surface \(D(f) = 1\) is everywhere convex toward the origin.}

\Head{\SecKey{18-s9}\HeadMark{18-h1268}{§ 9. The Problem of the Densest Lattice Packing of Spheres}§ 9. The Problem of the Densest Lattice Packing of Spheres.}
1. For the coefficient \(a_{11}\) of a positive reduced form \(f\) we always have
\[f(x_1, x_2, \ldots x_n)\geqq a_{11}\]
when \(x_1\), \(x_2\), \(\ldots\) \(x_n\) are integers with no common divisor \(>1\), and this inequality carries over at once to arbitrary systems of integers \(x_1\), \(x_2\), \(\ldots\) \(x_n\), as long as they are not all zero. Thus \(a_{11}\) is \emph{the least quantity that the form \(f\) can represent by integers not all zero.} We call this quantity the \emph{minimum of the form \(f\)} and write it \(M(f)\); it is (like the whole reduced form) plainly an \emph{invariant of the class \(f\).}

2. From the inequalities \Go{en-eq-1190-14}{(14.)} and \Go{en-eq-1194-15}{(15.)} in \Go{en-18-s5}{§ 5} (the order of \(a_{11}\), \(a_{22}\), \(\ldots\) \(a_{nn}\) by size, and the upper bound on their product in terms of the determinant) we find
\[\EqKey{en-eq-1270-41}D(f)\geqq\lambda_n(M(f))^n.\tag{41.}\]
\emph{Thus \(\frac{M(f)}{\sqrt[n]{D(f)}}\) never exceeds a certain bound depending only on \(n\).}

Now it was \emph{Hermite} who raised the question of the \emph{exact maximum} of the values of this quotient.

\emph{Korkine} and \emph{Zolotareff}\Fn{Mathem. Ann. vol. 6 and vol. 11.} gave the following definition:

\NFolio{MK21}{246}\emph{A positive quadratic form \(f\) in \(n\) variables is to be called an extreme form (its class an extreme class) if the quotient \(M(f):\sqrt[n]{D(f)}\) never increases under infinitesimal variations of the form.}

Since in varying the form we can keep the value of the minimum constant simply by multiplying the varied form by a suitable factor, we can also say:

\emph{A positive form is extreme if the determinant cannot decrease under any infinitesimal variation of the form that leaves the minimum unchanged.}

3. The extreme classes of forms have a \emph{remarkable geometric meaning.}

If we bring a positive quadratic form \(f(x_1, x_2, \ldots x_n)\) to the form
\[f=\xi_1^2+\xi_2^2+\cdots+\xi_n^2,\]
so that \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) are \(n\) real linear forms in \(x_1\), \(x_2\), \(\ldots\) \(x_n\), and interpret \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) as rectangular coordinates in a space \(\mathfrak{R}_n\) of \(n\) dimensions, we can describe \(f\leqq 1\) as an \(n\)-dimensional \emph{ball} of radius 1 in this space. Its volume in \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) is
\[\gamma_n=\frac{\pi^{\frac{n}{2}}}{\Gamma\left(1+\frac{n}{2}\right)}.\]

The points \(x_1=m_1\), \(x_2=m_2\), \(\ldots\) \(x_n=m_n\) corresponding to integer values \(m_1\), \(m_2\), \(\ldots\) \(m_n\) form in the space \(\mathfrak{R}_n\) a \emph{parallelepipedal system of points (lattice)} of \emph{density} \(\frac{1}{\sqrt{D(f)}}\). Indeed, \emph{the individual parallelepipeds}
\[m_h-\frac{1}{2}\leqq x_h\leqq m_h+\frac{1}{2} \quad (h=1, 2, \ldots n),\]
with these points as their centers, together \emph{fill the space \(\mathfrak{R}_n\) without gaps}, are congruent to one another, \emph{and each contain one lattice point in a volume \(=\sqrt{D(f)}\).}

\emph{The \(n\)-dimensional balls of radius \(\frac{1}{2}\sqrt{M(f)}\) about these individual lattice points will now lie}, by the meaning of \(M(f)\), \emph{in such a way that they meet one another only at points of their boundaries.} Consequently, we have in particular \NFolio{MK21}{247}\[\gamma_n\left(\frac{1}{2}\sqrt{M(f)}\right)^n<\sqrt{D(f)}, \tag{42.}\]
an inequality of the same character as \Go{en-eq-1270-41}{(41.)}, but preferable to it, given the way \(\lambda_n\) was fixed in \Go{en-18-s5}{§ 5}.

Now if we keep the meaning of the coordinates \(\xi_1\), \(\xi_2\), \(\ldots\) \(\xi_n\) in \(\mathfrak{R}_n\) fixed and vary the coefficients of \(f\) in such a way that \(M(f)\) remains \emph{unchanged}, then the balls here keep both their size and the property of not penetrating one another; only the parallelepipedal lattice of their centers changes.

\emph{The question of} the maximum of \(M(f):\sqrt[n]{D(f)}\) or \emph{of the extreme classes of forms is} therefore, in geometric terms, \emph{equivalent to the question of the densest lattice packings of equal balls in a space of \(n\) dimensions.}

\Head{\SecKey{18-s10}\HeadMark{18-h1282}{§ 10. Determination of the Extreme Classes of Forms}§ 10. Determination of the Extreme Classes of Forms.}
\emph{Korkine} and \emph{Zolotareff} have already established a number of interesting properties of the extreme classes. With the method developed here for reducing positive forms, we can bring the theory of extreme forms to a very satisfactory conclusion.

1. I call a reduced form an \emph{extreme form relative to the reduced space} if the quotient \(\frac{M(f)}{\sqrt[n]{D(f)}}\) never increases under any of the infinitesimal variations of the form \emph{that leave it within the reduced space}.

2. If \(f\) is a positive form and we draw the tangent plane at \(f\) to the determinant surface \(D(f)=\text{const.}\) passing through \(f\), then by the theorem in \Go{en-18-s8}{§ 8} this plane leaves the surface in the domain of positive forms (apart from the point \(f\) itself) entirely on the side away from the origin. \emph{Thus in this tangent plane the determinant always decreases as we move away from the point \(f\).}

3. Now if \(f\) \emph{is reduced} but \emph{is not itself an edge form} of the reduced space, then we can express \(f\) as the sum of two positive reduced forms \(\varphi\), \(\psi\) that are not multiples of one another. Let \(\varphi^*\), \(\psi^*\) be the multiples of \(\varphi\), \(\psi\) that lie in the tangent plane just mentioned. Then \(f\) lies \emph{inside} the straight segment from \NFolio{MK21}{248}\(\varphi^*\) to \(\psi^*\). Now \emph{either} the coefficient \(a_{11}\) \emph{increases} as we move from \(f\) \emph{toward one end} of the segment, or it is constant on the whole segment. So it would always be possible to vary \(f\) so that \(D(f)\) decreases and at the same time \(M(f)\) does not decrease, and hence \(M(f):\sqrt[n]{D(f)}\) increases; in any case \(f\) would not be an extreme form relative to the reduced space.

We thus arrive at the result:

\emph{An extreme form relative to the reduced space can only be an edge form of that space.}

4. Now let \(f=(a_{hk})\) be a positive edge form of the reduced space, extreme relative to that space, and again draw the determinant surface through \(f\) and its tangent plane at \(f\). If \(g=(b_{hk})\) is an arbitrary \emph{other positive edge form} of this space and \(cg\) is the multiple of \(g\) that lies in that tangent plane, then as we move along the straight segment from \(f\) toward \(cg\) the minimum must neither increase nor remain constant. That is, while
\[c\sum\frac{\partial D(f)}{\partial a_{hk}}b_{hk}=nD(f),\]
we must at the same time have \(cb_{11}<M(f)=a_{11}\), or, in other words, \emph{we must have}
\[\EqKey{en-eq-1289-43}\frac{1}{nD(f)}\sum\frac{\partial D(f)}{\partial a_{hk}}b_{hk}>\frac{b_{11}}{a_{11}}. \tag{43.}\]

5. \emph{Conversely, if a positive edge form \(f\) of the reduced space satisfies the preceding condition} \Go{en-eq-1289-43}{(43.)} \emph{for every other positive edge form \(g\) of that space, then \(f\) is indeed an extreme form relative to the reduced space.}

For inequality \Go{en-eq-1289-43}{(43.)} holds at once for every edge form \(g\) of the reduced space that is not essentially positive (cf. inequality \Go{en-eq-1265-40}{(40.)}); for \(f\) itself in place of \(g\), the relation that comes from \Go{en-eq-1289-43}{(43.)} by changing the sign \(>\) to \(=\) holds; and from the representation found in \Go{en-eq-1234-35}{(35.)} of any reduced form as a sum \(\sum cg\) of edge forms, inequality \Go{en-eq-1289-43}{(43.)} would then follow for any reduced form \(g\) at all that is not merely a multiple of \(f\).

\NFolio{MK21}{249}In this general form, however, inequality \Go{en-eq-1289-43}{(43.)} says precisely that for every infinitesimal variation of \(f\) in which the varied form stays in the reduced space and does not simply move along the ray from the origin through \(f\), the quantity \(\frac{M(f)}{\sqrt[n]{D(f)}}\) always decreases.

6. \emph{Now if a class \(f\) is to be extreme, then it is certainly necessary that every single reduced form in the class be an extreme form relative to the reduced space.} But the converse also holds, giving us the following characterization of the extreme classes:

\emph{A positive class of forms \(f\) is an extreme class if and only if every single reduced form of the class is an extreme form relative to the reduced space.}

Indeed, suppose the condition just stated is met for the class of a positive form \(f=\sum a_{hk}x_hx_k\). We find \emph{every unimodular integral substitution \(S\) that takes \(f\) into a reduced form.} Then, for the reduced form \(g=\sum b_{hk}y_hy_k\) given by each substitution \(S\), we find a positive quantity \(\varepsilon_S\) with the following property: The domain of all forms \(g^*=\sum(b_{hk}+\varepsilon_{hk})y_hy_k\) for which all the absolute values satisfy \(|\varepsilon_{hk}|<\varepsilon_S\), so far as it falls within the reduced space, is to meet only those side walls of that space that also contain \(g\) and, except on the edge from the origin through \(g\), is to give everywhere smaller values of the function \(M(f):\sqrt[n]{D(f)}\) than at the point \(g\).

Finally, we find a positive quantity \(\delta\) such that the substitutions \(S\) take all forms \(\sum\delta_{hk}x_hx_k\) with absolute values \(|\delta_{hk}|<\delta\) only into forms \(\sum\varepsilon_{hk}y_hy_k\) in which the absolute values then satisfy \(|\varepsilon_{hk}|<\varepsilon_S\).

Then, in each of the chambers \(B_{S^{-1}}\) equivalent to the reduced space \(B\) to which \(f\) belongs, the entire region of forms represented by \(f^*=\sum(a_{hk}+\delta_{hk})x_hx_k\) with the conditions \(|\delta_{hk}|<\delta\) can meet only walls that also contain \(f\), and therefore cannot leave these chambers \(B_{S^{-1}}\). So for each such form \(f^*\) there is at least one of the substitutions \(S\) that takes it into a reduced form at the same time as \(f\), and thus throughout this region, except on the ray from the origin through \(f\), the function \(M(f):\sqrt[n]{D(f)}\) will always be smaller than at \(f\).

\NFolio{MK21}{250}7. The positive edge forms on the surface \(D(f)=1\) with the very largest value of \(a_{11}\) necessarily represent extreme classes and determine \emph{precisely the least upper bound of all the values of \(M(f):\sqrt[n]{D(f)}\).}

\Head{\SecKey{18-s11}\HeadMark{18-h1299}{§ 11. Binary, Ternary, and Quaternary Forms}§ 11. Binary, Ternary, and Quaternary Forms.}
Building on the results in \Go{en-18-s5}{§ 5} and \Go{en-18-s6}{§ 6}, we can specify the side walls and edges of the reduced space for every value \(n\), and can now also find all the extreme classes of forms.

1. We find, for example, \emph{that in the cases \(n=2, 3, 4\) the inequalities}
\[f(s_1, s_2, \ldots s_n)\geqq a_{ll} \quad (l=1, 2 \ldots n)\]
\emph{in which \(s_l=1\) and the other numbers satisfy \(s_h=\pm 1\) or are in part \(=0\) already imply all the other inequalities} \Go{en-eq-1168-I}{(I.)}.

In fact these particular inequalities already yield, \emph{in general},
\[f(m_1, m_2, \ldots m_n)\geqq a_{ll}\]
\emph{for any system of integers \(m_1\), \(m_2\), \(\ldots\) \(m_n\) in which \(m_l\), \(m_{l+1}\), \(\ldots\) \(m_n\) are not all zero.}

Since we can always resort to the substitutions
\[x_1=\pm y_1, \quad x_2=\pm y_2, \ldots x_n=\pm y_n,\]
to see that the assertion just made holds it is enough to consider the case in which \(m_1\), \(m_2\), \(\ldots\) \(m_n\) are all \(\geqq 0\). On the other hand, in proving this narrower statement we may take the corresponding inequalities for smaller values of \(n\) as already established, so we need only consider values \(m_1\), \(m_2\), \(\ldots\) \(m_n\) that are all \(>0\), and then only the index \(l=n\).

Among the positive values \(m_1\), \(m_2\), \(\ldots\) \(m_n\), let \(m_j\) be the \emph{last one of least magnitude.} We set \(u_h=m_j\) if \(h\gtrless j\), and \(u_j=0\). Then we will always have
\[m_h-u_h\geqq 0, \quad m_n-u_n>0,\]
and the \(n\) arguments \(m_h-u_h\) are smaller than the arguments \(m_h\), apart from one, which is unchanged. Now we have: \NFolio{MK21}{251}\[\begin{aligned} &f(m_1, m_2, \ldots m_n)-f(m_1-u_1, m_2-u_2, \ldots m_n-u_n) \\ &=m_j^2(f(1, 1, \ldots 1)-a_{jj})+2\sum_{h\gtrless j}(m_h-m_j)m_j\sum_{k\gtrless j}a_{hk}, \end{aligned}\]
and because of \(f(1, 1, \ldots 1)\geqq a_{jj}\) and the inequalities \(a_{hh}+2a_{hk}\geqq 0\), the right side here is, since \(n\leqq 4\), seen to be \(\geqq 0\), so that
\[f(m_1, m_2, \ldots m_n)\geqq f(m_1-u_1, m_2-u_2, \ldots m_n-u_n)\]
follows. We now have a recursion formula, which gives the desired proof at once by induction.

2. If we represent a form \(f\) by the square array of its coefficients, \emph{then in the cases \(n=2, 3, 4\) the positive edge forms with \(M(f)=2\) are:}
\[\begin{vmatrix} 2, & 1 \\ 1, & 2 \end{vmatrix}, \quad \begin{vmatrix} 2, & 1, & 1 \\ 1, & 2, & 1 \\ 1, & 1, & 2 \end{vmatrix}, \quad \begin{vmatrix} 2, & 1, & 1, & 1 \\ 1, & 2, & 1, & 1 \\ 1, & 1, & 2, & 1 \\ 1, & 1, & 1, & 2 \end{vmatrix} \text{ \emph{and} } \begin{vmatrix} 2, & 0, & 0, & 1 \\ 0, & 2, & 0, & 1 \\ 0, & 0, & 2, & 1 \\ 1, & 1, & 1, & 2 \end{vmatrix}\]
\emph{as well as the reduced forms equivalent to these;} the respective determinants are
\[3, 4, 5 \text{ and } 4.\]

\emph{All these forms are extreme forms.} In four-dimensional space there are therefore two essentially different densest lattice packings of equal balls.

In the notation used here, we get the edge forms that are not essentially positive from the positive edge forms for fewer variables by prefixing enough rows and columns consisting entirely of zeros to give square arrays with \(n\) rows.

3. I discussed the cases \(n=5\) and \(n=6\) in a paper in vol. 101 of this Journal. For \(n=5\), \emph{Korkine} and \emph{Zolotareff} determined the extreme classes of forms in Math. Ann. vol. 11.

\Head{\SecKey{18-s12}\HeadMark{18-h1309}{§ 12. Volume of the Reduced Space up to the Determinant Surface}§ 12. Volume of the Reduced Space up to the Determinant Surface.}
By the \emph{volume of a region in the manifold \(A\)} of quadratic forms we mean the value of the \(\frac{n(n+1)}{2}\)-fold integral \NFolio{MK21}{252}\[\int\int\ldots\int da_{11}da_{12}\ldots da_{nn},\]
taken over that region.

1. Let \(D\) be any fixed positive value. We want to prove the theorem:

\emph{The domain \(B(D)\) of the reduced space in which \(D(f)\leqq D\) holds}, and which is therefore on the same side of the determinant surface \(D(f)=D\) as the origin, \emph{has a definite finite volume.}

Since the individual domains of this kind belonging to different values of \(D\) are homothetic to one another about the origin, the volume in question will have the expression \(v_nD^{\frac{n+1}{2}}\), with \(v_n\) a constant depending only on \(n\).

2. By \(B(D, \varepsilon)\) we denote the part of the reduced space in which
\[D(f)\leqq D, \quad a_{11}\geqq\varepsilon\]
holds, with \(\varepsilon\) a positive quantity. These inequalities, together with the inequalities
\[\EqKey{en-eq-1314-44}a_{11}\leqq a_{22}\leqq\cdots\leqq a_{nn}, \quad \pm 2a_{hk}\leqq a_{hh} \quad (h<k), \tag{44.}\]
\[\EqKey{en-eq-1314-45}\lambda_na_{11}a_{22}\cdots a_{nn}\leqq D(f) \tag{45.}\]
for a reduced form, give \emph{upper bounds for the absolute values of all the coordinates in \(B(D, \varepsilon)\)}, and so this region \(B(D, \varepsilon)\) has a definite finite volume.

3. Now if \(\varepsilon>\varepsilon^*>0\), then \(B(D, \varepsilon^*)\) contains the domain \(B(D, \varepsilon)\), and in the part of \(B(D, \varepsilon^*)\) that extends beyond \(B(D, \varepsilon)\) we have, first,
\[\begin{gathered} \varepsilon^*\leqq a_{11}\leqq\varepsilon, \quad |a_{1k}|\leqq\frac{1}{2}a_{11} (k=2, 3, \ldots n), \quad a_{12}\geqq 0, \\ \lambda_na_{11}\frac{\partial D(f)}{\partial a_{11}}\leqq D; \end{gathered}\]
furthermore, \(\sum_{2}^{n}a_{hk}x_hx_k\) is there a form in \(n-1\) variables with determinant \(\frac{\partial D(f)}{\partial a_{11}}\) that satisfies all the conditions of a reduced form in that many variables.

If we now take the result we are to prove as already established for \(n-1\) variables, then in passing from \(B(D, \varepsilon)\) to \(B(D, \varepsilon^*)\) the volume of the region certainly increases by less than the value of the integral \NFolio{MK21}{253}\[\frac{1}{2}\int a_{11}^{n-1}v_{n-1}\left(\frac{D}{\lambda_na_{11}}\right)^{\frac{n}{2}}da_{11}\]
over the range \(0<a_{11}\leqq\varepsilon\), that is, by less than
\[\frac{v_{n-1}}{n\lambda_n^{\frac{n}{2}}}\varepsilon^{\frac{n}{2}}D^{\frac{n}{2}}.\]

It follows \emph{that as \(\varepsilon\) decreases to zero, the volume of \(B(D, \varepsilon)\) tends to a definite finite limit, and this is what defines the volume of \(B(D)\).}

Now that the existence of the constant \(v_n\) has been proved in this way, we can add:

\emph{The volume of \(B(D, \varepsilon)\) is}
\[\EqKey{en-eq-1319-46}<v_nD^{\frac{n+1}{2}} \text{ \emph{and} } >v_nD^{\frac{n+1}{2}}-\tilde{v}_n\varepsilon^{\frac{n}{2}}D^{\frac{n}{2}}, \tag{46.}\]
\emph{where \(\tilde{v}_n\) is short for \(\frac{1}{n}v_{n-1}\lambda_n^{-\frac{n}{2}}\).}

4. We note further:

The domain of the reduced space defined by
\[\EqKey{en-eq-1321-47}D\leqq D(f)\leqq D^*, \quad a_{11}\geqq\varepsilon, \tag{47.}\]
with \(0<D<D^*\) and \(\varepsilon>0\), has a volume that is
\[\EqKey{en-eq-1321-48}<v_n\left(D^{*\frac{n+1}{2}}-D^{\frac{n+1}{2}}\right) \text{ and } >\left(v_n-\tilde{v}_n\frac{\varepsilon^{\frac{n}{2}}}{D^{\frac{1}{2}}}\right)\left(D^{*\frac{n+1}{2}}-D^{\frac{n+1}{2}}\right). \tag{48.}\]

Indeed, the domain \Go{en-eq-1321-47}{(47.)} is contained entirely in the part
\[D\leqq D(f)\leqq D^*\]
of the reduced space, which gives the upper bound in \Go{en-eq-1321-48}{(48.)}.

On the other hand, that domain contains the whole domain
\[D\leqq D(f)\leqq D^*, \quad \vartheta=\frac{\varepsilon}{\sqrt[n]{D}}\leqq\frac{a_{11}}{\sqrt[n]{D(f)}}\]
of the reduced space. The volume of the latter domain is \NFolio{MK21}{254}\(\left(D^{*\frac{n+1}{2}}-D^{\frac{n+1}{2}}\right):D^{\frac{n+1}{2}}\) times the volume of the domain
\[\EqKey{en-eq-1323-49}D(f)\leqq D, \quad \vartheta\leqq\frac{a_{11}}{\sqrt[n]{D(f)}} \tag{49.}\]
of the reduced space, since the domains defined by these last conditions with \(\vartheta\) fixed and different values of \(D\) are homothetic cones from the origin. Finally, the domain of the reduced space defined by \Go{en-eq-1323-49}{(49.)} contains the whole region \(B(D, \varepsilon)\), which gives the lower bound stated in \Go{en-eq-1321-48}{(48.)}.

\Head{\SecKey{18-s13}\HeadMark{18-h1324}{§ 13. Use of Dirichlet Series}§ 13. Use of Dirichlet Series.}
To find the volume \(v_n\), we will now draw mainly on the methods on which \emph{Dirichlet} based his determination of class numbers in the theory of binary forms. Instead of the volume integral over the region \(B(D)\), we will consider the integral over that region of a certain function that is approximately equal to 1 in the greater part of the region, and the expression for this function will allow us to reduce the problem of finding \(v_n\) to that of finding \(v_{n-1}\).

1. Let \(\varepsilon\), \(G\), and \(\sigma\) be positive quantities. In the end, subject to a certain relation among them, we will let \(G\) grow beyond every bound and \(\varepsilon\) and \(\sigma\) decrease to zero. We already assume that \(\sigma<\frac{1}{2}\), \(G>\varepsilon\), and, say, \(\varepsilon\leqq 1\).

\emph{The expression we are concerned with here is the following:}
\[\EqKey{en-eq-1327-50}\Phi(f)=\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}\sum\frac{1}{(f(x_1, \ldots x_n))^{\frac{n}{2}+\sigma}}. \tag{50.}\]
\emph{Here \(f(x_1, \ldots x_n)=\sum a_{hk}x_hx_k\) denotes a positive reduced quadratic form in \(n\) variables, \(D(f)\) its determinant, and the sum is to be taken over all the systems of integers \(x_1\), \(\ldots\) \(x_n\) that satisfy the inequalities}
\[\EqKey{en-eq-1327-51}\varepsilon\leqq f(x_1, \ldots x_n)<G \tag{51.}\]
\emph{and in which \(x_1\), \(\ldots\) \(x_n\) have no common divisor \(>1\).}

\NFolio{MK21}{255}2. On the other hand, let \(\Psi(f)\) be the value of the expression \Go{en-eq-1327-50}{(50.)} if the sum in it is taken without exception over \emph{all} integral systems \(x_1\), \(\ldots\) \(x_n\) that satisfy the conditions \Go{en-eq-1327-51}{(51.)}. \emph{In defining \(\Psi(f)\), then, we drop the condition that \(x_1\), \(\ldots\) \(x_n\) must be relatively prime.}

Let us recall the fact we found in \Go{en-18-s7}{§ 7}, 1:

\emph{If \(x_1\), \(\ldots\) \(x_n\) are integers \(\neq 0, \ldots 0\) and \(x_h\) is the last nonzero number among them, then for these integers we have}
\[f(x_1, \ldots x_n)\geqq\lambda_na_{hh}.\]

3. We base our study of the expression \(\Psi(f)\) on the following facts.

If we interpret \(x_1\), \(\ldots\) \(x_n\) as the coordinates of a point in an \(n\)-dimensional space \(\mathfrak{R}_n\), then
\[\EqKey{en-eq-1332-52}f(x_1, \ldots x_n)<T, \tag{52.}\]
if \(T\) is a positive constant, represents \emph{the interior of an \(n\)}-dimensional \emph{ellipsoid} in this space. \emph{The volume of this ellipsoid in \(x_1\), \(\ldots\) \(x_n\) has the value}
\[\gamma_n\frac{(\sqrt{T})^n}{\sqrt{D(f)}}, \tag{53.}\]
where
\[\EqKey{en-eq-1332-54}\gamma_n=\frac{\pi^{\frac{n}{2}}}{\Gamma\left(1+\frac{n}{2}\right)}=\frac{\pi^{\left[\frac{n}{2}\right]}}{\frac{n}{2}\left(\frac{n}{2}-1\right)\cdots\left(\frac{n}{2}-\left[\frac{n-1}{2}\right]\right)} \tag{54.}\]
is the volume of an \(n\)-dimensional ball of radius 1 (cf. \Go{en-18-s9}{§ 9}).

We note further that \emph{the cubical region}
\[\EqKey{en-eq-1333-55}-\frac{1}{2}\leqq x_1\leqq\frac{1}{2}, \ldots -\frac{1}{2}\leqq x_n\leqq\frac{1}{2}, \tag{55.}\]
by the inequalities \Go{en-eq-1314-44}{(44.)}, \emph{lies entirely in the ellipsoid}
\[\EqKey{en-eq-1333-56}f(x_1, \ldots x_n)\leqq\frac{n(n+1)}{8}a_{nn}. \tag{56.}\]

\NFolio{MK21}{256}From these facts we find \emph{an approximate count of the integral systems (lattice points) \(x_1\), \(\ldots\) \(x_n\) that satisfy condition} \Go{en-eq-1332-52}{(52.)}.

We construct a cube centered at each of the lattice points in question, with faces parallel to the coordinate planes and edge length 1, that is, in each case the cube given by translating the cube \Go{en-eq-1333-55}{(55.)} from the origin to the lattice point in question.

Since we can enclose each of these cubes in an ellipsoid homothetic to \Go{en-eq-1333-56}{(56.)}, \emph{the entire region occupied by these cubes lies wholly within the domain of the ellipsoid}
\[f(x_1, \ldots x_n)<\left(\sqrt{T}+\sqrt{\frac{n(n+1)}{8}a_{nn}}\right)^2.\]
None of these cubes penetrates another, and each has volume 1. Hence the number of lattice points in question is certainly
\[<\frac{\gamma_n}{\sqrt{D(f)}}\left(\sqrt{T}+\sqrt{\frac{n(n+1)}{8}a_{nn}}\right)^n.\]
We write for short
\[\gamma_n\left\{\left(1+\sqrt{\frac{n(n+1)}{8\lambda_n}}\right)^n-1\right\}=\varkappa_n,\]
and we can assert:

\emph{The number of integral solutions of}
\[f(x_1, \ldots x_n)<T\]
\emph{is, if \(T\geqq\lambda_na_{nn}\), certainly}
\[\EqKey{en-eq-1337-57}<\frac{1}{\sqrt{D(f)}}\left(\gamma_nT^{\frac{n}{2}}+\varkappa_n(\lambda_na_{nn})^{\frac{1}{2}}T^{\frac{n-1}{2}}\right). \tag{57.}\]

On the other hand, we can see that \emph{the cubes just constructed, if \(T>\frac{n(n+1)}{8}a_{nn}\), certainly cover the entire domain of the smaller ellipsoid}
\[f(x_1, \ldots x_n)<\left(\sqrt{T}-\sqrt{\frac{n(n+1)}{8}a_{nn}}\right)^2,\]
and from this we deduce the following further fact:

\NFolio{MK21}{257}\emph{The number of integral solutions of}
\[f(x_1, \ldots x_n)<T\]
\emph{is, if \(T\geqq\lambda_na_{nn}\), certainly}
\[\EqKey{en-eq-1339-58}>\frac{1}{\sqrt{D(f)}}\left(\gamma_nT^{\frac{n}{2}}-\varkappa_n(\lambda_na_{nn})^{\frac{1}{2}}T^{\frac{n-1}{2}}\right). \tag{58.}\]

From the two bounds in \Go{en-eq-1337-57}{(57.)} and \Go{en-eq-1339-58}{(58.)} we also find:

\emph{If \(T\geqq\lambda_na_{nn}\) and \(t\) is a value \(>1\), then the number of integral systems \(x_1\), \(\ldots\) \(x_n\) that satisfy the inequalities}
\[T\leqq f(x_1, \ldots x_n)<Tt\]
\emph{lies in any case between the two bounds}
\[\EqKey{en-eq-1341-59}\frac{1}{\sqrt{D(f)}}\left(\gamma_n(t^{\frac{n}{2}}-1)T^{\frac{n}{2}}\pm\varkappa_n(t^{\frac{n-1}{2}}+1)(\lambda_na_{nn})^{\frac{1}{2}}T^{\frac{n-1}{2}}\right). \tag{59.}\]

4. \emph{To begin with, we collect those terms of \(\Psi(f)\) in which \(f\geqq\lambda_na_{nn}\) and in which at any rate} \emph{also \(f\geqq\varepsilon\).} Let \(T_n\) be the larger of the two lower bounds \(\varepsilon\) and \(\lambda_na_{nn}\) (or their common value). On the strength of the last statement, we can at once bound the whole sum of the terms of \(\Psi(f)\) in question from above and below.

Let \(G>\lambda_na_{nn}\). We put \(G=T_nt^l\), with the exponent \(l\) a positive integer and the value \(t>1\), and divide the interval \(T_n\leqq f<G\) at \(T_nt\), \(\ldots\) \(T_nt^{l-1}\) into the \(l\) intervals
\[T_n\leqq f<T_nt, \ldots T_nt^{l-1}\leqq f<G.\]

For each interval, we use \Go{en-eq-1341-59}{(59.)} to find an upper (or lower) bound for the number of integral systems \(x_1\), \(\ldots\) \(x_n\) for which \(f\) falls in the interval, and in the denominators of the corresponding terms of \(\Psi(f)\) we replace the quantity \(f(x_1, \ldots x_n)\) by the lower (or upper) endpoint of the interval. This gives us an upper (or lower) bound for that sum of terms of \(\Psi(f)\).

\emph{First we find that this part of \(\Psi(f)\) is}
\[\EqKey{en-eq-1345-60}<\left\{\gamma_n\frac{\sigma(t^{\frac{n}{2}}-1)}{\left(1-\frac{1}{t^{\sigma}}\right)}\left(\frac{1}{T_n^{\sigma}}-\frac{1}{G^{\sigma}}\right)+\varkappa_n(t^{\frac{n-1}{2}}+1)\frac{\sigma}{1-\frac{1}{t^{\frac{1}{2}+\sigma}}}T_n^{\frac{1}{2}}\left(\frac{1}{T_n^{\frac{1}{2}+\sigma}}-\frac{1}{G^{\frac{1}{2}+\sigma}}\right)\right\}(D(f))^{\frac{\sigma}{n}}. \tag{60.}\]

\NFolio{MK21}{258}5. Let \(D\) be a fixed positive quantity. \emph{For the moment we take \(f\) to lie specifically in the region \(B(D, \varepsilon)\).} Then \(a_{11}\geqq\varepsilon\), and from \Go{en-eq-1314-44}{(44.)} and \Go{en-eq-1314-45}{(45.)} we have
\[\lambda_n\varepsilon^n\leqq D(f)\leqq D, \quad \lambda_n\varepsilon\leqq\lambda_na_{nn}\leqq\frac{D}{\varepsilon^{n-1}}.\]

\emph{In the limiting process we have in mind}
\[\lim\varepsilon=0, \quad \lim\sigma=0, \quad \lim G=\infty, \tag{61.}\]
\emph{we arrange \(\sigma\), \(\varepsilon\), \(G\) in such a way that}
\[\lim\varepsilon^{\sigma}=1, \quad \lim G^{-\sigma}=0 \tag{62.}\]
\emph{holds.} Then we will also have \(\lim T_n^{\sigma}=1\).

Further, we can choose \(l\) as an integer depending on \(\varepsilon\), \(\sigma\), and \(G\) so that in this process
\[\frac{1}{\log t}=\frac{\sigma l}{\sigma(\log G-\log T_n)}\]
tends to infinity, but \(\frac{\sigma}{\log t}\) tends to zero. Then \(\log t\) tends to zero, and so \(t\) tends to 1. Under these conditions, \emph{the term with \(\varkappa_n\) in} \Go{en-eq-1345-60}{(60.)} \emph{tends to zero.} In the first term, with coefficient \(\gamma_n\), the factor is
\[\frac{\sigma(t^{\frac{n}{2}}-1)}{\left(1-\frac{1}{t^{\sigma}}\right)}=\frac{n}{2}t^{\sigma}t^{*\frac{n}{2}-\sigma},\]
where \(t^*\) is an intermediate value between 1 and \(t\), and \emph{this first term in} \Go{en-eq-1345-60}{(60.)} \emph{tends to \(\frac{n}{2}\gamma_n\).}

We get the corresponding lower bound for the part of \(\Psi(f)\) in question from \Go{en-eq-1345-60}{(60.)} by subtracting the second term instead of adding it and giving both terms the additional factor \(t^{-\frac{n}{2}-\sigma}\). It is clear \emph{that under the stated assumptions this lower bound too tends to the value \(\frac{n}{2}\gamma_n\).}

6. We \emph{next have to estimate those terms of the expression \(\Psi(f)\) in which \(f\) is indeed \(\geqq\varepsilon\) but turns out to be \(<\lambda_na_{nn}\).} Since the constant satisfies \(\lambda_n<1\) and \(a_{11}\) is the minimum of \(f\), in all terms of \(\Psi(f)\) we will always have \(f>\lambda_na_{11}\).

We collect \emph{all the terms of \(\Psi(f)\)}, if there are any, \emph{in which} \NFolio{MK21}{259}\[\left.\begin{aligned} \lambda_na_{hh}&\leqq \\ \varepsilon&\leqq \end{aligned}\right\}f(x_1, \ldots x_n)<\lambda_na_{h+1, h+1}\]
\emph{holds}, where \(h\) can be one of the numbers \(1, 2, \ldots n-1\). Let \(T_h\) be the larger of the two quantities \(\lambda_na_{hh}\), \(\varepsilon\), or their common value. \emph{Since \(f<\lambda_na_{h+1, h+1}\), the numbers \(x_{h+1}\), \(\ldots\) \(x_n\) must all be zero here}; so the sum of all the terms in question is certainly less than the value of the infinite series
\[\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}\sum\frac{1}{(f(x_1, \ldots x_h, 0, \ldots 0))^{\frac{n}{2}+\sigma}},\]
taken over \emph{all} integral systems \(x_1\), \(\ldots\) \(x_h\) for which
\[T_h\leqq f(x_1, \ldots x_h, 0, \ldots 0)\]
holds.

We apply the result derived in formula \Go{en-eq-1341-59}{(59.)} to the case of forms in \(h\) variables, and find that the number of integral systems \(x_1\), \(\ldots\) \(x_h\) for which the restriction
\[T_ht^j\leqq f(x_1, \ldots x_h, 0, \ldots 0)<T_ht^{j+1} \quad (j\geqq 0)\]
holds, with \(t\) taken to be a fixed positive constant (say 2), is less than a quantity
\[\overline{\gamma}_h\frac{(T_ht^j)^{\frac{h}{2}}}{\sqrt{a_{11}a_{22}\cdots a_{hh}}},\]
where \(\overline{\gamma}_h\) is a certain positive constant depending only on \(h\). The sum of the terms in question is then certainly
\[<\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}\frac{\overline{\gamma}_h}{\left(1-\frac{1}{t^{\frac{n-h}{2}+\sigma}}\right)T_h^{\frac{n-h}{2}+\sigma}\sqrt{a_{11}a_{22}\cdots a_{hh}}}.\]

In the denominator we use
\[\lambda_n^{-\frac{n-h-1}{2}}T_h^{\frac{n-h}{2}+\sigma}\sqrt{a_{11}a_{22}\cdots a_{hh}}\geqq\varepsilon^{\frac{1}{2}+\sigma}a_{hh}^{\frac{n-h-1}{2}}\sqrt{a_{11}a_{22}\cdots a_{hh}}\geqq\varepsilon^{\frac{1}{2}+\sigma}a_{11}^{\frac{n-1}{2}},\]
and with this we come at once to the result:

\NFolio{MK21}{260}\emph{The sum of all the terms in \(\Psi(f)\) that correspond to the conditions}
\[\varepsilon\leqq f(x_1, \ldots x_n)<\lambda_na_{nn}\]
\emph{is}
\[\EqKey{en-eq-1354-63}<\mu_n\frac{\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}}{\varepsilon^{\frac{1}{2}+\sigma}a_{11}^{\frac{n-1}{2}}}, \tag{63.}\]
\emph{where \(\mu_n\) denotes a certain constant depending only on \(n\).}

7. \emph{Now we again take the form \(f\) to lie specifically in the domain \(B(D, \varepsilon)\)}, so that \(D(f)\leqq D\), \(a_{11}\geqq\varepsilon\). \emph{We also choose \(\sigma\) in relation to \(\varepsilon\) so that for} \(\lim\varepsilon=0\) \emph{we also have}
\[\lim\left(\frac{\sigma}{\varepsilon^{\frac{n}{2}}}\right)=0.\]
Then of itself
\[\log(\varepsilon^{\sigma})=(\sigma\varepsilon^{-\frac{n}{2}})(\varepsilon^{\frac{n}{2}}\log\varepsilon)\]
will tend to zero, and so \(\varepsilon^{\sigma}\) to 1. The expression \Go{en-eq-1354-63}{(63.)} above will now tend to zero for the form \(f\), and we arrive at the result:

\emph{If \(f\) lies in the domain \(B(D, \varepsilon)\), then the value of \(\Psi(f)\) can be enclosed between two bounds that, under the hypotheses}
\[\EqKey{en-eq-1356-64}\lim\varepsilon=0, \quad \lim\left(\frac{\sigma}{\varepsilon^{\frac{n}{2}}}\right)=0, \quad \lim G^{-\sigma}=0, \tag{64.}\]
\emph{both tend to the value \(\frac{n}{2}\gamma_n\) at the same time.}

8. Let \emph{\(f\) still lie specifically in \(B(D, \varepsilon)\).} To pass from the expression \(\Psi(f)\) to the expression \(\Phi(f)\) we actually need, let \emph{\(\Psi_d\) denote the value of the expression} \Go{en-eq-1327-50}{(50.)} \emph{if the sum in it is taken over all integral systems \(x_1\), \(\ldots\) \(x_n\) satisfying the conditions \(\varepsilon\leqq f<G\) in which \(x_1\), \(\ldots\) \(x_n\) are all divisible by a certain positive number \(d\).} For values of \(d\) with \(d^2\varepsilon\geqq G\) there will be no systems \(x_1\), \(\ldots\) \(x_n\) of the kind just described, so we set \(\Psi_d=0\). \emph{The sum \(\Psi(f)\) dealt with earlier is the sum \(\Psi_1\).}

\NFolio{MK21}{261}We now pass from \(\Psi_1\) to the sum \(\Phi(f)\) we seek by going through the prime numbers \(2,\penalty300  3,\penalty300  5,\penalty300  \ldots\) and successively removing from the sum \(\Psi_1\) all the terms in which 2 divides all of \(x_1\), \(\ldots\) \(x_n\), or else 3 divides them all, or else 5 divides them all, etc.\Fn{Cf. \emph{Lipschitz}, Über die asymptotischen Gesetze von gewissen Gattungen zahlentheoretischer Funktionen, Monatsbericht der Berliner Akademie 1865, p. 174.}

\emph{This gives}
\[\EqKey{en-eq-1359-65}\Phi(f)=\Psi_1-\Psi_2-(\Psi_3-\Psi_6)-(\Psi_5-\Psi_{10}-\Psi_{15}+\Psi_{30})-\cdots. \tag{65.}\]

The way to form this series is best described by expanding the infinite product over all primes \(p=2,\penalty300  3,\penalty300  5,\penalty300  \ldots\),
\[\EqKey{en-eq-1360-66}\prod\left(1-\frac{1}{p^s}\right)=1-\frac{1}{2^s}-\left(\frac{1}{3^s}-\frac{1}{6^s}\right)-\left(\frac{1}{5^s}-\frac{1}{10^s}-\frac{1}{15^s}+\frac{1}{30^s}\right)-\cdots, \tag{66.}\]
and assigning to each term \(\pm\frac{1}{d^s}\) in the expansion a term \(\pm\Psi_d\) \emph{with the same sign} \(\pm\) in the series \Go{en-eq-1359-65}{(65.)}.

If \(s=n+2\sigma\) here, the series \Go{en-eq-1360-66}{(66.)} converges absolutely and its value is the reciprocal of the sum
\[S_s=1+\frac{1}{2^s}+\frac{1}{3^s}+\frac{1}{4^s}+\cdots. \tag{67.}\]
over all positive integers.

If we set the variables \(x_h=dy_h\) in the terms of \(\Psi_d\), then in them \(f(x_1, \ldots x_n)=d^2f(y_1, \ldots y_n)\), and since \(f\) is to lie in \(B(D, \varepsilon)\), so that by assumption the minimum of \(f\) is \(\geqq\varepsilon\), we have to take the sum in \(\Psi_d\) over all integral systems \(y_1\), \(\ldots\) \(y_n\) for which
\[\varepsilon\leqq f(y_1, \ldots y_n)<\frac{G}{d^2}\]
holds.

Now let us take \(d^*\) to be an integer chosen as a function of \(\sigma\) in such a way that the sum of the absolute values of all terms in \Go{en-eq-1360-66}{(66.)} corresponding to values \(d>d^*\) is arbitrarily close to zero and that, on the other hand, under the hypotheses \Go{en-eq-1356-64}{(64.)} we also have \(\lim(d^{*\sigma})=1\). Then by the result of 7., for \(d\leqq d^*\) we will certainly have under the hypotheses \Go{en-eq-1356-64}{(64.)} \NFolio{MK21}{262}\[\lim\left(\Psi_d:\frac{1}{d^{n+2\sigma}}\right)=\frac{n}{2}\gamma_n.\]
But if \(d>d^*\), at least the relation
\[0\leqq\Psi_d\leqq\frac{1}{d^{n+2\sigma}}\Psi_1.\]
holds.

In view of these facts it is clear that under those hypotheses
\[\lim\Phi(f)=\frac{n}{2}\gamma_n\lim\prod\left(1-\frac{1}{p^{n+2\sigma}}\right)=\frac{n}{2}\frac{\gamma_n}{S_n}. \tag{68.}\]

We have thus arrived at the following result:

\emph{For all forms \(f\) in the entire region \(B(D, \varepsilon)\), the value of the function \(\Phi(f)\) lies between two bounds that, under the hypotheses} \Go{en-eq-1356-64}{(64.)}, \emph{both tend to the value \(\frac{n}{2}\frac{\gamma_n}{S_n}\) at the same time.}

9. \emph{Now let the minimum \(a_{11}\) of \(f\) have an arbitrary value.} Then \Go{en-eq-1345-60}{(60.)} allows us to find \emph{a constant \(\nu_n\) as an upper bound for the sum of the terms of \(\Psi(f)\) in which, besides \(\varepsilon\leqq f\), we have \(\lambda_na_{nn}\leqq f\)}, and \emph{for the sum of the remaining terms of \(\Psi(f)\)} we have \emph{the upper bound} \Go{en-eq-1354-63}{(63.)}. These upper bounds apply all the more to the value of the sum \(\Phi(f)\), and we find:

\emph{We always have}
\[\EqKey{en-eq-1368-69}0\leqq\Phi(f)<\mu_n\frac{\sigma(D(f))^{\frac{1}{2}+\frac{\sigma}{n}}}{\varepsilon^{\frac{1}{2}+\sigma}a_{11}^{\frac{n-1}{2}}}+\nu_n, \tag{69.}\]
\emph{where \(\mu_n\) and \(\nu_n\) are two positive constants depending only on \(n\).}

10. Now let \(\delta\) \emph{be a positive quantity \(\leqq\varepsilon\), and let us consider the \(\frac{n(n+1)}{2}\)-fold integral}
\[\EqKey{en-eq-1369-70}J(\delta)=\int\int\ldots\int\Phi(f)da_{11}da_{12}\ldots da_{nn} \tag{70.}\]
\emph{of the function \(\Phi(f)\) defined in} \Go{en-eq-1327-50}{(50.)}, \emph{taken over the part \(B(D, \delta)\) of the reduced space defined by}
\[D(f)\leqq D, \quad a_{11}\geqq\delta.\]

\NFolio{MK21}{263}If we take \(\delta=\varepsilon\) to begin with, the result of 8., together with the theorems in \Go{en-18-s12}{§ 12}, shows that under the hypotheses \Go{en-eq-1356-64}{(64.)} we certainly have
\[\lim J(\varepsilon)=\frac{n}{2}\frac{\gamma_n}{S_n}v_nD^{\frac{n+1}{2}}.\]

Now let \(\delta<\varepsilon\). In the domain by which the region \(B(D, \delta)\) extends beyond \(B(D, \varepsilon)\) we also use the upper bound \Go{en-eq-1368-69}{(69.)} for the function \(\Phi(f)\). The volume of this added domain is certainly \(<\tilde{v}_n\varepsilon^{\frac{n}{2}}D^{\frac{n}{2}}\) by \Go{en-18-s12}{§ 12}. In the first term of \Go{en-eq-1368-69}{(69.)} we replace \((D(f))^{\frac{\sigma}{n}}\) by its upper bound \(D^{\frac{\sigma}{n}}\). We also find an upper bound for the \(\frac{n(n+1)}{2}\)-fold integral
\[\int\int\cdots\int\frac{(D(f))^{\frac{1}{2}}}{a_{11}^{\frac{n-1}{2}}}da_{11}da_{12}\ldots da_{nn},\]
taken over the entire region \(B(D, \delta)\), by proceeding much as in \Go{en-18-s12}{§ 12}. We integrate with respect to \(a_{22}\), \(a_{23}\), \(\ldots\) \(a_{nn}\), first over the surfaces \(\frac{\partial D(f)}{\partial a_{11}}=\text{const.}\), and then with respect to \(a_{12}\), \(\ldots\) \(a_{1n}\), and find that the integral in question is (cf. \Go{en-18-s12}{§ 12}, 3)
\[<\int\frac{a_{11}^{\frac{1}{2}}}{a_{11}^{\frac{n-1}{2}}}\frac{1}{2}a_{11}^{n-1}da_{11}\int C^{\frac{1}{2}}v_{n-1}d\left(C^{\frac{n}{2}}\right),\]
with integration over the region
\[0<\lambda_na_{11}^n\leqq D, \quad 0<\lambda_na_{11}C\leqq D.\]
The double integral here becomes
\[\frac{n}{n+1}v_{n-1}\left(\frac{D}{\lambda_n}\right)^{\frac{n+1}{2}}\int\frac{1}{2}a_{11}^{-\frac{1}{2}}da_{11}=\frac{n}{n+1}v_{n-1}\left(\frac{D}{\lambda_n}\right)^{\frac{n+1}{2}+\frac{1}{2n}}.\]

If we now take into account \emph{that the first term of} \Go{en-eq-1368-69}{(69.)} \emph{still contains the factor \(\frac{\sigma}{\varepsilon^{\frac{1}{2}+\sigma}}\), which tends to zero under the hypotheses} \Go{en-eq-1356-64}{(64.)}, we can finally state the theorem:

\NFolio{MK21}{264}\emph{The integral \(J(\delta)\) taken over the region \(B(D, \delta)\), with \(\delta\) an arbitrary value \(\leqq\varepsilon\), lies between two bounds that under the hypotheses} \Go{en-eq-1356-64}{(64.)} \emph{both tend to the value}
\[\frac{n}{2}\frac{\gamma_n}{S_n}v_nD^{\frac{n+1}{2}}. \tag{71.}\]

\Head{\SecKey{18-s14}\HeadMark{18-h1374}{§ 14. Evaluation of the Volume}§ 14. Evaluation of the Volume.}
On the strength of this theorem we can now reduce the calculation of \(v_n\) to that of \(v_{n-1}\).

1. If \(p_1\), \(p_2\), \(\ldots\), \(p_n\) are \(n\) integers \emph{with no common divisor \(>1\)}, we can always find integral unimodular substitutions \(P\) \emph{with these numbers as their first column}. If \(P_0\) is one such substitution and \(P\) is any substitution of this kind, then \emph{the first column of the substitution \(P_0^{-1}P\) consists of the numbers} \(1, 0, \ldots 0\), just as in the identity substitution, and \emph{in each case we can write \(P=P_0QR\) in a definite way}, with \(Q\) leaving the first variable completely unchanged, so that \emph{the first row of \(Q\) is also} \(1, 0, \ldots 0\), and with \(R\) \emph{a substitution of the form}
\[y_1=z_1+r_2z_2+\cdots+r_nz_n, \quad y_2=z_2, \ldots, \quad y_n=z_n.\]

2. Now let \(\varepsilon\), \(G\), \(\sigma\), and \(\delta\leqq\varepsilon\) be as in \Go{en-18-s13}{§ 13}, and let \(f\) be a form in the region \(B(D, \delta)\). Next let \(p_1\), \(p_2\), \(\ldots\), \(p_n\) be integers \emph{with no common divisor \(>1\)} such that
\[\EqKey{en-eq-1377-72}\varepsilon\leqq f(p_1, p_2, \ldots p_n)=b_{11}<G. \tag{72.}\]
We introduce \(P_0\), \(P\), \(Q\), \(R\) as just described. The form that results from applying \(P=P_0QR\) to \(f\) has \(b_{11}\) \emph{as its first coefficient.} We write this form as
\[\EqKey{en-eq-1377-73}\varphi=\sum b_{hk}y_hy_k=b_{11}\left(y_1+\frac{b_{12}}{b_{11}}y_2+\cdots+\frac{b_{1n}}{b_{11}}y_n\right)^2+\psi \tag{73.}\]
\[\EqKey{en-eq-1377-74}\psi=c_{22}y_2^2+2c_{23}y_2y_3+\cdots+c_{nn}y_n^2, \tag{74.}\]
where
\[\EqKey{en-eq-1377-75}c_{hk}=b_{hk}-\frac{b_{1h}b_{1k}}{b_{11}} \quad (h\leqq k; h, k=2, 3, \ldots n) \tag{75.}\]
\NFolio{MK21}{265}defines the coefficients. The determinant of \(\psi\) is then
\[=\frac{D(f)}{b_{11}}.\]

We may \emph{first take \(P_0\) to be any unimodular substitution with \(p_1\), \(p_2\), \(\ldots\), \(p_n\) as its first column}, and then determine \(Q\) so that \emph{the form \(\psi(y_2, y_3, \ldots y_n)\) in \(n-1\) variables} is \emph{reduced} as such, and thus satisfies certain linear inequalities
\[\EqKey{en-eq-1378-76}\sum' m_{hk}c_{hk}\geqq 0 \quad (h, k=2, 3, \ldots n), \tag{76.}\]
finite in number and to be specified as in \Go{en-18-s5}{§ 5} and \Go{en-18-s6}{§ 6}; in general the choice for \(Q\) will be between two opposite substitutions \(Q^*\), \(-Q^*\). Next we can choose \(R\) \emph{so that all the inequalities}
\[\EqKey{en-eq-1378-77}\pm\frac{b_{12}}{b_{11}}\leqq\frac{1}{2}, \ldots \pm\frac{b_{1n}}{b_{11}}\leqq\frac{1}{2} \tag{77.}\]
\emph{hold}, and finally we can decide between \(Q^*\) and \(-Q^*\) \emph{so that}
\[\EqKey{en-eq-1378-78}b_{12}\geqq 0 \tag{78.}\]
\emph{holds.} These requirements then determine \(Q\), \(R\), and hence \(P=P_0QR\) \emph{uniquely} if equality occurs in none of the inequalities \Go{en-eq-1378-76}{(76.)}, \Go{en-eq-1378-77}{(77.)}, \Go{en-eq-1378-78}{(78.)} under consideration.

3. \emph{Now let \(\vartheta\) be a positive value \(\leqq\delta\), and consider the region of all forms \(\varphi\) for which the conditions}
\[\EqKey{en-eq-1379-79}\varepsilon\leqq b_{11}<G, \quad D(\varphi)\leqq D, \quad \vartheta\leqq c_{22} \tag{79.}\]
\emph{hold and which also satisfy all the inequalities} \Go{en-eq-1378-76}{(76.)}, \Go{en-eq-1378-77}{(77.)}, \Go{en-eq-1378-78}{(78.)}.

The minimum of a form \(\varphi\) written as in \Go{en-eq-1377-73}{(73.)}, \Go{en-eq-1377-74}{(74.)} is certainly no greater than the minimum of the binary form
\[b_{11}\left(y_1+\frac{b_{12}}{b_{11}}y_2\right)^2+c_{22}y_2^2,\]
and this latter minimum is (cf. \Go{en-18-s5}{§ 5}, 1.) \(\leqq\sqrt{\frac{4}{3}b_{11}c_{22}}\). If \(\varphi\) is to be equivalent to a form \(f\) in \(B(D, \delta)\) and \Go{en-eq-1377-72}{(72.)} is to hold, we must therefore have
\[\delta\leqq\sqrt{\frac{4}{3}Gc_{22}},\]
\NFolio{MK21}{266}and \(\varphi\) \emph{will certainly lie in the above region provided we take \(\vartheta=\frac{3\delta^2}{4G}\).}

On the other hand, any quantity that \(\varphi\) can represent by means of integers \(y_1\), \(y_2\), \(\ldots\), \(y_n\) not all zero is either \(\geqq c_{22}\geqq\vartheta\), since \(c_{22}\) is the minimum of \(\psi\), or, if \(y_2\), \(\ldots\), \(y_n\) are all zero, is still \(\geqq b_{11}\geqq\varepsilon\geqq\delta\geqq\vartheta\). \emph{Thus the reduced forms \(f\) equivalent to the forms \(\varphi\) of the above region must always lie in \(B(D, \vartheta)\).}

For the coefficients \(b_{11}\), \(b_{22}\), \(\ldots\), \(b_{nn}\) in \(\varphi\) we can give certain upper bounds depending only on \(\varepsilon\), \(G\), \(\vartheta\), \(D\). Thus, for given values of these quantities, from the outset only a \emph{finite} number of integral unimodular substitutions \(P\) come into consideration as possible ways of taking a reduced form \(f\) in \(B(D, \vartheta)\) to a form \(\varphi\) satisfying \Go{en-eq-1378-76}{(76.)}, \Go{en-eq-1378-77}{(77.)}, \Go{en-eq-1378-78}{(78.)}, \Go{en-eq-1379-79}{(79.)}.

\emph{The whole of the above region of forms \(\varphi\) is thus spread over a finite number of the chambers \(B_P\) equivalent to the reduced space \(B\).} Suppose further that \(\varphi\) lies neither on the walls bounding these chambers nor on any of the surfaces specified by equality in \Go{en-eq-1378-76}{(76.)}, \Go{en-eq-1378-77}{(77.)}, \Go{en-eq-1378-78}{(78.)}; then, on the one hand, the reduced form \(f\) equivalent to \(\varphi\), as well as the pair of opposite integral unimodular substitutions \(P\), \(-P\) that take \(f\) to \(\varphi\), are \emph{uniquely} determined; and on the other hand, there is no integral unimodular substitution \(P^*\) distinct from \(P\) and \(-P\) with the same first column as \(P\) or \(-P\) that takes \(f\) to \emph{another} form \(\varphi^*\) also satisfying all those inequalities \Go{en-eq-1378-76}{(76.)}, \Go{en-eq-1378-77}{(77.)}, \Go{en-eq-1378-78}{(78.)}, \Go{en-eq-1379-79}{(79.)}.

4. \emph{We now form the \(\frac{n(n+1)}{2}\)-fold integral}
\[K(\vartheta)=\int\int\cdots\int 2\sigma\frac{(D(\varphi))^{\frac{1}{2}+\frac{\sigma}{n}}}{b_{11}^{\frac{n}{2}+\sigma}}db_{11}db_{12}\ldots db_{nn}, \tag{80.}\]
\emph{taken over the whole region that the inequalities} \Go{en-eq-1378-76}{(76.)}, \Go{en-eq-1378-77}{(77.)}, \Go{en-eq-1378-78}{(78.)}, \Go{en-eq-1379-79}{(79.)} \emph{define.} The facts just established give the following relation between this integral and the integral \(J(\delta)\) introduced in \Go{en-eq-1369-70}{(70.)}:

\emph{When \(\delta\leqq\varepsilon\), we have:}
\[\EqKey{en-eq-1385-81}J(\delta)<K\left(\frac{3\delta^2}{4G}\right)<J\left(\frac{3\delta^2}{4G}\right). \tag{81.}\]

\NFolio{MK21}{267}To evaluate the integral \(K(\vartheta)\), we first replace \(b_{22}\), \(b_{23}\), \(\ldots\), \(b_{nn}\) by \(c_{22}\), \(c_{23}\), \(\ldots\), \(c_{nn}\) according to \Go{en-eq-1377-75}{(75.)}, a change whose Jacobian determinant has value 1. Next we integrate with respect to \(c_{22}\), \(c_{23}\), \(\ldots\), \(c_{nn}\), \emph{first over surfaces on which the determinant of \(\psi\) is constant}, and then over all values \(C\) of this determinant that come into consideration. Finally we also integrate with respect to \(b_{12}\), \(\ldots\), \(b_{1n}\).

Applying the result given in \Go{en-18-s12}{§ 12}, \Go{en-eq-1321-47}{(47.)} and \Go{en-eq-1321-48}{(48.)}, to the case of \(n-1\) variables, we thus find as an \emph{upper bound for \(K(\vartheta)\)} the value
\[\int 2\sigma b_{11}^{\frac{1}{2}+\frac{\sigma}{n}}\frac{1}{2}\frac{b_{11}^{n-1}db_{11}}{b_{11}^{\frac{n}{2}+\sigma}}\int C^{\frac{1}{2}+\frac{\sigma}{n}}v_{n-1}d\left(C^{\frac{n}{2}}\right),\]
taken over the region
\[\varepsilon\leqq b_{11}<G, \quad 0<b_{11}C\leqq D,\]
that is,
\[\frac{n}{n+1+\frac{2\sigma}{n}}v_{n-1}D^{\frac{n+1}{2}+\frac{\sigma}{n}}\left(\frac{1}{\varepsilon^{\sigma}}-\frac{1}{G^{\sigma}}\right). \tag{82.}\]
We then have a \emph{lower bound for the integral \(K(\vartheta)\)}, which \emph{is obtained from this upper bound by subtracting}
\[\int\sigma b_{11}^{\frac{n}{2}-\frac{1}{2}-\sigma+\frac{\sigma}{n}}db_{11}\int C^{\frac{\sigma}{n}}\vartheta^{\frac{n-1}{2}}\tilde{v}_{n-1}d\left(C^{\frac{n}{2}}\right);\]
this last expression is
\[=\frac{n}{n+\frac{2\sigma}{n}}\tilde{v}_{n-1}D^{\frac{n}{2}+\frac{\sigma}{n}}\frac{\sigma}{\frac{1}{2}-\sigma}\vartheta^{\frac{n-1}{2}}\left(G^{\frac{1}{2}-\sigma}-\varepsilon^{\frac{1}{2}-\sigma}\right) \tag{83.}\]
\emph{and tends to zero for \(\vartheta\leqq\frac{3\varepsilon^2}{4G}\) under the assumptions} \Go{en-eq-1356-64}{(64.)}.

Using the inequalities \Go{en-eq-1385-81}{(81.)} and the theorem on the integral \(J(\delta)\) established in \Go{en-18-s13}{§ 13}, item 10, we now carry out the limiting process \Go{en-eq-1356-64}{(64.)} and arrive at the following \emph{recurrence formula:}
\[\frac{n}{2}\frac{\gamma_n}{S_n}v_n=\frac{n}{n+1}v_{n-1}. \tag{84.}\]
Since \(v_1=1\), inserting the value of \(\gamma_n\) (cf. \Go{en-eq-1332-54}{(54.)}) gives us \NFolio{MK21}{268}this \emph{expression for \(v_n\)}:
\[v_n=\frac{2}{n+1}\frac{\Gamma\left(\frac{2}{2}\right)\Gamma\left(\frac{3}{2}\right)\cdots\Gamma\left(\frac{n}{2}\right)}{\left(\Gamma\left(\frac{1}{2}\right)\right)^{2+3+\cdots+n}}S_2S_3\ldots S_n. \tag{85.}\]
Here \(\Gamma\) is the symbol for the gamma function, and \(S_k\) stands for the value of the infinite series
\[1+\frac{1}{2^k}+\frac{1}{3^k}+\frac{1}{4^k}+\cdots.\]

\Head{\SecKey{18-s15}\HeadMark{18-h1389}{§ 15. Maximum Density in Lattice Packings of Spheres}§ 15. Maximum Density in Lattice Packings of Spheres.}
We use the value found for \(v_n\) to \emph{address the question of the densest packing of spheres in \(n\)-dimensional space.}

Suppose the greatest value that the minimum \(M(f)\) can attain among all positive definite forms \(f\) of determinant 1 is \(\varrho_n\). Then every class \(f\) of positive definite forms of determinant \(\leqq 1\) contains at least one form
\[\varphi(y_1, y_2, \ldots y_n)=\sum b_{hk}y_hy_k=b_{11}\left(y_1+\frac{b_{12}}{b_{11}}y_2+\cdots+\frac{b_{1n}}{b_{11}}y_n\right)^2+\psi(y_2, \ldots y_n),\]
where
\[\begin{gathered} 0<b_{11}\leqq\varrho_n\sqrt[n]{D(f)}, \quad \pm\frac{b_{12}}{b_{11}}\leqq\frac{1}{2}, \cdots \pm\frac{b_{1n}}{b_{11}}\leqq\frac{1}{2}, \quad b_{12}\geqq 0, \\ D(f)=b_{11}\operatorname{Det.}(\psi)\leqq 1 \end{gathered}\]
and \(\psi\) is a reduced form in the \(n-1\) variables \(y_2\), \(\ldots\), \(y_n\).

It follows that the \(\frac{n(n+1)}{2}\)-fold integral
\[\int\int\cdots\int db_{11}db_{12}\cdots db_{nn},\]
taken over the region of forms \(\varphi\) defined in this way, is at least as large as the volume of the reduced space of forms with determinants \(\leqq 1\), and in fact, as one readily sees, larger. The value of this integral is
\[=\int_{0}^{\varrho_n}\frac{1}{2}b_{11}^{n-1}v_{n-1}\left(\left(\frac{1}{b_{11}}\right)^{\frac{n}{2}}-\left(\frac{b_{11}^{n-1}}{\varrho_n^n}\right)^{\frac{n}{2}}\right)db_{11}=\frac{v_{n-1}}{n+1}\varrho_n^{\frac{n}{2}}.\]

\NFolio{MK21}{269}It follows that
\[\frac{1}{2^n}\varrho_n^{\frac{n}{2}}\gamma_n>\frac{1}{2^{n-1}}S_n. \tag{86.}\]

We can state this result as follows:

\emph{In \(n\)-dimensional space there certainly are parallelepipedal packings of congruent spheres in which the part filled by the spheres amounts to more than \(\frac{1}{2^{n-1}}S_n\) of the whole of infinite space.}

We note in this connection that in a ``\emph{tetrahedral}'' layering of spheres corresponding to the certainly \emph{extreme} form
\[f=(x_1+x_2+\cdots+x_n)^2+x_1^2+x_2^2+\cdots+x_n^2,\]
exactly the
\[\frac{1}{2^{\frac{n}{2}}\sqrt{n+1}}\gamma_n=\frac{\pi^{\frac{n}{2}}}{2^{\frac{n}{2}}\sqrt{n+1}\Gamma\left(1+\frac{n}{2}\right)}\text{ fraction}\]
of infinite space is filled by the spheres. This fraction is \emph{for large \(n\) substantially smaller than the one just mentioned}, though in the plane and in three-dimensional space, to be sure, this layering in regular triangles and tetrahedra, respectively, gives the unique densest lattice packing of congruent circles and spheres, respectively.

\Head{\SecKey{18-s16}\HeadMark{18-h1397}{§ 16. Asymptotic Law for the Class Numbers of Integral Forms}§ 16. Asymptotic Law for the Class Numbers of Integral Forms.}
The volume \(v_n\) has a special \emph{arithmetical significance}. We consider in particular the positive definite forms \(f\) whose coefficients \(a_{hk}\) are all \emph{integers}. For these forms we always have \(a_{11}\geqq 1\). In view of this, inequalities \Go{en-eq-1314-44}{(44.)}, \Go{en-eq-1314-45}{(45.)} tell us that \emph{for a given positive integer value \(D(f)=D\)} there are always only finitely many distinct reduced forms with integer coefficients, and hence \emph{only finitely many distinct classes of integral positive definite forms.} Let \(H(D)\) denote this \emph{class number for the determinant \(D\)}.

\emph{We will prove the asymptotic law:}
\[\EqKey{en-eq-1399-87}\lim_{D=\infty}\left(\frac{H(1)+H(2)+\cdots+H(D)}{D^{\frac{n+1}{2}}}\right)=v_n. \tag*{(87).}\]

\NFolio{MK21}{270}1. In the manifold \(A\) of all quadratic forms \(f=(a_{hk})\) we consider the points \((a_{hk}^0)\) for which \emph{all \(\frac{n(n+1)}{2}\) coordinates \(a_{hk}^0\) are rational integers}, and with each such point \((a_{hk}^0)\) as center we construct the cubical region
\[\EqKey{en-eq-1400-88}-\frac{1}{2}\leqq a_{hk}-a_{hk}^0\leqq\frac{1}{2} \quad (h k=1, 2, \ldots n). \tag{88.}\]

We get a \emph{grid of cubes} that covers the whole manifold \(A\) \emph{once and without gaps}.

Let \(D\) now be a positive integer, and form the region \(B(D, 1)\) cut out of the reduced space \(B\) by the requirements
\[D(f)\leqq D, \quad a_{11}\geqq 1.\]
Suppose \(N\) of those cubes lie entirely in this region \(B(D, 1)\), and that there are \(N^*\) which, though not lying entirely in it, do reach into its interior. \emph{The inequalities} \Go{en-eq-1319-46}{(46.)} \emph{then give}
\[\EqKey{en-eq-1402-89}N<v_nD^{\frac{n+1}{2}}, \quad N+N^*>v_nD^{\frac{n+1}{2}}-\tilde{v}_nD^{\frac{n}{2}}. \tag{89.}\]

On the other hand, the centers of the cubes counted here in \(N\) all represent \emph{distinct} classes of \emph{integral} positive definite forms \emph{whose determinant has one of the values \(1, 2, \ldots D\)}, and \emph{every} class of such forms is represented by \emph{at least one} of the centers of those \(N+N^*\) cubes. \emph{Thus we have}
\[\EqKey{en-eq-1403-90}N\leqq H(1)+H(2)+\cdots+H(D)\leqq N+N^*. \tag{90.}\]

By \Go{en-eq-1402-89}{(89.)} and \Go{en-eq-1403-90}{(90.)}, to reach the result \Go{en-eq-1399-87}{(87.)} it will now suffice to estimate \(N^*\) in such a way that we can deduce
\[\lim_{D=\infty}\left(\frac{N^*}{D^{\frac{n+1}{2}}}\right)=0.\]

2. To this end we first specify a region that is easy to characterize and contains all of those \(N+N^*\) cubes in their entirety.

\NFolio{MK21}{271}In any one of these cubes there are always points \((a_{hk}^*)\) that lie in \(B(D, 1)\) and for which, in particular,
\[\EqKey{en-eq-1406-91}1\leqq a_{11}^*\leqq a_{22}^*\leqq\cdots\leqq a_{nn}^*, \quad \pm 2a_{hk}^*\leqq a_{hh}^* \quad (h<k) \tag{91.}\]
and
\[\EqKey{en-eq-1406-92}\lambda_na_{11}^*a_{22}^*\cdots a_{nn}^*\leqq D \tag{92.}\]
hold. On the other hand, throughout a given cube \emph{every} point \((a_{hk})\) satisfies conditions \Go{en-eq-1400-88}{(88.)} with respect to the \emph{center} \((a_{hk}^0)\) of the cube. In particular these conditions hold for the points \((a_{hk})=(a_{hk}^*)\), so it follows that
\[\frac{1}{2}\leqq a_{hh}^*-\frac{1}{2}\leqq a_{hh}^0.\]
Since the values \(a_{hh}^0\) are \emph{integers}, they are therefore necessarily all \(\geqq 1\). Throughout the cube we now have
\[\frac{1}{2}\leqq a_{hh}^0-\frac{1}{2}\leqq a_{hh}.\]
Next, still using \Go{en-eq-1406-91}{(91.)} and \Go{en-eq-1400-88}{(88.)}, we find
\[a_{hh}\leqq a_{hh}^*+1\leqq a_{h+1, h+1}^*+1\leqq a_{h+1, h+1}+2\leqq 5a_{h+1, h+1} \quad (h<n),\]
and further
\[|a_{hk}|-1\leqq|a_{hk}^*|\leqq\frac{1}{2}a_{hh}^*\leqq\frac{1}{2}(a_{hh}+1), \quad |a_{hk}|\leqq\frac{7}{2}a_{hh} \quad (h<k).\]
Finally we have
\[a_{hh}\leqq a_{hh}^*+1\leqq 2a_{hh}^*\]
and combine these inequalities with \Go{en-eq-1406-92}{(92.)}.

This gives us the following result:

\emph{The \(N+N^*\) cubes constructed above lie, with all their points, in the region that the conditions}
\[\EqKey{en-eq-1408-93}\frac{1}{2}\leqq a_{11}, \quad a_{hh}\leqq 5a_{h+1, h+1}, \quad |a_{hk}|\leqq\frac{7}{2}a_{hh} \quad (h<k) \tag{93.}\]
and
\[\EqKey{en-eq-1408-94}\frac{\lambda_n}{2^n}a_{11}a_{22}\cdots a_{nn}\leqq D \tag{94.}\]
\emph{define.}

3. For a more visual way of putting things, we will speak in the manifold \(A\) of the \emph{area of a surface} and of \emph{orthogonal} \NFolio{MK21}{272}\emph{projections onto a plane}, taking the formula
\[\sqrt{da_{11}^2+da_{12}^2+\cdots+da_{nn}^2}\]
as the \emph{length of a line element} in the definitions of these concepts. We now turn to the \emph{surface of the body that} \Go{en-eq-1408-93}{(93.)}, \Go{en-eq-1408-94}{(94.)} \emph{define}, and will establish \emph{an upper bound for its surface area of the form}
\[\EqKey{en-eq-1409-95}\varpi_2D\log D \text{ \emph{for} } n=2 \text{ \emph{and} } \varpi_nD^{\frac{n+1}{2}-\frac{1}{n}} \text{ \emph{for} } n>2, \tag{95.}\]
where \(\varpi_n\) is a constant depending only on \(n\). Here, in the case \(n=2\), we take \(D\geqq 2\).

In the volume integral for the body specified by \Go{en-eq-1408-93}{(93.)}, \Go{en-eq-1408-94}{(94.)}, an interval from \(a_{11}\) to \(a_{11}+da_{11}\) of the first coefficient contributes a certain amount
\[7^{n-1}a_{11}^{n-1}da_{11}\int\int\cdots\int da_{22}da_{23}\cdots da_{nn}.\]
If, on the other hand, we project this body orthogonally onto the plane \(a_{11}=0\) and watch how the projection grows as the parameter \(a_{11}\) increases continuously from \(\frac{1}{2}\), then an increase of the parameter from \(a_{11}\) to \(a_{11}+da_{11}\) increases the area of the projection by
\[d(7^{n-1}a_{11}^{n-1})\int\int\cdots\int da_{22}da_{23}\cdots da_{nn},\]
where the region of integration for \(a_{22}\), \(a_{23}\), \(\ldots\), \(a_{nn}\) is the same as before. This shows that the bounding surface of this body given by equality in \Go{en-eq-1408-94}{(94.)} has a projection onto the plane \(a_{11}=0\) whose area is certainly no greater than the value of the integral
\[\int\int\cdots\int(n-1)\frac{da_{11}}{a_{11}}da_{12}\cdots da_{nn}\]
taken over the whole body. \emph{This gives us, first, for this projection of the surface} \Go{en-eq-1408-94}{(94.)} \emph{onto the plane \(a_{11}=0\), an upper bound of the type} \Go{en-eq-1409-95}{(95.)}.

Now at any point \((a_{hk})\) of the bounding surface \Go{en-eq-1408-94}{(94.)}, the tangent plane to that surface has, in the variable coordinates \((b_{hk})\), \NFolio{MK21}{273}the equation
\[\frac{1}{n}\left(\frac{b_{11}}{a_{11}}+\frac{b_{22}}{a_{22}}+\cdots+\frac{b_{nn}}{a_{nn}}\right)=1;\]
in view of the inequalities \Go{en-eq-1408-93}{(93.)}, we see from this \emph{that the area of this surface does not exceed a certain multiple, depending only on \(n\), of the area of its projection onto the plane \(a_{11}=0\).}

If, on the other hand, we project the whole body defined by \Go{en-eq-1408-93}{(93.)}, \Go{en-eq-1408-94}{(94.)} onto the plane
\[\EqKey{en-eq-1412-96}b_{11}+b_{22}+\cdots+b_{nn}=0, \tag{96.}\]
which is parallel to a tangent plane of the bounding surface \Go{en-eq-1408-94}{(94.)}, the resulting projection is given \emph{once} exactly by the projection of this bounding surface \Go{en-eq-1408-94}{(94.)} and covered \emph{a second time} exactly by the projections of all the other plane walls of the body specified by the inequalities \Go{en-eq-1408-93}{(93.)}, none of these plane walls being perpendicular to the plane \Go{en-eq-1412-96}{(96.)}. \emph{Thus the areas of all those plane walls also have upper bounds of the type} \Go{en-eq-1409-95}{(95.)}, and finally we get such an upper bound for the entire surface area of the body in question as well.

4. We come at last to the cubes counted above in \(N^*\). \emph{Each of these cubes has points in common with the boundary of the region \(B(D, 1)\).} This boundary consists \emph{first} of a part of the surface \(D(f)=D\), \emph{second} of portions of the plane walls of the reduced space, and \emph{third} of a piece of the plane \(a_{11}=1\).

Let us consider \emph{first those of the \(N^*\) cubes that meet the surface \(D(f)=D\).} We group these cubes into \emph{series} according to their projections onto the plane \(a_{11}=0\). Suppose there are two cubes with the same projection onto this plane, with centers \(a_{11}^0\), \(a_{12}^0\), \(\ldots\), \(a_{nn}^0\) and \(a_{11}^0+d\), \(a_{12}^0\), \(\ldots\), \(a_{nn}^0\), so that \(d\) is a positive integer, and let \(a_{11}\), \(a_{12}\), \(\ldots\), \(a_{nn}\) and \(a_{11}+\varepsilon_{11}\), \(a_{12}+\varepsilon_{12}\), \(\ldots\), \(a_{nn}+\varepsilon_{nn}\) be points, one in each of these cubes, on the determinant surface \(D(f)=D\). Then \(d-1\leqq\varepsilon_{11}\leqq d+1\), and \(\varepsilon_{12}\), \(\ldots\), \(\varepsilon_{nn}\) are \(\leqq 1\) in absolute value; for \(h\geqq 2\) it follows further from \(a_{hh}+\varepsilon_{hh}\geqq 1\) and \(\varepsilon_{hh}\geqq-1\) that \(a_{hh}+\varepsilon_{hh}\geqq\frac{1}{2}a_{hh}\). If we now form the difference
\[\frac{1}{\frac{\partial\operatorname{Det.}|a_{hk}+\varepsilon_{hk}|}{\partial a_{11}}}(\operatorname{Det.}|a_{hk}+\varepsilon_{hk}|-\operatorname{Det.}|a_{hk}|)=0,\]
the coefficient of \(\varepsilon_{11}\) in it is 1; for the other terms, however, we can, \NFolio{MK21}{274}by \Go{en-eq-1406-91}{(91.)} (cf. also \Go{en-eq-1196-17}{(17.)} for \(m=1\)), give upper bounds depending only on \(n\), so that the equation gives us an upper bound for \(d+1\) and thus \emph{an upper bound depending only on \(n\) for the maximum number of cubes in any one of these series.} The volume of the cubes in question is then no greater than this maximum number times the area of the projection of all those cubes onto the plane \(a_{11}=0\), and that projection is certainly no larger than the projection of the whole body defined by \Go{en-eq-1408-93}{(93.)}, \Go{en-eq-1408-94}{(94.)} onto the plane \(a_{11}=0\).

Take \emph{next those of the \(N^*\) cubes that meet a particular plane wall}
\[\sum m_{hk}a_{hk}=0 \tag{I, II.}\]
\emph{of the reduced space.} If we pick any coefficient \(a_{hk}\) whose factor \(m_{hk}\) here is \(\gtrless 0\), we find that the number of cubes under consideration with one and the same projection onto the plane \(a_{hk}=0\) is no greater than a certain quantity that follows from the numerical factors in this equation. On the other hand, the projection of all these cubes together onto the plane \(a_{hk}=0\) is no larger than the projection of the whole region \Go{en-eq-1408-93}{(93.)}, \Go{en-eq-1408-94}{(94.)} onto that plane.

\emph{Finally}, \emph{the number of those \(N^*\) cubes that cross the plane \(a_{11}=1\)} is no greater than the area of the face \(a_{11}=\frac{1}{2}\) of the body defined by \Go{en-eq-1408-93}{(93.)}, \Go{en-eq-1408-94}{(94.)}.

Putting all this together, we get an upper bound of the type \Go{en-eq-1409-95}{(95.)} for the number \(N^*\) as well, and so arrive at the following theorem:

\emph{The total number of all distinct classes of integral positive definite quadratic forms in \(n\) variables with determinants \(1, 2, \ldots D\) lies between two bounds}
\[v_2D^{\frac{3}{2}}\pm\omega_2D\log D \text{ for } n=2 \text{ and } v_nD^{\frac{n+1}{2}}\pm\omega_nD^{\frac{n+1}{2}-\frac{1}{n}} \text{ for } n>2,\]
\emph{where \(v_n\) is the volume of the space of reduced forms with determinants \(\leqq 1\), and \(\omega_n\) is a certain other positive constant depending only on \(n\).}

Here, in the case \(n=2\), we take \(D\geqq 2\).

\selectlanguage{english}\frenchspacing
\UnitStart{19}{No. 19}{19. Bodies of constant width (1905)}
\Source{\emph{Mat.\ Sbornik} 25 (3) (1905), pp.~505--508. \href{https://www.mathnet.ru/rus/sm6643}{Russian printing}. German text from \emph{Gesammelte Abhandlungen} II (1911), pp.~277--279.}
\PaperTitle{On Bodies of Constant Width.}
\NFolio{MK27}{277}\Center{XXVII.}
\Center{(Published in Russian in: Mathematische Sammlung (Matematičeskij Sbornik), Moscow, vol. 25, p. 505--508.)}
\Head{\SecKey{19-s1}§ 1.}
By the \emph{width of a body in a given direction} we mean the distance between its two supporting planes perpendicular to that direction. Here we call any plane that touches the body at one or more points but does not cut through it a \emph{supporting plane} of the body.

A body that has the same width in every direction is said to be of \emph{constant width}.

\Head{\SecKey{19-s2}§ 2.}
Let \(K\) be any given body. We use rectangular coordinates \(x\), \(y\), \(z\), with a point \(O\) in the interior of \(K\) as origin, and introduce polar coordinates \(\vartheta\), \(\psi\) to specify the points \(\alpha\), \(\beta\), \(\gamma\) on the sphere of radius \(1\) about \(O\), so that
\[\alpha=\sin\vartheta\cos\psi,\quad\beta=\sin\vartheta\sin\psi,\quad\gamma=\cos\vartheta\quad(0\leqq\vartheta\leqq\pi,\quad 0\leqq\psi\leqq 2\pi).\]

Let \(H(\vartheta, \psi)\) be the distance from the origin to the supporting plane of \(K\) that has \(\alpha\), \(\beta\), \(\gamma\) as its outward normal direction.

The direction \(-\alpha\), \(-\beta\), \(-\gamma\) opposite to a direction \(\alpha\), \(\beta\), \(\gamma\) \((\vartheta, \psi)\) thus corresponds to the values \(\pi-\vartheta\), \(\psi+\pi\ModB{\mon{2\pi}}\) of these polar coordinates.

The width of \(K\) in the direction \(\alpha\), \(\beta\), \(\gamma\) is then given by
\[B(\vartheta, \psi)=H(\vartheta, \psi)+H(\pi-\vartheta, \psi+\pi).\]
This expression remains unchanged if we replace \(\alpha\), \(\beta\), \(\gamma\) by the opposite direction \(-\alpha\), \(-\beta\), \(-\gamma\).

Suppose we expand \(H(\vartheta, \psi)\) in a series of spherical harmonics,
\[H(\vartheta, \psi)=Y_0+Y_1(\vartheta, \psi)+Y_2(\vartheta, \psi)+\cdots,\]
\NFolio{MK27}{278}where \(Y_0\) is a constant and \(Y_m(\vartheta, \psi)\) is a spherical harmonic of order \(m\). Then we get
\[H(\pi-\vartheta, \psi+\pi)=Y_0-Y_1(\vartheta, \psi)+Y_2(\vartheta, \psi)+\cdots\]
and
\[B(\vartheta, \psi)=2Y_0+2Y_2(\vartheta, \psi)+2Y_4(\vartheta, \psi)+\cdots.\]

\emph{It is therefore necessary and sufficient for \(K\) to be a body of constant width that the even-order terms \(Y_2(\vartheta, \psi)\), \(Y_4(\vartheta, \psi)\), \(\cdots\) in the expansion of \(H(\vartheta, \psi)\) all vanish identically.}

\Head{\SecKey{19-s3}§ 3.}
By \emph{the girth} of a body \emph{with respect to a given direction} we mean the \emph{perimeter of the cross section} of the cylinder enveloped by all the supporting planes of the body parallel to the direction in question.

A body that has the same girth with respect to every direction is said to be \emph{of constant girth}.

We will prove the following theorem here:

\emph{The bodies of constant width and the bodies of constant girth are the same.}

\Head{\SecKey{19-s4}§ 4.}
The girth of the body \(K\), specifically with respect to the direction of the \(z\)-axis, is the perimeter of the closed convex curve in the \(xy\)-plane enveloped by all the lines
\[x\cos\psi+y\sin\psi=H\left(\frac{\pi}{2}, \psi\right)=h(\psi).\]
For the points \(x\), \(y\) of this curve we have, besides this first equation, the further equation
\[-x\sin\psi+y\cos\psi=\frac{\partial h(\psi)}{\partial\psi},\]
so that for these points
\[\begin{gathered}x=h\cos\psi-\frac{\partial h}{\partial\psi}\sin\psi,\quad y=h\sin\psi+\frac{\partial h}{\partial\psi}\cos\psi,\\ dx=-\left(h+\frac{\partial^{2}h}{\partial\psi^{2}}\right)\sin\psi d\psi,\quad dy=\left(h+\frac{\partial^{2}h}{\partial\psi^{2}}\right)\cos\psi d\psi\end{gathered}\]
holds and the perimeter of the curve is therefore given by
\[\int\limits_{0}^{2\pi}\left(h+\frac{\partial^{2}h}{\partial\psi^{2}}\right)d\psi=\int\limits_{0}^{2\pi}hd\psi.\]

If we now write
\[Y_m(\vartheta, \psi)=A_0P^{(m)}(\cos\vartheta)+\sum_{\nu=1}^{m}(A_\nu\cos\nu\psi+B_\nu\sin\nu\psi)P_\nu^{(m)}(\cos\vartheta),\]
\NFolio{MK27}{279}where
\[P^{(m)}(1)=1,\quad P^{(2l-1)}(0)=0,\quad P^{(2l)}(0)=(-1)^{l}\frac{1\cdot 3\cdot 5\cdots(2l-1)}{2\cdot 4\cdot 6\cdots 2l}\]
and
\[P_\nu^{(m)}(1)=0\quad(\nu=1, \cdots, m),\]
we see that
\[\int\limits_{0}^{2\pi}Y_m\left(\frac{\pi}{2}, \psi\right)d\psi\]
vanishes for odd \(m\), and for even \(m\) is the product of the value of the function \(Y_m(\vartheta, \psi)\) at the pole \(\vartheta=0\) and a certain constant \(\varpi_m=2\pi P^{(m)}(0)\) depending on \(m\).

Applying this result for the direction of the \(z\)-axis to an arbitrary direction, we see that the assumed expansion of \(H(\vartheta, \psi)\) gives the following expansion for the girth of \(K\) in an arbitrary direction \((\vartheta, \psi)\):
\[U(\vartheta, \psi)=2\pi Y_0+\varpi_2Y_2(\vartheta, \psi)+\varpi_4Y_4(\vartheta, \psi)+\cdots.\]

We thus find that it is necessary and sufficient for \(K\) to be a body of constant girth that the terms \(Y_2\), \(Y_4\), \(\cdots\) in the expansion of \(H(\vartheta, \psi)\) in spherical harmonics all be zero.

Comparing this result with the one we found earlier for bodies of constant width shows that, indeed, a body of constant width is always also a body of constant girth, and conversely.

\selectlanguage{english}\frenchspacing
\UnitStart{20}{No. 20}{20. Theory of convex bodies (1911)}
\Source{\emph{Gesammelte Abhandlungen II} (1911), pp.~131--229}
\PaperTitle{Theory of Convex Bodies, in Particular the Foundation of the Concept of Their Surface Area.\Fn{[Note of this edition.] This work was found among Minkowski's papers and first printed in the edition of 1911. By the account given there it is the first part of a larger work on convex bodies. He wrote only a few sections of the second part, and what they prove stands, derived by other methods, in \Go{en-15}{No.~15}, \emph{Volumen und Oberfläche}.}}
\NFolio{MK25}{131}\Center{XXV.}
\Head{\SecKey{20-s1}\HeadMark{20-h1444}{Chapter I. Convex Bodies as Point Sets. § 1. Definition of Convex Bodies}Chapter I.\NL Convex Bodies as Point Sets.\NL § 1. Definition of Convex Bodies.}
A point set is called a \emph{convex body} if 1° it meets every line in a finite segment, a point, or no point at all, and 2° it does not lie entirely in a plane.

Let \(\mathfrak{K}\) be a convex body. By hypothesis \(\mathfrak{K}\) contains four points \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\), \(\mathfrak{d}\) not lying in one plane. By hypothesis, along with \(\mathfrak{a}\) and \(\mathfrak{b}\), \(\mathfrak{K}\) certainly contains the whole segment \(\mathfrak{ab}\) of the line through \(\mathfrak{a}\) and \(\mathfrak{b}\); then, along with \(\mathfrak{c}\), it contains every point of the triangle \(\mathfrak{abc}\), and further, along with \(\mathfrak{d}\), every point of the tetrahedron \(\mathfrak{abcd}\). Thus the point set \(\mathfrak{K}\) certainly has \emph{interior} points as well. --- If we allow a parallel displacement (translation) of \(\mathfrak{K}\), we can take any given point to be an interior point of \(\mathfrak{K}\).

\Head{\SecKey{20-s2}\HeadMark{20-h1447}{§ 2. The Distance Function for a Convex Body Containing the Origin in Its Interior}§ 2. The Distance Function for a Convex Body Containing the Origin in Its Interior.}
Let the convex body \(\mathfrak{K}\) contain the origin \(\mathfrak{o}\) of the rectangular coordinates \(x\), \(y\), \(z\) as an \emph{interior} point.

If we draw a straight ray from the origin \(\mathfrak{o}\) in an arbitrary direction, then by 1° its intersection with \(\mathfrak{K}\) must always be a definite segment \(\mathfrak{o}\mathfrak{p}_{0}\). Let \(x_{0}\), \(y_{0}\), \(z_{0}\) be the coordinates of the endpoint \(\mathfrak{p}_{0}\) of this segment. If \(x\), \(y\), \(z\) are the coordinates \NFolio{MK25}{132}of a completely arbitrary point \(\mathfrak{p}\) on that ray, we write the common value of the ratios as
\[\frac{x}{x_{0}}=\frac{y}{y_{0}}=\frac{z}{z_{0}}=f(x,y,z)\]
and call the resulting function \(f(x,y,z)\) the \emph{distance function} of the body \(\mathfrak{K}\).

For the various points \(\mathfrak{p}_{0}\) we then have \(f(x_{0},y_{0},z_{0})=1\), and for the points of the set \(\mathfrak{K}\), and only for those points, we have \(f(x,y,z)\leqq 1\). The function \(f(x,y,z)\) we have just introduced has the following properties:

1. For every system of values \(x\), \(y\), \(z\) other than 0, 0, 0, we have \(f(x,y,z)>0\); furthermore, \(f(0,0,0)=0\);

2. We always have
\[f(tx,ty,tz)=tf(x,y,z)\]
when \(t>0\).

3. For any two systems \(x_{1}\), \(y_{1}\), \(z_{1}\); \(x_{2}\), \(y_{2}\), \(z_{2}\), the following always holds:
\[f(x_{1},y_{1},z_{1})+f(x_{2},y_{2},z_{2})\geqq f(x_{1}+x_{2},y_{1}+y_{2},z_{1}+z_{2}).\]

If one of the systems is identical with 0, 0, 0, this relation is immediate from \(f(0,0,0)=0\). If \(\frac{x_{2}}{x_{1}}=\frac{y_{2}}{y_{1}}=\frac{z_{2}}{z_{1}}>0\), it follows from 2. Now suppose that the points \(\mathfrak{p}_{1}(x_{1},y_{1},z_{1})\) and \(\mathfrak{p}_{2}(x_{2},y_{2},z_{2})\) are distinct from \(\mathfrak{o}\) and that the directions \(\mathfrak{o}\mathfrak{p}_{1}\) and \(\mathfrak{o}\mathfrak{p}_{2}\) are also distinct. We set
\[f(x_{1},y_{1},z_{1})+f(x_{2},y_{2},z_{2})=s,\ f(x_{1},y_{1},z_{1})=ts,\ f(x_{2},y_{2},z_{2})=(1-t)s;\]
here \(0<t<1\). Let \(\mathfrak{q}_{1}\) be the point with coordinates \(\frac{x_{1}}{ts}\), \(\frac{y_{1}}{ts}\), \(\frac{z_{1}}{ts}\), and \(\mathfrak{q}_{2}\) the point with coordinates \(\frac{x_{2}}{(1-t)s}\), \(\frac{y_{2}}{(1-t)s}\), \(\frac{z_{2}}{(1-t)s}\). Then by 2. we have \(f(x,y,z)=1\) for each of the two points. These points thus belong to the set \(\mathfrak{K}\), and so every point of the segment \(\mathfrak{q}_{1}\mathfrak{q}_{2}\) must also belong to \(\mathfrak{K}\), in particular the point \(t\mathfrak{q}_{1}+(1-t)\mathfrak{q}_{2}\) (that is, the center of gravity of \(\mathfrak{q}_{1}\) and \(\mathfrak{q}_{2}\) when the point \(\mathfrak{q}_{1}\) is assigned the mass \(t\) and the point \(\mathfrak{q}_{2}\) the mass \(1-t\)). This point has coordinates \(\frac{x_{1}+x_{2}}{s}\), \(\frac{y_{1}+y_{2}}{s}\), \(\frac{z_{1}+z_{2}}{s}\), and we now have \(f(x,y,z)\leqq 1\) for it, which by 2. is the inequality in 3.

The relation \(f(-x,\penalty300 -y,\penalty300 -z)=f(x,\penalty300 y,\penalty300 z)\) holds if and only if the body \(\mathfrak{K}\) has the point \(\mathfrak{o}\) as its center.

\Head{\SecKey{20-s3}\HeadMark{20-h1456}{§ 3. Continuity of the Distance Function and Its Consequences}§ 3. Continuity of the Distance Function and Its Consequences.}
From 3. we have
\[f(x,y,z)\leqq f(x,y,0)+f(0,0,z)\leqq f(x,0,0)+f(0,y,0)+f(0,0,z).\]
If we denote the greatest of the six quantities \(f(\pm 1,0,0)\), \(f(0,\pm 1,0)\), \NFolio{MK25}{133}\(f(0,0,\pm 1)\) by \(G\), then, using rule 2 in \Go{en-20-s2}{§ 2}, we have further:
\[f(x,y,z)\leqq G(|x|+|y|+|z|).\tag{1}\]
The \emph{octahedron} defined by \(|x|+|y|+|z|\leqq\frac{1}{G}\) and, all the more, the \emph{cube} defined by
\[|x|\leqq\frac{1}{3G},\ |y|\leqq\frac{1}{3G},\ |z|\leqq\frac{1}{3G}\]
are thus entirely contained in the body \(\mathfrak{K}\).

Now rule 3 in \Go{en-20-s2}{§ 2} gives
\[\EqKey{en-eq-1458-2}-f(-x_{2},-y_{2},-z_{2})\leqq f(x_{2}+x_{1},y_{2}+y_{1},z_{2}+z_{1})-f(x_{1},y_{1},z_{1})\leqq f(x_{2},y_{2},z_{2}),\tag{2}\]
hence
\[\EqKey{en-eq-1458-3}\begin{aligned}|f(x_{2}+x_{1},y_{2}+y_{1},z_{2}+z_{1})-f(x_{1},y_{1},z_{1})|&\leqq G(|x_{2}|+|y_{2}|+|z_{2}|)\\&\leqq\sqrt{3}G\sqrt{x_{2}^{2}+y_{2}^{2}+z_{2}^{2}}\end{aligned}.\tag{3}\]
This relation shows that \(f(x,y,z)\) is a \emph{continuous} function of the arguments \(x\), \(y\), \(z\).

We will always write \(\mathfrak{E}\) for the sphere of radius 1 centered at the origin \(\mathfrak{o}\), that is, the region of points \(\alpha\), \(\beta\), \(\gamma\) for which \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\). By a \emph{direction} \((\alpha,\beta,\gamma)\), where \(\alpha\), \(\beta\), \(\gamma\) are always to be the coordinates of a point \(\mathfrak{r}\) on this sphere \(\mathfrak{E}\), we will mean the direction from \(\mathfrak{o}\) to \(\mathfrak{r}\).

As a continuous function of its arguments \(\alpha\), \(\beta\), \(\gamma\), the expression \(f(\alpha,\beta,\gamma)\) has a definite \emph{minimum} on the \emph{closed} region of the sphere \(\mathfrak{E}\). The value of this minimum, like all values that \(f(x,y,z)\) takes away from the origin, is strictly positive. We denote it by \(\frac{1}{R}\), so that \(R\) is a definite positive finite quantity. Further, \(f(\alpha,\beta,\gamma)\) has a definite \emph{maximum} on \(\mathfrak{E}\), which we set \(=\frac{1}{r}\). In any case, \(G\leqq\frac{1}{r}\). On \(\mathfrak{E}\) we now always have \(\frac{1}{r}\geqq f(\alpha,\beta,\gamma)\geqq\frac{1}{R}\). On a sphere of radius \(t\) centered at \(\mathfrak{o}\), we will then always have \(\frac{t}{r}\geqq f(x,y,z)\geqq\frac{t}{R}\); that is, in general,
\[\EqKey{en-eq-1460-4}\frac{1}{r}\sqrt{x^{2}+y^{2}+z^{2}}\geqq f(x,y,z)\geqq\frac{1}{R}\sqrt{x^{2}+y^{2}+z^{2}}.\tag{4}\]

If we consider first the lower bound for \(f(x,y,z)\) here, we see that the ball of radius \(R\), and all the more the cube defined by
\[|x|\leqq R,\ |y|\leqq R,\ |z|\leqq R,\]
contains the entire body \(\mathfrak{K}\). In particular, a convex body therefore always \emph{lies entirely in a finite part of space}; that is, the coordinates of its points always have upper and lower bounds.

\NFolio{MK25}{134}By continuity of the function \(f(x,y,z)\), the convex body \(\mathfrak{K}\) is always a \emph{closed} point set, that is, all \emph{points of accumulation} of this set belong to the set itself; and the \emph{boundary} of the set consists of exactly those points for which \(f(x,y,z)=1\). We call the full boundary of a convex body a \emph{convex surface}.

The point \(x\), \(y\), \(z\) on the boundary of \(\mathfrak{K}\) in a given direction \((\alpha,\beta,\gamma)\) from \(\mathfrak{o}\) is determined by
\[\frac{x}{\alpha}=\frac{y}{\beta}=\frac{z}{\gamma}=\frac{f(x,y,z)}{f(\alpha,\beta,\gamma)}\text{ and }f(x,y,z)=1,\]
so that \(\frac{1}{f(\alpha,\beta,\gamma)}\) is its distance from the origin.

In many cases it is more convenient to replace property 1° (\Go{en-20-s1}{§ 1}) of a point set \(\mathfrak{K}\), that of meeting every line in a segment, a point, or no point, by the following three properties together:

1a) Along with any two points of the set, every point of the segment joining them always belongs to the set,

1b) the set lies entirely in a finite part of space,

1c) it is a closed point set.

We have just seen that for a point set not lying entirely in a plane, property 1° implies properties 1a), 1b), 1c). Adding the analogous facts for the plane and the straight line to this theorem for space, we see quite generally that properties 1a), 1b), 1c) follow from property 1°.

Now suppose, conversely, that the latter three properties hold for a point set \(\mathfrak{K}\). Consider any line containing at least two points of \(\mathfrak{K}\) and specify the various points on the line by means of a Cartesian coordinate. By 1b) we then have a least upper bound and a greatest lower bound for the values of this coordinate at all points of the line that belong to \(\mathfrak{K}\). By 1c) the two points on the line corresponding to these limiting values of the coordinate themselves belong to \(\mathfrak{K}\), and by 1a) the intersection of \(\mathfrak{K}\) with the line is then exactly the segment joining these two endpoints.

We can now reverse the results we have found so far in the following way:

If \(f(x,y,z)\) is any function with the properties given in \Go{en-20-s2}{§ 2} under 1., 2., 3., then the region \(\mathfrak{K}\) defined by \(f(x,y,z)\leqq 1\) is always a convex body with the origin as an interior point.

\NFolio{MK25}{135}For the function \(f(x,y,z)\) in question is always continuous, so the origin, where \(f(0,0,0)=0\), is an interior point of \(\mathfrak{K}\), and the set \(\mathfrak{K}\) certainly does not lie entirely in a plane. Moreover, \(\mathfrak{K}\) then lies entirely in a finite part of space and is closed. Finally, property 1a) also holds. For if \(\mathfrak{p}_{1}(x_{1},y_{1},z_{1})\) and \(\mathfrak{p}_{2}(x_{2},y_{2},z_{2})\) are any two distinct points of \(\mathfrak{K}\), so that \(f(x_{1},y_{1},z_{1})\leqq 1\), \(f(x_{2},y_{2},z_{2})\leqq 1\), and if \(t\) is a value \(>0\) and \(<1\), then for the point \(t\mathfrak{p}_{1}+(1-t)\mathfrak{p}_{2}\) of the segment \(\mathfrak{p}_{1}\mathfrak{p}_{2}\) we have by \Go{en-20-s2}{§ 2}, 2. and 3.:
\[f(tx_{1}+(1-t)x_{2},ty_{1}+(1-t)y_{2},tz_{1}+(1-t)z_{2})\leqq t+(1-t)=1;\]
thus the entire segment joining \(\mathfrak{p}_{1}\) and \(\mathfrak{p}_{2}\) belongs to \(\mathfrak{K}\).

\Head{\SecKey{20-s4}\HeadMark{20-h1473}{§ 4. Polyhedra. Supporting Planes}§ 4. Polyhedra. Supporting Planes.}
If \(\mathfrak{p}\) is a point with coordinates \(x\), \(y\), \(z\) and \(s\) is a constant, we denote the point whose coordinates have the values \(sx\), \(sy\), \(sz\) by \(s\mathfrak{p}\). If \(\mathfrak{p}'(x',y',z')\) and \(\mathfrak{p}''(x'',y'',z'')\) are two points, we mean by \(\mathfrak{p}'+\mathfrak{p}''\) the point with coordinates \(x'+x''\), \(y'+y''\), \(z'+z''\). --- If \(\mathfrak{K}\) is a set of points \(\mathfrak{p}\) and \(s\) is a constant, then \(s\mathfrak{K}\) denotes the set of points \(s\mathfrak{p}\).

If \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) are a \emph{finite} number of points, then the totality of points \(\mathfrak{p}\) that can be represented in the form
\[\EqKey{en-eq-1475-5}\mathfrak{p}=t_{1}\mathfrak{p}_{1}+t_{2}\mathfrak{p}_{2}+\cdots+t_{n}\mathfrak{p}_{n}\tag{5}\]
with
\[\EqKey{en-eq-1475-6}t_{1}\geqq 0,\ t_{2}\geqq 0,\ldots,t_{n}\geqq 0,\ t_{1}+t_{2}+\cdots+t_{n}=1\tag{6}\]
is a region with the properties 1a), 1b), 1c) of a convex body. We will call it the \emph{convex domain} \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\). The region contains the points \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) and must always be contained in its entirety in any convex body that contains all these points.

If one of these points, for example \(\mathfrak{p}_{n}\), has, besides its obvious representation \(t_{1}=0\), \(\ldots\), \(t_{n-1}=0\), \(t_{n}=1\), a second representation in the form \Go{en-eq-1475-5}{(5)} and \Go{en-eq-1475-6}{(6)}, with \(t_{n}<1\), then \(\mathfrak{p}_{n}\) is already a point of the convex domain \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n-1})\). Thus the convex domain \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n-1},\penalty300 \mathfrak{p}_{n})\) is contained in the convex domain \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n-1})\) and so is identical with it. If we reduce in this way, as far as possible, the number of points underlying the convex domain, we are finally left with certain points of the list, say \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\) (\(m\leqq n\)), such that the convex domain \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) is still identical with \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{m})\), but each of these points \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\) can be represented in the form
\[t_{1}\mathfrak{p}_{1}+t_{2}\mathfrak{p}_{2}+\cdots+t_{m}\mathfrak{p}_{m}\text{ with }t_{1}\geqq 0,\ t_{2}\geqq 0,\ldots,t_{m}\geqq 0,\ t_{1}+t_{2}+\cdots+t_{m}=1\]
\NFolio{MK25}{136}and hence also in the form \Go{en-eq-1475-5}{(5)} and \Go{en-eq-1475-6}{(6)} originally considered, in only one way.

Those points \(\mathfrak{p}_{h}\) of the list \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) that can be represented in the form \Go{en-eq-1475-5}{(5)} and \Go{en-eq-1475-6}{(6)} only by taking \(t_{h}=1\) and the other quantities \(t_{g}\) (\(g\neq h\)) to be zero are called the \emph{vertices} of the convex domain \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\). On a line through a vertex \(\mathfrak{p}_{h}\) there can never be points of the convex domain on both sides of \(\mathfrak{p}_{h}\).

If the points \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) do not all lie in a plane, the convex domain \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) is a convex body and is called a (convex) \emph{polyhedron}. --- We note that in this case every point \(\mathfrak{p}\) that occurs in the form \Go{en-eq-1475-5}{(5)} and \Go{en-eq-1475-6}{(6)} with all factors \(t_{1}\), \(t_{2}\), \(\ldots\), \(t_{n}\) \emph{positive} is always an \emph{interior} point of the polyhedron. For if \(\mathfrak{e}\) denotes any interior point of the polyhedron, with \(\mathfrak{e}=\mathfrak{p}\) excluded, then for sufficiently small positive \(t\) the points \((1+t)\mathfrak{p}-t\mathfrak{e}\) --- that is, points on the ray from \(\mathfrak{e}\) through \(\mathfrak{p}\) beyond \(\mathfrak{p}\) --- still have the form \Go{en-eq-1475-5}{(5)} and \Go{en-eq-1475-6}{(6)}, whereas by \Go{en-20-s1}{§ 1} they would have to lie outside the polyhedron if \(\mathfrak{p}\) were a point of its boundary.

If \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) all lie in a plane but not all on a line, the convex domain \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) is called a (convex) \emph{polygon}. Every point \(\mathfrak{p}\) of the form \Go{en-eq-1475-5}{(5)} and \Go{en-eq-1475-6}{(6)} with all coefficients \(t_{h}\) \emph{positive} is then always an \emph{interior} point of the polygon in the manifold given by its plane, or, as we would rather say, since a polygon as a point set in space has no interior point at all, an \emph{internal} point of the polygon.

If \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) all lie on a line, the convex region \((\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) reduces to a \emph{segment}, unless it consists of just one \emph{point}.

If
\[\EqKey{en-eq-1481-7}\alpha x+\beta y+\gamma z=d,\tag{7}\]
with \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\), is the equation of a plane, we say that the points \(x\), \(y\), \(z\) for which
\[\alpha x+\beta y+\gamma z>d\]
holds lie on the \emph{side} \((\alpha,\beta,\gamma)\) of this plane.

Let \(\mathfrak{K}\) be a closed point set. If \Go{en-eq-1481-7}{(7)} gives us a plane that contains at least one point of \(\mathfrak{K}\) but has no point of \(\mathfrak{K}\) on its side \((\alpha,\beta,\gamma)\), so that throughout \(\mathfrak{K}\) we have
\[\EqKey{en-eq-1482-8}\alpha x+\beta y+\gamma z\leqq d,\tag{8}\]
we call such a plane a \emph{supporting plane} of \(\mathfrak{K}\), with the \NFolio{MK25}{137}(outward) \emph{normal} \((\alpha,\beta,\gamma)\) and the \emph{condition} \Go{en-eq-1482-8}{(8)}. Every point of \(\mathfrak{K}\) in the supporting plane necessarily belongs to the boundary of \(\mathfrak{K}\).

We now prove the following theorem:

\emph{For a polyhedron we can always specify a finite number of supporting planes whose conditions completely characterize the region of the polyhedron.}

Let \(\mathfrak{P}\) be a polyhedron with vertices \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\). Let \(\mathfrak{e}\) be any interior point of \(\mathfrak{P}\). We draw every segment \(\mathfrak{p}_{i}\mathfrak{p}_{j}\) joining two vertices and, whenever this segment does not contain \(\mathfrak{e}\), the plane through \(\mathfrak{e}\), \(\mathfrak{p}_{i}\), \(\mathfrak{p}_{j}\). Now let \(\mathfrak{p}\) be a point on the \emph{boundary} of \(\mathfrak{P}\) that lies in none of these planes \(\mathfrak{e}\mathfrak{p}_{i}\mathfrak{p}_{j}\) and therefore certainly on none of the segments \(\mathfrak{p}_{i}\mathfrak{p}_{j}\). The point \(\mathfrak{p}\) has a representation of the form
\[\mathfrak{p}=t_{i}\mathfrak{p}_{i}+t_{j}\mathfrak{p}_{j}+\cdots+t_{l}\mathfrak{p}_{l},\]
where \(i\), \(j\), \(\ldots\), \(l\) are values from the list \(1\), \(2\), \(\ldots\), \(m\), the numbers \(t_{i}\), \(t_{j}\), \(\ldots\), \(t_{l}\) are all \(>0\), and \(t_{i}+t_{j}+\cdots+t_{l}=1\). These points cannot all lie on a line, since \(\mathfrak{p}\) lies on no segment \(\mathfrak{p}_{i}\mathfrak{p}_{j}\); so their number is \(\geqq 3\). On the other hand, all these points must lie in a plane, for otherwise the convex domain \((\mathfrak{p}_{i},\penalty300 \mathfrak{p}_{j},\penalty300 \ldots,\penalty300 \mathfrak{p}_{l})\) would be a polyhedron, and by a remark above \(\mathfrak{p}\) would be an interior point of this polyhedron and hence all the more an interior point of \(\mathfrak{P}\) itself. Thus the convex region \((\mathfrak{p}_{i},\penalty300 \mathfrak{p}_{j},\penalty300 \ldots,\penalty300 \mathfrak{p}_{l})\) forms a \emph{polygon}, and by a second remark above \(\mathfrak{p}\) is an \emph{internal} point of that polygon.

Now the plane of this polygon must be a supporting plane of the polyhedron \(\mathfrak{P}\). For the plane certainly does not contain \(\mathfrak{e}\), and at least one of the vertices \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\), say \(\mathfrak{p}_{g}\), must therefore lie on the same side of the plane as \(\mathfrak{e}\). If the plane also had a vertex on the opposite side, say \(\mathfrak{p}_{h}\), then the two convex domains \((\mathfrak{p}_{g},\penalty300 \mathfrak{p}_{i},\penalty300 \mathfrak{p}_{j},\penalty300 \ldots,\penalty300 \mathfrak{p}_{l})\) and \((\mathfrak{p}_{h},\penalty300 \mathfrak{p}_{i},\penalty300 \mathfrak{p}_{j},\penalty300 \ldots,\penalty300 \mathfrak{p}_{l})\) (the \emph{pyramids} with that polygon as their base and \(\mathfrak{p}_{g}\) and \(\mathfrak{p}_{h}\) as their apexes, respectively) would be separated by this plane. As an internal point of their common base, \(\mathfrak{p}\) would then be an interior point of the region made up of the two pyramids, and so all the more an interior point of \(\mathfrak{P}\), contrary to our hypothesis. This gives us the following first result:

If we determine all the planes through triples of noncollinear vertices \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{m}\), then among this finite number of planes are certain supporting planes of \(\mathfrak{P}\). Let
\[\EqKey{en-eq-1487-9}\alpha^{(\varkappa)}x+\beta^{(\varkappa)}y+\gamma^{(\varkappa)}z\leqq d^{(\varkappa)}\quad(\varkappa=1,2,\ldots,\nu)\tag{9}\]
\NFolio{MK25}{138}be the conditions of these different supporting planes of \(\mathfrak{P}\). Then every point \(\mathfrak{p}\) on the boundary of \(\mathfrak{P}\) that lies in none of the planes \(\mathfrak{e}\mathfrak{p}_{i}\mathfrak{p}_{j}\) certainly lies on one of these supporting planes. Now since there are only finitely many such planes, we can certainly express a direction \((\alpha^{*},\beta^{*},\gamma^{*})\) occurring in one of the planes \(\mathfrak{e}\mathfrak{p}_{i}\mathfrak{p}_{j}\) as a point of accumulation of directions \((\alpha,\beta,\gamma)\) not belonging to these planes. Thus every point \(\mathfrak{p}^{*}\) on the boundary of \(\mathfrak{P}\) for which \(\mathfrak{e}\mathfrak{p}^{*}\) lies in one of the planes \(\mathfrak{e}\mathfrak{p}_{i}\mathfrak{p}_{j}\) is in turn a point of accumulation of points \(\mathfrak{p}\) on the boundary for which \(\mathfrak{e}\mathfrak{p}\) does not lie in these planes, and which therefore lie in the planes \Go{en-eq-1487-9}{(9)}. The planes \Go{en-eq-1487-9}{(9)} must therefore between them contain \emph{every} point on the boundary of \(\mathfrak{P}\).

Throughout the region \(\mathfrak{P}\) the inequalities \Go{en-eq-1487-9}{(9)} hold. But if \(\mathfrak{q}\) is a point outside \(\mathfrak{P}\), the segment \(\mathfrak{e}\mathfrak{q}\) contains a point \(\mathfrak{p}\) on the boundary of \(\mathfrak{P}\). If, say, the \(\varkappa\)th of the supporting planes \Go{en-eq-1487-9}{(9)} passes through this point \(\mathfrak{p}\), then the expression
\[\alpha^{(\varkappa)}x+\beta^{(\varkappa)}y+\gamma^{(\varkappa)}z\]
is less than \(d^{(\varkappa)}\) at \(\mathfrak{e}\), equal to \(d^{(\varkappa)}\) at \(\mathfrak{p}\), and therefore greater than \(d^{(\varkappa)}\) at \(\mathfrak{q}\), so \(\mathfrak{q}\) does not satisfy the conditions \Go{en-eq-1487-9}{(9)}. The region \(\mathfrak{P}\) is therefore characterized exactly by the inequalities \Go{en-eq-1487-9}{(9)}.

In each of the planes \Go{en-eq-1487-9}{(9)}, a certain polygon belongs to \(\mathfrak{P}\); we call it a \emph{face} of \(\mathfrak{P}\).

\Head{\SecKey{20-s5}\HeadMark{20-h1490}{§ 5. Approximation of a Convex Body by Convex Polyhedra}§ 5. Approximation of a Convex Body by Convex Polyhedra.}
Let \(\mathfrak{K}\) again be any convex body with the origin \(\mathfrak{o}\) in its interior; let \(f(x,y,z)\) be its distance function, and let \(\frac{1}{R}\) be the minimum, \(\frac{1}{r}\) the maximum, of \(f(\alpha,\beta,\gamma)\) on the sphere \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\).

Let \(\delta\) be any positive quantity, and let us construct any \emph{grid} \(\mathfrak{N}\) of congruent cubes with edge \(\delta\) and faces parallel to the coordinate planes, which meet only at their faces and cover all of space without gaps. Let \(U\) be the number of cubes of the grid that contain so much as one point of the body \(\mathfrak{K}\), let \(\mathfrak{U}\) be the region of these cubes, and \(\overline{\mathfrak{U}}\) the region of all the other cubes of the grid. The entire closed region \(\overline{\mathfrak{U}}\) contains no point of \(\mathfrak{K}\), but the regions \(\mathfrak{U}\) and \(\overline{\mathfrak{U}}\) have the same boundary. Thus \(f(x,y,z)>1\) everywhere on the boundary of \(\mathfrak{U}\), and \(\mathfrak{U}\) contains the body \(\mathfrak{K}\) entirely in its interior.

Suppose we find all the points \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\) that occur as vertices of cubes in \(\mathfrak{U}\) and construct the \NFolio{MK25}{139}smallest convex polyhedron \(\mathfrak{P}=(\mathfrak{p}_{1},\penalty300 \mathfrak{p}_{2},\penalty300 \ldots,\penalty300 \mathfrak{p}_{n})\) containing them all. Then this polyhedron \(\mathfrak{P}\) will certainly contain all the cubes in \(\mathfrak{U}\), and thus the whole region \(\mathfrak{U}\), so it too will contain the body \(\mathfrak{K}\) entirely in its interior.

On the other hand, each cube contributing to the region \(\mathfrak{U}\) contains at least one point \(x\), \(y\), \(z\) of \(\mathfrak{K}\), so \(f(x,y,z)\leqq 1\) there. Then by \Go{en-20-s3}{§ 3}, \Go{en-eq-1458-2}{(2)} and \Go{en-eq-1460-4}{(4)}, we always have \(f(x,y,z)\leqq 1+\frac{\sqrt{3}}{r}\delta\) throughout that cube of edge \(\delta\). In particular, this relation holds for all the points \(\mathfrak{p}_{1}\), \(\mathfrak{p}_{2}\), \(\ldots\), \(\mathfrak{p}_{n}\), so all these points, and hence also the entire polyhedron \(\mathfrak{P}\), are contained in the body \(\left[1+\frac{\sqrt{3}}{r}\delta\right]\mathfrak{K}\) formed by dilatation of the body \(\mathfrak{K}\) from the point \(\mathfrak{o}\) in the ratio \(1+\frac{\sqrt{3}}{r}\delta:1\). If we then dilate the bodies \(\mathfrak{P}\) and \(\left[1+\frac{\sqrt{3}}{r}\delta\right]\mathfrak{K}\) from the point \(\mathfrak{o}\) in the inverse ratio \(1:1+\frac{\sqrt{3}}{r}\delta\), we see that the polyhedron
\[\mathfrak{Q}=\frac{1}{1+\frac{\sqrt{3}}{r}\delta}\mathfrak{P}\]
is contained entirely in the body \(\mathfrak{K}\). This brings us to the following important theorem:

\emph{If \(\mathfrak{K}\) is any convex body with the point \(\mathfrak{o}\) in its interior, we can always construct two polyhedra homothetic to each other about the point \(\mathfrak{o}\)} (similar and similarly situated), \emph{\(\mathfrak{P}\) and \(\mathfrak{Q}\), such that \(\mathfrak{K}\) lies entirely in \(\mathfrak{P}\), while \(\mathfrak{Q}\) lies entirely in \(\mathfrak{K}\), and the ratio of dilatation that takes \(\mathfrak{Q}\) to \(\mathfrak{P}\) exceeds 1 by as little as we please.}

\Head{\SecKey{20-s6}\HeadMark{20-h1496}{§ 6. Supporting Planes of a Convex Body}§ 6. Supporting Planes of a Convex Body.}
We add an important remark to the last result. According to the definition of a supporting plane in \Go{en-20-s4}{§ 4}, a \emph{supporting plane of a convex body} is a plane that contains at least one point of the boundary of the body but has its interior entirely on one side. We can now prove the theorem:

\emph{Through every point on the boundary of a convex body there passes at least one supporting plane of the body.}

For polyhedra this theorem already follows from \Go{en-20-s4}{§ 4}. Now let \(\mathfrak{K}\) be any convex body with \(\mathfrak{o}\) in its interior, and suppose we construct the polyhedron \(\mathfrak{P}\) for it as before. Let \(\mathfrak{p}_{0}\), with \NFolio{MK25}{140}coordinates \(x_{0}\), \(y_{0}\), \(z_{0}\), be any point on the boundary of \(\mathfrak{K}\). Let the ray from \(\mathfrak{o}\) through \(\mathfrak{p}_{0}\) meet the boundary of the polyhedron \(\mathfrak{P}\) at the point \(\mathfrak{p}\), and let
\[\EqKey{en-eq-1499-10}ux+vy+wz\leqq 1\tag{10}\]
be the condition of a supporting plane of \(\mathfrak{P}\) through \(\mathfrak{p}\), say, of a face of \(\mathfrak{P}\) passing through the point \(\mathfrak{p}\).

Since \(\mathfrak{P}\) contains the body \(\mathfrak{K}\), \Go{en-eq-1499-10}{(10)} holds for any point \(x\), \(y\), \(z\) in \(\mathfrak{K}\). Now \(\mathfrak{P}\) contains the body \(\mathfrak{K}\), which in turn contains the entire ball of radius \(r\) centered at \(\mathfrak{o}\). On the other hand, \(\mathfrak{P}\) is contained in
\[\left[1+\frac{\sqrt{3}}{r}\delta\right]\mathfrak{K},\]
and the latter body is contained in the ball of radius \(\left[1+\frac{\sqrt{3}}{r}\delta\right]R\) centered at \(\mathfrak{o}\). Hence
\[\EqKey{en-eq-1500-11}\frac{1}{r}\geqq\sqrt{u^{2}+v^{2}+w^{2}}\geqq\frac{1}{\left[1+\frac{\sqrt{3}}{r}\delta\right]R}.\tag{11}\]
In particular, \Go{en-eq-1499-10}{(10)} holds for the point \(\mathfrak{p}_{0}\). On the other hand, for the ratio of lengths we have \(\mathfrak{o}\mathfrak{p}:\mathfrak{o}\mathfrak{p}_{0}\leqq 1+\frac{\sqrt{3}}{r}\delta\) and \(\frac{\mathfrak{p}_{0}\mathfrak{p}}{\mathfrak{o}\mathfrak{p}}\leqq\frac{\sqrt{3}}{r}\delta\), so it follows that
\[\EqKey{en-eq-1500-12}0\leqq 1-(ux_{0}+vy_{0}+wz_{0})\leqq\frac{\sqrt{3}}{r}\delta.\tag{12}\]

Now suppose we take an infinite sequence of positive values for \(\delta\) tending to the limit zero, and for each one determine a system \(u\), \(v\), \(w\) for the point \(\mathfrak{p}_{0}\) in the way just described. By the first inequality in \Go{en-eq-1500-11}{(11)}, these infinitely many systems \(u\), \(v\), \(w\) must have at least one point of accumulation \(u_{0}\), \(v_{0}\), \(w_{0}\); by the second inequality in \Go{en-eq-1500-11}{(11)} these values satisfy \(u_{0}\), \(v_{0}\), \(w_{0}\neq 0\), 0, 0. Then by \Go{en-eq-1499-10}{(10)} the inequality
\[\EqKey{en-eq-1501-13}u_{0}x+v_{0}y+w_{0}z\leqq 1\tag{13}\]
holds for every point \(x\), \(y\), \(z\) in \(\mathfrak{K}\), and by \Go{en-eq-1500-12}{(12)} equality holds in this inequality at the point \(x_{0}\), \(y_{0}\), \(z_{0}\). So \Go{en-eq-1501-13}{(13)} does indeed give the condition of a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}_{0}\).

If \(\mathfrak{q}\) is a point outside \(\mathfrak{K}\), the segment \(\mathfrak{o}\mathfrak{q}\) meets the boundary of \(\mathfrak{K}\) at a point \(\mathfrak{p}_{0}\), and we can draw a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}_{0}\). A plane parallel to it through a point of the segment \(\mathfrak{p}_{0}\mathfrak{q}\) distinct from \(\mathfrak{p}_{0}\) and \(\mathfrak{q}\) then has \(\mathfrak{q}\) on one side and the entire body \(\mathfrak{K}\) on the other.

We give another proof of the theorems just established.

\NFolio{MK25}{141}Let \(\mathfrak{q}\) be a point outside \(\mathfrak{K}\). Consider the distance of \(\mathfrak{q}\) from a point \(x\), \(y\), \(z\) that varies arbitrarily in \(\mathfrak{K}\). Since \(\mathfrak{K}\) is a closed point set, this continuous function of \(x\), \(y\), \(z\) has a definite minimum in \(\mathfrak{K}\). Now let \(\mathfrak{r}\) be a point of \(\mathfrak{K}\) where this minimum is attained. Then the plane through \(\mathfrak{r}\) perpendicular to the segment \(\mathfrak{q}\mathfrak{r}\) can have no point of \(\mathfrak{K}\) on the same side as \(\mathfrak{q}\). For if \(\mathfrak{s}\) were a point of \(\mathfrak{K}\) on the same side of this plane as \(\mathfrak{q}\), then along with \(\mathfrak{r}\) and \(\mathfrak{s}\) the entire segment \(\mathfrak{r}\mathfrak{s}\) would belong to \(\mathfrak{K}\); but on this segment there would certainly be points closer to \(\mathfrak{q}\) than \(\mathfrak{r}\) is to \(\mathfrak{q}\). The plane through \(\mathfrak{q}\) perpendicular to \(\mathfrak{q}\mathfrak{r}\) therefore contains no point of \(\mathfrak{K}\).

Now let \(\mathfrak{p}_{0}\) be a point on the boundary of \(\mathfrak{K}\). We again assume that \(\mathfrak{K}\) contains the origin \(\mathfrak{o}\) in its interior. If \(t\) is a value \(>0\) and \(<1\), then the body \(t\mathfrak{K}\) lies entirely in the interior of \(\mathfrak{K}\) and \(\mathfrak{p}_{0}\) is therefore always outside \(t\mathfrak{K}\). From what we have just shown, we can consequently draw a plane through \(\mathfrak{p}_{0}\) that leaves the whole body \(t\mathfrak{K}\) on one side. We now use an infinite sequence of increasing values \(t\) tending to the limit 1, and for each one construct a plane \(ux+vy+wz=1\) through \(\mathfrak{p}_{0}\) in the way indicated. As above, we can then see that the systems of values \(u\), \(v\), \(w\) in the equations of these planes have a point of accumulation \(u_{0}\), \(v_{0}\), \(w_{0}\) different from the system 0, 0, 0, and this point determines a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}_{0}\).

These last considerations lead us to one more theorem:

\emph{If \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\) are two distinct convex bodies with no interior point in common, we can always construct a plane that has the entire interior of \(\mathfrak{K}\) on one side and the entire interior of \(\mathfrak{K}^{*}\) on the other.}

First suppose that \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\) have no point at all in common. In the manifold of all possible systems of values of the six real variables \(x\), \(y\), \(z\), \(x^{*}\), \(y^{*}\), \(z^{*}\), those systems for which \(x\), \(y\), \(z\) specify a point in \(\mathfrak{K}\) and \(x^{*}\), \(y^{*}\), \(z^{*}\) a point in \(\mathfrak{K}^{*}\) clearly form a closed set, since \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\) are themselves closed point sets. Consequently the distances between points of \(\mathfrak{K}\) and points of \(\mathfrak{K}^{*}\) have a definite minimum. Let, for example, \(\mathfrak{r}\) in \(\mathfrak{K}\) and \(\mathfrak{r}^{*}\) in \(\mathfrak{K}^{*}\) be two points at which this minimum distance between \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\) is attained. Then we see that the planes perpendicular to the segment \(\mathfrak{r}\mathfrak{r}^{*}\) through the points of that segment form a parallel strip with the entire interior of \(\mathfrak{K}\) on one side and the entire interior of \(\mathfrak{K}^{*}\) on the other.

\NFolio{MK25}{142}If, however, \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\) have at least one point of their boundaries in common, we imagine the origin \(\mathfrak{o}\) to lie in the interior of \(\mathfrak{K}\), replace \(\mathfrak{K}\) by \(t\mathfrak{K}\) with \(t>0\) and \(<1\), and prove our theorem by taking a sequence of values \(t\) increasing to the limit 1.

\Head{\SecKey{20-s7}\HeadMark{20-h1510}{§ 7. Volume of a Convex Body. Center of Gravity}§ 7. Volume of a Convex Body. Center of Gravity.}
The following observation is important in establishing the concept of volume. Suppose a region can be cut up into finitely many rectangular parallelepipeds with faces parallel to the coordinate planes, that is, into regions of the form
\[x_{0}\leqq x\leqq x_{0}+a,\quad y_{0}\leqq y\leqq y_{0}+b,\quad z_{0}\leqq z\leqq z_{0}+c,\]
and contains a second region that can be dissected in the same way. If we extend all the planes containing faces of the two sets of parallelepipeds right through both regions, we readily see that the sum \(\sum abc\) over all products \(abc\) for the parallelepipeds of the first region is always greater than the corresponding sum for the second.

Let \(\mathfrak{K}\) now be any convex body. Allowing a translation of the coordinate axes, we take the origin \(\mathfrak{o}\) to be an interior point of \(\mathfrak{K}\), and introduce the function \(f(x,y,z)\) and the radii \(r\) and \(R\) for \(\mathfrak{K}\) as in \Go{en-20-s2}{§ 2} and \Go{en-20-s3}{§ 3}. Let \(\varepsilon\) be any positive quantity \(<1\), and consider any grid \(\mathfrak{N}\) of cubes with edge \(\delta\) filling space and, at the same time, a second such grid \(\mathfrak{N}'\) of cubes with edge \(\delta'\), where \(\delta\) and \(\delta'\) are both \(<\frac{r}{\sqrt{3}}\varepsilon\). Let \(U\) denote the number of all cubes of the grid \(\mathfrak{N}\) that contain so much as one point of \(\mathfrak{K}\), and \(A\) the number of all cubes of \(\mathfrak{N}\) whose points all lie in the interior of \(\mathfrak{K}\). Further, let \(\mathfrak{U}\) denote the region of those \(U\) cubes and, if \(A>0\), let \(\mathfrak{A}\) denote the region of these \(A\) cubes. Finally, let \(U'\), \(A'\), \(\mathfrak{U}'\), \(\mathfrak{A}'\) denote the numbers and regions for the second grid \(\mathfrak{N}'\) corresponding to \(U\), \(A\), \(\mathfrak{U}\), \(\mathfrak{A}\) for \(\mathfrak{N}\).

Since \(\mathfrak{K}\), and hence also \(\mathfrak{A}\), lies entirely in the cube \(|x|\leqq R\), \(|y|\leqq R\), \(|z|\leqq R\), the observation at the beginning of this section gives
\[\EqKey{en-eq-1513-14}A\delta^{3}\leqq 8R^{3}.\tag{14}\]

\NFolio{MK25}{143}Since \(\mathfrak{K}\), and hence also \(\mathfrak{U}'\), contains the whole cube \(|x|\leqq\frac{1}{\sqrt{3}}r\), \(|y|\leqq\frac{1}{\sqrt{3}}r\), \(|z|\leqq\frac{1}{\sqrt{3}}r\), we have on the other hand
\[\EqKey{en-eq-1514-15}U'\delta'^{3}\geqq\frac{8}{\sqrt{27}}r^{3}.\tag{15}\]

Since \(\mathfrak{U}'\) contains the entire body \(\mathfrak{K}\), and \(\mathfrak{K}\) the entire region \(\mathfrak{A}\), we have
\[\EqKey{en-eq-1515-16}U'\delta'^{3}-A\delta^{3}\geqq 0.\tag{16}\]

If \(\mathfrak{p}(x,y,z)\) is a point of the body \((1-\varepsilon)\mathfrak{K}\), then at that point \(f(x,y,z)\leqq 1-\varepsilon<1-\frac{\sqrt{3}}{r}\delta\). So at every point that lies in the same cube of \(\mathfrak{N}\) as \(\mathfrak{p}\) we have at least (see \Go{en-20-s5}{§ 5}) \(f(x,y,z)<1\). Thus all the points of the body \((1-\varepsilon)\mathfrak{K}\) must be included in the region \(\mathfrak{A}\), and certainly \(A>0\).

On the other hand, each cube of \(\mathfrak{U}'\) contains at least one point for which \(f(x,y,z)\leqq 1\), and so throughout that cube every point satisfies \(f(x,y,z)\leqq 1+\frac{\sqrt{3}}{r}\delta'<1+\varepsilon\). Thus \(\mathfrak{U}'\) lies entirely in the body \((1+\varepsilon)\mathfrak{K}\).

If we now dilate the region \(\mathfrak{A}\), which contains \((1-\varepsilon)\mathfrak{K}\), in all directions from the origin \(\mathfrak{o}\) in the ratio \(1+\varepsilon:1-\varepsilon\), we get a region that contains the entire body \((1+\varepsilon)\mathfrak{K}\) and hence the entire region \(\mathfrak{U}'\). Thus by the observation at the beginning we have
\[\left(\frac{1+\varepsilon}{1-\varepsilon}\right)^{3}A\delta^{3}\geqq U'\delta'^{3}.\]
From this and from \Go{en-eq-1515-16}{(16)} and \Go{en-eq-1513-14}{(14)} we now infer
\[\EqKey{en-eq-1518-17}0\leqq U'\delta'^{3}-A\delta^{3}\leqq 8R^{3}\left(\left(\frac{1+\varepsilon}{1-\varepsilon}\right)^{3}-1\right).\tag{17}\]
In this relation we can also replace \(U'\delta'^{3}\) by \(U\delta^{3}\) and, on the other hand, \(A\delta^{3}\) by \(A'\delta'^{3}\).

Relation \Go{en-eq-1518-17}{(17)} shows that as the edge \(\delta\) of a grid \(\mathfrak{N}\) of cubes decreases, the quantities \(A\delta^{3}\) and \(U\delta^{3}\) derived from it for the body \(\mathfrak{K}\) tend to a definite limit, the same limit \(V\) for both. Inequality \Go{en-eq-1514-15}{(15)} also shows that this limit \(V\) is always \(>0\). This limit is called the \emph{volume} of the body \(\mathfrak{K}\).

We establish at once that a convex body also has a \emph{center of gravity}. If we form the volume integral
\[\iiint xdxdydz,\]
\NFolio{MK25}{144}first taken over the regions \(\mathfrak{U}'\) and \(\mathfrak{A}\), we find definite values, which we set equal, respectively, to
\[\EqKey{en-eq-1520-18}U'\delta'^{3}x_{\mathfrak{U}'}\text{ and }A\delta^{3}x_{\mathfrak{A}}.\tag{18}\]
Now the region of integration \(\mathfrak{U}'\) contains the whole region \(\mathfrak{A}\), and in \(\mathfrak{U}'\) we always also have \(|x|\leqq(1+\varepsilon)R\). Thus the absolute value of the difference between these two values satisfies
\[|U'\delta'^{3}x_{\mathfrak{U}'}-A\delta^{3}x_{\mathfrak{A}}|\leqq(1+\varepsilon)R(U'\delta'^{3}-A\delta^{3}).\]
In view of \Go{en-eq-1518-17}{(17)}, it follows that as the edge of the grids of cubes decreases, the quantities in \Go{en-eq-1520-18}{(18)} tend to a definite limit, which we call the volume integral \(\iiint xdxdydz\) over \(\mathfrak{K}\) and write \(=Vx_{\mathfrak{K}}\), where \(V\) denotes the volume of \(\mathfrak{K}\). Treating the \(y\)- and \(z\)-coordinates in \(\mathfrak{K}\) in the same way gives two corresponding limits \(y_{\mathfrak{K}}\) and \(z_{\mathfrak{K}}\). We then find that the point with coordinates \(x_{\mathfrak{K}}\), \(y_{\mathfrak{K}}\), \(z_{\mathfrak{K}}\) is unchanged if we introduce other parallel coordinates in place of \(x\), \(y\), \(z\); this point is called the \emph{center of gravity} of the body \(\mathfrak{K}\).

\emph{The center of gravity of a convex body is always an interior point of the body.}

For if \(\mathfrak{p}\) is any point outside or on the boundary of \(\mathfrak{K}\), we can, by \Go{en-20-s6}{§ 6}, draw a plane through \(\mathfrak{p}\) with no point of \(\mathfrak{K}\) on one side. If \(Z=0\) is the equation of this plane and \(Z\geqq 0\) holds throughout \(\mathfrak{K}\), then \(Z>0\) holds throughout \(\mathfrak{A}\), and the integral \(\iiint Zdxdydz\) over \(\mathfrak{A}\) is positive and certainly no greater than the corresponding integral over \(\mathfrak{K}\). Thus the value of \(Z\) at the center of gravity of \(\mathfrak{K}\) is \(>0\), and hence this point can never coincide with \(\mathfrak{p}\).

\Head{\SecKey{20-s8}\HeadMark{20-h1523}{Chapter II. Convex Bodies as Configurations of Planes. § 8. The Supporting Plane Function of a Convex Body with the Origin in Its Interior}Chapter II.\NL Convex Bodies as Configurations of Planes.\NL § 8. The Supporting Plane Function of a Convex Body with the Origin in Its Interior.}
Let \(\mathfrak{K}\) again be a convex body that contains the origin \(\mathfrak{o}\) as an interior point. If \(u\), \(v\), \(w\) are any fixed values not all zero, and we let \(x\), \(y\), \(z\) vary as the coordinates of a point in \(\mathfrak{K}\), then the expression
\[\EqKey{en-eq-1524-19}ux+vy+wz,\tag{19}\]
since \(\mathfrak{K}\) is a closed and bounded point set, \NFolio{MK25}{145}has a definite greatest value in \(\mathfrak{K}\). We denote this \emph{maximum} of \Go{en-eq-1524-19}{(19)} in \(\mathfrak{K}\) by \(H(u,v,w)\). Then for every point \(x\), \(y\), \(z\) in \(\mathfrak{K}\) we always have
\[\EqKey{en-eq-1524-20}ux+vy+wz\leqq H(u,v,w),\tag{20}\]
and there is also always at least one such point in \(\mathfrak{K}\) at which equality holds in this inequality, so that \Go{en-eq-1524-20}{(20)} is the condition for a supporting plane of \(\mathfrak{K}\). Since the origin \(\mathfrak{o}\), being an interior point of \(\mathfrak{K}\), cannot lie in this plane, we have \(H(u,v,w)>0\) in every case. --- For the system \(u\), \(v\), \(w=0\), 0, 0, expression \Go{en-eq-1524-19}{(19)} vanishes identically, and we accordingly set \(H(0,0,0)=0\).

We call the function \(H(u,v,w)\) just defined the \emph{supporting plane function} of the body \(\mathfrak{K}\). This function gives us all the supporting planes of the body \(\mathfrak{K}\) in a simple way. A plane that does not pass through the origin and has the equation
\[ux+vy+wz=1\]
for some constants \(u\), \(v\), \(w\neq 0\), 0, 0 will be called the plane \((u,v,w)\) for short. By \Go{en-eq-1524-20}{(20)}, such a plane \((u,v,w)\) either does not meet the body \(\mathfrak{K}\) and leaves it entirely on the side containing the origin, or is a supporting plane of \(\mathfrak{K}\), or has part of \(\mathfrak{K}\) on the side opposite the origin, according as
\[H(u,v,w)<1\text{ or }=1\text{ or }>1.\]
The totality of the planes \((u,v,w)\) that do not cut through the body \(\mathfrak{K}\) is thus defined by the condition \(H(u,v,w)\leqq 1\), and the totality of the supporting planes of \(\mathfrak{K}\) by the condition \(H(u,v,w)=1\).

\emph{The body \(\mathfrak{K}\) is exactly the region of all those points \(x\), \(y\), \(z\) for which, for every choice of \(u\), \(v\), \(w\),}
\[\EqKey{en-eq-1526-20}ux+vy+wz\leqq H(u,v,w)\tag{20}\]
\emph{always holds.}

For all these inequalities hold at every point \(x\), \(y\), \(z\) of \(\mathfrak{K}\). But if \(\mathfrak{p}(x,y,z)\) is a point outside \(\mathfrak{K}\), there is a point \(\mathfrak{p}_{0}\) of the boundary of \(\mathfrak{K}\) on the segment from the origin \(\mathfrak{o}\) to \(\mathfrak{p}\). If \((u_{0},v_{0},w_{0})\) is a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}_{0}\), then \(H(u_{0},v_{0},w_{0})=1\), while for \(\mathfrak{p}\) we have
\[\EqKey{en-eq-1527-21}u_{0}x+v_{0}y+w_{0}z>1=H(u_{0},v_{0},w_{0});\tag{21}\]
thus not all the inequalities \Go{en-eq-1526-20}{(20)} hold for \(\mathfrak{p}\).

\emph{Thus a convex body \(\mathfrak{K}\)} with the origin in its interior \emph{is always completely determined by specifying its supporting plane function \(H(u,v,w)\).}

\NFolio{MK25}{146}The function \(H(u,v,w)\) has the following properties:

1. When \(u\), \(v\), \(w\neq 0\), 0, 0, we always have \(H(u,v,w)>0\). Further, \(H(0,0,0)=0\).

2. The definition of this function immediately gives
\[H(tu,tv,tw)=tH(u,v,w),\text{ if }t>0\text{ holds.}\tag{22}\]

3. For any two systems \(u_{1}\), \(v_{1}\), \(w_{1}\); \(u_{2}\), \(v_{2}\), \(w_{2}\) we have
\[\EqKey{en-eq-1532-23}H(u_{1},v_{1},w_{1})+H(u_{2},v_{2},w_{2})\geqq H(u_{1}+u_{2},v_{1}+v_{2},w_{1}+w_{2}).\tag{23}\]
For by \Go{en-eq-1526-20}{(20)}, at every point \(x\), \(y\), \(z\) in \(\mathfrak{K}\) we have
\[u_{1}x+v_{1}y+w_{1}z\leqq H(u_{1},v_{1},w_{1}),\quad u_{2}x+v_{2}y+w_{2}z\leqq H(u_{2},v_{2},w_{2}),\]
and hence also
\[(u_{1}+u_{2})x+(v_{1}+v_{2})y+(w_{1}+w_{2})z\leqq H(u_{1},v_{1},w_{1})+H(u_{2},v_{2},w_{2}).\]
On the other hand, there is at least one such point \(x\), \(y\), \(z\) in \(\mathfrak{K}\) for which the left side of the preceding inequality comes out exactly
\[=H(u_{1}+u_{2},v_{1}+v_{2},w_{1}+w_{2}),\]
and the inequality \Go{en-eq-1532-23}{(23)} follows.

Now imagine constructing, for each plane \((u,v,w)\) that does not cut through the body \(\mathfrak{K}\), the point with coordinates \(u\), \(v\), \(w\), that is, the \emph{pole} of the plane with respect to the sphere \(\mathfrak{E}\):
\[x^{2}+y^{2}+z^{2}=1.\]
We then see from the theorems in \Go{en-20-s3}{§ 3} and these properties of \(H(u,v,w)\) that the totality of all these poles \(u\), \(v\), \(w\), with the origin added---that is, all points \(u\), \(v\), \(w\) satisfying the condition \(H(u,v,w)\leqq 1\)---fills a certain convex body \(\mathfrak{H}\) with the origin in its interior. Let us call this body \(\mathfrak{H}\) the \emph{polar} body of \(\mathfrak{K}\).

For any point \(x\), \(y\), \(z\) of \(\mathfrak{K}\) and any point \(u\), \(v\), \(w\) of \(\mathfrak{H}\), we always have by \Go{en-eq-1526-20}{(20)}
\[\EqKey{en-eq-1534-24}ux+vy+wz\leqq 1.\tag{24}\]

From what precedes, the body \(\mathfrak{H}\) is exactly the region of all the individual systems \(u\), \(v\), \(w\) for which this inequality \Go{en-eq-1534-24}{(24)} always holds at \emph{every} point \(x\), \(y\), \(z\) of \(\mathfrak{K}\), and it is precisely this property that gives us \(\mathfrak{H}\) from \(\mathfrak{K}\).

On the other hand, \(\mathfrak{K}\) is now exactly the region of all the individual points \(x\), \(y\), \(z\) for which inequality \Go{en-eq-1534-24}{(24)} holds for \emph{every} system \(u\), \(v\), \(w\) of \(\mathfrak{H}\). For, as we saw at \Go{en-eq-1527-21}{(21)}, if \(x\), \(y\), \(z\) is a point \emph{outside} \(\mathfrak{K}\), there is always a system \(u\), \(v\), \(w\) for which \(H(u,v,w)=1\) and \Go{en-eq-1534-24}{(24)} does \emph{not} hold. We see, then, that the relation between the two convex bodies \(\mathfrak{K}\) and \(\mathfrak{H}\) here is reciprocal. \emph{The body \(\mathfrak{K}\)} \NFolio{MK25}{147}\emph{is in turn the polar body of \(\mathfrak{H}\).} It is now also clear from the theorems in \Go{en-20-s3}{§ 3} that every function \(H(u,v,w)\) that satisfies conditions 1., 2., 3. is always the supporting plane function of a definite convex body \(\mathfrak{K}\) with the origin in its interior.

We add the following remarks on this notion of a polar body. If \(\mathfrak{H}\) denotes the polar body of \(\mathfrak{K}\) and \(t\) is a positive value, the polar body of \(t\mathfrak{K}\) is the body \(\frac{1}{t}\mathfrak{H}\). If \(\mathfrak{K}\) contains another convex body \(\mathfrak{K}^{*}\) with \(\mathfrak{o}\) in its interior, then, the other way round, the polar body \(\mathfrak{H}^{*}\) of \(\mathfrak{K}^{*}\) contains the polar body \(\mathfrak{H}\) of \(\mathfrak{K}\). Finally, we show \emph{that the polar body of a polyhedron with \(\mathfrak{o}\) in its interior is always itself a polyhedron.}

If \(\mathfrak{K}\) is a polyhedron, then by the theorem in \Go{en-20-s4}{§ 4} the region of points \(x\), \(y\), \(z\) in \(\mathfrak{K}\) can already be completely characterized by a finite number of inequalities
\[\EqKey{en-eq-1538-25}u^{(\varkappa)}x+v^{(\varkappa)}y+w^{(\varkappa)}z\leqq 1\quad(\varkappa=1,2,\ldots,\nu).\tag{25}\]
Whenever an inequality \(\alpha u+\beta v+\gamma w\leqq d\), with \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\) and \(d>0\), holds for \emph{all} \(\nu\) systems \(u\), \(v\), \(w=u^{(\varkappa)}\), \(v^{(\varkappa)}\), \(w^{(\varkappa)}\), the point with coordinates \(\frac{\alpha}{d}\), \(\frac{\beta}{d}\), \(\frac{\gamma}{d}\) belongs to \(\mathfrak{K}\). Let \(\mathfrak{h}^{(\varkappa)}\) denote the point with coordinates \(u^{(\varkappa)}\), \(v^{(\varkappa)}\), \(w^{(\varkappa)}\) for \(\varkappa=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu\). Moreover, as a polyhedron \(\mathfrak{K}\) is bounded, that is, it is contained in a certain ball \(x^{2}+y^{2}+z^{2}\leqq R^{2}\). There can therefore be no plane at a distance \(<\frac{1}{R}\) from \(\mathfrak{o}\) with all the \(\nu\) points \(\mathfrak{h}^{(\varkappa)}\) entirely on one side of it. In other words, the smallest convex domain \(\mathfrak{H}^{*}=(\mathfrak{h}^{(1)},\penalty300 \mathfrak{h}^{(2)},\penalty300 \ldots,\penalty300 \mathfrak{h}^{(\nu)})\) containing all these points necessarily contains the origin in its interior and is thus a polyhedron. Now if \(\mathfrak{H}\) denotes the polar body of \(\mathfrak{K}\), then \(\mathfrak{H}\) contains each of the points \(\mathfrak{h}^{(\varkappa)}\) and hence the whole polyhedron \(\mathfrak{H}^{*}\). If \(\mathfrak{K}^{*}\) is the polar body of \(\mathfrak{H}^{*}\), then every point \(x\), \(y\), \(z\) of this body satisfies all \(\nu\) inequalities \Go{en-eq-1538-25}{(25)}, so \(\mathfrak{K}^{*}\) is contained entirely in \(\mathfrak{K}\), and hence, the other way round, \(\mathfrak{H}^{*}\) contains the body \(\mathfrak{H}\). Thus the polar body of \(\mathfrak{K}\) is identical with the polyhedron \((\mathfrak{h}^{(1)},\penalty300 \mathfrak{h}^{(2)},\penalty300 \ldots,\penalty300 \mathfrak{h}^{(\nu)})\).

\Head{\SecKey{20-s9}\HeadMark{20-h1539}{§ 9. Balls Contained in a Convex Body. Homothetic Bodies}§ 9. Balls Contained in a Convex Body. Homothetic Bodies.}
For each direction \((\alpha,\beta,\gamma)\),
\[\EqKey{en-eq-1540-26}\alpha x+\beta y+\gamma z\leqq H(\alpha,\beta,\gamma)\tag{26}\]
gives a supporting plane of \(\mathfrak{K}\) with that direction as its (outward) normal, so that no point of \(\mathfrak{K}\) lies on the side of the plane toward which that direction points. The perpendicular distance of this supporting plane from the origin is \(H(\alpha,\beta,\gamma)\).

\NFolio{MK25}{148}If we form the distance function \(f(x,y,z)\) of the body \(\mathfrak{K}\) as in \Go{en-20-s2}{§ 2} and apply inequality \Go{en-eq-1540-26}{(26)} to the point on the boundary of \(\mathfrak{K}\) that lies in the direction \((\alpha,\beta,\gamma)\) from \(\mathfrak{o}\), it follows that
\[\frac{1}{f(\alpha,\beta,\gamma)}\leqq H(\alpha,\beta,\gamma).\]

Let \(\mathfrak{K}^{*}\) be a second convex body with \(\mathfrak{o}\) in its interior, and let \(H^{*}(u,v,w)\) be the supporting plane function of \(\mathfrak{K}^{*}\). \emph{If the body \(\mathfrak{K}^{*}\) is contained entirely in \(\mathfrak{K}\), then for every direction \((\alpha,\beta,\gamma)\)} we always have
\[\EqKey{en-eq-1542-27}H^{*}(\alpha,\beta,\gamma)\leqq H(\alpha,\beta,\gamma),\tag{27}\]
and by rule 2. in \Go{en-20-s8}{§ 8} we then have \(H^{*}(u,\penalty300 v,\penalty300 w)\leqq H(u,\penalty300 v,\penalty300 w)\) in general. \emph{Conversely, if} in general \emph{the inequalities} \Go{en-eq-1542-27}{(27)} \emph{hold, then} by \Go{en-eq-1526-20}{(20)} \emph{the body \(\mathfrak{K}^{*}\) is contained entirely in the body \(\mathfrak{K}\).}

If, in particular, \(\mathfrak{K}\) is a polyhedron and inequality \Go{en-eq-1542-27}{(27)} holds for those directions \((\alpha,\beta,\gamma)\) that are the outward normals to the faces of \(\mathfrak{K}\), then by \Go{en-20-s4}{§ 4} this is already enough for \(\mathfrak{K}^{*}\) to be contained in \(\mathfrak{K}\), so the inequality holds for every possible direction.

For the ball \(x^{2}+y^{2}+z^{2}\leqq t^{2}\) (\(t>0\)), \(H^{*}(\alpha,\beta,\gamma)\) is constant and equal to the radius \(t\). As in \Go{en-20-s3}{§ 3}, let \(r\) be the minimum and \(R\) the maximum of \(\frac{1}{f(\alpha,\beta,\gamma)}\) on the sphere \(\mathfrak{E}\), so that \(r\) is the radius of the largest ball contained in \(\mathfrak{K}\) and \(R\) the radius of the smallest ball containing \(\mathfrak{K}\), both centered at the origin. Then by \Go{en-eq-1542-27}{(27)} we always have \(r\leqq H(\alpha,\beta,\gamma)\) and \(H(\alpha,\beta,\gamma)\leqq R\) for \(\mathfrak{K}\); but if \(t\) is a value \(>r\) and \(<R\), neither \(t\leqq H(\alpha,\beta,\gamma)\) nor \(H(\alpha,\beta,\gamma)\leqq t\) holds in every direction. Thus \(r\) and \(R\) are also the minimum and maximum of \(H(\alpha,\beta,\gamma)\) on the whole sphere \(\alpha^{2}+\beta^{2}+\gamma^{2}=1\).

If \(a\), \(b\), \(c\) are any fixed values, the expression
\[\EqKey{en-eq-1545-28}H(\alpha,\beta,\gamma)-a\alpha-b\beta-c\gamma\tag{28}\]
gives the distance of the point \(a\), \(b\), \(c\) from the supporting plane of \(\mathfrak{K}\) with normal \(\alpha\), \(\beta\), \(\gamma\), with a negative sign if the supporting plane separates the body from the point. The expression \Go{en-eq-1545-28}{(28)} has a definite \emph{minimum} on the sphere \(\mathfrak{E}\), which we denote by \(r(a,b,c)\). This minimum remains positive if and only if \(a\), \(b\), \(c\) is an \emph{interior} point of \(\mathfrak{K}\), and in that case \(r(a,b,c)\) is the radius of the largest ball centered at \(a\), \(b\), \(c\) that is still contained entirely in the body \(\mathfrak{K}\). Further, the value \(r(a,b,c)\) is obviously a continuous function of the arguments \(a\), \(b\), \(c\), and therefore has a definite maximum on the closed region of points of the body \(\mathfrak{K}\). Let us call it \(r_{\max}\); it is then also the maximum among the radii \NFolio{MK25}{149}of all balls contained entirely in \(\mathfrak{K}\). In particular, therefore, \(r(0,0,0)\leqq r_{\max}\). --- We will prove later (\Go{en-20-s23}{§ 23}) that if \(a\), \(b\), \(c\) are specifically the coordinates of the \emph{center of gravity} of the body \(\mathfrak{K}\), then in any case \(r(a,b,c)\geqq\frac{1}{2}r_{\max}\).

The direction opposite to \((\alpha,\beta,\gamma)\) has \(-\alpha\), \(-\beta\), \(-\gamma\) as the cosines of its angles of inclination to the axes. The supporting plane of \(\mathfrak{K}\) with this direction \((-\alpha,-\beta,-\gamma)\) as its (outward) normal is at a distance \(H(-\alpha,-\beta,-\gamma)\) from the origin, and \(\mathfrak{K}\) then lies entirely in the strip bounded by these two parallel supporting planes:
\[-H(-\alpha,-\beta,-\gamma)\leqq\alpha x+\beta y+\gamma z\leqq H(\alpha,\beta,\gamma).\tag{29}\]
The distance between these two parallel supporting planes is \(H(\alpha,\penalty300 \beta,\penalty300 \gamma)+H(-\alpha,\penalty300 -\beta,\penalty300 -\gamma)\). Let us call this quantity the \emph{width} of the body \(\mathfrak{K}\) in the direction \(\alpha\), \(\beta\), \(\gamma\) (or \(-\alpha\), \(-\beta\), \(-\gamma\)); it is in any case always \(\geqq 2r_{\max}\).

We develop here one more criterion that will be useful later, for deciding whether two given convex bodies \(\mathfrak{K}\) and \(\mathfrak{K}'\) are \emph{homothetic} (one comes from the other by \emph{translation} and \emph{dilatation}) or not. We can move each body by a definite translation so that its center of gravity comes to lie at the origin. For simplicity, suppose that this is the case for both bodies from the outset; if the bodies are homothetic, then one must come from the other by a dilatation about their common center of gravity. Let \(H(u,v,w)\) and \(H'(u,v,w)\) be the supporting plane functions, and \(V\) and \(V'\) the volumes, of \(\mathfrak{K}\) and \(\mathfrak{K}'\). The body \(\mathfrak{K}^{*}=\sqrt[3]{\frac{V}{V'}}\mathfrak{K}'\) then has the same volume \(V\) as \(\mathfrak{K}\) and must therefore coincide with \(\mathfrak{K}\) if \(\mathfrak{K}\) and \(\mathfrak{K}'\) are homothetic. If, however, \(\mathfrak{K}^{*}\) and \(\mathfrak{K}\) do not coincide, then \(\mathfrak{K}^{*}\) cannot be contained entirely in \(\mathfrak{K}\) either, since \(\mathfrak{K}^{*}\) would otherwise have a smaller volume than \(\mathfrak{K}\). So by \Go{en-eq-1542-27}{(27)} there must then be at least one direction \((\alpha,\beta,\gamma)\) for which \(\sqrt[3]{\frac{V}{V'}}H'(\alpha,\penalty300 \beta,\penalty300 \gamma)>H(\alpha,\penalty300 \beta,\penalty300 \gamma)\).

Consider now the function
\[\EqKey{en-eq-1548-30}\sqrt[3]{\frac{V}{V'}}\frac{H'(\alpha,\beta,\gamma)}{H(\alpha,\beta,\gamma)},\tag{30}\]
whose denominator never vanishes. It has a definite \emph{maximum} on the sphere \(\mathfrak{E}\); call it \(Q\). Then \(Q=1\) or \(Q>1\), according as \(\mathfrak{K}\) and \(\mathfrak{K}'\) are homothetic or not.

The quantity \(Q\) is also the least value for which all the inequalities
\[\sqrt[3]{\frac{V}{V'}}H'(\alpha,\beta,\gamma)\leqq QH(\alpha,\beta,\gamma)\]
\NFolio{MK25}{150}still hold, so that the body \(\mathfrak{K}^{*}\) is still contained in the body \(Q\mathfrak{K}\). If \(\mathfrak{K}\) is a polyhedron, then by an earlier remark this inequality holds for every direction \((\alpha,\beta,\gamma)\) as soon as it holds for the (outward) normals to the faces of \(\mathfrak{K}\). Thus the maximum value \(Q\) of \Go{en-eq-1548-30}{(30)} already occurs at one of these latter directions, of which there are only finitely many.

On the other hand, the function \Go{en-eq-1548-30}{(30)} has a definite, still positive \emph{minimum} on the sphere \(\mathfrak{E}\); call it \(q\). Then \(q=1\) or \(q<1\), according as \(\mathfrak{K}\) and \(\mathfrak{K}'\) are homothetic or not. Thus the quantities \(Q-1\) and \(1-q\) are either both \(=0\) or both \(>0\).

\Head{\SecKey{20-s10}\HeadMark{20-h1551}{§ 10. Convex Bodies in Any Position Relative to the Origin}§ 10. Convex Bodies in Any Position Relative to the Origin.}
We now define the supporting plane function for a convex body without regard to its position relative to the origin. Let \(\mathfrak{K}\) be an arbitrary convex body and \(\mathfrak{e}\), with coordinates \(x=a\), \(y=b\), \(z=c\), an arbitrarily chosen point in the interior of \(\mathfrak{K}\). By translating the body \(\mathfrak{K}\) from the point \(a\), \(b\), \(c\) to the origin \(\mathfrak{o}\), we get a convex body \(\mathfrak{K}^{*}\) with \(\mathfrak{o}\) in its interior; it consists of the set of points \(x-a\), \(y-b\), \(z-c\) as the point \(x\), \(y\), \(z\) ranges over \(\mathfrak{K}\). Let \(H^{*}(u,v,w)\) be the supporting plane function of \(\mathfrak{K}^{*}\). Then \(H^{*}(u,v,w)\) is the maximum of
\[u(x-a)+v(y-b)+w(z-c)\]
over the points \(x\), \(y\), \(z\) in \(\mathfrak{K}\). The maximum of \(ux+vy+wz\) in \(\mathfrak{K}\) is then given by the expression
\[\EqKey{en-eq-1552-31}H(u,v,w)=H^{*}(u,v,w)+au+bv+cw;\tag{31}\]
we again call this maximum \(H(u,v,w)\) the \emph{supporting plane function} of \(\mathfrak{K}\). Again, \(\mathfrak{K}\) turns out to be exactly the region of points \(x\), \(y\), \(z\) that satisfy all the inequalities
\[\EqKey{en-eq-1552-32}ux+vy+wz\leqq H(u,v,w)\tag{32}\]
for all possible values \(u\), \(v\), \(w\), so that the supporting plane function still completely determines the convex body \(\mathfrak{K}\).

By rule 1. in \Go{en-20-s8}{§ 8} we always had \(H^{*}(u,v,w)>0\) when \(u\), \(v\), \(w\neq 0\), 0, 0. This inequality need no longer always hold for \(H(u,v,w)\); from \Go{en-eq-1552-31}{(31)}, however, we find
\[H(u,v,w)+H(-u,-v,-w)=H^{*}(u,v,w)+H^{*}(-u,-v,-w)\]
and can therefore assert the following properties:

\NFolio{MK25}{151}1. For the function \(H(u,v,w)\) we always have
\[\EqKey{en-eq-1554-33}H(u,v,w)+H(-u,-v,-w)>0,\text{ when }u,v,w\neq 0,0,0.\tag{33}\]
In addition, \(H(0,0,0)=0\).

From rules 2. and 3. for \(H^{*}(u,v,w)\) in \Go{en-20-s8}{§ 8} we find, just as before:

2. \(H(tu,\penalty300 tv,\penalty300 tw)=tH(u,\penalty300 v,\penalty300 w)\) if \(t>0\).

3. \(H(u_{1},\penalty300 v_{1},\penalty300 w_{1})+H(u_{2},\penalty300 v_{2},\penalty300 w_{2})\geqq H(u_{1}+u_{2},\penalty300 v_{1}+v_{2},\penalty300 w_{1}+w_{2})\).

\noindent We now prove the following converse theorem:

If a function \(H(u,v,w)\) satisfies the preceding conditions 1., 2., 3., then it is always the supporting plane function of a definite convex body.

We must first establish that under our assumption we can always choose three constants \(a\), \(b\), \(c\) in such a way that the function
\[H(u,v,w)-(au+bv+cw)=H^{*}(u,v,w)\]
always comes out \(>0\) for all systems \(u\), \(v\), \(w\) other than 0, 0, 0. Then by the results in \Go{en-20-s8}{§ 8} this function \(H^{*}(u,v,w)\) will be the supporting plane function of a certain convex body \(\mathfrak{K}^{*}\) with the origin in its interior, and \(H(u,v,w)\) will be the supporting plane function of the convex body \(\mathfrak{K}\) that comes from \(\mathfrak{K}^{*}\) by translation from the origin to the point \(a\), \(b\), \(c\), and thus has this last point as an interior point.

If \(H(u,v,w)>0\) always holds when \(u\), \(v\), \(w\neq 0\), 0, 0, we need only take \(a=0\), \(b=0\), \(c=0\).

We now suppose that \(H(u,v,w)>0\) does not hold for every system \(u\), \(v\), \(w\neq 0\), 0, 0, but for the moment we assume that at least \(H(u,v,0)>0\) always holds whenever \(u\), \(v\neq 0\), 0. To see in advance how the proof will go, consider that if the region defined by inequalities \Go{en-eq-1552-32}{(32)} is in fact a convex body, this last assumption will amount to saying that the orthogonal projection of this body onto the \(xy\)-plane contains the origin \(x=0\), \(y=0\) as an internal point. We may then expect that the \(z\)-axis passes through the body in a segment \(\mathfrak{c}'\mathfrak{c}''\) and that every point of this segment other than its endpoints is an interior point of the body. We now have to deduce solely from conditions 1., 2., 3. for the function \(H(u,v,w)\) that there are interior points of the region \Go{en-eq-1552-32}{(32)} on the \(z\)-axis.

We accordingly set \(a=0\), \(b=0\) and must then look for a constant \(c\) such that \(H(u,v,w)-cw>0\) whenever \(w\neq 0\). If, \NFolio{MK25}{152}when \(w\neq 0\), we replace \(u\), \(v\) by \(uw\), \(vw\) and take rule 2. into account, then by hypothesis \emph{not} all the inequalities \(H(u,v,1)>0\), \(H(-u,-v,-1)>0\) hold; suppose, for instance, that there is a system \(-u^{(0)}\), \(-v^{(0)}\), \(-1\) for which \(H(-u^{(0)},-v^{(0)},-1)=-c^{(0)}\leqq 0\). We are to choose the constant \(c\) so that we always have
\[H(u,v,1)-c>0,\quad H(-u,-v,-1)+c>0.\tag{34}\]

For the function \(H(u,v,0)\) of the two arguments \(u\), \(v\), we have \(H(u,v,0)>0\) when \(u\), \(v\neq 0\), 0, and \(H(0,0,0)=0\); further, from 2. and 3. we have
\[\begin{gathered}H(tu,tv,0)=tH(u,v,0),\text{ if }t>0\text{ holds,}\\H(u_{1},v_{1},0)+H(u_{2},v_{2},0)\geqq H(u_{1}+u_{2},v_{1}+v_{2},0).\end{gathered}\]

By reasoning as in \Go{en-20-s3}{§ 3} for the function \(f(x,y,z)\), we see from this that \(H(u,v,0)\) is a continuous function of \(u\), \(v\), and we conclude that there are two positive quantities \(s\) and \(S\) such that we always have
\[\EqKey{en-eq-1565-35}\frac{1}{s}\sqrt{u^{2}+v^{2}}\geqq H(u,v,0)\geqq\frac{1}{S}\sqrt{u^{2}+v^{2}}.\tag{35}\]
The relations
\[-H(-u_{2},-v_{2},0)\leqq H(u_{1}+u_{2},v_{1}+v_{2},1)-H(u_{1},v_{1},1)\leqq H(u_{2},v_{2},0)\]
and the first inequality in \Go{en-eq-1565-35}{(35)} show that \(H(u,v,1)\) is a continuous function of the arguments \(u\), \(v\), and similarly we see that \(H(-u,-v,-1)\) is a continuous function of \(u\), \(v\).

From
\[\EqKey{en-eq-1566-36}H(u,v,1)+H(-u^{(0)},-v^{(0)},-1)\geqq H(u-u^{(0)},v-v^{(0)},0)\tag{36}\]
we see that if \(u\), \(v\neq u^{(0)}\), \(v^{(0)}\), then \(H(u,v,1)>c^{(0)}\). For the system \(u=u^{(0)}\), \(v=v^{(0)}\), the corresponding inequality follows by rule 1. from \(H(u^{(0)},\penalty300 v^{(0)},\penalty300 1)+H(-u^{(0)},\penalty300 -v^{(0)},\penalty300 -1)>0\), so that in general, for every possible system \(u\), \(v\), we always have
\[\EqKey{en-eq-1566-37}H(u,v,1)>c^{(0)}.\tag{37}\]
Further, from \Go{en-eq-1566-36}{(36)} and the second inequality in \Go{en-eq-1565-35}{(35)}, we see that the value \(H(u,v,1)\) can certainly be \(\leqq H(u^{(0)},v^{(0)},1)\) only if
\[\EqKey{en-eq-1566-38}\sqrt{(u-u^{(0)})^{2}+(v-v^{(0)})^{2}}\leqq S(H(u^{(0)},v^{(0)},1)+H(-u^{(0)},-v^{(0)},-1))\tag{38}\]
holds. Now in the closed region defined by this inequality \Go{en-eq-1566-38}{(38)}, \(H(u,v,1)\) has a definite minimum; let \(c''\) be its value, and suppose it is attained at \(u=u''\), \(v=v''\). Then for any system \(u\), \(v\) we have
\[\EqKey{en-eq-1566-39}H(u,v,1)\geqq c''.\tag{39}\]
In particular, it follows from \Go{en-eq-1566-37}{(37)} for \(u=u''\), \(v=v''\) that \(c''>c^{(0)}\).

\NFolio{MK25}{153}Consider also the function \(H(-u, -v, -1)\); among its values is \(-c^{(0)}\), which is \(\leqq 0\). By
\[H(-u, -v, -1) + H(u^{(0)}, v^{(0)}, 1) \geqq H(-u + u^{(0)}, -v + v^{(0)}, 0)\]
it can in any case take values \(\leqq H(-u^{(0)}, -v^{(0)}, -1)\) only in the same region of systems \(u\), \(v\) defined by \Go{en-eq-1566-38}{(38)}. In this closed region it will have a definite minimum \(-c'\), with \(c' \geqq c^{(0)} \geqq 0\), and let \(u = u'\), \(v = v'\) be a system for which \(H(-u', -v', -1) = -c'\). For every possible system \(u\), \(v\) we then have
\[\EqKey{en-eq-1567-40}H(-u, -v, -1) \geqq -c'. \tag{40}\]

Now we could also use the system \(u'\), \(v'\) above in place of the system \(u^{(0)}\), \(v^{(0)}\), and just as we found \(c'' > c^{(0)}\) before, we then find that \(c'' > c'\). If \(c\) is any constant \(> c'\) and \(< c''\), then by \Go{en-eq-1566-39}{(39)} and \Go{en-eq-1567-40}{(40)} we have
\[H(u, v, 1) > c \text{ and } H(-u, -v, -1) > -c,\]
and so this constant \(c\) meets the requirements stated above.~---

We now assume, as a second case, that \(H(u, v, 0) > 0\) does not always hold either when \(u, v \neq 0, 0\), but that at least \(H(u, 0, 0) > 0\) holds for every \(u \neq 0\), that is, that \(H(1, 0, 0)\) and \(H(-1, 0, 0)\) are both \(> 0\). We may then set \(a = 0\), and by reasoning for the function \(H(u, v, 0)\) of two arguments as we just did for \(H(u, v, w)\), we can find a constant \(b\) such that \(H(u, v, 0) - bv\) is always \(> 0\) when \(v \neq 0\). The latter difference thus takes on the character we assumed before for \(H(u, v, w)\), and we can then choose \(c\) so that
\[(H(u, v, w) - bv) - cw\]
in turn is always \(> 0\) when \(w \neq 0\).

Finally, if \(H(1, 0, 0)\) and \(H(-1, 0, 0)\) are not both positive either, we can choose \(a\) so that \(a < H(1, 0, 0)\) and \(> -H(-1, 0, 0)\). Then \(H(u, 0, 0) - au > 0\) for every \(u \neq 0\), and as before we can choose \(b\) and \(c\) in turn so that
\[H(u, v, 0) - au - bv > 0\]
holds whenever \(v \neq 0\), and finally \(H(u, v, w) - au - bv - cw > 0\) whenever \(w \neq 0\).

\Head{\SecKey{20-s11}\HeadMark{20-h1571}{§ 11. Ovals. Convex Domains}§ 11. Ovals. Convex Domains.}
A point set lying entirely in a plane that 1° has in common with any line in the plane either a segment, \NFolio{MK25}{154}a point, or no point at all, and 2° has at least three points not on a single line, will be called an \emph{oval}.\Fn{This name is taken from Mr. \Sp{Brunn}'s paper ``Über Ovale und Eiflächen'' (doctoral dissertation, Munich, 1887).}

We can carry over the discussion in \Go{en-20-s1}{§§ 1}--\Go{en-20-s10}{10} about certain figures in space to ovals in the plane. In particular, it turns out (see \Go{en-20-s3}{§ 3}) that an oval is always bounded, that is, there are upper and lower bounds for the coordinates of all its points, and that it is always closed. Further, in the plane of the oval, through each point of its \emph{boundary} (its boundary within the manifold of the plane) there is at least one line that does not have points of the oval on both sides, and that we accordingly call a \emph{supporting line} of the oval (see \Go{en-20-s6}{§ 6}).

We call a point set for which only property 1° of convex bodies is known to hold, namely that it has in common with every line either a segment, a point, or no point at all, simply a convex \emph{domain}. An arbitrary convex domain is either a convex body, an oval in a plane, a straight line segment, or a single point. By \Go{en-20-s3}{§ 3} this basic property 1° of convex domains is equivalent to the following three properties taken together:

1a) along with any two points, the set always contains the whole segment joining them;

1b) the set is bounded;

1c) the set is closed.

We can assign to each convex domain \(\mathfrak{K}\) a \emph{supporting plane function} \(H(u, v, w)\): for arbitrary arguments \(u\), \(v\), \(w\) we define \(H(u, v, w)\) as the maximum of the expression \(ux + vy + wz\) over the set of points \(x\), \(y\), \(z\) of the domain \(\mathfrak{K}\). This domain \(\mathfrak{K}\) is then always completely characterized by all the inequalities
\[\EqKey{en-eq-1578-41}ux + vy + wz \leqq H(u, v, w). \tag{41}\]
For an arbitrary convex region \(\mathfrak{K}\) we have in general the same rules 1., 2., 3. for the supporting plane function \(H(u, v, w)\) as in \Go{en-20-s10}{§ 10} for a convex body, except that in the inequality listed as \Go{en-eq-1554-33}{(33)} we must also allow the sign \(=\). We can therefore assert only the condition
\[\EqKey{en-eq-1578-42}H(u, v, w) + H(-u, -v, -w) \geqq 0, \tag{42}\]
even when \(u,\penalty300  v,\penalty300  w \neq 0,\penalty300  0,\penalty300  0\). This inequality \Go{en-eq-1578-42}{(42)} follows from the fact that the minimum of \(ux + vy + wz\) in \(\mathfrak{K}\) is \(-H(-u, -v, -w)\). Conversely, we now have the theorem:

\NFolio{MK25}{155}An arbitrary function \(H(u, v, w)\) that satisfies, for all arguments, the conditions

1. \(H(u,\penalty300  v,\penalty300  w) + H(-u,\penalty300  -v,\penalty300  -w) \geqq 0\), \(H(0, 0, 0) = 0\),

2. \(H(tu,\penalty300  tv,\penalty300  tw) = tH(u,\penalty300  v,\penalty300  w)\) if \(t > 0\),

3. \(H(u_1,\penalty300  v_1,\penalty300  w_1) + H(u_2,\penalty300  v_2,\penalty300  w_2) \geqq H(u_1 + u_2,\penalty300  v_1 + v_2,\penalty300  w_1 + w_2)\)

\noindent is always the supporting plane function of a definite convex domain.

Indeed, if the sign \(>\) always holds in \Go{en-eq-1578-42}{(42)} when \(u,\penalty300  v,\penalty300  w \neq 0,\penalty300  0,\penalty300  0\), then by \Go{en-20-s10}{§ 10}, \(H(u, v, w)\) is the supporting plane function of a definite convex body. But if we find any system \(u^{*}\), \(v^{*}\), \(w^{*}\) other than \(0, 0, 0\) for which the equation
\[H(u^{*}, v^{*}, w^{*}) + H(-u^{*}, -v^{*}, -w^{*}) = 0\]
holds, then the two conditions
\[-H(-u^{*}, -v^{*}, -w^{*}) \leqq u^{*}x + v^{*}y + w^{*}z \leqq H(u^{*}, v^{*}, w^{*})\]
included among the inequalities \Go{en-eq-1578-41}{(41)} show that the region defined by these inequalities \Go{en-eq-1578-41}{(41)} must in any case lie entirely in the plane
\[u^{*}x + v^{*}y + w^{*}z = H(u^{*}, v^{*}, w^{*}).\]
Now imagine transforming the orthogonal coordinates so that in the new coordinates, for which we use the old symbols again, this plane becomes the \(xy\)-plane; that is, we assume that \(H(0,\penalty300  0,\penalty300  1) = -H(0,\penalty300  0,\penalty300  -1) = 0\). We then have
\[0 = -H(0, 0, -w) \leqq H(u, v, w) - H(u, v, 0) \leqq H(0, 0, w) = 0,\]
so that \(H(u,\penalty300  v,\penalty300  w) = H(u,\penalty300  v,\penalty300  0)\) for all arguments and the system of inequalities \Go{en-eq-1578-41}{(41)} comes down to the system of conditions
\[\EqKey{en-eq-1584-43}z = 0, \quad ux + vy \leqq H(u, v, 0). \tag{43}\]
If then \(H(u,\penalty300  v,\penalty300  0) + H(-u,\penalty300  -v,\penalty300  0) > 0\) always holds when \(u, v \neq 0, 0\), reasoning as in \Go{en-20-s10}{§ 10} shows that the region so defined is an oval in the plane \(z = 0\) with the supporting plane function \(H(u,\penalty300  v,\penalty300  w) = H(u,\penalty300  v,\penalty300  0)\).

If, on the other hand, we find a system \(u, v \neq 0, 0\) for which the sum just mentioned is \(= 0\), we see that the region \Go{en-eq-1584-43}{(43)} lies entirely in a line in the \(xy\)-plane. Allowing a coordinate transformation in the \(xy\)-plane, we assume that
\[H(0, 1, 0) = -H(0, -1, 0) = 0.\]
Then \(H(u,\penalty300  v,\penalty300  0) = H(u,\penalty300  0,\penalty300  0)\) in general, and the region defined by \Go{en-eq-1584-43}{(43)} must lie on the \(x\)-axis. It is a segment on the \NFolio{MK25}{156}\(x\)-axis if \(H(1,\penalty300  0,\penalty300  0) + H(-1,\penalty300  0,\penalty300  0) > 0\). Finally, if this last sum is also \(= 0\), we have \(H(u,\penalty300  v,\penalty300  w) + H(-u,\penalty300  -v,\penalty300  -w) = 0\) throughout, and the region \Go{en-eq-1584-43}{(43)} reduces to a single point.

The meaning of the supporting plane function of a convex domain gives us at once the following fact:

\emph{If \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\) are two convex domains with supporting plane functions \(H\) and \(H^{*}\), then \(\mathfrak{K}\) is contained in \(\mathfrak{K}^{*}\) if and only if, for every system of values \(u\), \(v\), \(w\),}
\[\EqKey{en-eq-1587-44}H(u, v, w) \leqq H^{*}(u, v, w) \tag{44}\]
\emph{always holds.}

We mention here one more way of using several convex domains to define a particular further domain of this kind.

If \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) are a finite list of convex domains with supporting plane functions \(H_1\), \(H_2\), \(\ldots\), \(H_m\), and if, for any arguments \(u\), \(v\), \(w\), \(H(u, v, w)\) is the maximum of the values
\[H_1(u, v, w), \quad H_2(u, v, w), \quad \ldots, \quad H_m(u, v, w), \tag{45}\]
then \(H(u, v, w)\) is again always the supporting plane function of a certain convex domain. This new domain, which we will denote by \((\mathfrak{K}_1,\penalty300  \mathfrak{K}_2,\penalty300  \ldots,\penalty300  \mathfrak{K}_m)\), contains each of the domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) in its entirety and is itself always contained in every other convex domain that contains all of \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\).

Indeed, the corresponding rules for the function \(H(u, v, w)\) follow from rules 1. and 2. for the \(m\) individual functions \(H_1\), \(H_2\), \(\ldots\), \(H_m\). Further, if \(u_1\), \(v_1\), \(w_1\) and \(u_2\), \(v_2\), \(w_2\) are two arbitrary systems of values, and \(j\) is an index from the list \(1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) for which \(H_j(u_1 + u_2, v_1 + v_2, w_1 + w_2)\) is as large as possible, then we have
\[\begin{aligned} H(u_1 + u_2, v_1 + v_2, w_1 + w_2) &= H_j(u_1 + u_2, v_1 + v_2, w_1 + w_2) \\ &\leqq H_j(u_1, v_1, w_1) + H_j(u_2, v_2, w_2) \leqq H(u_1, v_1, w_1) + H(u_2, v_2, w_2), \end{aligned}\]
so rule 3. also holds for \(H(u, v, w)\), and this function is the supporting plane function of a definite convex domain \(\mathfrak{K}\). Now since for \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) we always have \(H(u,\penalty300  v,\penalty300  w) \geqq H_i(u,\penalty300  v,\penalty300  w)\), this domain \(\mathfrak{K}\) contains each of the domains \(\mathfrak{K}_i\). If, on the other hand, \(\mathfrak{K}^{*}\) is an arbitrary convex domain that contains all \(m\) domains \(\mathfrak{K}_i\), and \(H^{*}\) is the supporting plane function of \(\mathfrak{K}^{*}\), then for every system \(u\), \(v\), \(w\) we must always have \(H^{*}(u,\penalty300  v,\penalty300  w) \geqq H_i(u,\penalty300  v,\penalty300  w)\) for all indices \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\), and hence \(H^{*}(u,\penalty300  v,\penalty300  w) \geqq H(u,\penalty300  v,\penalty300  w)\). It follows that \(\mathfrak{K}^{*}\) always contains the domain \(\mathfrak{K} = (\mathfrak{K}_1,\penalty300  \mathfrak{K}_2,\penalty300  \ldots,\penalty300  \mathfrak{K}_m)\).

The following theorem gives a dual counterpart to the fact just established:

\NFolio{MK25}{157}If \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) are a list of convex bodies, each containing the origin in its interior, with distance functions \(f_1\), \(f_2\), \(\ldots\), \(f_m\), and if for any system \(x\), \(y\), \(z\) the value of \(f(x, y, z)\) is the maximum of the \(m\) values
\[f_1(x, y, z), \quad f_2(x, y, z), \quad \ldots, \quad f_m(x, y, z),\]
then \(f(x, y, z)\) is again the distance function of a definite convex body with the origin in its interior, and this new convex body consists of exactly those points common to all \(m\) bodies \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\).

\Head{\SecKey{20-s12}\HeadMark{20-h1593}{§ 12. The Extreme Points of a Convex Domain}§ 12. The Extreme Points of a Convex Domain.}
Let \(\mathfrak{K}\), with supporting plane function \(H\), be an arbitrary convex domain (thus a convex body, an oval, a segment, or a point). We call a point \(\mathfrak{p}\) in \(\mathfrak{K}\) an \emph{extreme point} of \(\mathfrak{K}\) if \(\mathfrak{p}\) does not occur as an internal point of any segment lying entirely in \(\mathfrak{K}\); that is, if we cannot find two distinct points \(\mathfrak{p}_1\), \(\mathfrak{p}_2\) in \(\mathfrak{K}\) and a value \(t > 0\) and \(< 1\) such that \(\mathfrak{p} = (1 - t)\mathfrak{p}_1 + t\mathfrak{p}_2\).

We see at once that an interior point of a convex body, an internal point of an oval in the plane of the oval, or a point of a segment other than its endpoints is never an extreme point of the convex domain in question.

Now suppose \(\mathfrak{p}\) is an extreme point of \(\mathfrak{K}\). If \(\mathfrak{K}\) has interior points, that is, if \(\mathfrak{K}\) is a convex body, then \(\mathfrak{p}\) is certainly not an interior point of \(\mathfrak{K}\). Thus, whatever kind of convex domain \(\mathfrak{K}\) may be, \(\mathfrak{p}\) in any case belongs to the boundary of \(\mathfrak{K}\), and we can therefore construct at least one supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\). We denote this supporting plane by \(\{\mathfrak{F}\}\) and let \((\alpha, \beta, \gamma)\) be its (outward) normal.

Now let \(\mathfrak{F}\) be the entire set of points that \(\mathfrak{K}\) has in this plane \(\{\mathfrak{F}\}\), including in particular the point \(\mathfrak{p}\). This planar domain \(\mathfrak{F}\) inherits from \(\mathfrak{K}\) the property of being a convex domain, and \(\mathfrak{F}\) will be either an oval, a segment, or a single point in the plane \(\{\mathfrak{F}\}\).

If \(\mathfrak{F}\) is an oval, then \(\mathfrak{p}\) cannot be an internal point of this oval but must belong to its boundary. Thus, whatever kind of region \(\mathfrak{F}\) is, we can in every case construct in the plane \(\{\mathfrak{F}\}\) at least one supporting line of \(\mathfrak{F}\) through \(\mathfrak{p}\). We denote this supporting line by \(\{\mathfrak{L}\}\) and let \((\alpha', \beta', \gamma')\) be its (outward) normal in the plane \(\{\mathfrak{F}\}\).

\NFolio{MK25}{158}Further, let \(\mathfrak{L}\) be the set of points that \(\mathfrak{F}\) has in this line \(\{\mathfrak{L}\}\), including in particular the point \(\mathfrak{p}\). The property of being a convex domain passes from \(\mathfrak{F}\) to \(\mathfrak{L}\) in turn, so \(\mathfrak{L}\) will be either a segment or a point. In the first case \(\mathfrak{p}\) must be an endpoint of that segment; in the second \(\mathfrak{L}\) must reduce to \(\mathfrak{p}\). Finally, of the two directions in the line \(\{\mathfrak{L}\}\), let \((\alpha'', \beta'', \gamma'')\) be the one that leads from the point \(\mathfrak{p}\) away from the segment \(\mathfrak{L}\) in the first case, and either of the two directions in the second. The three directions \((\alpha, \beta, \gamma)\), \((\alpha', \beta', \gamma')\), \((\alpha'', \beta'', \gamma'')\) are perpendicular to one another, so that in the way described here at least one orthogonal substitution corresponds to each extreme point of \(\mathfrak{K}\).

Conversely, it is clear that to any linear substitution, and in particular to an orthogonal substitution
\[\xi = \alpha''x + \beta''y + \gamma''z, \quad \eta = \alpha'x + \beta'y + \gamma'z, \quad \zeta = \alpha x + \beta y + \gamma z, \tag{S}\]
there always corresponds a definite point in \(\mathfrak{K}\) that, among all the points of \(\mathfrak{K}\), has first as large a value of \(\zeta\) as possible, then as large a value of \(\eta\) as possible, and then as large a value of \(\xi\) as possible. This point \(\mathfrak{p}\) is then always an extreme point of \(\mathfrak{K}\). For if \(\mathfrak{p}\) lay on a segment \(\mathfrak{p}_1\mathfrak{p}_2\), where \(\mathfrak{p}_1\) and \(\mathfrak{p}_2\) were two points of \(\mathfrak{K}\) distinct from \(\mathfrak{p}\), then first of all \(\zeta\) could not be greater for either \(\mathfrak{p}_1\) or \(\mathfrak{p}_2\) than it is for \(\mathfrak{p}\), and would therefore have to have the same value for both as for \(\mathfrak{p}\). Then \(\eta\), and finally \(\xi\) as well, would have to have the same values for \(\mathfrak{p}_1\) and \(\mathfrak{p}_2\) as for \(\mathfrak{p}\), which is impossible. We call the point \(\mathfrak{p}\) in question the extreme point of \(\mathfrak{K}\) corresponding to substitution (S). Let us now see how this extreme point of \(\mathfrak{K}\) corresponding to (S) can be characterized by the supporting plane function \(H(u, v, w)\) of the domain \(\mathfrak{K}\).

If we think of the orthogonal coordinate transformation (S) as having been carried out from the outset, we can assume for simplicity that we are dealing specifically with the extreme point that corresponds to the original coordinates, that is, to the substitution
\[\EqKey{en-eq-1601-46}\xi = x, \quad \eta = y, \quad \zeta = z. \tag{46}\]
Then we must first take the direction of the positive \(z\)-axis for \((\alpha, \beta, \gamma)\), and hence take \(\{\mathfrak{F}\}\) to mean the supporting plane \(z = H(0, 0, 1)\) of \(\mathfrak{K}\). Let us now find the region \(\mathfrak{F}\) of points of \(\mathfrak{K}\) in this plane.

By the discussion in \Go{en-20-s8}{§ 8} and \Go{en-20-s11}{§ 11}, the points \(x\), \(y\), \(z\) in this plane that belong to \(\mathfrak{K}\) are all those whose coordinates \(x\), \(y\) are such that for arbitrary values \(u\), \(v\), \(w\),
\[ux + vy \leqq H(u, v, w) - wH(0, 0, 1)\]
\NFolio{MK25}{159}always holds. For brevity we set
\[H(u, v, w) - wH(0, 0, 1) = H'(u, v, w); \tag{47}\]
the function \(H'\) then satisfies conditions 1., 2., 3. in \Go{en-20-s11}{§ 11} just as \(H\) does. Now \(H'(0, 0, 1) = 0\) and \(H'(0, 0, -1) \geqq 0\), so in general
\[H'(0, 0, t) = 0, \quad H'(0, 0, -t) \geqq 0\]
whenever \(t > 0\). It now follows from
\[H'(u, v, w_0) + H'(0, 0, w - w_0) \geqq H'(u, v, w)\]
that whenever \(w > w_0\) we have \(H'(u,\penalty300  v,\penalty300  w_0) \geqq H'(u,\penalty300  v,\penalty300  w)\). Thus the function \(H'(u, v, w)\) never increases as \(w\) increases for fixed \(u\), \(v\). On the other hand, we always have
\[\begin{gathered} H'(u, v, w) + H'(-u, -v, 0) \geqq H'(0, 0, w) \geqq 0, \\ H'(u, v, w) \geqq -H'(-u, -v, 0), \end{gathered}\]
so for fixed values \(u\), \(v\), \(H'(u, v, w)\) cannot fall below a definite bound. Hence for fixed values \(u\), \(v\), as \(w\) increases without bound, the function \(H'(u, v, w)\) never increases and converges to a finite greatest lower bound (which it may already attain from some finite value \(w\) onward); we will denote this bound \(H'(u, v, +\infty)\) simply by \(H'(u, v)\). The properties of the function \(H'(u, v, w)\) give the following facts about the function \(H'(u, v)\):
\[H'(u, v) + H'(-u, -v) \geqq 0, \quad H'(0, 0) = 0; \tag*{1.}\]
\[\EqKey{en-eq-1602-2}H'(tu, tv) = tH'(u, v), \text{ if } t > 0 \text{ holds}; \tag*{2.}\]
\[H'(u_1, v_1) + H'(u_2, v_2) \geqq H'(u_1 + u_2, v_1 + v_2). \tag*{3.}\]
The points \(x\), \(y\), \(z\) of the domain \(\mathfrak{F}\) are now completely characterized by \(z = H(0, 0, 1)\) and the inequalities
\[ux + vy \leqq H'(u, v) \tag{48}\]
for all possible systems of values \(u\), \(v\).

Next we must take the direction of the positive \(y\)-axis for \((\alpha', \beta', \gamma')\) and take \(\{\mathfrak{L}\}\) to mean the supporting line \(y = H'(0, 1)\) of \(\mathfrak{F}\) in the plane \(\{\mathfrak{F}\}\). By reasoning just as before, we see that for fixed \(u\), as \(v\) increases without bound, the function
\[H'(u, v) - vH'(0, 1) = H''(u, v) \tag{49}\]
never increases and converges to a finite greatest lower bound \(H''(u, +\infty)\), which we denote simply by \(H''(u)\). We then have
\[H''(0) = 0; \quad H''(tu) = tH''(u), \text{ if } t > 0 \text{ holds}; \quad H''(1) + H''(-1) \geqq 0;\]
\NFolio{MK25}{160}and we find that the region \(\mathfrak{L}\) of points of \(\mathfrak{F}\) in the line \(\{\mathfrak{L}\}\) is determined by
\[z = H(0, 0, 1), \quad y = H'(0, 1), \quad -H''(-1) \leqq x \leqq H''(1). \tag{50}\]

Finally, \((\alpha'', \beta'', \gamma'')\) is to be the direction of the positive \(x\)-axis, and the extreme point \(\mathfrak{p}\) of \(\mathfrak{K}\) corresponding to substitution \Go{en-eq-1601-46}{(46)} is completely characterized by the coordinate values
\[z = H(0, 0, 1), \quad y = H'(0, 1), \quad x = H''(1). \tag{51}\]

To each convex domain \(\mathfrak{K}\) there correspond, in the way described here, certain domains \(\mathfrak{F}\) and \(\mathfrak{L}\) in planes and lines and certain extreme points \(\mathfrak{p}\). The domain \(\mathfrak{K}\) then consists 1) of its interior points, if \(\mathfrak{K}\) is a convex body, 2) of the internal points of the domains \(\mathfrak{F}\) that are ovals, 3) of the internal points of the domains \(\mathfrak{L}\) that are segments, and finally 4) of the extreme points \(\mathfrak{p}\).

If \(\mathfrak{K}\) is a convex body and \(\mathfrak{p}\) is an arbitrary extreme point of \(\mathfrak{K}\), we find the interior points of \(\mathfrak{K}\) lying on the segments from \(\mathfrak{p}\) to the other points of the boundary of \(\mathfrak{K}\). If \(\mathfrak{F}\) is an oval and \(\mathfrak{p}\) is an arbitrary extreme point of \(\mathfrak{F}\), the internal points of \(\mathfrak{F}\) lie on the segments from \(\mathfrak{p}\) to the other points of the boundary of \(\mathfrak{F}\). If \(\mathfrak{L}\) is a segment, its endpoints are its extreme points.

Looking over these facts, we see that an arbitrary point in a convex domain \(\mathfrak{K}\) is always either itself an extreme point of \(\mathfrak{K}\) or belongs to a segment, a triangle, or a tetrahedron whose two, three, or four vertices are all extreme points of \(\mathfrak{K}\).

In this way a convex domain \(\mathfrak{K}\) is completely determined by the totality of its extreme points, as the smallest convex domain that contains them all. Thus, by the definitions in \Go{en-20-s4}{§ 4}, \emph{a convex domain with a finite number of extreme points} is always either a polyhedron, a polygon, a segment, or a point. Conversely, by a remark in \Go{en-20-s4}{§ 4}, only the vertices of the regions just named are extreme points, and so there are indeed only finitely many extreme points in each case.

We prove one more theorem:

If \(\mathfrak{K}\) is a convex body with the origin \(\mathfrak{o}\) in its interior and \(\varepsilon\) is an arbitrary positive quantity, we can always find a polyhedron \(\mathfrak{Q}\) all of whose vertices are extreme points of \(\mathfrak{K}\), and which is therefore contained entirely in \(\mathfrak{K}\), while on the other hand the polyhedron \((1 + \varepsilon)\mathfrak{Q}\) contains the whole body \(\mathfrak{K}\).

\NFolio{MK25}{161}Indeed, by \Go{en-20-s5}{§ 5} we first choose a polyhedron \(\mathfrak{Q}^{*}\) in any way such that \(\mathfrak{Q}^{*}\) is contained in \(\mathfrak{K}\) and \(\mathfrak{K}\) in \((1 + \varepsilon)\mathfrak{Q}^{*}\). Every individual vertex \(\mathfrak{q}^{*}\) of \(\mathfrak{Q}^{*}\), if it is not itself an extreme point, can be represented as a point of a segment, a triangle, or a tetrahedron whose two, three, or four vertices are extreme points of \(\mathfrak{K}\). Now let \(\mathfrak{Q}\) be the smallest convex domain containing all the distinct extreme points of \(\mathfrak{K}\) used in this way. This domain \(\mathfrak{Q}\), which of course does not lie entirely in a plane, is a polyhedron with these extreme points of \(\mathfrak{K}\) as its vertices. Now \(\mathfrak{Q}\) contains every vertex of \(\mathfrak{Q}^{*}\), and hence the whole polyhedron \(\mathfrak{Q}^{*}\), so \((1 + \varepsilon)\mathfrak{Q}\) will contain the polyhedron \((1 + \varepsilon)\mathfrak{Q}^{*}\) and thus the body \(\mathfrak{K}\). The polyhedron \(\mathfrak{Q}\) thus meets all the requirements of the theorem above.

\Head{\SecKey{20-s13}\HeadMark{20-h1612}{§ 13. Projection Space of a Convex Body from a Point on Its Boundary. Extreme Supporting Planes}§ 13. Projection Space of a Convex Body from a Point on Its Boundary. Extreme Supporting Planes.}
We now add a few remarks on how a convex body behaves in the neighborhood of a point on its boundary. Let \(\mathfrak{K}\) be a convex body with supporting plane function \(H(u, v, w)\), and let \(\mathfrak{p}\), with coordinates \(x_0\), \(y_0\), \(z_0\), be an arbitrary point on its boundary. Imagine drawing every ray from \(\mathfrak{p}\) that passes through interior points of \(\mathfrak{K}\). Let \(\mathfrak{R}'\) denote the entire set of points on all these rays, excluding the point \(\mathfrak{p}\) itself. Since we can draw a ball about every interior point of \(\mathfrak{K}\) consisting solely of interior points of \(\mathfrak{K}\), the set \(\mathfrak{R}'\) obviously has only interior points and thus contains no point of its boundary. Next let \(\mathfrak{R}\) be the closed set consisting of \(\mathfrak{R}'\) and the whole boundary of \(\mathfrak{R}'\); we call this set \(\mathfrak{R}\) the \emph{projection space} of the body \(\mathfrak{K}\) from \(\mathfrak{p}\). Further, imagine a ball of radius 1 centered at \(\mathfrak{p}\), and let the domain \(\mathrm{P}\) that \(\mathfrak{R}\) has in common with this ball be called the \emph{projection sector} of the body \(\mathfrak{K}\) from \(\mathfrak{p}\).

If \(\mathfrak{r}_1'\) and \(\mathfrak{r}_2'\) are two points of \(\mathfrak{R}'\) on two different rays from \(\mathfrak{p}\), we can choose on these rays two interior points \(\mathfrak{q}_1\) and \(\mathfrak{q}_2\) of \(\mathfrak{K}\). Every point of the segment \(\mathfrak{q}_1\mathfrak{q}_2\) is then also an interior point of \(\mathfrak{K}\), and so every point of the segment \(\mathfrak{r}_1'\mathfrak{r}_2'\) again belongs to \(\mathfrak{R}'\). Thus the set \(\mathfrak{R}'\) has property 1a) of a convex domain.

For every point \(\mathfrak{r}\) of \(\mathfrak{R}\), if it does not belong to \(\mathfrak{R}'\), there are points \(\mathfrak{r}'\) in \(\mathfrak{R}'\) at arbitrarily small distances from it. If \(\mathfrak{r}_1\), \(\mathfrak{r}_2\) are two \NFolio{MK25}{162}points of \(\mathfrak{R}\), we can therefore choose two points \(\mathfrak{r}_1'\), \(\mathfrak{r}_2'\) in \(\mathfrak{R}'\) such that the distances \(\mathfrak{r}_1\mathfrak{r}_1'\), \(\mathfrak{r}_2\mathfrak{r}_2'\) are less than an arbitrarily small quantity. Since the segment \(\mathfrak{r}_1'\mathfrak{r}_2'\) lies entirely in \(\mathfrak{R}'\), there is therefore a point of \(\mathfrak{R}'\) in every neighborhood of each point of the segment \(\mathfrak{r}_1\mathfrak{r}_2\). So every point of this segment is either a point of \(\mathfrak{R}'\) or at least a point of accumulation of \(\mathfrak{R}'\), and hence always belongs to \(\mathfrak{R}\). Thus the set \(\mathfrak{R}\) too has property 1a) of a convex domain; it consists entirely of rays from \(\mathfrak{p}\). The space \(\mathfrak{R}\) also has property 1c) of a convex domain, that it is closed, and it contains the whole body \(\mathfrak{K}\), since every point of the boundary of \(\mathfrak{K}\) is a point of accumulation of interior points of \(\mathfrak{K}\).

The set \(\mathfrak{R}'\) now consists of exactly all the interior points of \(\mathfrak{R}\). For if \(\mathfrak{r}\) is any interior point of \(\mathfrak{R}\), we can choose four noncoplanar points \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\), \(\mathfrak{r}_4\) of \(\mathfrak{R}\) so that \(\mathfrak{r}\) lies in the interior of the tetrahedron \((\mathfrak{r}_1,\penalty300  \mathfrak{r}_2,\penalty300  \mathfrak{r}_3,\penalty300  \mathfrak{r}_4)\). Further, we can find a point of \(\mathfrak{R}'\) arbitrarily close to each of these points, and can therefore choose four points \(\mathfrak{r}_1'\), \(\mathfrak{r}_2'\), \(\mathfrak{r}_3'\), \(\mathfrak{r}_4'\) from \(\mathfrak{R}'\) so that \(\mathfrak{r}\) belongs to the domain \((\mathfrak{r}_1',\penalty300  \mathfrak{r}_2',\penalty300  \mathfrak{r}_3',\penalty300  \mathfrak{r}_4')\). But then, by what we have just shown, \(\mathfrak{r}\) itself belongs to \(\mathfrak{R}'\). On the other hand, as we have already seen, \(\mathfrak{R}'\) cannot contain any point of the boundary of \(\mathfrak{R}\).

Properties 1a), 1c), \Go{en-eq-1602-2}{2)} of a convex body carry over at once from the projection space \(\mathfrak{R}\) to the projection sector \(\mathrm{P}\); the latter also has property 1b) of a convex domain, that it is bounded, and is thus indeed a convex body. Now by \Go{en-20-s8}{§ 8} a convex body is completely determined by the conditions of its supporting planes. In fact, the discussion there at \Go{en-eq-1527-21}{(21)} shows that to characterize the body we do not necessarily need all its supporting planes: the conditions of any set of these planes are quite enough if the planes in that set between them already contain each and every point of the boundary of \(\mathfrak{K}\). Now the projection sector \(\mathrm{P}\) is made up entirely of radii of the ball
\[\EqKey{en-eq-1617-52}(x - x_0)^2 + (y - y_0)^2 + (z - z_0)^2 \leqq 1. \tag{52}\]
Through the endpoint of each such radius there passes a tangent plane to this ball, which is at the same time a supporting plane of \(\mathrm{P}\). But if \(\mathfrak{r}\) is an intermediate point of such a radius and belongs to the boundary of \(\mathrm{P}\), a supporting plane of \(\mathrm{P}\) through \(\mathfrak{r}\) cannot separate points of that radius and must therefore pass through \(\mathfrak{p}\). It is thus a supporting plane through \(\mathfrak{p}\) of \(\mathrm{P}\), then also of \(\mathfrak{R}\), and finally of \(\mathfrak{K}\) itself. On the other hand, every supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) has the space \(\mathfrak{R}'\) entirely on \NFolio{MK25}{163}one side, and hence is also a supporting plane of \(\mathfrak{R}\) and of \(\mathrm{P}\) through \(\mathfrak{p}\).

Accordingly, the projection sector \(\mathrm{P}\) will be completely characterized by inequality \Go{en-eq-1617-52}{(52)}, which sums up the conditions of all the supporting planes of this ball, together with the conditions of all the supporting planes
\[\EqKey{en-eq-1618-53}\alpha x + \beta y + \gamma z \leqq H(\alpha, \beta, \gamma) \tag{53}\]
of \(\mathfrak{K}\) that pass through \(\mathfrak{p}\) and thus satisfy the relation
\[\EqKey{en-eq-1618-54}\alpha x_0 + \beta y_0 + \gamma z_0 = H(\alpha, \beta, \gamma). \tag{54}\]
From the way the projection space \(\mathfrak{R}\) and the projection sector \(\mathrm{P}\) determine one another, it follows that the projection space \(\mathfrak{R}\) is already characterized by these last conditions \Go{en-eq-1618-53}{(53)}, \Go{en-eq-1618-54}{(54)} alone, that is, by the conditions of all the supporting planes of \(\mathfrak{K}\) that pass through \(\mathfrak{p}\). Finally, the set \(\mathfrak{R}'\) forms, as we saw, the whole interior of the space \(\mathfrak{R}\).~---

We call two directions independent if they are neither identical nor opposite, and three directions independent if they do not all lie in a single plane. We call a point \(\mathfrak{p}\) on the boundary of \(\mathfrak{K}\) a \emph{face point} of \(\mathfrak{K}\) if only a single supporting plane of \(\mathfrak{K}\) passes through \(\mathfrak{p}\), an \emph{edge point} of \(\mathfrak{K}\) if several supporting planes of \(\mathfrak{K}\) pass through \(\mathfrak{p}\) but their normal directions all lie in a plane, and a \emph{vertex} of \(\mathfrak{K}\) if three supporting planes of \(\mathfrak{K}\) can be drawn through \(\mathfrak{p}\) whose normals do not all lie in a single plane.

If \(\varphi \leqq 0\) holds throughout \(\mathfrak{K}\), where \(\varphi = 0\) is the equation of a plane but not necessarily of a supporting plane of \(\mathfrak{K}\), we will call the region defined by \(\varphi \leqq 0\) a \emph{half-space about} \(\mathfrak{K}\). If in this sense \(\varphi_1 \leqq 0\), \(\varphi_2 \leqq 0\) are two half-spaces about \(\mathfrak{K}\) and \(c_1\), \(c_2\) are two positive constants, then \(\varphi = c_1\varphi_1 + c_2\varphi_2 \leqq 0\) also always holds in \(\mathfrak{K}\), and so this condition \(\varphi \leqq 0\) always represents a half-space about \(\mathfrak{K}\) again. We now call a half-space \(\varphi \leqq 0\) about \(\mathfrak{K}\) an \emph{extreme} half-space about \(\mathfrak{K}\) if it is not possible to choose two \emph{different} half-spaces \(\varphi_1 \leqq 0\), \(\varphi_2 \leqq 0\) about \(\mathfrak{K}\) and two positive constants \(c_1\), \(c_2\) such that \(\varphi = c_1\varphi_1 + c_2\varphi_2\).

For simplicity, let us now take the origin \(\mathfrak{o}\) of coordinates to lie in the interior of \(\mathfrak{K}\), so that we can introduce the polar body \(\mathfrak{H}\) of \(\mathfrak{K}\) as in \Go{en-20-s8}{§ 8}. We then always have \(H(u, v, w) > 0\) when \(u,\penalty300  v,\penalty300  w \neq 0,\penalty300  0,\penalty300  0\). The condition of any half-space containing the origin in its interior can be put in the form
\[\psi = ux + vy + wz - 1 \leqq 0; \tag{55}\]
\NFolio{MK25}{164}such a ``half-space \((u, v, w)\)'' contains the whole body \(\mathfrak{K}\) whenever \(H(u, v, w) \leqq 1\). On the other hand, the polar body \(\mathfrak{H}\) consists of all points with coordinates \(u\), \(v\), \(w\) such that \(H(u, v, w) \leqq 1\), and now the extreme half-spaces \((u, v, w)\) about \(\mathfrak{K}\) clearly correspond exactly to the extreme points \((u, v, w)\) of the body \(\mathfrak{H}\). Since these latter points necessarily belong to the boundary of \(\mathfrak{H}\), so that \(H(u, v, w) = 1\) always holds for them, we see first that the condition of an extreme half-space about \(\mathfrak{K}\) is in any case also the condition for a \emph{supporting plane} of \(\mathfrak{K}\); we call the corresponding supporting planes \emph{extreme} supporting planes of \(\mathfrak{K}\).

The point \(\mathfrak{p}(x_0, y_0, z_0)\) on the boundary of \(\mathfrak{K}\) corresponds by duality to the supporting plane
\[x_0u + y_0v + z_0w - 1 \leqq 0 \tag{56}\]
of \(\mathfrak{H}\). Let us denote the set of points of \(\mathfrak{H}\) in this plane by \(\mathfrak{D}(\mathfrak{p})\); to each supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) with a condition \(u_0x + v_0y + w_0z - 1 \leqq 0\) there corresponds in \(\mathfrak{D}(\mathfrak{p})\) a point \((u_0, v_0, w_0)\). According as \(\mathfrak{p}\) is a face point, an edge point, or a vertex of \(\mathfrak{K}\), \(\mathfrak{D}(\mathfrak{p})\) will be a single point, a segment, or an oval. From the results established above we can now see the following.

Suppose first that \(\mathfrak{p}\) is a \emph{face point} of \(\mathfrak{K}\) and that \(\psi \leqq 0\) is the condition of the only supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) in this case. Then the projection space \(\mathfrak{R}\) of the body \(\mathfrak{K}\) from \(\mathfrak{p}\) is the whole \emph{half-space} \(\psi \leqq 0\).

If, secondly, \(\mathfrak{p}\) is an \emph{edge point} of \(\mathfrak{K}\), then there are two extreme supporting planes of \(\mathfrak{K}\) through \(\mathfrak{p}\), with conditions \(\psi_1 \leqq 0\), \(\psi_2 \leqq 0\), say. These then imply the condition of every other supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) in the form \((1 - t)\psi_1 + t\psi_2 \leqq 0\), \(0 < t < 1\). Here the projection space \(\mathfrak{R}\) of the body \(\mathfrak{K}\) from \(\mathfrak{p}\) is the \emph{wedge} given by the two inequalities \(\psi_1 \leqq 0\), \(\psi_2 \leqq 0\).

We insert here a remark about plane figures. We can carry over the notions introduced here for space and convex bodies to the plane and ovals. If \(\mathfrak{S}\) is an oval in a plane and \(\mathfrak{s}\) is a point on its boundary, we call \(\mathfrak{s}\) a \emph{line point} or a \emph{vertex} of \(\mathfrak{S}\) according as just one supporting line or several supporting lines of \(\mathfrak{S}\) pass through \(\mathfrak{s}\) in the plane of \(\mathfrak{S}\). We then define in the appropriate way the notions of an extreme half-plane about \(\mathfrak{S}\) and an extreme supporting line of \(\mathfrak{S}\), and we see that in the case of a line point \(\mathfrak{s}\), the only supporting line of \(\mathfrak{S}\) through \(\mathfrak{s}\) is an extreme supporting line of \(\mathfrak{S}\); in the case of a vertex \(\mathfrak{s}\), there are two different extreme supporting lines of \(\mathfrak{S}\) through \(\mathfrak{s}\), from which the conditions for all the other supporting lines---the ``vertex supporting lines''---of \(\mathfrak{S}\) through \(\mathfrak{s}\) then follow.

\NFolio{MK25}{165}Thirdly, we now take \(\mathfrak{p}\) to be a \emph{vertex} of \(\mathfrak{K}\), in which case \(\mathfrak{D}(\mathfrak{p})\) is an oval. We call the supporting planes of \(\mathfrak{K}\) through \(\mathfrak{p}\) that correspond to the \emph{internal} points of this oval \emph{vertex supporting planes} of \(\mathfrak{K}\) through \(\mathfrak{p}\). For each internal point \(\mathfrak{d}\) of \(\mathfrak{D}(\mathfrak{p})\) we can choose three noncollinear points \(\mathfrak{d}_1\), \(\mathfrak{d}_2\), \(\mathfrak{d}_3\) in \(\mathfrak{D}(\mathfrak{p})\) so that \(\mathfrak{d}\) lies in the interior of the triangle \((\mathfrak{d}_1, \mathfrak{d}_2, \mathfrak{d}_3)\). The characteristic property of a vertex supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) is therefore that its condition can be put in the form
\[\EqKey{en-eq-1626-57}\varphi = c_1\varphi_1 + c_2\varphi_2 + c_3\varphi_3 \leqq 0, \tag{57}\]
where \(\varphi_1 \leqq 0\), \(\varphi_2 \leqq 0\), \(\varphi_3 \leqq 0\) are the conditions of three supporting planes of \(\mathfrak{K}\) through \(\mathfrak{p}\) with \emph{independent} normal directions, and \(c_1\), \(c_2\), \(c_3\) are positive constants.

Let \Go{en-eq-1626-57}{(57)} represent a vertex supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) in this way. Then \(\varphi_1\), \(\varphi_2\), \(\varphi_3\) are three independent homogeneous linear expressions in \(x - x_0\), \(y - y_0\), \(z - z_0\), so that conversely these differences can be expressed in terms of \(\varphi_1\), \(\varphi_2\), \(\varphi_3\). In the projection space \(\mathfrak{R}\) of the body \(\mathfrak{K}\) from \(\mathfrak{p}\) we certainly have
\[\EqKey{en-eq-1627-58}\varphi_1 \leqq 0, \quad \varphi_2 \leqq 0, \quad \varphi_3 \leqq 0. \tag{58}\]

If we require at the same time that \(\varphi = 0\), then by \Go{en-eq-1626-57}{(57)} we must have \(\varphi_1 = 0\), \(\varphi_2 = 0\), \(\varphi_3 = 0\). Thus the plane \(\varphi = 0\) contains only the point \(\mathfrak{p}\) of the space \(\mathfrak{R}\), whereas everywhere else in \(\mathfrak{R}\) we always have \(\varphi < 0\). If we denote the intersection of \(\mathfrak{R}\) with the plane \(\varphi = -1\) by \(\mathfrak{S}\), then by \Go{en-eq-1626-57}{(57)} and \Go{en-eq-1627-58}{(58)} we have in \(\mathfrak{S}\)
\[-\frac{1}{c_1} \leqq \varphi_1 \leqq 0, \quad -\frac{1}{c_2} \leqq \varphi_2 \leqq 0, \quad -\frac{1}{c_3} \leqq \varphi_3 \leqq 0; \tag{59}\]
hence there are also upper bounds for the absolute values of \(x - x_0\), \(y - y_0\), \(z - z_0\) at the points in \(\mathfrak{S}\). The region \(\mathfrak{S}\) is therefore bounded; the space \(\mathfrak{R}\) is then the cone of all the rays from \(\mathfrak{p}\) through the points of \(\mathfrak{S}\), and certainly contains three noncollinear points. Further, \(\mathfrak{S}\) inherits from \(\mathfrak{R}\) properties 1a) and 1c) of a convex domain and is now an \emph{oval} in the plane \(\varphi = -1\).

Besides the plane \(\varphi = 0\), the supporting planes of \(\mathfrak{R}\) or of \(\mathfrak{K}\) through \(\mathfrak{p}\) are then all the planes through \(\mathfrak{p}\) that meet the plane \(\varphi = -1\) in a line that either does not meet the oval \(\mathfrak{S}\) at all or is a supporting line of \(\mathfrak{S}\). From the corresponding facts about the supporting lines of an oval we see that a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) is an \emph{extreme} supporting plane of \(\mathfrak{K}\) if and only if it passes through an extreme supporting line of \(\mathfrak{S}\) in \(\varphi = -1\). We see further that the vertex supporting planes of \(\mathfrak{K}\) through \(\mathfrak{p}\) are the planes through \(\mathfrak{p}\) that do not meet \(\mathfrak{S}\) at all. If \(\mathfrak{q}\) is a point distinct from \(\mathfrak{p}\) that lies \NFolio{MK25}{166}neither in \(\mathfrak{R}\) nor in the cone symmetric to \(\mathfrak{R}\) about \(\mathfrak{p}\), then obviously infinitely many of these vertex supporting planes still pass through the line \(\mathfrak{p}\mathfrak{q}\).

The projection sector \(\mathrm{P}\) is thus a half-ball in the case of a face point, a wedge sector in the case of an edge point, and a cone sector in the case of a vertex.

By the theorem proved at the end of \Go{en-20-s12}{§ 12}, given an arbitrary positive quantity \(\varepsilon\), we can always find for the body \(\mathfrak{H}\) a polyhedron \(\mathfrak{P}\) whose vertices are all extreme points of \(\mathfrak{H}\) and such that \((1 + \varepsilon)\mathfrak{P}\) contains the whole body \(\mathfrak{H}\). The origin \(\mathfrak{o}\) is then an interior point of \((1 + \varepsilon)\mathfrak{P}\) and hence of \(\mathfrak{P}\) as well. Let \(\mathfrak{Q}\) be the polar body of \(\mathfrak{P}\). Then \(\mathfrak{Q}\) is a polyhedron in which the planes of the individual faces are all extreme supporting planes of \(\mathfrak{K}\), and \(\mathfrak{Q}\) contains the body \(\mathfrak{K}\). On the other hand, the polar body of \((1 + \varepsilon)\mathfrak{P}\) will be the polyhedron \(\frac{1}{1 + \varepsilon}\mathfrak{Q}\) and will be contained entirely in \(\mathfrak{K}\). We thus arrive at the following theorem:

\emph{If \(\mathfrak{K}\) is a convex body with the origin in its interior and \(\varepsilon\) is an arbitrary positive quantity, we can always find a polyhedron \(\mathfrak{Q}\) for which the planes of the faces are all extreme supporting planes of \(\mathfrak{K}\) and such that, on the other hand, \(\mathfrak{Q}\) is contained entirely in \((1 + \varepsilon)\mathfrak{K}\).}

\Head{\SecKey{20-s14}\HeadMark{20-h1633}{§ 14. Tangent Planes}§ 14. Tangent Planes.}
Let \(\mathfrak{K}\) be a convex body, and let
\[\EqKey{en-eq-1634-60}\psi = \alpha x + \beta y + \gamma z - H(\alpha, \beta, \gamma) \leqq 0 \tag{60}\]
be the condition for the supporting plane of \(\mathfrak{K}\) with the arbitrary direction \((\alpha, \beta, \gamma)\) as its (outward) normal. As long as \(d\) is positive and falls short of a certain quantity \((H(\alpha,\penalty300  \beta,\penalty300  \gamma) + H(-\alpha,\penalty300  -\beta,\penalty300  -\gamma))\), the parallel plane \(\psi = -d\) meets the body \(\mathfrak{K}\) without being a supporting plane of it. It therefore passes through interior points of \(\mathfrak{K}\) and has in common with \(\mathfrak{K}\) a plane region that inherits from \(\mathfrak{K}\) the property of being a convex domain and certainly contains three points not on a straight line, so that it is an oval. Let \(\varrho(d)\) be the greatest of the radii of the circles wholly contained in this oval. We call the supporting plane \(\psi \leqq 0\) of \(\mathfrak{K}\) a \emph{tangent plane} to \(\mathfrak{K}\) if the quotient \(\frac{\varrho(d)}{d}\) grows beyond every bound as \(d\) decreases to zero. We can now prove the following fact:

\emph{The extreme supporting planes of \(\mathfrak{K}\), and only these supporting planes, are tangent planes to \(\mathfrak{K}\).}

Let us look at an arbitrary point \(\mathfrak{p}\) on the boundary of \(\mathfrak{K}\). \NFolio{MK25}{167}If, first, \(\mathfrak{p}\) is a \emph{face point} of \(\mathfrak{K}\), then the single supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) that exists in this case is, by \Go{en-20-s13}{§ 13}, an extreme supporting plane of \(\mathfrak{K}\) and, as we will now show, also a tangent plane to \(\mathfrak{K}\) in the sense just defined. If \Go{en-eq-1634-60}{(60)} is the condition for this supporting plane, then the projection space \(\mathfrak{R}\) of the body \(\mathfrak{K}\) from \(\mathfrak{p}\) is here the whole half-space \(\psi \leqq 0\). The parallel plane \(\psi = -1\) therefore lies entirely in the \emph{interior} of this space \(\mathfrak{R}\), and we can choose three interior points \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) of \(\mathfrak{R}\) in this plane \(\psi = -1\) so that the triangle \((\mathfrak{r}_1, \mathfrak{r}_2, \mathfrak{r}_3)\) contains a circle of arbitrarily large radius \(\varrho_0\). We can then find interior points \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\mathfrak{q}_3\) of \(\mathfrak{K}\) on the segments \(\mathfrak{p}\mathfrak{r}_1\), \(\mathfrak{p}\mathfrak{r}_2\), \(\mathfrak{p}\mathfrak{r}_3\); if at these points we have \(\psi = -d_1\), \(-d_2\), \(-d_3\), then for every positive value \(d\) that is \(\leqq d_1\), \(\leqq d_2\), \(\leqq d_3\), all three points
\[(1 - d)\mathfrak{p} + d\mathfrak{r}_1, \quad (1 - d)\mathfrak{p} + d\mathfrak{r}_2, \quad (1 - d)\mathfrak{p} + d\mathfrak{r}_3\]
in the plane \(\psi = -d\), and hence the entire triangle with these points as vertices, belong to the interior of \(\mathfrak{K}\). This triangle, homothetic to the triangle \((\mathfrak{r}_1, \mathfrak{r}_2, \mathfrak{r}_3)\) with center \(\mathfrak{p}\), contains a circle of radius \(d\varrho_0\), so that in this case \(\frac{\varrho(d)}{d} \geqq \varrho_0\). The quotient \(\frac{\varrho(d)}{d}\) must therefore indeed grow beyond every bound as \(d\) decreases to zero.

If, second, \(\mathfrak{p}\) is an \emph{edge point} of \(\mathfrak{K}\), then by \Go{en-20-s13}{§ 13} the projection space \(\mathfrak{R}\) of the body \(\mathfrak{K}\) from \(\mathfrak{p}\) is a wedge formed by two extreme supporting planes \(\psi_1 \leqq 0\), \(\psi_2 \leqq 0\) of \(\mathfrak{K}\). Both of these extreme supporting planes are then tangent planes to \(\mathfrak{K}\). For consider one of these planes, \(\psi_1 = 0\). The wedge \(\mathfrak{R}\) cuts a half-plane out of the plane \(\psi_1 = -1\) parallel to it. We can choose three interior points \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) of \(\mathfrak{R}\) in this half-plane so that the triangle \((\mathfrak{r}_1, \mathfrak{r}_2, \mathfrak{r}_3)\) contains a circle of arbitrarily large radius, and reason just as before to see that \(\psi_1 = 0\) is a tangent plane to \(\mathfrak{K}\). --- It is just as easy to see that the remaining supporting planes of \(\mathfrak{K}\) through \(\mathfrak{p}\), which have only the edge \(\psi_1 = 0\), \(\psi_2 = 0\) in common with the wedge \(\mathfrak{R}\), are \emph{not} tangent planes to \(\mathfrak{K}\).

We can make observations about the line points and vertices of a plane oval analogous to those made here about the face points and edge points of a convex body, and so we arrive at the following theorem: Let \(\mathfrak{S}\) be a plane oval, \(\mathfrak{s}\) a point on its boundary, and \(\mathfrak{s}\mathfrak{t}\) a supporting line of \(\mathfrak{S}\), and let us denote by \(\varrho'(d')\) the length of the chord of \(\mathfrak{S}\) parallel to \(\mathfrak{s}\mathfrak{t}\) at a perpendicular distance \(d'\) from \(\mathfrak{s}\mathfrak{t}\). Then as \(d'\) decreases to zero, the quotient \(\frac{\varrho'(d')}{d'}\) grows beyond every bound or converges \NFolio{MK25}{168}to a finite limit, according as the supporting line \(\mathfrak{s}\mathfrak{t}\) of \(\mathfrak{S}\) is extreme or not.

Finally, let \(\mathfrak{p}\) be a \emph{vertex} of \(\mathfrak{K}\). We again denote by \(\mathfrak{R}\) the projection space of the body \(\mathfrak{K}\) from \(\mathfrak{p}\). Let \(\varphi \leqq 0\) be the condition for any vertex supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\), let \(\mathfrak{S}\) (Fig. 1) be the oval that \(\mathfrak{R}\) cuts out of the plane \(\varphi = -1\), let \(\mathfrak{s}\) be an arbitrary point on the boundary of \(\mathfrak{S}\), and finally let \(\mathfrak{s}\mathfrak{t}\) in \(\varphi = -1\) be an extreme supporting line of \(\mathfrak{S}\) through \(\mathfrak{s}\). The plane through \(\mathfrak{p}\) and \(\mathfrak{s}\mathfrak{t}\) is then an extreme supporting plane and, as we will now show, a tangent plane to \(\mathfrak{K}\). Let \(\psi \leqq 0\) be the condition for this supporting plane in the form \Go{en-eq-1634-60}{(60)}. If we denote by \(\varrho'(d')\) the length of a chord of \(\mathfrak{S}\) parallel to \(\mathfrak{s}\mathfrak{t}\) at a perpendicular distance \(d'\) from \(\mathfrak{s}\mathfrak{t}\) (as long as there is such a chord of \(\mathfrak{S}\)), then \(\frac{\varrho'(d')}{d'}\) grows beyond every bound as \(d'\) decreases to zero. This chord is at a perpendicular distance \(sd'\) from the plane \(\psi = 0\), where \(s\) is the sine of the angle of inclination of the two planes \(\varphi = 0\) and \(\psi = 0\), and so its projection from \(\mathfrak{p}\) onto the plane \(\psi = -1\), at distance 1 from \(\psi = 0\), is a segment of length \(\frac{\varrho'(d')}{sd'}\). The region cut out of \(\psi = -1\) by the cone \(\mathfrak{R}\) thus contains segments of arbitrarily great length parallel to \(\mathfrak{s}\mathfrak{t}\). But secondly, if \(\mathfrak{r}\) is any point in this region, the region contains the entire infinite ray from \(\mathfrak{r}\) parallel to the direction from \(\mathfrak{p}\) to \(\mathfrak{s}\). Given these two facts, it is plainly possible to choose three interior points \(\mathfrak{r}_1\), \(\mathfrak{r}_2\), \(\mathfrak{r}_3\) of \(\mathfrak{R}\) in this region so that the triangle \((\mathfrak{r}_1, \mathfrak{r}_2, \mathfrak{r}_3)\) contains a circle of arbitrarily large radius. It then follows, as above, that \(\psi = 0\) is a tangent plane to \(\mathfrak{K}\). --- By similar reasoning we see that no vertex supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\), and no plane through \(\mathfrak{p}\) that passes through a vertex \(\mathfrak{s}\) of \(\mathfrak{S}\) and a vertex supporting line \(\mathfrak{s}\mathfrak{t}\) of \(\mathfrak{S}\), is ever a tangent plane to \(\mathfrak{K}\).

\Figs{\OneFig{MK25_168.1}{1}}
\Head{\SecKey{20-s15}\HeadMark{20-h1641}{§ 15. Normal Sector at a Vertex}§ 15. Normal Sector at a Vertex.}
We will always denote the ball \(x^2 + y^2 + z^2 \leqq 1\) with center \(\mathfrak{o}\) and radius 1 by \(\mathfrak{G}\), and its boundary surface by \(\mathfrak{E}\).

Let \(\mathfrak{K}\) now be an arbitrary convex domain, and let \(\mathfrak{p}\), with coordinates \(x_0\), \(y_0\), \(z_0\), be a \emph{vertex} of \(\mathfrak{K}\). We defined the notion of a vertex in \Go{en-20-s13}{§ 13} for convex bodies and for ovals; for a segment we also call its endpoints its \NFolio{MK25}{169}vertices, and for a domain consisting of a single point we also call this point a vertex of the domain. In all cases a vertex \(\mathfrak{p}\) of a convex domain \(\mathfrak{K}\) is then characterized by the fact that three supporting planes of \(\mathfrak{K}\) with independent normal directions pass through it. By \emph{vertex supporting planes} of \(\mathfrak{K}\) through \(\mathfrak{p}\) we mean all those supporting planes of \(\mathfrak{K}\) through \(\mathfrak{p}\) whose condition can in some way be put in a form \(c_1\varphi_1 + c_2\varphi_2 + c_3\varphi_3 \leqq 0\), where \(\varphi_1 \leqq 0\), \(\varphi_2 \leqq 0\), \(\varphi_3 \leqq 0\) are the conditions for three supporting planes of \(\mathfrak{K}\) with independent normal directions and \(c_1\), \(c_2\), \(c_3\) are positive constants. The following property is then also characteristic of these vertex supporting planes: If \((\alpha_0, \beta_0, \gamma_0)\) is the normal of a vertex supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\), then every direction \((\alpha, \beta, \gamma)\) for which the absolute values \(|\alpha - \alpha_0|\), \(|\beta - \beta_0|\), \(|\gamma - \gamma_0|\) stay below a certain positive quantity is also always the normal of a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\).

For each condition
\[u(x - x_0) + v(y - y_0) + w(z - z_0) \leqq 0\]
for a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\), let us take the point with coordinates \(u\), \(v\), \(w\), and let us add the origin \(u = 0\), \(v = 0\), \(w = 0\). The resulting point set, made up entirely of rays from \(\mathfrak{o}\), is then closed, has property 1a) of a convex domain, and contains the origin \(\mathfrak{o}\) together with three points that do not lie in a plane with it. These properties 1c), 1a), \Go{en-eq-1602-2}{2)} of a convex body carry over to the region that this point set has in common with the ball \(\mathfrak{G}\) and that we denote by \(\mathrm{N}(\mathfrak{p})\). This region \(\mathrm{N}(\mathfrak{p})\) is also bounded, and so it is indeed a convex body. This body \(\mathrm{N}(\mathfrak{p})\) consists of all the radii of the ball \(\mathfrak{G}\) from \(\mathfrak{o}\) to \emph{those} points \((\alpha, \beta, \gamma)\) on \(\mathfrak{E}\) that also represent outward normals to supporting planes of \(\mathfrak{K}\) through \(\mathfrak{p}\), and so we will call \(\mathrm{N}(\mathfrak{p})\) the \emph{normal sector} at the vertex \(\mathfrak{p}\) of \(\mathfrak{K}\).

If \(\mathrm{N}(\mathfrak{p})\) contains the point \(\mathfrak{o}\) as an interior point, then \(\mathrm{N}(\mathfrak{p})\) must coincide with the whole ball \(\mathfrak{G}\), and so every supporting plane of \(\mathfrak{K}\) must pass through \(\mathfrak{p}\). This happens only when the domain \(\mathfrak{K}\) consists of the single point \(\mathfrak{p}\). In every other case \(\mathfrak{o}\) must be a point on the boundary of \(\mathrm{N}(\mathfrak{p})\), and the body \(\mathrm{N}(\mathfrak{p})\) is at the same time its own projection sector from \(\mathfrak{o}\).

If \(\mathfrak{K}\) is a convex body and \((\alpha, \beta, \gamma)\) is the (outward) normal of a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\), then the supporting plane of \(\mathfrak{K}\) with the (outward) normal \((-\alpha, -\beta, -\gamma)\) certainly does not pass through \(\mathfrak{p}\). In this case, then, the sector \(\mathrm{N}(\mathfrak{p})\) cannot contain two radii from \(\mathfrak{o}\) in opposite directions. \NFolio{MK25}{170}The point \(\mathfrak{o}\) is therefore in this case a vertex of \(\mathrm{N}(\mathfrak{p})\), and \(\mathrm{N}(\mathfrak{p})\) is a conical sector. If, then, \((-\alpha^{*}, -\beta^{*}, -\gamma^{*})\) is the normal of a vertex supporting plane of \(\mathrm{N}(\mathfrak{p})\) through \(\mathfrak{o}\), then for every normal \((\alpha, \beta, \gamma)\) of a supporting plane of \(\mathfrak{K}\) through \(\mathfrak{p}\) we always have the relation
\[\alpha\alpha^{*} + \beta\beta^{*} + \gamma\gamma^{*} > 0. \tag{61}\]

If \(\mathfrak{K}\) is an oval, then the plane of the oval, and only this plane, is a supporting plane of \(\mathfrak{K}\) with two opposite (outward) normals at once. In that case \(\mathrm{N}(\mathfrak{p})\) contains a single diameter of the ball \(\mathfrak{G}\), the point \(\mathfrak{o}\) is an edge point of \(\mathrm{N}(\mathfrak{p})\), and \(\mathrm{N}(\mathfrak{p})\) is a wedge sector of the ball \(\mathfrak{G}\).

Finally, if \(\mathfrak{K}\) is a segment, then \(\mathrm{N}(\mathfrak{p})\) certainly contains two distinct diameters of \(\mathfrak{G}\), and \(\mathfrak{o}\) is a face point of \(\mathrm{N}(\mathfrak{p})\), so that \(\mathrm{N}(\mathfrak{p})\) is a hemisphere of \(\mathfrak{G}\).

The \emph{interior} radii of \(\mathrm{N}(\mathfrak{p})\), that is, those that pass from \(\mathfrak{o}\) into the interior of \(\mathrm{N}(\mathfrak{p})\), correspond to the normals \((\alpha, \beta, \gamma)\) of the \emph{vertex supporting planes} of \(\mathfrak{K}\) through \(\mathfrak{p}\). Since such a vertex supporting plane contains only the point \(\mathfrak{p}\) of \(\mathfrak{K}\), it can never pass through a second vertex of \(\mathfrak{K}\). Thus if the convex domain \(\mathfrak{K}\) has distinct vertices, the normal sectors at these vertices must have no interior points in common with one another. Now they are all parts of the ball \(\mathfrak{G}\), whose volume is finite, \(= \frac{4\pi}{3}\). So even when the number of vertices of \(\mathfrak{K}\) is infinite, for any given positive quantity there can be only finitely many vertices at which the volume of the corresponding normal sector exceeds it. We can therefore always arrange all the vertices of a convex domain in a countable sequence according to the volumes of their normal sectors.

If \(\mathfrak{K}\) is a convex domain with a finite number of extreme points, that is, a polyhedron, a polygon, a segment, or a point, then all extreme points of \(\mathfrak{K}\) are also vertices of \(\mathfrak{K}\). Every supporting plane of \(\mathfrak{K}\) therefore passes through at least one vertex of \(\mathfrak{K}\), and consequently every radius of \(\mathfrak{G}\) belongs to the normal sector of at least one vertex of \(\mathfrak{K}\). Thus the normal sectors at all the vertices of \(\mathfrak{K}\) fill the entire ball \(\mathfrak{G}\), and the sum of their volumes is exactly \(= \frac{4\pi}{3}\).

\NFolio{MK25}{171}\Head{\SecKey{20-s16}\HeadMark{20-h1651}{§ 16. Normal Sector at an Exterior Point of a Convex Body. Cap Bodies}§ 16. Normal Sector at an Exterior Point of a Convex Body. Cap Bodies.}
Let \(\mathfrak{K}\) now be a convex body, and let \(\mathfrak{p}\), with coordinates \(x_0\), \(y_0\), \(z_0\), be an arbitrary point outside \(\mathfrak{K}\). Let \(H(u, v, w)\) be the supporting plane function of \(\mathfrak{K}\); that of the point \(\mathfrak{p}\) is
\[H_0(u, v, w) = ux_0 + vy_0 + wz_0. \tag{62}\]
If in each case we denote the maximum of the two values \(H(u, v, w)\) and \(H_0(u, v, w)\) by \(H^{*}(u, v, w)\), then \(H^{*}(u, v, w)\) is, by \Go{en-20-s11}{§ 11}, the supporting plane function of the smallest convex body \((\mathfrak{p}, \mathfrak{K})\) that contains both the body \(\mathfrak{K}\) and the point \(\mathfrak{p}\). Let us call the set of all points that this body \((\mathfrak{p}, \mathfrak{K})\) contains apart from the points of \(\mathfrak{K}\) the \emph{cap} of \(\mathfrak{p}\) on \(\mathfrak{K}\).

We will denote by \(\mathfrak{K}^{*}\) the point set made up of all the segments \(\mathfrak{p}\mathfrak{k}\) from \(\mathfrak{p}\) to the various points \(\mathfrak{k}\) of the body \(\mathfrak{K}\). We now establish, first of all, that the body \((\mathfrak{p}, \mathfrak{K})\) coincides exactly with this point set \(\mathfrak{K}^{*}\). Indeed, to begin with, as a convex domain \((\mathfrak{p}, \mathfrak{K})\) contains each of those segments \(\mathfrak{p}\mathfrak{k}\) and hence the entire set \(\mathfrak{K}^{*}\).

But this set \(\mathfrak{K}^{*}\) already forms a convex domain on its own. It obviously has property 1a) of a convex domain because the body \(\mathfrak{K}\) has this property; second, like \(\mathfrak{K}\) and \(\mathfrak{p}\), it is bounded. Third, it is also a closed point set. For if a point \(\mathfrak{r}\) in space is a point of accumulation of infinitely many points of the form \((1 - t)\mathfrak{p} + t\mathfrak{k}\), where in each case \(\mathfrak{k}\) is a point of \(\mathfrak{K}\) and \(t\) a value \(\geqq 0\) and \(\leqq 1\), we can select from these points an infinite sequence that converges to the point \(\mathfrak{r}\), that is, whose distances from \(\mathfrak{r}\) decrease to zero. Since \(\mathfrak{K}\) lies wholly in a ball of finite radius, so that infinitely many points \(\mathfrak{k}\) from \(\mathfrak{K}\) must always have at least one point of accumulation, we can then select from that first sequence of points a second infinite sequence
\[(1 - t_1)\mathfrak{p} + t_1\mathfrak{k}_1, \quad (1 - t_2)\mathfrak{p} + t_2\mathfrak{k}_2, \ldots\]
for which the sequence of points \(\mathfrak{k}_1\), \(\mathfrak{k}_2\), \(\ldots\) occurring in it also converges to a limit point. Since \(\mathfrak{K}\) is a closed point set, this limit point is again some point \(\mathfrak{k}\) of \(\mathfrak{K}\), and at the same time the sequence of values \(t_1\), \(t_2\), \(\ldots\) must converge to a limit \(t \geqq 0\) and \(\leqq 1\), for which we then have \(\mathfrak{r} = (1 - t)\mathfrak{p} + t\mathfrak{k}\). Thus the point of accumulation \(\mathfrak{r}\) of the set \(\mathfrak{K}^{*}\) itself lies on a segment from \(\mathfrak{p}\) to a point of \(\mathfrak{K}\), and so itself belongs to \(\mathfrak{K}^{*}\). That is just to say that \(\mathfrak{K}^{*}\) is a closed point set; \(\mathfrak{K}^{*}\) does indeed have \NFolio{MK25}{172}all the properties of a convex domain. Now since the body \((\mathfrak{p}, \mathfrak{K})\) is contained in every convex domain that contains \(\mathfrak{p}\) and \(\mathfrak{K}\), it follows conversely that \((\mathfrak{p}, \mathfrak{K})\) must be contained in \(\mathfrak{K}^{*}\), and thus coincides exactly with the set \(\mathfrak{K}^{*}\).

If we now consider all the points of the form \(\mathfrak{p} + t(\mathfrak{k} - \mathfrak{p})\), where \(\mathfrak{k}\) is a point of \(\mathfrak{K}\) and \(t\) now denotes an arbitrary value \(\geqq 0\), then the set \(\mathfrak{R}\) of these points is closed, just as \(\mathfrak{K}\) is, and is the projection space of the body \((\mathfrak{p}, \mathfrak{K})\) from \(\mathfrak{p}\). We can certainly draw a plane through \(\mathfrak{p}\) that does not meet \(\mathfrak{K}\); this plane then contains just the point \(\mathfrak{p}\) of the space \(\mathfrak{R}\), so that \(\mathfrak{p}\) is a \emph{vertex} of the body \((\mathfrak{p}, \mathfrak{K})\).

The (outward) normals to the supporting planes of \((\mathfrak{p}, \mathfrak{K})\) through \(\mathfrak{p}\) are those directions \((\alpha, \beta, \gamma)\) for which
\[H^{*}(\alpha, \beta, \gamma) = \alpha x_0 + \beta y_0 + \gamma z_0 = H_0(\alpha, \beta, \gamma) \tag{63}\]
or, equivalently,
\[H(\alpha, \beta, \gamma) \leqq \alpha x_0 + \beta y_0 + \gamma z_0. \tag{64}\]
The radii of the ball \(\mathfrak{G}\) that run from \(\mathfrak{o}\) in these directions form the normal sector at the vertex \(\mathfrak{p}\) of the body \((\mathfrak{p}, \mathfrak{K})\); we now call this the \emph{normal sector at the exterior point \(\mathfrak{p}\) of} \(\mathfrak{K}\) and again denote it by \(\mathrm{N}(\mathfrak{p})\). The \emph{interior} radii of \(\mathrm{N}(\mathfrak{p})\) give the normals \((\alpha, \beta, \gamma)\) of the \emph{vertex supporting planes} of \((\mathfrak{p}, \mathfrak{K})\) through \(\mathfrak{p}\); for these directions we have
\[H(\alpha, \beta, \gamma) < \alpha x_0 + \beta y_0 + \gamma z_0, \tag{65}\]
so they also represent the normals of those supporting planes of \(\mathfrak{K}\) that separate \(\mathfrak{p}\) from \(\mathfrak{K}\), that is, that have \(\mathfrak{p}\) on the opposite side from the interior of \(\mathfrak{K}\).

Let \(\overline{\mathrm{N}}(\mathfrak{p})\) now be the closed sector in the ball complementary to \(\mathrm{N}(\mathfrak{p})\), that is, the point set of all radii from \(\mathfrak{o}\) to those points \((\alpha, \beta, \gamma)\) on \(\mathfrak{E}\) for which
\[\EqKey{en-eq-1657-66}H(\alpha, \beta, \gamma) \geqq \alpha x_0 + \beta y_0 + \gamma z_0 \tag{66}\]
or, equivalently,
\[\EqKey{en-eq-1657-67}H^{*}(\alpha, \beta, \gamma) = H(\alpha, \beta, \gamma). \tag{67}\]
The two sectors \(\mathrm{N}(\mathfrak{p})\) and \(\overline{\mathrm{N}}(\mathfrak{p})\) determine each other: together they fill the whole ball \(\mathfrak{G}\), have no interior points in common, but have all their boundary radii in common.

In keeping with its supporting plane function \(H^{*}(u, v, w)\), the body \(\mathfrak{K}^{*} = (\mathfrak{p}, \mathfrak{K})\) shares with the body \(\mathfrak{K}\) every supporting plane whose normal satisfies condition \Go{en-eq-1657-67}{(67)} and thus corresponds to a radius of \(\overline{\mathrm{N}}(\mathfrak{p})\); \NFolio{MK25}{173}\((\mathfrak{p}, \mathfrak{K})\) therefore satisfies the conditions
\[\EqKey{en-eq-1658-68}\alpha x + \beta y + \gamma z \leqq H(\alpha, \beta, \gamma) \tag{68}\]
for all directions \((\alpha, \beta, \gamma)\) corresponding to the radii of \(\overline{\mathrm{N}}(\mathfrak{p})\). Of the supporting planes \Go{en-eq-1658-68}{(68)} in question, those corresponding to the boundary radii of \(\overline{\mathrm{N}}(\mathfrak{p})\) pass through the point \(\mathfrak{p}\). Since \(\overline{\mathrm{N}}(\mathfrak{p})\) and the interior radii of \(\mathrm{N}(\mathfrak{p})\) make up the whole ball \(\mathfrak{G}\), the only further supporting planes of the body \((\mathfrak{p}, \mathfrak{K})\) are the vertex supporting planes through \(\mathfrak{p}\), which contain only the point \(\mathfrak{p}\) of this body. Thus the supporting planes mentioned first already cover the whole boundary of \((\mathfrak{p}, \mathfrak{K})\), and the body \((\mathfrak{p}, \mathfrak{K})\) is therefore completely characterized by the totality of conditions \Go{en-eq-1658-68}{(68)}, \Go{en-eq-1657-66}{(66)}. In this way \(\mathfrak{K}\) and the sector \(\overline{\mathrm{N}}(\mathfrak{p})\) constructed in the ball \(\mathfrak{G}\), or alternatively the sector \(\mathrm{N}(\mathfrak{p})\), determine exactly the body \((\mathfrak{p}, \mathfrak{K})\) and then the point \(\mathfrak{p}\) as the only vertex of \((\mathfrak{p}, \mathfrak{K})\) that does not belong to \(\mathfrak{K}\).

Let \(\mathfrak{p}\) and \(\mathfrak{q}\) now be two distinct points outside \(\mathfrak{K}\). We can easily see how the line through \(\mathfrak{p}\) and \(\mathfrak{q}\) lies in relation to the body \(\mathfrak{K}\) by using the normal sectors at \(\mathfrak{p}\) and \(\mathfrak{q}\), \(\mathrm{N}(\mathfrak{p})\) and \(\mathrm{N}(\mathfrak{q})\). We have the following possibilities to consider:

1. Suppose the line \(\mathfrak{p}\mathfrak{q}\) meets the body \(\mathfrak{K}\) not on the segment \(\mathfrak{p}\mathfrak{q}\) but on its extension beyond \(\mathfrak{q}\). Then \(\mathfrak{q}\) is a point of the cap of \(\mathfrak{p}\) on \(\mathfrak{K}\), and hence the body \((\mathfrak{q}, \mathfrak{K})\) is wholly contained in \((\mathfrak{p}, \mathfrak{K})\) and, further, the cap of \(\mathfrak{q}\) on \(\mathfrak{K}\) is wholly contained in the cap of \(\mathfrak{p}\) on \(\mathfrak{K}\). On the other hand, the supporting planes of \(\mathfrak{K}\) that are also supporting planes of \((\mathfrak{p}, \mathfrak{K})\) must then be supporting planes of \((\mathfrak{q}, \mathfrak{K})\) as well. So the sector \(\overline{\mathrm{N}}(\mathfrak{p})\) is wholly contained in the sector \(\overline{\mathrm{N}}(\mathfrak{q})\), and so finally the complementary sector \(\mathrm{N}(\mathfrak{p})\) contains the entire complementary sector \(\mathrm{N}(\mathfrak{q})\).

Conversely, we see that if the sector \(\mathrm{N}(\mathfrak{p})\) contains the sector \(\mathrm{N}(\mathfrak{q})\), then the line \(\mathfrak{p}\mathfrak{q}\) must fall under the case assumed here. For then, on the other hand, the complementary sector \(\overline{\mathrm{N}}(\mathfrak{p})\) is wholly contained in the complementary sector \(\overline{\mathrm{N}}(\mathfrak{q})\), and so the body \((\mathfrak{q}, \mathfrak{K})\) satisfies all the inequalities \Go{en-eq-1658-68}{(68)} that taken together characterize exactly the region occupied by the body \((\mathfrak{p}, \mathfrak{K})\). Hence \(\mathfrak{q}\) is itself contained in \((\mathfrak{p}, \mathfrak{K})\), and so is a point of the cap of \(\mathfrak{p}\) on \(\mathfrak{K}\).

2. Suppose the line \(\mathfrak{p}\mathfrak{q}\) meets the body \(\mathfrak{K}\) not on the segment \(\mathfrak{p}\mathfrak{q}\) but on its extension beyond \(\mathfrak{p}\). This case is characterized by the sector \(\mathrm{N}(\mathfrak{p})\) being wholly contained in the sector \(\mathrm{N}(\mathfrak{q})\).

3. Suppose the line \(\mathfrak{p}\mathfrak{q}\) does not meet the body \(\mathfrak{K}\) at all. The point \(\mathfrak{q}\) then lies neither in the projection space \(\mathfrak{R}\) of the body \((\mathfrak{p}, \mathfrak{K})\) from \(\mathfrak{p}\) \NFolio{MK25}{174}nor in the conical region symmetric to it about \(\mathfrak{p}\). So by \Go{en-20-s13}{§ 13} there are planes through \(\mathfrak{p}\mathfrak{q}\) that have only the point \(\mathfrak{p}\) in common with \(\mathfrak{R}\), hence contain no point of \(\mathfrak{K}\), and thus are at the same time vertex supporting planes of \((\mathfrak{p}, \mathfrak{K})\) through \(\mathfrak{p}\) and of \((\mathfrak{q}, \mathfrak{K})\) through \(\mathfrak{q}\). So in this case the normal sectors \(\mathrm{N}(\mathfrak{p})\) and \(\mathrm{N}(\mathfrak{q})\) have interior points in common, but by what we showed in 1. and 2. neither sector is wholly contained in the other.

4. Finally, suppose the segment \(\mathfrak{p}\mathfrak{q}\) itself contains at least one point \(\mathfrak{k}\) of \(\mathfrak{K}\). Then there is no supporting plane of \(\mathfrak{K}\) with \(\mathfrak{p}\) and \(\mathfrak{q}\) both on the opposite side from the interior of \(\mathfrak{K}\). Thus in this case the normal sectors \(\mathrm{N}(\mathfrak{p})\) and \(\mathrm{N}(\mathfrak{q})\) have no interior point in common; conversely, by comparing with the results of the cases examined first, we see that this last circumstance characterizes the position of the points \(\mathfrak{p}\) and \(\mathfrak{q}\) relative to \(\mathfrak{K}\) that we assumed here. Now if \(\mathfrak{p}^{*}\) is a point of the cap of \(\mathfrak{p}\) on \(\mathfrak{K}\) and \(\mathfrak{q}^{*}\) a point of the cap of \(\mathfrak{q}\) on \(\mathfrak{K}\), then the normal sector \(\mathrm{N}(\mathfrak{p}^{*})\) is contained in the sector \(\mathrm{N}(\mathfrak{p})\) and the normal sector \(\mathrm{N}(\mathfrak{q}^{*})\) in the sector \(\mathrm{N}(\mathfrak{q})\), so that \(\mathrm{N}(\mathfrak{p}^{*})\) and \(\mathrm{N}(\mathfrak{q}^{*})\) too have no interior point in common. Thus \(\mathfrak{p}^{*}\) can never be identical with \(\mathfrak{q}^{*}\), and moreover the segment \(\mathfrak{p}^{*}\mathfrak{q}^{*}\) always contains at least one point \(\mathfrak{k}^{*}\) of \(\mathfrak{K}\) and can then be split into two segments \(\mathfrak{p}^{*}\mathfrak{k}^{*}\) and \(\mathfrak{k}^{*}\mathfrak{q}^{*}\), one lying wholly in the body \((\mathfrak{p}, \mathfrak{K})\), the other wholly in the body \((\mathfrak{q}, \mathfrak{K})\).

From the last observation we derive one more theorem:

Let \(\mathfrak{K}\) be a convex body, and let \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) be a finite or infinite sequence of points outside \(\mathfrak{K}\) such that no two of their normal sectors \(\mathrm{N}(\mathfrak{p}_1)\), \(\mathrm{N}(\mathfrak{p}_2)\), \(\ldots\) relative to \(\mathfrak{K}\) have an interior point in common. Then the union of all the bodies \((\mathfrak{p}_1, \mathfrak{K})\), \((\mathfrak{p}_2, \mathfrak{K})\), \(\ldots\) (that is, the body \(\mathfrak{K}\) with the caps of all the individual points \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) on \(\mathfrak{K}\) added to it) is again a convex body in every case.

We denote the region formed in this way by
\[\mathfrak{K}^{*} = (\mathfrak{p}_1, \mathfrak{p}_2, \ldots, \mathfrak{K}).\]
From the observation just made it is clear that this region certainly has property 1a) of a convex domain, that of always containing, along with any two points \(\mathfrak{p}^{*}\), \(\mathfrak{q}^{*}\), the whole segment \(\mathfrak{p}^{*}\mathfrak{q}^{*}\). If the given sequence of points \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) is finite, it also goes without saying that the whole region, just like each of the bodies \((\mathfrak{p}_1, \mathfrak{K})\), \((\mathfrak{p}_2, \mathfrak{K})\), \(\ldots\) individually, is a closed point set and is bounded. In this case \(\mathfrak{K}^{*}\) is simply the smallest convex domain containing \(\mathfrak{K}\) and all the points \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\).

\NFolio{MK25}{175}If \(\mathfrak{K}\) is a polyhedron, the case just considered, in which the sequence \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) is finite, is in fact the only one possible. For if \(\mathfrak{p}\) is then a point outside \(\mathfrak{K}\), there must be at least one among the planes of the faces of the polyhedron \(\mathfrak{K}\) that has \(\mathfrak{p}\) on the opposite side from the interior of \(\mathfrak{K}\). The radius of the ball \(\mathfrak{G}\) in the direction of the normal \((\alpha, \beta, \gamma)\) of this face is then an interior radius of the normal sector \(\mathrm{N}(\mathfrak{p})\) at \(\mathfrak{p}\). Thus the given sequence of points \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) outside \(\mathfrak{K}\) with normal sectors \(\mathrm{N}(\mathfrak{p}_1)\), \(\mathrm{N}(\mathfrak{p}_2)\), \(\ldots\) that have no interior points in common can certainly have no more points than the polyhedron \(\mathfrak{K}\) has faces.

Now suppose the convex body \(\mathfrak{K}\) is not a polyhedron and the given sequence of points \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) is infinite. For simplicity let us suppose the origin \(\mathfrak{o}\) lies in the interior of \(\mathfrak{K}\). If \(\varepsilon\) is an arbitrary positive quantity, then by \Go{en-20-s5}{§ 5} we can always find a polyhedron \(\mathfrak{Q}\) for \(\mathfrak{K}\) that contains the body \(\mathfrak{K}\) and is itself contained in \((1 + \varepsilon)\mathfrak{K}\). If \(\mathfrak{p}\) is a point outside \(\mathfrak{Q}\), then every supporting plane of the body \((\mathfrak{p}, \mathfrak{Q})\) through \(\mathfrak{p}\) is also a supporting plane of \((\mathfrak{p}, \mathfrak{K})\) through \(\mathfrak{p}\), and so the normal sector at the vertex \(\mathfrak{p}\) of \((\mathfrak{p}, \mathfrak{Q})\) is wholly contained in the normal sector \(\mathrm{N}(\mathfrak{p})\) at the vertex \(\mathfrak{p}\) of \((\mathfrak{p}, \mathfrak{K})\). Thus if we have distinct points \(\mathfrak{p}\) outside \(\mathfrak{Q}\) whose normal sectors relative to \(\mathfrak{K}\) have no interior points in common, then their normal sectors relative to \(\mathfrak{Q}\) will certainly have no interior points in common either. Since \(\mathfrak{Q}\) is a polyhedron, by what we have just seen there can therefore be only finitely many points in the sequence \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) that lie outside \(\mathfrak{Q}\), and all the more so only finitely many that lie outside \((1 + \varepsilon)\mathfrak{K}\). We see further from this that any point of accumulation of the sequence \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) must lie on the boundary of \(\mathfrak{K}\), and that even in this case of infinitely many points \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), the bodies \((\mathfrak{p}_1, \mathfrak{K})\), \((\mathfrak{p}_2, \mathfrak{K})\), \(\ldots\) are together contained in a ball of finite radius and their union \(\mathfrak{K}^{*}\) is a closed point set, so that \(\mathfrak{K}^{*}\) does indeed again have all the properties of a convex body.

In every case the body \(\mathfrak{K}^{*}\) is completely characterized as the smallest convex body containing \(\mathfrak{K}\) and all the points \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\). We therefore also denote \(\mathfrak{K}^{*}\) by \((\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \ldots,\penalty300  \mathfrak{K})\), and call every convex body derived in this way from \(\mathfrak{K}\) a \emph{cap body} of \(\mathfrak{K}\). The points \(\mathfrak{p}_h\) are all vertices of \(\mathfrak{K}^{*}\), since \(\mathfrak{K}^{*}\) lies entirely in the projection space of the body \((\mathfrak{p}_h, \mathfrak{K})\) from \(\mathfrak{p}_h\). Every supporting plane of \(\mathfrak{K}^{*}\) must be a supporting plane of at least \NFolio{MK25}{176}one of the bodies \((\mathfrak{p}_h, \mathfrak{K})\), hence either a supporting plane of \(\mathfrak{K}\) or a vertex supporting plane of \(\mathfrak{K}^{*}\) through a vertex \(\mathfrak{p}_h\). Conversely, we have the following fact:

If, for a convex body \(\mathfrak{K}^{*}\), all supporting planes except the vertex supporting planes through certain vertices \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) are also supporting planes of the convex body \(\mathfrak{K}\), then \(\mathfrak{K}^{*}\) is a cap body of \(\mathfrak{K}\).

For at a vertex \(\mathfrak{p}_h\) of \(\mathfrak{K}^{*}\) the conditions for the vertex supporting planes follow from the conditions for the other supporting planes of \(\mathfrak{K}^{*}\) through \(\mathfrak{p}_h\); thus \(\mathfrak{K}\) certainly satisfies the conditions for all supporting planes of \(\mathfrak{K}^{*}\), so \(\mathfrak{K}\) is contained in \(\mathfrak{K}^{*}\) and \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) lie outside \(\mathfrak{K}\). Next, the normal sectors at the vertices \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) of \(\mathfrak{K}^{*}\) have pairwise disjoint interiors, and hence the same holds for the normal sectors at \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) relative to \(\mathfrak{K}\), so that we can form the cap body \((\mathfrak{p}_1,\penalty300  \mathfrak{p}_2,\penalty300  \ldots,\penalty300  \mathfrak{K})\) of \(\mathfrak{K}\). Every supporting plane of \(\mathfrak{K}^{*}\) is then also a supporting plane of this cap body, so \(\mathfrak{K}^{*}\) is identical with the latter body.

If we take for the body \(\mathfrak{K}\) in particular the ball \(\mathfrak{G}\) with center \(\mathfrak{o}\) and radius 1, and if \(\mathfrak{p}\) is a point outside \(\mathfrak{G}\), then the cap of \(\mathfrak{p}\) on \(\mathfrak{G}\) and the normal sector \(\mathrm{N}(\mathfrak{p})\) of this cap together make up exactly the double cone formed by rotating a triangle \(\mathfrak{o}\mathfrak{t}\mathfrak{p}\), with length \(\mathfrak{o}\mathfrak{t} = 1\) and with \(\mathfrak{o}\mathfrak{t}\mathfrak{p}\) a right angle, about \(\mathfrak{o}\mathfrak{p}\). The most general cap body of the ball \(\mathfrak{G}\) is then formed by marking on the surface of this ball a finite or infinite sequence of spherical caps, each smaller than a hemisphere and no two having any internal point in common, and setting on each spherical cap the cone of revolution that has the spherical cap as its base and whose apex is at such a distance from \(\mathfrak{o}\) that the segments on its lateral surface touch the ball.

\Head{\SecKey{20-s17}\HeadMark{20-h1674}{Chapter III. Families of Convex Bodies. § 17. Family of Convex Domains}Chapter III.\NL Families of Convex Bodies.\NL § 17. Family of Convex Domains.}
If \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\), \(\mathfrak{p}_m\) are any points and \(x_i\), \(y_i\), \(z_i\) are the values of the coordinates \(x\), \(y\), \(z\) of \(\mathfrak{p}_i\) (for \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\)), and if, further, \(s_1\), \(s_2\), \(\ldots\), \(s_m\) are any \(m\) constants, then, following a convention laid down in \Go{en-20-s4}{§ 4}, we mean by
\[\mathfrak{p} = s_1\mathfrak{p}_1 + s_2\mathfrak{p}_2 + \cdots + s_m\mathfrak{p}_m \tag{69}\]
the point whose coordinates are determined by
\[\EqKey{en-eq-1675-70}x = \sum s_ix_i, \quad y = \sum s_iy_i, \quad z = \sum s_iz_i \quad (i = 1, 2, \ldots, m). \tag{70}\]
\NFolio{MK25}{177}The meaning of this point \(\mathfrak{p}\) is always entirely independent of the underlying system of parallel coordinates \(x\), \(y\), \(z\) when \(s_1 + s_2 + \cdots + s_m = 1\), but if this last relation does not hold, it still depends essentially on the point \(\mathfrak{o}\) taken as the origin of the coordinates, as we see by writing the same point in the form
\[\mathfrak{p} = s_1\mathfrak{p}_1 + s_2\mathfrak{p}_2 + \cdots + s_m\mathfrak{p}_m + (1 - s_1 - s_2 - \cdots - s_m)\mathfrak{o}. \tag{71}\]

Let \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) be a finite sequence of convex domains, each of which can thus be a convex body, a plane oval, a segment, or a point, and let
\[H_1(u, v, w), \quad H_2(u, v, w), \ldots, \quad H_m(u, v, w) \tag{72}\]
be their supporting plane functions. Each of these functions satisfies conditions 1., 2., 3. in \Go{en-20-s11}{§ 11}. If \(s_1\), \(s_2\), \(\ldots\), \(s_m\) are now any constant values that are all \(\geqq 0\), then from those conditions on the individual functions we can at once derive the corresponding relations for the function
\[\EqKey{en-eq-1676-73}H(u, v, w) = s_1H_1(u, v, w) + s_2H_2(u, v, w) + \cdots + s_mH_m(u, v, w), \tag{73}\]
and so by a theorem in \Go{en-20-s11}{§ 11} this linear combination \(H = \sum s_iH_i\) will in every case again be the supporting plane function of a certain convex domain \(\mathfrak{K}\). We can then establish the following second way of forming this domain \(\mathfrak{K}\) from the domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\):

\emph{The convex domain \(\mathfrak{K}\) with the supporting plane function}
\[H = \sum s_iH_i \quad (i = 1, 2, \ldots, m)\]
\emph{is identical with the set of all points \(\mathfrak{p}\) that can in some way be put in the form}
\[\mathfrak{p} = \sum s_i\mathfrak{p}_i \quad (i = 1, 2, \ldots, m)\]
\emph{so that in each case \(\mathfrak{p}_i\) is a point of the convex domain \(\mathfrak{K}_i\).}

Indeed, if for now we denote by \(\mathfrak{K}^{*}\) the set of all points \(\mathfrak{p}\) that can in any way be written in the form \(\sum s_i\mathfrak{p}_i\) just mentioned, then it is clear, first, that the convex domain \(\mathfrak{K}\) with the supporting plane function \(H = \sum s_iH_i\) certainly contains this entire point set \(\mathfrak{K}^{*}\). For if \(u\), \(v\), \(w\) are any values, then for a point \(\mathfrak{p}_i\) with coordinates \(x_i\), \(y_i\), \(z_i\) from \(\mathfrak{K}_i\) we always have
\[ux_i + vy_i + wz_i \leqq H_i(u, v, w), \tag{74}\]
\NFolio{MK25}{178}and hence for the coordinates \(x\), \(y\), \(z\) of the point \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\), \Go{en-eq-1675-70}{(70)} and \Go{en-eq-1676-73}{(73)} give
\[ux + vy + wz \leqq H(u, v, w), \tag{75}\]
so that any such point \(\mathfrak{p}\) of \(\mathfrak{K}^{*}\) must always belong to the domain \(\mathfrak{K}\) with the supporting plane function \(H = \sum s_iH_i\).

We can further show that the point set \(\mathfrak{K}^{*}\) already forms a convex domain on its own. If for two distinct points \(\mathfrak{p}'\) and \(\mathfrak{p}''\) of \(\mathfrak{K}^{*}\) we have representations
\[\EqKey{en-eq-1679-76}\mathfrak{p}' = \sum s_i\mathfrak{p}_i', \quad \mathfrak{p}'' = \sum s_i\mathfrak{p}_i'' \quad (i = 1, 2, \ldots, m), \tag{76}\]
where \(\mathfrak{p}_i'\) and \(\mathfrak{p}_i''\) are points of \(\mathfrak{K}_i\), and if \(t\) is a value \(> 0\) and \(< 1\), it follows that
\[\EqKey{en-eq-1679-77}(1 - t)\mathfrak{p}' + t\mathfrak{p}'' = \sum s_i((1 - t)\mathfrak{p}_i' + t\mathfrak{p}_i''). \tag{77}\]
From property 1a) for the domains \(\mathfrak{K}_i\) it is at once clear that each point of the segment \(\mathfrak{p}'\mathfrak{p}''\) also occurs as a point of the set \(\mathfrak{K}^{*}\), so that this set \(\mathfrak{K}^{*}\), too, has property 1a) of a convex domain. Further, the coordinates of the points \(\mathfrak{p}_i\) in \(\mathfrak{K}_i\) have lower and upper bounds, and taking \Go{en-eq-1675-70}{(70)} into account we infer at once a lower and an upper bound for the coordinates of the points in \(\mathfrak{K}^{*}\), so that \(\mathfrak{K}^{*}\) has property 1b) of a convex domain. Finally, \(\mathfrak{K}^{*}\) is a closed point set as well. For if any point \(\mathfrak{q}\) is a point of accumulation of \(\mathfrak{K}^{*}\), we can give an infinite sequence of points
\[\EqKey{en-eq-1679-78}\mathfrak{p}^{(1)}, \mathfrak{p}^{(2)}, \mathfrak{p}^{(3)}, \ldots \tag{78}\]
in \(\mathfrak{K}^{*}\) that converge to \(\mathfrak{q}\), that is, whose distances from \(\mathfrak{q}\) decrease to zero as the index increases. We can put each of these points \(\mathfrak{p}^{(\varkappa)}\) in some way into the form
\[\mathfrak{p}^{(\varkappa)} = s_1\mathfrak{p}_1^{(\varkappa)} + s_2\mathfrak{p}_2^{(\varkappa)} + \cdots + s_m\mathfrak{p}_m^{(\varkappa)}, \tag{79}\]
with \(\mathfrak{p}_i^{(\varkappa)}\) a point of \(\mathfrak{K}_i\). Now, since \(\mathfrak{K}_1\) is bounded, we can first select from the sequence \(\mathfrak{p}_1^{(1)}\), \(\mathfrak{p}_1^{(2)}\), \(\mathfrak{p}_1^{(3)}\), \(\ldots\) an infinite sequence \(\mathfrak{p}_1^{(\varkappa_1')}\), \(\mathfrak{p}_1^{(\varkappa_2')}\), \(\mathfrak{p}_1^{(\varkappa_3')}\), \(\ldots\) that converges to a definite limit point, which we call \(\mathfrak{p}_1\). Then, since \(\mathfrak{K}_2\) is bounded, we can select from the sequence \(\mathfrak{p}_2^{(\varkappa_1')}\), \(\mathfrak{p}_2^{(\varkappa_2')}\), \(\mathfrak{p}_2^{(\varkappa_3')}\), \(\ldots\) an infinite sequence \(\mathfrak{p}_2^{(\varkappa_1'')}\), \(\mathfrak{p}_2^{(\varkappa_2'')}\), \(\mathfrak{p}_2^{(\varkappa_3'')}\), \(\ldots\) that converges to a definite limit point \(\mathfrak{p}_2\), etc. In the end we arrive at an infinite sequence of indices \(\varkappa_1^{(m)}\), \(\varkappa_2^{(m)}\), \(\varkappa_3^{(m)}\), \(\ldots\) from the sequence 1, 2, 3, \(\ldots\) such that at the same time for every index \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) the sequence
\[\mathfrak{p}_i^{(\varkappa_1^{(m)})}, \mathfrak{p}_i^{(\varkappa_2^{(m)})}, \mathfrak{p}_i^{(\varkappa_3^{(m)})}, \ldots \tag{80}\]
\NFolio{MK25}{179}converges to a definite limit point \(\mathfrak{p}_i\). It necessarily follows that \(\mathfrak{q}\), as the limit point of the sequence \Go{en-eq-1679-78}{(78)}, has the representation
\[\mathfrak{q} = s_1\mathfrak{p}_1 + s_2\mathfrak{p}_2 + \cdots + s_m\mathfrak{p}_m. \tag{81}\]
Now each limit point \(\mathfrak{p}_i\) belongs to \(\mathfrak{K}_i\) itself, since this set is closed. The last expression thus always gives the point of accumulation \(\mathfrak{q}\) of \(\mathfrak{K}^{*}\) itself as a point of this set \(\mathfrak{K}^{*}\). It follows that \(\mathfrak{K}^{*}\) has the third property required of a convex domain as well, that of being closed.

Let \(H^{*}(u, v, w)\) now be the supporting plane function of \(\mathfrak{K}^{*}\). On the one hand we always have \(H^{*}(u,\penalty300  v,\penalty300  w) \leqq H(u,\penalty300  v,\penalty300  w)\), since \(\mathfrak{K}^{*}\) is contained in \(\mathfrak{K}\). But if \(u\), \(v\), \(w\) are fixed values, we can choose for each \(\mathfrak{p}_i\) a point \(x_i\), \(y_i\), \(z_i\) of \(\mathfrak{K}_i\) at which we have exactly
\[ux_i + vy_i + wz_i = H_i(u, v, w),\]
and then for the coordinates \(x\), \(y\), \(z\) of \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\) we will have exactly
\[ux + vy + wz = H(u, v, w).\]
So on the other hand the maximum of \(ux + vy + wz\) in the domain \(\mathfrak{K}^{*}\), namely \(H^{*}(u, v, w)\), is \(\geqq H(u, v, w)\); it follows that in general \(H^{*}(u,\penalty300  v,\penalty300  w) = H(u,\penalty300  v,\penalty300  w)\), \(\mathfrak{K}^{*} = \mathfrak{K}\), which was to be proved.

In view of the theorem just proved, we also denote the convex domain with the supporting plane function \(H = \sum s_iH_i\) simply by \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\). We call the totality of convex domains \(\sum s_i\mathfrak{K}_i\) for all possible parameter values \(s_1\), \(s_2\), \(\ldots\), \(s_m\) that are all \(\geqq 0\) the \emph{family of convex domains with basic domains} \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\). The domains of the family constructed with parameter values \(s_1\), \(s_2\), \(\ldots\), \(s_m\) that are all \(> 0\) are to be called \emph{internal} domains of the family; the other domains, for which some of the parameters \(s_1\), \(s_2\), \(\ldots\), \(s_m\) or all of them are \(= 0\), are to be called \emph{boundary domains} of the family. This does not rule out one and the same convex domain occurring in the family for different systems of parameter values, and in particular both as an internal domain and as a boundary domain.

If, in particular, \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) are \(m\) plane domains (ovals, segments, points) in \(m\) parallel planes with the direction \((\alpha, \beta, \gamma)\) as common normal, then for every index \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) we always have \(H_i(\alpha,\penalty300  \beta,\penalty300  \gamma) + H_i(-\alpha,\penalty300  -\beta,\penalty300  -\gamma) = 0\), and hence for every domain \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) we always have \(H(\alpha,\penalty300  \beta,\penalty300  \gamma) + H(-\alpha,\penalty300  -\beta,\penalty300  -\gamma) = 0\) as well. Thus each individual domain of the family in question, formed from \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\), lies wholly in a plane with the normal \((\alpha, \beta, \gamma)\).

If there is no direction \((\alpha, \beta, \gamma)\) for which all \(m\) equations
\[H_i(\alpha, \beta, \gamma) + H_i(-\alpha, -\beta, -\gamma) = 0 \quad (i = 1, 2, \ldots, m) \tag{82}\]
\NFolio{MK25}{180}hold at once, so that \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) are not \(m\) plane domains in \(m\) parallel planes, then for an internal domain \(\mathfrak{K}\) of the family they give rise to we must always have, in any direction \((\alpha, \beta, \gamma)\),
\[H(\alpha, \beta, \gamma) + H(-\alpha, -\beta, -\gamma) > 0. \tag{83}\]
In this case the \emph{internal} domains of the family are therefore all convex bodies, and the family is to be called a \emph{family of convex bodies}; ovals, segments, and points are allowed to occur as boundary domains of the family.

\Head{\SecKey{20-s18}\HeadMark{20-h1684}{§ 18. The Boundaries of the Domains in a Family}§ 18. The Boundaries of the Domains in a Family.}
We now give a second derivation of the rule just established for forming the domains in a family from the basic domains, and this will also tell us some important things about the boundary of an arbitrary domain of the family.

Let \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) be any \(m\) convex domains with supporting plane functions \(H_1\), \(H_2\), \(\ldots\), \(H_m\), and let \(\mathfrak{K}\) be the domain with the supporting plane function \(H = \sum s_iH_i\) \((i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m)\), where we now assume that the values \(s_1\), \(s_2\), \(\ldots\), \(s_m\) are all \(> 0\).

Let us consider an arbitrary extreme point \(\mathfrak{p}\) of \(\mathfrak{K}\); let \(S\):
\[\xi = \alpha''x + \beta''y + \gamma''z, \quad \eta = \alpha'x + \beta'y + \gamma'z, \quad \zeta = \alpha x + \beta y + \gamma z\]
be an orthogonal substitution to which this extreme point of \(\mathfrak{K}\) belongs. As in \Go{en-20-s12}{§ 12}, we denote by \(\{\mathfrak{F}\}\) the supporting plane of \(\mathfrak{K}\) with normal \((\alpha, \beta, \gamma)\), and by \(\mathfrak{F}\) the set of points of \(\mathfrak{K}\) in this plane; then, in the plane \(\{\mathfrak{F}\}\), we denote by \(\{\mathfrak{L}\}\) the supporting line of \(\mathfrak{F}\) with normal \((\alpha', \beta', \gamma')\), and by \(\mathfrak{L}\) the set of points of \(\mathfrak{F}\) on this line. Finally, the point \(\mathfrak{p}\) is then the point of \(\mathfrak{L}\) from which there is no further point of \(\mathfrak{L}\) in the direction \((\alpha'', \beta'', \gamma'')\).

Just as we defined the regions \(\{\mathfrak{F}\}\), \(\mathfrak{F}\), \(\{\mathfrak{L}\}\), \(\mathfrak{L}\), \(\mathfrak{p}\) for \(\mathfrak{K}\), let us define, using exactly the same orthogonal substitution \(S\), the regions \(\{\mathfrak{F}_i\}\), \(\mathfrak{F}_i\), \(\{\mathfrak{L}_i\}\), \(\mathfrak{L}_i\), \(\mathfrak{p}_i\) for each domain \(\mathfrak{K}_i\) \((i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m)\). In particular, then, \(\mathfrak{p}_i\) is the extreme point of \(\mathfrak{K}_i\) belonging to \(S\).

Let us now ask how the point \(\mathfrak{p}\) can be represented in the form
\[\EqKey{en-eq-1689-84}\mathfrak{p} = s_1\mathfrak{q}_1 + s_2\mathfrak{q}_2 + \cdots + s_m\mathfrak{q}_m \tag{84}\]
if each \(\mathfrak{q}_i\) is to be a point of \(\mathfrak{K}_i\).

By allowing an orthogonal transformation of coordinates, we may assume without loss of generality that the directions \((\alpha'', \beta'', \gamma'')\), \((\alpha', \beta', \gamma')\), \((\alpha, \beta, \gamma)\) are those of the positive \(x\), \(y\), \(z\) axes. The plane \(\{\mathfrak{F}\}\) containing \(\mathfrak{p}\) is then determined by \(z = H(0, 0, 1)\); \NFolio{MK25}{181}for a point \(\mathfrak{q}_i(x_i, y_i, z_i)\) of \(\mathfrak{K}_i\) we certainly have \(z_i \leqq H_i(0, 0, 1)\). Now we have, in particular,
\[\EqKey{en-eq-1690-85}H(0, 0, 1) = s_1H_1(0, 0, 1) + s_2H_2(0, 0, 1) + \cdots + s_mH_m(0, 0, 1). \tag{85}\]
A relation such as we require in \Go{en-eq-1689-84}{(84)} can therefore certainly hold only if for every point \(\mathfrak{q}_i\) we have \(z_i = H_i(0, 0, 1)\), that is, if \(\mathfrak{q}_i\) lies in the plane \(\{\mathfrak{F}_i\}\) and thus, as a point of \(\mathfrak{K}_i\), in \(\mathfrak{F}_i\).

By \Go{en-20-s12}{§ 12}, the function \(H(u,\penalty300  v,\penalty300  w) - wH(0,\penalty300  0,\penalty300  1)\) and, correspondingly, the expressions \(H_i(u,\penalty300  v,\penalty300  w) - wH_i(0,\penalty300  0,\penalty300  1)\) each have a definite limit for fixed values \(u\), \(v\) as \(w\) increases without bound; we denote these limits by \(H'(u, v)\), \(H_i'(u, v)\). From \(H(u,\penalty300  v,\penalty300  w) = \sum s_iH_i(u,\penalty300  v,\penalty300  w)\) and the particular equation \Go{en-eq-1690-85}{(85)} drawn from it, it then follows that \(H'(u, v) = \sum s_iH_i'(u, v)\).

The line \(\{\mathfrak{L}\}\) in the plane \(\{\mathfrak{F}\}\) is determined by \(y = H'(0, 1)\), so this is also the value of \(y\) for \(\mathfrak{p}\). For a point \(\mathfrak{q}_i\) of \(\mathfrak{F}_i\) we certainly have \(y_i \leqq H_i'(0, 1)\). Now in particular
\[\EqKey{en-eq-1692-86}H'(0, 1) = s_1H_1'(0, 1) + s_2H_2'(0, 1) + \cdots + s_mH_m'(0, 1). \tag{86}\]
So a relation such as we require in \Go{en-eq-1689-84}{(84)} can in any event hold only if for each \(\mathfrak{q}_i\) we have \(y_i = H_i'(0, 1)\), that is, if \(\mathfrak{q}_i\) lies on the line \(\{\mathfrak{L}_i\}\) and therefore, as a point of \(\mathfrak{F}_i\), necessarily in \(\mathfrak{L}_i\).

Further, by \Go{en-20-s12}{§ 12} the expressions \(H'(u, v) - vH'(0, 1)\), \(H_i'(u, v) - vH_i'(0, 1)\) have definite limits for fixed \(u\) as \(v\) increases without bound; we will call these limits \(H''(u)\), \(H_i''(u)\). From \(H'(u, v) = \sum s_iH_i'(u, v)\) and the particular equation \Go{en-eq-1692-86}{(86)} derived from it, it then follows that \(H''(u) = \sum s_iH_i''(u)\).

Finally, for the point \(\mathfrak{p}\) in \(\mathfrak{L}\) we have \(x = H''(1)\). For a point \(\mathfrak{q}_i\) of \(\mathfrak{L}_i\) we certainly have \(x_i \leqq H_i''(1)\). Now we have, in particular,
\[\EqKey{en-eq-1694-87}H''(1) = s_1H_1''(1) + s_2H_2''(1) + \cdots + s_mH_m''(1). \tag{87}\]
Thus, finally, relation \Go{en-eq-1689-84}{(84)} can hold only if for each \(\mathfrak{q}_i\) we have \(x_i = H_i''(1)\), that is, if \(\mathfrak{q}_i\) is identical with the extreme point \(\mathfrak{p}_i\) of \(\mathfrak{K}_i\) belonging to the substitution \(S\). But with the points \(\mathfrak{q}_i = \mathfrak{p}_i\), formula \Go{en-eq-1689-84}{(84)} does indeed hold by equations \Go{en-eq-1690-85}{(85)}, \Go{en-eq-1692-86}{(86)}, \Go{en-eq-1694-87}{(87)}.

So we have arrived at the following result:

An arbitrary extreme point \(\mathfrak{p}\) of the domain \(\mathfrak{K}\) with the supporting plane function \(H = \sum s_iH_i\), where the values \(s_i\) are all \(> 0\), can always be put in one and only one way in the form \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\) with each \(\mathfrak{p}_i\) a point of \(\mathfrak{K}_i\). If \(\mathfrak{p}\) in particular belongs, as an extreme point of \(\mathfrak{K}\), to an orthogonal substitution \(S\), then \(\mathfrak{p}_i\) must be the extreme point of \(\mathfrak{K}_i\) belonging to the same substitution \(S\).

We already saw in \Go{en-20-s17}{§ 17} (\Go{en-eq-1679-76}{(76)} and \Go{en-eq-1679-77}{(77)}) that if for two points \NFolio{MK25}{182}\(\mathfrak{p}\) and \(\mathfrak{p}^{*}\) we have representations of the form \Go{en-eq-1689-84}{(84)} required here, then corresponding representations follow at once for every point of the segment joining \(\mathfrak{p}\) and \(\mathfrak{p}^{*}\). Using this observation, we go from the theorem just derived to the further relations
\[\EqKey{en-eq-1697-88}\mathfrak{L} = \sum s_i\mathfrak{L}_i, \quad \mathfrak{F} = \sum s_i\mathfrak{F}_i, \quad \mathfrak{K} = \sum s_i\mathfrak{K}_i \quad (i = 1, 2, \ldots, m), \tag{88}\]
which are to mean that for any point \(\mathfrak{q}\) of \(\mathfrak{L}\), \(\mathfrak{F}\), or \(\mathfrak{K}\), a representation \(\mathfrak{q} = \sum s_i\mathfrak{q}_i\) is always possible in which each \(\mathfrak{q}_i\) is a point of \(\mathfrak{L}_i\), \(\mathfrak{F}_i\), or \(\mathfrak{K}_i\), respectively.

If, in particular, the basic domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) are \(m\) points, or if they lie wholly in \(m\) parallel lines or wholly in \(m\) parallel planes, then every domain \(\mathfrak{K}\) of the family they give rise to is a point, or lies in a line parallel to the \(m\) lines or in a plane parallel to the \(m\) planes.

\Head{\SecKey{20-s19}\HeadMark{20-h1699}{§ 19. Families of Polyhedra}§ 19. Families of Polyhedra.}
We will now pursue the special assumption that \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) are all convex domains, each with a \emph{finite} number of extreme points, and hence are polyhedra, polygons, segments, or points. Then the following theorem holds:

Any domain \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) of the family with basic domains \(\mathfrak{K}_i\) necessarily has only a finite number of extreme points, so it too can only be a polyhedron, a polygon, a segment, or a point.

This theorem is immediately clear from the fact that, by \Go{en-20-s18}{§ 18}, every extreme point of \(\mathfrak{K}\) must be of the form \(\sum s_i\mathfrak{p}_i\), where each \(\mathfrak{p}_i\) is an extreme point of \(\mathfrak{K}_i\). We can go on to establish the following:

All internal domains of the family have the same number of vertices, with the same corresponding normal sectors in the ball \(\mathfrak{G}\) \((x^2 + y^2 + z^2 \leqq 1)\).

Indeed, in \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) let us now assume \(s_i > 0\) for all \(m\) parameters. Let \(\mathfrak{p}\) be any vertex, and so an extreme point of \(\mathfrak{K}\). By \Go{en-20-s18}{§ 18} there is just one way to write the relation \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\) with points \(\mathfrak{p}_i\) in the domains \(\mathfrak{K}_i\), and each \(\mathfrak{p}_i\) is then again an extreme point and thus, in the present circumstances, a particular vertex of \(\mathfrak{K}_i\). If \((\alpha, \beta, \gamma)\) is the normal to a supporting plane through \(\mathfrak{p}\) to \(\mathfrak{K}\), then the supporting plane to \(\mathfrak{K}_i\) with this normal \((\alpha, \beta, \gamma)\) must in each case pass through the point \(\mathfrak{p}_i\). If we write \(\mathrm{N}(\mathfrak{p})\) for the normal sector (constructed in the ball \(\mathfrak{G}\)) of the \NFolio{MK25}{183}vertex \(\mathfrak{p}\) of \(\mathfrak{K}\), and \(\mathrm{N}_i(\mathfrak{p}_i)\) for the normal sector of the vertex \(\mathfrak{p}_i\) of \(\mathfrak{K}_i\), then the whole sector \(\mathrm{N}(\mathfrak{p})\) must always be contained in every single sector \(\mathrm{N}_i(\mathfrak{p}_i)\). Thus the vertices \(\mathfrak{p}_1\) of \(\mathfrak{K}_1\), \(\mathfrak{p}_2\) of \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{p}_m\) of \(\mathfrak{K}_m\) that are brought together here must in any event be such that their corresponding normal sectors \(\mathrm{N}_1(\mathfrak{p}_1)\), \(\mathrm{N}_2(\mathfrak{p}_2)\), \(\ldots\), \(\mathrm{N}_m(\mathfrak{p}_m)\) all have certain interior points in common.

Conversely, let \(\mathfrak{p}_i\) be a vertex of \(\mathfrak{K}_i\) for each \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\), and suppose that the \(m\) corresponding normal sectors \(\mathrm{N}_i(\mathfrak{p}_i)\) all have certain interior points in common. Then the domain common to them all (see the end of \Go{en-20-s11}{§ 11}) is again a certain convex body \(\mathrm{N}\), likewise made up entirely of radii of the ball \(\mathfrak{G}\) issuing from \(\mathfrak{o}\). If \((\alpha, \beta, \gamma)\) is the direction of any such radius of \(\mathrm{N}\) that enters the interior of \(\mathrm{N}\) from \(\mathfrak{o}\), and so also enters the interior of each sector \(\mathrm{N}_i(\mathfrak{p}_i)\), then the supporting plane to \(\mathfrak{K}_i\) with normal \((\alpha, \beta, \gamma)\) is in each case a vertex supporting plane through \(\mathfrak{p}_i\) to \(\mathfrak{K}_i\), and so contains only the point \(\mathfrak{p}_i\) of \(\mathfrak{K}_i\). The supporting plane with normal \((\alpha, \beta, \gamma)\) to \(\mathfrak{K}\) can then contain no point of \(\mathfrak{K}\) except \(\mathfrak{p} = \sum s_i\mathfrak{p}_i\); so this point \(\mathfrak{p}\) is necessarily an extreme point, hence a vertex of \(\mathfrak{K}\), and \(\mathrm{N}\) is the normal sector of this vertex \(\mathfrak{p}\) of \(\mathfrak{K}\).

We note also that, by the theorem at the end of \Go{en-20-s15}{§ 15}, the normal sectors belonging to all the vertices of the domain \(\mathfrak{K}\), or of any one of the domains \(\mathfrak{K}_i\), must in each case fill the ball \(\mathfrak{G}\) completely. We can then plainly determine the normal sectors of all the vertices of \(\mathfrak{K}\) from the basic domains \(\mathfrak{K}_i\) as follows. Let \(\mathfrak{p}_i\) run through all the vertices of \(\mathfrak{K}_i\) in turn. In each case the corresponding normal sectors \(\mathrm{N}_i(\mathfrak{p}_i)\) together fill the whole ball \(\mathfrak{G}\), so the ball \(\mathfrak{G}\) is divided into sectors in \(m\) ways, corresponding to the values \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\). Every radius of \(\mathfrak{G}\) that in none of these \(m\) divisions occurs as a bounding radius of a sector \(\mathrm{N}_i(\mathfrak{p}_i)\) is then an interior radius of one particular sector \(\mathrm{N}_1(\mathfrak{p}_1)\), of one particular sector \(\mathrm{N}_2(\mathfrak{p}_2)\), \(\ldots\), of one particular sector \(\mathrm{N}_m(\mathfrak{p}_m)\), so that the \(m\) sectors in question must then have certain interior points in common. Thus we get exactly the division of the ball \(\mathfrak{G}\) into the normal sectors \(\mathrm{N}(\mathfrak{p})\) we are looking for, those of all the vertices \(\mathfrak{p}\) of the domain \(\mathfrak{K}\), by using all the boundaries that occur in those \(m\) separate divisions of \(\mathfrak{G}\) at once to make a single division of the ball \(\mathfrak{G}\). In this way these sectors \(\mathrm{N}(\mathfrak{p})\) do indeed turn out to be identical for all the internal domains \(\mathfrak{K}\) of the family.

If \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) are not \(m\) plane domains (polygons, segments, \NFolio{MK25}{184}points) in \(m\) parallel planes, then every internal domain \(\mathfrak{K}\) of the family they give rise to is a polyhedron, and we will speak of the family as a \emph{family of polyhedra}. The boundary domains of the family, in particular the basic domains themselves, may also be polygons, segments, or points; we can then usually view them as limiting cases of the internal domains.

Let us now assume that the family of domains \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) \((s_i \geqq 0,\penalty300  i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m)\) is a family of polyhedra. From the theorem just proved we can go on to deduce that the internal polyhedra of the family all agree also in the normals and arrangements of their faces and edges.

Indeed, consider an arbitrary internal domain \(\mathfrak{K}\) of the family. Let \(\mathfrak{K}\) be a polyhedron with \(\nu\) faces, which we number in any order and call \(\mathfrak{F}^{(1)}\), \(\mathfrak{F}^{(2)}\), \(\ldots\), \(\mathfrak{F}^{(\nu)}\). Let \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\) be the normal to \(\mathfrak{F}^{(\tau)}\) for \(\tau = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \nu\). Next let \(\mathfrak{F}^{(\tau)}\) be a polygon with \(\mu_{\tau}\) sides, which we number in any order and denote by \(\mathfrak{L}^{(\tau 1)}\), \(\mathfrak{L}^{(\tau 2)}\), \(\ldots\), \(\mathfrak{L}^{(\tau\mu_{\tau})}\). Let \((\alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)})\) be the normal to the side \(\mathfrak{L}^{(\tau\sigma)}\) in \(\mathfrak{F}^{(\tau)}\) for \(\sigma = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \mu_{\tau}\). Finally, we denote the endpoints of the segment \(\mathfrak{L}^{(\tau\sigma)}\) by \(\mathfrak{p}^{(\tau\sigma 1)}\) and \(\mathfrak{p}^{(\tau\sigma 2)}\), and for \(\varrho = 1, 2\) we let \((\alpha^{(\tau\sigma\varrho)}, \beta^{(\tau\sigma\varrho)}, \gamma^{(\tau\sigma\varrho)})\) be the direction along this segment that leads out of it from \(\mathfrak{p}^{(\tau\sigma\varrho)}\). We also set in each case
\[\EqKey{en-eq-1709-89}\begin{aligned} \xi^{(\tau\sigma\varrho)} &= \alpha^{(\tau\sigma\varrho)}x + \beta^{(\tau\sigma\varrho)}y + \gamma^{(\tau\sigma\varrho)}z, \\ \eta^{(\tau\sigma)} &= \alpha^{(\tau\sigma)}x + \beta^{(\tau\sigma)}y + \gamma^{(\tau\sigma)}z, \\ \zeta^{(\tau)} &= \alpha^{(\tau)}x + \beta^{(\tau)}y + \gamma^{(\tau)}z, \end{aligned} \tag{89}\]
and denote the orthogonal substitution determined by these three equations by \(S^{(\tau\sigma\varrho)}\).

The points \(\mathfrak{p}^{(\tau\sigma\varrho)}\) are the vertices of \(\mathfrak{K}\). In \(\mathfrak{F}^{(\tau)}\) every vertex \(\mathfrak{p}^{(\tau\sigma\varrho)}\) always belongs to a second edge \(\mathfrak{L}^{(\tau\sigma')}\) besides the edge \(\mathfrak{L}^{(\tau\sigma)}\). Thus among those systems of indices there is always, for the system \(\tau\), \(\sigma\), \(\varrho\), a particular second system \(\tau\), \(\sigma'\), \(\varrho'\) \((\sigma' \neq \sigma)\) with the vertex \(\mathfrak{p}^{(\tau\sigma'\varrho')} = \mathfrak{p}^{(\tau\sigma\varrho)}\). The relation between the two systems \(\tau\), \(\sigma\), \(\varrho\) and \(\tau\), \(\sigma'\), \(\varrho'\) is plainly reciprocal. The corresponding orthogonal substitutions \(S^{(\tau\sigma\varrho)}\) and \(S^{(\tau\sigma'\varrho')}\) agree in their form \(\zeta^{(\tau)}\), whereas in the plane \(\zeta^{(\tau)} = 0\) the system of the \(\xi^{(\tau\sigma\varrho)}\) and \(\eta^{(\tau\sigma)}\) axes on the one hand and the system of the \(\xi^{(\tau\sigma'\varrho')}\) and \(\eta^{(\tau\sigma')}\) axes on the other are not congruent, so that the determinants of these two substitutions are always equal and opposite.

\Figs{\OneFig{MK25_184.2}{2}}
\NFolio{MK25}{185}Moreover, each edge \(\mathfrak{L}^{(\tau\sigma)}\) of \(\mathfrak{F}^{(\tau)}\) is always cut out of the plane of \(\mathfrak{F}^{(\tau)}\) by the plane of a certain other face \(\mathfrak{F}^{(\tau'')}\) of \(\mathfrak{K}\), and is then an edge of that face too. Accordingly, among those systems of indices there is for every system \(\tau\), \(\sigma\), \(\varrho\) a particular other system \(\tau''\), \(\sigma''\), \(\varrho''\) \((\tau'' \neq \tau)\), with \(\mathfrak{L}^{(\tau''\sigma'')} = \mathfrak{L}^{(\tau\sigma)}\), \(\mathfrak{p}^{(\tau''\sigma''\varrho'')} = \mathfrak{p}^{(\tau\sigma\varrho)}\), and hence also \(\xi^{(\tau''\sigma''\varrho'')} = \xi^{(\tau\sigma\varrho)}\). The relation between two such systems \(\tau\), \(\sigma\), \(\varrho\) and \(\tau''\), \(\sigma''\), \(\varrho''\) is reciprocal. The corresponding substitutions \(S^{(\tau\sigma\varrho)}\) and \(S^{(\tau''\sigma''\varrho'')}\) agree in their \(\xi\) form, but in the common plane \(\xi^{(\tau\sigma\varrho)} = \xi^{(\tau''\sigma''\varrho'')} = 0\) the system of the \(\eta^{(\tau\sigma)}\) and \(\zeta^{(\tau)}\) axes on the one hand and the system of the \(\eta^{(\tau''\sigma'')}\) and \(\zeta^{(\tau'')}\) axes on the other are not congruent, so that the determinants of these two substitutions are always equal and opposite.

If we now take any other internal polyhedron \(\mathfrak{K}^{*}\) of the family, then by the theorem just proved there must be in \(\mathfrak{K}^{*}\) a vertex \(\mathfrak{p}^{*}\) with the same normal sector in the ball \(\mathfrak{G}\) as the vertex \(\mathfrak{p}^{(\tau\sigma\varrho)}\) of \(\mathfrak{K}\). The projection space of the polyhedron \(\mathfrak{K}\) from \(\mathfrak{p}^{(\tau\sigma\varrho)}\) must then pass directly, under the translation from \(\mathfrak{p}^{(\tau\sigma\varrho)}\) to \(\mathfrak{p}^{*}\), into the projection space of the polyhedron \(\mathfrak{K}^{*}\) from \(\mathfrak{p}^{*}\). It follows that \(\mathfrak{K}^{*}\) must have a face \(\mathfrak{F}^{*}\) with normal \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\), and in it an edge \(\mathfrak{L}^{*}\) with normal \((\alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)})\), and finally \(\mathfrak{p}^{*}\) as an endpoint of \(\mathfrak{L}^{*}\) such that in the direction \((\alpha^{(\tau\sigma\varrho)}, \beta^{(\tau\sigma\varrho)}, \gamma^{(\tau\sigma\varrho)})\) from \(\mathfrak{p}^{*}\) there is no further point of \(\mathfrak{L}^{*}\); moreover, at \(\mathfrak{p}^{*}\) a second edge of \(\mathfrak{F}^{*}\) with normal \((\alpha^{(\tau\sigma')}, \beta^{(\tau\sigma')}, \gamma^{(\tau\sigma')})\) must end, and \(\mathfrak{L}^{*}\) must belong to a second face of \(\mathfrak{K}^{*}\) with normal \((\alpha^{(\tau'')}, \beta^{(\tau'')}, \gamma^{(\tau'')})\). Since in the same way the normals to the faces and edges that occur in \(\mathfrak{K}^{*}\) must all be found in \(\mathfrak{K}\) as well, we see that the numbers \(\nu\), \(\mu_1\), \(\mu_2\), \(\ldots\), \(\mu_{\nu}\), the directions
\[\begin{gathered} \alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)}; \quad \alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)}; \quad \alpha^{(\tau\sigma\varrho)}, \beta^{(\tau\sigma\varrho)}, \gamma^{(\tau\sigma\varrho)} \\ (\tau = 1, 2, \ldots, \nu; \sigma = 1, 2, \ldots, \mu_{\tau}; \varrho = 1, 2) \end{gathered},\]
and the correspondences \(\tau\), \(\sigma\), \(\varrho\); \(\tau\), \(\sigma'\), \(\varrho'\); \(\tau''\), \(\sigma''\), \(\varrho''\) that we introduced with the help of an arbitrary internal polyhedron \(\mathfrak{K}\) of the family have a fixed meaning for all the internal polyhedra of the family.

Let us see, too, how the quantities just named can be derived from the basic domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) themselves. For each domain \(\mathfrak{K}_i\) \((i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m)\) we take \(\{\mathfrak{F}_i^{(\tau)}\}\) to mean the supporting plane to \(\mathfrak{K}_i\) with normal \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\), and \(\mathfrak{F}_i^{(\tau)}\) to mean the set of points of \(\mathfrak{K}_i\) in \(\{\mathfrak{F}_i^{(\tau)}\}\); then in this plane \(\{\mathfrak{F}_i^{(\tau)}\}\) we take \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\) to mean the supporting line to \(\mathfrak{F}_i^{(\tau)}\) with normal \((\alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)})\), and \(\mathfrak{L}_i^{(\tau\sigma)}\) to mean the set of points of \(\mathfrak{F}_i^{(\tau)}\) in \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\); finally, we take \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\) to mean the point in \(\mathfrak{L}_i^{(\tau\sigma)}\) beyond which, in the direction \((\alpha^{(\tau\sigma\varrho)}, \beta^{(\tau\sigma\varrho)}, \gamma^{(\tau\sigma\varrho)})\), there is no further \NFolio{MK25}{186}point of \(\mathfrak{L}_i^{(\tau\sigma)}\). Then by \Go{en-20-s18}{§ 18} the following relations always hold for an arbitrary internal domain \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) of the family:
\[\EqKey{en-eq-1714-90}\mathfrak{F}^{(\tau)} = \sum s_i\mathfrak{F}_i^{(\tau)}, \quad \mathfrak{L}^{(\tau\sigma)} = \sum s_i\mathfrak{L}_i^{(\tau\sigma)}, \quad \mathfrak{p}^{(\tau\sigma\varrho)} = \sum s_i\mathfrak{p}_i^{(\tau\sigma\varrho)}. \tag{90}\]

Now for \(\mathfrak{K}\) every region \(\mathfrak{F}^{(\tau)}\) \((\tau = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \nu)\) must really be a polygon, so by the first relation here \(\mathfrak{F}_1^{(\tau)}\), \(\mathfrak{F}_2^{(\tau)}\), \(\ldots\), \(\mathfrak{F}_m^{(\tau)}\) cannot all be segments or points in \(m\) parallel lines; among these \(m\) regions we must therefore find either at least one polygon or at least two nonparallel segments. Thus all the directions \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\) that occur as outward normals to faces in \(\mathfrak{K}\) arise in two ways: \emph{First}, they include every direction that occurs as the outward normal to a face of any of the basic domains \(\mathfrak{K}_i\). \emph{Second}, whenever we find in any two of the basic domains \(\mathfrak{K}_i\), \(\mathfrak{K}_j\) \((i \neq j)\) two nonparallel edges \(\mathfrak{L}_i\), \(\mathfrak{L}_j\) such that the plane through \(\mathfrak{L}_i\) parallel to \(\mathfrak{L}_j\) is a supporting plane to \(\mathfrak{K}_i\) and the plane through \(\mathfrak{L}_j\) parallel to \(\mathfrak{L}_i\) is a supporting plane to \(\mathfrak{K}_j\), and the two planes as supporting planes have the same normal (not opposite normals), the normal in question always occurs among the directions \((\alpha^{(\tau)}, \beta^{(\tau)}, \gamma^{(\tau)})\) as well.

Here we must also bear the following in mind for those domains \(\mathfrak{K}_i\) that are polygons or segments. For a polygon, the plane of the polygon is a supporting plane to it with two opposite normals at the same time, and we must treat the region of the polygon as two faces of the polygon with the two normals in question, and count the sides of the polygon as edges of these faces. For a domain that is a segment, we must count the segment itself as an edge.

Each region \(\mathfrak{L}^{(\tau\sigma)}\) for the polyhedron \(\mathfrak{K}\) must really be a segment, so by the second equation in \Go{en-eq-1714-90}{(90)} there must be at least one segment in each case among the \(m\) regions \(\mathfrak{L}_1^{(\tau\sigma)}\), \(\mathfrak{L}_2^{(\tau\sigma)}\), \(\ldots\), \(\mathfrak{L}_m^{(\tau\sigma)}\). Thus for a given index \(\tau\) the directions \((\alpha^{(\tau\sigma)}, \beta^{(\tau\sigma)}, \gamma^{(\tau\sigma)})\) include every direction in \(\zeta^{(\tau)} = 0\) that occurs as the outward normal to an edge of a region \(\mathfrak{F}_i^{(\tau)}\) in a plane \(\{\mathfrak{F}_i^{(\tau)}\}\), and only these directions.

\Head{\SecKey{20-s20}\HeadMark{20-h1718}{§ 20. Volume and Center of Gravity in a Family of Polyhedra}§ 20. Volume and Center of Gravity in a Family of Polyhedra.}
Consider again a family of polyhedra with \(m\) basic domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\). We now seek to express the volume, and also the coordinates of the center of gravity, of an arbitrary domain \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) of the family as functions of the parameters \(s_i\). To this end we will \NFolio{MK25}{187}first show how such a region \(\mathfrak{K}\) is built up, in a certain way, entirely from tetrahedra.

We keep all the notation introduced in the preceding section, and to begin with we take the \(s_i\) all to be \(> 0\), so that \(\mathfrak{K}\) is an internal domain of the family. We choose an arbitrary point \(\mathfrak{k}\) in space, let \(a\), \(b\), \(c\) be its coordinates, and drop perpendiculars from \(\mathfrak{k}\) to the planes \(\{\mathfrak{F}^{(\tau)}\}\) of the individual faces \(\mathfrak{F}^{(\tau)}\) of \(\mathfrak{K}\) (for \(\tau = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \nu\)). We write \(C^{(\tau)}\) for the length of the perpendicular from \(\mathfrak{k}\) to the plane \(\{\mathfrak{F}^{(\tau)}\}\), giving it a negative sign if the plane has the point \(\mathfrak{k}\) and the interior of \(\mathfrak{K}\) on opposite sides, so that in every case \(C^{(\tau)}\) is the maximum of \(\alpha^{(\tau)}(x - a) + \beta^{(\tau)}(y - b) + \gamma^{(\tau)}(z - c)\) over the points with coordinates \(x\), \(y\), \(z\) in \(\mathfrak{K}\). For an arbitrary real quantity \(C\), we take \(\operatorname{sgn} C\) to mean the sign \(\pm 1\) of \(C\) if \(C \neq 0\), or the value zero if \(C = 0\). The whole polyhedron \(\mathfrak{K}\) is now built up in a certain way from the individual pyramids \(\mathfrak{k}\mathfrak{F}^{(\tau)}\), with \(\mathfrak{k}\) as their apex and the individual faces \(\mathfrak{F}^{(\tau)}\) as their bases. If \(\mathfrak{k}\) lies in the interior of \(\mathfrak{K}\), then we have \(C^{(\tau)} > 0\) for all these quantities, and the pyramids together cover exactly the region of \(\mathfrak{K}\), sharing points only on their boundaries. The same holds if \(\mathfrak{k}\) lies on the boundary of \(\mathfrak{K}\), except that then one or more of the quantities \(C^{(\tau)}\) are zero. If \(\mathfrak{k}\) lies outside \(\mathfrak{K}\), those pyramids \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) that correspond to values \(C^{(\tau)} > 0\) cover the smallest polyhedron \((\mathfrak{k}, \mathfrak{K})\) containing both \(\mathfrak{k}\) and \(\mathfrak{K}\) (see \Go{en-20-s16}{§ 16}), sharing points only on their boundaries; on the other hand, the pyramids that correspond to values \(C^{(\tau)} < 0\) make up exactly the \emph{cap} of \(\mathfrak{k}\) on \(\mathfrak{K}\) (if we leave out the points of the faces \(\mathfrak{F}^{(\tau)}\) themselves), and these pyramids too meet only on their boundaries. Finally, whenever \(C^{(\tau)} = 0\), the pyramid \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) in question reduces to a polygonal region, and so has volume \(= 0\).

We can therefore assert in every case a relation
\[\EqKey{en-eq-1721-91}[\mathfrak{K}] = \sum \operatorname{sgn} C^{(\tau)} \cdot [\mathfrak{k}\mathfrak{F}^{(\tau)}] \quad (\tau = 1, 2, \ldots, \nu) \tag{91}\]
for the region of the polyhedron \(\mathfrak{K}\) in the following sense: If we count each point of space that lies in any of the regions \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) with weight \(\operatorname{sgn} C^{(\tau)}\) for every region \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) to which it belongs, then, apart from the points in a finite number of polygonal regions, every point in \(\mathfrak{K}\) has total weight \(= 1\) and every point outside \(\mathfrak{K}\) has total weight \(= 0\). Now consider any function \(\Phi\) of the coordinates \(x\), \(y\), \(z\), and denote the value of the volume integral \NFolio{MK25}{188}\(\iiint \Phi dx dy dz\) over a region \(\mathfrak{R}\) (when the integral has a meaning) by \(J(\mathfrak{R})\). Then the values \(J(\mathfrak{K})\) and \(J(\mathfrak{k}\mathfrak{F}^{(\tau)})\) for the polyhedron \(\mathfrak{K}\) and the individual pyramids \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) must satisfy the following relation:
\[\EqKey{en-eq-1721-92}J(\mathfrak{K}) = \sum \operatorname{sgn} C^{(\tau)} \cdot J(\mathfrak{k}\mathfrak{F}^{(\tau)}) \quad (\tau = 1, 2, \ldots, \nu). \tag{92}\]

We next choose an arbitrary point \(\mathfrak{f}^{(\tau)}\) in each plane \(\{\mathfrak{F}^{(\tau)}\}\) and from it drop perpendiculars to all the lines \(\{\mathfrak{L}^{(\tau\sigma)}\}\) of the edges \(\mathfrak{L}^{(\tau\sigma)}\) of \(\mathfrak{F}^{(\tau)}\) (for \(\sigma = 1,\penalty300  2,\penalty300  \ldots,\penalty300  \mu_{\tau}\)). Let \(B^{(\tau\sigma)}\) be the length of the perpendicular from \(\mathfrak{f}^{(\tau)}\) to \(\{\mathfrak{L}^{(\tau\sigma)}\}\), taken with a negative sign if this line has the point \(\mathfrak{f}^{(\tau)}\) and the interior of \(\mathfrak{F}^{(\tau)}\) on opposite sides. Then the polygon \(\mathfrak{F}^{(\tau)}\) is made up by addition and subtraction of the individual triangles \(\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}\), with \(\mathfrak{f}^{(\tau)}\) as their apex and the edges \(\mathfrak{L}^{(\tau\sigma)}\) as their bases, in such a way that for the regions of these plane figures we can write the relation
\[\EqKey{en-eq-1722-93}[\mathfrak{F}^{(\tau)}] = \sum \operatorname{sgn} B^{(\tau\sigma)} \cdot [\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}] \quad (\sigma = 1, 2, \ldots, \mu_{\tau}) \tag{93}\]
in just the same sense as we set down formula \Go{en-eq-1721-91}{(91)} above. This way of putting together the polygon \(\mathfrak{F}^{(\tau)}\) is matched by a certain way of building up the pyramid \(\mathfrak{k}\mathfrak{F}^{(\tau)}\) from the individual tetrahedra \(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}\), with \(\mathfrak{k}\) as their apex and the triangles \(\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}\) as their bases, so that we can develop formula \Go{en-eq-1721-92}{(92)} further into the equation
\[J(\mathfrak{K}) = \sum \operatorname{sgn}(B^{(\tau\sigma)}C^{(\tau)}) \cdot J(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}) \quad \left(\begin{aligned} \tau &= 1, 2, \ldots, \nu \\ \sigma &= 1, 2, \ldots, \mu_{\tau} \end{aligned}\right). \tag{94}\]

Finally, in each line \(\{\mathfrak{L}^{(\tau\sigma)}\}\) we choose an arbitrary point \(\mathfrak{l}^{(\tau\sigma)}\) as well; we stipulate that for any two systems of indices \(\tau\sigma\) and \(\tau''\sigma''\) for which, by \Go{en-20-s19}{§ 19}, \(\mathfrak{L}^{(\tau''\sigma'')} = \mathfrak{L}^{(\tau\sigma)}\), we always choose \(\mathfrak{l}^{(\tau''\sigma'')}\) to be the same point as \(\mathfrak{l}^{(\tau\sigma)}\). Next let \(A^{(\tau\sigma\varrho)}\) be the distance from \(\mathfrak{l}^{(\tau\sigma)}\) to the vertex \(\mathfrak{p}^{(\tau\sigma\varrho)}\) of \(\mathfrak{L}^{(\tau\sigma)}\) (for \(\varrho = 1, 2\)), taken with a negative sign if \(\mathfrak{l}^{(\tau\sigma)}\) is on the opposite side of the vertex \(\mathfrak{p}^{(\tau\sigma\varrho)}\) from the other endpoint of the segment \(\mathfrak{L}^{(\tau\sigma)}\). The segment \(\mathfrak{L}^{(\tau\sigma)}\) is composed of the two pieces \(\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) \((\varrho = 1, 2)\) in such a way that for these regions in the line \(\{\mathfrak{L}^{(\tau\sigma)}\}\) we have the relation
\[\EqKey{en-eq-1723-95}[\mathfrak{L}^{(\tau\sigma)}] = \sum \operatorname{sgn} A^{(\tau\sigma\varrho)} \cdot [\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}] \quad (\varrho = 1, 2) \tag{95}\]
in a sense corresponding to that in which formula \Go{en-eq-1722-93}{(93)} represented a relation between plane regions. From this decomposition \Go{en-eq-1723-95}{(95)} follows a corresponding decomposition of the triangle \(\mathfrak{f}^{(\tau)}\mathfrak{L}^{(\tau\sigma)}\) into two triangles \(\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\), and this in turn gives a way to build up \(\mathfrak{F}^{(\tau)}\) from the triangles \(\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\): \NFolio{MK25}{189}\[\EqKey{en-eq-1723-96}[\mathfrak{F}^{(\tau)}] = \sum \operatorname{sgn}(A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}) \cdot [\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}] \quad \left(\begin{gathered} \sigma = 1, 2, \ldots, \mu_{\tau} \\ \varrho = 1, 2 \end{gathered}\right); \tag{96}\]
and finally we can build up the polyhedron \(\mathfrak{K}\) from the tetrahedra \(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\):
\[[\mathfrak{K}] = \sum \operatorname{sgn}(A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}C^{(\tau)}) \cdot [\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}] \quad \left(\begin{gathered} \tau = 1, 2, \ldots, \nu \\ \sigma = 1, 2, \ldots, \mu_{\tau} \\ \varrho = 1, 2 \end{gathered}\right). \tag{97}\]
This last decomposition of \(\mathfrak{K}\) finally gives us the relation for the integral \(J(\mathfrak{K})\):
\[\EqKey{en-eq-1723-98}J(\mathfrak{K}) = \sum \operatorname{sgn}(A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}C^{(\tau)}) \cdot J(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}). \tag{98}\]

We write \(V\) for the volume of \(\mathfrak{K}\), \(F^{(\tau)}\) for the area of \(\mathfrak{F}^{(\tau)}\), and \(L^{(\tau\sigma)}\) for the length of \(\mathfrak{L}^{(\tau\sigma)}\). The length of the segment \(\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) is the absolute value of \(A^{(\tau\sigma\varrho)}\), the area of the triangle \(\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) is the product of this length and the absolute value of \(\frac{1}{2}B^{(\tau\sigma)}\), and the volume of the tetrahedron \(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) is the product of this area and the absolute value of \(\frac{1}{3}C^{(\tau)}\). Thus, if we take \(\Phi = 1\), \Go{en-eq-1723-98}{(98)} gives in particular
\[\EqKey{en-eq-1724-99}V = \frac{1}{6}\sum_{\tau, \sigma, \varrho} A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}C^{(\tau)} \quad \left(\begin{gathered} \tau = 1, 2, \ldots, \nu \\ \sigma = 1, 2, \ldots, \mu_{\tau} \\ \varrho = 1, 2 \end{gathered}\right), \tag{99}\]
while from \Go{en-eq-1723-96}{(96)} and \Go{en-eq-1723-95}{(95)} we get in the same way:
\[\EqKey{en-eq-1724-100}F^{(\tau)} = \frac{1}{2}\sum_{\sigma, \varrho} A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}, \quad L^{(\tau\sigma)} = A^{(\tau\sigma 1)} + A^{(\tau\sigma 2)}. \tag{100}\]

Next we take \(\Phi = x\) and denote the integral \(\iiint x dx dy dz\) over the polyhedron \(\mathfrak{K}\) by \(\mathfrak{X}\). If we call the \(x\)-coordinates of \(\mathfrak{k}\), \(\mathfrak{f}^{(\tau)}\), \(\mathfrak{l}^{(\tau\sigma)}\), \(\mathfrak{p}^{(\tau\sigma\varrho)}\) respectively \(a\), \(a^{(\tau)}\), \(a^{(\tau\sigma)}\), \(a^{(\tau\sigma\varrho)}\), then the value of the corresponding volume integral over the region of the tetrahedron \(\mathfrak{k}\mathfrak{f}^{(\tau)}\mathfrak{l}^{(\tau\sigma)}\mathfrak{p}^{(\tau\sigma\varrho)}\) is the product of the volume of this tetrahedron and
\[\frac{1}{4}(a + a^{(\tau)} + a^{(\tau\sigma)} + a^{(\tau\sigma\varrho)}),\]
so that \Go{en-eq-1723-98}{(98)} for \(\Phi = x\) gives the relation
\[\EqKey{en-eq-1725-101}\mathfrak{X} = \frac{1}{24}\sum_{\tau, \sigma, \varrho} (a + a^{(\tau)} + a^{(\tau\sigma)} + a^{(\tau\sigma\varrho)})A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}C^{(\tau)}. \tag{101}\]

We now make the following choices for the auxiliary points \(\mathfrak{k}\), \(\mathfrak{f}^{(\tau)}\), \(\mathfrak{l}^{(\tau\sigma)}\). First, for every index \(i = 1,\penalty300  2,\penalty300  \ldots,\penalty300  m\) and all the relevant \(\tau\), \(\sigma\), we choose an arbitrary point \(\mathfrak{k}_i\), then an arbitrary point \(\mathfrak{f}_i^{(\tau)}\) in the supporting plane \(\{\mathfrak{F}_i^{(\tau)}\}\) to \(\mathfrak{K}_i\), and an arbitrary point \(\mathfrak{l}_i^{(\tau\sigma)}\) in the supporting line \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\) to \(\mathfrak{F}_i^{(\tau)}\); but for any two systems \NFolio{MK25}{190}\(\tau\), \(\sigma\) and \(\tau''\), \(\sigma''\) paired as in \Go{en-20-s19}{§ 19}, with \(\{\mathfrak{L}_i^{(\tau''\sigma'')}\} = \{\mathfrak{L}_i^{(\tau\sigma)}\}\), we always choose \(\mathfrak{l}_i^{(\tau''\sigma'')} = \mathfrak{l}_i^{(\tau\sigma)}\). Then for an arbitrary domain \(\mathfrak{K} = \sum s_i\mathfrak{K}_i\) of the family we define the points \(\mathfrak{k}\), \(\mathfrak{f}^{(\tau)}\), \(\mathfrak{l}^{(\tau\sigma)}\) by the formulas
\[\EqKey{en-eq-1726-102}\mathfrak{k} = \sum s_i\mathfrak{k}_i, \quad \mathfrak{f}^{(\tau)} = \sum s_i\mathfrak{f}_i^{(\tau)}, \quad \mathfrak{l}^{(\tau\sigma)} = \sum s_i\mathfrak{l}_i^{(\tau\sigma)} \quad (i = 1, 2, \ldots, m). \tag{102}\]
By \Go{en-20-s18}{§ 18}, \(\mathfrak{f}^{(\tau)}\) will then indeed lie in the supporting plane \(\{\mathfrak{F}^{(\tau)}\}\) to \(\mathfrak{K}\) and \(\mathfrak{l}^{(\tau\sigma)}\) in the supporting line \(\{\mathfrak{L}^{(\tau\sigma)}\}\) to \(\mathfrak{F}^{(\tau)}\) in each case, as we require. We also note that the following formulas hold for the vertices \(\mathfrak{p}^{(\tau\sigma\varrho)}\) of \(\mathfrak{K}\):
\[\EqKey{en-eq-1726-103}\mathfrak{p}^{(\tau\sigma\varrho)} = \sum s_i\mathfrak{p}_i^{(\tau\sigma\varrho)} \quad (i = 1, 2, \ldots, m). \tag{103}\]

If we introduce the substitution \(S^{(\tau\sigma\varrho)}\) as in \Go{en-eq-1709-89}{(89)}, then \(C^{(\tau)}\) is the difference of the values of \(\zeta^{(\tau)}\) at \(\mathfrak{f}^{(\tau)}\) and \(\mathfrak{k}\), \(B^{(\tau\sigma)}\) is the difference of the values of \(\eta^{(\tau\sigma)}\) at \(\mathfrak{l}^{(\tau\sigma)}\) and \(\mathfrak{f}^{(\tau)}\), and finally \(A^{(\tau\sigma\varrho)}\) is the difference of the values of \(\xi^{(\tau\sigma\varrho)}\) at \(\mathfrak{p}^{(\tau\sigma\varrho)}\) and \(\mathfrak{l}^{(\tau\sigma)}\). If we denote, for \(\mathfrak{K}_i\), the difference of the \(\zeta^{(\tau)}\) values at \(\mathfrak{f}_i^{(\tau)}\) and \(\mathfrak{k}_i\) by \(C_i^{(\tau)}\), that of the \(\eta^{(\tau\sigma)}\) values at \(\mathfrak{l}_i^{(\tau\sigma)}\) and \(\mathfrak{f}_i^{(\tau)}\) by \(B_i^{(\tau\sigma)}\), and that of the \(\xi^{(\tau\sigma\varrho)}\) values at \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\) and \(\mathfrak{l}_i^{(\tau\sigma)}\) by \(A_i^{(\tau\sigma\varrho)}\), then \Go{en-eq-1726-102}{(102)} and \Go{en-eq-1726-103}{(103)} give the relations:
\[\EqKey{en-eq-1727-104}C^{(\tau)} = \sum s_iC_i^{(\tau)}, \quad B^{(\tau\sigma)} = \sum s_iB_i^{(\tau\sigma)}, \quad A^{(\tau\sigma\varrho)} = \sum s_iA_i^{(\tau\sigma\varrho)}. \tag{104}\]
These equations give us from \Go{en-eq-1724-100}{(100)}
\[\EqKey{en-eq-1727-105}L^{(\tau\sigma)} = \sum L_g^{(\tau\sigma)}s_g, \quad F^{(\tau)} = \sum F_{gh}^{(\tau)}s_gs_h \quad (g, h = 1, 2, \ldots, m), \tag{105}\]
if we set
\[L_g^{(\tau\sigma)} = A_g^{(\tau\sigma 1)} + A_g^{(\tau\sigma 2)}, \quad F_{gh}^{(\tau)} = \frac{1}{2}\sum_{\sigma, \varrho} A_g^{(\tau\sigma\varrho)}B_h^{(\tau\sigma)}. \tag{106}\]
From \Go{en-eq-1724-99}{(99)} we get
\[\EqKey{en-eq-1727-107}V = \sum V_{ghj}s_gs_hs_j \quad (g, h, j = 1, 2, \ldots, m), \tag{107}\]
if we introduce
\[\EqKey{en-eq-1727-108}V_{ghj} = \frac{1}{6}\sum_{\tau, \sigma, \varrho} A_g^{(\tau\sigma\varrho)}B_h^{(\tau\sigma)}C_j^{(\tau)}. \tag{108}\]
Thus the volume \(V\) of the polyhedron \(\mathfrak{K}\) is a homogeneous function of degree three in the parameters \(s_1\), \(s_2\), \(\ldots\), \(s_m\).

In particular, and we will sometimes make use of this, we can choose every point \(\mathfrak{k}_i\) in the domain \(\mathfrak{K}_i\) itself, every point \(\mathfrak{f}_i^{(\tau)}\) in the domain \(\mathfrak{F}_i^{(\tau)}\) itself, and every point \(\mathfrak{l}_i^{(\tau\sigma)}\) in the domain \(\mathfrak{L}_i^{(\tau\sigma)}\) itself. If we then use formulas \Go{en-eq-1726-102}{(102)}, we see from relations \Go{en-eq-1697-88}{(88)} in \Go{en-20-s18}{§ 18} that for arbitrary values \(s_i \geqq 0\), \(\mathfrak{k}\) will always lie in \(\mathfrak{K}\) itself, \(\mathfrak{f}^{(\tau)}\) in \(\mathfrak{F}^{(\tau)}\) itself, and \(\mathfrak{l}^{(\tau\sigma)}\) in \(\mathfrak{L}^{(\tau\sigma)}\) itself, and as a result the quantities \(A^{(\tau\sigma\varrho)}\), \(B^{(\tau\sigma)}\), \(C^{(\tau)}\) will always all be \(\geqq 0\).

If we further denote the \(x\)-coordinates of \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\), \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\) by \(a_i\), \(a_i^{(\tau)}\), \(a_i^{(\tau\sigma)}\), \(a_i^{(\tau\sigma\varrho)}\) in that order, then \Go{en-eq-1726-103}{(103)} and \Go{en-eq-1726-102}{(102)} give the equations:
\[\EqKey{en-eq-1729-109}a = \sum s_ia_i, \quad a^{(\tau)} = \sum s_ia_i^{(\tau)}, \quad a^{(\tau\sigma)} = \sum s_ia_i^{(\tau\sigma)}, \quad a^{(\tau\sigma\varrho)} = \sum s_ia_i^{(\tau\sigma\varrho)}. \tag{109}\]
\NFolio{MK25}{191}From \Go{en-eq-1725-101}{(101)} we see that the integral \(\mathfrak{X}\) for \(\mathfrak{K}\) is a homogeneous function of degree four in \(s_1\), \(s_2\), \(\ldots\), \(s_m\).

The decomposition of a domain \(\mathfrak{K}\) on which we have based our discussion can plainly be extended to the boundary domains of the family as well, so that all the formulas developed here still hold for values of the parameters \(s_i\) some or all of which are zero.

We will now try to extend what we have developed here from polyhedra to arbitrary convex bodies. To this end we must first of all examine the expressions \(F_{gh}^{(\tau)}\) and \(V_{ghj}\) more closely.

\Head{\SecKey{20-s21}\HeadMark{20-h1732}{§ 21. The Mixed Volume of Three Polyhedra}§ 21. The Mixed Volume of Three Polyhedra.}
The \(m\) given basic domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) need not be distinct; we can include one and the same domain more than once in this list, which merely modifies somewhat the meaning of the parameters \(s_1\), \(s_2\), \(\ldots\), \(s_m\) without changing the family \(\sum s_i\mathfrak{K}_i\) as a whole. It will therefore be enough to consider the expressions \(F_{12}^{(\tau)}\), \(V_{123}\) with distinct indices, taking \(m \geqq 2\) for the first expression and \(m \geqq 3\) for the second. Our first task now is to prove the following theorem:

\emph{The value of the expression \(F_{12}^{(\tau)}\) does not change if we interchange the indices \(1\) and \(2\) in it; the expression \(V_{123}\) retains its value under every permutation of the indices \(1, 2, 3\).}

It will then follow that the coefficient of \(s_1s_2\) in expression \Go{en-eq-1727-105}{(105)} for \(F^{(\tau)}\) is exactly \(= 2F_{12}^{(\tau)}\) and the coefficient of \(s_1s_2s_3\) in expression \Go{en-eq-1727-107}{(107)} for \(V\) is exactly \(= 6V_{123}\), and consequently that the values of \(F_{12}^{(\tau)}\) and \(V_{123}\) are completely independent of the choice of auxiliary points \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\).

To prove that theorem, we first note that we can arrange these auxiliary points so that the following conditions hold:

I. Whatever choice we make for \(\mathfrak{k}_i\), we are to take \(\mathfrak{f}_i^{(\tau)}\) specifically to be the foot of the perpendicular dropped from \(\mathfrak{k}_i\) to the plane \(\{\mathfrak{F}_i^{(\tau)}\}\), and \(\mathfrak{l}_i^{(\tau\sigma)}\) to be the foot of the perpendicular dropped from \(\mathfrak{k}_i\) to the line \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\) (that is, also the foot of the perpendicular dropped from \(\mathfrak{f}_i^{(\tau)}\) to \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\)). With this choice \(A_i^{(\tau\sigma\varrho)}\), \(B_i^{(\tau\sigma)}\), \(C_i^{(\tau)}\) are simply the differences of the coordinates \(\xi^{(\tau\sigma\varrho)}\), \(\eta^{(\tau\sigma)}\), \(\zeta^{(\tau)}\) for \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\) and \(\mathfrak{k}_i\), and when we use formulas \Go{en-eq-1726-102}{(102)}, the pairs \(\mathfrak{k}\) and \(\mathfrak{f}^{(\tau)}\), \(\mathfrak{f}^{(\tau)}\) and \(\mathfrak{l}^{(\tau\sigma)}\), \(\mathfrak{l}^{(\tau\sigma)}\) and \(\mathfrak{p}^{(\tau\sigma\varrho)}\) always lie on three lines parallel respectively to the \(\zeta^{(\tau)}\), \(\eta^{(\tau\sigma)}\), \(\xi^{(\tau\sigma\varrho)}\) axes of the substitution \(S^{(\tau\sigma\varrho)}\), so that, for example, the \(x\)-coordinates of the \NFolio{MK25}{192}points in question will satisfy the equations
\[\EqKey{en-eq-1737-110}a^{(\tau)} - a = \alpha^{(\tau)}C^{(\tau)}, \quad a^{(\tau\sigma)} - a^{(\tau)} = \alpha^{(\tau\sigma)}B^{(\tau\sigma)}, \quad a^{(\tau\sigma\varrho)} - a^{(\tau\sigma)} = \alpha^{(\tau\sigma\varrho)}A^{(\tau\sigma\varrho)}. \tag{110}\]

II. Furthermore, \(\mathfrak{k}_1\), \(\mathfrak{k}_2\), \(\ldots\), \(\mathfrak{k}_m\) are all to fall at one and the same point \(\mathfrak{k}_0\) in space, with coordinates \(a_0\), \(b_0\), \(c_0\). For the point \(\mathfrak{k}\) associated with an arbitrary domain \(\mathfrak{K}\), we then have \(\mathfrak{k} = (s_1 + s_2 + \cdots + s_m)\mathfrak{k}_0\).

With these restrictions I and II, only the coordinates of the point \(\mathfrak{k}_0\) would in the end remain arbitrary. But by choosing \(\mathfrak{k}_0\) suitably we would still be able to place a single point \(\mathfrak{l}_1^{(\tau\sigma)}\) anywhere on \(\{\mathfrak{L}_1^{(\tau\sigma)}\}\), or a single point \(\mathfrak{f}_2^{(\tau)}\) anywhere in \(\{\mathfrak{F}_2^{(\tau)}\}\), or to choose \(\mathfrak{k}\) arbitrarily.

For now let the auxiliary points \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) still be as general as they were in \Go{en-20-s20}{§ 20}. The quantity
\[L_1^{(\tau\sigma)} = A_1^{(\tau\sigma 1)} + A_1^{(\tau\sigma 2)} \tag{111}\]
is the length of the edge \(\mathfrak{L}_1^{(\tau\sigma)}\), and so is completely independent of the position of \(\mathfrak{l}_1^{(\tau\sigma)}\), a fact that rests on the equations
\[\alpha^{(\tau\sigma 1)} + \alpha^{(\tau\sigma 2)} = 0, \quad \beta^{(\tau\sigma 1)} + \beta^{(\tau\sigma 2)} = 0, \quad \gamma^{(\tau\sigma 1)} + \gamma^{(\tau\sigma 2)} = 0. \tag{112}\]
We can then write
\[\EqKey{en-eq-1740-113}F_{12}^{(\tau)} = \frac{1}{2}\sum_{\sigma, \varrho} A_1^{(\tau\sigma\varrho)}B_2^{(\tau\sigma)} = \frac{1}{2}\sum_{\sigma} L_1^{(\tau\sigma)}B_2^{(\tau\sigma)} \quad \left(\begin{gathered} \sigma = 1, 2, \ldots, \mu_{\tau} \\ \varrho = 1, 2 \end{gathered}\right); \tag{113}\]
thus the expression \(F_{12}^{(\tau)}\) is completely independent of the choice of the points \(\mathfrak{l}_1^{(\tau\sigma)}\) and could now vary only with the position of \(\mathfrak{f}_2^{(\tau)}\).

Now however we choose \(\mathfrak{f}_2^{(\tau)}\) in the plane \(\{\mathfrak{F}_2^{(\tau)}\}\), we can still arrange the points \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) to meet all the requirements I and II. By I the values of \(\xi^{(\tau\sigma\varrho)}\), \(\eta^{(\tau\sigma)}\) at \(\mathfrak{p}_1^{(\tau\sigma\varrho)} - \mathfrak{k}_1\) are then \(A_1^{(\tau\sigma\varrho)}\), \(B_1^{(\tau\sigma)}\), and at \(\mathfrak{p}_2^{(\tau\sigma\varrho)} - \mathfrak{k}_2\) they are \(A_2^{(\tau\sigma\varrho)}\), \(B_2^{(\tau\sigma)}\), and by II we are to have \(\mathfrak{k}_1 = \mathfrak{k}_2 = \mathfrak{k}_0\). Thus the orthogonal projections of the three points \(\mathfrak{k}_0\mathfrak{p}_1^{(\tau\sigma\varrho)}\mathfrak{p}_2^{(\tau\sigma\varrho)}\) onto the plane \(\zeta^{(\tau)} = 0\) give a triangle in that plane whose area is the absolute value of
\[\EqKey{en-eq-1741-114}\frac{1}{2}(A_1^{(\tau\sigma\varrho)}B_2^{(\tau\sigma)} - A_2^{(\tau\sigma\varrho)}B_1^{(\tau\sigma)}), \tag{114}\]
while the sign of this determinant is negative only if the indicated order of the vertices gives this triangle a sense of traversal opposite to that of a triangle in the same plane \(\zeta^{(\tau)} = 0\) whose three vertices are taken in order at the origin, on the positive \(\xi^{(\tau\sigma\varrho)}\) axis, and on the positive \(\eta^{(\tau\sigma)}\) axis.

\NFolio{MK25}{193}Now by what we showed in \Go{en-20-s19}{§ 19}, to every system of indices \(\tau\), \(\sigma\), \(\varrho\) there corresponds a particular second system \(\tau\), \(\sigma'\), \(\varrho'\) \((\sigma'\neq\sigma)\), with \(\mathfrak{p}_1^{(\tau\sigma\varrho)}=\mathfrak{p}_1^{(\tau\sigma'\varrho')}\) and \(\mathfrak{p}_2^{(\tau\sigma\varrho)}=\mathfrak{p}_2^{(\tau\sigma'\varrho')}\) always holding, while for the two orthogonal substitutions \(S^{(\tau\sigma\varrho)}\) and \(S^{(\tau\sigma'\varrho')}\), in their common coordinate plane \(\zeta^{(\tau)}=0\), the system of the \(\xi^{(\tau\sigma\varrho)}\) and \(\eta^{(\tau\sigma)}\) axes on the one hand and the system of the \(\xi^{(\tau\sigma'\varrho')}\) and \(\eta^{(\tau\sigma')}\) axes on the other are oppositely oriented. In view of the meaning we have just given to expression \Go{en-eq-1741-114}{(114)}, these facts imply that it must simply change to its negative when we interchange \(\tau\), \(\sigma\), \(\varrho\) and \(\tau\), \(\sigma'\), \(\varrho'\), so we always have
\[\EqKey{en-eq-1742-115}A_1^{(\tau\sigma\varrho)}B_2^{(\tau\sigma)}+A_1^{(\tau\sigma'\varrho')}B_2^{(\tau\sigma')}=A_2^{(\tau\sigma\varrho)}B_1^{(\tau\sigma)}+A_2^{(\tau\sigma'\varrho')}B_1^{(\tau\sigma')}. \tag{115}\]
If we now group the terms in the expression for \(F_{12}^{(\tau)}\) in pairs, joining to each term for a system of indices \(\tau\), \(\sigma\), \(\varrho\) the term for the corresponding system of indices \(\tau\), \(\sigma'\), \(\varrho'\), we see that
\[\EqKey{en-eq-1742-116}F_{12}^{(\tau)}=\frac{1}{2}\sum_{\sigma,\varrho}A_2^{(\tau\sigma\varrho)}B_1^{(\tau\sigma)}=F_{21}^{(\tau)}=\frac{1}{2}\sum_{\sigma}L_2^{(\tau\sigma)}B_1^{(\tau\sigma)}. \tag{116}\]

Suppose now that the domain \(\mathfrak{K}_2\) undergoes a translation parallel to the plane \(\{\mathfrak{F}_2^{(\tau)}\}\), so that \(\mathfrak{F}_2^{(\tau)}\) undergoes the same translation in this plane, and let us keep the point \(\mathfrak{k}_1=\mathfrak{k}_2\) and restrictions I and II fixed. Then all the lengths \(L_2^{(\tau\sigma)}\) and the values \(B_1^{(\tau\sigma)}\), \(A_1^{(\tau\sigma\varrho)}\) remain unchanged; so \(F_{21}^{(\tau)}\) does not change either. But relation \Go{en-eq-1742-116}{(116)} still holds as well, and so the value of the expression \(F_{12}^{(\tau)}\) stays the same too. Now translating \(\mathfrak{F}_2^{(\tau)}\) in the plane \(\{\mathfrak{F}_2^{(\tau)}\}\) while keeping \(\mathfrak{f}_2^{(\tau)}\) fixed amounts, when we form expression \Go{en-eq-1740-113}{(113)} for \(F_{12}^{(\tau)}\), to translating the point \(\mathfrak{f}_2^{(\tau)}\) in the opposite direction while keeping the region \(\mathfrak{F}_2^{(\tau)}\) fixed. Thus, finally, the value of \(F_{12}^{(\tau)}\) is independent of the position of \(\mathfrak{f}_2^{(\tau)}\) as well. At the same time we see that \(F_{12}^{(\tau)}=F_{21}^{(\tau)}\) holds in general, and that \(F_{12}^{(\tau)}\) always retains its value under an arbitrary translation of \(\mathfrak{F}_1^{(\tau)}\) or of \(\mathfrak{F}_2^{(\tau)}\).

The quantity \(B_2^{(\tau\sigma)}\) is the difference of the \(\eta^{(\tau\sigma)}\) values at \(\mathfrak{p}_2^{(\tau\sigma\varrho)}\) and at \(\mathfrak{k}_2\); the second of these values is \(=a_2\alpha^{(\tau\sigma)}+b_2\beta^{(\tau\sigma)}+c_2\gamma^{(\tau\sigma)}\). Now since the value of \(F_{12}^{(\tau)}\) does not depend on the position of \(\mathfrak{k}_2\), we read off from \Go{en-eq-1740-113}{(113)} the three equations:
\[\sum_{\sigma}\alpha^{(\tau\sigma)}L_1^{(\tau\sigma)}=0,\quad \sum_{\sigma}\beta^{(\tau\sigma)}L_1^{(\tau\sigma)}=0,\quad \sum_{\sigma}\gamma^{(\tau\sigma)}L_1^{(\tau\sigma)}=0\,(\sigma=1,2,\ldots,\mu_{\tau}). \tag{117}\]

Now for \(\mathfrak{f}_2^{(\tau)}\) let us choose, in particular, an interior point of the polygon in its plane if \(\mathfrak{F}_2^{(\tau)}\) is a polygon, a point of the segment other than its endpoints if \(\mathfrak{F}_2^{(\tau)}\) is a segment, and the point itself if \(\mathfrak{F}_2^{(\tau)}\) is a point. In the first case we have \(B_2^{(\tau\sigma)}>0\) for all these quantities; in the second they are all \(>0\) except for the two that correspond to the two \NFolio{MK25}{194}normals to the segment in the plane \(\{\mathfrak{F}_2^{(\tau)}\}\), which are \(=0\); and in the third we have \(B_2^{(\tau\sigma)}=0\) for all of them. From the second expression in \Go{en-eq-1740-113}{(113)} we then see that \(F_{12}^{(\tau)}\) is always \(\geqq 0\), and is \(=0\) only if at least one of the regions \(\mathfrak{F}_1^{(\tau)}\) and \(\mathfrak{F}_2^{(\tau)}\) is a point or if the two lie in parallel lines. Moreover, if this second exception does not occur, the plane \(\zeta^{(\tau)}=0\) is completely determined by \(\mathfrak{F}_1^{(\tau)}\) and \(\mathfrak{F}_2^{(\tau)}\). And since in \Go{en-eq-1740-113}{(113)} a nonzero term can surely correspond only to indices \(\sigma\) for which \(L_1^{(\tau\sigma)}>0\), that is, to actual edges of \(\mathfrak{F}_1^{(\tau)}\), we see that the value of \(F_{12}^{(\tau)}\) in any event depends entirely on the two regions \(\mathfrak{F}_1^{(\tau)}\), \(\mathfrak{F}_2^{(\tau)}\), and not at all on the other regions \(\mathfrak{F}_3^{(\tau)}\), \(\ldots\), \(\mathfrak{F}_m^{(\tau)}\) under consideration. The expression \(F_{11}^{(\tau)}\), to which \(F_{12}^{(\tau)}\) reduces when \(\mathfrak{F}_2^{(\tau)}\) becomes identical with \(\mathfrak{F}_1^{(\tau)}\), is the area of \(\mathfrak{F}_1^{(\tau)}\). We will call the value of \(F_{12}^{(\tau)}\) the \emph{mixed area} of \(\mathfrak{F}_1^{(\tau)}\) and \(\mathfrak{F}_2^{(\tau)}\).

Now we have
\[\EqKey{en-eq-1746-118}V_{123}=\frac{1}{6}\sum_{\tau,\sigma,\varrho}A_1^{(\tau\sigma\varrho)}B_2^{(\tau\sigma)}C_3^{(\tau)}=\frac{1}{3}\sum_{\tau}F_{12}^{(\tau)}C_3^{(\tau)}, \tag{118}\]
and we can write a corresponding expression for \(V_{213}\); so by \Go{en-eq-1742-116}{(116)} we have \(V_{123}=V_{213}\).

We next consider the transposition of 2 and 3 in the expression \(V_{123}\). By equation \Go{en-eq-1746-118}{(118)} and our last results about the quantities \(F_{12}^{(\tau)}\), \(V_{123}\) could now depend only on the position of the point \(\mathfrak{k}_3\). Whatever choice we make for \(\mathfrak{k}_3\), we can still impose restrictions I and II. Then the coordinates \(\eta^{(\tau\sigma)}\), \(\zeta^{(\tau)}\) of \(\mathfrak{p}_2^{(\tau\sigma\varrho)}-\mathfrak{k}_2\) are \(B_2^{(\tau\sigma)}\), \(C_2^{(\tau)}\), and those of \(\mathfrak{p}_3^{(\tau\sigma\varrho)}-\mathfrak{k}_3\) are \(B_3^{(\tau\sigma)}\), \(C_3^{(\tau)}\). At the same time we are to have \(\mathfrak{k}_2=\mathfrak{k}_3=\mathfrak{k}_0\), so the triangle formed by projecting \(\mathfrak{k}_0\mathfrak{p}_2^{(\tau\sigma\varrho)}\mathfrak{p}_3^{(\tau\sigma\varrho)}\) orthogonally onto the plane \(\xi^{(\tau\sigma\varrho)}=0\) has area equal to the absolute value of
\[\EqKey{en-eq-1747-119}\frac{1}{2}(B_2^{(\tau\sigma)}C_3^{(\tau)}-B_3^{(\tau\sigma)}C_2^{(\tau)}), \tag{119}\]
while the sign of this determinant is negative when the indicated order of the vertices gives this triangle a sense of traversal opposite to that of a triangle in the same plane \(\xi^{(\tau\sigma\varrho)}=0\) whose vertices are taken in order at the origin, on the positive \(\eta^{(\tau\sigma)}\) axis, and on the positive \(\zeta^{(\tau)}\) axis.

Now by \Go{en-20-s19}{§ 19}, to every system of indices \(\tau\), \(\sigma\), \(\varrho\) there corresponds a particular second system \(\tau''\), \(\sigma''\), \(\varrho''\) \((\tau''\neq\tau)\), with \(\mathfrak{p}_2^{(\tau\sigma\varrho)}=\mathfrak{p}_2^{(\tau''\sigma''\varrho'')}\), \(\mathfrak{p}_3^{(\tau\sigma\varrho)}=\mathfrak{p}_3^{(\tau''\sigma''\varrho'')}\), and also \(\xi^{(\tau\sigma\varrho)}=\xi^{(\tau''\sigma''\varrho'')}\) always holding. Thus the two substitutions \(S^{(\tau\sigma\varrho)}\) and \(S^{(\tau''\sigma''\varrho'')}\) have the \(\xi\) axis in common, but in their common plane \(\xi^{(\tau\sigma\varrho)}=\xi^{(\tau''\sigma''\varrho'')}=0\) the system of the \(\eta^{(\tau\sigma)}\) and \NFolio{MK25}{195}\(\zeta^{(\tau)}\) axes on the one hand and the system of the \(\eta^{(\tau''\sigma'')}\) and \(\zeta^{(\tau'')}\) axes on the other are oppositely oriented. From the meaning just given for expression \Go{en-eq-1747-119}{(119)}, we see that when \(\tau\), \(\sigma\), \(\varrho\) is replaced by \(\tau''\), \(\sigma''\), \(\varrho''\), this expression changes to its negative, so we always have
\[\EqKey{en-eq-1748-120}B_2^{(\tau\sigma)}C_3^{(\tau)}+B_2^{(\tau''\sigma'')}C_3^{(\tau'')}=B_3^{(\tau\sigma)}C_2^{(\tau)}+B_3^{(\tau''\sigma'')}C_2^{(\tau'')}, \tag{120}\]
and in addition
\[\EqKey{en-eq-1748-121}A_1^{(\tau\sigma\varrho)}=A_1^{(\tau''\sigma''\varrho'')}. \tag{121}\]
holds. If we now group the terms in \(V_{123}\) in pairs, joining to each term for a system of indices \(\tau\), \(\sigma\), \(\varrho\) the term for the corresponding system \(\tau''\), \(\sigma''\), \(\varrho''\), \Go{en-eq-1748-120}{(120)} and \Go{en-eq-1748-121}{(121)} show at once that \(V_{123}=V_{132}\).

If we now subject \(\mathfrak{K}_3\) to an arbitrary translation while keeping \(\mathfrak{k}_3\) and assumptions I and II fixed, all the quantities in the expression
\[V_{132}=\frac{1}{3}\sum F_{13}^{(\tau)}C_2^{(\tau)}\]
remain unchanged, as does the last relation, so that \(V_{123}\) cannot change either. But for the expression \(V_{123}\) in \Go{en-eq-1746-118}{(118)}, translating \(\mathfrak{K}_3\) while keeping \(\mathfrak{k}_3\) fixed is equivalent to translating \(\mathfrak{k}_3\) in the opposite direction while keeping \(\mathfrak{K}_3\) fixed, so the value of \(V_{123}\) is independent of the position of \(\mathfrak{k}_3\) as well. At the same time we see that \(V_{123}=V_{132}\) holds in full generality. If \(H_3(u,v,w)\) denotes the supporting plane function of \(\mathfrak{K}_3\), then plainly we have
\[H_3(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})=a_3\alpha^{(\tau)}+b_3\beta^{(\tau)}+c_3\gamma^{(\tau)}+C_3^{(\tau)}\quad(\tau=1,2,\ldots,\nu). \tag{122}\]
Now since expression \Go{en-eq-1746-118}{(118)} does not depend at all on the coordinates \(a_3\), \(b_3\), \(c_3\), the three relations
\[\EqKey{en-eq-1749-123}\sum_{\tau}\alpha^{(\tau)}F_{12}^{(\tau)}=0,\quad \sum_{\tau}\beta^{(\tau)}F_{12}^{(\tau)}=0,\quad \sum_{\tau}\gamma^{(\tau)}F_{12}^{(\tau)}=0\quad(\tau=1,2,\ldots,\nu) \tag{123}\]
must always hold, and in particular we get
\[\EqKey{en-eq-1749-124}V_{123}=\frac{1}{3}\sum_{\tau}F_{12}^{(\tau)}H_3(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)}). \tag{124}\]

The two relations \(V_{123}=V_{213}\) and \(V_{123}=V_{132}\) together already say that \(V_{123}\) does not change its value under arbitrary permutations of the indices. At the same time we see that \(V_{123}\) always remains unchanged under arbitrary translations of each of the three domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\).

Let us now choose \(\mathfrak{k}_3\) to be specifically an \emph{internal} point of \(\mathfrak{K}_3\); that is, if \(\mathfrak{K}_3\) is a polyhedron, \(\mathfrak{k}_3\) is to be an interior point of \(\mathfrak{K}_3\); if \(\mathfrak{K}_3\) is a polygon or a segment, it is to be an interior \NFolio{MK25}{196}point of the polygon in its plane or of the segment in its line, respectively; and if \(\mathfrak{K}_3\) is a point, it is to coincide with that point. Then the quantities \(C_3^{(\tau)}\) all turn out to be \(\geqq 0\) and, as far as the property they have in common allows, also \(>0\). We then see from \Go{en-eq-1746-118}{(118)} that \(V_{123}\) is always \(\geqq 0\) and, in particular, is always \(=0\) in the following circumstances: 1. if at least one of the domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) is a point, or 2. if at least two of these domains lie in parallel lines, or 3. if these domains lie in three parallel planes. A nonzero term \(F_{12}^{(\tau)}C_3^{(\tau)}\) occurs in \Go{en-eq-1746-118}{(118)} only when, for a direction \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\), \(F_{12}^{(\tau)}\) is positive on the one hand and we have \(C_3^{(\tau)}>0\) on the other; then \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) are in any event already basic domains of a family of polyhedra on their own, and the direction already occurs as the normal to a face of that family. It follows that the value of \(V_{123}\) in any event depends only on \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), and not at all on any further domains \(\mathfrak{K}_4\), \(\ldots\), \(\mathfrak{K}_m\) that we may be considering. The quantity \(V_{111}\), to which \(V_{123}\) reduces if we take \(\mathfrak{K}_2\) and \(\mathfrak{K}_3\) to be identical with \(\mathfrak{K}_1\), is the volume of \(\mathfrak{K}_1\). We will call \(V_{123}\) the \emph{mixed volume} of \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), and when we want to name the domains in question more explicitly we will also write \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\).

If, for example, we take for \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) three segments \(\mathfrak{o}\mathfrak{p}_1\), \(\mathfrak{o}\mathfrak{p}_2\), \(\mathfrak{o}\mathfrak{p}_3\) not lying in one plane, with \(\mathfrak{o}\) as their initial point, then we can take them as three edges of a certain parallelepiped \(\mathfrak{P}\) with a vertex at \(\mathfrak{o}\). Then \(s_1\mathfrak{K}_1+s_2\mathfrak{K}_2+s_3\mathfrak{K}_3\), for positive \(s_1\), \(s_2\), \(s_3\), is the region of the parallelepiped with a vertex at \(\mathfrak{o}\) whose three edges issuing from \(\mathfrak{o}\) end at the points \(s_1\mathfrak{p}_1\), \(s_2\mathfrak{p}_2\), \(s_3\mathfrak{p}_3\). The volume of this latter parallelepiped is \(s_1s_2s_3\) times the volume of \(\mathfrak{P}\), so in these circumstances \(6V_{123}\) is equal to the volume of \(\mathfrak{P}\), and hence certainly \(V_{123}>0\).

The expression \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) has the following important property:

If the convex domain \(\mathfrak{K}_3\) is wholly contained in another convex domain \(\mathfrak{K}_3^{*}\) (which also has a finite number of extreme points), then we always have
\[\EqKey{en-eq-1754-125}V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\leqq V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3^{*}). \tag{125}\]

For if \(H_3\) and \(H_3^{*}\) are the supporting plane functions of \(\mathfrak{K}_3\) and \(\mathfrak{K}_3^{*}\), then by \Go{en-eq-1587-44}{(44)} we have \(H_3(u,\penalty300 v,\penalty300 w)\leqq H_3^{*}(u,\penalty300 v,\penalty300 w)\) in general. Now let us construct a family of polyhedra that includes \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), and \(\mathfrak{K}_3^{*}\) among its basic domains. Then by \Go{en-eq-1749-124}{(124)}, \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) and \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3^{*})\) are given by certain expressions
\[\frac{1}{3}\sum_{\tau}F_{12}^{(\tau)}H_3(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)}),\quad \frac{1}{3}\sum_{\tau}F_{12}^{(\tau)}H_3^{*}(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)}),\]
\NFolio{MK25}{197}and since in these expressions \(F_{12}^{(\tau)}\geqq 0\) for every such factor, inequality \Go{en-eq-1754-125}{(125)} does indeed follow.

If the three convex domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) are such that none is a point, no two are parallel segments, and the three do not lie in three parallel planes, then we can always find three segments \(\mathfrak{L}_1\), \(\mathfrak{L}_2\), \(\mathfrak{L}_3\) that are not all parallel to a single plane, with \(\mathfrak{L}_1\) lying in \(\mathfrak{K}_1\), \(\mathfrak{L}_2\) in \(\mathfrak{K}_2\), and \(\mathfrak{L}_3\) in \(\mathfrak{K}_3\). By an observation we made earlier, we then have \(V(\mathfrak{L}_1,\mathfrak{L}_2,\mathfrak{L}_3)>0\), while the last theorem assures us that \(V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3)\geqq V(\mathfrak{L}_1,\penalty300 \mathfrak{L}_2,\penalty300 \mathfrak{L}_3)\). Thus in the stated circumstances we must always have \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)>0\).

From \Go{en-eq-1749-124}{(124)} we also read off the following rules:

If \(t\) is a positive parameter, we have
\[\EqKey{en-eq-1758-126}V(\mathfrak{K}_1,\mathfrak{K}_2,t\mathfrak{K}_3)=tV(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3). \tag{126}\]
The following relation holds in general:
\[\EqKey{en-eq-1758-127}V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3+\mathfrak{K}_4)=V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)+V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_4). \tag{127}\]

\Head{\SecKey{20-s22}\HeadMark{20-h1759}{§ 22. Volume in a Family of Convex Bodies}§ 22. Volume in a Family of Convex Bodies.}
Let \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) now be \(m\) arbitrary convex domains, each of which may have finitely or infinitely many extreme points. In each domain \(\mathfrak{K}_i\) \((i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m)\), let us choose an arbitrary internal point \(\mathfrak{e}_i\). Let \(\varepsilon\) be any positive quantity. By the theorem in \Go{en-20-s5}{§ 5} and the corresponding theorem for the plane, if \(\mathfrak{K}_i\) is a convex body or a plane oval, we can find a polyhedron or polygon \(\mathfrak{P}_i\), respectively, such that \(\mathfrak{K}_i\) is entirely contained in \(\mathfrak{P}_i\) and, on the other hand, itself contains the whole region \(\frac{1}{1+\varepsilon}\mathfrak{P}_i+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}_i=\mathfrak{Q}_i\), obtained by dilatation of the region \(\mathfrak{P}_i\) from \(\mathfrak{e}_i\) in the ratio \(\frac{1}{1+\varepsilon}:1\). If \(\mathfrak{K}_i\) is a segment or a point, we take \(\mathfrak{P}_i=\mathfrak{K}_i\), and the very same relations still hold between \(\mathfrak{K}_i\), \(\mathfrak{P}_i\), \(\mathfrak{e}_i\), and \(\varepsilon\). The regions \(\mathfrak{P}_i\) found in this way are thus all convex domains, each with a finite number of extreme points.

Now let \(s_1\), \(s_2\), \(\ldots\), \(s_m\) be any \(m\) values \(\geqq 0\). In every case the domain \(\mathfrak{K}=\sum s_i\mathfrak{K}_i\) will be entirely contained in the domain \(\mathfrak{P}=\sum s_i\mathfrak{P}_i\), will have the point \(\mathfrak{e}=\sum s_i\mathfrak{e}_i\) as an internal point, and will contain the whole domain \(\frac{1}{1+\varepsilon}\mathfrak{P}+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}\); this last domain is obtained from \(\frac{1}{1+\varepsilon}\mathfrak{P}\) by a certain translation. Writing \NFolio{MK25}{198}\(V(\mathfrak{P}_g,\mathfrak{P}_h,\mathfrak{P}_j)=W_{ghj}\), we accordingly find the following inequalities for the volume \(V\) of \(\mathfrak{K}\):
\[\EqKey{en-eq-1761-128}\sum W_{ghj}s_gs_hs_j\geqq V\geqq\frac{1}{(1+\varepsilon)^3}\sum W_{ghj}s_gs_hs_j\quad(g,h,j=1,2,\ldots,m). \tag{128}\]

Let us also choose a positive quantity \(R\) large enough for the cube
\[|x|\leqq R,\quad |y|\leqq R,\quad |z|\leqq R\]
to contain all the regions \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\ldots\), \(\mathfrak{K}_m\) in their entirety. The cube then also contains each domain \(\mathfrak{Q}_i\), so by the theorem at \Go{en-eq-1754-125}{(125)} we always have the estimate
\[\EqKey{en-eq-1762-129}\frac{1}{(1+\varepsilon)^3}W_{ghj}\leqq 8R^3. \tag{129}\]

Let us now make a second choice of an internal point \(\mathfrak{e}_i^{*}\) for each domain \(\mathfrak{K}_i\) and, using the same quantity \(\varepsilon\), choose in each case a convex domain \(\mathfrak{P}_i^{*}\) with a finite number of extreme points in any way such that \(\mathfrak{K}_i\) is contained in \(\mathfrak{P}_i^{*}\) and in turn contains the domain \(\frac{1}{1+\varepsilon}\mathfrak{P}_i^{*}+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}_i^{*}=\mathfrak{Q}_i^{*}\). Then \(\mathfrak{Q}_i^{*}\) is certainly contained in \(\mathfrak{P}_i\), and if we write \(V(\mathfrak{P}_g^{*},\mathfrak{P}_h^{*},\mathfrak{P}_j^{*})=W_{ghj}^{*}\), we always have by \Go{en-eq-1754-125}{(125)}
\[\frac{1}{(1+\varepsilon)^3}W_{ghj}^{*}\leqq W_{ghj}. \tag{130}\]
Using \Go{en-eq-1762-129}{(129)}, we find from this that
\[W_{ghj}^{*}-W_{ghj}\leqq((1+\varepsilon)^3-1)(1+\varepsilon)^3 8R^3, \tag{131}\]
and here we can also interchange \(W_{ghj}\) and \(W_{ghj}^{*}\), so that the upper bound on the right holds for the absolute value of the difference \(W_{ghj}^{*}-W_{ghj}\) in either case. We see from this that as \(\varepsilon\) decreases to zero, every expression \(V(\mathfrak{P}_g,\mathfrak{P}_h,\mathfrak{P}_j)\) converges to a definite limit, which we denote by \(V(\mathfrak{K}_g,\mathfrak{K}_h,\mathfrak{K}_j)\) and call \emph{the mixed volume} of the convex domains \(\mathfrak{K}_g\), \(\mathfrak{K}_h\), \(\mathfrak{K}_j\). From the inequalities \Go{en-eq-1761-128}{(128)}, by letting \(\varepsilon\) decrease to zero, we then get the following expansion, which holds in general for the volume \(V\) of \(\mathfrak{K}\):
\[V=\sum V(\mathfrak{K}_g,\mathfrak{K}_h,\mathfrak{K}_j)s_gs_hs_j\quad(g,h,j=1,2,\ldots,m). \tag{132}\]

We now collect all the properties of the expression \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) for three arbitrary convex domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) that follow directly from the corresponding theorems in \Go{en-20-s21}{§ 21}:

The value of \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) is independent of the order of the three domains; it is unchanged by arbitrary translations of the individual domains.

\NFolio{MK25}{199}If the domain \(\mathfrak{K}_3\) is entirely contained in another convex domain \(\mathfrak{K}_3^{*}\), we always have
\[\EqKey{en-eq-1766-133}V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\leqq V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3^{*}). \tag{133}\]

Indeed, as we have just shown, we can always construct four convex domains \(\mathfrak{Q}_1\), \(\mathfrak{Q}_2\), \(\mathfrak{Q}_3\), \(\mathfrak{P}_3^{*}\), each with only finitely many extreme points, which are certain approximations to \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), \(\mathfrak{K}_3^{*}\). We can do so in such a way that \(\mathfrak{Q}_1\) is contained in \(\mathfrak{K}_1\), \(\mathfrak{Q}_2\) in \(\mathfrak{K}_2\), \(\mathfrak{Q}_3\) in \(\mathfrak{K}_3\), and on the other hand \(\mathfrak{K}_3^{*}\) in \(\mathfrak{P}_3^{*}\), and that the differences \(V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3)-V(\mathfrak{Q}_1,\penalty300 \mathfrak{Q}_2,\penalty300 \mathfrak{Q}_3)\) and \(V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3^{*})-V(\mathfrak{Q}_1,\penalty300 \mathfrak{Q}_2,\penalty300 \mathfrak{P}_3^{*})\) do not exceed an arbitrarily small positive quantity in absolute value. Since \(\mathfrak{Q}_3\) is now also contained in \(\mathfrak{P}_3^{*}\), and hence by \Go{en-eq-1754-125}{(125)}
\[V(\mathfrak{Q}_1,\mathfrak{Q}_2,\mathfrak{P}_3^{*})-V(\mathfrak{Q}_1,\mathfrak{Q}_2,\mathfrak{Q}_3)\geqq 0,\]
the difference \(V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3^{*})-V(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3)\) is greater than a negative quantity whose absolute value we can make as small as we please; that is, this last difference is likewise \(\geqq 0\).

We now see easily that \(V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\) is always \(\geqq 0\) and is \(=0\) only in the cases where 1. at least one of the three domains is a point, or 2. at least two of them are parallel segments, or 3. all three domains lie entirely in three parallel planes.

The rules \Go{en-eq-1758-126}{(126)} and \Go{en-eq-1758-127}{(127)} also carry over at once to arbitrary convex domains.~---

For a family with only two basic domains \(\mathfrak{K}\), \(\mathfrak{K}'\), we have in particular the following fact:

If \(\mathfrak{K}\) and \(\mathfrak{K}'\) are any two convex domains, the volume of a domain \(s\mathfrak{K}+s'\mathfrak{K}'\) with \(s\geqq 0\), \(s'\geqq 0\) is given by a cubic expression
\[\EqKey{en-eq-1771-134}V_0s^3+3V_1s^2s'+3V_2ss'^2+V_3s'^3. \tag{134}\]
Here \(V_0\) denotes the volume of \(\mathfrak{K}\) and \(V_3\) the volume of \(\mathfrak{K}'\). We will now go on to consider in detail the properties of the coefficient \(3V_1=3V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')\); interchanging the roles of \(\mathfrak{K}\) and \(\mathfrak{K}'\) turns this coefficient into the coefficient \(3V_2\) of \(ss'^2\).

For \(3V_1\) we note the following important representation:

Let \(\mathfrak{P}\) be a convex polyhedron (or polygon) with \(\nu\geqq 3\) (or \(\nu=2\)) faces \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\ldots\), \(\mathfrak{F}_{\nu}\). Let \((\alpha_{\tau},\beta_{\tau},\gamma_{\tau})\) be the outward normal and \(F_{\tau}\) the area of \(\mathfrak{F}_{\tau}\) for \(\tau=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu\). Further, let \(\mathfrak{K}'\) be an arbitrary convex domain with supporting plane function \(H'(u,v,w)\). Then we have the representation
\[\EqKey{en-eq-1773-135}3V(\mathfrak{P},\mathfrak{P},\mathfrak{K}')=\sum_{\tau}F_{\tau}H'(\alpha_{\tau},\beta_{\tau},\gamma_{\tau})\quad(\tau=1,2,\ldots,\nu). \tag{135}\]

\NFolio{MK25}{200}Indeed, we get this relation at once from equation \Go{en-eq-1749-124}{(124)} if \(\mathfrak{K}'\) has a finite number of extreme points. In particular, by taking \(\mathfrak{K}'\) to be an arbitrary single point with coordinates \(a'\), \(b'\), \(c'\), we find the three conditions corresponding to equations \Go{en-eq-1749-123}{(123)}:
\[\EqKey{en-eq-1774-136}\sum_{\tau}\alpha_{\tau}F_{\tau}=0,\quad \sum_{\tau}\beta_{\tau}F_{\tau}=0,\quad \sum_{\tau}\gamma_{\tau}F_{\tau}=0\quad(\tau=1,2,\ldots,\nu). \tag{136}\]
If, however, \(\mathfrak{K}'\) has infinitely many extreme points, let \(\mathfrak{e}'\) with coordinates \(a'\), \(b'\), \(c'\) be any internal point of \(\mathfrak{K}'\). Then for any choice of a positive quantity \(\varepsilon\) we can always find a convex domain \(\mathfrak{P}'\) with only finitely many extreme points such that \(\mathfrak{K}'\) is contained in \(\mathfrak{P}'\) and itself contains \(\frac{1}{1+\varepsilon}\mathfrak{P}'+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}'\). Consequently, for arbitrary arguments \(u\), \(v\), \(w\), the supporting plane function of \(\mathfrak{P}'\) is
\[\geqq H'(u,v,w)\text{ and }\leqq(1+\varepsilon)H'(u,v,w)-\varepsilon(a'u+b'v+c'w).\]
We can now use the rule given in \Go{en-eq-1773-135}{(135)} to calculate \(3V(\mathfrak{P},\mathfrak{P},\mathfrak{P}')\), and from these last inequalities, using relations \Go{en-eq-1774-136}{(136)} and the fact that all the factors satisfy \(F_{\tau}>0\), we get
\[3V(\mathfrak{P},\mathfrak{P},\mathfrak{P}')\geqq\sum_{\tau}F_{\tau}H'(\alpha_{\tau},\beta_{\tau},\gamma_{\tau})\geqq\frac{1}{1+\varepsilon}3V(\mathfrak{P},\mathfrak{P},\mathfrak{P}').\]
But by \Go{en-eq-1766-133}{(133)} the quantity \(3V(\mathfrak{P},\mathfrak{P},\mathfrak{K}')\) lies between the same two bounds as the sum here. Since these bounds come arbitrarily close to each other as \(\varepsilon\) decreases to zero, precisely formula \Go{en-eq-1773-135}{(135)} evidently holds for \(3V(\mathfrak{P},\mathfrak{P},\mathfrak{K}')\).

We use this equation \Go{en-eq-1773-135}{(135)} to draw one more conclusion:

Let \(\mathfrak{K}\) be a convex body, let \(c_0\) be the least and \(c_1\) the greatest value of \(z\) in \(\mathfrak{K}\), and let \(\zeta\) be any value \(>c_0\) and \(<c_1\). The plane \(z=\zeta\) cuts a plane oval out of \(\mathfrak{K}\); call it \(\mathfrak{F}(\zeta)\) and its area \(F(\zeta)\). Finally, let \(\mathfrak{K}_0\) denote the part of the body in which \(z\leqq\zeta\) and \(\mathfrak{K}_1\) the part of \(\mathfrak{K}\) in which \(z\geqq\zeta\); then \(\mathfrak{K}_0\) and \(\mathfrak{K}_1\) are again two convex bodies. Now if \(\mathfrak{K}'\) is an arbitrary convex domain and \(c_0'(=-H'(0,0,-1))\) is the least, \(c_1'(=H'(0,0,1))\) the greatest value of \(z\) in \(\mathfrak{K}'\), we always have the equation
\[\EqKey{en-eq-1776-137}V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}')+V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}')=V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')+\frac{1}{3}(c_1'-c_0')F(\zeta). \tag{137}\]

Indeed, suppose first that \(\mathfrak{K}\) is a polyhedron. Then \(\mathfrak{K}_0\) and \(\mathfrak{K}_1\) are also polyhedra, and \(\mathfrak{F}(\zeta)\) is a polygon. The polygon is a face of \(\mathfrak{K}_0\) with normal \((0,0,1)\) and a face of \(\mathfrak{K}_1\) \NFolio{MK25}{201}with normal \((0,0,-1)\), while all the other faces of \(\mathfrak{K}_0\) and \(\mathfrak{K}_1\) together make up exactly the full faces of \(\mathfrak{K}\). We thus arrive at formula \Go{en-eq-1776-137}{(137)} at once by expressing the three mixed volumes in it according to rule \Go{en-eq-1773-135}{(135)}. --- Now if \(\mathfrak{K}\) is any convex body, we need only introduce an interior point \(\mathfrak{e}\) of the oval \(\mathfrak{F}(\zeta)\) in its plane \(z=\zeta\), which is then also an interior point of \(\mathfrak{K}\), and, for an arbitrary positive quantity \(\varepsilon\), find a polyhedron \(\mathfrak{P}\) such that \(\mathfrak{K}\) is contained in \(\mathfrak{P}\) and itself contains \(\frac{1}{1+\varepsilon}\mathfrak{P}+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}\). If for such a polyhedron \(\mathfrak{P}\) we then form the equation corresponding to \Go{en-eq-1776-137}{(137)}, again for the cutting plane \(z=\zeta\), relation \Go{en-eq-1776-137}{(137)} for \(\mathfrak{K}\) follows at once by passing to the limit \(\operatorname{Lim}\varepsilon=0\).

For the theorems of this section we can state complete analogues in plane geometry. To any two convex domains \(\mathfrak{F}\), \(\mathfrak{F}'\) in a plane there always corresponds a definite mixed area. It is always \(\geqq 0\) and is \(=0\) only if at least one of the domains is a point or both are parallel segments; it is independent of the order of the domains; it remains unchanged under arbitrary translations of the individual domains; and finally it is never decreased by replacing one of the domains with a larger convex domain that contains it in the plane. If \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\ldots\), \(\mathfrak{F}_m\) are \(m\) arbitrary convex domains in a plane, the area of a domain \(\mathfrak{F}=\sum s_i\mathfrak{F}_i\) with all parameters \(s_i\geqq 0\) is given by
\[F=\sum F_{gh}s_gs_h\quad(g,h=1,2,\ldots,m), \tag{138}\]
where \(F_{gh}\) denotes the mixed area of \(\mathfrak{F}_g\) and \(\mathfrak{F}_h\).

\Head{\SecKey{20-s23}\HeadMark{20-h1779}{§ 23. The Center of Gravity in a Family of Convex Bodies}§ 23. The Center of Gravity in a Family of Convex Bodies.}
We now consider the center of gravity of a body in a family of convex bodies \(\mathfrak{K}=\sum s_i\mathfrak{K}_i\) \((i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m;\ s_i\geqq 0)\).

Let us begin with a polyhedral family. We denote by \(\mathfrak{X}\) the value of the volume integral \(\int\int\int x\,dx\,dy\,dz\) over the domain \(\mathfrak{K}\). As shown at the end of \Go{en-20-s20}{§ 20}, \(\mathfrak{X}\) can be expressed as a homogeneous function of degree four in the \(m\) parameters \(s_i\). We write
\[\mathfrak{X}=\sum\mathfrak{X}_{ghjk}s_gs_hs_js_k\quad(g,h,j,k=1,2,\ldots,m), \tag{139}\]
where we define the coefficients whose indices are not all equal so that any permutation of the four indices leaves them unchanged. To show how this expansion of the integral \(\mathfrak{X}\) \NFolio{MK25}{202}carries over to families with entirely arbitrary basic domains, we need to derive several properties of the coefficients \(\mathfrak{X}_{ghjk}\).

It will be enough to look at how a coefficient with all distinct indices is formed (for which we assume \(m\geqq 4\)). By equations \Go{en-eq-1725-101}{(101)}, \Go{en-eq-1727-104}{(104)}, and \Go{en-eq-1729-109}{(109)}, the quantity \(\mathfrak{X}_{1234}\) expands as follows:
\[\EqKey{en-eq-1782-140}\mathfrak{X}_{1234}=\frac{1}{24\cdot 24}\sum\sum_{\tau,\sigma,\varrho}(a_g^{(\tau\sigma\varrho)}+a_g^{(\tau\sigma)}+a_g^{(\tau)}+a_g)A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_k^{(\tau)}, \tag{140}\]
where we substitute in turn for \(g\), \(h\), \(j\), \(k\) all 24 different permutations of 1, 2, 3, 4 and sum over \(\tau\), \(\sigma\), \(\varrho\) as explained in \Go{en-20-s20}{§ 20}. By its meaning as a coefficient of the expansion of \(\mathfrak{X}\), the value of this expression \(\mathfrak{X}_{1234}\) is entirely independent of the auxiliary points \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) used, and even if \(m>4\) it depends only on the four domains \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), \(\mathfrak{K}_4\) themselves; in fuller notation we also write this quantity as \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\).

Let \(H_i(u,v,w)\) be the supporting plane function of \(\mathfrak{K}_i\). To derive a certain inequality, we first make the following special choices of the auxiliary points \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) \((i=1,\penalty300 2,\penalty300 3,\penalty300 4)\). In each case we choose \(\mathfrak{k}_i\) in \(\mathfrak{K}_i\) itself, and more particularly in the supporting plane \(x=H_i(1,0,0)\) to \(\mathfrak{K}_i\), where \(x\) reaches its greatest value in \(\mathfrak{K}_i\); we also always take \(\mathfrak{f}_i^{(\tau)}\) in \(\mathfrak{F}_i^{(\tau)}\) itself and \(\mathfrak{l}_i^{(\tau\sigma)}\) in \(\mathfrak{L}_i^{(\tau\sigma)}\) itself. Then all the quantities \(A_i^{(\tau\sigma\varrho)}\), \(B_i^{(\tau\sigma)}\), \(C_i^{(\tau)}\) are \(\geqq 0\). Moreover, the arithmetic mean of each triple of points \(\mathfrak{p}_i^{(\tau\sigma\varrho)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\), \(\mathfrak{f}_i^{(\tau)}\) is still a point of \(\mathfrak{K}_i\), so the \(x\)-coordinate of this point satisfies
\[-H_i(-1,0,0)\leqq\frac{1}{3}(a_i^{(\tau\sigma\varrho)}+a_i^{(\tau\sigma)}+a_i^{(\tau)})\leqq H_i(1,0,0)\]
in every case; and finally we also have \(a_i=H_i(1,0,0)\). Taking these facts into account, we get from \Go{en-eq-1782-140}{(140)} the inequalities
\[\EqKey{en-eq-1783-141}\begin{aligned}&\frac{1}{4}\sum_{g=1}^{4}H_g(1,0,0)V_{hjk}\geqq\mathfrak{X}_{1234}\geqq\\ &\geqq\frac{1}{16}\sum_{g=1}^{4}(-3H_g(-1,0,0)+H_g(1,0,0))V_{hjk},\end{aligned} \tag{141}\]
where we take 1, 2, 3, 4 in turn for \(g\), and for \(h\), \(j\), \(k\) we take in each case the three indices among 1, 2, 3, 4 other than \(g\), in increasing order; \(V_{hjk}\) denotes the mixed volume of \(\mathfrak{K}_h\), \(\mathfrak{K}_j\), \(\mathfrak{K}_k\) according to formula \Go{en-eq-1727-108}{(108)}.

If we take the domains \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), \(\mathfrak{K}_4\) to be identical with \(\mathfrak{K}_1\), this gives, more specifically, \NFolio{MK25}{203}\[H_1(1,0,0)V_{111}\geqq\mathfrak{X}_{1111}\geqq\frac{1}{4}(-3H_1(-1,0,0)+H_1(1,0,0))V_{111}, \tag{142}\]
where \(V_{111}\) now denotes the volume of \(\mathfrak{K}_1\). If now \(V_{111}>0\), so that \(\mathfrak{K}_1\) is a convex body, and we take the origin of coordinates to coincide with the center of gravity of this body, then we have \(\mathfrak{X}_{1111}=0\) and find \(3H_1(-1,\penalty300 0,\penalty300 0)\geqq H_1(1,\penalty300 0,\penalty300 0)\). Since we can take any direction at all for the \(x\)-axis, when the center of gravity of \(\mathfrak{K}_1\) is at the origin we have, in general, for every pair of opposite directions \((-\alpha,-\beta,-\gamma)\) and \((\alpha,\beta,\gamma)\):
\[\EqKey{en-eq-1784-143}2H_1(\alpha,\beta,\gamma)\geqq\frac{1}{2}(H_1(\alpha,\beta,\gamma)+H_1(-\alpha,-\beta,-\gamma)). \tag{143}\]
The quantity on the right here is half the distance between the two supporting planes to \(\mathfrak{K}_1\) with normals \((\alpha,\beta,\gamma)\) and \((-\alpha,-\beta,-\gamma)\), and is never smaller than the radius of the largest ball that can fit in \(\mathfrak{K}_1\), while the minimum of \(H_1(\alpha,\beta,\gamma)\) is the radius of the largest ball contained in \(\mathfrak{K}_1\) with the center of gravity of \(\mathfrak{K}_1\) as its center. Thus the latter radius is at least half the former, a fact already stated without proof in \Go{en-20-s9}{§ 9}.

Let us now look at how the expression \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\) depends on one of the four domains in question, say on \(\mathfrak{K}_4\). We will show that we can eliminate from the expression \Go{en-eq-1782-140}{(140)} the quantities \(A_4^{(\tau\sigma\varrho)}\) and \(B_4^{(\tau\sigma)}\) relating to \(\mathfrak{K}_4\), leaving only the quantities \(C_4^{(\tau)}\), for which we have
\[C_4^{(\tau)}=-a_4\alpha^{(\tau)}-b_4\beta^{(\tau)}-c_4\gamma^{(\tau)}+H_4(\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)}) \tag{144}\]
if \(a_4\), \(b_4\), \(c_4\) are the coordinates of the point \(\mathfrak{k}_4\).

To put \Go{en-eq-1782-140}{(140)} in this form, we first impose again on the auxiliary points \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) \((i=1,\penalty300 2,\penalty300 3,\penalty300 4)\) the restrictions I and II of \Go{en-20-s21}{§ 21}. Thus in each case let \(\mathfrak{f}_i^{(\tau)}\) be the foot of the perpendicular from \(\mathfrak{k}_i\) to the plane \(\{\mathfrak{F}_i^{(\tau)}\}\) and \(\mathfrak{l}_i^{(\tau\sigma)}\) the foot of the perpendicular from \(\mathfrak{k}_i\) to the line \(\{\mathfrak{L}_i^{(\tau\sigma)}\}\); assume further that \(\mathfrak{k}_1=\mathfrak{k}_2=\mathfrak{k}_3=\mathfrak{k}_4\), with the coordinates of the one point \(\mathfrak{k}_4\) still entirely arbitrary. By \Go{en-eq-1737-110}{(110)} we have
\[a_g^{(\tau\sigma\varrho)}+a_g^{(\tau\sigma)}+a_g^{(\tau)}+a_g=\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+2\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+3\alpha^{(\tau)}C_g^{(\tau)}+4a_g.\]
Substituting this expression in \Go{en-eq-1782-140}{(140)} and singling out the index 4, we can first write the difference \(\mathfrak{X}_{1234}-\frac{1}{4}V_{123}a_4\) as follows: \NFolio{MK25}{204}\[\EqKey{en-eq-1786-145}\begin{aligned}&\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(2\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+2\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+3\alpha^{(\tau)}C_g^{(\tau)}+4a_g)A_4^{(\tau\sigma\varrho)}B_h^{(\tau\sigma)}C_j^{(\tau)}\\ &+\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+4\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+3\alpha^{(\tau)}C_g^{(\tau)}+4a_g)A_h^{(\tau\sigma\varrho)}B_4^{(\tau\sigma)}C_j^{(\tau)}\\ &+\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+2\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+6\alpha^{(\tau)}C_g^{(\tau)}+4a_g)A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_4^{(\tau)},\end{aligned} \tag{145}\]
where \(g\), \(h\), \(j\) are to run through all 6 permutations of 1, 2, 3, and the sum over \(\tau\), \(\sigma\), \(\varrho\) is to be taken as before. The expression in parentheses in the first row is \(=2a_g^{(\tau\sigma\varrho)}+a_g^{(\tau)}+a_g\). As explained in \Go{en-20-s21}{§ 21}, each system of indices \(\tau\), \(\sigma\), \(\varrho\) is paired with a definite second system \(\tau\), \(\sigma'\), \(\varrho'\) \((\sigma'\neq\sigma)\), in such a way that we always have (see \Go{en-eq-1742-115}{(115)})
\[A_4^{(\tau\sigma\varrho)}B_h^{(\tau\sigma)}+A_4^{(\tau\sigma'\varrho')}B_h^{(\tau\sigma')}=A_h^{(\tau\sigma\varrho)}B_4^{(\tau\sigma)}+A_h^{(\tau\sigma'\varrho')}B_4^{(\tau\sigma')}\]
and at the same time \(a_g^{(\tau\sigma\varrho)}=a_g^{(\tau\sigma'\varrho')}\). Grouping the terms of the first summation \(\sum\limits_{\tau,\sigma,\varrho}\) in \Go{en-eq-1786-145}{(145)} in pairs accordingly, we see that we may interchange the indices 4 and \(h\) in that first sum without changing its value. This turns expression \Go{en-eq-1786-145}{(145)} into
\[\EqKey{en-eq-1786-146}\begin{aligned}&\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(3\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+6\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+6\alpha^{(\tau)}C_g^{(\tau)}+8a_g)A_h^{(\tau\sigma\varrho)}B_4^{(\tau\sigma)}C_j^{(\tau)}\\ &+\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+2\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+6\alpha^{(\tau)}C_g^{(\tau)}+4a_g)A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_4^{(\tau)}.\end{aligned} \tag{146}\]
Here the factor in the first parentheses is \(=3a_g^{(\tau\sigma\varrho)}+3a_g^{(\tau\sigma)}+2a_g\). Further, by \Go{en-20-s21}{§ 21}, each system \(\tau\), \(\sigma\), \(\varrho\) is paired with a definite second system \(\tau''\), \(\sigma''\), \(\varrho''\) \((\tau''\neq\tau)\), in such a way that we always have (see \Go{en-eq-1748-120}{(120)})
\[B_4^{(\tau\sigma)}C_j^{(\tau)}+B_4^{(\tau''\sigma'')}C_j^{(\tau'')}=B_j^{(\tau\sigma)}C_4^{(\tau)}+B_j^{(\tau''\sigma'')}C_4^{(\tau'')}\]
and at the same time \(a_g^{(\tau\sigma\varrho)}=a_g^{(\tau''\sigma''\varrho'')}\), \(a_g^{(\tau\sigma)}=a_g^{(\tau''\sigma'')}\), and \(A_h^{(\tau\sigma\varrho)}=A_h^{(\tau''\sigma''\varrho'')}\). We can thus also interchange the indices 4 and \(j\) in the first sum in \Go{en-eq-1786-146}{(146)} without changing its value. The whole expression \Go{en-eq-1786-146}{(146)} then becomes
\[\frac{1}{24^2}\sum\sum_{\tau,\sigma,\varrho}(4\alpha^{(\tau\sigma\varrho)}A_g^{(\tau\sigma\varrho)}+8\alpha^{(\tau\sigma)}B_g^{(\tau\sigma)}+12\alpha^{(\tau)}C_g^{(\tau)}+12a_g)A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_4^{(\tau)}, \tag{147}\]
and we finally arrive at the formula
\[\EqKey{en-eq-1786-148}\mathfrak{X}_{1234}=\frac{1}{4}V_{123}a_4+\frac{1}{24\cdot 6}\sum\sum_{\tau,\sigma,\varrho}(a_g^{(\tau\sigma\varrho)}+a_g^{(\tau\sigma)}+a_g^{(\tau)})A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}C_4^{(\tau)}, \tag{148}\]
where again \(g\), \(h\), \(j\) are to run through all 6 permutations of 1, 2, 3.

\NFolio{MK25}{205}We can now also form the expression on the right here without imposing restrictions I and II on the auxiliary points, and we find that the expression always has the same value. Indeed, let the auxiliary points \(\mathfrak{k}_i\), \(\mathfrak{f}_i^{(\tau)}\), \(\mathfrak{l}_i^{(\tau\sigma)}\) again be chosen with the same full generality as before. If in place of \(x\), \(y\), \(z\) we introduce new orthogonal coordinates \(\xi\), \(\eta\), \(\zeta\) in any way such that the positive \(\zeta\)-axis has the direction \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\), then we can expand the surface integral \(\mathfrak{X}^{(\tau)}=\int\int x\,d\xi\,d\eta\) over the domain \(\mathfrak{F}^{(\tau)}\) in the supporting plane \(\{\mathfrak{F}^{(\tau)}\}\) of the domain \(\mathfrak{K}\) (much as we arrived at expression \Go{en-eq-1725-101}{(101)} for \(\mathfrak{X}\)) by the formula
\[\mathfrak{X}^{(\tau)}=\frac{1}{6}\sum_{\sigma,\varrho}(a^{(\tau\sigma\varrho)}+a^{(\tau\sigma)}+a^{(\tau)})A^{(\tau\sigma\varrho)}B^{(\tau\sigma)}\quad\left(\begin{aligned}\sigma&=1,2,\ldots,\mu_{\tau};\\ \varrho&=1,2\end{aligned}\right). \tag{149}\]
The equations in \Go{en-eq-1727-104}{(104)} and \Go{en-eq-1729-109}{(109)} then show that this value \(\mathfrak{X}^{(\tau)}\) is a cubic form in \(s_1\), \(s_2\), \(\ldots\), \(s_m\). We write it as
\[\EqKey{en-eq-1787-150}\mathfrak{X}^{(\tau)}=\sum\mathfrak{X}_{ghj}^{(\tau)}s_gs_hs_j\quad(g,h,j=1,2,\ldots,m), \tag{150}\]
with \(\mathfrak{X}_{ghj}^{(\tau)}\) unchanged by any permutation of the indices \(g\), \(h\), \(j\). In particular, we then have
\[\EqKey{en-eq-1787-151}\mathfrak{X}_{123}^{(\tau)}=\frac{1}{6^2}\sum\sum_{\sigma,\varrho}(a_g^{(\tau\sigma\varrho)}+a_g^{(\tau\sigma)}+a_g^{(\tau)})A_h^{(\tau\sigma\varrho)}B_j^{(\tau\sigma)}\quad\left(\begin{aligned}\sigma&=1,2,\ldots,\mu_{\tau};\\ \varrho&=1,2\end{aligned}\right), \tag{151}\]
so that formula \Go{en-eq-1786-148}{(148)} amounts to the expansion
\[\EqKey{en-eq-1787-152}\mathfrak{X}_{1234}=\frac{1}{4}V_{123}a_4+\frac{1}{4}\sum_{\tau}\mathfrak{X}_{123}^{(\tau)}C_4^{(\tau)}\quad(\tau=1,2,\ldots,\nu). \tag{152}\]

Each quantity \(\mathfrak{X}_{123}^{(\tau)}\) here, by its meaning as a coefficient of the expansion \Go{en-eq-1787-150}{(150)} of \(\mathfrak{X}^{(\tau)}\), is entirely independent of the auxiliary points used. If in particular we now always take, for \(i=1,2,3\), \(\mathfrak{f}_i^{(\tau)}\) in \(\mathfrak{F}_i^{(\tau)}\) itself and \(\mathfrak{l}_i^{(\tau\sigma)}\) in \(\mathfrak{L}_i^{(\tau\sigma)}\) itself, then the quantities \(A_i^{(\tau\sigma\varrho)}\), \(B_i^{(\tau\sigma)}\) in \Go{en-eq-1787-151}{(151)} are all \(\geqq 0\). Let us also choose a positive quantity \(R\) such that \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\), \(\mathfrak{K}_4\) are entirely contained in the cube
\[|x|\leqq R,\quad |y|\leqq R,\quad |z|\leqq R;\]
then each quantity \(a_i^{(\tau\sigma\varrho)}\), \(a_i^{(\tau\sigma)}\), \(a_i^{(\tau)}\) in \Go{en-eq-1787-151}{(151)} is also \(\leqq R\) in absolute value, and we therefore find
\[\EqKey{en-eq-1788-153}|\mathfrak{X}_{123}^{(\tau)}|\leqq\frac{1}{3}R(F_{12}^{(\tau)}+F_{13}^{(\tau)}+F_{23}^{(\tau)}),\quad V_{123}\leqq 8R^3. \tag{153}\]

We use relation \Go{en-eq-1787-152}{(152)} to estimate how the value of \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\) changes when the basic domains \(\mathfrak{K}_i\) change. In each domain \(\mathfrak{K}_i\) \((i=1,\penalty300 2,\penalty300 3,\penalty300 4)\) we choose an arbitrary internal \NFolio{MK25}{206}point \(\mathfrak{e}_i\); further, let \(\varepsilon\) be an arbitrary positive quantity, and let \(\mathfrak{K}_i^{*}\) in each case be a convex domain, also with a finite number of extreme points, which is entirely contained in \(\mathfrak{K}_i\) and in turn contains the whole region \(\frac{1}{1+\varepsilon}\mathfrak{K}_i+\frac{\varepsilon}{1+\varepsilon}\mathfrak{e}_i\). Now let us form a polyhedral family that includes all the domains \(\mathfrak{K}_i\), \(\mathfrak{K}_i^{*}\) \((i=1,\penalty300 2,\penalty300 3,\penalty300 4)\) among its basic domains. To calculate \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\) on the one hand and \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4^{*})\) on the other, we can then use rule \Go{en-eq-1787-152}{(152)} for this family, with the sum in it extending over all directions \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\) that occur as face normals in this larger polyhedral family. If we now place the point \(\mathfrak{k}_4\) and the corresponding auxiliary point \(\mathfrak{k}_4^{*}\) for \(\mathfrak{K}_4^{*}\) at the point \(\mathfrak{e}_4\), then in each case \(C_4^{(\tau)}\geqq 0\), and the quantity \(C_4^{*(\tau)}\) corresponding to \(C_4^{(\tau)}\) for \(\mathfrak{K}_4^{*}\) is in every case \(\leqq C_4^{(\tau)}\) and \(\geqq\frac{1}{1+\varepsilon}C_4^{(\tau)}\). Taking \Go{en-eq-1787-152}{(152)} and \Go{en-eq-1788-153}{(153)} into account, we then find
\[\begin{aligned}|\mathfrak{X}(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3,\mathfrak{K}_4)-\mathfrak{X}(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3,\mathfrak{K}_4^{*})|\leqq&\\ \frac{1}{4}\frac{\varepsilon}{1+\varepsilon}R(V_{124}+V_{134}+V_{234})\leqq&\frac{6\varepsilon}{1+\varepsilon}R^4.\end{aligned} \tag{154}\]
From this inequality we pass at once to the relation
\[\EqKey{en-eq-1789-155}|\mathfrak{X}(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3,\mathfrak{K}_4)-\mathfrak{X}(\mathfrak{K}_1^{*},\mathfrak{K}_2^{*},\mathfrak{K}_3^{*},\mathfrak{K}_4^{*})|\leqq\frac{24\varepsilon}{1+\varepsilon}R^4. \tag{155}\]

On the strength of this estimate, just as we extended the notion of mixed volume in \Go{en-20-s22}{§ 22}, we can now extend the notion of the expression \(\mathfrak{X}(\mathfrak{K}_1,\penalty300 \mathfrak{K}_2,\penalty300 \mathfrak{K}_3,\penalty300 \mathfrak{K}_4)\) to arbitrary convex domains, not just those with finitely many extreme points; the inequalities \Go{en-eq-1783-141}{(141)} and \Go{en-eq-1789-155}{(155)} then carry over at once to arbitrary convex domains as well. The result is that for any family of convex domains \(\mathfrak{K}=\sum s_i\mathfrak{K}_i\) \((i=1,\penalty300 2,\penalty300 \ldots,\penalty300 m;\ s_i\geqq 0)\) the volume integral \(\mathfrak{X}=\int\int\int x\,dx\,dy\,dz\) over \(\mathfrak{K}\) can always be expanded in the form
\[\mathfrak{X}=\sum\mathfrak{X}(\mathfrak{K}_g,\mathfrak{K}_h,\mathfrak{K}_j,\mathfrak{K}_k)s_gs_hs_js_k\quad(g,h,j,k=1,2,\ldots,m). \tag{156}\]

\Head{\SecKey{20-s24}\HeadMark{20-h1791}{Chapter IV. Two-Term Families. § 24. Definition of the Surface Area of a Convex Body}Chapter IV.\NL Two-Term Families.\NL § 24. Definition of the Surface Area of a Convex Body.}
For a convex \emph{polyhedron}, we take the \emph{surface area} of the polyhedron to be the sum of the areas of its individual faces.

As before, we denote by \(\mathfrak{G}\) the ball of radius 1 centered at the origin \(\mathfrak{o}\). The supporting plane function of this \NFolio{MK25}{207}ball \(\mathfrak{G}\) is constant \(=1\) for arguments \(\alpha\), \(\beta\), \(\gamma\) that satisfy the condition \(\alpha^2+\beta^2+\gamma^2=1\). By formula \Go{en-eq-1773-135}{(135)}, we therefore see:

\emph{The surface area of a convex polyhedron \(\mathfrak{P}\) is always equal to three times the mixed volume of \(\mathfrak{P}\), \(\mathfrak{P}\), and \(\mathfrak{G}\).}

We now define, for an arbitrary convex body \(\mathfrak{K}\), its surface area to be three times the mixed volume of \(\mathfrak{K}\), \(\mathfrak{K}\), and \(\mathfrak{G}\); that is, we define its value \(\mathfrak{O}\) by the equation
\[\mathfrak{O}=3V(\mathfrak{K},\mathfrak{K},\mathfrak{G}). \tag{157}\]

From the theorem in \Go{en-eq-1766-133}{(133)} we then draw, in particular, the following conclusion:

If a convex body \(\mathfrak{K}\) is entirely contained in another convex body \(\mathfrak{K}^{*}\), then the surface area \(\mathfrak{O}\) of \(\mathfrak{K}\) is certainly never greater than the surface area \(\mathfrak{O}^{*}\) of \(\mathfrak{K}^{*}\). We will see in a moment (in \Go{en-20-s26}{§ 26} and \Go{en-20-s27}{§ 27}) that in fact \(\mathfrak{O}<\mathfrak{O}^{*}\) always holds in this case, so that \(\mathfrak{O}\) can never equal \(\mathfrak{O}^{*}\).

Just as here we introduce a definite ``surface area'' for each convex body, we define for each plane oval \(\mathfrak{F}\) a definite \emph{``perimeter''} of \(\mathfrak{F}\) as \emph{twice the mixed area of \(\mathfrak{F}\) and a disk of radius \(1\) in the plane of \(\mathfrak{F}\).}

If \(\mathfrak{K}\) denotes a definite convex body and \(t\) is an arbitrary positive parameter, then by \Go{en-eq-1771-134}{(134)} the volume of the convex body \(\mathfrak{K}+t\mathfrak{G}\) can be expressed as
\[\EqKey{en-eq-1799-158}V_0+3V_1t+3V_2t^2+V_3t^3; \tag{158}\]
here \(V_0\) denotes the volume, \(3V_1\) the surface area of \(\mathfrak{K}\), \(V_2\) the mixed volume \(V(\mathfrak{K},\mathfrak{G},\mathfrak{G})\), and finally \(V_3\) the volume of \(\mathfrak{G}\), that is, the constant \(\frac{4\pi}{3}\). Let us take a closer look at the boundary of \(\mathfrak{K}+t\mathfrak{G}\). By the general theorem in \Go{en-20-s18}{§ 18}, every point \(\mathfrak{q}\) on the boundary of the body \(\mathfrak{K}+t\mathfrak{G}\) can be written as \(\mathfrak{q}=\mathfrak{p}+t\mathfrak{g}\), where \(\mathfrak{p}\) is a point of \(\mathfrak{K}\) and \(\mathfrak{g}\) a point of \(\mathfrak{G}\). In fact, \(\mathfrak{p}\) must then belong to the boundary of \(\mathfrak{K}\) and \(\mathfrak{g}\) to the boundary of \(\mathfrak{G}\), and there must also be two supporting planes with the same outward normal, one through \(\mathfrak{p}\) supporting \(\mathfrak{K}\) and one through \(\mathfrak{g}\) supporting \(\mathfrak{G}\). Now through each point \(\mathfrak{g}\) on the boundary of the ball \(\mathfrak{G}\) there is always just one supporting plane to \(\mathfrak{G}\), namely the tangent plane through \(\mathfrak{g}\). The boundary of \(\mathfrak{K}+t\mathfrak{G}\) is therefore obviously nothing other than the \emph{parallel surface} to the boundary of \(\mathfrak{K}\), constructed at a constant normal distance \(t\) outward from \(\mathfrak{K}\).

This observation lets us see directly how formula \Go{en-eq-1799-158}{(158)} comes about in the particular case where \(\mathfrak{K}\) has \NFolio{MK25}{208}a finite number of extreme points. For then we can build the whole body \(\mathfrak{K}+t\mathfrak{G}\) from the polyhedron \(\mathfrak{K}\) as a core by adding a finite number of pieces, simply constructed and lying entirely separate from one another.

Let us label the faces, edges, and vertices of the polyhedron \(\mathfrak{K}\) as in \Go{en-20-s19}{§ 19}. To build the polyhedron \(\mathfrak{K}\) up into the body \(\mathfrak{K}+t\mathfrak{G}\), we must \emph{first} take each face \(\mathfrak{F}^{(\tau)}\) of \(\mathfrak{K}\) as the base of a right \emph{prism} erected outward from \(\mathfrak{K}\), with height \(t\) and hence with volume \(tF^{(\tau)}\), where \(F^{(\tau)}\) denotes the area of \(\mathfrak{F}^{(\tau)}\). The prism over \(\mathfrak{F}^{(\tau)}\) has, over each edge \(\mathfrak{L}^{(\tau\sigma)}\) of \(\mathfrak{F}^{(\tau)}\), a face in the shape of a rectangle with base \(\mathfrak{L}^{(\tau\sigma)}\) and height \(=t\).

At any edge \(\mathfrak{L}^{(\tau\sigma)}\) of \(\mathfrak{K}\) two such congruent rectangular faces of two of those prisms now always meet: those of the prisms over \(\mathfrak{F}^{(\tau)}\) and \(\mathfrak{F}^{(\tau'')}\), if we take \(\mathfrak{L}^{(\tau\sigma)}=\mathfrak{L}^{(\tau''\sigma'')}\) as in \Go{en-20-s19}{§ 19}. Then, \emph{second}, we must construct, with the edge \(\mathfrak{L}^{(\tau\sigma)}\) as axis, the \emph{cylindrical sector} formed in each case by rotating one rectangle around the common base \(\mathfrak{L}^{(\tau\sigma)}\) on the outside of \(\mathfrak{K}\) until it coincides with the other rectangle. If \(L^{(\tau\sigma)}\) is the length of \(\mathfrak{L}^{(\tau\sigma)}\) and \(\chi^{(\tau\sigma)}\) the angle between the outward normals of the two faces \(\mathfrak{F}^{(\tau)}\) and \(\mathfrak{F}^{(\tau'')}\), then \(\frac{1}{2}t^2\chi^{(\tau\sigma)}L^{(\tau\sigma)}\) is the volume of the body swept out in this way. This cylindrical sector at \(\mathfrak{L}^{(\tau\sigma)}\) has at each vertex \(\mathfrak{p}^{(\tau\sigma\varrho)}\) of \(\mathfrak{L}^{(\tau\sigma)}\) a base in the shape of a sector of a disk of radius \(t\).

At any vertex \(\mathfrak{p}^{(\tau\sigma\varrho)}\) of \(\mathfrak{K}\), exactly as many such circular sectors now always meet as there are edges issuing from it. Then, \emph{third}, at each vertex \(\mathfrak{p}^{(\tau\sigma\varrho)}\) of \(\mathfrak{K}\) we must construct the \emph{sector} of the ball with center \(\mathfrak{p}^{(\tau\sigma\varrho)}\) and radius \(t\) that is homothetic to the normal sector of this vertex of \(\mathfrak{K}\); those circular sectors form bounding faces of this spherical sector. The volume of this spherical sector is \(\frac{1}{3}t^3\chi^{(\tau\sigma\varrho)}\) if we denote by \(\frac{1}{3}\chi^{(\tau\sigma\varrho)}\) the volume of the normal sector of the vertex \(\mathfrak{p}^{(\tau\sigma\varrho)}\) of \(\mathfrak{K}\).

Now the polyhedron \(\mathfrak{K}\), the prisms erected here on the faces \(\mathfrak{F}^{(\tau)}\), the cylindrical sectors along the edges \(\mathfrak{L}^{(\tau\sigma)}\), and the spherical sectors at the vertices \(\mathfrak{p}^{(\tau\sigma\varrho)}\) of \(\mathfrak{K}\) are all regions no two of which have an interior point in common, and their union gives exactly the whole body \(\mathfrak{K}+t\mathfrak{G}\). The volume of \(\mathfrak{K}+t\mathfrak{G}\) thus has the expression \NFolio{MK25}{209}\[V_0+t\sum F^{(\tau)}+\frac{1}{2}t^2\sum\chi^{(\tau\sigma)}L^{(\tau\sigma)}+\frac{1}{3}t^3\sum\chi^{(\tau\sigma\varrho)}, \tag{159}\]
where the three sums are to be taken over all the \emph{distinct} faces, edges, and vertices, respectively, of the polyhedron \(\mathfrak{K}\). Comparing with \Go{en-eq-1799-158}{(158)}, we again get \(3V_1=\sum F^{(\tau)}\); further, taking into account that each edge \(\mathfrak{L}^{(\tau\sigma)}\) belongs to two faces \(\mathfrak{F}^{(\tau)}\), we get the following representation for \(3V_2\):
\[3V_2=\frac{1}{4}\sum_{\tau}\sum_{\sigma}\chi^{(\tau\sigma)}L^{(\tau\sigma)}\quad(\tau=1,2,\ldots,\nu;\ \sigma=1,2,\ldots,\mu_{\tau}). \tag{160}\]

The expression developed here for the volume of the space between a polyhedral surface and a parallel surface to it was given by \Sp{Steiner}\Fn{\Sp{Steiner}, Über parallele Flächen, Monatsberichte der Berliner Akademie, 1840, p. 114--118. (Werke, vol. II, p. 173--176.)}. In \Sp{Steiner}'s terminology, \(6V_2\) would be called the ``sum of the edge curvature'' of \(\mathfrak{K}\). It is more fitting, as we will explain later, to call the value \(\frac{3V_2}{4\pi}\) the \emph{mean radius of curvature} of \(\mathfrak{K}\) or, as we will explain more fully in a moment, the \emph{mean supporting plane distance} of \(\mathfrak{K}\).

\Head{\SecKey{20-s25}\HeadMark{20-h1806}{§ 25. The Mean Supporting Plane Distance of a Convex Body}§ 25. The Mean Supporting Plane Distance of a Convex Body.}
Let us now first consider the quantity \(V_2=V(\mathfrak{K},\mathfrak{G},\mathfrak{G})\) for an arbitrary convex domain \(\mathfrak{K}\) and try to express its value in terms of the supporting plane function of \(\mathfrak{K}\).

For this we must first make a few remarks about approximating the ball \(\mathfrak{G}\) \((x^2+y^2+z^2\leqq 1)\) by polyhedra. Let \(\mathfrak{E}\) denote the boundary of \(\mathfrak{G}\), that is, the sphere \(x^2+y^2+z^2=1\). By the \emph{angular distance} between two points \(\mathfrak{t}\) and \(\mathfrak{t}^{*}\) on \(\mathfrak{E}\) we will mean the angle (\(\geqq 0\) and \(\leqq\pi\)) between the two directions from \(\mathfrak{o}\) to \(\mathfrak{t}\) and from \(\mathfrak{o}\) to \(\mathfrak{t}^{*}\). If \(\mathfrak{t}\) is a fixed point on \(\mathfrak{E}\) and \(\vartheta\) is any value \(>0\) and \(<\pi\), then the region of all points on \(\mathfrak{E}\) at angular distance \(\leqq\vartheta\) from \(\mathfrak{t}\) forms a \emph{spherical cap} of \(\mathfrak{E}\), which we denote by \(\mathfrak{E}(\mathfrak{t},\vartheta)\). All the radii from \(\mathfrak{o}\) to the points of this cap form a sector, which we call \(\mathfrak{G}(\mathfrak{t},\vartheta)\). The volume of this sector is \(\frac{2\pi}{3}(1-\cos\vartheta)\). For a value \(\vartheta<\frac{\pi}{2}\) this sector is always a convex body with \(\mathfrak{o}\) as its vertex, and for \(\vartheta=\frac{\pi}{2}\) it is a hemisphere of \(\mathfrak{G}\).

\NFolio{MK25}{210}If \(2\vartheta\) denotes any positive value, which we take to be \(<\frac{\pi}{2}\), we can choose a finite number of points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) on \(\mathfrak{E}\) such that every point \(\mathfrak{t}\) of the sphere \(\mathfrak{E}\) is at angular distance \(\leqq 2\vartheta\) from at least one of these \(\nu\) points, or, as we will say for short, such that all of \(\mathfrak{E}\) is at angular distances \(\leqq 2\vartheta\) from the set of points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\). This requirement is obviously equivalent to asking that the caps \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\), \(\mathfrak{E}(\mathfrak{t}_2,2\vartheta)\), \(\ldots\), \(\mathfrak{E}(\mathfrak{t}_{\nu},2\vartheta)\) together cover the whole sphere \(\mathfrak{E}\).

One particular way to find such a list of points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) on \(\mathfrak{E}\) is the following. We choose the first point \(\mathfrak{t}_1\) arbitrarily on \(\mathfrak{E}\), then the second point \(\mathfrak{t}_2\) on \(\mathfrak{E}\) outside the cap \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\), then \(\mathfrak{t}_3\) on \(\mathfrak{E}\) outside the caps \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\) and \(\mathfrak{E}(\mathfrak{t}_2,2\vartheta)\), and so on. Once we have chosen certain points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\varkappa-1}\) on \(\mathfrak{E}\) in this way, if the \(\varkappa-1\) caps \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\), \(\mathfrak{E}(\mathfrak{t}_2,2\vartheta)\), \(\ldots\), \(\mathfrak{E}(\mathfrak{t}_{\varkappa-1},2\vartheta)\) do not yet cover the whole sphere \(\mathfrak{E}\), we choose \(\mathfrak{t}_{\varkappa}\) next as an arbitrary point on \(\mathfrak{E}\) outside each of these \(\varkappa-1\) caps, so that all the angles satisfy
\[\mathfrak{t}_1\mathfrak{o}\mathfrak{t}_{\varkappa},\ \mathfrak{t}_2\mathfrak{o}\mathfrak{t}_{\varkappa},\ \ldots,\ \mathfrak{t}_{\varkappa-1}\mathfrak{o}\mathfrak{t}_{\varkappa}>2\vartheta.\]
The list of points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\) certainly cannot be continued indefinitely under these conditions. For if we have reached \(\mathfrak{t}_{\varkappa}\) by this procedure and now consider the caps \(\mathfrak{E}(\mathfrak{t}_1,\vartheta)\), \(\mathfrak{E}(\mathfrak{t}_2,\vartheta)\), \(\ldots\), \(\mathfrak{E}(\mathfrak{t}_{\varkappa},\vartheta)\) with half the angular distance, \(\vartheta\), then obviously no two of these latter caps have a point in common, so the corresponding sectors \(\mathfrak{G}(\mathfrak{t}_1,\vartheta)\), \(\mathfrak{G}(\mathfrak{t}_2,\vartheta)\), \(\ldots\), \(\mathfrak{G}(\mathfrak{t}_{\varkappa},\vartheta)\) meet one another only at the point \(\mathfrak{o}\). These sectors are thus separate parts of the ball \(\mathfrak{G}\), and the sum of their volumes must therefore be less than the volume of the whole ball \(\mathfrak{G}\); that is, we have
\[\EqKey{en-eq-1810-161}\frac{2\pi}{3}\varkappa(1-\cos\vartheta)<\frac{4\pi}{3}, \tag{161}\]
and hence there is an upper bound for the number \(\varkappa\).

Continuing in this way, we must therefore eventually reach a list of points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) on \(\mathfrak{E}\) for which all the angles satisfy
\[\mathfrak{t}_{\iota}\mathfrak{o}\mathfrak{t}_{\varkappa}>2\vartheta\quad(\iota<\varkappa;\ \iota,\varkappa=1,2,\ldots,\nu),\]
but for which, now, for any point \(\mathfrak{t}\) on \(\mathfrak{E}\) at least one of the \(\nu\) angles \(\mathfrak{t}\mathfrak{o}\mathfrak{t}_1\), \(\mathfrak{t}\mathfrak{o}\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}\mathfrak{o}\mathfrak{t}_{\nu}\) is always \(\leqq 2\vartheta\). In other words, the caps \(\mathfrak{E}(\mathfrak{t}_1,2\vartheta)\), \(\mathfrak{E}(\mathfrak{t}_2,2\vartheta)\), \(\ldots\), \(\mathfrak{E}(\mathfrak{t}_{\nu},2\vartheta)\) do in fact cover the whole sphere \(\mathfrak{E}\). Now \Go{en-eq-1810-161}{(161)} still holds with \(\varkappa=\nu\), but on the other hand the sectors \(\mathfrak{G}(\mathfrak{t}_1,2\vartheta)\), \(\mathfrak{G}(\mathfrak{t}_2,2\vartheta)\), \(\ldots\), \NFolio{MK25}{211}\(\mathfrak{G}(\mathfrak{t}_{\nu},2\vartheta)\) now fill the whole ball \(\mathfrak{G}\), so at the same time we have
\[\frac{2\pi}{3}\nu(1-\cos 2\vartheta)\geqq\frac{4\pi}{3}. \tag{162}\]
Since we assumed \(2\vartheta<\frac{\pi}{2}\), the points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) cannot all lie in a plane through \(\mathfrak{o}\).

Now let a finite list of points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) be chosen on \(\mathfrak{E}\) in any way such that all of \(\mathfrak{E}\) is at angular distances \(\leqq 2\vartheta\) from the list. Let \(\alpha_{\varkappa}\), \(\beta_{\varkappa}\), \(\gamma_{\varkappa}\) be the coordinates of \(\mathfrak{t}_{\varkappa}\) \((\varkappa=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu)\). We denote by \(\{\mathfrak{T}_{\varkappa}\}\) the tangent plane to \(\mathfrak{G}\) through \(\mathfrak{t}_{\varkappa}\), that is, the supporting plane to \(\mathfrak{G}\) with the condition
\[\alpha_{\varkappa}x+\beta_{\varkappa}y+\gamma_{\varkappa}z\leqq 1;\]
let \(\mathfrak{S}\) then be the region satisfying all these \(\nu\) inequalities for \(\varkappa=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu\). This region \(\mathfrak{S}\) contains the whole ball \(\mathfrak{G}\). On the other hand, for any point \(\mathfrak{p}(x,y,z)\) distinct from \(\mathfrak{o}\), at least one of the \(\nu\) angles always satisfies \(\mathfrak{p}\mathfrak{o}\mathfrak{t}_{\varkappa}\leqq 2\vartheta\), so for the corresponding quantity we have
\[\alpha_{\varkappa}x+\beta_{\varkappa}y+\gamma_{\varkappa}z\geqq\cos 2\vartheta\sqrt{x^2+y^2+z^2}.\]
Thus \(\mathfrak{S}\) is entirely contained in the ball \(\frac{1}{\cos 2\vartheta}\mathfrak{G}\) with center \(\mathfrak{o}\) and radius \(\frac{1}{\cos 2\vartheta}\); it is therefore bounded and is thus a convex polyhedron with the \(\nu\) extreme supporting planes \(\{\mathfrak{T}_{\varkappa}\}\). We denote by \(\mathfrak{T}_{\varkappa}\) the face of \(\mathfrak{S}\) in the plane \(\{\mathfrak{T}_{\varkappa}\}\) and by \(T_{\varkappa}\) the area of this face. The pyramid \(\mathfrak{o}\mathfrak{T}_{\varkappa}\) with apex \(\mathfrak{o}\) and base \(\mathfrak{T}_{\varkappa}\) has in common with the sphere \(\mathfrak{E}\) a certain portion \(\mathfrak{E}_{\varkappa}\), consisting of all points with coordinates \(\alpha\), \(\beta\), \(\gamma\) on \(\mathfrak{E}\) for which \(\alpha_{\varkappa}\alpha+\beta_{\varkappa}\beta+\gamma_{\varkappa}\gamma\) is not smaller than any of the \(\nu-1\) other expressions \(\alpha_{\iota}\alpha+\beta_{\iota}\beta+\gamma_{\iota}\gamma\) \((\iota\neq\varkappa)\), that is, those whose angular distance from \(\mathfrak{t}_{\varkappa}\) is no greater than their angular distance from any of the \(\nu-1\) other points \(\mathfrak{t}_{\iota}\) \((\iota\neq\varkappa)\). The pyramid \(\mathfrak{o}\mathfrak{T}_{\varkappa}\) then has in common with \(\mathfrak{G}\) a domain \(\mathfrak{G}_{\varkappa}\) consisting of all the radii from \(\mathfrak{o}\) to the points of \(\mathfrak{E}_{\varkappa}\). This spherical pyramid \(\mathfrak{G}_{\varkappa}\) is a convex body; we set its volume \(=\frac{1}{3}\mathfrak{O}_{\varkappa}\) and call \(\mathfrak{O}_{\varkappa}\) the surface area of \(\mathfrak{E}_{\varkappa}\). Since \(\mathfrak{G}_{\varkappa}\) is certainly entirely contained in the sector \(\mathfrak{G}(\mathfrak{t}_{\varkappa},2\vartheta)\), we have
\[\frac{1}{3}\mathfrak{O}_{\varkappa}\leqq\frac{2\pi}{3}(1-\cos 2\vartheta).\]

The \(\nu\) pyramids \(\mathfrak{o}\mathfrak{T}_{\varkappa}\) \((\varkappa=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu)\) make up the whole polyhedron \(\mathfrak{S}\), and correspondingly the \(\nu\) spherical pyramids \(\mathfrak{G}_{\varkappa}\) make up the whole ball \(\mathfrak{G}\); hence \NFolio{MK25}{212}\[\EqKey{en-eq-1813-163}\frac{1}{3}(\mathfrak{O}_1+\mathfrak{O}_2+\cdots+\mathfrak{O}_{\nu})=\frac{4\pi}{3}. \tag{163}\]
Since \(\mathfrak{o}\mathfrak{T}_{\varkappa}\) contains the region \(\mathfrak{G}_{\varkappa}\) and is itself entirely contained in \(\frac{1}{\cos 2\vartheta}\mathfrak{G}_{\varkappa}\), we have
\[\EqKey{en-eq-1813-164}\frac{1}{3}\mathfrak{O}_{\varkappa}\leqq\frac{1}{3}T_{\varkappa}\leqq\frac{1}{3\cos^3 2\vartheta}\mathfrak{O}_{\varkappa}. \tag{164}\]

Now let \(H(\alpha,\beta,\gamma)\) denote any function defined for all points with coordinates \(\alpha\), \(\beta\), \(\gamma\) on \(\mathfrak{E}\) and continuous on \(\mathfrak{E}\). For an arbitrarily chosen positive quantity \(\varepsilon\) we can then always find an angle \(2\vartheta\left(<\frac{\pi}{2}\right)\) such that for any two points \(\alpha\), \(\beta\), \(\gamma\) and \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) on \(\mathfrak{E}\) whose angular distance is \(\leqq 2\vartheta\), we always have
\[\EqKey{en-eq-1814-165}|H(\alpha^{*},\beta^{*},\gamma^{*})-H(\alpha,\beta,\gamma)|\leqq\varepsilon. \tag{165}\]
We then take any list of points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) on \(\mathfrak{E}\) from which all of \(\mathfrak{E}\) is at angular distances \(\leqq 2\vartheta\), and form for this list the expression
\[\EqKey{en-eq-1814-166}H_{\mathfrak{S}}=\frac{1}{4\pi}\sum H(\alpha_{\varkappa},\beta_{\varkappa},\gamma_{\varkappa})\mathfrak{O}_{\varkappa}\quad(\varkappa=1,2,\ldots,\nu), \tag{166}\]
using the symbols \(\alpha_{\varkappa}\), \(\beta_{\varkappa}\), \(\gamma_{\varkappa}\), \(\mathfrak{O}_{\varkappa}\) as explained above. Now if \(\mathfrak{t}_1^{*}\), \(\mathfrak{t}_2^{*}\), \(\ldots\), \(\mathfrak{t}_{\nu^{*}}^{*}\) is any second list of points on \(\mathfrak{E}\) from which all of \(\mathfrak{E}\) is likewise at angular distances \(\leqq 2\vartheta\), then combining all the distinct points of the two lists always gives another list of points on \(\mathfrak{E}\) of the same kind. From this, using \Go{en-eq-1814-165}{(165)} and \Go{en-eq-1813-163}{(163)}, we readily see that subtracting the expression corresponding to \Go{en-eq-1814-166}{(166)} for the second list from expression \Go{en-eq-1814-166}{(166)} itself gives a difference whose absolute value is certainly \(\leqq 2\varepsilon\). Thus, as we let the angle \(\vartheta\) decrease to zero, the expression \(H_{\mathfrak{S}}\) converges to a definite limit, which we write as \(H_{\mathfrak{G}}\). We call this limit the \emph{surface integral \(\frac{1}{4\pi}\int H(\alpha,\penalty300 \beta,\penalty300 \gamma)\,d\omega\) over the sphere \(\mathfrak{E}\)}, or the \emph{mean value of the function \(H(\alpha,\beta,\gamma)\) for all possible directions \(\alpha\), \(\beta\), \(\gamma\)}, bearing in mind that for \(H(\alpha,\beta,\gamma)=1\), the value of \(H_{\mathfrak{S}}\) is also constant \(=1\). We call the factor \(d\omega\) the \emph{area element} of \(\mathfrak{E}\) at the point \(\alpha\), \(\beta\), \(\gamma\).

Now let \(\mathfrak{K}\) denote an arbitrary convex domain and \(H(u,v,w)\) its supporting plane function; further, let \(R\) be the maximum of \(H(\alpha,\beta,\gamma)\) over the points \(\alpha\), \(\beta\), \(\gamma\) on \(\mathfrak{E}\). For any two points \(\alpha^{*}\), \(\beta^{*}\), \(\gamma^{*}\) and \(\alpha\), \(\beta\), \(\gamma\) on \(\mathfrak{E}\) at an angular distance \(\leqq 2\vartheta\), the straight-line distance is \(\leqq 2\sin\vartheta\), and hence we always have (cf. formula \Go{en-eq-1458-2}{(2)} in \Go{en-20-s3}{§ 3})
\[|H(\alpha^{*},\beta^{*},\gamma^{*})-H(\alpha,\beta,\gamma)|\leqq 2R\sin\vartheta. \tag{167}\]
\NFolio{MK25}{213}The function \(H(\alpha,\beta,\gamma)\) is thus continuous on \(\mathfrak{E}\). We call the mean value \(H_{\mathfrak{G}}\) of \(H(\alpha,\beta,\gamma)\) for all possible directions \(\alpha\), \(\beta\), \(\gamma\) the \emph{mean supporting plane distance} of the convex domain \(\mathfrak{K}\).

Now let us construct in any way, for an angle \(2\vartheta<\frac{\pi}{2}\), a list of points \(\mathfrak{t}_1\), \(\mathfrak{t}_2\), \(\ldots\), \(\mathfrak{t}_{\nu}\) on \(\mathfrak{E}\) from which all of \(\mathfrak{E}\) is at angular distances \(\leqq 2\vartheta\), and form the corresponding polyhedron \(\mathfrak{S}\) as above. Then \(\mathfrak{S}\) contains the ball \(\mathfrak{G}\) and is itself entirely contained in \(\frac{1}{\cos 2\vartheta}\mathfrak{G}\). By the theorem in \Go{en-eq-1766-133}{(133)} we accordingly have
\[\EqKey{en-eq-1816-168}V(\mathfrak{K},\mathfrak{G},\mathfrak{G})\leqq V(\mathfrak{K},\mathfrak{S},\mathfrak{S})\leqq\frac{1}{\cos^2 2\vartheta}V(\mathfrak{K},\mathfrak{G},\mathfrak{G}). \tag{168}\]
If we now express \(V(\mathfrak{S},\mathfrak{S},\mathfrak{K})\) according to formula \Go{en-eq-1773-135}{(135)} and use inequalities \Go{en-eq-1813-164}{(164)}, we get, with the abbreviation \Go{en-eq-1814-166}{(166)},
\[\EqKey{en-eq-1816-169}\frac{4\pi}{3}H_{\mathfrak{S}}\leqq V(\mathfrak{S},\mathfrak{S},\mathfrak{K})\leqq\frac{4\pi}{3\cos^3 2\vartheta}H_{\mathfrak{S}}. \tag{169}\]
Together, formulas \Go{en-eq-1816-168}{(168)} and \Go{en-eq-1816-169}{(169)} give an upper bound for the absolute value of the difference \(V(\mathfrak{K},\mathfrak{G},\mathfrak{G})-\frac{4\pi}{3}H_{\mathfrak{G}}\), a bound that tends to zero as we let \(\vartheta\) decrease to zero. Since this difference does not depend on \(\vartheta\) at all, we arrive at the theorem:

For a convex domain \(\mathfrak{K}\), \(V_2=V(\mathfrak{K},\mathfrak{G},\mathfrak{G})\) is equal to \(\frac{4\pi}{3}\) times the mean supporting plane distance of \(\mathfrak{K}\), so that
\[\EqKey{en-eq-1817-170}\frac{3}{4\pi}V_2=\frac{1}{4\pi}\int H(\alpha,\beta,\gamma)\,d\omega. \tag{170}\]

From this representation we see in particular that whenever a convex domain \(\mathfrak{K}\) is entirely contained in another convex domain \(\mathfrak{K}^{*}\), we always have
\[\EqKey{en-eq-1818-171}V(\mathfrak{K},\mathfrak{G},\mathfrak{G})<V(\mathfrak{K}^{*},\mathfrak{G},\mathfrak{G}). \tag{171}\]

If, for example, we take for \(\mathfrak{K}\) in \Go{en-eq-1817-170}{(170)} a segment \(\mathfrak{D}_0\) of length 1 that is a diameter of \(\frac{1}{2}\mathfrak{G}\), and thus joins the two points with coordinates \(-\frac{1}{2}\alpha_0\), \(-\frac{1}{2}\beta_0\), \(-\frac{1}{2}\gamma_0\) and \(\frac{1}{2}\alpha_0\), \(\frac{1}{2}\beta_0\), \(\frac{1}{2}\gamma_0\) on \(\frac{1}{2}\mathfrak{E}\), then the body \(\mathfrak{D}_0+t\mathfrak{G}\) consists of the right circular cylinder with axis \(\mathfrak{D}_0\) and base disks of radius \(t\), together with two hemispheres placed on these bases. The volume of this body is \(\pi t^2+\frac{4\pi}{3}t^3\), so for it \(3V_2=\pi\); on the other hand, here we have \(H(\alpha,\beta,\gamma)=\frac{1}{2}|\alpha\alpha_0+\beta\beta_0+\gamma\gamma_0|\), which gives
\[\EqKey{en-eq-1819-172}\frac{1}{2}=\frac{1}{4\pi}\int|\alpha\alpha_0+\beta\beta_0+\gamma\gamma_0|\,d\omega. \tag{172}\]

\NFolio{MK25}{214}Since \(\mathfrak{G}\) has the origin as its center, the convex domain \(\mathfrak{K}^{(-)}\) symmetric to a given convex domain \(\mathfrak{K}\) about the origin has the same invariant \(V_2\) as \(\mathfrak{K}\). If in \Go{en-eq-1817-170}{(170)} we change \(\alpha\), \(\beta\), \(\gamma\) to \(-\alpha\), \(-\beta\), \(-\gamma\) and add the resulting formula to \Go{en-eq-1817-170}{(170)}, we get
\[\EqKey{en-eq-1820-173}\frac{3}{4\pi}V_2=\frac{1}{8\pi}\int(H(\alpha,\beta,\gamma)+H(-\alpha,-\beta,-\gamma))\,d\omega. \tag{173}\]

The sum \(H(\alpha,\penalty300 \beta,\penalty300 \gamma)+H(-\alpha,\penalty300 -\beta,\penalty300 -\gamma)\) here is the distance between the two parallel supporting planes to \(\mathfrak{K}\) with outward normals \(\alpha\), \(\beta\), \(\gamma\) and \(-\alpha\), \(-\beta\), \(-\gamma\), the \emph{width} of \(\mathfrak{K}\) in the direction \((\alpha,\beta,\gamma)\). Let us now take the domain \(\mathfrak{K}\) to be a body, so that all its widths are \(>0\). If \(\mathfrak{p}\) and \(\mathfrak{q}\) are two points of \(\mathfrak{K}\) in the supporting planes to \(\mathfrak{K}\) with normals \(\alpha\), \(\beta\), \(\gamma\) and \(-\alpha\), \(-\beta\), \(-\gamma\), then the length of the segment \(\mathfrak{p}\mathfrak{q}\) joining them is at least as great as the width of \(\mathfrak{K}\) in that direction, so by the result at \Go{en-eq-1819-172}{(172)} and by \Go{en-eq-1758-126}{(126)} we have
\[\frac{3}{4\pi}V(\mathfrak{p}\mathfrak{q},\mathfrak{G},\mathfrak{G})\geqq\frac{1}{4}(H(\alpha,\beta,\gamma)+H(-\alpha,-\beta,-\gamma)).\]
On the other hand, this segment \(\mathfrak{p}\mathfrak{q}\) is entirely contained in \(\mathfrak{K}\), so by \Go{en-eq-1818-171}{(171)} we have
\[\frac{3}{4\pi}V(\mathfrak{K},\mathfrak{G},\mathfrak{G})>\frac{3}{4\pi}V(\mathfrak{p}\mathfrak{q},\mathfrak{G},\mathfrak{G}),\]
and thus we always have
\[\frac{3}{4\pi}V_2>\frac{1}{4}(H(\alpha,\beta,\gamma)+H(-\alpha,-\beta,-\gamma)). \tag{174}\]
If we take the origin of coordinates to coincide with the center of gravity of \(\mathfrak{K}\), then by \Go{en-eq-1784-143}{(143)} we always have
\[H(-\alpha,-\beta,-\gamma)\geqq\frac{1}{3}H(\alpha,\beta,\gamma)\]
and hence
\[\frac{3}{4\pi}V_2>\frac{1}{3}H(\alpha,\beta,\gamma). \tag{175}\]
In particular, it follows that the maximum of \(H(\alpha,\beta,\gamma)\), that is, the radius \(R\) of the smallest ball that contains the whole body \(\mathfrak{K}\) and has the center of gravity of \(\mathfrak{K}\) as its center, is always \(<\frac{9}{4\pi}V_2\). If in particular \(\mathfrak{K}\) is a body with the origin as its center, we have in general
\[H(-\alpha,-\beta,-\gamma)=H(\alpha,\beta,\gamma)\]
and therefore
\[R<\frac{3}{2\pi}V_2.\]

On the other hand, \Go{en-eq-1820-173}{(173)} shows at once that the greatest width of \(\mathfrak{K}\) is certainly \(\geqq\frac{3}{2\pi}V_2\), with the equality sign \NFolio{MK25}{215}holding here only if all the widths of \(\mathfrak{K}\) are equal to one another; and from \Go{en-eq-1817-170}{(170)} it follows that we certainly have \(R\geqq\frac{3}{4\pi}V_2\), with the equality sign here holding only if \(\mathfrak{K}\) is a ball.

\Head{\SecKey{20-s26}\HeadMark{20-h1823}{§ 26. The Surface Area of a Convex Body as Four Times the Arithmetic Mean of Its Projections}§ 26. The Surface Area of a Convex Body as Four Times the Arithmetic Mean of Its Projections.}
Let \(\mathfrak{K}\) be a convex body with supporting plane function \(H(u,v,w)\). For every point \(x\), \(y\), \(z\) in \(\mathfrak{K}\), the values \(x\), \(y\) satisfy the conditions
\[\EqKey{en-eq-1824-176}ux+vy\leqq H(u,v,0) \tag{176}\]
for all possible systems of values \(u\), \(v\). Conversely, if \(a\), \(b\) is a particular system for which \(H(u,v,0)-au-bv\geqq 0\) always holds, then by what we saw in \Go{en-20-s10}{§ 10} we can always find a constant \(c\) such that \(H(u,v,w)-au-bv-cw\geqq 0\) also holds for arbitrary values \(u\), \(v\), \(w\); the point with coordinates \(a\), \(b\), \(c\) then belongs to \(\mathfrak{K}\). Accordingly, we call the region \(\mathfrak{F}\) in the \(xy\)-plane defined by all the inequalities \Go{en-eq-1824-176}{(176)}, a certain oval in this plane, the (orthogonal) \emph{projection} of the body \(\mathfrak{K}\) onto the \(xy\)-plane. We now want to express the area \(F\) of this oval \(\mathfrak{F}\) as a mixed volume.

Let \(\mathfrak{C}\) denote the segment of length 1 that runs from the point \(0\), \(0\), \(-\frac{1}{2}\) to the point \(0\), \(0\), \(\frac{1}{2}\), and let us consider the body \(\mathfrak{K}+t\mathfrak{C}\), taking the parameter to satisfy \(t>H(0,\penalty300 0,\penalty300 1)+H(0,\penalty300 0,\penalty300 -1)=t_0\). For every point \(a\), \(b\), \(c\) in \(\mathfrak{K}\) we have \(-H(0,\penalty300 0,\penalty300 -1)\leqq c\leqq H(0,\penalty300 0,\penalty300 1)\). As the point \(a\), \(b\), \(c\) ranges over the body \(\mathfrak{K}\), the body \(\mathfrak{K}+t\mathfrak{C}\) is generated by the totality of all the points \(a\), \(b\), \(z\) that can be formed from it with \(-\frac{t}{2}\leqq z-c\leqq\frac{t}{2}\). Now for any system \(a\), \(b\) in \(\mathfrak{F}\), the coordinate \(z\) always stays within the bounds
\[-\frac{t}{2}-H(0,0,-1)\leqq z\leqq\frac{t}{2}+H(0,0,1),\]
while by our assumption on \(t\) it takes, in each case, at least all the values in the interval
\[-\frac{t}{2}+H(0,0,1)\leqq z\leqq\frac{t}{2}-H(0,0,-1).\]
We thus have two right cylinders with \(\mathfrak{F}\) as cross section and with heights \(=t\pm t_0\), the first containing the body \(\mathfrak{K}+t\mathfrak{C}\) and the second lying entirely within it. So we find that the volume of \(\mathfrak{K}+t\mathfrak{C}\) is on the one hand \(\leqq(t+t_0)F\) and on the other \(\geqq(t-t_0)F\). If we compare this result with the expression for this volume given by \Go{en-eq-1771-134}{(134)} and let \(t\) grow beyond all \NFolio{MK25}{216}bounds, we see that \(V(\mathfrak{C},\mathfrak{C},\mathfrak{C})=0\), \(3V(\mathfrak{K},\mathfrak{C},\mathfrak{C})=0\), and \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{C})=F\).

In exactly the same way we can define the (orthogonal) projection of the body \(\mathfrak{K}\) onto a plane \(\alpha x+\beta y+\gamma z=0\) with any direction \((\alpha,\beta,\gamma)\) as its normal. We need only make an orthogonal change of coordinates in which the new third axis points in the direction \((\alpha,\beta,\gamma)\). We call this projection, which is an oval in that plane, \(\mathfrak{F}(\alpha,\beta,\gamma)\), and its area \(F(\alpha,\beta,\gamma)\). Then, if \(\mathfrak{r}\) denotes the point with coordinates \(\alpha\), \(\beta\), \(\gamma\) and \((\mathfrak{o}\mathfrak{r})\) the segment from \(\mathfrak{o}\) to \(\mathfrak{r}\), we always find
\[3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{r}))=F(\alpha,\beta,\gamma). \tag{177}\]

We now define a function \(F(u,v,w)\) for all possible real values of \(u\), \(v\), \(w\) by setting, whenever \(t>0\),
\[F(t\alpha,t\beta,t\gamma)=tF(\alpha,\beta,\gamma), \tag{178}\]
and also taking \(F(0,0,0)=0\). If \(\mathfrak{s}\) denotes the point with coordinates \(u\), \(v\), \(w\), and \((\mathfrak{o}\mathfrak{s})\) denotes the segment from \(\mathfrak{o}\) to \(\mathfrak{s}\) or, if \(\mathfrak{s}\) coincides with \(\mathfrak{o}\), just that point, then we always have
\[\EqKey{en-eq-1827-179}3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s}))=F(u,v,w). \tag{179}\]

On the strength of this formula we can now prove the general inequality
\[\EqKey{en-eq-1828-180}F(u_1,v_1,w_1)+F(u_2,v_2,w_2)\geqq F(u_1+u_2,v_1+v_2,w_1+w_2). \tag{180}\]
Indeed, let \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}\) be the points with coordinates \(u_1\), \(v_1\), \(w_1\); \(u_2\), \(v_2\), \(w_2\); and \(u_1+u_2\), \(v_1+v_2\), \(w_1+w_2\). The region formed by adding \((\mathfrak{o}\mathfrak{s}_1)\) and \((\mathfrak{o}\mathfrak{s}_2)\) in the sense of \Go{en-20-s17}{§ 17} is then the parallelogram with vertices \(\mathfrak{o}\), \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}\), and so it certainly contains the entire region \((\mathfrak{o}\mathfrak{s})\); by \Go{en-eq-1766-133}{(133)} we therefore have
\[3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s}_1)+(\mathfrak{o}\mathfrak{s}_2))\geqq 3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s})),\]
while for the left-hand side \Go{en-eq-1758-127}{(127)} gives
\[=3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s}_1))+3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{s}_2)).\]
Together with \Go{en-eq-1827-179}{(179)}, these facts lead at once to the inequality \Go{en-eq-1828-180}{(180)}.

Moreover, since in every direction the two projections \(\mathfrak{F}(-\alpha,-\beta,-\gamma)\) and \(\mathfrak{F}(\alpha,\beta,\gamma)\) coincide, we always have \(F(-u,\penalty300 -v,\penalty300 -w)=F(u,\penalty300 v,\penalty300 w)\).

The properties we have just established show that \(F(u,v,w)\) is the supporting plane function of a certain convex body \(\mathfrak{L}\) with the origin as its center, which we will call the \emph{projection body} of \(\mathfrak{K}\). If we replace \(\mathfrak{K}\) by \(t\mathfrak{K}\), with \(t>0\), then \(\mathfrak{L}\) becomes \(t^2\mathfrak{L}\); if we translate \(\mathfrak{K}\), then \(\mathfrak{L}\) remains unchanged. We will now show that the surface area of the body \(\mathfrak{K}\) is four times the mean distance to the supporting planes of \(\mathfrak{L}\).

\NFolio{MK25}{217}Let us first consider the case in which \(\mathfrak{K}\) is a polyhedron. Let \(\mathfrak{K}\) have \(\nu\) faces \(\mathfrak{F}_{\tau}\) \((\tau=1,\penalty300 2,\penalty300 \ldots,\penalty300 \nu)\), and let \((\alpha_{\tau},\beta_{\tau},\gamma_{\tau})\) be the outward normal and \(F_{\tau}\) the area of \(\mathfrak{F}_{\tau}\). The surface area of \(\mathfrak{K}\) is defined by
\[\mathfrak{O}=3V(\mathfrak{K},\mathfrak{K},\mathfrak{G})=F_1+F_2+\cdots+F_{\nu}. \tag{181}\]
If we consider the orthogonal projection of \(\mathfrak{K}\) onto any plane \(\alpha x+\beta y+\gamma z=0\), a line perpendicular to that plane through any internal point of this projection \(\mathfrak{F}(\alpha,\beta,\gamma)\) meets the boundary of \(\mathfrak{K}\) at two points, once at a point of a face \(\mathfrak{F}_{\tau}\) for which \(\alpha\alpha_{\tau}+\beta\beta_{\tau}+\gamma\gamma_{\tau}>0\), and then at a point of a face for which the corresponding expression is \(<0\). This gives twice the area of the projection:
\[2F(\alpha,\beta,\gamma)=\sum_{\tau}|\alpha\alpha_{\tau}+\beta\beta_{\tau}+\gamma\gamma_{\tau}|F_{\tau}\quad(\tau=1,2,\ldots,\nu). \tag{182}\]
Using \Go{en-eq-1819-172}{(172)}, we find from this the mean distance to the supporting planes of the body \(\mathfrak{L}\):
\[\frac{1}{4\pi}\int F(\alpha,\beta,\gamma)\,d\omega=\frac{1}{4}\sum_{\tau}F_{\tau}=\frac{1}{4}\mathfrak{O},\]
and hence the relation
\[\EqKey{en-eq-1831-183}\frac{3}{4\pi}V(\mathfrak{L},\mathfrak{G},\mathfrak{G})=\frac{3}{4}V(\mathfrak{K},\mathfrak{K},\mathfrak{G}). \tag{183}\]

We can now easily extend this relation to an arbitrary convex body \(\mathfrak{K}\) by using the following observation. Let \(\mathfrak{K}\), \(\mathfrak{K}^{*}\) be two convex bodies, let \(\mathfrak{L}\), \(\mathfrak{L}^{*}\) be the projection bodies of \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\), respectively, and let \(H\), \(H^{*}\), \(F\), \(F^{*}\) be the supporting plane functions of \(\mathfrak{K}\), \(\mathfrak{K}^{*}\), \(\mathfrak{L}\), \(\mathfrak{L}^{*}\). If the body \(\mathfrak{K}\) is contained entirely in the body \(\mathfrak{K}^{*}\), then clearly the projection of \(\mathfrak{K}\) onto any plane \(\alpha x+\beta y+\gamma z=0\) is always contained entirely in the projection of \(\mathfrak{K}^{*}\) onto that plane. Consequently we always have \(F(\alpha,\penalty300 \beta,\penalty300 \gamma)\leqq F^{*}(\alpha,\penalty300 \beta,\penalty300 \gamma)\), and so \(\mathfrak{L}\) too is contained in \(\mathfrak{L}^{*}\). We can add that if \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\) are different, then \(\mathfrak{L}\) and \(\mathfrak{L}^{*}\) cannot be identical either. For then we can certainly find a direction \((\alpha_0,\beta_0,\gamma_0)\) for which \(H(\alpha_0,\penalty300 \beta_0,\penalty300 \gamma_0)<H^{*}(\alpha_0,\penalty300 \beta_0,\penalty300 \gamma_0)\). If we now choose for \((\alpha,\beta,\gamma)\) any direction orthogonal to \((\alpha_0,\beta_0,\gamma_0)\), the orthogonal projections of \(\mathfrak{K}\) and of \(\mathfrak{K}^{*}\) onto the plane \(\alpha x+\beta y+\gamma z=0\) are two ovals in that plane with different supporting line functions, so we must have \(F(\alpha,\penalty300 \beta,\penalty300 \gamma)<F^{*}(\alpha,\penalty300 \beta,\penalty300 \gamma)\).

If now \(\mathfrak{K}\) is an arbitrary convex body and not a polyhedron, we pick any interior point \(\mathfrak{k}\) of \(\mathfrak{K}\). Then for every positive quantity \(\varepsilon\) we can find a polyhedron \(\mathfrak{K}^{*}\) such that \(\mathfrak{K}\) \NFolio{MK25}{218}is contained entirely in \(\mathfrak{K}^{*}\) and on the other hand contains the entire polyhedron \(\frac{1}{1+\varepsilon}\mathfrak{K}^{*}+\frac{\varepsilon}{1+\varepsilon}\mathfrak{k}\). If we denote the projection body of \(\mathfrak{K}^{*}\) by \(\mathfrak{L}^{*}\), then in each case \(\mathfrak{L}\) is contained in \(\mathfrak{L}^{*}\) and on the other hand contains the body \(\frac{1}{(1+\varepsilon)^2}\mathfrak{L}^{*}\). Thus we have
\[\frac{3}{4\pi}V(\mathfrak{L}^{*},\mathfrak{G},\mathfrak{G})\geqq\frac{3}{4\pi}V(\mathfrak{L},\mathfrak{G},\mathfrak{G})\geqq\frac{3}{4(1+\varepsilon)^2\pi}V(\mathfrak{L}^{*},\mathfrak{G},\mathfrak{G}),\]
while at the same time
\[\frac{3}{4}V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{G})\geqq\frac{3}{4}V(\mathfrak{K},\mathfrak{K},\mathfrak{G})\geqq\frac{3}{4(1+\varepsilon)^2}V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{G}).\]
Now since \(\mathfrak{K}^{*}\) is a polyhedron, we already know that in these two chains the first terms agree and so do the third. Letting \(\varepsilon\) decrease to zero, we then get formula \Go{en-eq-1831-183}{(183)} for the body \(\mathfrak{K}\) as well. We can state the formula thus established in general,
\[\EqKey{en-eq-1833-184}\frac{1}{4}\mathfrak{O}=\frac{1}{4\pi}\int F(\alpha,\beta,\gamma)\,d\omega, \tag{184}\]
briefly as follows:

The surface area of a convex body is four times the arithmetic mean of the cross sections of all the cylinders circumscribed about the body.

From this expression for the surface area of a convex body and the observation made at \Go{en-eq-1818-171}{(171)}, we see at once, in particular, that if a convex body \(\mathfrak{K}\) is contained in another convex body \(\mathfrak{K}^{*}\), then the surface area of \(\mathfrak{K}\) is always strictly smaller than the surface area of \(\mathfrak{K}^{*}\).

If we apply the inequalities \(\frac{3}{2\pi}V_2>R\geqq\frac{3}{4\pi}V_2\) found at the end of \Go{en-20-s25}{§ 25} for bodies with a center to the body \(\mathfrak{L}\) considered above, we find that even the maximum of \(F(\alpha,\beta,\gamma)\) is \(<\frac{1}{2}\mathfrak{O}\) and that, on the other hand, it is \(\geqq\frac{1}{4}\mathfrak{O}\). Thus for a convex body \(\mathfrak{K}\) with surface area \(\mathfrak{O}\), every projection has area \(<\frac{1}{2}\mathfrak{O}\), and there are always projections whose area is \(\geqq\frac{1}{4}\mathfrak{O}\).

In general, for an arbitrary plane surface \(\mathfrak{F}\) of area \(F\), we find by relation \Go{en-eq-1819-172}{(172)} that the arithmetic mean, formed as in \Go{en-eq-1833-184}{(184)}, of its projections onto all the planes through the origin is always \(=\frac{1}{2}F\). Consequently, even for arbitrary surfaces in space, which need not be convex or closed, \NFolio{MK25}{219}we can under very general conditions set the surface area equal to twice the arithmetic mean of all orthogonal projections of the surface, provided that in each projection we count the portions covered more than once according to the number of times they are covered.

\Head{\SecKey{20-s27}\HeadMark{20-h1838}{§ 27. Generalization of the Concept of Surface Area}§ 27. Generalization of the Concept of Surface Area.}
While the preceding discussion rested entirely on the special properties of the ball, we now develop a noteworthy generalization of the concept of surface area in which the part played by the ball \(\mathfrak{G}\) in the formula \(\mathfrak{O}=3V(\mathfrak{K},\mathfrak{K},\mathfrak{G})\) of \Go{en-20-s24}{§ 24} is taken over by an arbitrary convex domain.

For each direction \((\alpha,\beta,\gamma)\), that is, for each point of the sphere \(\alpha^2+\beta^2+\gamma^2=1\), let us for now choose a value \(M(\alpha,\beta,\gamma)\) quite arbitrarily; this value can be positive, zero, or negative. If \(\mathfrak{F}\) is then a polygon in a plane \(\alpha x+\beta y+\gamma z=d\) with normal \((\alpha,\beta,\gamma)\) and \(F\) is the area of this polygon in the ordinary sense, we define \emph{the generalized} (abbreviated \emph{g.}) \emph{area of \(\mathfrak{F}\) on the \((\alpha,\beta,\gamma)\) side of that plane} to be the product \(M(\alpha,\beta,\gamma)F\). If we choose different factors \(M(\alpha,\beta,\gamma)\) and \(M(-\alpha,-\beta,-\gamma)\), then the polygon \(\mathfrak{F}\) is assigned different g. areas on the two sides of its plane. For a polyhedron \(\mathfrak{P}\), by the \emph{outer} g. areas of its faces we mean their g. areas on the sides of their planes to which the outward normals of those planes with respect to \(\mathfrak{P}\) point.

We now define the generalized (g.) surface area of a polyhedron as the sum of the outer g. areas of all its faces.

We now ask what conditions the function \(M(\alpha,\beta,\gamma)\) must satisfy over the totality of directions \((\alpha,\beta,\gamma)\) so that a definite value for the g. surface area can be assigned to any convex body as well, and the following requirement is then met in general:

\LineKey{en-eq-1843-I}\Go{en-eq-1843-I}{(I.)} \emph{If a convex body \(\mathfrak{K}\) is contained in another convex body \(\mathfrak{K}^{*}\), the g. surface area of \(\mathfrak{K}\) must never be greater than the g. surface area of \(\mathfrak{K}^{*}\).}

To answer the question just raised, we look first at some simple convex bodies. Let \((\alpha,\beta,\gamma)\) be any direction, \((\mathfrak{o}\mathfrak{r})\) the segment from the origin \(\mathfrak{o}\) to the point \(\mathfrak{r}\) with coordinates \(\alpha\), \(\beta\), \(\gamma\), and \(\mathfrak{F}\) a triangle in the plane \(\alpha x+\beta y+\gamma z=0\) \NFolio{MK25}{220}with area \(F=1\) and with the origin \(\mathfrak{o}\) in its interior. For positive \(s\), the region \(s\mathfrak{F}+(\mathfrak{o}\mathfrak{r})\) is then the triangular prism with base \(s\mathfrak{F}\) and height \((\mathfrak{o}\mathfrak{r})\), and the larger we take \(s\), the more this convex body contains. The g. surface area of this prism evidently has the expression
\[(M(\alpha,\beta,\gamma)+M(-\alpha,-\beta,-\gamma))s^2+Ns,\]
where \(N\) is a value independent of \(s\); by our requirement this expression must never decrease as \(s\) grows. It follows that in any direction we must always have
\[\EqKey{en-eq-1844-185}M(\alpha,\beta,\gamma)+M(-\alpha,-\beta,-\gamma)\geqq 0. \tag{185}\]

We now define a function \(M(u,v,w)\) for arbitrary values \(u\), \(v\), \(w\) by stipulating that for \(t>0\) we always have
\[\EqKey{en-eq-1845-186}M(t\alpha,t\beta,t\gamma)=tM(\alpha,\beta,\gamma), \tag{186}\]
and also taking \(M(0,0,0)=0\).

Let \(\alpha_1\), \(\beta_1\), \(\gamma_1\); \(\alpha_2\), \(\beta_2\), \(\gamma_2\) be any two directions that are distinct and not opposite, let \(t_1\), \(t_2\) be values \(>0\), and set
\[t_1\alpha_1=u_1,\quad t_1\beta_1=v_1,\quad t_1\gamma_1=w_1;\quad t_2\alpha_2=u_2,\quad t_2\beta_2=v_2,\quad t_2\gamma_2=w_2.\]
Next let \(\alpha_3\), \(\beta_3\), \(\gamma_3\) be one of the two directions perpendicular to both of those, and \(\mathfrak{r}_3\) the point with coordinates \(\alpha_3\), \(\beta_3\), \(\gamma_3\); write \(\psi_i=\alpha_ix+\beta_iy+\gamma_iz\) \((i=1,2,3)\). In the plane \(\psi_3=0\) we choose a point \(\mathfrak{p}_1\) on the line \(\psi_1=0\) for which \(\psi_2<0\) and the length \(\mathfrak{o}\mathfrak{p}_1=t_1\), and a point \(\mathfrak{p}_2\) on the line \(\psi_2=0\) for which \(\psi_1<0\) and the length \(\mathfrak{o}\mathfrak{p}_2=t_2\). In the triangle \(\mathfrak{p}_1\mathfrak{o}\mathfrak{p}_2\), the sides \(\mathfrak{o}\mathfrak{p}_1\) and \(\mathfrak{o}\mathfrak{p}_2\) then have lengths \(t_1\) and \(t_2\) and outward normals \((\alpha_1,\beta_1,\gamma_1)\) and \((\alpha_2,\beta_2,\gamma_2)\); let \(t\) be the length of the side \(\mathfrak{p}_1\mathfrak{p}_2\) and \((-\alpha,-\beta,-\gamma)\) its outward normal with respect to the triangle, and set \(t\alpha=u\), \(t\beta=v\), \(t\gamma=w\). If we apply the three relations \Go{en-eq-1774-136}{(136)} to the triangular prism with \(\mathfrak{p}_1\mathfrak{o}\mathfrak{p}_2\) as one base and \(\mathfrak{o}\mathfrak{r}_3\) as its height, then, since the two bases of the prism have equal areas and oppositely directed normals, we come to the equations:
\[u_1+u_2-u=0,\quad v_1+v_2-v=0,\quad w_1+w_2-w=0.\]

Now let \(\mathfrak{q}\) be any point in \(\psi_3=0\) that lies in the angular region \(\psi_1<0\), \(\psi_2<0\) and also outside the triangle \(\mathfrak{p}_1\mathfrak{o}\mathfrak{p}_2\). Let us compare the g. surface areas of two right prisms, one with the quadrilateral \(\mathfrak{o}\mathfrak{p}_1\mathfrak{q}\mathfrak{p}_2\) as base and the other with the triangle \(\mathfrak{p}_1\mathfrak{q}\mathfrak{p}_2\) as base, both with the same height of length \(=s\). The first of these prisms contains \NFolio{MK25}{221}the second, so by our requirement the difference between their g. surface areas must be \(\geqq 0\). This difference has the expression
\[\begin{aligned}s(t_1M(\alpha_1,\beta_1,\gamma_1)&+t_2M(\alpha_2,\beta_2,\gamma_2)-tM(\alpha,\beta,\gamma))\\ &+F(M(\alpha_3,\beta_3,\gamma_3)+M(-\alpha_3,-\beta_3,-\gamma_3)),\end{aligned}\]
where \(F\) denotes the area of the triangle \(\mathfrak{p}_1\mathfrak{o}\mathfrak{p}_2\). Since this difference must be \(\geqq 0\) for any positive value of \(s\), the coefficient of \(s\) in it must be \(\geqq 0\), so that
\[\EqKey{en-eq-1847-187}M(u_1,v_1,w_1)+M(u_2,v_2,w_2)\geqq M(u_1+u_2,v_1+v_2,w_1+w_2). \tag{187}\]
--- For arguments \(u_1\), \(v_1\), \(w_1\); \(u_2\), \(v_2\), \(w_2\) for which \(\frac{u_2}{u_1}=\frac{v_2}{v_1}=\frac{w_2}{w_1}\) and this value is \(>0\) or \(<0\), we get the same relation from \Go{en-eq-1845-186}{(186)} alone in the first case and from \Go{en-eq-1845-186}{(186)} together with \Go{en-eq-1844-185}{(185)} in the second.

Thus for requirement \Go{en-eq-1843-I}{(I)} to hold, the function \(M(u,v,w)\) must satisfy conditions \Go{en-eq-1844-185}{(185)}, \Go{en-eq-1845-186}{(186)}, \Go{en-eq-1847-187}{(187)}; by \Go{en-20-s11}{§ 11} it then turns out to be the supporting plane function of some convex domain \(\mathfrak{M}\), which can be a convex body, but also an oval, a segment, or a point. By formula \Go{en-eq-1773-135}{(135)}, for a polyhedron \(\mathfrak{P}\) the g. surface area is then simply the value of the expression \(3V(\mathfrak{P},\mathfrak{P},\mathfrak{M})\), and the theorem at \Go{en-eq-1766-133}{(133)} shows that for an arbitrary convex body \(\mathfrak{K}\) the g. surface area can then only be \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})\) if \Go{en-eq-1843-I}{(I)} is to hold. But if we define the g. surface area of a convex body \(\mathfrak{K}\) in general by \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})\), it is indeed clear that all the requirements we have placed on this concept are satisfied. We call the domain \(\mathfrak{M}\) just used the \emph{gauge domain} for g. surface areas.

If, for example, we take for \(\mathfrak{M}\) the segment from \(\mathfrak{o}\) to the point \(\mathfrak{c}\) with coordinates 0, 0, 1, then by \Go{en-20-s26}{§ 26} the g. surface area \(3V(\mathfrak{K},\mathfrak{K},(\mathfrak{o}\mathfrak{c}))\) is the area of the projection of \(\mathfrak{K}\) onto the \(xy\)-plane.

Next take for \(\mathfrak{M}\) the cube \(\mathfrak{W}\) defined by
\[0\leqq x\leqq 1,\quad 0\leqq y\leqq 1,\quad 0\leqq z\leqq 1. \tag{188}\]
If \(\mathfrak{a}\), \(\mathfrak{b}\), \(\mathfrak{c}\) denote the points with coordinates 1, 0, 0; 0, 1, 0; and 0, 0, 1, then \(\mathfrak{W}\) is identical to the sum of the three segments \((\mathfrak{o}\mathfrak{a})+(\mathfrak{o}\mathfrak{b})+(\mathfrak{o}\mathfrak{c})\), and by rule \Go{en-eq-1758-127}{(127)} we therefore find that the g. surface area \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{W})\) is the sum of the areas of the three projections of the body \(\mathfrak{K}\) onto the three coordinate planes.

Finally, take for \(\mathfrak{M}\) the octahedron defined by
\[|x|+|y|+|z|\leqq 1. \tag{189}\]
Then \(M(\alpha,\beta,\gamma)\), the maximum of \(\alpha x+\beta y+\gamma z\) in this octahedron, is the largest of the three absolute values \(|\alpha|\), \(|\beta|\), \(|\gamma|\). \NFolio{MK25}{222}In view of formula \Go{en-eq-1773-135}{(135)}, we can then call \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})\) the maximal projection of \(\mathfrak{K}\) onto the three coordinate planes taken together.

We now go on to ask what special property the gauge domain \(\mathfrak{M}\) for generalized surface areas must have if \Go{en-eq-1843-I}{(I)} is to be replaced by the stronger statement: If a convex body \(\mathfrak{K}\) is contained in another convex body \(\mathfrak{K}^{*}\), then we have \(3V(\mathfrak{K},\mathfrak{K},\mathfrak{M})<\) (not merely \(\leqq\)) \(3V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{M})\). We will see that what is necessary and sufficient for this stronger statement is that the domain \(\mathfrak{M}\) have no vertex (see \Go{en-20-s13}{§ 13}).

Indeed, suppose first that \(\mathfrak{M}\) has some vertex \(\mathfrak{p}\). If \((\alpha,\beta,\gamma)\) is the normal of a vertex supporting plane to \(\mathfrak{M}\) through \(\mathfrak{p}\), then we can certainly find three supporting planes to \(\mathfrak{M}\) through \(\mathfrak{p}\) with three independent normal directions \((\alpha_i,\beta_i,\gamma_i)\) \((i=1,2,3)\), so that the determinant of the three rows \(\alpha_i\), \(\beta_i\), \(\gamma_i\) is nonzero, and such that
\[\EqKey{en-eq-1853-190}\alpha=t_1\alpha_1+t_2\alpha_2+t_3\alpha_3,\quad \beta=t_1\beta_1+t_2\beta_2+t_3\beta_3,\quad \gamma=t_1\gamma_1+t_2\gamma_2+t_3\gamma_3 \tag{190}\]
holds with three \emph{positive} factors \(t_1\), \(t_2\), \(t_3\). Since \(t_1\), \(t_2\), \(t_3\) are positive, \Go{en-eq-1847-187}{(187)} and \Go{en-eq-1845-186}{(186)} certainly give the inequality
\[\EqKey{en-eq-1853-191}M(\alpha,\beta,\gamma)\leqq t_1M(\alpha_1,\beta_1,\gamma_1)+t_2M(\alpha_2,\beta_2,\gamma_2)+t_3M(\alpha_3,\beta_3,\gamma_3), \tag{191}\]
and since all four of these supporting planes pass through the point \(\mathfrak{p}\), the sign here must be \(=\).

Now set
\[\psi_i=\alpha_ix+\beta_iy+\gamma_iz,\quad \psi=t_1\psi_1+t_2\psi_2+t_3\psi_3\quad(i=1,2,3),\]
and let \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}_3\) be the three points in the plane \(\psi=-1\) for which \(\psi_2=0\), \(\psi_3=0\); \(\psi_1=0\), \(\psi_3=0\); and \(\psi_1=0\), \(\psi_2=0\), respectively. The four points \(\mathfrak{o}\), \(\mathfrak{s}_1\), \(\mathfrak{s}_2\), \(\mathfrak{s}_3\) are then the vertices of a tetrahedron \(\mathfrak{T}\) whose four faces lie in the planes \(\psi=-1\), \(\psi_1=0\), \(\psi_2=0\), \(\psi_3=0\) and have outward normals \((-\alpha,-\beta,-\gamma)\), \((\alpha_1,\beta_1,\gamma_1)\), \((\alpha_2,\beta_2,\gamma_2)\), \((\alpha_3,\beta_3,\gamma_3)\). If we denote the areas of these faces by \(F\), \(F_1\), \(F_2\), \(F_3\), then \Go{en-eq-1774-136}{(136)} gives the equations
\[\begin{gathered}F\alpha=F_1\alpha_1+F_2\alpha_2+F_3\alpha_3,\quad F\beta=F_1\beta_1+F_2\beta_2+F_3\beta_3,\\ F\gamma=F_1\gamma_1+F_2\gamma_2+F_3\gamma_3;\end{gathered}\]
since the determinant of the expressions on the right in \(F_1\), \(F_2\), \(F_3\) is nonzero, comparing with \Go{en-eq-1853-190}{(190)} gives:
\[\EqKey{en-eq-1854-192}F_1=t_1F,\quad F_2=t_2F,\quad F_3=t_3F. \tag{192}\]

Now if \(\mathfrak{s}^{*}\) is any point for which \(\psi_1<0\), \(\psi_2<0\), \(\psi_3<0\), \(\psi<-1\), then the two tetrahedra \(\mathfrak{o}\mathfrak{s}_1\mathfrak{s}_2\mathfrak{s}_3\) and \(\mathfrak{s}^{*}\mathfrak{s}_1\mathfrak{s}_2\mathfrak{s}_3\) again fit together to form a convex body \(\mathfrak{T}^{*}\), and for \NFolio{MK25}{223}\[3V(\mathfrak{T}^{*},\mathfrak{T}^{*},\mathfrak{M})-3V(\mathfrak{T},\mathfrak{T},\mathfrak{M})\]
we have the expression
\[\EqKey{en-eq-1855-193}\begin{aligned}F_1M(\alpha_1,\beta_1,\gamma_1)&+F_2M(\alpha_2,\beta_2,\gamma_2)\\ &+F_3M(\alpha_3,\beta_3,\gamma_3)-FM(\alpha,\beta,\gamma),\end{aligned} \tag{193}\]
which by \Go{en-eq-1854-192}{(192)}, and because the sign in \Go{en-eq-1853-191}{(191)} is \(=\), turns out to be \(=0\). Thus in \(\mathfrak{T}\) and \(\mathfrak{T}^{*}\) we would have two different convex bodies, the first contained entirely in the second, and yet both with the same g. surface area.

Suppose now, on the other hand, that the domain \(\mathfrak{M}\) has no vertex. Take any tetrahedron \(\mathfrak{T}\) whose four faces have areas \(F\), \(F_1\), \(F_2\), \(F_3\) and outward normals \((-\alpha,-\beta,-\gamma)\), \((\alpha_1,\beta_1,\gamma_1)\), \((\alpha_2,\beta_2,\gamma_2)\), \((\alpha_3,\beta_3,\gamma_3)\). Then the expression \Go{en-eq-1855-193}{(193)} formed with these quantities must always be \(>0\). Indeed, equations \Go{en-eq-1853-190}{(190)} hold with \Go{en-eq-1854-192}{(192)}, so \Go{en-eq-1853-191}{(191)} holds and the expression \Go{en-eq-1855-193}{(193)} is certainly \(\geqq 0\). Now if this expression were \(=0\), the equation
\[M(\alpha,\beta,\gamma)-\alpha x-\beta y-\gamma z=0\]
could hold in \(\mathfrak{M}\), where we have
\[M(\alpha_i,\beta_i,\gamma_i)-\alpha_ix-\beta_iy-\gamma_iz\geqq 0\quad(i=1,2,3)\]
throughout, only when the sign \(=\) holds in all three of these last inequalities at once; that is, the intersection of the three supporting planes to \(\mathfrak{M}\) with normals \((\alpha_i,\beta_i,\gamma_i)\) would have to be a point of \(\mathfrak{M}\), and this point would then be a vertex of \(\mathfrak{M}\).

Now let \(\mathfrak{K}\) and \(\mathfrak{K}^{*}\) be any two different convex bodies, with \(\mathfrak{K}\) contained entirely in \(\mathfrak{K}^{*}\). We can certainly construct a plane \(\{\mathfrak{F}\}\) that contains interior points of \(\mathfrak{K}^{*}\) but does not meet \(\mathfrak{K}\) at all, and let \((\alpha,\beta,\gamma)\) be the normal to this plane pointing to the side on which \(\mathfrak{K}\) does not lie. We choose in \(\{\mathfrak{F}\}\) three noncollinear points \(\mathfrak{q}_1\), \(\mathfrak{q}_2\), \(\mathfrak{q}_3\) from \(\mathfrak{K}^{*}\). We can then choose a fourth point \(\mathfrak{q}\) from \(\mathfrak{K}^{*}\) so close to the plane \(\{\mathfrak{F}\}\) on its \((\alpha,\beta,\gamma)\) side that in the tetrahedron \(\mathfrak{T}=(\mathfrak{q},\penalty300 \mathfrak{q}_1,\penalty300 \mathfrak{q}_2,\penalty300 \mathfrak{q}_3)\) the outward normals to the three faces \(\mathfrak{F}_1\), \(\mathfrak{F}_2\), \(\mathfrak{F}_3\) containing \(\mathfrak{q}\) differ as little as we please from \((\alpha,\beta,\gamma)\), and the planes \(\{\mathfrak{F}_1\}\), \(\{\mathfrak{F}_2\}\), \(\{\mathfrak{F}_3\}\) of these faces also do not meet \(\mathfrak{K}\) and leave it on the same side as the fourth vertex of \(\mathfrak{T}\) in each case. Now let \(\mathfrak{J}^{*}\) be that part of \(\mathfrak{K}^{*}\) that satisfies all three conditions given by the supporting planes \(\{\mathfrak{F}_1\}\), \(\{\mathfrak{F}_2\}\), \(\{\mathfrak{F}_3\}\) to \(\mathfrak{T}\), and let \(\mathfrak{J}\) be the part of \(\mathfrak{J}^{*}\) that does not lie on the \((\alpha,\beta,\gamma)\) side of \(\{\mathfrak{F}\}\). Then \(\mathfrak{J}^{*}\) is contained in \(\mathfrak{K}^{*}\) and \(\mathfrak{K}\) in \(\mathfrak{J}\), and \(\mathfrak{J}^{*}\) is made up of \(\mathfrak{J}\) and \(\mathfrak{T}\), which meet at the face \(\mathfrak{F}\). \NFolio{MK25}{224}We therefore have
\[3V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{M})\geqq 3V(\mathfrak{J}^{*},\mathfrak{J}^{*},\mathfrak{M}),\quad 3V(\mathfrak{J},\mathfrak{J},\mathfrak{M})\geqq 3V(\mathfrak{K},\mathfrak{K},\mathfrak{M}),\]
and by \Go{en-eq-1776-137}{(137)} the difference \(3V(\mathfrak{J}^{*},\penalty300 \mathfrak{J}^{*},\penalty300 \mathfrak{M})-3V(\mathfrak{J},\penalty300 \mathfrak{J},\penalty300 \mathfrak{M})\) is equal to the expression \Go{en-eq-1855-193}{(193)} for the tetrahedron \(\mathfrak{T}\) and so is \(>0\). Hence we always have
\[3V(\mathfrak{K}^{*},\mathfrak{K}^{*},\mathfrak{M})>3V(\mathfrak{K},\mathfrak{K},\mathfrak{M}). \tag{194}\]

In particular, for surface areas in the ordinary sense, whose gauge body is the ball of radius 1 centered at the origin, we thus recover the fact:

If a convex body \(\mathfrak{K}\) is contained entirely in another convex body \(\mathfrak{K}^{*}\), then \(\mathfrak{K}\) always has a smaller surface area than \(\mathfrak{K}^{*}\).

\Head{\SecKey{20-s28}\HeadMark{20-h1860}{§ 28. Tangential Bodies and Cap Bodies}§ 28. Tangential Bodies and Cap Bodies.}
For later use, we discuss here another limiting case of the inequality \Go{en-eq-1766-133}{(133)}. Let \(\mathfrak{K}\) and \(\mathfrak{K}'\) be two convex bodies with supporting plane functions \(H\) and \(H'\), and suppose \(\mathfrak{K}'\) is contained entirely in \(\mathfrak{K}\). For the four quantities
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K}),\quad V(\mathfrak{K},\mathfrak{K},\mathfrak{K}'),\quad V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}'),\quad V(\mathfrak{K}',\mathfrak{K}',\mathfrak{K}'),\]
which we denote by \(V_0\), \(V_1\), \(V_2\), \(V_3\), \Go{en-eq-1766-133}{(133)} then certainly gives the inequalities
\[V_0\geqq V_1\geqq V_2\geqq V_3. \tag{195}\]

If \(\mathfrak{K}'\) is not identical to \(\mathfrak{K}\), there are interior points of \(\mathfrak{K}\) that do not belong to \(\mathfrak{K}'\), and consequently we certainly have \(V_0>V_3\). We now ask under what circumstances \(V_0>V_1\) and \(V_0>V_2\) hold.

We will call a convex body \(\mathfrak{K}\) a \emph{tangential body} of a convex body \(\mathfrak{K}'\) if every tangent plane (extreme supporting plane) to \(\mathfrak{K}\) is always also a supporting plane to \(\mathfrak{K}'\). By \Go{en-20-s14}{§ 14} and \Go{en-20-s13}{§ 13} it goes without saying that the body \(\mathfrak{K}\) then contains the entire body \(\mathfrak{K}'\). We will now prove the theorem:

\emph{If \(\mathfrak{K}'\) is contained in \(\mathfrak{K}\), then the equation}
\[\EqKey{en-eq-1864-196}V(\mathfrak{K},\mathfrak{K},\mathfrak{K})=V(\mathfrak{K},\mathfrak{K},\mathfrak{K}') \tag{196}\]
\emph{holds if and only if \(\mathfrak{K}\) is a tangential body of \(\mathfrak{K}'\).}

Indeed, suppose first that \(\mathfrak{K}'\) is contained in \(\mathfrak{K}\) and that there is a tangent plane to \(\mathfrak{K}\) that is \emph{not} also a supporting plane to \(\mathfrak{K}'\). For simplicity, we take the origin to be in the interior of \(\mathfrak{K}'\) and the positive \(z\)-axis to point in the direction of the outward normal to that tangent plane. Let \(c_0'\) be the smallest and \(c_1'\) the largest value of \(z\) in \(\mathfrak{K}'\), and \(c_0\) the smallest and \(c_1\) the largest value of \(z\) \NFolio{MK25}{225}in \(\mathfrak{K}\). By hypothesis, we then have \(c_0'<0<c_1'<c_1\). Let \(\delta\) be a positive quantity \(<c_1-c_1'\), and denote by \(\mathfrak{K}_0\) the part of \(\mathfrak{K}\) where \(z\leqq c_1-\delta\) and by \(\mathfrak{K}_1\) the part of \(\mathfrak{K}\) where \(z\geqq c_1-\delta\). Then \(\mathfrak{K}'\) is contained entirely in \(\mathfrak{K}_0\). The plane \(z=c_1-\delta\) has a certain oval \(\mathfrak{F}(\delta)\) in common with \(\mathfrak{K}\); we denote its area by \(F(\delta)\), its perimeter by \(U(\delta)\), and the largest of the radii of all disks contained entirely in the oval \(\mathfrak{F}(\delta)\) by \(r(\delta)\). By \Go{en-20-s14}{§ 14}, to say that the supporting plane \(z=c_1\) to \(\mathfrak{K}\) is a tangent plane to \(\mathfrak{K}\) is to say that the quotient \(\frac{r(\delta)}{\delta}\) grows beyond every bound as \(\delta\) decreases to zero. Since the oval \(\mathfrak{F}(\delta)\) contains a disk of radius \(r(\delta)\), the mixed area of \(\mathfrak{F}(\delta)\) and this disk is certainly no greater than the area of \(\mathfrak{F}(\delta)\); that is, we have
\[\frac{1}{2}r(\delta)U(\delta)\leqq F(\delta),\]
and so \(\frac{F(\delta)}{\delta U(\delta)}\) likewise grows beyond every bound as \(\delta\) decreases to zero.

By relation \Go{en-eq-1776-137}{(137)}, we have
\[\EqKey{en-eq-1866-197}V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}')+V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}')=V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')+\frac{1}{3}(c_1'-c_0')F(\delta). \tag{197}\]

If \(\mathfrak{K}\), and hence \(\mathfrak{K}_0\), is a polyhedron, and we express \(V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K})\) and \(V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}')\) as in \Go{en-eq-1773-135}{(135)}, then we see that the difference between the first and the second quantity is a sum of terms all \(\geqq 0\), one of them \(=\frac{1}{3}F(\delta)(c_1-c_1')\). We therefore have
\[V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K})\geqq V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}')+\frac{1}{3}(c_1-c_1')F(\delta). \tag{198}\]
This formula then carries over from the case of a polyhedron to that of an arbitrary convex body \(\mathfrak{K}\) in exactly the same way as relation \Go{en-eq-1776-137}{(137)}.

Moreover, since \(\mathfrak{K}_0\) is contained in \(\mathfrak{K}\), we have by \Go{en-eq-1766-133}{(133)}
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K})\geqq V(\mathfrak{K}_0,\mathfrak{K}_0,\mathfrak{K}). \tag{199}\]

Finally, we need an upper bound for \(V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}')\). Let \(\mathfrak{p}\) be a point of \(\mathfrak{K}\) in the supporting plane \(z=c_1\), \(\mathfrak{q}\) the intersection of \(\mathfrak{o}\mathfrak{p}\) with \(z=c_1-\delta\), and \(s\) the sine of the angle that \(\mathfrak{o}\mathfrak{p}\) makes with this plane, so that \(\frac{\delta}{s}\) is the length of \(\mathfrak{p}\mathfrak{q}\). By projecting the oval \(\mathfrak{F}(\delta)\) from the point \(\mathfrak{o}\) onto the plane \(z=c_1\), we form the oval \(\frac{c_1}{c_1-\delta}\mathfrak{F}(\delta)\) in that plane. If we then construct the cylinder \(\mathfrak{C}_1\) with this last oval as one base and with generators of the lateral surface parallel to and equal in length to \(\mathfrak{p}\mathfrak{q}\), so that the other base is formed by a dilatation of the oval \(\mathfrak{F}(\delta)\) about \(\mathfrak{q}\) in the ratio \(c_1:c_1-\delta\), \NFolio{MK25}{226}then this cylinder \(\mathfrak{C}_1\) obviously contains the entire body \(\mathfrak{K}_1\), and therefore we have
\[V(\mathfrak{C}_1,\mathfrak{C}_1,\mathfrak{K}')\geqq V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}'). \tag{200}\]

If we first take \(\mathfrak{K}\) to be a polyhedron, then \(\mathfrak{K}_1\) and \(\mathfrak{C}_1\) are also polyhedra, and the lateral surface of \(\mathfrak{C}_1\) has area
\[\leqq\frac{\delta}{s}\frac{c_1}{c_1-\delta}U(\delta),\]
where \(U(\delta)\) denotes the perimeter of \(\mathfrak{F}(\delta)\). If we now apply formula \Go{en-eq-1773-135}{(135)} to compute \(V(\mathfrak{C}_1,\mathfrak{C}_1,\mathfrak{K}')\) and denote by \(R'\) the maximum of the supporting plane distances \(H'(\alpha,\beta,\gamma)\) for \(\mathfrak{K}'\), we arrive at the inequality
\[\EqKey{en-eq-1870-201}\frac{1}{3}\left(\frac{c_1}{c_1-\delta}\right)^2F(\delta)(c_1'-c_0')+\frac{1}{3}\frac{\delta}{s}\frac{c_1}{c_1-\delta}U(\delta)R'\geqq V(\mathfrak{C}_1,\mathfrak{C}_1,\mathfrak{K}'). \tag{201}\]
This formula, like \Go{en-eq-1776-137}{(137)}, extends at once to the case of an arbitrary convex body \(\mathfrak{K}\).

Adding relations \Go{en-eq-1866-197}{(197)}--\Go{en-eq-1870-201}{(201)} now gives
\[\EqKey{en-eq-1871-202}\begin{aligned}V(\mathfrak{K},\mathfrak{K},\mathfrak{K})-V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')\geqq&\frac{1}{3}F(\delta)\left[c_1-c_1'-\frac{\delta(2c_1-\delta)}{(c_1-\delta)^2}(c_1'-c_0')\right]\\ &-\frac{1}{3}\delta U(\delta)\frac{c_1R'}{s(c_1-\delta)}.\end{aligned} \tag{202}\]
Here \(c_1-c_1'>0\), and as noted above, \(\frac{\delta U(\delta)}{F(\delta)}\) tends to zero along with \(\delta\). Hence the expression on the right of the sign \(\geqq\) in \Go{en-eq-1871-202}{(202)} is certainly \(>0\) once \(\delta\) falls below a certain positive quantity, and so under our present assumption we have
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K})>V(\mathfrak{K},\mathfrak{K},\mathfrak{K}'). \tag{203}\]

Thus if \(\mathfrak{K}'\) is contained in \(\mathfrak{K}\), a necessary condition for the values \(V(\mathfrak{K},\mathfrak{K},\mathfrak{K})\) and \(V(\mathfrak{K},\mathfrak{K},\mathfrak{K}')\) to be equal is certainly that every tangent plane to \(\mathfrak{K}\) also be a supporting plane to \(\mathfrak{K}'\).

Suppose now, on the other hand, that this condition is satisfied, so that \(\mathfrak{K}\) is a tangential body of \(\mathfrak{K}'\). If, to begin with, \(\mathfrak{K}\) is a polyhedron, then for the directions \((\alpha,\beta,\gamma)\) that are outward normals to the faces of \(\mathfrak{K}\) we always have \(H(\alpha,\penalty300 \beta,\penalty300 \gamma)=H'(\alpha,\penalty300 \beta,\penalty300 \gamma)\), so by \Go{en-eq-1773-135}{(135)} we do indeed find \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})=V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K}')\). But if \(\mathfrak{K}\) is an arbitrary convex body and \(\mathfrak{o}\) is an interior point of \(\mathfrak{K}\), as we have assumed, then by the theorem proved at the end of \Go{en-20-s13}{§ 13} we can always construct, for any given quantity \(\varepsilon\), a polyhedron \(\mathfrak{P}\) whose face planes are all tangent planes to \(\mathfrak{K}\) and which lies entirely in \((1+\varepsilon)\mathfrak{K}\). Since \(\mathfrak{P}\) is then also a tangential body of \(\mathfrak{K}'\), by what we have just \NFolio{MK25}{227}seen we must have \(V(\mathfrak{P},\penalty300 \mathfrak{P},\penalty300 \mathfrak{P})=V(\mathfrak{P},\penalty300 \mathfrak{P},\penalty300 \mathfrak{K}')\). Now the differences \(V(\mathfrak{P},\penalty300 \mathfrak{P},\penalty300 \mathfrak{P})-V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})\) and \(V(\mathfrak{P},\penalty300 \mathfrak{P},\penalty300 \mathfrak{K}')-V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K}')\), which are in any case \(\geqq 0\), fall below any positive quantity as \(\varepsilon\) decreases to zero. So we find that \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})-V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K}')\) too is arbitrarily small, that is, equal to zero.~---

We call a convex body \(\mathfrak{K}\) a \emph{cap body} of a convex body \(\mathfrak{K}'\) if, apart from the vertex supporting planes to \(\mathfrak{K}\), all the other supporting planes to \(\mathfrak{K}\) are also supporting planes to \(\mathfrak{K}'\) (see \Go{en-20-s16}{§ 16}). In that case \(\mathfrak{K}\) is certainly also a tangential body of \(\mathfrak{K}'\) and contains \(\mathfrak{K}'\) entirely. We will now prove the further theorem:

\emph{If \(\mathfrak{K}'\) is contained in \(\mathfrak{K}\), then the equation}
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K})=V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}') \tag{204}\]
\emph{holds if and only if \(\mathfrak{K}\) is a cap body of \(\mathfrak{K}'\).}

Indeed, suppose that \(\mathfrak{K}'\) is not identical to \(\mathfrak{K}\), and let us consider any two supporting planes to \(\mathfrak{K}\) and \(\mathfrak{K}'\) with the same outward normal that do not coincide. For simplicity, we put \(\mathfrak{o}\) in the interior of \(\mathfrak{K}'\) and take the positive \(z\)-axis to point in the direction of that normal. For \(\mathfrak{K}\), \(\mathfrak{K}'\), and this direction we will use the symbols \(c_0'\), \(c_1'\), \(c_0\), \(c_1\), \(\delta\), \(\mathfrak{K}_0\), \(\mathfrak{K}_1\), \(\mathfrak{F}(\delta)\), \(F(\delta)\) just as before. If we choose the positive quantity so that \(\delta<c_1-c_1'\), then \(\mathfrak{K}'\) will be contained entirely in \(\mathfrak{K}_0\), so we certainly have
\[\EqKey{en-eq-1876-205}V(\mathfrak{K},\mathfrak{K},\mathfrak{K})\geqq V(\mathfrak{K},\mathfrak{K}_0,\mathfrak{K}_0)\geqq V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}'). \tag{205}\]
Furthermore, by \Go{en-eq-1866-197}{(197)} we have the equation
\[\EqKey{en-eq-1876-206}V(\mathfrak{K},\mathfrak{K}_0,\mathfrak{K}_0)+V(\mathfrak{K},\mathfrak{K}_1,\mathfrak{K}_1)=V(\mathfrak{K},\mathfrak{K},\mathfrak{K})+\frac{1}{3}(c_1-c_0)F(\delta). \tag{206}\]

Take \(\mathfrak{K}\), and thus also \(\mathfrak{K}_1\), first to be a polyhedron. For every direction \((\alpha,\beta,\gamma)\) that is an (outward) normal to a face of \(\mathfrak{K}_1\), except for the normal \((0,0,-1)\) to \(\mathfrak{F}(\delta)\), the supporting plane function of \(\mathfrak{K}_1\) agrees exactly with the value \(H(\alpha,\beta,\gamma)\) for \(\mathfrak{K}\), whereas in the one direction \((0,0,-1)\) the former function has the value \(=-(c_1-\delta)\), while \(H(0,0,-1)=-c_0\). If we now form \(V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K})\) and \(V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_1)\) by formula \Go{en-eq-1773-135}{(135)}, we get the relation
\[\EqKey{en-eq-1877-207}\frac{1}{3}(c_1-\delta-c_0)F(\delta)=V(\mathfrak{K},\mathfrak{K}_1,\mathfrak{K}_1)-V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_1). \tag{207}\]
Just like \Go{en-eq-1776-137}{(137)}, this equation extends to the case of an arbitrary convex body \(\mathfrak{K}\).

If now we are to have \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})=V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K}')\), and hence by \Go{en-eq-1876-205}{(205)} also \(=V(\mathfrak{K},\mathfrak{K}_0,\mathfrak{K}_0)\), then \Go{en-eq-1876-206}{(206)} and \Go{en-eq-1877-207}{(207)} imply that \NFolio{MK25}{228}\[\EqKey{en-eq-1878-208}V(\mathfrak{K}_1,\mathfrak{K}_1,\mathfrak{K}_1)=\frac{1}{3}\delta F(\delta) \tag{208}\]
must hold. Now if \(\mathfrak{p}\) is any point of \(\mathfrak{K}\) in its supporting plane \(z=c_1\), then \(\frac{1}{3}\delta F(\delta)\) is the volume of the cone with base \(\mathfrak{F}(\delta)\) and apex \(\mathfrak{p}\). This cone is certainly contained entirely in \(\mathfrak{K}_1\). Relation \Go{en-eq-1878-208}{(208)} can therefore hold only if \(\mathfrak{K}_1\) is identical to this cone; in that case \(\mathfrak{p}\) is a vertex of \(\mathfrak{K}\) and \(z=c_1\) is a vertex supporting plane to \(\mathfrak{K}\) through \(\mathfrak{p}\).

We thus see that, for the equation \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})=V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K}')\) to hold when \(\mathfrak{K}'\) is contained in \(\mathfrak{K}\), it is indeed necessary that every supporting plane to \(\mathfrak{K}\) that is not a vertex supporting plane to \(\mathfrak{K}\) also be a supporting plane to \(\mathfrak{K}'\); that is, \(\mathfrak{K}\) must be a cap body of \(\mathfrak{K}'\).

Suppose now, on the other hand, that \(\mathfrak{K}\) is a cap body of \(\mathfrak{K}'\). If \(\mathfrak{K}'\) is a polyhedron, then, as was shown in \Go{en-20-s16}{§ 16}, \(\mathfrak{K}\) is necessarily a polyhedron as well, and our assumption about \(\mathfrak{K}\) comes down to this: not only every face of \(\mathfrak{K}\) but even every edge of \(\mathfrak{K}\) contains at least one point of \(\mathfrak{K}'\). If we now calculate \(V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}')\) by \Go{en-eq-1749-124}{(124)}, putting \(\mathfrak{K}\), \(\mathfrak{K}'\), \(\mathfrak{K}'\) in place of the polyhedra \(\mathfrak{K}_1\), \(\mathfrak{K}_2\), \(\mathfrak{K}_3\) there, then a nonzero factor \(F_{12}^{(\tau)}\) can certainly correspond only to a direction \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\) for which the supporting plane to \(\mathfrak{K}\) with that normal contains either a face or an edge of \(\mathfrak{K}\). For these directions the functions \(H\) of \(\mathfrak{K}\) and \(H'\) of \(\mathfrak{K}'\) certainly always agree, so it follows that \(V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K}')=V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K})\) and, since \(\mathfrak{K}\) is also a tangential body of \(\mathfrak{K}'\), \Go{en-eq-1864-196}{(196)} further gives \(=V(\mathfrak{K},\mathfrak{K},\mathfrak{K})\). If \(\mathfrak{K}'\) is an arbitrary convex body and we take \(\mathfrak{o}\) to lie in its interior, then for every positive quantity \(\varepsilon\) we can always construct a polyhedron \(\mathfrak{P}'\) for \(\mathfrak{K}'\) that contains \(\mathfrak{K}'\) and is itself contained in \((1+\varepsilon)\mathfrak{K}'\). Suppose \(\mathfrak{K}\) is not identical to \(\mathfrak{K}'\). Then for sufficiently small \(\varepsilon\) there is certainly a vertex of \(\mathfrak{K}\) outside \(\mathfrak{P}'\). If \(\mathfrak{p}\) denotes a vertex of \(\mathfrak{K}\) outside \(\mathfrak{P}'\), then the normal sector of the vertex \(\mathfrak{p}\) of \((\mathfrak{p},\mathfrak{P}')\) is contained entirely in the normal sector of the vertex \(\mathfrak{p}\) of \((\mathfrak{p},\mathfrak{K}')\). Now let \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) be all the vertices of \(\mathfrak{K}\) outside \(\mathfrak{P}'\). Since \(\mathfrak{K}\) is a cap body of \(\mathfrak{K}'\), it follows that the normal sectors of these points with respect to \(\mathfrak{P}'\) likewise have no interior points in common with one another, so the convex body \(\mathfrak{P}=(\mathfrak{p}_1,\penalty300 \mathfrak{p}_2,\penalty300 \ldots,\penalty300 \mathfrak{P}')\) formed as in \Go{en-20-s16}{§ 16} is a cap body of \(\mathfrak{P}'\). Here the number of vertices \(\mathfrak{p}_1\), \(\mathfrak{p}_2\), \(\ldots\) is in any case finite, and \NFolio{MK25}{229}\(\mathfrak{P}\) is again a polyhedron. This polyhedron \(\mathfrak{P}\) contains the body \(\mathfrak{K}\) and is in turn contained entirely in \((1+\varepsilon)\mathfrak{K}\). By what we proved above we already have
\[V(\mathfrak{P},\mathfrak{P},\mathfrak{P})-V(\mathfrak{P},\mathfrak{P}',\mathfrak{P}')=0,\]
and \(V(\mathfrak{K},\penalty300 \mathfrak{K},\penalty300 \mathfrak{K})-V(\mathfrak{K},\penalty300 \mathfrak{K}',\penalty300 \mathfrak{K}')\) differs from the difference on the left by a quantity for which there is an upper bound that tends to zero along with \(\varepsilon\). Thus in every case we must have
\[V(\mathfrak{K},\mathfrak{K},\mathfrak{K})=V(\mathfrak{K},\mathfrak{K}',\mathfrak{K}')\]
if \(\mathfrak{K}\) is a cap body of \(\mathfrak{K}'\).

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Minkowski wrote sixteen of these papers in German and four in French. An entry gives the word of the original and beside it the English of the translation. It leads to a page of the print on which the word stands, in both texts; the two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term. Where that work has another word, it stands in parentheses, and where no work is named, the word is ordinary mathematical English or our own rendering. The glossaries of this series of editions agree with each other: the same word in the same meaning has the same English. Where a word of the time means something else today, the remark says so.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Numbers and divisibility}
\TermRow{1}{ganze Zahl}{integer}{MK08-278}{1, p.~278. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{2}{ganze rationale Zahl; rationale ganze Zahl}{rational integer}{MK22-217}{7, p.~217. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~220}
\TermRow{3}{Primzahl}{prime number, prime}{MK08-295}{1, p.~295. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~18}
\TermRow{4}{zusammengesetzt}{composite}{MK22-216}{7, p.~216. \Go{ref-11}{[11] Reid}, p.~20 (\emph{composite number}); \Go{ref-9}{[9] Mathews}, p.~198 (\emph{composite number})}
\TermRow{5}{teilbar; theilbar}{divisible}{MK21-260}{18, p.~260. \Go{ref-11}{[11] Reid}, p.~20; \Go{ref-9}{[9] Mathews}, p.~15}
\TermRow{6}{Teiler; Theiler}{divisor}{MK18-280}{6, p.~280. \Go{ref-11}{[11] Reid}, p.~20; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{7}{aufgehen}{divide, be contained in}{MK08-288}{1, p.~288}
\TermRow{8}{Vielfaches; Multiplum}{multiple}{MK21-239}{18, p.~239. \Go{ref-11}{[11] Reid}, p.~37; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{9}{größter gemeinsamer Teiler}{greatest common divisor}{MK21-225}{18, p.~225. \Go{ref-11}{[11] Reid}, p.~36; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{10}{teilerfremd}{coprime}{MK20-165}{17, p.~165}
\TermRow{11}{relativ prim}{relatively prime}{MK18-279}{6, p.~279. \Go{ref-9}{[9] Mathews}, p.~59; \Go{ref-14}{[14] Smith}, p.~242. The same as \emph{teilerfremd}, coprime; the two words are kept apart.}
\TermRow{12}{Zerlegung; Zerfällung}{decomposition}{MK08-296}{1, p.~296. \Go{ref-14}{[14] Smith}, p.~223; \Go{ref-9}{[9] Mathews}, p.~71}
\TermRow{13}{irreductibel; irreductiblen}{irreducible}{MK08-293}{1, p.~293. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~46; \Go{ref-10}{[10] Netto, tr. Cole}, p.~174}
\TermRow{14}{kongruent; incongruent}{congruent, incongruent}{MK19-311}{16, p.~311. \Go{ref-11}{[11] Reid}, p.~30; \Go{ref-9}{[9] Mathews}, p.~15}
\TermRow{15}{modulo}{modulo}{MK08-296}{1, p.~296. \Go{ref-11}{[11] Reid}, p.~30 (\emph{modulus}); \Go{ref-9}{[9] Mathews}, p.~13 (\emph{modulus}). A modulus of a congruence. A system of numbers that is closed under addition and subtraction is a module.}
\TermRow{16}{Rest}{remainder; residue}{MK12-205}{5, p.~205. \Go{ref-11}{[11] Reid}, p.~33; \Go{ref-9}{[9] Mathews}, p.~274. Remainder of a division, residue for a modulus.}
\TermRow{17}{gehört zum Exponenten; zum Exponenten}{belong to the exponent}{MK08-296}{1, p.~296. \Go{ref-9}{[9] Mathews}, p.~19 (\emph{appertains to}); \Go{ref-4}{[4] Dickson~I}, p.~18 (\emph{belongs to})}
\TermRow{18}{Einheitswurzel; Wurzel der Einheit}{root of unity}{MK08-296}{1, p.~296. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~20; \Go{ref-10}{[10] Netto, tr. Cole}, p.~64}
\TermRow{19}{Kettenbruch; Kettenbrüche}{continued fraction}{MK08-280}{1, p.~280. \Go{ref-11}{[11] Reid}, p.~424; \Go{ref-9}{[9] Mathews}, p.~30}
\TermRow{20}{Näherungsbruch; Näherungsbrüche}{convergent}{MK18-279}{6, p.~279. \Go{ref-9}{[9] Mathews}, p.~84; \Go{ref-2}{[2] Chrystal}, p.~133}
\TermRow{21}{Theilnenner}{partial denominator}{MK15-91}{10, p.~91}
\TermRow{22}{absoluter Betrag; absoluter Wert; absoluter Werth}{absolute value}{MK08-293}{1, p.~293. \Go{ref-8}{[8] Harkness and Morley}, p.~13}
\TermRow{23}{Zahlentheorie; zahlentheoretisch}{theory of numbers, number-theoretical}{MK08-281}{1, p.~281. \Go{ref-11}{[11] Reid}, p.~69; \Go{ref-9}{[9] Mathews}, p.~30}
\TermRow{24}{unendlich viele}{infinitely many}{MK08-279}{1, p.~279}
\TermRow{25}{Charakter; Charaktere}{character}{MK08-281}{1, p.~281. \Go{ref-9}{[9] Mathews}, p.~14; \Go{ref-4}{[4] Dickson~I}, p.~32}
\TermRow{26}{größte Ganze; grösste Ganze}{greatest integer}{MK18-284}{6, p.~284}
\Subhead{Algebraic numbers and their fields}
\TermRow{27}{algebraische Zahl}{algebraic number}{MK08-292}{1, p.~292. \Go{ref-11}{[11] Reid}, p.~42; \Go{ref-4}{[4] Dickson~I}, p.~86}
\TermRow{28}{ganze algebraische Zahl}{algebraic integer}{MK08-293}{1, p.~293. \Go{ref-11}{[11] Reid}, p.~157}
\TermRow{29}{Zahlkörper; Körper}{number field, field}{MK12-206}{5, p.~206. Dedekind's word; Reid (1910) wrote \emph{realm}.}
\TermRow{30}{konvexer Körper; convexer Körper}{convex body}{MK18-280}{6, p.~280}
\TermRow{31}{Grundkörper}{basic body}{MK26-456}{15, p.~456. The bodies from which a family is formed.}
\TermRow{32}{Unterkörper}{subfield}{MK14-93}{9, p.~93}
\TermRow{33}{konjugiert; conjugirt}{conjugate}{MK18-287}{6, p.~287. \Go{ref-11}{[11] Reid}, p.~154; \Go{ref-9}{[9] Mathews}, p.~70}
\TermRow{34}{conjugirt imaginär; konjugiert komplex; conjugirt complex}{complex conjugate}{MK12-205}{5, p.~205}
\TermRow{35}{Norm}{norm}{MK08-293}{1, p.~293. \Go{ref-11}{[11] Reid}, p.~154; \Go{ref-9}{[9] Mathews}, p.~105}
\TermRow{36}{Diskriminante; Discriminante}{discriminant}{MK18-287}{6, p.~287. \Go{ref-11}{[11] Reid}, p.~221; \Go{ref-9}{[9] Mathews}, p.~59}
\TermRow{37}{Basis}{basis}{MK22-200}{7, p.~200. \Go{ref-11}{[11] Reid}, p.~83}
\TermRow{38}{Einheit}{unit}{MK08-280}{1, p.~280. \Go{ref-11}{[11] Reid}, p.~13}
\TermRow{39}{Fundamentaleinheiten}{fundamental unit}{MK19-311}{16, p.~311}
\TermRow{40}{Ideal}{ideal}{MK08-293}{1, p.~293. \Go{ref-11}{[11] Reid}, p.~247}
\TermRow{41}{Hauptideal}{principal ideal}{MK08-293}{1, p.~293. \Go{ref-11}{[11] Reid}, p.~292}
\TermRow{42}{Idealclasse}{ideal class}{MK12-206}{5, p.~206. \Go{ref-11}{[11] Reid}, p.~426}
\TermRow{43}{Klassenanzahl}{class number}{MK08-280}{1, p.~280. \Go{ref-11}{[11] Reid}, p.~434}
\TermRow{44}{Strahl}{ray}{MK12-202}{5, p.~202}
\TermRow{45}{ideale Zahl}{ideal number}{MK08-295}{1, p.~295. \Go{ref-11}{[11] Reid}, p.~253. Kummer's word.}
\TermRow{46}{Rationalitätsbereich}{domain of rationality}{MK20-170}{17, p.~170. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~43}
\Subhead{Forms and the geometry of numbers}
\TermRow{47}{Bereich}{domain; region}{MK08-283}{1, p.~283}
\TermRow{48}{Stelle}{place}{MK08-285}{1, p.~285. The place of a prime number corresponds to the point of a Riemann surface.}
\TermRow{49}{reduziert; reducirt}{reduced}{MK18-289}{6, p.~289. \Go{ref-9}{[9] Mathews}, p.~66 (\emph{reduced form})}
\TermRow{50}{Maasszahl}{measure}{MK08-284}{1, p.~284. The number that tells how large something is when a unit is given.}
\TermRow{51}{System}{system}{MK08-279}{1, p.~279}
\TermRow{52}{komplementäre}{complementary}{MK25-172}{20, p.~172}
\TermRow{53}{quadratische Form}{quadratic form}{MK08-278}{1, p.~278. \Go{ref-9}{[9] Mathews}, p.~58; \Go{ref-14}{[14] Smith}, p.~212}
\TermRow{54}{positive quadratische}{positive quadratic form, positive definite}{MK08-278}{1, p.~278}
\TermRow{55}{indefinite}{indefinite}{MK18-289}{6, p.~289}
\TermRow{56}{binäre; ternäre}{binary, ternary}{MK08-278}{1, p.~278. \Go{ref-9}{[9] Mathews}, p.~58; \Go{ref-14}{[14] Smith}, p.~254}
\TermRow{57}{lineare Form; Linearform}{linear form}{MK08-285}{1, p.~285. \Go{ref-9}{[9] Mathews}, p.~60}
\TermRow{58}{Determinante}{determinant}{MK08-278}{1, p.~278. \Go{ref-10}{[10] Netto, tr. Cole}, p.~153; \Go{ref-2}{[2] Chrystal}, p.~489}
\TermRow{59}{äquivalent; aequivalent; Äquivalenz}{equivalent, equivalence}{MK08-278}{1, p.~278. \Go{ref-9}{[9] Mathews}, p.~13; \Go{ref-14}{[14] Smith}, p.~217}
\TermRow{60}{arithmetisch äquivalent; arithmetische Äquivalenz}{arithmetically equivalent, arithmetical equivalence}{MK19-333}{16, p.~333}
\TermRow{61}{ganzzahlige Substitution; ganzzahlige Substitutionen}{integral substitution}{MK18-282}{6, p.~282}
\TermRow{62}{ganzzahlig}{integral, with integers}{MK08-278}{1, p.~278}
\TermRow{63}{unimodular}{unimodular}{MK21-225}{18, p.~225}
\TermRow{64}{reduzierte Form; reducirte Form}{reduced form}{MK21-227}{18, p.~227. \Go{ref-9}{[9] Mathews}, p.~66}
\TermRow{65}{Diskontinuitätsbereich}{domain of discontinuity}{MK21-220}{18, p.~220. A fundamental domain. Each class has a representative. If the representative lies in the interior, it is unique. See C.~L.~Siegel (\emph{Trans.\ Amer.\ Math.\ Soc.}~39, p.~209).}
\TermRow{66}{Fundamentalbereich}{fundamental domain}{MK21-222}{18, p.~222}
\TermRow{67}{Kammer}{chamber}{MK19-335}{16, p.~335. One of the regions into which the space of the positive forms is divided; the substitutions carry them into each other.}
\TermRow{68}{Kantenform}{edge form}{MK21-239}{18, p.~239. A reduced form that is not the sum of two essentially different reduced forms; it lies on an edge of the reduced space.}
\TermRow{69}{Zahlengitter}{number lattice}{MK10-64}{3, p.~64. All points whose coordinates are integers.}
\TermRow{70}{Gitterpunkt}{lattice point}{MK12-203}{5, p.~203}
\TermRow{71}{Gitter; Punktgitter}{lattice, point lattice}{MK12-201}{5, p.~201}
\TermRow{72}{Strahldistanz}{radial distance}{MK12-202}{5, p.~202. Minkowski's word; today a gauge function, and a norm when it is both concordant and reversible.}
\TermRow{73}{einhellig}{concordant}{MK12-203}{5, p.~203. Minkowski's word for a distance with \(S(ac)\leqq S(ab)+S(bc)\).}
\TermRow{74}{wechselseitig}{reversible}{MK12-203}{5, p.~203. Minkowski's word for a distance with \(S(ab)=S(ba)\). Laugel (1896) has réversible, Hancock (1939) symmetric, which is the usual word today.}
\TermRow{75}{Aichkörper; Eichkörper}{gauge body}{MK12-203}{5, p.~203. The points with \(S(ou)\leqq 1\). H.~Weyl (\emph{Trans.\ Amer.\ Math.\ Soc.}~48, p.~131) uses \emph{gauge body} for the open set defined by a strict inequality.}
\TermRow{76}{Nullpunkt; Nullpunct}{origin}{MK08-281}{1, p.~281. \Go{ref-13}{[13] Salmon, space}, p.~14; \Go{ref-16}{[16] Veblen and Young}, p.~13}
\TermRow{77}{Gegenpunkt}{opposite point}{MK19-312}{16, p.~312}
\TermRow{78}{Lagerung; dichteste Lagerung; gitterförmige Lagerung}{packing, densest packing, lattice packing}{MK19-311}{16, p.~311. \emph{Lagerung} is the way in which bodies lie beside each other.}
\TermRow{79}{Dichte; Dichtigkeit}{density}{MK08-284}{1, p.~284}
\TermRow{80}{lückenlos}{without gaps}{MK08-281}{1, p.~281}
\TermRow{81}{Berührung}{contact}{MK22-214}{7, p.~214. \Go{ref-13}{[13] Salmon, space}, p.~48; \Go{ref-16}{[16] Veblen and Young}, p.~112}
\TermRow{82}{Nachbar}{neighbor}{MK18-282}{6, p.~282}
\TermRow{83}{äußerste; äusserste}{extreme}{MK18-281}{6, p.~281. Minkowski's word for a parallelogram or parallelepiped that has no lattice point but the origin inside and cannot be enlarged without taking one in.}
\TermRow{84}{Kette}{chain}{MK08-280}{1, p.~280}
\TermRow{85}{Annäherung}{approximation}{MK18-278}{6, p.~278}
\TermRow{86}{periodisch}{periodic}{MK18-291}{6, p.~291}
\TermRow{87}{Kriterium}{criterion}{MK13-64}{8, p.~64}
\TermRow{88}{Tetraeder; Oktaeder; Parallelepipedum; Parallelepipeda}{tetrahedron, octahedron, parallelepiped}{MK23-117}{12, p.~117}
\TermRow{89}{Inhalt; Flächeninhalt}{area; volume}{MK08-281}{1, p.~281. \Go{ref-13}{[13] Salmon, space}, p.~19; \Go{ref-12}{[12] Salmon, curves}, p.~246}
\TermRow{90}{Schwerpunkt; Schwerpunct}{center of gravity}{MK22-200}{7, p.~200}
\TermRow{91}{Substitution; Substitutionen}{substitution}{MK08-278}{1, p.~278. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~19; \Go{ref-10}{[10] Netto, tr. Cole}, p.~14}
\TermRow{92}{lineare Transformation; lineare Transformationen; lineare Substitution; linearen Substitutionen}{linear transformation, linear substitution}{MK12-207}{5, p.~207. \Go{ref-5}{[5] Forsyth}, p.~595; \Go{ref-10}{[10] Netto, tr. Cole}, p.~27}
\TermRow{93}{Index; Indices; Indizes}{index, indices}{MK08-279}{1, p.~279}
\Subhead{Convex bodies}
\TermRow{94}{Stützebene}{supporting plane}{MK22-201}{7, p.~201. A plane that meets a body without cutting through it.}
\TermRow{95}{Stützgerade}{supporting line}{MK26-459}{15, p.~459}
\TermRow{96}{Stützebenenfunktion}{supporting plane function}{MK26-447}{15, p.~447. Today the support function.}
\TermRow{97}{Eckstützebene}{vertex supporting plane}{MK26-476}{15, p.~476. A supporting plane that is put together from three others with only one point in common.}
\TermRow{98}{extreme Stützebene; extremen Punkte}{extreme supporting plane, extreme point}{MK26-450}{15, p.~450}
\TermRow{99}{gemischtes Volumen; gemischten Volumens; gemischten Volumina; gemischter Flächeninhalt}{mixed volume, mixed area}{MK26-447}{15, p.~447. Minkowski's words.}
\TermRow{100}{Oberfläche}{surface area; surface}{MK10-64}{3, p.~64}
\TermRow{101}{Außenoberfläche; Innenoberfläche}{outer surface area, inner surface area}{MK23-116}{12, p.~116}
\TermRow{102}{Schar; Schaar}{family}{MK08-284}{1, p.~284}
\TermRow{103}{Grundbezirk; Bezirk}{basic domain, domain}{MK25-179}{20, p.~179. A convex region of the plane; in space Minkowski says \emph{Körper}.}
\TermRow{104}{Kappenkörper; Kappe}{cap body, cap}{MK26-476}{15, p.~476. Minkowski's words.}
\TermRow{105}{Kalotte}{spherical cap}{MK26-476}{15, p.~476}
\TermRow{106}{Projektionsraum; Projektionssektor}{projection space, projection sector}{MK25-161}{20, p.~161}
\TermRow{107}{Winkeldistanz}{angular distance}{MK26-489}{15, p.~489}
\TermRow{108}{Winkelraum}{angular region}{MK25-220}{20, p.~220}
\TermRow{109}{Dilatation}{dilatation}{MK22-199}{7, p.~199}
\TermRow{110}{Translation}{translation}{MK22-203}{7, p.~203}
\TermRow{111}{Oval; Ovaloid}{oval, ovaloid}{MK22-204}{7, p.~204}
\TermRow{112}{nirgends concav}{nowhere concave}{MK10-64}{3, p.~64. Minkowski's earlier word for convex.}
\TermRow{113}{konvex; convex; concav}{convex, concave}{MK18-279}{6, p.~279}
\TermRow{114}{Begrenzung; Berandung; Rand}{boundary}{MK08-283}{1, p.~283}
\TermRow{115}{innerer Punkt}{interior point}{MK12-201}{5, p.~201}
\TermRow{116}{inwendiger Punkt}{internal point}{MK25-136}{20, p.~136. A point inside a polygon or a segment, taken in its plane or line; in space it is no interior point (\emph{innerer Punkt}).}
\TermRow{117}{Ecke; Eckpunkt; Kante; Seitenfläche}{vertex, edge, face}{MK08-283}{1, p.~283. \Go{ref-13}{[13] Salmon, space}, p.~19; \Go{ref-16}{[16] Veblen and Young}, p.~37}
\TermRow{118}{Flächenpunkt; Kantenpunkt}{face point, edge point}{MK25-163}{20, p.~163. Boundary points through which only one supporting plane goes, or only those of one pencil.}
\TermRow{119}{Polyeder}{polyhedron}{MK22-198}{7, p.~198}
\TermRow{120}{tangentiale Parameter}{tangential parameter}{MK22-203}{7, p.~203}
\TermRow{121}{abgeschlossen; abgeschlossene}{closed}{MK22-198}{7, p.~198}
\TermRow{122}{Häufungsstelle}{point of accumulation}{MK19-326}{16, p.~326}
\TermRow{123}{mittlere Krümmung; Krümmung}{mean curvature, curvature}{MK23-118}{12, p.~118}
\TermRow{124}{konstanter Breite; Breite; konstanten Umfanges; Umfang}{constant width, width, constant girth, girth, perimeter}{MK27-278}{19, p.~278. The girth of a body in a direction is the perimeter of its orthogonal projection onto a plane normal to that direction.}
\TermRow{125}{obere Grenze; untere Grenze}{least upper bound, greatest lower bound; bound}{MK12-207}{5, p.~207}
\TermRow{126}{nichteuklidisch}{non-Euclidean}{MK21-222}{18, p.~222}
\TermRow{127}{zusammenhängend}{connected}{MK08-281}{1, p.~281. \Go{ref-5}{[5] Forsyth}, p.~329 (\emph{simply connected}); \Go{ref-8}{[8] Harkness and Morley}, p.~227 (\emph{simply connected})}
\TermRow{128}{Gebiet}{domain}{MK08-281}{1, p.~281}
\TermRow{129}{Schnitt; Querschnitt}{cut, cross-cut}{MK22-204}{7, p.~204. \Go{ref-5}{[5] Forsyth}, p.~329}
\TermRow{130}{symmetrisch; Symmetrie}{symmetric, symmetry}{MK08-285}{1, p.~285}
\TermRow{131}{Curve; Kurve}{curve}{MK22-204}{7, p.~204}
\Subhead{Functions and analysis}
\TermRow{132}{Entwicklung}{expansion}{MK18-279}{6, p.~279}
\TermRow{133}{Dirichletsche Reihe}{Dirichlet series}{MK21-254}{18, p.~254. \Go{ref-7}{[7] Hardy and Riesz}, p.~15 (\emph{Dirichlet's series})}
\TermRow{134}{Funktionalgleichung}{functional equation}{MK19-314}{16, p.~314. \Go{ref-15}{[15] Titchmarsh}, p.~19}
\TermRow{135}{Pol}{pole}{MK08-280}{1, p.~280. \Go{ref-17}{[17] Whittaker and Watson}, p.~138; \Go{ref-8}{[8] Harkness and Morley}, p.~23}
\TermRow{136}{Halbebene}{half-plane}{MK25-164}{20, p.~164. \Go{ref-7}{[7] Hardy and Riesz}, p.~19}
\TermRow{137}{Streifen}{strip}{MK15-94}{10, p.~94. \Go{ref-15}{[15] Titchmarsh}, p.~19 (\emph{critical strip})}
\TermRow{138}{asymptotisch}{asymptotic}{MK08-291}{1, p.~291. \Go{ref-17}{[17] Whittaker and Watson}, p.~154 (\emph{asymptotically})}
\TermRow{139}{Abschätzung; abschätzen}{estimate, to estimate}{MK13-81}{8, p.~81}
\TermRow{140}{Gammafunktion}{gamma function}{MK21-267}{18, p.~267. \Go{ref-17}{[17] Whittaker and Watson}, p.~154; \Go{ref-6}{[6] Goursat~II}, p.~255}
\TermRow{141}{partielle Integration}{integration by parts}{MK26-461}{15, p.~461}
\TermRow{142}{Modulfunktion; Modulfunktionen; elliptische Modulfunktionen}{modular function}{MK21-222}{18, p.~222}
\TermRow{143}{Entwicklungskoeffizient}{coefficient of the expansion}{MK25-202}{20, p.~202}
\TermRow{144}{Periode}{period}{MK08-296}{1, p.~296. \Go{ref-1}{[1] Baker}, p.~297 (\emph{half-period}); \Go{ref-5}{[5] Forsyth}, p.~85}
\TermRow{145}{Funktion; Function; Funktionen; Functionen}{function}{MK23-117}{12, p.~117}
\TermRow{146}{ganze Funktion; ganze Function; ganze Funktionen}{polynomial}{MK23-117}{12, p.~117. \Go{ref-6}{[6] Goursat~II}, p.~21 (\emph{integral function}); \Go{ref-17}{[17] Whittaker and Watson}, p.~139 (\emph{integral function}). In this volume always a polynomial.}
\TermRow{147}{ganze rationale Funktion; ganze rationale Function}{polynomial}{MK20-165}{17, p.~165. \Go{ref-10}{[10] Netto, tr. Cole}, p.~14; \Go{ref-9}{[9] Mathews}, p.~25}
\TermRow{148}{rationale Funktion; rationale Function; rationaler Functionen}{rational function}{MK20-165}{17, p.~165. \Go{ref-17}{[17] Whittaker and Watson}, p.~238; \Go{ref-8}{[8] Harkness and Morley}, p.~119}
\TermRow{149}{eindeutig}{single-valued; uniquely, one to one}{MK08-284}{1, p.~284. \Go{ref-5}{[5] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-8}{[8] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{150}{singuläre Stelle}{singular point}{MK26-495}{15, p.~495. \Go{ref-17}{[17] Whittaker and Watson}, p.~83; \Go{ref-8}{[8] Harkness and Morley}, p.~106}
\TermRow{151}{convergent; konvergent}{convergent}{MK12-201}{5, p.~201. \Go{ref-17}{[17] Whittaker and Watson}, p.~13 (\emph{convergence}); \Go{ref-8}{[8] Harkness and Morley}, p.~62 (\emph{convergence})}
\TermRow{152}{Grenze; Grenzlinie}{boundary; limit; bound}{MK08-279}{1, p.~279}
\TermRow{153}{Logarithmus}{logarithm}{MK14-91}{9, p.~91}
\Subhead{Words of general use}
\TermRow{154}{Satz; Lehrsatz; Theorem}{theorem}{MK08-280}{1, p.~280}
\TermRow{155}{Hilfssatz; Hülfssatz; Hülfssätze}{lemma}{MK21-226}{18, p.~226}
\TermRow{156}{Zusatz}{corollary; addition}{MK08-283}{1, p.~283}
\TermRow{157}{Beweis}{proof}{MK08-279}{1, p.~279}
\TermRow{158}{Behauptung}{assertion}{MK08-291}{1, p.~291}
\TermRow{159}{Voraussetzung}{hypothesis; assumption}{MK13-81}{8, p.~81}
\TermRow{160}{Bedingung; notwendig und hinreichend}{condition, necessary and sufficient}{MK08-279}{1, p.~279}
\TermRow{161}{Größe; Grösse}{quantity; magnitude}{MK18-278}{6, p.~278. \Go{ref-8}{[8] Harkness and Morley}, p.~17; \Go{ref-6}{[6] Goursat~II}, p.~18}
\TermRow{162}{Veränderliche; Variable; Variabeln; Unbestimmte}{variable; indeterminate}{MK08-278}{1, p.~278. \Go{ref-17}{[17] Whittaker and Watson}, p.~42; \Go{ref-8}{[8] Harkness and Morley}, p.~13}
\TermRow{163}{Koeffizient; Coefficient}{coefficient}{MK18-280}{6, p.~280}
\TermRow{164}{Reihe}{series; row}{MK08-278}{1, p.~278}
\TermRow{165}{Horizontalreihe; Zeile; Vertikalreihe; Verticalreihe}{row, column}{MK18-281}{6, p.~281}
\TermRow{166}{Glied}{term, initial term}{MK18-284}{6, p.~284}
\TermRow{167}{Ableitung; Differentialquotient}{derivative}{MK13-64}{8, p.~64. \Go{ref-17}{[17] Whittaker and Watson}, p.~439; \Go{ref-8}{[8] Harkness and Morley}, p.~13}
\TermRow{168}{Grenzwert; Grenzwerth}{limit}{MK12-201}{5, p.~201. \Go{ref-17}{[17] Whittaker and Watson}, p.~13; \Go{ref-8}{[8] Harkness and Morley}, p.~42}
\TermRow{169}{Mannigfaltigkeit}{manifold}{MK08-281}{1, p.~281}
\TermRow{170}{Menge; Punktmenge}{set, point set}{MK12-201}{5, p.~201}
\TermRow{171}{Gesamtheit; Gesammtheit}{totality}{MK26-447}{15, p.~447}
\TermRow{172}{Gruppe}{group}{MK12-207}{5, p.~207. \Go{ref-3}{[3] Dickson, \emph{Equations}}, p.~19; \Go{ref-10}{[10] Netto, tr. Cole}, p.~21}
\TermRow{173}{Matrix}{matrix}{MK13-66}{8, p.~66}
\Subhead{The French papers}
\TermRow{174}{nombre entier; nombres entiers; entier; entiers}{integer}{MK11-266}{4, p.~266. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{175}{nombre premier; nombres premiers}{prime number, prime}{MK09-262}{2, p.~262. \Go{ref-11}{[11] Reid}, p.~13; \Go{ref-9}{[9] Mathews}, p.~18}
\TermRow{176}{diviseur commun}{greatest common divisor, common divisor}{MK11-267}{4, p.~267. \Go{ref-11}{[11] Reid}, p.~36; \Go{ref-9}{[9] Mathews}, p.~13}
\TermRow{177}{forme quadratique}{quadratic form}{MK09-262}{2, p.~262. \Go{ref-9}{[9] Mathews}, p.~58; \Go{ref-14}{[14] Smith}, p.~212}
\TermRow{178}{forme ternaire; ternaire; binaire}{ternary form, binary form}{MK09-263}{2, p.~263. \Go{ref-14}{[14] Smith}, p.~254}
\TermRow{179}{classe; ordre}{class, order}{MK11-269}{4, p.~269. \Go{ref-9}{[9] Mathews}, p.~135 (\emph{genus}); \Go{ref-14}{[14] Smith}, p.~218 (\emph{genus}). Of a curve or surface English said \emph{deficiency} at the time.}
\TermRow{180}{substitution linéaire}{linear substitution}{MK11-267}{4, p.~267. \Go{ref-5}{[5] Forsyth}, p.~512; \Go{ref-6}{[6] Goursat~II}, p.~59}
\TermRow{181}{indice}{index}{MK24-22}{13, p.~22. \Go{ref-10}{[10] Netto, tr. Cole}, p.~24}
\TermRow{182}{déterminant}{determinant, minor}{MK09-261}{2, p.~261. \Go{ref-10}{[10] Netto, tr. Cole}, p.~153; \Go{ref-2}{[2] Chrystal}, p.~489}
\TermRow{183}{corps algébrique; corps}{field; body}{MK09-262}{2, p.~262}
\TermRow{184}{quantité}{quantity}{MK09-261}{2, p.~261}
\TermRow{185}{sommet; côté}{vertex, side}{MK09-261}{2, p.~261}
\TermRow{186}{fonction uniforme; uniforme}{single-valued function, single-valued}{MK24-21}{13, p.~21. \Go{ref-5}{[5] Forsyth}, p.~22 (\emph{uniform}); \Go{ref-8}{[8] Harkness and Morley}, p.~14 (\emph{one-valued})}
\TermRow{187}{fonction algébrique}{algebraic function}{MK09-262}{2, p.~262. \Go{ref-5}{[5] Forsyth}, p.~168}
\TermRow{188}{imaginaire}{complex; imaginary}{MK09-261}{2, p.~261. \emph{Imaginaire} was said of every number that is not real.}
\TermRow{189}{développement; développer}{expansion, to expand}{MK11-269}{4, p.~269. \Go{ref-17}{[17] Whittaker and Watson}, p.~37; \Go{ref-8}{[8] Harkness and Morley}, p.~98}
\TermRow{190}{domaine}{domain}{MK11-266}{4, p.~266}
\TermRow{191}{aire}{region}{MK24-23}{13, p.~23}
\TermRow{192}{limite inférieure}{lower bound}{MK09-262}{2, p.~262}
\TermRow{193}{limite}{limit; bound}{MK09-262}{2, p.~262. \Go{ref-17}{[17] Whittaker and Watson}, p.~13; \Go{ref-8}{[8] Harkness and Morley}, p.~42}
\TermRow{194}{tangente}{tangent}{MK24-21}{13, p.~21}
\TermRow{195}{intégrale}{integral}{MK11-266}{4, p.~266. \Go{ref-5}{[5] Forsyth}, p.~25. Of a differential equation: a solution.}
\TermRow{196}{corps convexe; surface convexe; convexe}{convex body, convex surface}{MK24-21}{13, p.~21}
\TermRow{197}{surface convexe fermée}{closed convex surface}{MK24-21}{13, p.~21}
\TermRow{198}{plan tangent}{tangent plane}{MK24-21}{13, p.~21. \Go{ref-13}{[13] Salmon, space}, p.~47}
\TermRow{199}{approximation}{approximation}{MK16-72}{11, p.~72}
\TermRow{200}{théorème}{theorem, lemma}{MK09-261}{2, p.~261}
\TermRow{201}{démonstration; démontrer}{proof, to prove}{MK11-269}{4, p.~269}
\TermRow{202}{valeur}{value}{MK09-261}{2, p.~261}
\TermRow{203}{racine}{root}{MK11-266}{4, p.~266}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the letters and signs of the print. This page explains those that have a meaning of their own in these papers or have gone out of use. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right. The notes at the foot of the page are numbered through each paper; in the print they have stars or numbers that begin again on every page. Words and theorems that the print spaces out or sets in italics are in italics here. German letters are point sets, convex bodies above all; the same letter in italics is often a number that belongs to the set, such as its volume. A small circle in the original text marks a \Go{misprints}{misprint}.\par
\Subhead{Quadratic forms and lattices}
\KSym{MK08-291}{1, p.~291}{\(M(f),\quad D(f)\)}{The minimum of a positive quadratic form \(f\) for integers not all zero, and its determinant.}
\KSym{MK08-294}{1, p.~294}{\(\text{abs. }D,\quad\operatorname{Nm}(\mathfrak{a})\)}{The absolute value of \(D\), and the norm of an ideal.}
\KSym{MK12-203}{5, p.~203}{\(S(ab),\quad E(ab)\)}{The radial distance from \(a\) to \(b\), and the special case given by a cube with faces parallel to the coordinate planes. Here \(E(ab)\) is the largest absolute coordinate difference.}
\KSym{MK21-252}{18, p.~252}{\(B(D,\varepsilon)\)}{A part of the space of the reduced forms.}
\Subhead{Convex bodies}
\KSym{MK26-449}{15, p.~449}{\(\mathfrak{K},\quad H(u,v,w)\)}{A convex body and its supporting plane function (\emph{St\"utzebenenfunktion}); for a unit vector \((u,v,w)\) it is the maximum of \(ux+vy+wz\) on the body, the signed distance of the supporting plane from the origin.}
\KSym{MK26-450}{15, p.~450}{\(t\mathfrak{K},\quad\mathfrak{K}_1+\mathfrak{K}_2\)}{The body enlarged in the ratio \(t:1\), and the body of all sums of a point of the first and a point of the second. It is now called the Minkowski sum.}
\KSym{MK24-22}{13, p.~22}{\(V_{123},\quad V(\mathfrak{K}_1,\mathfrak{K}_2,\mathfrak{K}_3)\)}{The mixed volume of three bodies. If all three are the same, it is the volume.}
\KSym{MK24-22}{13, p.~22}{\(R,\ S,\ T\)}{The second derivatives of \(H\) on the sphere: \(RT-S^2\) is the product of the principal radii of curvature.}
\KSym{MK23-118}{12, p.~118}{\(C_0,\ C_1,\ C_2,\ C_3\)}{In the lecture, \(W(r)=C_0+3C_1r+3C_2r^2+C_3r^3\).}
\KSym{MK26-469}{15, p.~469}{\(V_0,\ V_1,\ V_2,\ V_3\)}{In No.~15, (60)--(61), the corresponding mixed volumes for \((1-t)\mathfrak{K}_1+t\mathfrak{K}_2\). The coefficients of the two middle terms are \(3V_1\) and \(3V_2\).}
\KSym{MK25-216}{20, p.~216}{\(\mathfrak{L}\)}{In the last work: the projection body of \(\mathfrak{K}\).}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. The spelling of the time is no misprint.\par
\noindent AI models found these places. The two that read the pages and the one that translated them noted what looked wrong to them, and another worked out every note at the page and in the calculation. Among the notes it received stood 19 that a program had invented; it rejected all of them. No mathematician has checked the list so far.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\Mis{1}{or-f-MK08-284}{1, p.~284}{der \Hl{Parallepipeda} zuzutheilen}{der \Hl{Parallelepipeda} zuzutheilen}{}
\Mis{2}{or-f-MK09-261}{2, p.~261}{d'imaginaires \Hl{conjugées} et les}{d'imaginaires \Hl{conjuguées} et les}{}
\Mis{3}{or-f-MK11-268}{4, p.~268}{\(\Hl{l_{1n}}\)}{\(\Hl{l_{n1}}\)}{first element of the last row}
\Mis{4}{or-f-MK12-204}{5, p.~204}{\(\displaystyle \Hl{S}(or)\leqq\frac{G}{g}\)}{\(\displaystyle \Hl{E}(or)\leqq\frac{G}{g}\)}{from \(gE(or)\leqq S(or)\leqq G\)}
\Mis{5}{or-f-MK12-205}{5, p.~205}{\(S(\Hl{a}u)\leqq M\)}{\(S(\Hl{o}u)\leqq M\)}{The body about \(o\) is meant: its walls are compared with respect to \(o\), and \(x,y,z\equiv 0,0,0\) is excluded.}
\Mis{6}{or-f-MK12-206}{5, p.~206}{\(\Hl{\eta^{2}+\zeta^{2}}\leqq 1\)}{\(\Hl{\eta\zeta}\leqq 1\)}{\(\eta\), \(\zeta\) are conjugate imaginary here, so \(|\eta|\leqq 1\), \(|\zeta|\leqq 1\) means \(\eta\zeta\leqq 1\). With \(\eta=u+iv\), \(\eta^{2}+\zeta^{2}\) would be \(2(u^{2}-v^{2})\).}
\Mis{7}{or-f-MK18-286}{6, p.~286}{\(\displaystyle \left[\frac{\pm K}{\Hl{L}}\right]=N\)}{\(\displaystyle \left[\frac{\pm K}{\Hl{J}}\right]=N\)}{Solving \(u=v=0\) gives the common denominator \(cg+bh=J\). Laugel, p.~53, also prints \(L\) for the second denominator.}
\Mis{8}{or-f-MK18-291}{6, p.~291}{\(y^{2}-2yz^{2}-2zx^{2}+\Hl{2}xyz\)}{\(y^{2}-2yz^{2}-2zx^{2}+\Hl{6}xyz\)}{At \((1,1,1)\) the rows of \(\Psi\) give zero. The other terms total \(-6\). Laugel, p.~58, also prints \(2xyz\).}
\Mis{9}{or-f-MK22-201}{7, p.~201}{den \Hl{Abstäuden} \(s_{\nu}\) vorkommende}{den \Hl{Abständen} \(s_{\nu}\) vorkommende}{a turned letter}
\Mis{10}{or-f-MK22-207}{7, p.~207}{wie in \Hl{der Zeile vorher} mit \(\frac{1}{\varrho^3}\)}{wie in \Hl{3.} mit \(\frac{1}{\varrho^3}\)}{\emph{Uncertain.} \(\frac{1}{\varrho^3}\) is introduced in 3. (p.~\Go{en-f-MK22-202}{202}), not in the line before; how the reference was meant to read is uncertain}
\MisW{11}{or-f-MK22-210}{7, p.~210}{Menge \(\mathfrak{V}\) \Hl{gegildet}. Nach der Natur}{Menge \(\mathfrak{V}\) \Hl{gebildet}. Nach der Natur}{}
\MisW{12}{or-f-MK22-211}{7, p.~211}{müßte \Hl{zunächt} \(\psi(p_{\nu})=\psi(q_{\nu})\) sein.}{müßte \Hl{zunächst} \(\psi(p_{\nu})=\psi(q_{\nu})\) sein.}{}
\Mis{13}{or-f-MK22-211}{7, p.~211}{\(\sqrt[3]{J(q_{\nu})}:\sqrt[3]{J(\Hl{r_{\nu}})}\)}{\(\sqrt[3]{J(q_{\nu})}:\sqrt[3]{J(\Hl{p_{\nu}})}\)}{The dilation takes the body with parameters \(p_\nu\) to that with parameters \(q_\nu\), up to translation. Raikov, p.~65, has \(p_\nu\) here.}
\Mis{14}{or-f-MK22-211}{7, p.~211}{\(\displaystyle r_{1}'+\cdots+F_{n}\Hl{r'}=(\sum F_{\nu})\varrho\)}{\(\displaystyle r_{1}'+\cdots+F_{n}\Hl{r_{n}'}=(\sum F_{\nu})\varrho\)}{the type is broken and the index \(n\) is lost}
\MisW{15}{or-f-MK22-218}{7, p.~218}{\(\mathfrak{L}_{a,b,c}\) jedes mal \Hl{symmetrich} zu \(\mathfrak{K}\) in}{\(\mathfrak{L}_{a,b,c}\) jedes mal \Hl{symmetrisch} zu \(\mathfrak{K}\) in}{}
\Mis{16}{or-f-MK13-65}{8, p.~65}{\(t)a_n+tb_n)\Hl{)}\leqq(1-t)f\)}{\(t)a_n+tb_n)\leqq(1-t)f\)}{one bracket too many}
\Mis{17}{or-f-MK13-72}{8, p.~72}{wenn \(\delta\) \Hl{den größten} Betrag unter}{wenn \(\delta\) \Hl{der größte} Betrag unter}{nominative with ``ist'', as a few lines later}
\Mis{18}{or-f-MK13-72}{8, p.~72}{wenn \(a\) \Hl{den größten} Betrag unter}{wenn \(a\) \Hl{der größte} Betrag unter}{Nominative with ``ist'', as in the next sentence.}
\Mis{19}{or-f-MK13-76}{8, p.~76}{\((|z_1|+\cdots+|z_j|<|\alpha_j|\)}{\((|z_1|+\cdots+|z_j|\Hl{)}<|\alpha_j|\)}{}
\Mis{20}{or-f-MK13-78}{8, p.~78}{\(\Hl{u^{\text{ton}}}\)}{\(\Hl{n^{\text{ten}}}\)}{}
\Mis{21}{or-f-MK13-79}{8, p.~79}{Gleichungen \Hl{34)} eine Bedingung}{Gleichungen \Hl{35)} eine Bedingung}{the conditions for \(a\) are the equations 35) on p.~\Go{en-f-MK13-78}{78}; 34) is a single equation for \(\theta\)}
\Mis{22}{or-f-MK13-85}{8, p.~85}{\(\displaystyle \frac{c}{C}\frac{r_\varkappa}{r_\iota}\Hl{\geqq}|\theta^{(j)}|\leqq\frac{C}{c}\)}{\(\displaystyle \frac{c}{C}\frac{r_\varkappa}{r_\iota}\Hl{\leqq}|\theta^{(j)}|\leqq\frac{C}{c}\)}{from the two double inequalities before; corrected by hand in the copy}
\Mis{23}{or-f-MK13-86}{8, p.~86}{den Körper\Hl{ \(n\)} von \((a^\circ)\), \(a'\),}{den Körper\Hl{\(\text{n}\)} von \((a^\circ)\), \(a'\),}{the ending of ``Körpern'', set as a formula letter}
\Mis{24}{or-f-MK13-86}{8, p.~86}{Substitutionenkette\Hl{ \(n\)} mit \(n\)}{Substitutionenkette\Hl{\(\text{n}\)} mit \(n\)}{the ending of ``Substitutionenketten'', set as a formula letter}
\Mis{25}{or-f-MK14-90}{9, p.~90}{in der Sitzung vom 3. \Hl{Marz} 1900.}{in der Sitzung vom 3. \Hl{März} 1900.}{}
\Mis{26}{or-f-MK14-90}{9, p.~90}{\(a_{hh}=s_h+\Hl{a_{hh}}\)}{\(a_{hh}=s_h+\Hl{a_{hh}^{\ast}}\)}{\emph{Uncertain.} Not the element on the left but the diagonal element of \(A^{\ast}\); which sign he wrote is uncertain}
\MisW{27}{or-f-MK14-91}{9, p.~91}{positiven Termen ist sie \Hl{offenber} \(>0\).}{positiven Termen ist sie \Hl{offenbar} \(>0\).}{}
\Mis{28}{or-f-MK15-95}{10, p.~95}{\(\displaystyle \varrho(X-Y), \Hl{y}=\frac{1}{2}\sigma(X+Y\)}{\(\displaystyle \varrho(X-Y), \Hl{\eta}=\frac{1}{2}\sigma(X+Y\)}{the points \(A\) and \(F\) give \(\eta=\frac{1}{2}\sigma\)}
\Mis{29}{or-f-MK15-95}{10, p.~95}{jedem Falle \Hl{entpricht} somit der}{jedem Falle \Hl{entspricht} somit der}{}
\Mis{30}{or-f-MK15-98}{10, p.~98}{Punkten \(H\), \Hl{\(I\)}, \(K\) (Fig. 3),}{Punkten \(H\), \Hl{\(J\)}, \(K\) (Fig. 3),}{so in the figure and in the following lines}
\Mis{31}{or-f-MK15-103}{10, p.~103}{\(|\eta|=\mu^*\). Wir \Hl{hezeichnen} (Fig. 4)}{\(|\eta|=\mu^*\). Wir \Hl{bezeichnen} (Fig. 4)}{}
\Mis{32}{or-f-MK15-114}{10, p.~114}{\Hl{5.}}{\Hl{§ 5.}}{the other sections have the sign §}
\Mis{33}{or-f-MK15-114}{10, p.~114}{\(\Hl{t^k}=0\)}{\(\Hl{t_k}=0\)}{\(t_k\) in (5) and (6), p.~\Go{en-f-MK15-107}{107}}
\Mis{34}{or-f-MK16-73}{11, p.~73}{en valeur absolue \Hl{moindres que}}{en valeur absolue \Hl{au plus égales à}}{The bound is reached in the exceptional case described below on this page; pp.~\Go{en-f-MK16-74}{74} to \Go{en-f-MK16-76}{76} have \(\leqq\).}
\Mis{35}{or-f-MK16-74}{11, p.~74}{l'on n'ait ni \Hl{\(\pm\xi=\zeta\) ni \(\pm\eta=\zeta\)}.}{l'on n'ait ni \Hl{\(\pm\xi=2\zeta\) ni \(\pm\eta=2\zeta\)}.}{equality in the next inequalities holds for \(|\xi|=2|\zeta|\) or \(|\eta|=2|\zeta|\); the limiting case does contain such points}
\Mis{36}{or-f-MK24-21}{13, p.~21}{normale extérieure. \Hl{Il} est alors}{normale extérieure. \Hl{H} est alors}{“cette fonction \(H(\vartheta,\psi)\)” follows}
\Mis{37}{or-f-MK24-22}{13, p.~22}{\(\displaystyle \frac{1}{6}\int H_{1}(R_{2}\Hl{T}-2S_{2}S_{3}\)}{\(\displaystyle \frac{1}{6}\int H_{1}(R_{2}\Hl{T_{3}}-2S_{2}S_{3}\)}{the expression must be symmetric in the indices 2 and 3}
\Mis{38}{or-f-MK24-22}{13, p.~22}{n'est pas \Hl{changee} en permutant}{n'est pas \Hl{changée} en permutant}{}
\Mis{39}{or-f-MK24-22}{13, p.~22}{\(H_{1}\), \(H_{2}\), \Hl{\(H_{2}\)} il n'existe aucune}{\(H_{1}\), \(H_{2}\), \Hl{\(H_{3}\)} il n'existe aucune}{}
\Mis{40}{or-f-MK24-22}{13, p.~22}{\(\Hl{A}=w_{1}H_{1}+w_{2}H_{2}+w_{3}H_{3}\)}{\(\Hl{H}=w_{1}H_{1}+w_{2}H_{2}+w_{3}H_{3}\)}{the function that belongs to the body \(K\); \(A\) is used for the mixed volumes}
\Mis{41}{or-f-MK17-338}{14, p.~338}{solche \Hl{ganze }rationale Zahlen}{solche rationale Zahlen}{they have denominators; whole coefficients are reached only afterwards}
\Mis{42}{or-f-MK17-340}{14, p.~340}{2) Unter \Hl{der} Zahlen \(\alpha'\), \(\ldots\) \(\alpha^{(n-1)}\)}{2) Unter \Hl{den} Zahlen \(\alpha'\), \(\ldots\) \(\alpha^{(n-1)}\)}{}
\Mis{43}{or-f-MK17-341}{14, p.~341}{übrigen Wurzeln \Hl{von} Betrage \(\eta^2\),}{übrigen Wurzeln \Hl{vom} Betrage \(\eta^2\),}{}
\Mis{44}{or-f-MK17-341}{14, p.~341}{\((\vartheta^{\Hl{n-1)}})^2\)}{\((\vartheta^{\Hl{(n-1)}})^2\)}{}
\Mis{45}{or-f-MK17-341}{14, p.~341}{reellen Unterkörper \Hl{von} Grade \(\frac{n}{2}\),}{reellen Unterkörper \Hl{vom} Grade \(\frac{n}{2}\),}{}
\Mis{46}{or-f-MK17-342}{14, p.~342}{\(\vartheta^2\Hl{,\neq\varepsilon^2(\vartheta^0)^2}\neq\varepsilon^2\)}{\(\vartheta^2\Hl{\neq\varepsilon^2,(\vartheta^0)^2}\neq\varepsilon^2\)}{two inequalities; the comma stands in the wrong place}
\Mis{47}{or-f-MK17-350}{14, p.~350}{durch \Hl{\(S\)} in \(\rho_1^*y_1+\rho_2^*y_2+\rho_3^*y_3\)}{durch \Hl{\(S^*\)} in \(\rho_1^*y_1+\rho_2^*y_2+\rho_3^*y_3\)}{\(S^*=P^{-1}T^*\) gives the coefficients with the star}
\Mis{48}{or-f-MK26-450}{15, p.~450}{\(t\mathfrak{K}\); \Hl{eine} Stützebenenfunktion}{\(t\mathfrak{K}\); \Hl{seine} Stützebenenfunktion}{a body has only one}
\Mis{49}{or-f-MK26-450}{15, p.~450}{\((\Hl{u-u_0,v-v_0,w-w_0})\)}{\((\Hl{u+u_0,v+v_0,w+w_0})\)}{From (3) and (2). As printed, \(u=v=w=0\) would give \(H(-u_0,-v_0,-w_0)=H(u_0,v_0,w_0)\). One could also put \(H(u,v,w)\) on the left and keep the differences on the right.}
\MisW{50}{or-f-MK26-451}{15, p.~451}{\(>1+\frac{\lg n}{\omega}\) und die \Hl{rechte} Seite in (8)}{\(>1+\frac{\lg n}{\omega}\) und die \Hl{linke} Seite in (8)}{the sum stands to the left of \(\leqq ne^{\omega}\)}
\Mis{51}{or-f-MK26-456}{15, p.~456}{\(x_1+t_2x_2+\cdots+\Hl{t_nx_n},\cdots\)}{\(x_1+t_2x_2+\cdots+\Hl{t_mx_m},\cdots\)}{there are \(m\) bodies}
\Mis{52}{or-f-MK26-460}{15, p.~460}{Flächeninhalt \(\mathfrak{F}\) noch einige}{Flächeninhalt \Hl{von }\(\mathfrak{F}\) noch einige}{\emph{Uncertain.} \(\mathfrak{F}\) is the oval, \(F\) its area; perhaps \(F\) was meant instead}
\Mis{53}{or-f-MK26-461}{15, p.~461}{\(\displaystyle \tau\left(\frac{a+A}{2}\right)\Hl{<}\frac{1}{4}\)}{\(\displaystyle \tau\left(\frac{a+A}{2}\right)\Hl{>}\frac{1}{4}\)}{from the inequality before it and (33)}
\Mis{54}{or-f-MK26-461}{15, p.~461}{\(\displaystyle \tau\left(\frac{a+A}{2}\right)\Hl{>}\frac{3}{4}\)}{\(\displaystyle \tau\left(\frac{a+A}{2}\right)\Hl{<}\frac{3}{4}\)}{so used in the next sentence and in (35)}
\Mis{55}{or-f-MK26-464}{15, p.~464}{die Funktion \Hl{(40)} ihren größten}{die Funktion \Hl{(41)} ihren größten}{(41) is the function with the maximum \(D\), p.~\Go{en-f-MK26-463}{463}}
\Mis{56}{or-f-MK26-469}{15, p.~469}{\(\displaystyle 1-\tau\left(\frac{c+C}{2}\right)\Hl{<}\frac{1}{8}\)}{\(\displaystyle 1-\tau\left(\frac{c+C}{2}\right)\Hl{>}\frac{1}{8}\)}{the same estimate for the other half}
\Mis{57}{or-f-MK26-469}{15, p.~469}{\(\displaystyle \tau\left(\frac{c+C}{2}\right)\Hl{>}\frac{7}{8}\)}{\(\displaystyle \tau\left(\frac{c+C}{2}\right)\Hl{<}\frac{7}{8}\)}{so used in the next sentence and in (57)}
\Mis{58}{or-f-MK26-471}{15, p.~471}{\(C_1=H_1(\Hl{1,0,0})\)}{\(C_1=H_1(\Hl{0,0,1})\)}{\(C_1\) is the greatest \(z\), and the \(z\)-axis has the direction of the maximum, p.~\Go{en-f-MK26-470}{470}}
\Mis{59}{or-f-MK26-471}{15, p.~471}{\(C_2=H_2(\Hl{1,0,0})\)}{\(C_2=H_2(\Hl{0,0,1})\)}{\(C_2\) is the greatest \(z\); the direction of the maximum was made the \(z\)-axis.}
\Mis{60}{or-f-MK26-478}{15, p.~478}{quadratischen Form \Hl{rechts} hier ist}{quadratischen Form \Hl{links} hier ist}{the form stands on the left of (81)}
\MisW{61}{or-f-MK26-493}{15, p.~493}{\Hl{aus der zweiten Ungleichung in (117)}}{\Hl{aus der ersten Ungleichung in (117) und aus (119)}}{\emph{Uncertain.} The second inequality bounds \(N\) only from below; how he meant to refer is uncertain}
\MisW{62}{or-f-MK19-314}{16, p.~314}{von den \Hl{Körper} \(K_G\) erfüllte Raum}{von den \Hl{Körpern} \(K_G\) erfüllte Raum}{}
\Mis{63}{or-f-MK19-317}{16, p.~317}{\Hl{Grundparallelepided}, während}{\Hl{Grundparallelepipeds}, während}{}
\MisW{64}{or-f-MK19-322}{16, p.~322}{Ungleichungen \Hl{(11), (12)} nicht}{Ungleichungen \Hl{(10), (11), (12)} nicht}{For \(a,b,c=1,1,3\) the only point of this kind in the octahedron is \(0,0,1\); (10) keeps it out of the interior, not (11) or (12).}
\Mis{65}{or-f-MK19-330}{16, p.~330}{\(z)^{2}+(\gamma_1x+\gamma_2y+\Hl{\gamma} z)^{2}\)}{\(z)^{2}+(\gamma_1x+\gamma_2y+\Hl{\gamma_3} z)^{2}\)}{the index has dropped out; so on p.~\Go{en-f-MK19-332}{332}}
\Mis{66}{or-f-MK19-333}{16, p.~333}{\(\displaystyle \Phi\leqq\Hl{\frac{1}{2}}\)}{\(\displaystyle \Phi\leqq\Hl{\frac{1}{4}}\)}{\(\Phi\) is quadratic; the ellipsoid of half the size, with the volume \(\frac{\pi}{6}f_1f_2f_3\), is \(\Phi\leqq\frac{1}{4}\)}
\Mis{67}{or-f-MK19-333}{16, p.~333}{\(\displaystyle \Phi\leqq\Hl{\frac{1}{2}}\)}{\(\displaystyle \Phi\leqq\Hl{\frac{1}{4}}\)}{As before: the volume \(\frac{\pi}{6}f_1f_2f_3\) is that of \(\Phi\leqq\frac{1}{4}\).}
\Mis{68}{or-f-MK19-338}{16, p.~338}{\Hl{Gleicheitszeichen} statthat.}{\Hl{Gleichheitszeichen} statthat.}{}
\Mis{69}{or-f-MK19-340}{16, p.~340}{\(-1,0,0\); \Hl{\(0,-1,1\):} \(1,1,1\) oder}{\(-1,0,0\); \Hl{\(0,-1,1\);} \(1,1,1\) oder}{a semicolon, as between the other points}
\Mis{70}{or-f-MK19-352}{16, p.~352}{\(\Hl{0, 1}, -1\)}{\(\Hl{1, 0}, -1\)}{\emph{Uncertain.} At \(0,1,-1\) one gets \(M=1+\mu_3\), \(N=-1\), hence \(M=Y\), not \(N=Z\). \(N=Z\) follows for \(1,0,-1\). Either point or equation is misprinted.}
\Mis{71}{or-f-MK19-355}{16, p.~355}{nicht zutreffend \Hl{m} Falle (II).}{nicht zutreffend \Hl{im} Falle (II).}{the first letter of the line has dropped out}
\Mis{72}{or-f-MK20-166}{17, p.~166}{\(a=g_0-\cfrac{1}{g_1-\cdots}\)}{\(a=g_0-\cfrac{\pm1}{g_1-\cdots}\)}{Fig. 2, (4), on the plate. The numerators are \(+1\) or \(-1\), as in No. 10, p.~115, 3°; for \(a=\sqrt2\), for example, \(a=1+\frac{1}{2+\cdots}\).}
\Mis{73}{or-f-MK20-168}{17, p.~168}{\(\displaystyle \int\int\int dx\,dy\,dz\Hl{\leqq} 8\)}{\(\displaystyle \int\int\int dx\,dy\,dz\Hl{\geqq} 8\)}{a small body need not contain a further lattice point}
\Mis{74}{or-f-MK20-170}{17, p.~170}{\(1:\Hl{19}\)}{\(1:\Hl{18}\)}{The gaps are \(\frac{1}{108}\), the octahedra \(\frac{1}{6}=\frac{18}{108}\) (No. 16, p.~353); 1 : 19 is the ratio to the whole space.}
\Mis{75}{or-f-MK20-170}{17, p.~170}{\(\omega=\xi+\eta+\zeta\)}{\(\omega=-\xi-\eta-\zeta\)}{Fig. 5, on the plate. Only so is the sum of the four forms zero, as (1) says.}
\MisW{76}{or-f-MK21-229}{18, p.~229}{keinen Teiler \(>1\) haben. Nach}{keinen \Hl{gemeinsamen }Teiler \(>1\) haben. Nach}{So in 4. on p.~\Go{en-f-MK21-228}{228}; the greatest common divisor of \(s_m^{(m)}\), \(\ldots\) \(s_n^{(m)}\) is to be 1.}
\Mis{77}{or-f-MK21-232}{18, p.~232}{\(\Hl{D}-\lambda_n a_{11}a_{22}\cdots a_{nn}\)}{\(\Hl{D_n}-\lambda_n a_{11}a_{22}\cdots a_{nn}\)}{the determinant of \(f\) is \(D_n\), as in (15.)}
\Mis{78}{or-f-MK21-240}{18, p.~240}{\(\displaystyle a_{hk}x_hx_k \text{ in } g = \sum b_{hk}\Hl{x_hx_k}\)}{\(\displaystyle a_{hk}x_hx_k \text{ in } g = \sum b_{hk}\Hl{y_hy_k}\)}{the substitution leads from \(x_h\) to \(y_h\); so on p.~\Go{en-f-MK21-224}{224}}
\Mis{79}{or-f-MK21-251}{18, p.~251}{\(=\Hl{m^2}(f(1, 1, \ldots 1)-a_{jj}\)}{\(=\Hl{m_j^2}(f(1, 1, \ldots 1)-a_{jj}\)}{from \(u_h=m_j\) on p.~\Go{en-f-MK21-250}{250}}
\Mis{80}{or-f-MK21-251}{18, p.~251}{Aufsatze dieses \Hl{Journal} Bd. 101}{Aufsatze dieses \Hl{Journals} Bd. 101}{genitive}
\Mis{81}{or-f-MK21-257}{18, p.~257}{\(\displaystyle \frac{\sigma(t^{\frac{n}{2}}-1)}{(1-\frac{1}{t^{\sigma}})}(\frac{1}{\Hl{T^{\sigma}}}-\frac{1}{G^{\sigma}}\)}{\(\displaystyle \frac{\sigma(t^{\frac{n}{2}}-1)}{(1-\frac{1}{t^{\sigma}})}(\frac{1}{\Hl{T_n^{\sigma}}}-\frac{1}{G^{\sigma}}\)}{the intervals begin at \(T_n\)}
\Mis{82}{or-f-MK21-270}{18, p.~270}{\((\Hl{a_k})\)}{\((\Hl{a_{hk}^0})\)}{the index \(h\) has dropped out and the \(0\) is missing}
\Mis{83}{or-f-MK21-273}{18, p.~273}{\(\varepsilon_{hh}\Hl{>}-1\)}{\(\varepsilon_{hh}\Hl{\geqq}-1\)}{\(\varepsilon_{hh}=-1\) can occur, for points on opposite faces of the cubes; \(\geqq\) suffices for the conclusion.}
\MisW{84}{or-f-MK25-134}{20, p.~134}{Wegen 1b) haben \Hl{wir }dann die Werte}{Wegen 1b) haben dann die Werte}{\emph{Uncertain.} “wir” is too much, or “für” is missing: “haben wir dann für die Werte”}
\Mis{85}{or-f-MK25-135}{20, p.~135}{\(f(x_{2},y_{2},z_{2})\)}{\(f(x_{2},y_{2},z_{2})\Hl{\leqq 1}\)}{both points belong to \(\mathfrak{K}\)}
\Mis{86}{or-f-MK25-139}{20, p.~139}{gilt gemäß § 3, \Hl{(3)} und (4) in dem}{gilt gemäß § 3, \Hl{(2)} und (4) in dem}{(2) and (4) give this bound; (3) gives only \(1+\frac{3}{r}\delta\).}
\Mis{87}{or-f-MK25-140}{20, p.~140}{Ungleichung in \Hl{(12)} diese Werte}{Ungleichung in \Hl{(11)} diese Werte}{the lower bound of \(\sqrt{u^2+v^2+w^2}\) stands in (11)}
\MisW{88}{or-f-MK25-140}{20, p.~140}{und wegen \Hl{(13)} wird für den Punkt}{und wegen \Hl{(12)} wird für den Punkt}{the equality follows from (12) for \(\delta\) tending to 0}
\MisW{89}{or-f-MK25-143}{20, p.~143}{(s. § \Hl{6}) \(f(x,y,z)<1\). Danach muß}{(s. § \Hl{5}) \(f(x,y,z)<1\). Danach muß}{the estimate for a cube stands in § 5, p.~\Go{en-f-MK25-139}{139}}
\Mis{90}{or-f-MK25-143}{20, p.~143}{\(\displaystyle y,z)\leqq 1+\frac{\sqrt{3}}{r}\Hl{\delta}<1+\varepsilon\)}{\(\displaystyle y,z)\leqq 1+\frac{\sqrt{3}}{r}\Hl{\delta'}<1+\varepsilon\)}{the cubes of \(\mathfrak{U}'\) have the edge \(\delta'\)}
\MisW{91}{or-f-MK25-152}{20, p.~152}{beachten die Regel \Hl{1.}, so sollen also}{beachten die Regel \Hl{2.}, so sollen also}{rule 2, p.~\Go{en-f-MK25-151}{151}: \(H(tu,tv,tw)=tH(u,v,w)\)}
\Mis{92}{or-f-MK25-158}{20, p.~158}{\(\Hl{\{\mathfrak{L}\}}\)}{\(\Hl{\mathfrak{L}}\)}{\(\{\mathfrak{L}\}\) is the line, \(\mathfrak{L}\) the segment}
\Mis{93}{or-f-MK25-163}{20, p.~163}{\(\psi = ux + \Hl{x}y + wz - 1 \leqq 0\)}{\(\psi = ux + \Hl{v}y + wz - 1 \leqq 0\)}{}
\MisW{94}{or-f-MK25-168}{20, p.~168}{Eckpunktes in § \Hl{14} für konvexe Körper}{Eckpunktes in § \Hl{13} für konvexe Körper}{defined in § 13, pp.~\Go{en-f-MK25-163}{163} and \Go{en-f-MK25-164}{164}; so cited on p.~\Go{en-f-MK25-222}{222}}
\Mis{95}{or-f-MK25-174}{20, p.~174}{daher nach § \Hl{14} Ebenen durch \(\mathfrak{p}\mathfrak{q}\),}{daher nach § \Hl{13} Ebenen durch \(\mathfrak{p}\mathfrak{q}\),}{the statement stands at the end of § 13, pp.~\Go{en-f-MK25-165}{165} and \Go{en-f-MK25-166}{166}}
\Mis{96}{or-f-MK25-181}{20, p.~181}{\(= s_1\Hl{H'(0, 1) + s_2H'}(0\)}{\(= s_1\Hl{H_1'(0, 1) + s_2H_2'}(0\)}{from \(H'(u,v)=\sum s_iH_i'(u,v)\)}
\Mis{97}{or-f-MK25-186}{20, p.~186}{\(\displaystyle \mathfrak{L}^{(\tau\sigma)} = \sum s_i\Hl{\mathfrak{L}^{(\tau\sigma)}}\)}{\(\displaystyle \mathfrak{L}^{(\tau\sigma)} = \sum s_i\Hl{\mathfrak{L}_i^{(\tau\sigma)}}\)}{}
\Mis{98}{or-f-MK25-188}{20, p.~188}{\(\{\mathfrak{L}^{\Hl{\tau\sigma}}\}\)}{\(\{\mathfrak{L}^{\Hl{(\tau\sigma)}}\}\)}{the brackets are missing}
\Mis{99}{or-f-MK25-193}{20, p.~193}{\(\Hl{\mathfrak{F}_{12}^{(\tau)}}\)}{\(\Hl{F_{12}^{(\tau)}}\)}{the number \(F_{12}^{(\tau)}\) of (113)}
\Mis{100}{or-f-MK25-199}{20, p.~199}{\(F_{\tau}\) der \Hl{Flächenhalt} von \(\mathfrak{F}_{\tau}\) für}{\(F_{\tau}\) der \Hl{Flächeninhalt} von \(\mathfrak{F}_{\tau}\) für}{}
\Mis{101}{or-f-MK25-203}{20, p.~203}{\(+H_4(\Hl{a^{(\tau)}},\beta^{(\tau)},\gamma^{(\tau)}\)}{\(+H_4(\Hl{\alpha^{(\tau)}},\beta^{(\tau)},\gamma^{(\tau)}\)}{the normal is \((\alpha^{(\tau)},\beta^{(\tau)},\gamma^{(\tau)})\)}
\MisW{102}{or-f-MK25-207}{20, p.~207}{gewiß niemals \Hl{kleiner} als die Oberfläche}{gewiß niemals \Hl{größer} als die Oberfläche}{from (133); the next sentence has \(\mathfrak{O}<\mathfrak{O}^{*}\)}
\MisW{103}{or-f-MK25-211}{20, p.~211}{\(\alpha_{\varkappa}\alpha+\beta_{\varkappa}\beta+\gamma_{\varkappa}\gamma\) \Hl{dem Betrage nach }nicht}{\(\alpha_{\varkappa}\alpha+\beta_{\varkappa}\beta+\gamma_{\varkappa}\gamma\) nicht}{The products themselves are meant (see the next clause); with absolute values the point opposite to \(\mathfrak{t}_{\varkappa}\) would satisfy the condition too.}
\Mis{104}{or-f-MK25-214}{20, p.~214}{\(\alpha\), \(\beta\), \(\gamma\) \Hl{und} \(-\alpha\), \(-\beta\), \(-\gamma\)}{\(\alpha\), \(\beta\), \(\gamma\) \Hl{in} \(-\alpha\), \(-\beta\), \(-\gamma\)}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
\noindent These notes were written for this edition. They tell what became of some results and questions in these papers, and where one can read about it.\par
\Subhead{The geometry of numbers}
\KSym{MK08-291}{1, p.~291}{The first step}{A body with a center, of volume \(2^{n}\) at least, contains a lattice point besides its center: for ellipsoids this is in the first paper, for all convex bodies in the next ones. The thought gave a new branch of the theory of numbers its name and its method.}
\KSym{MK08-295}{1, p.~295}{Every discriminant contains prime numbers}{L.~Kronecker had stated in 1882, without proof, that the discriminant of a number field other than the rational numbers is never \(\pm 1\). In the note of 1891 Minkowski draws from the best bound that it grows with the degree (\Go{en-f-MK09-262}{2, p.~262}). H.~W.~Lenstra~Jr., A.~M.~Odlyzko and others improved such bounds much later with analytic means.}
\KSym{MK12-201}{5, p.~201}{The Chicago paper}{Felix Klein read this paper at Chicago in 1893 in Minkowski's absence. See \href{https://www.numdam.org/article/RHM_2009__15_2_183_0.pdf}{S.~Gauthier}, \emph{Revue d'histoire des math\'ematiques} 15 (2009), p.~194 and note~16.}
\KSym{MK18-287}{6, p.~287}{The third algorithm}{For \(k>l-k\) in case III, 2), use the matrix for III under \(\text{2)}_2\) even when \(j>k\). In this branch only case IV, 2), calls for the comparison of \(j\) and \(k\). \href{https://www.numdam.org/article/ASENS_1939_3_56__1_0.pdf}{P.~M.~Pepper}, \emph{Ann. sci. \'Ecole Norm. Sup.} (3) 56 (1939), p.~6 n.~1, credits M.~Zeisel with this rule and an example. He proves the rule on pp.~51--52. His bibliography, p.~70, and \href{https://doi.org/10.1007/BF01699917}{Ph.~Furtw\"angler and M.~Zeisel}, p.~177 n.~2, date her paper to 1917.}
\KSym{MK13-64}{8, p.~64}{A criterion for algebraic numbers}{An irrational real number has an eventually periodic continued fraction precisely when its degree is two. In No.~\Go{en-f-MK13-77}{8, p.~77}, Minkowski shows that for a number of degree \(n\) the chain in \(n\) variables continues indefinitely but gives only finitely many distinct equations \(\chi_i=0\). He takes \(n>1\) for real numbers and \(n>2\) for nonreal numbers. For his real case see \href{https://arxiv.org/pdf/1908.06157v1}{N.~Andersen and W.~Duke} (2019), p.~3, Theorem~2. They call the sequence of matrices the \emph{Minkowski chain}. H.~Hancock's book of 1939 has this paper in English, with additions (chapter~IX). For Jacobi's algorithm see O.~Perron (\href{https://doi.org/10.1007/bf01449880}{\emph{Math.\ Ann.}~64 (1907), 1--76}).}
\KSym{MK16-73}{11, p.~73}{The number \(\sqrt{8/19}\)}{It comes from the densest lattice of octahedra, whose density Minkowski found to be \(\frac{18}{19}\); the proof followed in 1904 (No.~16). For the approximation of two numbers at once the best number in its place is not known; W.~G.~Nowak made it smaller in 1981 (\href{https://doi.org/10.1007/bf01174811}{\emph{Manuscripta Math.}~36, 33--46}).}
\KSym{MK20-164}{17, p.~164}{The double plate of the lecture of 1904}{\AtKey{plate}Paper~17 speaks of eight figures on a double plate. \href{https://jordanbell.info/blog/2023/03/03/minkowski-zur-geometrie-der-zahlen.html}{Jordan Bell} noticed in 2023 that most scans of the volume lack them or have them in part, and he gives \href{https://jordanbell.info/gs/Minkowski/Doppeltafel.pdf}{the plate} from the copy on Gallica. That scan has only black and white: the green lines have come out black and most of the red ones are lost. The \emph{Gesammelte Abhandlungen}~II (1911) printed the figures again, in two gray tints. What stands in this edition is a reconstruction. The lines are calculated from what the text says of each figure. Only what it leaves free, such as the lattice and the convex curve of Fig.~1 and the cylinder of Fig.~4, is measured in the print of 1911, and every drawing was laid over that print. Red and green are the colors that the text names; where it names none (the narrow cylinder and the middle lines of Fig.~4, Figs.~7 and~8), they follow from what the scan of 1905 has kept and what it has lost. In Fig.~6, \((B)\), the print draws the ray outside the circle at about 37 degrees; here it has the 45 degrees of the octant. Titles and formulas follow the plate of 1905, and where its thin strokes are lost, the print of 1911, which has \(\neq\) for \(\gtrless\) in Fig.~4 and \(i=\sqrt[4]{1}\) in the title of Fig.~6.}
\Subhead{Dense packing}
\KSym{MK19-312}{16, p.~312}{Tetrahedra}{Minkowski's ratio in No.~\Go{en-f-MK19-353}{16, p.~353} gives a density of \((1/24)/(19/108)=9/38\). The difference body \(K+K'\) has twenty times the volume of the tetrahedron. Thus the half-sized body in No.~\Go{en-f-MK19-347}{16, p.~347} has volume \(20J/8=5J/2\), whereas the octahedron there has volume \(4J\). \href{https://arxiv.org/pdf/1208.0420v2}{C.~Zong}, p.~2, (1.5)--(1.6), gives the sentence on p.~312 in English and traces the factor twenty to T.~Estermann and W.~S\"uss in 1928. H.~Groemer pointed out the mistake in 1962 (\href{https://doi.org/10.1007/bf01418874}{\emph{Monatsh.\ Math.}~66, 12--15}). D.~J.~Hoylman proved in 1970 that the densest lattice packing of regular tetrahedra has the density \(\frac{18}{49}\) (\href{https://doi.org/10.1090/s0002-9904-1970-12400-4}{\emph{Bull.\ Amer.\ Math.\ Soc.}~76, 135--137}). Without a lattice one can do far better: E.~R.~Chen, M.~Engel and S.~C.~Glotzer reached \(\frac{4000}{4671}\) in 2010 (\href{https://doi.org/10.1007/s00454-010-9273-0}{\emph{Discrete Comput.\ Geom.}~44, 253--280}). For octahedra Minkowski's result stands.}
\KSym{MK19-311}{16, p.~311}{The method}{U.~Betke and M.~Henk used Minkowski's conditions to compute densest lattice packings of three-dimensional polytopes (\href{https://doi.org/10.1016/s0925-7721(00)00007-9}{\emph{Comput.\ Geom.}~16 (2000), 157--186}). For the polynomial on p.~182 in the example of the icosahedron, see \href{https://doi.org/10.1016/j.comgeo.2023.102076}{M.~Henk's correction}, \emph{Comput.\ Geom.}~119 (2024), 102076.}
\Subhead{The space of the quadratic forms}
\KSym{MK21-220}{18, p.~220}{Reduction}{In No.~\Go{en-f-MK21-230}{18, p.~230}, Minkowski shows that finitely many inequalities suffice to define a reduced form. \href{https://doi.org/10.1090/S0002-9947-1940-0002345-2}{H.~Weyl} (1940), p.~126, describes how L.~Bieberbach and I.~Schur separated the choice of these inequalities from the estimate for a reduced form. \href{https://doi.org/10.1090/S0002-9947-1936-1501843-9}{C.~L.~Siegel} (1936), pp.~209--210, gives an analytic proof of Minkowski's volume formula for the fundamental domain with bounded determinant and extends it to algebraic number fields. For indefinite forms see also Siegel's \href{https://doi.org/10.1007/bf02940759}{\emph{Einheiten quadratischer Formen}}, \emph{Abh.\ Math.\ Sem.\ Hamburg}~13, 209--239.}
\KSym{MK21-268}{18, p.~268}{Dense lattices in many dimensions}{From the volume it follows that in every dimension there are lattices for which spheres fill at least the part \(\zeta(n)/2^{n-1}\) of the space. Minkowski had announced a similar theorem for all bodies with a center; E.~Hlawka proved it in 1943 (\href{https://doi.org/10.1007/bf01174201}{\emph{Math.~Z.}~49, 285--312}). No lattice in high dimensions was ever written down that is as good. B.~Klartag showed that there are lattices better by a factor of the order \(n^{2}\) (\href{https://doi.org/10.1007/s00222-026-01412-w}{\emph{Invent.\ Math.}~244 (2026), 1251--1279}).}
\Subhead{Convex bodies}
\KSym{MK22-198}{7, p.~198}{A polyhedron from its faces}{Take distinct outward unit normals spanning space, as in No.~\Go{en-f-MK22-202}{7, p.~202}, and positive face areas. If the normals weighted by the areas sum to zero, these data determine a convex polyhedron up to translation (Theorem~II, No.~\Go{en-f-MK22-210}{7, p.~210}). A.~D.~Alexandrov, and W.~Fenchel with B.~Jessen, extended this in 1937 and 1938 to all convex bodies. To find the surface when the curvature is given for every direction of the normal is called Minkowski's problem; L.~Nirenberg solved it for smooth surfaces (\href{https://doi.org/10.1002/cpa.3160060303}{\emph{Comm.\ Pure Appl.\ Math.}~6 (1953), 337--394}).}
\KSym{MK22-213}{7, p.~213}{Adding face areas}{For two polyhedra take all their outward normal directions, putting zero for a missing face. Adding the corresponding areas gives the \emph{Blaschke sum} up to translation. Here \(\Psi\) is volume to the power \(2/3\). Its concavity in the face areas gives the three-dimensional polyhedral case of the Kneser--S\"uss inequality. See \href{https://arxiv.org/pdf/math/0502345v1}{V.~Alexandrov, N.~Kopteva and S.~S.~Kutateladze}, pp.~3--4, especially (5.3), for the extension to convex bodies.}
\KSym{MK22-217}{7, p.~217}{Residue regions}{A convex \emph{Restbereich} is a fundamental region for the lattice. Its translates by the lattice vectors cover space and have disjoint interiors. Compare \href{https://www.mathnet.ru/eng/rm8872}{D.~A.~Raikov}, p.~70, who keeps Minkowski's German word in parentheses.}
\KSym{MK23-119}{12, p.~119}{Mixed volumes}{The inequalities for \(C_0\) to \(C_3\) give the isoperimetric theorem. In No.~\Go{en-f-MK23-120}{12, p.~120}, Minkowski writes \(C_1^2>C_0C_2\) for bodies that are not homothetic. Even then equality is possible. Take a unit cube and a copy with a corner of volume \(d\) cut off. Their sum with the second body scaled by \(r\) is a cube of side \(1+r\) with a corner of volume \(dr^3\) removed. Thus \(C_0=C_1=C_2=1\). In 1903 Minkowski proves \(V_1^2\geqq V_0V_2\) (No.~\Go{en-f-MK26-476}{15, p.~476}) and states the equality cases for two bodies without proof (No.~\Go{en-f-MK26-477}{15, p.~477}). When the second body is a ball, equality holds precisely when the first is a ball or a cap body of a ball. G.~Bol proved this in 1943. See \href{https://arxiv.org/pdf/1902.10029v3}{Y.~Shenfeld and R.~van~Handel}, pp.~3--4, 7. They characterize equality for Minkowski's three-body inequality (82) in No.~\Go{en-f-MK26-479}{15, p.~479} and in higher dimensions when the remaining \(n-2\) arguments are copies of one body (\href{https://doi.org/10.1215/00127094-2021-0033}{\emph{Duke Math.~J.}~171 (2022), 957--1027}). The more general Alexandrov--Fenchel inequality allows those \(n-2\) bodies to differ.}
\KSym{MK25-216}{20, p.~216}{The projection body}{It appears here for the first time. C.~M.~Petty conjectured in 1971 that among all bodies of the same volume the ellipsoids have the smallest projection body; the proof for all dimensions from four on was announced by OpenAI in 2026 (\href{https://github.com/openai/math}{collection of its results}, family~88).}
\KSym{MK27-277}{19, p.~277}{Constant width}{A body has the same width in every direction exactly when its orthogonal projections onto planes all have the same perimeter. Compare \S~1 of the \href{https://www.mathnet.ru/rus/sm6643}{Russian printing}, p.~505, with \S~3 in No.~\Go{en-f-MK27-278}{19, p.~278}. Which body of constant width in space has the smallest volume is still a famous question.}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{H.~F.~Baker, \emph{Abel’s Theorem and the Allied Theory Including the Theory of the Theta Functions} (Cambridge: University Press, 1897).\enspace\href{https://archive.org/details/abelstheoremalli00bakeuoft}{\sffamily\footnotesize [Online]}}{\Go{g-144}{144}}
\GRef{2}{George Chrystal, \emph{Algebra: An Elementary Text-Book}, part~II, second edition (London: Adam and Charles Black, 1900; reprint of 1906).\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-20}{20}, \Go{g-58}{58}, \Go{g-182}{182}}
\GRef{3}{Leonard Eugene Dickson, \emph{Introduction to the Theory of Algebraic Equations} (New York: Wiley, 1903).\enspace\href{https://archive.org/details/introductiontoth00dickuoft}{\sffamily\footnotesize [Online]}}{\Go{g-13}{13}, \Go{g-18}{18}, \Go{g-46}{46}, \Go{g-91}{91}, \Go{g-172}{172}}
\GRef{4}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-17}{17}, \Go{g-25}{25}, \Go{g-27}{27}}
\GRef{5}{A.~R.~Forsyth, \emph{Theory of Functions of a Complex Variable} (Cambridge: University Press, 1893).\enspace\href{https://archive.org/details/theoryoffunction00fors}{\sffamily\footnotesize [Online]}}{\Go{g-92}{92}, \Go{g-127}{127}, \Go{g-129}{129}, \Go{g-144}{144}, \Go{g-149}{149}, \Go{g-180}{180}, \Go{g-186}{186}, \Go{g-187}{187}, \Go{g-195}{195}}
\GRef{6}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, \emph{Functions of a Complex Variable}, translated by Earle Raymond Hedrick and Otto Dunkel (Boston: Ginn, 1916).}{\Go{g-140}{140}, \Go{g-146}{146}, \Go{g-161}{161}, \Go{g-180}{180}}
\GRef{7}{G.~H.~Hardy and Marcel Riesz, \emph{The General Theory of Dirichlet's Series} (Cambridge: University Press, 1915).\enspace\href{https://archive.org/details/generaltheoryofd029816mbp}{\sffamily\footnotesize [Online]}}{\Go{g-133}{133}, \Go{g-136}{136}}
\GRef{8}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions} (New York and London: Macmillan, 1893).\enspace\href{https://archive.org/details/treatiseontheory00harkuoft}{\sffamily\footnotesize [Online]}}{\Go{g-22}{22}, \Go{g-127}{127}, \Go{g-135}{135}, \Go{g-148}{148}, \Go{g-149}{149}, \Go{g-150}{150}, \Go{g-151}{151}, \Go{g-161}{161}, \Go{g-162}{162}, \Go{g-167}{167}, \Go{g-168}{168}, \Go{g-186}{186}, \Go{g-189}{189}, \Go{g-193}{193}}
\GRef{9}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-19}{19}, \Go{g-20}{20}, \Go{g-23}{23}, \Go{g-25}{25}, \Go{g-33}{33}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-49}{49}, \Go{g-53}{53}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-64}{64}, \Go{g-147}{147}, \Go{g-174}{174}, \Go{g-175}{175}, \Go{g-176}{176}, \Go{g-177}{177}, \Go{g-179}{179}}
\GRef{10}{Eugen Netto, \emph{The Theory of Substitutions and its Applications to Algebra}, translated by F.~N.~Cole (Ann Arbor: Register Publishing Company, 1892).\enspace\href{https://archive.org/details/theoryofsubstitu00nettuoft}{\sffamily\footnotesize [Online]}}{\Go{g-13}{13}, \Go{g-18}{18}, \Go{g-58}{58}, \Go{g-91}{91}, \Go{g-92}{92}, \Go{g-147}{147}, \Go{g-172}{172}, \Go{g-181}{181}, \Go{g-182}{182}}
\GRef{11}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-16}{16}, \Go{g-19}{19}, \Go{g-23}{23}, \Go{g-27}{27}, \Go{g-28}{28}, \Go{g-33}{33}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-40}{40}, \Go{g-41}{41}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-45}{45}, \Go{g-174}{174}, \Go{g-175}{175}, \Go{g-176}{176}}
\GRef{12}{George Salmon, \emph{A Treatise on the Higher Plane Curves}, third edition (Dublin: Hodges, Foster, and Figgis, 1879).\enspace\href{https://archive.org/details/treatisehigherpl00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-89}{89}}
\GRef{13}{George Salmon, \emph{A Treatise on the Analytic Geometry of Three Dimensions}, fourth edition (Dublin: Hodges, Figgis, 1882).\enspace\href{https://archive.org/details/treatiseanalytic00salmrich}{\sffamily\footnotesize [Online]}}{\Go{g-76}{76}, \Go{g-81}{81}, \Go{g-89}{89}, \Go{g-117}{117}, \Go{g-198}{198}}
\GRef{14}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}, \Go{g-12}{12}, \Go{g-53}{53}, \Go{g-56}{56}, \Go{g-59}{59}, \Go{g-177}{177}, \Go{g-178}{178}, \Go{g-179}{179}}
\GRef{15}{E.~C.~Titchmarsh, \emph{The Zeta-Function of Riemann} (Cambridge: University Press, 1930).}{\Go{g-134}{134}, \Go{g-137}{137}}
\GRef{16}{Oswald Veblen and John Wesley Young, \emph{Projective Geometry}, volume~I (Boston: Ginn, 1910).\enspace\href{https://archive.org/details/projectivegeomet01vebluoft}{\sffamily\footnotesize [Online]}}{\Go{g-76}{76}, \Go{g-81}{81}, \Go{g-117}{117}}
\GRef{17}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-135}{135}, \Go{g-138}{138}, \Go{g-140}{140}, \Go{g-146}{146}, \Go{g-148}{148}, \Go{g-150}{150}, \Go{g-151}{151}, \Go{g-162}{162}, \Go{g-167}{167}, \Go{g-168}{168}, \Go{g-189}{189}, \Go{g-193}{193}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds twenty papers by Hermann Minkowski from the years 1891 to 1911, among them the great papers on convex bodies. He came from the theory of quadratic forms. In the first paper he sees that a statement on numbers can be read off from an ellipsoid in a lattice of points; then he notices that two properties of the body are enough: it is convex and has a center. From this the geometry of numbers arose, and the theory of convex bodies, with mixed volumes and their inequalities. The last work of the volume is a systematic account that was found among his papers.\par
\Subhead{The author}
\noindent Hermann Minkowski was born in Aleksotas near Kaunas on 22~June 1864 and grew up in K\"onigsberg, where David Hilbert became his friend for life. At eighteen he won, together with Henry J.~S.~Smith, the great prize of the Paris Academy for a work on the representation of a number as a sum of five squares. He taught in Bonn, K\"onigsberg and Zurich, where Albert Einstein was among his students, and from 1902 in G\"ottingen. In 1908 he gave relativity its geometry of space and time. He died in G\"ottingen on 12~January 1909, forty-four years old.\par
\Subhead{Earlier translations}
\noindent Harris Hancock's \emph{Development of the Minkowski Geometry of Numbers} (New York: Macmillan, 1939; reprinted in two volumes, Dover, 1964) has a good part of these papers in English. \href{https://archive.org/details/developmentofmin00hanc}{Volume~I of the reprint} holds a translation of \Go{en-8}{No.~8} that follows the text sentence by sentence, shortens it in places and adds explanations and figures (chapter~IX, pp.~334--370). It has \Go{en-3}{No.~3} whole (pp.~324--325), large parts of Nos.~\Go{en-1}{1}, \Go{en-2}{2} and~\Go{en-5}{5} (pp.~296--333) and about half of \Go{en-6}{No.~6} (chapter~X), mostly in free translation, and passages of Nos.~4 and~17 (pp.~32--34, 325--327, 451--452). For the algorithm of No.~6 it gives P.~M.~Pepper's own account. We read these parts beside Minkowski's text and beside our English after ours was finished. They confirm it; eight sentences of No.~8 were made more exact. Volume~II, with chapters XI to XX, we have not seen. By Hancock's introduction (p.~ix) the book also takes in Nos.~9, 10, 11, 14, 16 and~18; \href{https://doi.org/10.1090/S0002-9904-1942-07728-7}{R.~Brauer's review} (pp.~651--653) names the chapters.\par\smallskip\noindent L\'eonce Laugel translated \href{https://www.numdam.org/article/NAM_1896_3_15__393_0.pdf}{No.~5} into French with Minkowski's permission (\emph{Nouvelles Annales de math\'ematiques} (3) 15, 1896, pp.~393--403). His \href{https://www.numdam.org/article/ASENS_1896_3_13__41_0.pdf}{French translation of No.~6} appeared in the same year (\emph{Annales scientifiques de l'\'Ecole Normale Sup\'erieure} (3) 13, pp.~41--60). D.~A.~Raikov translated \href{https://www.mathnet.ru/eng/rm8872}{No.~7} into Russian (\emph{Uspekhi Matematicheskikh Nauk}, 1936, no.~2, pp.~55--71). We compared these French and Russian versions with the English after it was drafted. We searched on 29~December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, Scribd and zbMATH, and on the web by the titles in both languages.\par
\Subhead{Reading the text}
\noindent The papers are numbered in the order of their dates. The \Go{list-1}{contents} give the page of each one in both languages. The words at the head of a page open the same paper in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words.\par
\noindent Minkowski's references to numbered formulas, sections and theorems are links, also those to the formulas on the double plate. Where more than one formula of a paper has the number, the place was decided by reading. References to conditions and cases inside a paragraph, such as “1a)” or “Bedingungen 1., 2., 3.”, to parts of a section, to figures and to other works have no link.\par
\Subhead{The original text}
\noindent The text follows the first printings where we had photographs of them, and otherwise the \emph{Gesammelte Abhandlungen} (ed.~David Hilbert with Andreas Speiser and Hermann Weyl), two volumes, Leipzig and Berlin: Teubner, 1911. For Nos.~2 and~4 we used volume~I, pp.~261--263 and 266--270. For No.~6 we used the German text there, pp.~278--292, which the editors say they printed from Minkowski's manuscript. For No.~19 we used the German in volume~II, pp.~277--279. The \href{https://www.mathnet.ru/rus/sm6643}{Russian printing} in \emph{Matematicheskii Sbornik} 25, no.~3 (1905), pp.~505--508, has two sections. It gives both definitions and the theorem in \S~1. In the German, which has four sections, the theorem comes in \S~3. The last work appeared in volume~II for the first time. The \Go{list-1}{contents} name the place of each paper. In Nos.~2, 4 and~6 the references to pages of the \emph{Gesammelte Abhandlungen} and of the collected works of Hermite and Kronecker were added in 1911.
In place of five notes by the editors of 1911, in Nos.~4, 6 and~20, this copy has explanations in our own words, which name that edition.
\par
\noindent The text is an AI transcription of 433 printed pages. Two AI models read each page independently of each other. On 384 pages the two readings were the same, apart from different ways of writing the same print; the 127 differences on the other 49 were decided on the photographs. At the end four runs of Claude Opus 5.6 at effort high read 48~pages of this volume and of three others, drawn at random, sign by sign against the photographs; a program had put 96~errors into them. They found all of them. What they noted besides concerns only the form of a dash, a comma and the indentation of some paragraphs. \par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 98 in all, and besides them 6 uncertain places.
\par
\noindent The 14 figures in the text of the papers were drawn anew from the print. In the English part the same drawings stand in color: the color marks the lines that the text speaks of, and letters that touched a line are moved a little. The eight figures of the double plate of No.~17, with their formulas, are \Go{plate}{reconstructions}; they have the colors of the plate in both parts.\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), can be mistaken for each other by both readers at once, and no special comparison of them was made. The misprints in the list are those that came to light; nobody went through all proofs.\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Minkowski, who writes tightly and with a feeling for the beauty of a figure, and who lets the reader see a thing before he proves it. It had the glossary and the sentences in which the author explains his own words. The formulas were not given to the model to write: a program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 72 words had been changed on purpose so that the sense was wrong; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use the terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 29 to 31~December 2026. Claude Opus 5.6 at effort low, in eleven runs, made the first reading, Claude Sonnet 5.6 at effort low, in eleven runs, the second. Claude Opus 5.6 at effort medium decided the differences, in three runs. Claude Sonnet 5.6 at effort medium drew the 14 figures of the text in TikZ, and Claude Opus 5.6 at effort max calculated and drew the eight figures of the double plate. OpenAI GPT-6.2 Sol at reasoning effort max translated the text into English. Seventeen parts went through the Batch API. The end of No.~16 from \S~9, No.~17 and the beginning of No.~18 were translated in Codex, where OpenAI GPT-6.3 Astra at effort max checked and assembled that part. Claude Opus 5.6 at effort medium, in 18 runs, read the English beside the original; besides the words changed on purpose these readers had 70 suggestions, of which 63 were taken in. Claude Opus 5.6 at effort high tested the notes on misprints in six runs. OpenAI GPT-6.3 Astra in Codex at reasoning effort ultra compared the text with the earlier translations and prepared further notes and corrections. It also gave the figures of the English text their colors, and it corrected lines in nine of the 14 drawings. Claude Opus 5.6 at effort max wrote the programs, compiled the glossary, wrote the guide to the notation and the notes, looked through the results of the others and set the reader.\par\smallskip
\noindent The photographs come from the \href{https://gdz.sub.uni-goettingen.de}{G\"ottingen digitization center}, \href{http://www.numdam.org}{Numdam}, the \href{https://gallica.bnf.fr}{Biblioth\`eque nationale de France} and the \href{https://archive.org}{Internet Archive}. The text was newly transcribed and typeset from them and the figures were drawn anew. No photographs are reproduced here. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/minkowski-papers}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}